\documentclass[11pt]{article}
\usepackage[a4paper,left=23mm,right=23mm,top=24mm,bottom=22mm,headheight=16pt,headsep=13pt,footskip=27pt]{geometry}
\usepackage{cmap}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,textcomp}
\usepackage[scaled=.98]{XCharter}
\usepackage[english]{babel}
\usepackage{amsmath,amssymb,etoolbox,newunicodechar,needspace,array,longtable,booktabs,multirow,graphicx,xcolor,tikz}
\usepackage[xcharter,scaled=.98]{newtxmath}
\usepackage[protrusion=true,expansion=false]{microtype}
\usepackage{multicol}
\usepackage{paracol}
\usepackage[unicode,colorlinks=true,bookmarksopen=true,bookmarksopenlevel=0,pdfpagemode=UseOutlines,hypertexnames=false,hyperfootnotes=false]{hyperref}
\usepackage{bookmark}
\usepackage[user,abspage]{zref}
\input{glyphtounicode}\pdfgentounicode=1
\usepackage{devasource}
\input{style}
\makeatletter
\Bothfalse\newif\ifWithSa\newif\ifSan
\renewcommand{\ENset}{\normalfont\fontsize{11.8}{16.6}\selectfont\parindent=0pt\parskip=0pt\tolerance=900\emergencystretch=1.8em\relax}
\renewcommand{\SAset}{\normalfont\fontsize{12}{18.8}\selectfont\parindent=0pt\parskip=0pt\tolerance=3000\emergencystretch=1.6em\hyphenpenalty=20\exhyphenpenalty=5000\spaceskip=.31em plus .2em minus .09em\relax}
\newcommand{\WideText}{\clearpage}      
\newcommand{\Lat}[1]{{\fontsize{9.8}{13.4}\selectfont\itshape\color{Dim}\raggedright #1\strut\par}\nobreak\vskip 5pt\noindent\strut}      
\renewcommand{\RowC}[2]{\ifSan#2\else#1\fi\vskip\RowGap}
\newcommand{\InBar}[1]{\vskip 6pt{\color{Ochre}\Barred{#1}}\vskip 13pt}
\newcommand{\VerseSa}[3]{{\SAset\fontsize{#1}{#2}\selectfont\color{Ink}\raggedright\hyphenpenalty=5000\interlinepenalty=10000\noindent\strut#3\strut\par}}
\renewcommand{\VerseA}[2]{\needspace{6\baselineskip}\ifSan\InBar{\VerseSa{13.6}{21}{#2}}\else\InBar{{\let\PrSa\@gobbletwo\VerseSa{13.4}{20.6}{#2}}\nobreak\vskip 4pt{\ENset\fontsize{13}{18}\selectfont\color{Ink}\interlinepenalty=10000\noindent\strut#1\strut\par}}\fi}
\renewcommand{\VerseQ}[2]{\ifSan{\SAset\leftskip=8mm\rightskip=0pt plus 3em\hyphenpenalty=3000\interlinepenalty=300\noindent\strut#2\strut\par}\else{\ENset\leftskip=8mm\rightskip=4mm\interlinepenalty=300\noindent\strut#1\strut\par}\fi\vskip\RowGap}
\renewcommand{\HeadGap}[2]{\vskip #1pt\needspace{#2\baselineskip}}
\newif\ifFirstSan\renewcommand{\HeadB}[6]{\par\ifFirstSan\global\FirstSanfalse\vskip 24pt\else\clearpage\fi\ifSan\Drop{s-#1}{1}{#2}\SAhead{\fontsize{21}{31}\selectfont\color{Ink}#5}\SAhead{\fontsize{12.6}{19}\selectfont#6}\else\Drop{#1}{0}{#2}\ENhead{\fontsize{21}{26}\selectfont\color{Ink}#3}\vskip 3pt\ENhead{\itshape#4}\fi\vskip 6pt\Rule\vskip 12pt}
\renewcommand{\HeadC}[6]{\HeadGap{20}{10}\ifSan\SAhead{\Drop{s-#1}{2}{#2}{\fontsize{11}{15}\selectfont\color{Ochre}#5}\\\fontsize{15}{22}\selectfont\color{Ink}#6}\else\ENhead{\Drop{#1}{1}{#2}{\sffamily\fontsize{9.4}{12}\selectfont\color{Ochre}#3}\\*[1pt]\fontsize{14}{18}\selectfont\bfseries\color{Ink}#4}\fi\nobreak\vskip\RowGap}
\renewcommand{\HeadD}[1]{\ifSan\else\HeadGap{8}{6}\ENhead{\itshape\color{Sea}#1}\nobreak\vskip\RowGap\fi}
\newcommand{\Beside}[1]{\vadjust{\vbox to 0pt{\vss\hbox to\hsize{#1}\kern\dp\strutbox}}}
\renewcommand{\PrEn}[2]{\leavevmode\AtKey{en#1}\Beside{\llap{\normalfont\sffamily\scriptsize\ifWithSa\hyperlink{sa#1}{\color{Ochre}#2}\else\color{Ochre}#2\fi\hskip 3mm\hskip\PrOut}\hfil}}
\renewcommand{\PrSa}[2]{\leavevmode\AtKey{sa#1}\Beside{\llap{\normalfont\fontsize{9}{10}\selectfont\hyperlink{en#1}{\color{Ochre}\SN{#2}}\hskip 3mm\hskip\PrOut}\hfil}}
\newcommand{\Label}[2]{\hyperlink{#1}{\color{Faint}#2}}
\newcommand{\Mk}[5]{\leavevmode\AtKey{#1}\Beside{\hfil\rlap{\hskip 3.5mm\normalfont\sffamily\fontsize{7.4}{9}\selectfont\ifnum#2>0 \Label{nt#2}{\ifnum#2=#3 note #2\else notes #2--#3\fi}\ifnum#4>0 \enspace\fi\fi\ifnum#4>0 \Label{ft#4}{\ifnum#4=#5 formula #4\else formulas #4--#5\fi}\fi}}}
\newcommand{\NtHead}[3]{\par\addvspace{14pt}\needspace{6\baselineskip}\ENhead{{\sffamily\fontsize{9.4}{12}\selectfont\Go{#1}{#2}}\enspace\bfseries\color{Ink}#3}\nobreak\vskip 5pt}
\newcommand{\AtNum}[2]{\noindent\llap{\AtKey{#1}\normalfont\sffamily\scriptsize\color{Ochre}#2\hskip 3mm}}
\newcommand{\OnPage}[1]{\unskip\nobreak\hskip .5em plus .1em{\sffamily\fontsize{8}{10}\selectfont\hyperlink{#1}{\color{Faint}p.\,\PageFor{#1}}}}
\newcommand{\Nt}[4]{\par{\ENset\fontsize{10.4}{14.4}\selectfont\AtNum{nt#1}{#1}\ifx\relax#3\relax\else{\bfseries\color{Ink}#3}\hskip .5em plus .3em\relax\fi\emergencystretch=4em\relax#4\OnPage{#2}\par}\vskip 4pt}
\newcommand{\Ft}[5]{\par\needspace{3\baselineskip}{\ENset\lineskiplimit=2.5pt\lineskip=5pt\fontsize{11}{17}\selectfont\AtNum{ft#1}{#1}\emergencystretch=6em\relax#5{\everymath{\displaystyle}#3}\nobreak\par\nobreak\vskip 1pt\fontsize{10.4}{14.4}\selectfont\noindent#4\OnPage{#2}\par}\vskip 8pt}
\renewcommand{\RdList}[1]{\begingroup\setlength{\columnsep}{9mm}\begin{multicols}{2}\raggedcolumns\SAset\fontsize{10.6}{16}\selectfont\raggedright\hyphenpenalty=300\emergencystretch=3em\leftskip=6mm#1\par\end{multicols}\endgroup}
\renewcommand{\RdP}[1]{\par\noindent\llap{\hbox to 6mm{\normalfont\sffamily\scriptsize\color{Ochre}#1\hss}}}
\renewcommand{\Rd}[2]{\leavevmode{\color{Ink}#1}\hskip .35em\relax{\normalfont\small\color{Ochre}]}\hskip .35em plus .1em\relax{\color{Dim}#2}}
\renewcommand{\RdSep}{\par}
\makeatother
\newunicodechar{ā}{\Uni{0101}{\={a}}}
\newunicodechar{ū}{\Uni{016B}{\={u}}}
\newunicodechar{ō}{\Uni{014D}{\={o}}}
\newunicodechar{Ā}{\Uni{0100}{\={A}}}
\newunicodechar{Ī}{\Uni{012A}{\={I}}}
\newunicodechar{ī}{\Uni{012B}{\=\i}}
\newunicodechar{ḥ}{\Uni{1E25}{\DotB{h}}}
\newunicodechar{ṣ}{\Uni{1E63}{\DotB{s}}}
\newunicodechar{ṭ}{\Uni{1E6D}{\DotB{t}}}
\newunicodechar{ḍ}{\Uni{1E0D}{\DotB{d}}}
\newunicodechar{ṇ}{\Uni{1E47}{\DotB{n}}}
\newunicodechar{ṛ}{\Uni{1E5B}{\DotB{r}}}
\newunicodechar{ṅ}{\Uni{1E45}{\.{n}}}
\newunicodechar{ʿ}{\Uni{02BF}{\textquoteleft}}
\newunicodechar{′}{\Uni{2032}{\ensuremath{'}}}
\newunicodechar{″}{\Uni{2033}{\ensuremath{''}}}
\newunicodechar{‴}{\Uni{2034}{\ensuremath{'''}}}
\newunicodechar{°}{\Uni{00B0}{\textdegree}}
\newunicodechar{×}{\Uni{00D7}{\ensuremath{\times}}}
\newunicodechar{…}{\Uni{2026}{\ldots}}
\newunicodechar{³}{\Uni{00B3}{\textsuperscript{3}}}
\newunicodechar{½}{\Uni{00BD}{\Vulg{1}{2}}}
\newunicodechar{Ṛ}{\Uni{1E5A}{\DotB{R}}}
\input{sa-glyphs}\AddChapter{about}{About this book}{ग्रन्थपरिचयः}
\AddChapter{contents}{Contents}{विषयानुक्रमणी}
\AddChapter{ganita}{Mathematics}{गणितपादः}
\AddChapter{pG01}{Mathematics, verse 1}{गणितपादः १}
\AddChapter{pG02}{Mathematics, verse 2}{गणितपादः २}
\AddChapter{pG03}{Mathematics, verse 3}{गणितपादः ३}
\AddChapter{pG04}{Mathematics, verse 4}{गणितपादः ४}
\AddChapter{pG05}{Mathematics, verse 5}{गणितपादः ५}
\AddChapter{pG06}{Mathematics, verse 6}{गणितपादः ६}
\AddChapter{pG07}{Mathematics, verse 7}{गणितपादः ७}
\AddChapter{pG08}{Mathematics, verse 8}{गणितपादः ८}
\AddChapter{pG09}{Mathematics, verse 9}{गणितपादः ९}
\AddChapter{pG10}{Mathematics, verse 10}{गणितपादः १०}
\AddChapter{pG11}{Mathematics, verse 11}{गणितपादः ११}
\AddChapter{pG12}{Mathematics, verse 12}{गणितपादः १२}
\AddChapter{pG13}{Mathematics, verse 13}{गणितपादः १३}
\AddChapter{pG14}{Mathematics, verse 14}{गणितपादः १४}
\AddChapter{pG15}{Mathematics, verse 15}{गणितपादः १५}
\AddChapter{pG16}{Mathematics, verse 16}{गणितपादः १६}
\AddChapter{pG17}{Mathematics, verse 17}{गणितपादः १७}
\AddChapter{pG18}{Mathematics, verse 18 (Nārāyaṇa)}{गणितपादः १८ (नारायणः)}
\AddChapter{pG19}{Mathematics, verse 19 (Nārāyaṇa)}{गणितपादः १९ (नारायणः)}
\AddChapter{pG20}{Mathematics, verse 20 (Nārāyaṇa)}{गणितपादः २० (नारायणः)}
\AddChapter{pG21}{Mathematics, verse 21 (Nārāyaṇa)}{गणितपादः २१ (नारायणः)}
\AddChapter{pG22}{Mathematics, verse 22 (Nārāyaṇa)}{गणितपादः २२ (नारायणः)}
\AddChapter{pG23}{Mathematics, verse 23 (Nārāyaṇa)}{गणितपादः २३ (नारायणः)}
\AddChapter{pG24}{Mathematics, verse 24 (Nārāyaṇa)}{गणितपादः २४ (नारायणः)}
\AddChapter{pG25}{Mathematics, verse 25 (Nārāyaṇa)}{गणितपादः २५ (नारायणः)}
\AddChapter{pG26}{Mathematics, verse 26 (Nārāyaṇa)}{गणितपादः २६ (नारायणः)}
\AddChapter{pG27}{Mathematics, verse 27}{गणितपादः २७}
\AddChapter{pG28}{Mathematics, verse 28}{गणितपादः २८}
\AddChapter{pG29}{Mathematics, verse 29}{गणितपादः २९}
\AddChapter{pG30}{Mathematics, verse 30}{गणितपादः ३०}
\AddChapter{pG31}{Mathematics, verse 31}{गणितपादः ३१}
\AddChapter{pG32}{Mathematics, verses 32–33}{गणितपादः ३२–३३}
\AddChapter{kalakriya}{The Reckoning of Time}{कालक्रियापादः}
\AddChapter{pK01}{The Reckoning of Time, verses 1–2}{कालक्रियापादः १–२}
\AddChapter{pK02}{The Reckoning of Time, verse 3}{कालक्रियापादः ३}
\AddChapter{pK03}{The Reckoning of Time, verse 4}{कालक्रियापादः ४}
\AddChapter{pK04}{The Reckoning of Time, verse 5}{कालक्रियापादः ५}
\AddChapter{pK05}{The Reckoning of Time, verse 6}{कालक्रियापादः ६}
\AddChapter{pK06}{The Reckoning of Time, verses 7–8}{कालक्रियापादः ७–८}
\AddChapter{pK07}{The Reckoning of Time, verse 9}{कालक्रियापादः ९}
\AddChapter{pK08}{The Reckoning of Time, verse 10}{कालक्रियापादः १०}
\AddChapter{pK09}{The Reckoning of Time, verse 11}{कालक्रियापादः ११}
\AddChapter{pK10}{The Reckoning of Time, verses 12–15}{कालक्रियापादः १२–१५}
\AddChapter{pK11}{The Reckoning of Time, verse 16}{कालक्रियापादः १६}
\AddChapter{pK12}{The Reckoning of Time, verses 17–21}{कालक्रियापादः १७–२१}
\AddChapter{pK13}{The Reckoning of Time, verses 22–25}{कालक्रियापादः २२–२५}
\AddChapter{gola}{The Sphere}{गोलपादः}
\AddChapter{pL01}{The Sphere, verse 1}{गोलपादः १}
\AddChapter{pL02}{The Sphere, verse 2}{गोलपादः २}
\AddChapter{pL03}{The Sphere, verse 3}{गोलपादः ३}
\AddChapter{pL04}{The Sphere, verse 4}{गोलपादः ४}
\AddChapter{pL05}{The Sphere, verse 5}{गोलपादः ५}
\AddChapter{pL06}{The Sphere, verse 6}{गोलपादः ६}
\AddChapter{pL07}{The Sphere, verse 7}{गोलपादः ७}
\AddChapter{pL08}{The Sphere, verse 8}{गोलपादः ८}
\AddChapter{pL09}{The Sphere, verse 9}{गोलपादः ९}
\AddChapter{pL10}{The Sphere, verse 10}{गोलपादः १०}
\AddChapter{pL11}{The Sphere, verse 11}{गोलपादः ११}
\AddChapter{pL12}{The Sphere, verse 12}{गोलपादः १२}
\AddChapter{pL13}{The Sphere, verse 13}{गोलपादः १३}
\AddChapter{pL14}{The Sphere, verse 14}{गोलपादः १४}
\AddChapter{pL15}{The Sphere, verse 15}{गोलपादः १५}
\AddChapter{pL16}{The Sphere, verse 16}{गोलपादः १६}
\AddChapter{pL17}{The Sphere, verse 17}{गोलपादः १७}
\AddChapter{pL18}{The Sphere, verse 18}{गोलपादः १८}
\AddChapter{pL19}{The Sphere, verse 19}{गोलपादः १९}
\AddChapter{pL20}{The Sphere, verse 20}{गोलपादः २०}
\AddChapter{pL21}{The Sphere, verse 21}{गोलपादः २१}
\AddChapter{pL22}{The Sphere, verse 22}{गोलपादः २२}
\AddChapter{pL23}{The Sphere, verse 23}{गोलपादः २३}
\AddChapter{pL24}{The Sphere, verse 24}{गोलपादः २४}
\AddChapter{pL25}{The Sphere, verse 25}{गोलपादः २५}
\AddChapter{pL26}{The Sphere, verse 26}{गोलपादः २६}
\AddChapter{pL27}{The Sphere, verse 27}{गोलपादः २७}
\AddChapter{pL28}{The Sphere, verse 28}{गोलपादः २८}
\AddChapter{pL29}{The Sphere, verse 29}{गोलपादः २९}
\AddChapter{pL30}{The Sphere, verse 30}{गोलपादः ३०}
\AddChapter{pL31}{The Sphere, verse 31}{गोलपादः ३१}
\AddChapter{pL32}{The Sphere, verse 32}{गोलपादः ३२}
\AddChapter{pL33}{The Sphere, verse 33}{गोलपादः ३३}
\AddChapter{pL34}{The Sphere, verse 34}{गोलपादः ३४}
\AddChapter{pL35}{The Sphere, verse 35}{गोलपादः ३५}
\AddChapter{pL36}{The Sphere, verse 36}{गोलपादः ३६}
\AddChapter{pL37}{The Sphere, verse 37}{गोलपादः ३७}
\AddChapter{pL38}{The Sphere, verse 38}{गोलपादः ३८}
\AddChapter{pL39}{The Sphere, verses 39–40}{गोलपादः ३९–४०}
\AddChapter{pL40}{The Sphere, verse 41}{गोलपादः ४१}
\AddChapter{pL41}{The Sphere, verse 42}{गोलपादः ४२}
\AddChapter{pL42}{The Sphere, verse 43}{गोलपादः ४३}
\AddChapter{pL43}{The Sphere, verse 44}{गोलपादः ४४}
\AddChapter{pL44}{The Sphere, verse 45}{गोलपादः ४५}
\AddChapter{pL45}{The Sphere, verse 46}{गोलपादः ४६}
\AddChapter{pL46}{The Sphere, verse 47}{गोलपादः ४७}
\AddChapter{pL47}{The Sphere, verse 48}{गोलपादः ४८}
\AddChapter{pL48}{The Sphere, verse 49}{गोलपादः ४९}
\AddChapter{pL49}{The Sphere, verse 50}{गोलपादः ५०}
\AddChapter{pL50}{The Sphere}{गोलपादः}
\AddChapter{notes}{Notes}{टिप्पण्यः}
\AddChapter{formulas}{His rules in today’s notation}{सूत्राणि}
\AddChapter{words}{Glossary}{शब्दसङ्ग्रहः}
\AddChapter{books}{The verses he quotes}{उद्धृताः श्लोकाः}
\AddChapter{sines}{Mādhava’s 24 Sines}{माधवोक्ता ज्याः}
\AddChapter{sky}{What they saw in the sky}{दृष्टानि ग्रहणानि ग्रहयोगाश्च}
\AddChapter{sanskrit}{The Sanskrit text}{आर्यभटीयभाष्यम्}
\AddChapter{s-ganita}{गणितपादः}{गणितपादः}
\AddChapter{s-kalakriya}{कालक्रियापादः}{कालक्रियापादः}
\AddChapter{s-gola}{गोलपादः}{गोलपादः}
\AddChapter{readings}{Readings}{पाठभेदाः}
\AddChapter{english}{How the English was made}{आङ्ग्लानुवादः}
\AddChapter{edition}{Text, sources, and credits}{मूलग्रन्थः कर्तारश्च}

\WithSatrue
\hypersetup{pdftitle={Nilakantha, Commentary on the Aryabhatiya. Sanskrit text and English AI translation},pdfauthor={Nilakantha Somayaji}}
\begin{document}
\pagestyle{nila}
\WideText\thispagestyle{empty}\AtKey{cover}\bookmark[dest=cover,level=0]{Nīlakaṇṭha, Commentary on the Āryabhaṭīya}
\ENhead{\Series{\ifWithSa SANSKRIT AND ENGLISH\else READING EDITION IN ENGLISH\fi}}\vskip 9mm\SAhead{\fontsize{27}{40}\selectfont\color{Ink}आर्यभटीयभाष्यम्}\SAhead{\fontsize{13.4}{21}\selectfont\color{Ink}गार्ग्यकेरलनीलकण्ठसोमसुत्वना विरचितम्}\vskip 5mm\ENhead{\fontsize{23}{28}\selectfont\color{Ink}Commentary on the \emph{Āryabhaṭīya}}\vskip 4pt\ENhead{\fontsize{13}{17}\selectfont\color{Ink}Nīlakaṇṭha Somayāji, Kerala, early sixteenth century}\vskip 5mm\Rule\vskip 6mm
\noindent\hbox to\textwidth{\vtop{\vskip 0pt\hsize=84mm\ENset\fontsize{11}{15.4}\selectfont\raggedright About the year 500 Āryabhaṭa put the mathematics and the astronomy of his time into 108 verses. A thousand years later, in Kerala, Nīlakaṇṭha explained them sentence by sentence, because he wanted his readers to see why the rules are right. The book cuts figures apart and lays the pieces together again, piles up series like bricks, adds up a series that has no end, and shows how the Sines come out of their differences. Then it goes through the sky, the circles of the planets, and the eclipses, and it asks every generation to test the numbers anew.\par}\hfil\vtop{\vskip 0pt\hbox{\scalebox{.96}{\begin{tikzpicture}[x=1mm,y=1mm,line cap=round]
\draw[Sea,line width=.32pt] (57.876,0) -- (57.876,3.793);
\draw[Sea,line width=.32pt] (57.504,0) -- (57.504,7.571);
\draw[Sea,line width=.32pt] (56.886,0) -- (56.886,11.315);
\draw[Sea,line width=.32pt] (56.024,0) -- (56.024,15.012);
\draw[Sea,line width=.32pt] (54.922,0) -- (54.922,18.643);
\draw[Sea,line width=.32pt] (53.585,0) -- (53.585,22.196);
\draw[Sea,line width=.32pt] (52.019,0) -- (52.019,25.653);
\draw[Sea,line width=.32pt] (50.229,0) -- (50.229,29.000);
\draw[Sea,line width=.32pt] (48.225,0) -- (48.225,32.223);
\draw[Sea,line width=.32pt] (46.014,0) -- (46.014,35.308);
\draw[Sea,line width=.32pt] (43.607,0) -- (43.607,38.242);
\draw[Sea,line width=.32pt] (41.012,0) -- (41.012,41.012);
\draw[Sea,line width=.32pt] (38.242,0) -- (38.242,43.607);
\draw[Sea,line width=.32pt] (35.308,0) -- (35.308,46.014);
\draw[Sea,line width=.32pt] (32.223,0) -- (32.223,48.225);
\draw[Sea,line width=.32pt] (29.000,0) -- (29.000,50.229);
\draw[Sea,line width=.32pt] (25.653,0) -- (25.653,52.019);
\draw[Sea,line width=.32pt] (22.196,0) -- (22.196,53.585);
\draw[Sea,line width=.32pt] (18.643,0) -- (18.643,54.922);
\draw[Sea,line width=.32pt] (15.012,0) -- (15.012,56.024);
\draw[Sea,line width=.32pt] (11.315,0) -- (11.315,56.886);
\draw[Sea,line width=.32pt] (7.571,0) -- (7.571,57.504);
\draw[Sea,line width=.32pt] (3.793,0) -- (3.793,57.876);
\draw[Sea,line width=.32pt] (0.000,0) -- (0.000,58.000);
\draw[Hairline,line width=.3pt] (0,0) -- (50.229,29.000);
\draw[Ink,line width=.7pt] (0,0) -- (58.0,0);
\draw[Ochre,line width=1.1pt] (58.0,0) arc[start angle=0,end angle=90,radius=58.0mm];
\fill[Ochre] (58.000,0.000) circle[radius=.42mm];
\fill[Ochre] (57.876,3.793) circle[radius=.42mm];
\fill[Ochre] (57.504,7.571) circle[radius=.42mm];
\fill[Ochre] (56.886,11.315) circle[radius=.42mm];
\fill[Ochre] (56.024,15.012) circle[radius=.42mm];
\fill[Ochre] (54.922,18.643) circle[radius=.42mm];
\fill[Ochre] (53.585,22.196) circle[radius=.42mm];
\fill[Ochre] (52.019,25.653) circle[radius=.42mm];
\fill[Ochre] (50.229,29.000) circle[radius=.42mm];
\fill[Ochre] (48.225,32.223) circle[radius=.42mm];
\fill[Ochre] (46.014,35.308) circle[radius=.42mm];
\fill[Ochre] (43.607,38.242) circle[radius=.42mm];
\fill[Ochre] (41.012,41.012) circle[radius=.42mm];
\fill[Ochre] (38.242,43.607) circle[radius=.42mm];
\fill[Ochre] (35.308,46.014) circle[radius=.42mm];
\fill[Ochre] (32.223,48.225) circle[radius=.42mm];
\fill[Ochre] (29.000,50.229) circle[radius=.42mm];
\fill[Ochre] (25.653,52.019) circle[radius=.42mm];
\fill[Ochre] (22.196,53.585) circle[radius=.42mm];
\fill[Ochre] (18.643,54.922) circle[radius=.42mm];
\fill[Ochre] (15.012,56.024) circle[radius=.42mm];
\fill[Ochre] (11.315,56.886) circle[radius=.42mm];
\fill[Ochre] (7.571,57.504) circle[radius=.42mm];
\fill[Ochre] (3.793,57.876) circle[radius=.42mm];
\fill[Ochre] (0.000,58.000) circle[radius=.42mm];
\end{tikzpicture}
}}}}\vskip 7mm
\begin{multicols}{2}\raggedcolumns
\CRow{about}{0}{About this book}{ग्रन्थपरिचयः}{0}
\CRow{contents}{0}{Contents}{विषयानुक्रमणी}{0}
\CRow{ganita}{0}{Mathematics}{गणितपादः}{0}
\CRow{kalakriya}{0}{The Reckoning of Time}{कालक्रियापादः}{0}
\CRow{gola}{0}{The Sphere}{गोलपादः}{0}
\CRow{notes}{0}{Notes}{टिप्पण्यः}{0}
\CRow{formulas}{0}{His rules in today’s notation}{सूत्राणि}{0}
\CRow{words}{0}{Glossary}{शब्दसङ्ग्रहः}{0}
\CRow{books}{0}{The verses he quotes}{उद्धृताः श्लोकाः}{0}
\CRow{sines}{0}{Mādhava’s 24 Sines}{माधवोक्ता ज्याः}{0}
\CRow{sky}{0}{What they saw in the sky}{दृष्टानि ग्रहणानि ग्रहयोगाश्च}{0}
\ifWithSa \CRow{sanskrit}{0}{The Sanskrit text}{आर्यभटीयभाष्यम्}{0}\fi
\ifWithSa \CRow{readings}{0}{Readings}{पाठभेदाः}{0}\fi
\CRow{english}{0}{How the English was made}{आङ्ग्लानुवादः}{0}
\CRow{edition}{0}{Text, sources, and credits}{मूलग्रन्थः कर्तारश्च}{0}
\end{multicols}
\vfill\Rule\vskip 6pt{\ENset\sffamily\fontsize{8.8}{11.8}\selectfont\color{Ink}\noindent\textbf{Earlier translations.} Āryabhaṭa’s verses in English: G. R. Kaye (1908, the mathematics), P. C. Sengupta (1927), W. E. Clark (1930), K. S. Shukla and K. V. Sarma (1976); with Parameśvara’s commentary, by AI, on Source Library; by machine in the library Pramāṇa (2026). The mathematics in French: Léon Rodet (1879). Parts of Nīlakaṇṭha’s commentary: Michio Yano (1969, in Japanese), K. V. Sarma (1985), Kim Plofker (2007), K. Ramasubramanian and M. D. Srinivas (2010), K. Mahesh, D. G. Sooryanarayan, and K. Ramasubramanian (2021). No older translation of the whole commentary is known to us. What was read beside ours, and what it changed: see \Go{english}{How the English was made}. How far older works are relied on: see \Go{edition}{Older works}.\par\vskip 5pt\noindent\textbf{Generated under the coordination of Floris Alderliefste.} Sanskrit text AI-transcribed from the prints of 1930, 1931, and 1957 by Anthropic Claude Opus 5.6 (effort low) and Claude Sonnet 5.6 (effort low), with their differences settled by Claude Opus 5.6 (effort medium). English AI-translated from the Sanskrit by OpenAI GPT-6.2 Sol (reasoning effort max) and read beside it by Claude Opus 5.6 (effort medium). Corrections, notes, appendices, and typesetting by Claude Opus 5.6 (effort max).\par}\clearpage
\Ptitle{about}{About this book}{BEFORE THE TEXT}{About this book}{उपक्रमः}{ग्रन्थपरिचयः}\Full{\textbf{The verses.} Āryabhaṭa was 23 years old in the year 499. His book, the \emph{Āryabhaṭīya}, begins with thirteen verses that hold the numbers for the planets. Then come 108 verses in three chapters: 33 on mathematics, 25 on the reckoning of time and the motion of the planets, 50 on the sphere. They are as short as they can be. One verse gives the circumference of a circle to four decimal places, another a table of Sines, and hardly any of them can be used without somebody who explains it.}
\Full{\textbf{The commentary.} Nīlakaṇṭha explains the three chapters. The thirteen verses at the beginning need no commentary of their own, he says, because their meaning comes to light with the others (\ToPr{G001}{I\,1}). He writes the way he taught: he says something, a listener objects, he answers. He also asks why a rule is right.}
\Full{\textbf{The author.} He tells us about himself at the end of the first chapter (\ToPr{G184}{I\,180}). He was born in Śrīkuṇḍa, today’s Trikkandiyur near Tirur in Kerala, in the house called Kelallur, and belonged to the line of the seer Garga. His father was Jātavedas, his younger brother Śaṅkara, and he had carried out the great offering at which the soma is pressed. Astronomy he learned from Dāmodara, the son of Parameśvara, and Vedānta from Ravi. In another book he gives the day of his birth, counted in days from the beginning of the Kali age; it fell in June 1444. His best-known work, the \emph{Tantrasaṅgraha}, was finished in 1500. When he wrote this commentary he was an old man (\ToPr{G160}{I\,156}).}
\Full{\textbf{A second voice.} One part of the first chapter is not by Nīlakaṇṭha himself. When he was young, he had shown the reasons for some of the rules to Nārāyaṇa, a wealthy man of the Kauṣītakis and the head of the Nambudiri Brahmins, and had got him to write a commentary (\ToPr{G160}{I\,156}). He put it in here (\ToPr{G117}{I\,113}). It explains verses 15 to 26, so verses 15 to 17 are explained twice. Some of its reasons came from his brother Śaṅkara, who was teaching at Nārāyaṇa’s house (\ToPr{G160}{I\,156}). After Nārāyaṇa’s death Nīlakaṇṭha went on himself.}
\Full{\textbf{What he holds to be true.} When Nīlakaṇṭha speaks of brahman, of the gods, or of the good one has done, he means it as he means what he says about the circle: this is how things are. And he treats it that way. What the old books say of the Earth and the sky stands as a fact as long as nothing we know in another way contradicts it. Where something does, it is a figure of speech, even in the Veda (\ToPr{L022}{III\,22}, \ToPr{L027}{III\,27}). He asks how one knows a thing: whether one has seen it, inferred it, or been told. Whether it is science or religion he does not ask, and the one hangs on the other: “A time worked out from planets that are not true is not the right time for the rite” (\ToPr{L154}{III\,154}). So we have tried to be as exact with his words for these things as with his numbers. The notes say what the old commentators say about them, and where.}
\Full{\textbf{Some places to begin with.} That no measure goes into both the diameter and the circumference without a remainder, which he states without a proof: \ToPr{G041}{I\,41}. In Nārāyaṇa’s part, how a quarter, a quarter of that quarter, and so on without end make a third: \ToPr{G110}{I\,106}, and how six piles of squares are built into one block: \ToPr{G147}{I\,143}. Mādhava’s Sines: \ToPr{G055}{I\,55}. Why down is where heavy things fall, and why the Earth is round: \ToPr{G094}{I\,90}. The boat, and whether the Earth turns or the stars: \ToPr{L024}{III\,24}. How Parameśvara watched the sky for fifty-five years, and why everybody should test the numbers before teaching them: \ToPr{L154}{III\,154}. What he and Nīlakaṇṭha saw, beside today’s calculation: \Go{sky}{the list}.}
\Full{\textbf{Sine and Radius.} His Sine is a length, half the string of a bow: in a circle with a circumference of 21,600 minutes the Radius measures 3,438 minutes, and today’s sine is his Sine divided by the Radius. That is why these words have a capital here.}
\Full{\textbf{How to read this book.} Āryabhaṭa’s verses stand in Sanskrit, in Latin letters, and in English, with a line at the side. What follows each of them is Nīlakaṇṭha’s commentary. Verses that he quotes or has made himself are set in. The titles of the passages are ours. The small numbers at the left are the pages of the print, which begin anew in each chapter; I, II, and III in this book mean its three volumes, one for each chapter.\ifWithSa{} A click on such a number leads to the same place in the Sanskrit text at the end of the book, and from there back.\fi{} No note interrupts the reading. Where notes or a formula belong to a paragraph, a small label at the right says so and leads to them. \Go{notes}{The notes} are for the words of his world, for slips in the text, and for what cannot be seen from the sentence; \Go{formulas}{the formulas} give his rules as one would write them today. What the old commentators say about his words stands in \Go{words}{the glossary}.}
\Full{\textbf{This edition.} The Sanskrit is that of the Trivandrum print. Where the editor of its first two volumes changed or supplied a word, the text here has his reading, \ifWithSa and \Go{readings}{a list} names every place\else and the edition in both languages lists every place\fi. In the third volume it has the word of the manuscripts. There the print often has \SA{गोळ} and \SA{अन्तराळ} for \SA{गोल} and \SA{अन्तराल}; here it is one letter throughout, except in the \Go{sines}{Sines of Mādhava}, where \SA{ळ} is a digit.}
\Ptitle{contents}{Contents}{BEFORE THE TEXT}{Contents}{उपक्रमः}{विषयानुक्रमणी}
\begin{multicols}{2}\raggedcolumns
\CRow{ganita}{0}{\textcolor{Ink}{\textbf{Mathematics}}}{\textcolor{Ink}{गणितपादः}}{5}
\CRow{pG01}{5}{1. Bowing to brahman, and what the chapter is about}{१. मङ्गलम्}{0}
\CRow{pG02}{5}{2. The places of the numbers}{२. संख्यास्थानानि}{0}
\CRow{pG03}{5}{3. Square and cube}{३. वर्गघनौ}{0}
\CRow{pG04}{5}{4. The square root}{४. वर्गमूलम्}{0}
\CRow{pG05}{5}{5. The cube root}{५. घनमूलम्}{0}
\CRow{pG06}{5}{6. The area of a triangle and the volume of a pyramid}{६. त्र्यश्रफलं षडश्रिघनफलं च}{0}
\CRow{pG07}{5}{7. The area of a circle and the volume of a sphere}{७. वृत्तफलं गोलघनफलं च}{0}
\CRow{pG08}{5}{8. The figure with two parallel sides}{८. विषमचतुरश्रफलम्}{0}
\CRow{pG09}{5}{9. The area of any figure, and the chord of a sixth}{९. सर्वक्षेत्रफलं षड्भागज्या च}{0}
\CRow{pG10}{5}{10. The circumference of a circle}{१०. वृत्तपरिणाहः}{0}
\CRow{pG11}{5}{11. The Sines from triangles and quadrilaterals}{११. ज्यार्धानि}{0}
\CRow{pG12}{5}{12. The Sines from their differences}{१२. खण्डज्याः}{0}
\CRow{pG13}{5}{13. Circle, triangle, quadrilateral, level, and plumb line}{१३. वृत्तत्रिभुजचतुर्भुजसाधनम्}{0}
\CRow{pG14}{5}{14. The circle of the shadow}{१४. स्ववृत्तविष्कम्भार्धम्}{0}
\CRow{pG15}{5}{15. The shadow in lamplight}{१५. प्रदीपच्छाया}{0}
\CRow{pG16}{5}{16. Two shadows, and the square of the hypotenuse}{१६. छायाद्वयं कर्णवर्गश्च}{0}
\CRow{pG17}{5}{17. The arrows of a circle}{१७. वृत्तशरसंवर्गः}{0}
\CRow{pG18}{5}{18. Two circles that overlap}{१८. ग्राससम्पातशरौ}{0}
\CRow{pG19}{5}{19. The sum of a series}{१९. श्रेढीगणितम्}{0}
\CRow{pG20}{5}{20. The number of terms}{२०. गच्छानयनम्}{0}
\CRow{pG21}{5}{21. The pile}{२१. चितिघनः}{0}
\CRow{pG22}{5}{22. The piles of squares and of cubes}{२२. वर्गचितिघनो घनचितिघनश्च}{0}
\CRow{pG23}{5}{23. A product from squares}{२३. संवर्गानयनम्}{0}
\CRow{pG24}{5}{24. Two factors from their product and their difference}{२४. गुणकारद्वयानयनम्}{0}
\CRow{pG25}{5}{25. Interest on interest}{२५. मूलफलानयनम्}{0}
\CRow{pG26}{5}{26. The rule of three}{२६. त्रैराशिकम्}{0}
\CRow{pG27}{5}{27. Fractions}{२७. सवर्णनम्}{0}
\CRow{pG28}{5}{28. Working backward}{२८. विपरीतकर्म}{0}
\CRow{pG29}{5}{29. Sums with one part missing}{२९. गच्छधनानयनम्}{0}
\CRow{pG30}{5}{30. Beads and coins}{३०. गुलिकामूल्यम्}{0}
\CRow{pG31}{5}{31. When two bodies meet}{३१. ग्रहयोगकालः}{0}
\CRow{pG32}{5}{32–33. The grinding}{३२–३३. कुट्टाकारः}{0}
\CRow{kalakriya}{0}{\textcolor{Ink}{\textbf{The Reckoning of Time}}}{\textcolor{Ink}{कालक्रियापादः}}{5}
\CRow{pK01}{5}{1–2. The parts of time and of the circle}{१–२. कालक्षेत्रविभागः}{0}
\CRow{pK02}{5}{3. Meetings and vyatīpātas}{३. योगा व्यतीपाताश्च}{0}
\CRow{pK03}{5}{4. High and low, and the years of Jupiter}{४. उच्चनीचपरिवर्ता गुर्वब्दाश्च}{0}
\CRow{pK04}{5}{5. Years, months, and days}{५. सौरचान्द्रसावननाक्षत्राणि}{0}
\CRow{pK05}{5}{6. Intercalary months and omitted days}{६. अधिमासा अवमदिनानि च}{0}
\CRow{pK06}{5}{7–8. The years of people, of the ancestors, and of the gods}{७–८. मनुष्यपितृदिव्यवर्षाणि}{0}
\CRow{pK07}{5}{9. The rise and the decline of a cycle}{९. उत्सर्पिण्यवसर्पिणी च}{0}
\CRow{pK08}{5}{10. When Āryabhaṭa was twenty-three}{१०. आर्यभटस्य जन्मकालः}{0}
\CRow{pK09}{5}{11. The beginning of time}{११. कालप्रवृत्तिः}{0}
\CRow{pK10}{5}{12–15. The orbits and their order}{१२–१५. ग्रहकक्ष्याः}{0}
\CRow{pK11}{5}{16. The rulers of the hours and of the days}{१६. होरेशा दिनपाश्च}{0}
\CRow{pK12}{5}{17–21. Eccentric circles and circles of high and low}{१७–२१. प्रतिमण्डलोच्चनीचवृत्तानि}{0}
\CRow{pK13}{5}{22–25. From the mean planet to the true one}{२२–२५. स्फुटीकरणम्}{0}
\CRow{gola}{0}{\textcolor{Ink}{\textbf{The Sphere}}}{\textcolor{Ink}{गोलपादः}}{5}
\CRow{pL01}{5}{1. The ecliptic}{१. अपमण्डलम्}{0}
\CRow{pL02}{5}{2. What moves on the ecliptic}{२. अपमण्डलचारिणः}{0}
\CRow{pL03}{5}{3. The latitudes of the Moon and the planets}{३. विक्षेपः}{0}
\CRow{pL04}{5}{4. When a planet can be seen}{४. दृश्यांशाः}{0}
\CRow{pL05}{5}{5. Light and shadow on the globes}{५. स्वच्छाया}{0}
\CRow{pL06}{5}{6. The globe of the Earth}{६. भूगोलः}{0}
\CRow{pL07}{5}{7. Living things all around}{७. भूगोलप्राणिनः}{0}
\CRow{pL08}{5}{8. How the Earth grows and shrinks}{८. भूमेर्वृद्धिरपचयश्च}{0}
\CRow{pL09}{5}{9. The boat}{९. नौदृष्टान्तः}{0}
\CRow{pL10}{5}{10. The wind that turns the stars}{१०. प्रवहवायुः}{0}
\CRow{pL11}{5}{11. Meru}{११. मेरुः}{0}
\CRow{pL12}{5}{12. The two poles}{१२. मेरुवडवामुखे}{0}
\CRow{pL13}{5}{13. Sunrise in four cities}{१३. उदयास्तमयमध्याह्नार्धरात्राणि}{0}
\CRow{pL14}{5}{14. Laṅkā and Ujjayinī}{१४. लङ्कोज्जयिन्यौ}{0}
\CRow{pL15}{5}{15. How much of the sky is seen}{१५. भगोलदृश्यार्धम्}{0}
\CRow{pL16}{5}{16. The sky at the poles}{१६. मेरुवडवामुखयोर्भगोलभ्रमणम्}{0}
\CRow{pL17}{5}{17. Day and night at the poles and on the Moon}{१७. देवासुरपितृनराणां दिनानि}{0}
\CRow{pL18}{5}{18. The circles of the observer}{१८. पूर्वापरदक्षिणोत्तरक्षितिजानि}{0}
\CRow{pL19}{5}{19. The six o'clock circle}{१९. उन्मण्डलम्}{0}
\CRow{pL20}{5}{20. Where the observer stands}{२०. द्रष्टृमध्यम्}{0}
\CRow{pL21}{5}{21. The circles through the zenith}{२१. दृङ्मण्डलं दृक्क्षेपमण्डलं च}{0}
\CRow{pL22}{5}{22. A sphere that turns by itself}{२२. गोलयन्त्रम्}{0}
\CRow{pL23}{5}{23. The half shell of the sphere}{२३. अक्षावलम्बकौ}{0}
\CRow{pL24}{5}{24. The day circle}{२४. स्वाहोरात्रार्धम्}{0}
\CRow{pL25}{5}{25. The rising of the signs at Laṅkā}{२५. लङ्कोदयप्राग्ज्याः}{0}
\CRow{pL26}{5}{26. The Earth Sine}{२६. क्षितिज्या}{0}
\CRow{pL27}{5}{27. The rising of the signs elsewhere}{२७. स्वदेशराश्युदयाः}{0}
\CRow{pL28}{5}{28. The height of the Sun from the time of day}{२८. इष्टशङ्कुः}{0}
\CRow{pL29}{5}{29. The base of the gnomon}{२९. शङ्क्वग्रम्}{0}
\CRow{pL30}{5}{30. Where the Sun rises and sets}{३०. अर्काग्रा}{0}
\CRow{pL31}{5}{31. The Sun due east or due west}{३१. समशङ्कुः}{0}
\CRow{pL32}{5}{32. The Sun at noon}{३२. मध्याह्नशङ्कुच्छाये}{0}
\CRow{pL33}{5}{33. The ecliptic zenith distance}{३३. दृक्क्षेपः}{0}
\CRow{pL34}{5}{34. The zenith distance in longitude, and the shift of sight}{३४. दृग्गतिर्लम्बनं च}{0}
\CRow{pL35}{5}{35. The correction for the latitude of the place}{३५. आक्षदृक्कर्म}{0}
\CRow{pL36}{5}{36. The correction for the solstices}{३६. आयनदृक्कर्म}{0}
\CRow{pL37}{5}{37. What covers what}{३७. ग्राह्यग्राहकौ}{0}
\CRow{pL38}{5}{38. The middle of an eclipse}{३८. ग्रहणमध्यम्}{0}
\CRow{pL39}{5}{39–40. The shadow of the Earth}{३९–४०. भूच्छाया}{0}
\CRow{pL40}{5}{41. Half the duration}{४१. स्थित्यर्धम्}{0}
\CRow{pL41}{5}{42. Half the totality}{४२. विमर्दार्धम्}{0}
\CRow{pL42}{5}{43. What stays bright}{४३. ग्रासशेषः}{0}
\CRow{pL43}{5}{44. The bite at a given moment}{४४. इष्टग्रासः}{0}
\CRow{pL44}{5}{45. The deflection}{४५. वलनम्}{0}
\CRow{pL45}{5}{46. The colors of the eclipsed Moon}{४६. ग्रहणवर्णाः}{0}
\CRow{pL46}{5}{47. The eclipse that is not announced}{४७. अनादेश्यग्रहणम्}{0}
\CRow{pL47}{5}{48. How the planets were established}{४८. ग्रहाणां साधनम्}{0}
\CRow{pL48}{5}{49. The jewel of true knowledge}{४९. सज्ज्ञानोत्तमरत्नम्}{0}
\CRow{pL49}{5}{50. The name of the book}{५०. आर्यभटीयं नाम}{0}
\CRow{pL50}{5}{The end of the commentary}{भाष्यसमाप्तिः}{0}
\CRow{notes}{0}{Notes}{टिप्पण्यः}{5}
\CRow{formulas}{0}{His rules in today’s notation}{सूत्राणि}{0}
\CRow{words}{0}{Glossary}{शब्दसङ्ग्रहः}{0}
\CRow{books}{0}{The verses he quotes}{उद्धृताः श्लोकाः}{0}
\CRow{sines}{0}{Mādhava’s 24 Sines}{माधवोक्ता ज्याः}{0}
\CRow{sky}{0}{What they saw in the sky}{दृष्टानि ग्रहणानि ग्रहयोगाश्च}{0}
\ifWithSa \CRow{sanskrit}{0}{The Sanskrit text}{आर्यभटीयभाष्यम्}{0}\fi
\ifWithSa \CRow{readings}{0}{Readings}{पाठभेदाः}{0}\fi
\CRow{english}{0}{How the English was made}{आङ्ग्लानुवादः}{0}
\CRow{edition}{0}{Text, sources, and credits}{मूलग्रन्थः कर्तारश्च}{0}
\end{multicols}\clearpage

\HeadB{ganita}{Mathematics}{Mathematics}{The second chapter of the \emph{Āryabhaṭīya}}{गणितपादः}{आर्यभटीयस्य द्वितीयः पादः}
\HeadC{pG01}{1. Bowing to brahman, and what the chapter is about}{Verse 1}{Bowing to brahman, and what the chapter is about}{आर्या १}{मङ्गलम्}
\Row{\PrEn{G001}{1}\Mk{mG01.1}{1}{1}{0}{0}Good fortune!}{\PrSa{G001}{1}\DDn{} श्रीः\DDn{}}
\Row{The \emph{Āryabhaṭīya}, composed by the honored teacher Āryabhaṭa}{श्रीमदार्यभटाचार्यविरचितम् आर्यभटीयं}
\Row{\Mk{mG01.4}{2}{4}{0}{0}With the commentary written by Nīlakaṇṭha of the house of Kelallur, of the line of Garga, who pressed the soma}{गार्ग्यकेरलनीलकण्ठसोमसुत्वविरचितेन भाष्येण समेतम्\Dn{}}
\Row{The chapter on mathematics}{गणितपादः\Dn{}}
\VerseA{\Lat{brahma-ku-śaśi-budha-bhṛgu-ravi-\\\relax kuja-guru-koṇa-bhagaṇān namaskṛtya\\\relax āryabhaṭas tv iha nigadati\\\relax kusumapure 'bhyarcitaṃ jñānam}\Mk{mG01.7}{5}{6}{0}{0}Having bowed to brahman, to the Earth, the Moon, Mercury, Venus, the Sun, Mars, Jupiter, Saturn, and all the stars, Āryabhaṭa tells here the knowledge that is honored in Kusumapura.}{ब्रह्मकुशशिबुधभृगुरविकुजगुरुकोणभगणान् नमस्कृत्य\Dn{}\\ आर्यभटस्त्विह निगदति कुसुमपुरेऽभ्यर्चितं ज्ञानम्\DDn\,१\DDn{}}
\VerseQ{\Mk{mG01.8}{7}{9}{0}{0}Having bowed to Speech, to the Unborn, to the Earth, the maker of night, Mercury, Venus, the Sun, Mars, Jupiter, Saturn, the stars, and the honored Āryabhaṭa, we now explain his treatise.}{वागजमहीक्षपाकृज्ज्ञशुक्रसूर्यारजीवशनिभानि\Dn{}\\ भगवन्तं चार्यभटं नत्वा व्याख्यायतेऽथ तत्तन्त्रम्\DDn{}}
\HeadD{The work and its opening}
\Row{\Mk{mG01.9}{10}{16}{0}{0}In the second half of the life of the present Brahmā, on its first day, in the time of the seventh Manu, called Vaivasvata, in the 28th cycle of the four ages, the one whose Vyāsa is Kṛṣṇa Dvaipāyana, ten years of the gods had passed since the Kali age began. At that time the teacher Āryabhaṭa, born in the land of Aśmaka, surveyed all the ancient treatises on astronomy that had come forth from the mouths of Brahmā and the others. He singled out their essence, the body of principles for calculating the planets, to set it out in full. Following the maxim “Learned people in this world like to retain both the short account and the full one,” he composed his system of astronomy, the \emph{Āryabhaṭīya}, in two parts, one short and one full.}{इह खलु वर्तमानस्य ब्रह्मण आयुष ऊर्ध्वार्धे प्रथमकल्पे वैवस्वताख्यसप्तममन्वन्तरेऽष्टाविंशे कृष्णद्वैपायनव्यासे च चतुर्युगे कल्यादितो दिव्याब्ददशके गते अश्मकजनपदजात आर्यभटाचार्यो ब्रह्मादिमुखविनिस्सृतानि पुरातनान्यखिलानि ज्योतिःशास्त्राण्यालक्ष्य ततः सारभूतं ग्रहगणितन्यायकलापं पृथगुपादाय कार्त्स्न्येन प्रतिपादयितुमार्यभटीयं नाम सिद्धान्तम् ‘इष्टं हि विदुषां लोके समासव्यासधारणमि’ति न्यायमनुसरन् संक्षेपविस्तराभ्यां प्रबन्धद्वयात्मकं चकार\Dn{}}
\Row{\Mk{mG01.10}{17}{18}{0}{0}The first part is composed in 13 āryā verses. The second is composed in 108. This second part has three chapters: mathematics, the reckoning of time, and the sphere. The chapter on mathematics has 33 āryā verses. The chapter on the reckoning of time has 25. The chapter on the sphere has 50. It is these three chapters that we mean to explain. They explain what is in the chapter in gītikā verses, so our commentary on them alone will bring out its meaning.}{तत्र त्रयोदशार्यारब्धः प्रथमः प्रबन्धः\Dn{} उत्तरोऽष्टोत्तरशतार्यारब्धः\Dn{} स च गणितकालक्रियागोलाख्यपादत्रयात्मकः\Dn{} तत्र गणितपादस्त्रयस्त्रिंशदार्यारब्धः\Dn{} कालक्रियापादस्तु पञ्चविंशत्यार्याभिरारब्धः\Dn{} गोलपादस्तु पञ्चाशता\Dn{} तत्रेयं त्रिपाद्यस्माभिर्व्याचिख्यासिता, यतस्तद्व्याख्येयरूपत्वाद् गीतिकापादस्यैतद्व्याख्यानेनैवार्थः प्रकाशेत\Dn{}}
\Row{\PrEn{G002}{2}\Mk{mG01.17}{19}{20}{0}{0}Its opening āryā is the one that begins “Having bowed to brahman.” With this verse he first makes a good beginning and then shows what the book is about, what it is for, and so on. It has the same meaning as this:}{\PrSa{G002}{2}तस्येयमाद्यार्या~— ब्रह्मेति\Dn{} अनेन सूत्रेण मङ्गलाचरणपुरस्सरं विषयादिकं प्रदर्श्यते\Dn{} समानार्थं चैतत्}
\VerseQ{\Mk{mG01.20}{21}{24}{0}{0}Having bowed to Ka, one and many, the deity that is real, the highest brahman, Āryabhaṭa tells three things: mathematics, the reckoning of time, and the sphere. \Src{\emph{Āryabhaṭīya} 1.1}}{“प्रणिपत्यैकमनेकं कं सत्यां देवतां परं ब्रह्म\Dn{}\\ आर्यभटस्त्रीणि गदति गणितं कालक्रियां गोलम्\DDn{}”}
\Row{So here too he bows both to brahman, out of which the world comes, and to everything that has come of it. Otherwise, in that verse, being one and being many would contradict each other. This is how both can be true:}{इत्यनेन\Dn{} तेनात्रापि जगत्कारणभूतं ब्रह्म कार्यजातं च नमस्क्रियते\Dn{} तत्र हीतरथैकत्वानेकत्वयोर्विरोधात्\Dn{} एवं सति}
\VerseQ{\Mk{mG01.25}{25}{25}{0}{0}There is just one self of all beings, present in each and every being. It is seen as one and as many, like the moon in water. \Src{\emph{Brahmabindu Upaniṣad} 12}}{“एक एव हि भूतात्मा भूते भूते व्यवस्थितः\Dn{}\\ एकधा बहुधा चैव दृश्यते जलचन्द्रवत्\DDn{}”}
\Row{\Mk{mG01.26}{26}{29}{0}{0}As this shows, there is no contradiction. He takes brahman to be both, that out of which things come and what has come of it, and so he bows to it. That is why the word “brahman” means both here as well, the highest brahman and the four-faced one. For in the other verse he bows to Brahmā, too: “Having bowed to Ka.” And it is right to bow to the four-faced one at the start of a treatise, because the science came out of his mouths, which are like lotuses. Otherwise, without his kindness, its meaning would not become clear. The remembered teachings say in many places that it was Brahmā who first made all the sciences:}{इत्यविरोधाच्च कार्यकारणभेदेनोभयात्मकत्वमङ्गीकृत्य तन्नमस्कारः कृतः\Dn{} तेनात्रापि ब्रह्मशब्देन परं ब्रह्म चतुर्मुखश्च विवक्ष्यते, यतस्तत्र कं ब्रह्माणं प्रणिपत्येति तन्नमस्कारश्च कृतः\Dn{} इष्यते च चतुर्मुखमुखाम्भोजविनिस्सृतत्वाच्छास्त्रस्य तदारम्भे तन्नमस्कारः\Dn{} इतरथा तत्प्रसादमन्तरेण तदर्थाप्रतीतेः\Dn{} स्मर्यते च तत्रतत्र सर्वशास्त्राणामादिकर्तृत्वं ब्रह्मणः~—}
\VerseQ{\Mk{mG01.31}{30}{31}{0}{0}Before all the other sciences, Brahmā called to mind the old account, the Purāṇa. After that the Vedas came out of his mouths.}{“प्रथमं सर्वशास्त्राणां पुराणं ब्रह्मणा स्मृतम्\Dn{}\\ अनन्तरं तु वक्त्रेभ्यो वेदास्तस्य विनिस्सृताः\DDn{}”}
\VerseQ{The Veda is afraid of someone who has heard too little: “This fellow might misrepresent me.” \Src{\emph{Brahmāṇḍapurāṇa} 1.1.41, 171}}{“बिभेत्यल्पश्रुताद् वेदो मामयं प्रतरेदिति\Dn{}”}
\Row{And so on. Vṛddhagarga too says:}{इत्यादि\Dn{} वृद्धगर्गश्चाह~—}
\VerseQ{\Mk{mG01.35}{32}{35}{0}{0}The Self-existent himself brought forth the science of the stars, to be the eye of the twice-born. It is a limb of the Veda, it is Veda itself, and it came out together with the Vedas.}{“स्वयं स्वयम्भुवा सृष्टं चक्षुर्भूतं द्विजन्मनाम्\Dn{}\\ वेदाङ्गं ज्योतिषं ब्रह्म समं वेदैर्विनिस्सृतम्\DDn{}}
\VerseQ{\Mk{mG01.36}{36}{36}{0}{0}I received it from the Self-existent. It tells the right times for the rites. From me it went on whole, from one to the next, to other seers.}{मया स्वयम्भुवः प्राप्तं क्रियाकालप्रसाधकम्\Dn{}\\ मत्तश्चान्यानृषीन् प्राप्तं पारम्पर्येण पुष्कलम्\DDn{}}
\VerseQ{Those seers, who saw it in that way, set it forth in turn, each in his own works.}{तैस्तथादृष्टिभिर्भूयो ग्रन्थैः स्वैः स्वैरुदाहृतम्\Dn{}”}
\Row{Elsewhere too the remembered teachings say:}{इति\Dn{} अन्यत्रापि स्मर्यते~—}
\VerseQ{Long ago, wanting to bring forth the Vedas, the Self-existent brought this forth.}{“सिसृक्षुणा पुरा सृष्टं वेदानेतत् स्वयम्भुवा\Dn{}”}
\Row{And so Varāhamihira says:}{इति\Dn{} तथाच वराहमिहिरः~—}
\VerseQ{\Mk{mG01.43}{37}{37}{0}{0}I have gone over again and again the vast body of writings that issued from Brahmā onward. This is the very work I am now setting out to write. \Src{\emph{Bṛhatsaṃhitā} 1.5}}{“आब्रह्मादिविनिःसृतमालक्ष्य ग्रन्थविस्तरं बहुशः\Dn{}\\ क्रियमाणकमेवेदम्”}
\Row{\PrEn{G003}{3}He will also say that this work is rooted in Brahmā’s system of astronomy and that it was through his kindness that this body of principles was attained:}{\PrSa{G003}{3}इति\Dn{} वक्ष्यते चास्य ब्रह्मसिद्धान्तमूलत्वं तत्प्रसादसिद्धत्वं चास्य न्यायकलापस्य~—}
\VerseQ{From the sea of true and false knowledge I have brought up, by the kindness of the deity, in the boat of my own understanding, the finest jewel of true knowledge, which had sunk in it.}{“सदसज्ज्ञानसमुद्रात् समुद्धृतं देवताप्रसादेन\Dn{}\\ सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn{}}
\VerseQ{\Mk{mG01.47}{38}{38}{0}{0}Its name is \emph{Āryabhaṭīya}. Before, it was named after the Self-existent. It is always true. Whoever makes a travesty of it loses the good they have done, and their life. \Src{\emph{Āryabhaṭīya} 4.49–50}}{आर्यभटीयं नाम्ना पूर्वं स्वायम्भुवं सदा सत्यम्\Dn{}\\ सुकृतायुषोः प्रणाशः कुरुते प्रतिकञ्चुकं योऽस्य\DDn{}”}
\HeadD{What the work teaches}
\Row{So by bowing to what surpasses everything else, he has made a very good beginning. Here, though, he singles out certain things that have come of it, and so also shows that they are the subject of the work. The subject here, then, is the motions of the Earth, the planets, and the stars. And at the end of the chapter in gītikā verses he shows the subject and purpose perfectly clearly:}{इति\Dn{} एवं सर्वातिशायिवस्तुनमस्कारान्महन्मङ्गलं सम्पादितम्\Dn{} अत्र पुनः कार्यविशेषाणां केषाञ्चित् पृथगुपादानात् तद्विषयत्वं चास्य प्रदर्शितम्\Dn{} तेनात्र भूग्रहभानां चरितं विषयः\Dn{} गीतिकापादोपसंहारे च विषयप्रयोजने विस्पष्टं प्रदर्शिते—}
\VerseQ{\Mk{mG01.53}{39}{39}{0}{0}Once you know these ten gītikā verses, which give the motions of the Earth and the planets in the cage of the stars, you break through the paths on which the planets and the stars go around and reach the highest brahman. \Src{\emph{Āryabhaṭīya} 1.13}}{“दशगीतिसूत्रमेतद् भूग्रहचरितं भपञ्जरे ज्ञात्वा\Dn{}\\ ग्रहभगणपरिभ्रमणं स याति भित्त्वा परं ब्रह्म\DDn{}”}
\Row{That is why in the other verse too he says “the many”: to include the Earth and the rest. There too he sums up everything to be taught by dividing it into mathematics, the reckoning of time, and the sphere. Here that threefold division is made perfectly clear further on.}{इति\Dn{} तेन तत्रापि क्वादीनां स्वीकारार्थमनेकशब्दोपादानम्\Dn{} तत्रापि गणितकालक्रियागोलभेदेन प्रतिपाद्यं वस्तु सकलं संक्षिप्योक्तम्\Dn{} विस्पष्टं चात्र त्रैविध्यमुपरिष्टात्\Dn{}}
\Row{“Knowledge” can mean what you know by: the means of knowing the motions of the planets, such as mathematics, drawings, and building the sphere. You cannot know the motions of the planets without knowing the sphere. And as the sphere is a geometrical figure, it can be understood by mathematics. That is why it is said:}{ज्ञायतेऽनेनेति ज्ञानं ग्रहगतिज्ञानसाधनं गणितच्छेद्यकगोलबन्धादि\Dn{} नहि गोलज्ञानमन्तरेण ग्रहगतिर्ज्ञातुं शक्या\Dn{} गोलश्च क्षेत्रात्मकत्वाद् गणितगम्यः\Dn{} अतएवोक्तं~—}
\VerseQ{Whoever knows mathematics knows the sphere, and whoever knows the sphere understands the motion of the planets. How can anyone outside mathematics and the sphere know the motion of the planets? \Src{\emph{Brāhmasphuṭasiddhānta} 22.3}}{“गणितज्ञो गोलज्ञो गोलज्ञो ग्रहगतिं विजानाति\Dn{}\\ यो गणितगोलबाह्यो जानाति ग्रहगतिं स कथम्\DDn{}”}
\Row{\Mk{mG01.63}{40}{40}{0}{0}Or the suffix \emph{lyuṭ} can signify the act of knowing. For when someone gives the teaching in words, it prompts an inference about the motions of the planets in the listener’s mind. The relation is that between a means and its end, or between what is taught and what teaches it.}{इति\Dn{} भावे वा ल्युट्\Dn{} यतः श्रोतृबुद्धौ ग्रहगत्यनुमानमुद्भाव्यते परोपदेशात्मकेन वाक्येन\Dn{} उपायोपेयभावलक्षणः सम्बन्धः, प्रतिपाद्यप्रतिपादकभावलक्षणो वा\DDn\,१\DDn{}}
\ifSan\else\par\needspace{291pt}\fi
\HeadC{pG02}{2. The places of the numbers}{Verse 2}{The places of the numbers}{आर्या २}{संख्यास्थानानि}
\Row{This chapter on mathematics teaches only mathematics in its general form. It is concerned with the reasoning alone. In the chapters on the reckoning of time and on the sphere, that mathematics is carried over to the motions of the planets. Now all mathematics has number at its root, so he starts by explaining how number works:}{अत्र गणितपादे सामान्यगणितमेव प्रतिपाद्यते\Dn{} तच्च युक्तिमात्रपरम्\Dn{} कालक्रियागोलपादयोः पुनर्ग्रहगतौ तदतिदेशः क्रियते\Dn{} तत्र कृत्स्नस्यापि गणितस्य सङ्ख्यामूलत्वात् प्रथमं तत्स्वरूपं प्रतिपाद्यते—}
\VerseA{\Lat{ekaṃ daśa ca śataṃ ca sahasram ayutaniyute tathā prayutam\\\relax koṭy arbudaṃ ca vṛndaṃ sthānāt sthānaṃ daśaguṇaṃ syāt}\Mk{mG02.5}{41}{41}{0}{0}One, ten, a hundred, a thousand, ten thousand, a hundred thousand, a million, ten million, a hundred million, a thousand million: from place to place it is ten times as much.}{एकं दश च शतं च सहस्रमयुतनियुते तथा प्रयुतम्\Dn{}\\ कोट्यर्बुदं च वृन्दं स्थानात् स्थानं दशगुणं स्यात्\DDn\,२\DDn{}}
\Row{\PrEn{G004}{4}The \emph{ca}, “and,” after “a hundred” counts as heavy because it stands at the end of a verse quarter. That is Piṅgala’s rule 1.10, \emph{gante}, “heavy at the end.”}{\PrSa{G004}{4}इति\Dn{} शतं चेत्यत्र चकारस्य पादान्तत्वाद् गुरुत्वं ‘गन्ते’ इति पिङ्गलस्मरणात्\Dn{}}
\Row{This verse, too, is not meant to give the names of particular numbers. It is meant to show that each place is worth 10 times the one before. So the point of the sentence is “from place to place it is ten times as much,” and this is to rule out taking it as a mere convention. The words “one, ten,” and so on show that it holds for all time, since it is grounded in ordinary usage and in the Veda.}{नेदमपि संख्याविशेषाणां संज्ञाप्रदर्शनपरं सूत्रम्\Dn{} किन्तु दशगुणोत्तरत्वप्रतिपादनपरम्\Dn{} अतः स्थानात् स्थानं दशगुणं स्याद् इति वाक्यार्थः तस्य पारिभाषिकतानिरसनार्थम्\Dn{} लोकवेदमूलत्वेन नित्यत्वमेकं दश चेत्यादिभिः पदैः प्रदर्श्यते\DDn\,२\DDn{}}
\ifSan\else\par\needspace{248pt}\fi
\HeadC{pG03}{3. Square and cube}{Verse 3}{Square and cube}{आर्या ३}{वर्गघनौ}
\VerseQ{\Mk{mG03.1}{42}{42}{0}{0}Once you know how number works, the four operations, addition and the rest, are plain to you, because the reasoning behind them is perfectly clear.}{ज्ञातसङ्ख्यास्वरूपस्य यतः सङ्कलितादिकम्\Dn{}\\ स्फुरेद् विस्पष्टयुक्तित्वात् परिकर्मचतुष्टयम्\DDn{}}
\VerseQ{So the next three verses here give only the square and the rest: half a verse each for the square and the cube, and a whole āryā for each root:}{वर्गाद्येव ततोऽत्रोक्तं पद्यैस्त्रिभिरतःपरम्\Dn{}\\ वर्गोऽर्धेन घनश्चापि प्रत्येकं मूलमार्यया\DDn{}}
\VerseA{\Lat{vargaḥ samacaturaśraḥ phalaṃ ca sadṛśadvayasya saṃvargaḥ}A square is a figure with four equal sides, and so is its area. It is the product of two equal quantities.}{वर्गः समचतुरश्रः फलं च सदृशद्वयस्य संवर्गः\Dn{}}
\Row{\Mk{mG03.4}{43}{44}{0}{0}By “square” you are to understand a figure with four equal sides. That is because you find the area of the figure by squaring. Here is how to show it. Make a square board or a square piece of clay. Take whatever unit the figure is measured in, whether a fingerbreadth, a cubit, a yojana, a minute, or the like. Cut the square into strips one unit wide, then cut each strip into pieces one unit long. The number of pieces is the area of the figure.}{इति\Dn{} वर्ग इत्युक्ते समचतुरश्रं क्षेत्रं बोद्धव्यम्\Dn{} यतस्तत्क्षेत्रफलं वर्गीकरणेन सम्पाद्यते\Dn{} तद्यथा— तत्प्रदर्शनाय समचतुरश्रं फलकं मृन्मयं वा निर्मायाङ्गुलहस्तयोजनकलादिषु येन मानेन तत्क्षेत्रं मीयते तेनैकविस्तारं विदार्य पुनः प्रत्येकमेकदीर्घं च छिन्नेषु यावन्तः खण्डाः स्युस्तावत्फलं तत् क्षेत्रम्\Dn{}}
\Row{So the units of area in it are squares too. But it is not only in a square that the units of area are square. They are square in every figure: circles, triangles, bow-shaped figures, and the rest. In those figures too, what we call the area is the number of square cells.}{एवं तद्गतफलान्यपि चतुरश्राणि\Dn{} न केवलं समचतुरश्रक्षेत्र एव फलानां समचतुरश्रत्वम्\Dn{} अपितु वृत्तत्र्यश्रचापाकारादिष्वखिलेष्वपि\Dn{} तेष्वपि समचतुरश्रकोष्ठसङ्ख्या हि फलाख्या\Dn{}}
\Row{How then do you find that area? That is why he says “the product of two equal quantities.” That means the product of the two out of the four equal sides that meet at one corner. What he is saying is that if the side of a square measures a certain number, taking that number that many times gives what is also called a square. The \emph{Traijayantī} says:}{कथं पुनस्तदानयनमित्यत आह~— सदृशद्वयस्य संवर्ग इति\Dn{} तुल्येषु चतुर्षु बाहुष्वेककोणस्पृष्टयोर्द्वयोः संवर्ग इति यावत्\Dn{} एतदुक्तं भवति~— यावद्बाहुकं समचतुरश्रं क्षेत्रं तावती सङ्ख्यापि तावत्कृत्वः कृता वर्गाख्या\Dn{} उक्तं च त्रैजयन्त्यां~—}
\VerseQ{There are two names for a number taken as many times as itself: \emph{varga} and \emph{tāvatkṛti}. Its root is called \emph{pada} or \emph{hetu}.}{“वर्गस्तावत्कृतिश्चेति तावत्कृत्वः कृते द्वयम्\Dn{}\\ तन्मूले च पदं हेतुः”}
\Row{The product of three equal quantities is a cube. So is the solid with twelve edges.}{इति\DDn{} २१/३\DDn{} सदृशत्रयसंवर्गो घनस्तथा द्वादशाश्रिः स्यात्\DDn\,३\DDn{}}
\Row{\PrEn{G005}{5}A cube has 12 edges, and so does a unit of volume. Even in the pyramid with six edges, the solid sphere, and the other figures he will describe later, the volume is still measured in units with 12 edges. He also shows how you find it with “the product of three equal quantities.” When the width, length, and thickness are equal, their product is a cube. You can show why with clay or the like here too.}{\PrSa{G005}{5}इति\Dn{} द्वादशाश्रिर्घनस्तथा घनफलं च द्वादशाश्रि\Dn{} वक्ष्यमाणेषु षडश्रिघनगोलादिष्वपि घनफलं द्वादशाश्र्येव\Dn{} तदानयनमपि सदृशत्रयसंवर्ग इति प्रदर्शितम्\Dn{} तुल्यानां विस्तृतिदीर्घपिण्डानां घातो घनः\Dn{} तद्युक्तिरपि मृदादिना प्रदर्श्या\DDn\,३\DDn{}}
\HeadC{pG04}{4. The square root}{Verse 4}{The square root}{आर्या ४}{वर्गमूलम्}
\Row{But isn’t that just multiplication? He has not given a separate operation called squaring here. This is how they give the operation of squaring:}{नन्वैतद्गुणनाख्यमेव परिकर्म न वर्गाख्यं परिकर्मान्तरमत्रोक्तम्\Dn{} एवं हि वर्गपरिकर्माहुः—}
\VerseQ{\Mk{mG04.3}{45}{45}{0}{0}The product of two equal quantities is called a square. Set down the square of the leading digit. Likewise, above each of the other digits, set down its product with twice the leading digit. Drop the leading digit, shift the number, and do the same again. \Src{\emph{Līlāvatī}}}{“समद्विघातः कृतिरुच्यतेऽथ स्थाप्योऽन्त्यवर्गो द्विगुणान्त्यनिघ्नाः\Dn{}\\ स्वस्वोपरिष्टाच्च तथापरेऽङ्कास्त्यक्त्वान्त्यमुत्सार्य पुनश्च राशिम्\DDn{}”}
\Row{True, he has not given a different operation. Multiplication itself gives the area of a square, so you do not need a different operation for that. But to find its root you really do need a different operation. If squaring is likewise recognized as a separate operation, it is only to serve as the reverse of that operation. To show this, Āryabhaṭa gives only the extraction of the root as a separate operation:}{इति\Dn{} सत्यं न परिकर्मान्तरमुक्तम्\Dn{} गुणनेनैव चतुरश्रफलस्य सिद्धत्वात् तदर्थं न परिकर्मान्तरमेष्टव्यम्\Dn{} तन्मूलज्ञाने पुनरेष्टव्यमेवावश्यं परिकर्मान्तरम्\Dn{} तेन वर्गीकरणस्यापि तद्वैपरीत्यायैव वर्गीकरणाख्यं परिकर्मान्तरमङ्गीकृतमिति द्योतयितुं मूलमेवाहार्यभटः परिकर्मान्तरं—}
\VerseA{\Lat{bhāgaṃ hared avargān nityaṃ dviguṇena vargamūlena\\\relax vargād varge śuddhe labdhaṃ sthānāntare mūlam}When the square has been subtracted from the square place, always divide the non-square place by twice the square root. The quotient is the root in the next place.}{भागं हरेदवर्गान्नित्यं द्विगुणेन वर्गमूलेन\Dn{}\\ वर्गाद् वर्गे शुद्धे लब्धं स्थानान्तरे मूलम्\DDn\,४\DDn{}}
\Row{Subtract as large a square as you can at the highest odd place, the “square place.” Take the root of the square you subtracted, a number from 1 to 9, double it, and divide at the even place, the “non-square place,” by that number. “Always” means every time. Subtract a square only at an odd place. Divide only at a non-square place. Whichever place you subtracted the square from, divide only at the even place below it, and use twice that square’s root as the divisor. The rule here is that the square of the quotient is to be subtracted only at the square place below that.}{इति\Dn{} वर्गाद् विषमस्थानादन्त्याद् यावतो वर्गः शोध्यः तावतो वर्गे शुद्धे तस्य शुद्धस्य वर्गस्य मूलमेकादिनवान्तेषु यावत्सङ्ख्यं तेन द्विगुणेनावर्गात् समस्थानाद् भागं हरेत्\Dn{} नित्यं सर्वदा\Dn{} विषमस्थानादेव वर्गः शोध्यः\Dn{} अवर्गादेव भागो हर्तव्यः\Dn{} यावतिथात् स्थानाद् वर्गः शुद्धः तदधोगतं यत् समस्थानं तत एव तन्मूलेन द्विगुणेन भागं हरेत्\Dn{} तदधोगतवर्गस्थानादेव तत्फलवर्गः शोध्य इतीह नियमः स्यात्\Dn{}}
\Row{\Mk{mG04.17}{0}{0}{1}{1}But if you cannot divide there, do not try to divide at the odd place below it. Go down instead to the even place below that. If you still cannot divide, again skip a place and divide only at the next even place. Subtract the square of the quotient only at the odd place immediately below the place where you divided. The rule here is that you do not skip a place when you subtract. So when you divide, here is what to watch for: take only as large a quotient as will let you subtract its square at the place immediately below.}{यदा पुनस्तत्र भागो हर्तुं न शक्यस्तदा नतु तदधोगताद् विषमस्थानाद्धर्तुं युक्तम्\Dn{} अपितु तस्याप्यधोगतात् समस्थानादेव\Dn{} यदा तत्रापि हर्तुं न शक्यस्तदापि तत एकान्तरितात् समस्थानादेव भागो हर्तव्यः\Dn{} तत्र यल्लब्धं तद्वर्गस्तदधोगतविषमस्थानादेव शोध्यः\Dn{} न पुनरेकान्तरितेभ्यः स्थानेभ्य इतीह नियमोऽस्ति\Dn{} तेन भागहरणे एतन्निरूप्यं~— यावति फले गृहीते तदधस्तनात् तत्फलवर्गशोधनं कर्तुं शक्यं तावदेव फलं ग्राह्यम्\Dn{}}
\Row{\PrEn{G006}{6}So once again, when you have subtracted the square of the quotient at a square place, what you get by dividing at the even place is “the root in the next place.” If you divide at the place immediately below the place where you subtracted the square, your quotient is the digit of the root immediately below the digit whose square you subtracted. Otherwise, for as many even places as you had to pass over without dividing, skip that many places after the earlier root when you set down this quotient. That is what it means. Repeat the same operation until you come to the end of the number whose root you are taking.}{एवं पुनरपि वर्गस्थानात् फलवर्गे शुद्धे समस्थानाद् भागहरणेन यल्लब्धं तत् स्थानान्तरे मूलम्\Dn{} तत्र वर्गशोधनस्थानान्निरन्तरस्थानहरणे शोधितवर्गमूलस्थानान्निरन्तरस्थानगतमूलं हृतफलम्\Dn{} इतरथा यावद्भ्यः समस्थानेभ्यो भागो हर्तुं न शक्यः पूर्वमूलात् तावत्स्थानान्तरितस्थानगतमूलं तत्फलमित्यर्थः\Dn{} \PrSa{G006}{6}एतदेव कर्म तद्वर्गराशिक्षयान्तमावर्तनीयम्\Dn{}}
\Row{Here is what that means. You now have two root digits in two places. Double the number they make and use it to divide at the non-square place immediately below the place where you subtracted the second square. Here too, you may be unable to divide because the dividend is smaller than the divisor or because you cannot subtract the quotient’s square at the square place below. As before, find a non-square place where you can divide and where you can subtract the square of the quotient at the square place immediately below it. Do both there. Then set down the quotient as part of the root, leaving as many places between it and the part of the root already set down as you passed over without dividing or subtracting the square of the quotient. Keep doing this right down to subtracting the square at the first odd place.}{एतदुक्तं भवति\Dn{} एवं यत् स्थानद्वयगतं मूलद्वयं लब्धं तेनापि द्विगुणेन द्वितीयवर्गशोधनस्थानाद् यदधोऽनन्तरमवर्गस्थानं ततो भागं हरेत्\Dn{} तत्रापि यदा हार्यस्य हारकादल्पत्वाद्वा तत्फलवर्गस्य तदधोगतवर्गस्थानाच्छोधयितुमशक्यत्वाद्वा भागो न हर्तव्यः, तदा प्राग्वद् यस्मादवर्गाद्धरणं तन्निरन्तराधोवर्गस्थानात् तत्फलवर्गशोधनं च कर्तुं युक्तं तत्र तद् द्वयं कृत्वा पूर्वस्थापितमूलात् तावत्स्थानान्तरिते तत्फलमपि मूलत्वेन स्थापयेद् यावत्सु हरणं न कृतं तत्फलवर्गशोधनं वा\Dn{} एवं यावदाद्यविषमस्थानाद् वर्गः शोध्यते तावदेवमेव कार्यम्\Dn{}}
\Row{If there is no remainder, the root comes out with nothing left over. If there is a remainder, the root comes with something left over. If there is already no remainder when you subtract the square at a square place short of the first, count the zero places below it in the square, halve their number, and put that many zeros to the right of the root. This and the rest are easy enough to see. That is the idea.}{तत्र यदि निःशेषता स्यात् तदा निरवयवमूलम्\Dn{} शेषे सति सावयवम्\Dn{} यदा पुनरादितः प्रभृति कतिपयथादेव वर्गस्थानाद् वर्गे शुद्धे निःशेषता स्यात् तदा तदधो यावन्ति शून्यस्थानानि वर्गराशेः सन्ति तान्यर्धीकृत्य मूलराशेर्दक्षिणतः स्थाप्यानीत्यादिकं सुगममेवेति भावः\Dn{}}
\HeadD{How letters mark number places}
\Row{It is hinted at in the verse that sets the conventions too:}{सूचितं ह्येतत् परिभाषासूत्रेऽपि~—}
\VerseQ{\Mk{mG04.35}{46}{47}{0}{0}The grouped letters, beginning with \emph{ka}, go in the square places, and the ungrouped letters go in the non-square places. \emph{Ya} is \emph{ṅa} and \emph{ma} together: 30 is 5 plus 25. Use the nine vowels in the two sets of nine places, square and non-square, or at the last of the nine square places. \Src{\emph{Āryabhaṭīya} 1.2}}{“वर्गाक्षराणि वर्गेऽवर्गेऽवर्गाक्षराणि काद् ङ्मौ यः\Dn{}\\ खद्विनवके स्वरा नव वर्गेऽवर्गे नवान्त्यवर्गे वा\DDn{}”}
\Row{\Mk{mG04.36}{48}{48}{0}{0}He lays down a convention here so that he can state the numbers needed to calculate the planets, the numbers of revolutions and so on, in very little text. The grouped letters from \emph{ka} through \emph{ma} express numbers in the “square places,” the odd places. The others, from \emph{ya} onward, express numbers in the “non-square places.” \emph{Kād}, “beginning with \emph{ka},” means that the grouped letters start with \emph{ka} itself. By making \emph{ka} the very first letter to stand for the numbers 1, 2, and so on, he rules out the familiar kaṭapayādi values for the letters. So \emph{na} and \emph{ña} cannot stand for 0 either. Numbers up through 25, then, are expressed by the grouped letters alone.}{इत्यत्र\Dn{} ग्रहगणितसाधनभगणादिसङ्ख्यामल्पेन ग्रन्थेन प्रतिपादयितुं परिभाषात्र क्रियते\Dn{} वर्गाक्षराणि कादीनि मान्तानि वर्गे विषमस्थाने ततोऽन्यानि यादीन्यवर्गे अवर्गस्थाने च गतां सङ्ख्यां प्रतिपादयन्ति\Dn{} काद् वर्गाक्षराणि कात् प्रभृत्येव\Dn{} ककारात् प्रभृत्येव एकद्यादिसङ्ख्यां प्रत्याययन्तीत्यनेन प्रसिद्धं कटपयादित्वं वर्णानां व्युदस्यते\Dn{} तेन नञयोः शून्यत्वमपि न स्यात्\Dn{} एवं पञ्चविंशत्यन्ता सङ्ख्या वर्गाक्षरैरेव प्रतिपाद्या\Dn{}}
\Row{\Mk{mG04.43}{49}{50}{0}{0}Besides, in a conjunct the value of every consonant counts, not just that of the one immediately before the vowel. So even some numbers above 25 can be expressed with grouped letters alone, using combinations like the one for 4,320,000. So it is only 30 and the numbers from there on that are expressed by \emph{ya} and the other letters in the non-square places. That is why he says “\emph{Ya} is \emph{ṅa} and \emph{ma} together.”}{अपिच संयोगाक्षरेषु व्यञ्जनानां सर्वेषां संख्या ग्राह्या न पुनः स्वरात् पूर्वस्यैव\Dn{} तेन पञ्चविंशतेरूर्ध्वमपि काश्चित् सङ्ख्या वर्गाक्षरैरेव प्रतिपादयितुं शक्याः, ख्युघृ इत्यादिभिः\Dn{} तेनावर्गस्थानगतैर्यादिभिस्त्रिंशदादय एव संख्याः प्रत्याय्यन्त इत्याह~— ङ्मौ य इति\Dn{}}
\Row{\PrEn{G007}{7}\Mk{mG04.46}{51}{51}{0}{0}Besides, it is not the order of the letters that fixes their places here. What does, then? He says “in the two sets of nine places.” In those two sets, the nine square places and the nine non-square places, there are sounds that fix the places of the consonants that go with them. Which sounds? “The nine vowels.” There are nine because short and long vowels are not counted as different, and the extra-long vowels are not used. In a conjunct, though, a single vowel goes with all the consonants in it and fixes their place.}{किञ्चात्र स्थाननियमोऽपि न वर्णक्रमवशात्\Dn{} कथं तर्हीत्याह~— खद्विनवके स्थानद्विनवके वर्गस्थाननवकेऽवर्गस्थाननवके च स्वाङ्गभूतव्यञ्जनानि नियमयन्ति\Dn{} के\Dn{} स्वरा नव\Dn{} \PrSa{G007}{7}स्वराणां नवत्वं ह्रस्वदीर्घयोरभेदेन प्लुतानां चाप्रयोगात्\Dn{} संयोगे तु स्वाङ्गिभूतस्वर एक एव संयुक्तानां स्थानं नियमयति\Dn{}}
\Row{\Mk{mG04.52}{52}{52}{0}{0}The values 30 and so on for \emph{ya} and the other letters are reckoned only in terms of the square place. Otherwise \emph{ya} and the others would be in the square place itself too. So only the value of \emph{ha} carries into a square place, since in terms of the non-square place it stands for 10. By the same reasoning \emph{na} and \emph{ña} would be associated with the non-square place. And the letters starting with \emph{ṭa} would be associated with both places.}{यादीनां त्रिंशदादिसङ्ख्यत्वं वर्गस्थानापेक्षयैव\Dn{} इतरथा वर्गस्थान एव यादयोऽपि स्युरिति\Dn{} तेन हकारसङ्ख्यैव वर्गस्थानं प्रविशति, अवर्गस्थानापेक्षया दशसङ्ख्यत्वात्\Dn{} एवं नञयोरवर्गस्थानसम्बन्धश्च स्यात्\Dn{} टादीनां स्थानद्वयसम्बन्धश्च\Dn{}}
\Row{\Mk{mG04.57}{53}{53}{0}{0}But on this system you cannot express a number that reaches beyond the 18th place. If instead the order of the letters fixed the places, you could express a number of any length you needed. Doesn’t such a restriction make this convention rather clumsy? That is why he says “or at the last of the nine square places.” You can express such a number by making some distinction or other in the vowels at the last of the nine square places. In this science, though, reckoning does not go beyond the last of those places, called parārdha. And it is only up to there that numbers are familiar in ordinary usage and in the Veda. So 18 places for numbers are recognized here.}{नन्वेवमष्टादशादूर्ध्वस्थानगता सङ्ख्या प्रतिपादयितुं न शक्या\Dn{} क्रमस्य तत्स्थाननियामकत्वे पुनर्यावदपेक्षं वक्तुं शक्या, इत्यस्याः परिभाषाया विषयसङ्कोचनान्न चातुर्यमित्यत आह~— नवान्त्यवर्गे वेति\Dn{} नवानां वर्गस्थानानामन्त्ये वर्गे वा स्वराणां यं कञ्चिद् विशेषं विधाय प्रतिपादयितुं शक्या\Dn{} शास्त्रव्यवहारस्तु परार्धादूर्ध्वं न प्रसरति\Dn{} लोकवेदयोरपि परार्धावधय एव सङ्ख्याः प्रसिद्धाः\Dn{} एवमत्राष्टादश सङ्ख्यास्थानानि परिगृहीतानि\Dn{}}
\Row{“One, ten,” and so on explain only part of this. Calling odd and even places “square places” and “non-square places” depends on the operations of squaring and taking square roots, so those operations are hinted at here too. The rule that says “divide the non-square place” and so on is simply an explanation of that.}{अतस्तदंश एवैकं दश चेत्यादिना विव्रियते\Dn{} ओजयुग्मयोः स्थानयोर्वर्गावर्गसंज्ञाया वर्गतन्मूलपरिकर्मापेक्षत्वात् तदप्यत्र सूच्यते\Dn{} ततस्तद्विवरणमेव भागं हरेदित्यादि च\Dn{}}
\HeadD{Why the place rules work}
\Row{But how does just showing that the odd and even places are called “square” and “non-square” when you take a square root hint at how the operation is done? Here is the answer. Showing this makes the listeners want to know the reason. When a quick-witted listener thinks it over, the whole reasoning behind the operation may come to light. That is the idea.}{कथं पुनर्वर्गमूलकर्मण्योजयुग्मयोः स्थानयोर्वर्गावर्गसंज्ञाप्रसिद्धिमात्रं दर्शयता तत्परिकर्म सूचितम्\Dn{} उच्यते\Dn{} तत्प्रदर्शने श्रोतॄणां तद्धेतुजिज्ञासा स्यात्\Dn{} ततश्चिन्तयतः प्रतिभाजुषस्तत्परिकर्मयुक्तिः कृत्स्नापि स्फुरेदिति भावः\Dn{}}
\Row{For it is easy to see that the square of a digit on its own in one place is to be set down at a single place. Multiply 1 by its equal, 1, and you still get 1. Likewise, multiply each of the numbers from 2 onward by an equal multiplier, and you get 4 and so on through 81, in order. Now 16 and the rest take up two places, but they are 16 and so on in units of the first place. So all nine squares up through 81 are to be entered at that one place. In just the same way, the squares of 10 through 90 are all to be entered in order at the third place, the hundreds place.}{तथाहि~— एकस्थानगतानाम् अङ्कानां वर्ग एकस्थान एव स्थाप्य इत्येतत् सुगमम्\Dn{} एकस्यैकेन स्वतुल्येन गुणने ह्येकमेव स्यात्\Dn{} एवं द्व्यादीनामपि स्वतुल्येन गुणकारेण गुणने चतुरादय एकाशीत्यन्ता अङ्काः क्रमेण स्युः\Dn{} तत्र षोडशादीनां स्थानद्वयगतत्वेऽपि प्रथमस्थानापेक्षयैव षोडशत्वादिसङ्ख्यावगम्यत इत्येकस्थान एवैकाशीत्यन्ता नव वर्गाङ्काः स्थाप्याः\Dn{} एवमेव दशादिनवत्यन्तानां वर्गा अपि तृतीये शतस्थाने क्रमेणैव स्थाप्याः स्युः\Dn{}}
\Row{\PrEn{G008}{8}But shouldn’t the squares of 10, 20, and so on be entered at their own place, the second, just as with 1, 2, and so on? True. If you were multiplying 10 and the rest by 1 or one of the other single digits, you would enter the results at their own place. But in squaring, every number is multiplied by itself. So the first place of the multiplicand and that of the multiplier are both zero. That makes the first two places of the product zero, and the square of a digit in the second place starts two places up from the first place. So it goes further up too. As the numbers to be squared move up one place at a time, each successive square starts two places higher than the square of the digit in the place immediately before. So the squares of digits in the first, second, and further places go in the first, second, and further odd places, respectively. Thus a digit standing alone in any one place, from the first onward, has its square entered only at an odd place.}{नन्वेकद्व्यादीनामिव पङ्क्तिविंशत्यादीनां वर्गोऽपि स्वस्थाने द्वितीय एव स्थापयितुं युक्तः\Dn{} सत्यम्\Dn{} पङ्क्त्यादयोऽपि यद्येकादिभिरेव गुण्येरन् तर्हि स्वस्थान एव स्थाप्याः स्युः\Dn{} वर्गे पुनः स्वसङ्ख्ययैव सर्वे राशयो गुण्यन्ते\Dn{} तेन गुण्यस्य गुणकारस्य चैकस्थानस्य शून्यत्वेन गुणितस्यादितः स्थानद्वयस्य शून्यत्वापत्तेः प्रथमाङ्कस्थानाद् द्वितीयस्थानगताङ्कवर्गस्य स्थानद्वयोत्कर्षः स्यात्\Dn{} एवमुपरिष्टादपि वर्गीकार्याणां राशीनाम् एकैकस्थानोत्कर्षे उत्तरोत्तरवर्गस्थानस्य पूर्वपूर्वस्थानगतवर्गापेक्षया निरन्तरोपरिस्थानामङ्कवर्गाणां स्थानद्वयोत्कर्षः स्यात्\Dn{} \PrSa{G008}{8}एवं प्रथमद्वितीयादिस्थानगताङ्कानां वर्गाः प्रथमद्वितीयादिविषमस्थानगताः स्युः\Dn{} एवं प्रथमाद्येकैकस्थानगतानामङ्कानां वर्गा विषमस्थान एव स्थाप्याः स्युः\Dn{}}
\Row{\Mk{mG04.83}{54}{54}{2}{2}How then do you square a number with digits in several places? There too, whatever number the first digit’s place has, its square goes at the place with that same number in the sequence of square places. When you multiply every digit by every digit, the products of digits in matching places are entered only at the odd places corresponding to those places. The other products can go at even or odd places, as the case may be. Enter them at the place whose number is the sum of the place numbers of the multiplicand digit and the multiplier digit, less 1. For this is multiplication by the principle of the meeting of two door leaves.}{कथं पुनरनेकस्थानावस्थितानाम् अङ्कानां वर्ग इति चेत्, तत्राप्याद्याङ्कस्य स्थानं यावतिथं भवति तावतिथे वर्गस्थान एव तद्वर्गः स्थाप्यः\Dn{} तत्र पुनः सर्वेषामङ्कानां सर्वैर्हनने कर्तव्ये ये ये स्वस्थानाङ्कघातास्ते सर्वे स्वस्थानसंबन्धिविषमस्थानेष्वेव स्थाप्याः\Dn{} इतरे पुनर्यथायथं समेषु विषमेषु च स्युः\Dn{} ते च गुण्यगुणकाराङ्कयोः स्थानैक्यमेकोनं यावत् तावतिथे स्थाने स्थाप्याः स्युः\Dn{} यतः कवाटद्वयसन्धिन्यायेन गुण्यते\Dn{}}
\Row{In a number with several places, the two digits in each matching place are equal. That is because the multiplicand and the multiplier are the same. That is why their product is called a square. The products of the other pairs are just called products. Set down the square of either the leading digit or the first-place digit, but do not set down the square of the digit next to it until you have entered all the products involving the digit you started with.}{तत्र बहुस्थानगताङ्कानां स्वस्वस्थानयोरङ्कयोस्तुल्यत्वमेव स्यात्\Dn{} गुण्यगुणकयोः साम्यात्\Dn{} तेन तयोर्घातो वर्ग इत्युच्यते\Dn{} इतरेषां पुनर्घात एव\Dn{} तत्रान्त्यस्थानगतस्याद्यस्थानगतस्य वा वर्गे क्वचित् स्थापिते तत्संबन्धिषु घातेषु सर्वेषु स्थापितेष्वेव तत्समीपगस्य वर्गः स्थाप्यते\Dn{}}
\Row{How? Take the leading place to start with. Once you have entered the square of the leading digit, enter the products of twice that digit with each of the others. That gives both the products of the digits it multiplies and the products of the digits that multiply it. The leading digit is the multiplicand only when it is the leading place that is being multiplied. When the next digit down and the rest are the multiplicands, the leading digit can only be the multiplier. So when you multiply the leading digit by the next digit down and the others, you get certain values at certain places. You get exactly the same values at exactly the same places if you take those other digits as the multiplicands and multiply them by the leading digit.}{कथमन्त्यस्थानादिके तावद्वर्गेऽन्त्यस्थानाङ्कवर्गस्थापनानन्तरमन्त्याङ्केन द्विगुणेन हता इतरेऽङ्काः स्थाप्याः\Dn{} तथाच तद्गुण्यानां तद्गुणकानां च घाताः स्थापिताः स्युः\Dn{} तस्य गुण्यत्वं पुनरन्त्यस्थानगुणन एव\Dn{} उपान्त्यादीनां गुण्यत्वे पुनरन्त्यस्य गुणकारत्वमेव\Dn{} एवमन्त्याङ्कस्य गुणने उपान्त्यादिभिर्गुणितोऽन्त्यो येषु स्थानेषु यावानेवमुपान्त्यादीनां गुण्यत्वेऽप्यन्त्याङ्केन गुणकेन गुणितस्तेषु स्थानेषु तावानेव\Dn{}}
\Row{For example, the product of the leading digit and the next digit down goes one place below the place where the leading digits are multiplied together. That is the same either way. When the leading digit is the multiplicand, the next digit down in the multiplier is immediately below the leading multiplier digit, so its product with the leading digit goes immediately below the square of the leading digit. Likewise, when the next digit down is the multiplicand, the place for the product is immediately below the place where the leading digits are multiplied. That is because only the multiplicand has moved down one place; the multiplier’s place has not moved down. So to include all the products from both ways of doing it, multiply every other digit by twice the leading digit.}{तद्यथा~— अन्त्ययोः स्थानयोर्घातस्य स्थानं यावतिथं तत एकापकृष्टमन्त्योपान्त्ययोर्घातस्येत्येतदुभयत्रापि समानम्\Dn{} अन्त्यस्य गुण्यत्वेऽन्त्याद् गुणकारादुपान्त्यस्य गुणकारस्य निरन्तराधोगतत्वात् तद्धतोऽन्त्योऽङ्कोऽन्त्यवर्गान्निरन्तराधस्थान एव स्यात्\Dn{} एवमुपान्त्यस्य गुण्यत्वेऽप्यन्त्यस्यान्त्यगुणनान्निरन्तराधोगतमेव घातस्थानम्\Dn{} गुण्यस्थानस्यैवैकापकृष्टत्वाद् गुणकारस्थानस्यापकर्षाभावाच्च\Dn{} एवमुभयथापि ये घाता उभयेऽपि ते यथा परिगृहीताः स्युरिति द्विगुणेनान्त्येनेतरे सर्वे गुण्यन्ते\Dn{}}
\HeadD{Squaring by parts}
\Row{Once you have multiplied like that, all that remains is the square of the part of the number that starts with the next digit down. This follows from the principle of multiplication by parts. Here is how multiplication by parts is taught:}{एवं गुणिते सति पुनरुपान्त्यान्तं यः खण्डो वर्गस्य राशेस्तद्वर्ग एव पुनरवशिष्यत इत्येतत्खण्डगुणनन्यायेन सिद्धम्\Dn{} एवं हि खण्डगुणनमुक्तम्~—}
\VerseQ{\PrEn{G009}{9}Set down the multiplicand in a column as many times as there are parts of the multiplier. Multiply by those parts and add the products. Or if a number divides the multiplier without remainder, multiply the multiplicand by that number and by the quotient to get the result.}{\PrSa{G009}{9}“गुण्यस्त्वधोऽधो गुणखण्डतुल्यस्तैः खण्डकैः संगुणितो युतो वा\Dn{}\\ भक्तो गुणः शुध्यति येन तेन लब्ध्या च गुण्यो गुणितः फलं वा\DDn{}}
\VerseQ{\Mk{mG04.106}{55}{55}{0}{0}Those are the two ways of splitting the multiplier by value. Or multiply separately by place and add the products. \Src{\emph{Līlāvatī}}}{द्विधा भवेद् रूपविभाग एवं स्थानैः पृथग्वा गुणितः समेतः\Dn{}”}
\Row{To see how this works, use multiplication by parts obtained by splitting at the places. The leading digit with its place value is the large part. The rest is the smaller part. Multiply the whole multiplicand by the large part, the leading digit. And multiply it by the other part, the number made up of the remaining digits.}{इति\Dn{} तत्र स्थानविभागखण्डगुणनमाश्रित्यैतन्निरूपणीयम्\Dn{} तत्रान्त्यस्थानगत एको महान् खण्डः\Dn{} इतरोऽल्पः खण्डः\Dn{} तत्रान्त्याङ्केन महता खण्डेन गुण्यो राशिः कृत्स्न एव गुणनीयः\Dn{} इतराङ्कराशिनेतरखण्डेन च\Dn{}}
\Row{If you split the multiplicand in the same way, its leading digit must be multiplied both by its equal, the larger part, and by the other part, which starts at the next digit down. Do the same with the part of the multiplicand starting at the next digit down. That gives four products. Their sum is the square of the whole number.}{तत्र गुण्यस्यापि तथा खण्डने कृते गुण्यान्त्याङ्कः स्वतुल्येन महता खण्डेनोपान्त्यान्तेनेतरखण्डेन च गुणनीयः\Dn{} गुण्यस्योपान्त्यान्तखण्डोऽपि तथा\Dn{} तथा सति गुणिताश्चत्वारः खण्डाः स्युः\Dn{} तेषामैक्यं च कृत्स्नस्य राशेर्वर्गः\Dn{}}
\Row{One of the products is the square of the leading digit. A second is the other part multiplied by the leading digit. That takes care of multiplying the whole multiplicand by the large part. When you multiply by the other part, one product is the leading digit multiplied by that other part. The other product is the square of that other part. This last product is all that remains, since the other three have already been taken into account.}{तत्रैकः खण्डोऽन्त्यस्थानाङ्कस्य वर्गः\Dn{} द्वितीयोऽन्त्याङ्कगुणित इतरः खण्डः\Dn{} एवं महता खण्डेन कृत्स्नोऽपि गुण्यो गुणितः स्यात्\Dn{} इतरखण्डेन गुण्यगुणने पुनरितरखण्डेन गुणितोऽन्त्याङ्क एकः\Dn{} इतरखण्डवर्गोऽन्यः\Dn{} स एवात्रावशिष्यते, अन्येषां त्रयाणां परिगृहीतत्वात्\Dn{}}
\Row{The first was taken into account when you entered the square of the leading digit. The other part times the leading digit and the leading part times the other digits were both taken into account when you multiplied the other digits by twice the leading part. So this is also how squaring by parts is taught:}{तत्र प्रथमखण्डोऽन्त्यवर्गस्थापनेन परिगृहीतः\Dn{} अन्त्याङ्केन गुणित इतरः खण्डः इतराङ्कैर्गुणितोऽन्त्याङ्कखण्डश्च द्विगुणेनान्त्याङ्कखण्डेनेतरेषामङ्कानां गुणने परिगृहीतौ\Dn{} एवं खण्डवर्गोऽप्युक्तः~—}
\VerseQ{\Mk{mG04.126}{0}{0}{3}{3}Or else the square is twice the product of the two parts plus the sum of their squares. \Src{\emph{Līlāvatī}}}{“खण्डद्वयस्याभिहतिर्द्विनिघ्नी तत्खण्डवर्गैक्ययुता कृतिर्वा\Dn{}”}
\Row{Use that same principle of squaring by parts for the part that starts with the next digit down. In that part too, the leading digit is one part. The remaining digits make up the other. So when you have entered the square of the first-place digit, you have squared the whole number.}{इति\Dn{} उपान्त्यान्तस्य खण्डस्यापि खण्डवर्गन्यायमाश्रित्यैव वर्गः क्रियते\Dn{} तेष्वप्यन्त्योऽङ्क एकः खण्डः\Dn{} इतरेऽन्यः\Dn{} एवमाद्यस्थानाङ्कवर्गस्थापने कृत्स्नस्य राशेर्वर्गः कृतः स्यात्\Dn{}}
\VerseQ{Or else, to obtain a square or a cube, repeat this procedure starting from the first-place digit. \Src{\emph{Līlāvatī}}}{“एवं मुहुर्वर्गघनप्रसिद्ध्यै आद्याङ्कतो वा विधिरेष कार्यः\Dn{}”}
\HeadD{Working backward to square}
\Row{You can start with the first-place digit in making either a square or a cube. To square from the first-place digit onward, do the reverse of “divide the non-square place” and the rest. He will also give the rule for working backward:}{इति\Dn{} आद्याङ्कमारभ्यापि वर्गघनौ कार्यौ\Dn{} तत्राद्याङ्कात् प्रभृति वर्गीकरणे ‘भागं हरेदवर्गादि’त्यादेर्वैपरीत्येन सिद्धम्\Dn{} विपरीतकर्मापि वक्ष्यति~—}
\VerseQ{When you work backward, multipliers become divisors and divisors multipliers, what is added is subtracted, and what is subtracted is added. \Src{\emph{Āryabhaṭīya} 2.28}}{“गुणकारा भागहरा भागहरा ये भवन्ति गुणकाराः\Dn{}\\ यः क्षेपः सोऽपचयोऽपचयः क्षेपश्च विपरीते\DDn{}”}
\Row{\PrEn{G010}{10}“When you work backward” means doing the calculation in reverse. The multipliers in the forward multiplication become divisors when you go backward. The divisors on the way forward become multipliers on the way backward. What is put in is \emph{kṣepa}, “what is added.” What is added on the way forward is subtracted on the way back. What is taken away is \emph{apacaya}, “what is subtracted.” What is subtracted on the way forward is added on the way back.}{\PrSa{G010}{10}इति\Dn{} विपरीते परावृत्य गणिते\Dn{} आनुलोम्येन गुणने ये गुणकारास्ते प्रातिलोम्ये भागहाराः स्युः\Dn{} आनुलोम्ये ये भागहारास्ते प्रातिलोम्ये गुणकाराः\Dn{} क्षिप्यत इति क्षेपः\Dn{} आनुलोम्ये यः क्षेपः स इतरत्रापचयः\Dn{} अपचीयत इत्यपचयः\Dn{} आनुलोम्ये योऽपचयः सोऽन्यत्र क्षेप इति\Dn{}}
\Row{So here too, in taking the square root, the very last thing you do is enter the root of the square you subtracted at the first place. So to square, first set the first-place digit apart and square it. In taking the root, the step before that is to divide at the second place by twice the root already obtained. The quotient is the value of the first-place digit. So multiply the first-place digit by twice the number made up of the digits from the second place onward, and enter the result at the second place, the “non-square place.” Before that, you subtracted the square of the second-place digit at the third place. So enter the square of that digit at the third place, the second “square place.” Keep going upward like that until you run out of places.}{तथात्रापि मूलीकरणे प्रथमस्थानस्य वर्गे शोधिते तन्मूलस्थापनं चरमं कर्म\Dn{} ततः प्रथमस्थानाङ्कं पृथग् विन्यस्य तद्वर्गीकरणं प्रथमं कार्यम्\Dn{} मूले पुनस्ततः प्राक्तनं कर्म पूर्वलब्धमूलेन द्विगुणेन द्वितीयस्थानाद्धरणं तत्फलं च प्रथमस्थानाङ्कसङ्ख्यम्\Dn{} तेन प्रथमस्थानाङ्को द्वितीयाद्यङ्कराशिना द्विगुणेन हतो द्वितीयेऽवर्गाख्ये स्थाने स्थाप्यः\Dn{} ततः प्राक् द्वितीयस्थानाङ्कवर्गशोधनं तृतीयस्थानात् कृतमिति द्वितीयस्थानवर्गस्तृतीये स्थाने द्वितीयवर्गाख्ये स्थाप्यः\Dn{} एवमुपरिष्टादप्या स्थानपरिसमाप्तेः\Dn{}}
\Row{Multiplication too can be done forward or backward. If you put the product on the same line as the multiplicand, you have to start with the leading digit of the multiplicand. If you want to start with the first-place digit, put the product on a separate line, not on the line of the multiplicand. If you put it on that same line, the product gets mixed in with the digits above it, at the tens place and so on, so you can no longer tell what those digits were. Then you cannot multiply those very digits by the multiplier. If you just multiply whatever digits you see at each place, you will go on multiplying digits that have already been multiplied, and the result will be too large. But if you start at the leading digit, the product does not spill down, and the digits not yet multiplied are below it, still unchanged. So it is those very digits that you can multiply by the multiplier.}{गुणनमप्यानुलोम्येन प्रातिलोम्येन वा कार्यम्\Dn{} यदि गुण्यपङ्क्तावेव गुणनफलमपि स्थाप्यते तर्हि गुण्यस्यान्त्याङ्कात् प्रभृत्येव गुणनं कार्यम्\Dn{} यदि कश्चिद् गुण्याद्याङ्कात् प्रभृति गुणनमिच्छति तर्हि तेन बहिरेव गुणितं फलं स्थाप्यं न गुण्यपङ्क्तौ\Dn{} तस्यामेव स्थाप्यमाने तदूर्ध्वगतदशस्थानाद्यङ्कानां गुणितफलसंवलनेन ते न पृथग् ज्ञातुं शक्याः\Dn{} ततस्तेषामेव गुणकारेण गुणनं कर्तुं न शक्यम्\Dn{} तत्र तत्र दृष्टानामङ्कानां गुणने पुनर्गुणितानामपि मुहुर्मुहुर्गुणनात् फलाधिक्यं स्यात्\Dn{} अन्त्यात् प्रभृति गुणने तु गुणनफलस्याधोगमनाभावादगुणितानां च तदध एव स्थितत्वात् तेषामविकारात् त एव गुणकारेण गुणयितुं शक्या इति\Dn{}}
\HeadD{From counting to multiplication}
\Row{“\emph{Ya} is \emph{ṅa} and \emph{ma} together” is also to be read as a hint at addition. How? What he has said here, to begin with, is that adding two 5s makes 10. So adding 6 and 4 makes 10 too. For if one addend is 1 greater and the other is 1 smaller, their sum stays the same. You can see that the same goes for 7 and 3, and so on.}{ङ्मौ य इत्यनेन सङ्कलितमपि सूचितमिति व्याख्येयम्\Dn{} कथम्\Dn{} इदं तावदिहोक्तं पञ्चकयोर्योगे दशसंख्यत्वं स्यादिति\Dn{} तेन षट्कचतुष्कयोर्योगेऽपि दश सम्पद्यन्ते\Dn{} योगिनोरेकस्यैकाधिकत्व इतरस्य व्येकत्वे च योगसाम्यात्\Dn{} एवं सप्तकत्रिकाद्ययोरपीत्याद्यवगन्तुं शक्यम्\Dn{}}
\Row{\PrEn{G011}{11}Knowing how numbers work is enough to do addition, just as it is enough to count from 1 onward. For addition is itself a kind of counting. Take any larger and smaller numbers from 2 onward. Starting at the number immediately above the larger one, count off as many numbers as the smaller one. The number you reach is exactly their sum. For subtraction, count off as many numbers as the smaller one, beginning with the larger and going backward. The number just below the last one counted is the difference.}{संख्यास्वरूपमात्रेणैव यथैकादिगणनं सेत्स्यति तथा सङ्कलितमपि सेत्स्यति\Dn{} यतो गणनमेव हि सङ्कलनमपि\Dn{} द्वित्वादिसंख्याविशेषेषु यावत्संख्यो महान् यावांश्चाल्पः तत्र महत ऊर्ध्वं निरन्तरो यः संख्याविशेषः ततः प्रभृत्यल्पसंख्यापर्यन्तं गणिते यावती संख्या संपद्यते तावत्येव हि तयोर्योगसंख्येति\Dn{} \PrSa{G011}{11}महत उत्क्रमेणाल्पपर्यन्तं गणिते तदधोगणितः संख्याविशेषो व्यपकलितस्यापि स्यात्\Dn{}}
\Row{Multiplication too can be done by addition alone. In multiplication you only need to know the products of digits up through 9. No digit is ever greater than 9. Those products can all be found by splitting the multiplier into units, using the rule that begins “Set down the multiplicand in a column as many times as there are parts of the multiplier.” When you split the multiplier into units, make as many parts as it has units. So if you set down the multiplicand as many times as the multiplier, the sum of those copies is the product. Thus both the products of different digits from 1 through 9 and the products of equal digits can be found by addition alone. Since the squares are precisely the products of two equal quantities, it is these same products that you enter when squaring or take away when extracting square roots. That makes six operations given so far.}{गुणनमपि सङ्कलनेनैव सेत्स्यति\Dn{} गुणनविधावपि नवान्तानामङ्कानामेव घातोऽवधारणीयः\Dn{} क्वचिदप्यङ्कानां नवाधिक्याभावात्\Dn{} ते च ‘गुण्यस्त्वधोऽधो गुणखण्डतुल्य’ इत्याद्युक्तरूपविभागगुणनेनैव सेत्स्यन्ति\Dn{} तत्र गुणकारस्य रूपविभागे यावद्रूपं विभागः कर्तव्यः\Dn{} तथा सति गुणतुल्येषु स्थानेषु गुण्ये स्थापिते तद्योग एव गुणितफलं स्यादिति सङ्कलनेनैवैकादीनां नवान्तानामङ्कानां परस्परघाताः समसंख्यघाताश्च सिध्येयुः\Dn{} तत्र सदृशद्वयसंवर्गा एव वर्गा इति वर्गमूलयोरपि त एव स्थाप्या हेया वा\Dn{} इतीदानीं परिकर्मषट्कमुक्तम्\Dn{}}
\HeadD{Squares in a right triangle}
\Row{Where, then, do you use squaring and taking square roots? You use them to find the third of the base, upright, and hypotenuse when two are known. He will say:}{क्व पुनर्वर्गमूलयोर्विनियोगः\Dn{} भुजाकोटिकर्णेषु त्रिषु द्वयोर्ज्ञातयोरितरज्ञाने तद्विनियोगः\Dn{} वक्ष्यति च~—}
\VerseQ{The square of the base plus the square of the upright is the square of the hypotenuse. \Src{\emph{Āryabhaṭīya} 2.17}}{“यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः\Dn{}”}
\Row{But isn’t it only squaring that is mentioned here, not taking a root? And how exactly does it state an operation for squaring? All he has said is that the sum of the squares of the base and the upright is the square of the hypotenuse. The rest follows from what that means. So it follows too that the hypotenuse is the square root of that sum. For he says that it is their sum that is the square of the hypotenuse. Both occurrences of \emph{ca}, “and,” are there to indicate addition.}{इति\Dn{} नन्वत्र वर्गकर्मैव श्रुतं न मूलम्\Dn{} कथमत्र वर्गकर्मोक्तम्\Dn{} भुजाकोट्योर्वर्गयोगः कर्णवर्ग इत्येतावदेवेहोक्तम्\Dn{} इतरदर्थसिद्धम्\Dn{} तेन तद्योगमूलं कर्ण इत्यपि सिद्धं स्यात्\Dn{} अत्र समुच्चितस्यैव हि कर्णवर्गत्वोक्तेः\Dn{} समुच्चयार्थौ हि चकारौ\Dn{}}
\Row{The \emph{Gargasaṃhitā} makes this clear:}{गर्गसंहितायां विस्पष्टमेतत्}
\VerseQ{The square of the hypotenuse is put together from the separate squares of the base and the upright.}{“पृथग्दोःकोटिवर्गाभ्यां कर्णवर्गोऽनुषज्यते\Dn{}”}
\Row{What this means is that when you fit together the two separate squares on the base and the upright to make a square, all four sides of that square are just as long as the hypotenuse.}{इति\Dn{} अयमर्थः~— पृथग्भूते दोःकोटिचतुरश्रक्षेत्रे ये तयोः संश्लेषेण सम्पादितं समचतुरश्रं तत्कर्णतुल्यचतुर्भुजमेवेति\Dn{}}
\Row{But the sum or difference of two squares is only sometimes a square number. If it isn’t a square number, how can the hypotenuse, or either the base or the upright, be its root? Here is the answer. Even then, the sum of the squares of that upright and base is exactly the area of a quadrilateral with equal diagonals and sides as long as that very hypotenuse. The difference of the squares is still an area too. But the root does not come out with nothing left over. For not all numbers from 1 onward are square numbers.}{नन्वेवं वर्गद्वययोगस्य वियोगस्य वा वर्गात्मकत्वस्य कादाचित्कत्वात् तस्य वर्गत्वाभावे कथं तन्मूलात्मकः कर्णो भुजाकोट्योरन्यतरो वा स्यात्\Dn{} अत्रोच्यते\Dn{} तत्रापि तत्कर्णबाहुकसमकर्णचतुर्भुजक्षेत्रफलमेव तथाविधकोटिबाहुवर्गयोगः क्षेत्रफलमेव वर्गवियोगश्च\Dn{} तन्मूलं तु न निरवयवम्\Dn{} यत एकत्वादिसंख्याविशेषाः सर्वे न वर्गराशयः\Dn{}}
\Row{\PrEn{G012}{12}\Mk{mG04.198}{0}{0}{4}{4}Now consider the differences between the squares of consecutive numbers. Counting from 0, the differences are just the terms of a series with first term 1 and common difference 2. For example, the difference between the squares of 0 and 1 is 1. The difference for 2 and 1 is 3. For 2 and 3 it is 5. The differences between successive squares go on through the successive odd numbers, 7, 9, 11, 13, and so on.}{एकादिषु निरन्तरराश्योर्वर्गान्तरमपि\Dn{} शून्यात् प्रभृत्येकादिद्विचयं श्रेढीफलमेव\Dn{} तथाहि~— शून्यस्यैकस्य च वर्गान्तरमेकम्\Dn{} द्व्येकयोर्वर्गान्तरं पुनस्त्रिसंख्यम्\Dn{} द्विकत्रिकयोः पञ्चसंख्यम्\Dn{} \PrSa{G012}{12}एवमुत्तरोत्तरं सप्तनवैकादशत्रयोदशादिविषमसंख्यं निरन्तरैकादिवर्गान्तरम्\Dn{}}
\Row{Square numbers, then, are few and far between. Their sums and differences are more numerous still. For example, the square of the hypotenuse when the two sides are each 1 is 2. With a base and an upright of 1 and 2, the difference of their squares is 3, and the sum of their squares, 1 and 4, is 5. You can go on from there.}{एवञ्च विरला एव वर्गराशयः\Dn{} तद्योगा वियोगा वा ततोऽपि भूयांसः स्युः\Dn{} यथैकभुजयोः कर्णवर्गो द्विकः, एकद्विकदोःकोटिवर्गान्तरं त्रिकम्, एकद्विकदोःकोटिवर्गयोरेकचतुष्कयोर्योगः पञ्च इति दिक्\Dn{}}
\HeadD{Finding a close square root}
\Row{So it is only the roots of square numbers that come out with nothing left over. Even when there is a fractional part, you cannot know exactly how much it is. So all you can find in that case is a root that comes close. For that Bhāskara says:}{तस्माद् ये वर्गराशयस्तन्मूलमेव निरवयवम्\Dn{} सावयवत्वेऽप्यवयवानां नेयत्ता ज्ञातुं शक्या\Dn{} तत आसन्नमूलमेव तत्र ज्ञातुं शक्यम्\Dn{} तदर्थमाह भास्करः~—}
\VerseQ{\Mk{mG04.211}{0}{0}{5}{5}Multiply the product of the denominator and numerator by any large square you choose, and take the square root. Divide that root by the denominator multiplied by the square root of the multiplier. The result will be close. \Src{\emph{Līlāvatī}}}{“वर्गेण महतेष्टेन हताच्छेदांशयोर्वधात्\Dn{}\\ पदं गुणपदक्षुण्णच्छिद्भक्तं निकटं भवेत्\DDn{}”}
\Row{\Mk{mG04.212}{56}{56}{0}{0}Here you take the root after multiplying by some large number or other. So to get the root you want, divide the root you got by that multiplier. The word “large” hints at this: if knowing the root down to a certain fractional part of a unit, say a cubit, is enough, multiply the surd by the square of the number of those parts in the unit. Then divide the root of the resulting surd by the root of the multiplier. The quotient is the root in whole units, and the remainder is the numerator. Its divisor, equal to the square root of the multiplier, is the denominator.}{इति\Dn{} अत्र महता येनकेनचिद् राशिना हतान्मूलमानीयते\Dn{} अतस्तद्गुणेन हृतमूलं तन्मूलं ज्ञेयम्\Dn{} तत्र हस्तादे रूपभेदस्य यावतिथांशज्ञानेनालंभावः स्यात् तावतो वर्गेण करणी हन्तव्येति महतेत्यनेन सूचितम्\Dn{} करणीमूलं च गुणमूलेन हार्यम्\Dn{} तत्र फलं रूपात्मकं मूलं शेषोंऽशः\Dn{} तद्धारो गुणवर्गमूलतुल्यच्छेदः स्यात्\Dn{}}
\Row{But this number that we are to take as the square root of the multiplier, shouldn’t we multiply the square by that very number? Why multiply the square by its square instead? Here is the answer. When numbers grow by factors of 2 and the like, their squares grow by the squares of those factors. They do not grow by factors of 2 and the like as the roots do. You can show why in a drawing.}{एतद् यद्गुणमूलं ज्ञेयं ननु तेनैव वर्गो हन्तव्यः कुतः पुनस्तद्वर्गेण हन्यते वर्गः\Dn{} उच्यते\Dn{} द्व्यादिगुणोत्तरराशीनां वर्गा द्व्यादिवर्गगुणोत्तरा एव स्युः\Dn{} नतु मूलवद् द्व्यादिगुणाः\Dn{} तद्युक्तिश्छेद्यके प्रदर्श्या\Dn{}}
\Row{A square 1 cubit on a side has an area of just 1 square cubit. A square with twice the side, 2 cubits, has an area of 4 square cubits. That establishes that a side twice as long gives an area 4 times as large. Likewise, for sides of 4, 8, 16 cubits, and so on, each area is 4 times the one before. When the sides grow by a factor of 3 at each step, the areas grow by a factor of 9 at each step.}{एकहस्तमितसमचतुरश्रे तावदेकमेव फलं तद्द्विगुणे हस्तद्वयसमचतुरश्रे तु फलं हस्तचतुष्कम्\Dn{} ततः पूर्वबाहोर्द्विगुणे बाहौ पूर्वफलाच्चतुर्गुणं फलमिति निर्णीयते\Dn{} एवं हस्तचतुष्काष्टकषोडशादिबाहूनां फलान्युत्तरोत्तरं चतुर्गुणानि\Dn{} एवं त्रिगुणोत्तरबाहूनां क्षेत्राणां फलानि नवगुणोत्तराणि स्युः\Dn{}}
\Row{You can also establish this by calculation. The question is how many times as large the square of a given number becomes if you multiply the number by a factor of your choice. The smaller number multiplied by itself is, of course, its square. Multiply that number by whatever factor you choose and you have the larger number, which you then multiply by its own equal. So the smaller square has been multiplied by the square of the factor.}{गणितकर्मणाप्येतत् सेत्स्यति\Dn{} अभीष्टराशेर्वर्गात् केनचिदिष्टेन गुणितस्य तस्य वर्गः कियद्गुणः स्यादिति ह्यत्र निरूपणीयम्\Dn{} तत्राल्पराशिः स्वगुणितः खलु तद्वर्गः\Dn{} स एव यावताभीष्टेन गुणितो महान् स च पुनः स्वतुल्येन हन्यते\Dn{} तदाल्पवर्गो गुणवर्गहतः स्यात्\Dn{}}
\Row{If you multiplied by the smaller number instead, the product would be just the chosen factor times the smaller square. It would not be the square of that factor times the smaller square. Nor would the product be the square of any whole number if the factor you chose was not a square number. Even then, if you took its root, you would just get the root you started with multiplied by the square root of the factor. This follows from the very rule for multiplication by parts: “Or if a number divides the multiplier without remainder, multiply the multiplicand by that number and by the quotient to get the result.” The reasoning is the same in both cases.}{अल्पराशिना चेद्धन्येत तर्हि तद्घातोऽल्पराशिवर्गादिष्टगुण एव स्यात्\Dn{} न पुनरिष्टवर्गगुणः\Dn{} स च न कस्यचिदपि राशेर्वर्गः स्यात्\Dn{} यद्यभीष्टो गुणो वर्गराशिर्न स्यात् तथापि तस्मिन् मूलीकृते पुनर्गुणमूलहतमेव न्यस्तमूलं स्यात्\Dn{} एतच्च ‘भक्तो गुणः शुध्यति येन तेन लब्ध्या च गुण्यो गुणितः फलं वे’त्युक्तखण्डगुणनेनैव सिद्धम्\Dn{} युक्तिसाम्यादेवोभयोः\Dn{}}
\HeadD{Squaring and multiplying by factors}
\Row{\PrEn{G013}{13}\Mk{mG04.239}{57}{57}{0}{0}How then does the same reasoning apply to both? Here is the reasoning behind multiplication by factors. Suppose you want to multiply a quantity by 12 or by some other number that is the product of two numbers. Multiply it first by one of the two whose product is the multiplier, then multiply that result by the other. It is easy to see that you have multiplied by their product. When you are multiplying by 12, the multiplier is the product of 3 and 4. Multiply the multiplicand by 3 and then by 4, and you get 4 times what you had after multiplying by 3. You first take the original multiplicand 3 times and then take that 4 times, so you have taken it 12 times. In the same way, to multiply by 18 or the like, multiply by 3 and 6 or by the corresponding pair of factors.}{कथं पुनर्युक्तिसाम्यमनयोः\Dn{} \PrSa{G013}{13}एवं हि खण्डगुणनयुक्तिः~— कस्मिंश्चिद् राशौ द्वादशादिभिर्ययोः कयोश्चिद्घातात्मकैर्हन्तव्ये ययोर्घातः स गुणकारस्ताभ्यामेकेन प्रथमं हत्वा हत एव पुनर्द्वितीयेन च हन्यते तदा तयोर्घातगुणितः स्यादित्येतत् सुगमम्\Dn{} यदा द्वादशभिर्हन्तव्यो राशिस्तदा तस्य द्वादशकस्य गुणकारराशेस्त्रिकचतुष्काभ्यासरूपत्वात् त्रिकहतो गुण्यराशिः पुनश्चतुष्केण च हतस्त्रिकगुणितादेव चतुर्गुणः स्यादिति पूर्वं त्रिरावृत्तः संश्चतुरावृत्तः क्रियत इति पूर्वगुण्यो द्वादशकृत्वः कृतः स्यात्\Dn{} एवमष्टादशादिभिर्हन्तव्येऽपि त्रिकषट्कादिहतो गुण्यराशिरष्टादशादिहतः स्यादिति\Dn{}}
\Row{It works the same way here. To multiply one square by another square, multiply by the latter’s root and then by that root again. You will have multiplied by the square. What you get is the square of the product of the root of the multiplicand and the root of the square that is the multiplier. That is, you get exactly the same result whether you square the two numbers and multiply or multiply them and square. For in both cases the multiplicand and the multipliers are the same. The only difference is the order of multiplication. And changing the order does not change the result.}{एवमत्रापि कस्यचिद् वर्गेऽन्येन केनचिद् वर्गराशिना हन्तव्ये तन्मूलेन द्विर्हतस्तद्वर्गहतः स्यात्\Dn{} तथा कृते सति तस्य गुण्यस्य यन्मूलं गुणकारवर्गस्य च यत् तयोर्घातस्य वर्गः स्यात्\Dn{} तद्यथा~— वर्गीकृतयोः संवर्गे संवर्गे वर्गीकृते च तुल्यमेव फलं स्यात्\Dn{} यत उभयत्रापि गुण्यगुणकाराणां तुल्यत्वमेव स्यात्\Dn{} गुणनक्रमभेद एव केवलम्\Dn{} क्रमभेदाच्च न फलभेदः\Dn{}}
\Row{How? When you multiply the two squares, first you multiply one of the numbers to be squared, the one in the first position, by itself. Then you multiply by the other, and then by it again, so you multiply by two factors equal to the other number. That is because you multiply by factors when you multiply by its square. So you multiply by a number equal to the starting number and by two equal to the other. Those are the three multipliers.}{कथम्\Dn{} वर्गीकृतयोः संवर्गे प्रथमं वर्गीकार्ययोरेकः प्रथमस्थेनैव हन्यते\Dn{} पुनरितरेण च पुनरपीतीतरतुल्याभ्यां द्वाभ्याम्\Dn{} तद्वर्गगुणने खण्डगुणनाश्रयात्\Dn{} एवं स्वतुल्येनेतरतुल्याभ्यां च द्वाभ्याम्\Dn{} एवमेतैस्त्रिभिर्गुणैर्हन्यते\Dn{}}
\Row{When you square the product, you use the very same multipliers. For taking the product means multiplying one number by the other. So when you have taken the product, the one has already been multiplied by the other. When you square that result, you again use the principle of multiplication by factors. The multiplier is equal to the product itself, so it too is a product. It is the product of the very two numbers whose product you are squaring. One of those two is equal to the starting number. So when you multiply by the two of them, you multiply again by a number equal to the starting number and by one equal to the other.}{संवर्गितयोर्वर्गेऽपि तैरेव हन्यते\Dn{} एकस्यान्यराशिना हननं हि संवर्गः, इति संवर्गे कृतेऽन्येन हतः स्यात्\Dn{} तस्य वर्गीकरणेऽपि पुनः खण्डगुणनन्यायाश्रयेण गुणकारस्यापि स्वतुल्यत्वेन घातात्मक एव सोऽपि स्यात्\Dn{} ययोर्घातः स्वयं तयोर्घात एव गुणकारोऽपि\Dn{} तयोरेकः स्वतुल्यः\Dn{} ताभ्यां च हन्यमाने पुनः स्वतुल्येनेतरतुल्येन च हन्यते\Dn{}}
\Row{So in this case too, if you take one of the two factors of the product, the multiplicand or the multiplier, as your starting multiplicand, you multiply it once by itself and twice by the other. That is just as it was when you multiplied the two squares. Only the order differs between the two cases. To square the product you multiply first by the other number, then by the starting number itself and by the other number again. To multiply the squares you multiply first by the starting number itself and then twice by the other.}{तस्मात् तत्रापि तद्घातगुण्यगुणकारयोरेको गुण्यत्वेन कल्पितः स्वतुल्येन सकृद्धन्यते इतरेण च द्विः\Dn{} यथा वर्गीकृतयोः संवर्गे क्रमभेद एव केवलमुभयत्र\Dn{} घातस्य वर्गीकरणे प्रथममितरेण हत्वा पुनरपि स्वेनेतरेण च हन्यते\Dn{} वर्गयोर्घाते पुनः प्रथमं स्वेन हत्वा पुनरितरेण द्विर्हन्यत इति\Dn{}}
\Row{\PrEn{G014}{14}But how is it that changing the order of multiplication does not change the result? Say you are multiplying three numbers. Multiplying the first and second gives their product. Take the first as many times as the second, or take the second as many times as the first: the result is the same. For instance, the product of 3 and 4 is 12, whether you take 3 four times or 4 three times. That is why the same result is also called their \emph{abhyāsa}, their product by repetition: the multiplicand and the multiplier are each taken as many times as the other.}{कथं पुनर्गुणने क्रमभेदे फलभेदाभावः\Dn{} यथा त्रयाणां राशीनां संवर्गे प्रथमस्य द्वितीयस्य च संवर्गस्तयोरभ्यासः स्यात्\Dn{} तत्र द्वितीयो यावान् तावदावृत्तः प्रथमो यः प्रथमोऽपि यावान् तावदावृत्तो द्वितीयोऽपि स एव\Dn{} यथा त्रिकचतुष्कयोर्घाते द्वादशको घातश्चतुरावृत्ता त्रित्वसंख्या त्रिरावृत्ता चतुष्ट्वसंख्या च\Dn{} \PrSa{G014}{14}एवं घातस्य गुण्यगुणकयोरितरेतरावृत्तत्वात् स एवोभयोरभ्यासश्चोच्यते\Dn{}}
\Row{When you multiply that product by a third number, you take the earlier product as many times as that third number. And if you take the third number as many times as the earlier product, you get just as much. Now you might multiply the first number by the third first, and then by the second. Even then, the product of the three is just what you get by taking any one of them as many times as the product of the other two. For when you take the product of two numbers, each is taken as many times as the other. When you then multiply by another number, both are taken again as many times as the third number. So each is taken as many times as the product of the other two. For what was already taken as many times as one of them is taken again as many times as the other.}{तस्मिन्नभ्यासे पुनस्तृतीयेन केनचिद् राशिना हते यावांस्तृतीयो राशिस्तावदावृत्तः पूर्वोऽभ्यासः स्यात्\Dn{} तृतीयश्च पूर्वाभ्यासावृत्तस्तावानेव\Dn{} तत्र पुनः प्रथमः प्रथमं तृतीयेन हन्येत\Dn{} पुनर्द्वितीयेन च\Dn{} तथापि त्रयाणां घातः स तावानेव स्याद् यावांस्त्रिष्वप्येकैको राशिरितराभ्यासावृत्तः\Dn{} यतो द्वयोरभ्यासे कृते परस्परमितरेतरावृत्तौ सन्तौ तौ राशी पुनरन्येन च हतौ पुनरपि तृतीयराशिसंख्ययावृत्तौ स्याताम्\Dn{} तेन प्रत्येकं स्वेतरद्वयाभ्यासावृत्तः स्यात्\Dn{} इतरावृत्तस्याप्यन्यावृत्तेः\Dn{}}
\Row{That is why “the multiplicand multiplied by that and by the quotient” does not prescribe an order. So changing the order in which you multiply and divide does not change the result. That is why, when several applications of the rule of three come together in one problem, Govindasvāmin gives this shortcut:}{अतएव ‘तेन लब्ध्या च गुण्यो गुणित’ इत्यत्र क्रमो न विवक्षितः\Dn{} तस्माद् गुणनहरणयोः क्रमभेदान्न फलभेदः\Dn{} अतएवैकस्मिन् विषयेऽनेकत्रैराशिकसन्निपाते लाघवायाह गोविन्दस्वामी~—}
\VerseQ{\Mk{mG04.281}{0}{0}{6}{6}When two rules of three are applied together, the product of the two multipliers is the multiplier, and the product of the two divisors is the divisor.}{“गुणद्वयस्य संवर्गो भागहारद्वयस्य च\Dn{}\\ गुणको भागहारश्च स्यातां त्रैराशिकद्वये\DDn{}”}
\HeadD{How close a root can be}
\Row{\Mk{mG04.282}{58}{58}{0}{0}If, on the other hand, the surd is given as a fraction, multiply the numerator by the denominator and then by a large square. Why? A quantity counted in parts is just the same quantity reckoned in units multiplied by the denominator. For if you divide the count of parts by its own denominator, you get your result in units:}{इति\Dn{} यदि पुनरंशीभूता करणी तदा तच्छेदेनांशं हत्वा पुनर्महता वर्गेण च हन्तव्या\Dn{} कुतः\Dn{} अंशीभूतो राशिः खलु छेदहतोंऽशिरूपराशिरेव\Dn{} यतोंऽशीभूतात् स्वच्छेदेन हृत्वाप्तं रूपात्मकं फलं स्यात्\Dn{}}
\VerseQ{If fractions of a unit are to be added or taken away, multiply the units by the denominator and add or subtract the numerator. \Src{\emph{Līlāvatī}}}{“छेदघ्नरूपेषु लवा धनर्णमेकस्य भागा अधिकोनकाश्चेत्\Dn{}”}
\Row{\Mk{mG04.288}{59}{59}{0}{0}The rule just quoted for adding and taking away fractional parts establishes this as well. So if you multiply the surd, which has already been multiplied by the denominator alone, by the denominator once more, you have multiplied it by the square of the denominator. If you then multiply it by the large square as well, you have multiplied it by the square of the product of the multiplier’s root and the denominator. That is why the rule says “divide by the denominator multiplied by the square root of the multiplier.”}{इत्युक्तभागानुबन्धभागापवाहयोरप्येतत् सिद्धम्\Dn{} अतः छेदमात्रेण हतायाः करण्याः पुनरपि छेदहनने छेदवर्गहननं कृतं स्यात्\Dn{} तस्यां पुनर्महता वर्गेण च हतायां गुणपदच्छेदघातवर्गहता स्यात्\Dn{} अत उक्तं गुणपदक्षुण्णच्छिद्भक्तमिति\Dn{}}
\Row{Here too, when taking the root, you get a rough value for the fractional part. You drop a remainder less than half the divisor, and if it is greater than half, you round it up and count it as 1. That is why he says “close.” Even this way, all you get is a close value for the root. The point is that you cannot determine the root of a surd exactly. That is why you are told to multiply by a large square, to get the fractional parts as exact as you need. Use a multiplier as large as you judge sufficient. The idea is that what counts as large is relative, so there is no fixed point at which to stop.}{अत्रापि मूलीकरणे हारकार्धोनशेषस्य परित्यागादर्धाधिके शेषरूपस्य परिपूरणेन परिग्रहाच्चावयवे स्थूलता स्यात्\Dn{} अत उक्तं निकटमिति\Dn{} एवं कृतेऽप्यासन्नमेव मूलं स्यात्\Dn{} न पुनः करणीमूलस्य तत्त्वतः परिच्छेदः कर्तुं शक्य इत्यभिप्रायः\Dn{} ततो यावदपेक्षमंशानां सूक्ष्मत्वाय महता वर्गेण हननमुक्तम्\Dn{} तत्र यावता महता गुणने बुद्धावलंभावः स्यात् तावता हन्यात्\Dn{} महत्त्वस्यापेक्षिकत्वात् क्वचिदपि न परिसमाप्तिरिति भावः\Dn{}}
\Row{He will also say “that is close to the circumference of a circle with the diameter 20,000.” To find the circumference from the diameter there, you have a chain of inferences. That calculation too involves taking square roots, which is why the result is only close. I will explain all that when we come to it.}{वक्ष्यति च~— ‘अयुतद्वयविष्कम्भस्यासन्नो वृत्तपरिणाह’ इति\Dn{} तत्र व्यासेन परिधिज्ञाने अनुमानपरम्परा स्यात्\Dn{} तत्कर्मण्यपि मूलीकरणस्यान्तर्भावादेव तस्यासन्नत्वम्\Dn{} तत्सर्वं तदवसर एव प्रतिपादयिष्यामः\Dn{}}
\Row{\PrEn{G015}{15}\Mk{mG04.303}{60}{60}{7}{7}But in that case, wouldn’t the diagonal of every square be a surd? How then did Baudhāyana give a rule for finding the diagonal of a square without taking a square root? He says to add to the side of the square \Fr{1}{3} of itself and \Fr{1}{4} of that third, then subtract \Fr{1}{34} of that quarter of a third. That gives the diagonal. There is nothing wrong with that. It is a rule for practical use. Baudhāyana did not set out to give that diagonal exactly. You need the diagonal for work like laying out a hall at a great offering, and his rule gives it as exactly as the work requires. So there is nothing wrong with it.}{नन्वेवं सति सर्वत्रापि समचतुरश्रे कर्णस्य करणीगतत्वं स्यात्\Dn{} \PrSa{G015}{15}तत् कथं बौधायनेन समकर्णानयनं वर्गमूलीकरणं विनाप्युक्तम्\Dn{} तेन हि समचतुरश्रबाहौ स्वत्र्यंशं त्र्यंशचतुरंशं च युक्त्वा त्र्यंशतुरीयचतुस्त्रिंशांशे ततस्त्यक्ते कर्णो भवतीत्युक्तम्\Dn{} नैष दोषः\Dn{} व्यावहारिकत्वात् तस्य\Dn{} न पुनर्बौधायनो निरंशत्वेन तत्कर्णं वक्तुं प्रवृत्तः\Dn{} किन्तु क्रतौ शालादिकर्मणि कर्णापेक्षत्वाद् यावता तन्निर्वाहः स्यात् तावतोऽपि सूक्ष्मत्वं स्यादेवास्यापीति न दोषः\Dn{}}
\Row{\Mk{mG04.310}{61}{61}{0}{0}How then is it rough? The honored Baudhāyana gave the rule with a square of side 12 in mind. Double the square of 12 and you get 288. That is just 1 less than the square of 17. So its root falls short of 17 by one part whose denominator is twice 17. But how do we know that the denominator of the part is twice 17? Because the remainder is to be divided by “twice the square root,” and the same principle applies to a shortfall too.}{कथं पुनरस्य स्थूलता\Dn{} अत्र द्वादशबाहुकं समचतुरश्रं मनसि कृत्वेदं कर्माह भगवान् बौधायनः\Dn{} तत्र द्वादशकवर्गे द्विगुणीकृतेऽष्टाशीत्यधिकं शतद्वयं स्यात्\Dn{} तच्च सप्तदशकवर्गादेकोनमेव\Dn{} तस्माद् द्विगुणसप्तदशकच्छेदेनैकेनांशेन सप्तदशकाद्धीयते तन्मूलम्\Dn{} कथं पुनर्द्विगुणसप्तदशकच्छेदत्वमंशस्य ज्ञायते\Dn{} द्विगुणेन वर्गमूलेन हार्यत्वाच्छिष्टस्य गन्तव्यशेषेऽपि न्यायसाम्याच्च\Dn{}}
\Row{\Mk{mG04.317}{0}{0}{8}{8}Here the shortfall of 1 has 34 for its denominator, so the diagonal is 17 less \Fr{1}{34}. That is why he tells you to add to 12 its third and a quarter of that third and to subtract \Fr{1}{34} of that quarter. Add 4, which is \Fr{1}{3} of 12, to 12, and you get 16. Since \Fr{1}{4} of 4, the third of 12, is 1, add that and you get 17. Take away \Fr{1}{34} of that 1, the quarter you just added, and you have a close value for the diagonal. It is only close because the square of \Fr{1}{34} has to be added. Next divide that square by twice the root, 17 less \Fr{1}{34}. Here too, add the square of the new quotient and subtract the quotient itself, as a fractional part, from the previous root. So the root is smaller still. This also follows from the principle of the difference of squares given earlier.}{अतोऽत्र न्यूनस्य रूपस्य चतुस्त्रिंशच्छेदत्वाच्चतुस्त्रिंशांशेन हीनं सप्तदशकं कर्ण इति द्वादशके त्र्यंशतत्तुरीयांशौ क्षिप्त्वा तत्तुरीयांशचतुस्त्रिंशांशत्याग उक्तः\Dn{} द्वादशसु तत्त्र्यंशभूतेषु चतुर्षु क्षिप्तेषु षोडश सम्पद्यन्ते\Dn{} तेष्वपि द्वादशकत्र्यंशस्य चतुष्कस्य तुरीयांशस्यैकत्वात् तस्मिन् क्षिप्ते सप्तदश च\Dn{} तत एकस्य तत्तुरीयांशस्य चतुस्त्रिंशांशे त्यक्ते आसन्नः कर्णो भवति\Dn{} आसन्नत्वं चास्य चतुस्त्रिंशांशवर्गस्य योज्यत्वात्\Dn{} पुनस्तस्मात् चतुस्त्रिंशांशोनेन सप्तदशकेन मूलेन च द्विगुणेन भागो हर्तव्यः\Dn{} तत्रापि तत्फलवर्गं क्षिप्त्वांशीभूतं च तत्फलं पूर्वमूलात् त्याज्यमिति ततोऽपि न्यूनत्वं स्यात्\Dn{} पूर्वोक्तवर्गान्तरन्यायेनाप्येतत् सिद्धम्\Dn{}}
\HeadD{Square differences and fractional places}
\Row{\Mk{mG04.325}{0}{0}{9}{9}We also said that the differences of successive squares start at 1 and go up by 2. So to find the difference between the squares of 13 and 12, take 13 as the number of terms. The last term is then the difference between the squares of 12 and 13. Bhāskara also tells you how to find the last term: “Multiply the common difference by the number of terms less 1 and add the first term. That is the last term.” Here the number of terms less 1 is 12. The common difference is 2, and that multiplied by 12 is 24. Add the first term, 1. So the last term is 25.}{यच्चोक्तमेकादिद्विचयत्वं वर्गान्तराणां तेन त्रयोदशकद्वादशकयोर्वर्गान्तरे कार्ये त्रयोदशसङ्ख्यो गच्छः\Dn{} तत्र यदन्त्यधनं तद् द्वादशत्रयोदशराश्योर्वर्गान्तरम्\Dn{} अन्त्यधनानयनमप्याह भास्करः~— “व्येकपदघ्नचयो मुखयुक् स्यादन्त्यधनम्” इति\Dn{} अत्र व्येकपदं द्वादश\Dn{} तद्घ्नो द्विसङ्ख्यश्चयश्चतुर्विंशतिः\Dn{} तत्रैकं मुखं च योज्यम्\Dn{} तथा सति पञ्चविंशतिसङ्ख्यमन्त्यधनम्\Dn{}}
\Row{\PrEn{G016}{16}The rule that “the product of their sum and their difference is the difference of their squares” gives the same result. Here too, the sum of 12 and 13 is 25 and their difference is 1, so their product is just 25. For multiplying or dividing by 1 makes no difference.}{‘तयोर्योगान्तराहतिर्वर्गान्तरं भवेदि’त्यनेनाप्येतत् सिद्धम्\Dn{} तत्रापि द्वादशत्रयोदशयोगः पञ्चविंशतिः तदन्तरं चैकं ततस्तयोर्घातोऽपि पञ्चविंशतिरेव\Dn{} \PrSa{G016}{16}रूपेण हतस्य हृतस्य च विशेषाभावात्\Dn{}}
\Row{\Mk{mG04.335}{62}{62}{10}{10}So here is the secret: the rate of change of the square is always twice the root. That is why, when you take 12\,\Fr{1}{2} as the number of terms, the square’s rate of change is 25. A Sine difference gives the Sine’s rate of change at the midpoint of the arc, not at either end. It is the same here. Likewise, the difference between the true positions on two days gives the true motion at the time halfway between them. So the square’s rate of change per unit is 34 only at a full 17. A little below 17 the rate too is a little below 34. Since the divisor is smaller, the part to be taken away here is greater than \Fr{1}{34}.}{तस्मात् सर्वत्र द्विगुणेन मूलेन समा वर्गगतिरित्येतद्रहस्यम्\Dn{} तेन सार्धद्वादशके गच्छे वर्गगतिः पञ्चविंशतिसङ्ख्या\Dn{} यथा ज्यान्तरं चापमध्यस्य ज्यागतिरेव नतु चापाद्यन्तयोः, एवमत्रापि\Dn{} एवं दिनद्वयस्फुटान्तरमपि तन्मध्यकालस्फुटगतिरेव\Dn{} एवं सति सप्तदशके परिपूर्यमाण एवैकस्य रूपस्य वर्गगतिश्चतुस्त्रिंशत्सङ्ख्या, तत ईषदूने ईषदूना चतुस्त्रिंशत्सङ्ख्यैव वर्गगतिरपीति हारकस्य न्यूनत्वाच्चतुस्त्रिंशांशादाधिक्यमिह हेयभागस्य\Dn{}}
\Row{\Mk{mG04.340}{63}{63}{0}{0}That is how you should take fractional parts in every case. When the quantity is in minutes, to get seconds and smaller parts, multiply the remainder from taking the root by 60 and divide by twice the root. Subtract the square of the quotient from the thirds. Set the quotient below the previous root in whole units, in the seconds place. To take a further fractional place, add twice the quotient to twice the whole-unit root. When you first divide from the tens place of the amount converted into seconds, subtract the square of the quotient from the hundreds place of the thirds. For we have already said that the square of a number in the second place belongs in the third.}{एवं सर्वत्राप्यवयवग्रहणं कार्यम्\Dn{} कलात्मके राशौ तावद् विकलादिग्रहणाय मूलशेषं षष्ट्या हत्वा द्विगुणेन च मूलेन हृत्वा तत्फलवर्गश्च तत्पराभ्यस्त्याज्यः\Dn{} तत्फलं च तत्पूर्वमूलात् केवलादधो विकलास्थाने स्थाप्यम्\Dn{} पुनरप्यवयवग्रहणे कार्ये द्विगुणे रूपमूले द्विगुणं फलं क्षेप्यम्\Dn{} तत्र प्रथमं विकलीकृतस्य दशमस्थानाद्धरणे तत्फलवर्गस्तत्पराशतस्थानात् त्याज्यः\Dn{} द्वितीयस्थानवर्गस्य तृतीयस्थानगतत्वस्य पूर्वमेवोक्तत्वात्\Dn{}}
\Row{Thus, counting from the minutes place, subtract the square of each fractional part only from the corresponding odd place, the third, fifth, and so on, starting with the thirds. And divide only from the non-square places, the seconds and so on. The only difference is this: once you have divided from the tens place, double that quotient too and set it below the divisor. Shift the divisor over and divide with it. In the odd places too, the thirds and the places after them, start that division at the tens place, which is a non-square place.}{एवं कलादिस्थानात् प्रभृति तृतीयपञ्चमादिविषमस्थानेभ्यस्तत्परादिस्थानेभ्य एव तत्तदवयववर्गः शोध्यः\Dn{} अवर्गाद् विकलादिस्थानादेव च हरणम्\Dn{} तत्र सकृद् दशमस्थानाद्धृते पुनस्तत्फलेऽपि द्विगुणे हारकादधः क्षिप्ते उत्सार्य तेन ह्रियमाणे पुनस्तत्परादिष्वपि विषमस्थानेष्ववर्गाद् दशमस्थानात् प्रभृति तद्धरणं कार्यं स्यादित्येव विशेषः\Dn{}}
\HeadD{Growing a square to find roots}
\Row{\Mk{mG04.349}{64}{64}{0}{0}A drawing will show why this works. It goes like this. Suppose you know the small squares that make up a square, with sides of a cubit or whatever unit you are measuring with. To find the side of the large square that contains those cells, you need the operation we call taking a square root. Take the square root of the number of cells in the large square. Subtract a square number from the number representing the large square, and use the cells you took away to make a square with equal diagonals and sides equal to the root of the square you subtracted. Then join the remaining cells to it to make it larger.}{अस्य युक्तिश्छेद्यके प्रदर्श्या\Dn{} तद्यथा—वर्गमूलीकरणं नाम परिकर्म कस्मिंश्चित् समचतुरश्रे तदवान्तरखण्डेषु तन्मापकहस्तादिबाहुषु समचतुरश्रेषु ज्ञातेषु तत्कोष्ठाश्रयमहाचतुरश्रबाहुज्ञानाय खल्वपेक्ष्यते\Dn{} तत्र महाचतुरश्रगतकोष्ठसङ्ख्या मूलीकार्या\Dn{} ततस्तत्सङ्ख्याया वर्गात्मिकाया यस्मिन् कस्मिंश्चिद् वर्गराशौ विशोधिते विशोधनेनापनीतैः कोष्ठैस्तन्मूलतुल्यबाहुकं समचतुरश्रं समकर्णं सम्पाद्यम्\Dn{} पुनरवशिष्टानामपि तत्संश्लेषेण तद्वर्धनं कार्यम्\Dn{}}
\Row{\PrEn{G017}{17}Of the four sides, each equal to the root of the square you subtracted, take two that meet at one corner and extend the figure outward by the same amount along each. Otherwise you get a rectangle. So divide what is left by twice that root. The quotient is the number of rows by which you extend each of the two adjoining sides. The length of each row is just the root of the square subtracted. Since you divide by twice that root, a square space is left empty at the corner where the two additions meet, with its side equal to the quotient. So only two sides of the figure are equal to the root of the square subtracted plus the quotient. The other two are only as long as the root. Put as many cells in that corner as the square of the quotient and all four sides will equal the root plus the quotient. So to fill the corner you also subtract the square of the quotient from the remainder after division.}{तत्र शोधितवर्गमूलतुल्यबाहुषु चतुर्ष्वेककोणस्पृग्बाहुभ्यां बहिः साम्येन वर्धनं कार्यम्\Dn{} इतरथा आयतचतुरश्रत्वापत्तेः\Dn{} अतो द्विगुणेन तन्मूलेन शिष्टाद् भागे हृते यत् फलं निरन्तरयोरुभयपार्श्वयोरपि तत्तुल्याभिः पङ्क्तिभिर्वर्धनं कृतं स्यात्\Dn{} ताश्च पङ्क्तयो दैर्घ्ये शोधितवर्गमूलतुल्या एव\Dn{} यतस्तेन द्विगुणेन ह्रियते ततस्तदुभयस्पृक्कोणे तत्फलतुल्यबाहुकं समचतुरश्रकोष्ठं शून्यं स्यात्\Dn{} ततस्तस्य द्वे एव पार्श्वे शोधितवर्गमूलहृतफलयोगतुल्ये स्याताम्\Dn{} \PrSa{G017}{17}इतरे मूलमात्रतुल्ये एव\Dn{} तत्कोणे पुनस्तत्फलवर्गतुल्येषु कोष्ठेषु क्षिप्तेषु चत्वारोऽपि बाहवो मूलफलयोगतुल्याः स्युरिति तत्पूरणाय हृतफलवर्गश्च हृतशेषाच्छोध्यते\Dn{}}
\Row{Keep enlarging the figure this way. But if there is too little left for division by twice the root to yield even 1, you cannot fit one row apiece onto the two sides. Instead, cut the remaining squares into parts measured in fingerbreadths or the like. Each part is then a cubit or other such unit in length and a fingerbreadth or other such unit in width. Once you have split what is left into parts by multiplying by 24 or the appropriate number, divide by the sum of two sides of the square you have built. Add that many rows to each of the two sides, each row as long as a side of the square you have built and a fingerbreadth or the like wide.}{एवं मुहुः क्षेत्रं वर्धनीयम्\Dn{} यदा पुनर्द्विगुणमूलेन ह्रियमाणे शेषस्याल्पत्वाद् रूपफलं न पूर्यते तदा नैकैका पङ्क्तिरुभयोः पार्श्वयोः संश्लेष्या\Dn{} अपितु तदावशिष्टानां चतुरश्रफलानां विदारणेनाङ्गुलाद्यंशीकरणं कार्यम्\Dn{} तदा तेषां प्रत्येकं हस्तादिमितं दैर्घ्यम् अङ्गुलादिमितो विस्तारः\Dn{} एवं चतुर्विंशत्यादिगुणनेनांशीकृताच्छेषात् सम्पन्नचतुरश्रबाहुद्वययोगेन हृते यत् फलं लभ्यते, तत्तुल्याः पङ्क्तयः सम्पन्नबाहुविस्तृतिदैर्घ्या अङ्गुलादिमितविस्तारा उभयपार्श्वयोः क्षिप्ताः कार्याः स्युः\Dn{}}
\Row{\Mk{mG04.367}{65}{65}{0}{0}Here too the square is incomplete: it still needs as many little square cells as the quotient squared, each a fingerbreadth or the like on a side. So subtract the square of the quotient as well. But do not subtract it from those same parts. For it is in squares of \Fr{1}{24} or the corresponding fraction. A square has equal sides, so you have to make the length a fingerbreadth too. Divide the pieces you cut before by the denominator again. Multiply those parts by 24 or the appropriate number to make the smaller parts, bring them down to the place below, and subtract the square from those alone.}{तत्राप्यङ्गुलाद्यंशमितसमचतुरश्रकोष्ठैः फलवर्गतुल्यैः समचतुरश्रस्यापूर्णत्वात् तत्फलवर्गश्च शोध्यः\Dn{} स च पुनर्न तेभ्य एवांशेभ्यः शोध्यः\Dn{} चतुर्विंशांशादिवर्गत्वात् तस्य\Dn{} वर्गो हि समचतुरश्रः तेन दैर्घ्येऽप्यङ्गुलमितत्वं कार्यमिति\Dn{} पूर्वं विदारितानां पुनश्छेदेनाप्यंशीकरणं कार्यमिति तेषामप्यंशानां चतुर्विंशत्यादिगुणनेनांशीकृतानां तदधोऽवरोपणं कृत्वा तेभ्य एव वर्गः शोध्यः\Dn{}}
\Row{\Mk{mG04.372}{0}{0}{11}{11}In the same way, multiply the minutes by 60 and divide by twice the root in minutes. Multiply some of what is left by 60 and bring it down a place. Subtract the square of the quotient in seconds from the thirds alone. For the square of the seconds is in thirds. Once you have taken the fractional part as far as you need in this way, halve the divisor at the end. That is the root you were looking for.}{एवं कलानां षष्ट्या गुणितानां कलात्मकेन द्विगुणमूलेन हरणं कृत्वा शेषेषु कतिपयानां षष्ट्या गुणनेनावरोपणं कृत्वा तत्पराभ्य एव विकलाफलवर्गः शोध्यः\Dn{} तत्परात्मकः खलु विकलावर्ग इति\Dn{} एवं यावदपेक्षमवयवं गृहीत्वा अन्ते हारकं दलीकुर्यात्\Dn{} तदेवाभीष्टमूलं स्यादिति\Dn{}}
\Row{Do the same with the base and upright. Work from the square of just one of them. Double the other without squaring it and divide by it. Subtract the square of the quotient in the proper place, double the quotient too and add it to the divisor, then use that divisor for the division and the other steps in the subsequent places. Keep repeating the operation. There is no squaring of the other side. You could also start with the sum of their squares, subtract the square of either one, and then carry out the operation. But you should not do that here. The other root is already known. Here are some verses on this:}{एवं भुजाकोट्योरन्यतरस्यैव वर्गादितरमवर्गयित्वैव द्विगुणीकृत्य तेन भागं हृत्वावाप्तवर्गमपि यथास्थानं विशोध्य फलमपि द्विगुणीकृत्य हारके क्षिप्त्वा तेनापि स्थानान्तरेभ्यो भागहरणादिकमेवं मुहुः कार्यम्\Dn{} न पुनरितरस्य वर्गकर्म\Dn{} यतस्तयोः संयोगादप्यन्यतरवर्गं विशोध्य कर्म कर्तुं शक्यम्\Dn{} अत्र पुनस्तन्न कर्तव्यम्\Dn{} ज्ञातत्वादेवेतरमूलस्य\Dn{} तत्रेमे श्लोकाः~—}
\VerseQ{\Mk{mG04.382}{0}{0}{12}{12}To find the root of the sum of the squares of two quantities, start at the highest place of the square of the smaller. Use just twice the other quantity as divisor, and also use that divisor with the quotient added.}{“वर्गयोगपदे साध्ये राश्योरल्पस्य वर्गतः\Dn{}\\ द्विगुणेनेतरेणैव लब्धयुक्तेन चान्त्यतः\DDn{}}
\VerseQ{Divide by the larger divisor too, and put the quotient in its proper place in the divisor. Add the quotient that this divisor will give to the quotient already obtained.}{हृत्वेह महताप्येनद् यथास्थानं क्षिपेत् फलम्\Dn{}\\ हारके तेन हारेण लभ्यं लब्धं च योजयेत्\DDn{}}
\VerseQ{\PrEn{G018}{18}Divide again both ways. Multiply by 60 and divide, putting twice the quotient just below the divisor, in the second place or even the first.}{\PrSa{G018}{18}अभितो हरणं भूयः षष्ट्या हत्वा हरन् फलम्\Dn{}\\ हारकादध एव द्विर्द्वितीये प्रथमेऽपि वा\DDn{}}
\VerseQ{Carry out that division too, putting the quotient in the seconds places. At the end, halve the divisor and you have the hypotenuse. Or else start from the square of the hypotenuse and use either the base or the upright.}{विकलासु क्षिपन् हृत्वाप्यन्ते हारो दलीकृतः\Dn{}\\ कर्णः स्यात् कर्णवर्गाद्वा दोःकोट्योः कतरेणचित्\DDn{}}
\VerseQ{\Mk{mG04.386}{66}{66}{0}{0}Divide by that side doubled and diminished by the quotient you are to find. Subtract the quotient you get in its proper place. Keep doing this, and half the divisor is the root.}{द्विघ्नेन लभ्यहीनेन हृत्वा लब्धं च शोधयेत्\Dn{}\\ यथास्थानं मुहुश्चैवं तदर्धं च पदं भवेत्\DDn{}}
\VerseQ{That is either the base or the upright. Cases like these are hinted at here. Since the reasoning is the same, the essentials of taking roots have been shown here.}{बाहुर्वाप्यथ कोटिर्वाप्येवमादीह सूचितम्\Dn{}\\ युक्तिसाम्यादतः सारं मूलकर्मेह दर्शितम्\DDn{}”}
\HeadD{Making a square from a series}
\Row{\Mk{mG04.388}{67}{67}{13}{13}Now someone might say this. The squares of 1, 2, and so on equal the sums of just as many terms of a series that starts at 1 and goes up by 2. So it makes sense to picture them as figures for the series too. Picturing them as squares is not the only way. Here is why the rule for summing this particular series and the operation of squaring give the same result.}{इति\Dn{} स्यादेतत्\Dn{} एकद्व्यादिवर्गाणां एकादिद्विचयश्रेढीफलतुल्यत्वात् श्रेढीक्षेत्रत्वेनापि कल्पना युक्ता\Dn{} न केवलं समचतुरश्रत्वेनैव\Dn{} एतच्छ्रेढीविशेषफलानयनवर्गपरिकर्मणोः फलसाम्यं चैवम्\Dn{}}
\Row{“Add the first and the last and multiply by half the number of terms” is the rule for finding the sum of a series. Here you can reason out the last term. How? The first term is not equal to the common difference, so subtract 1 from the number of terms and double what is left. That gives the part of the last term due to the common difference. The other part is just the first term, so add 1 as well. That is why Bhāskara says, “Multiply the common difference by the number of terms less 1 and add the first term. That is the last term.”}{‘आद्यन्तं पदार्धहतमि’ति हि श्रेढीफलानयनमुक्तम्\Dn{} अन्त्यधनमिह न्यायसिद्धम्\Dn{} कथम्\Dn{} मुखस्य चयतुल्यत्वाभावाद् गच्छादेकं विशोध्य शिष्टे द्विगुणीकृतेऽन्त्यधने यश्चयांशः स स्यादितरांशो मुखमेवेति पुना रूपं च योज्यम्\Dn{} अतएवाह भास्करः~— “व्येकपदघ्नचयो मुखयुक् स्यादन्त्यधनम्\Dn{}”}
\Row{Here the first term is always 1, so 1 is always what you add for the first term. Then add the first term again, this time as “the first.” That too is 1 here. So if you subtract 1 from the number of terms, double what is left, and add 1 twice, you have doubled the full number of terms. Thus the sum of the first and last is twice the number of terms. Multiplying it by half the number of terms gives just what you get by multiplying the number of terms by itself. Even when you are simply multiplying the number of terms by itself, doubling one factor and halving the other makes no difference to the result. That is how the figure for the series and the square have the same area.}{इति\Dn{} अत्र मुखस्यैकत्वनियमात् सदा रूपमेव मुखत्वेन क्षेप्यम्\Dn{} तत्र पुनराद्याख्यं मुखमपि क्षेप्यम्\Dn{} तच्चात्र रूपमेव\Dn{} अतो गच्छादेकं विशोध्य द्विगुणीकृत्य रूपे द्विः क्षिप्ते गच्छः कृत्स्न एव द्विगुणीकृतः स्यात्\Dn{} एवमाद्यन्तैक्यस्य द्विगुणगच्छतुल्यत्वात् तस्मिन् गच्छार्धेन हते यत् स्यात् तदेव गच्छेन गच्छे हतेऽपि स्यात्\Dn{} केवलयोर्गच्छयोः परस्परं गुणने कार्येऽपि गुण्यगुणकयोरेकं द्विगुणीकृत्यान्यदर्धीकृत्य च गुणने कृते फलस्य विशेषाभावात् श्रेढीक्षेत्रेऽप्यस्मिंश्चतुरश्रक्षेत्रेऽपि फलसाम्यमेवम्\Dn{}}
\Row{\PrEn{G019}{19}The figure for the series is shaped like this. In the first row there is just one square whose side is the unit of measure. Since the increase is 2, the second row and those after it have odd numbers of squares, starting with 3. This goes on for the full number of terms. In the last row the number of squares is 1 less than twice the number of terms. The part of that row beyond the number of terms is the number of terms less 1. Move that part to the first row, and both the first and the last row are as long as the number of terms. Likewise, in the next-to-last row the part beyond the number of terms is the number of terms less 3, for that row has 2 fewer squares than the last. Move that part to the second row and it too is as long as the number of terms. All the other rows likewise come out as long as the number of terms, and their widths taken together also equal the number of terms. So make a square out of these very pieces of the figure for the series.}{श्रेढीक्षेत्रं ह्येतदेवमाकारम्\Dn{} आद्यपङ्क्तावेकमेव खलु मापकबाहुकं समचतुरश्रम्\Dn{} ततः प्रभृति द्विचयत्वाद् द्वितीयादिषु त्रित्वादिविषमसंख्यातुल्यानि\Dn{} एवं यावद्गच्छपर्यन्तम्\Dn{} तत्रान्त्यपङ्क्तिगतं फलं द्विगुणगच्छादेकोनम्\Dn{} तत्र यो गच्छादतिरिक्तोंऽश एकोनगच्छतुल्यस्तस्मिन्नाद्यपङ्क्तौ क्षिप्ते सा चान्त्या च गच्छतुल्या\Dn{} \PrSa{G019}{19}एवमुपान्त्येऽपि गच्छादतिरिक्तो योंऽशः स त्र्यूनगच्छतुल्यः\Dn{} पूर्वतो द्व्यूनत्वात् तस्य\Dn{} तस्मिन् द्वितीयपङ्क्त्यां क्षिप्ते सा च गच्छतुल्या स्यात्\Dn{} एवमितरेषामपि सर्वेषां गच्छतुल्यदैर्घ्यत्वाद् विस्तारस्य च मिथो योगाद् गच्छतुल्यत्वात् समचतुरश्रत्वं सम्पादनीयं श्रेढीक्षेत्रफलैरेव\Dn{}}
\HeadD{The last term and the definition}
\Row{Or you can find the last term directly by the rule for finding “the sum you want” in the first part of the āryā verse. This is what it means. In a given series, “the number of terms you want” is the number of consecutive rows whose area you want to know. Here you want only the one last row. Subtract 1 from that and you get 0. Halving it changes nothing. “The terms that come before” are just the rows before it. When it is the last term you want, the number of terms less 1 is exactly what comes before. Add that to 0 and you still have just the number of terms less 1, since “in addition, 0 is equal to what is added to it.”}{अत्रान्त्यधनानयनमार्यापूर्वांशोक्तेष्टधनानयनेनैव वा सिद्धम्\Dn{} तस्यायमर्थः~— अभीष्टे गच्छे यावतीनां पङ्क्तीनां निरन्तराणां फलं जिज्ञास्यते तत्संख्येहेष्टशब्देनोक्ता\Dn{} तस्मादत्रान्त्यस्यैकस्यैवेष्टत्वम्\Dn{} तस्मिन् व्येके शून्यतामापद्यते\Dn{} तेन दलितेऽपि न विशेषः\Dn{} ततः प्राग् याः पङ्क्तयः ता एव पूर्वशब्देनोक्ताः\Dn{} अन्त्ये जिज्ञासिते एकोनगच्छस्यैव पूर्वत्वं तत्सहिते शून्ये ‘योगेखं क्षेपसममि’त्येकोनगच्छ एव स्यात्\Dn{}}
\Row{Multiply that by the common difference, 2, and add the first term, 1, and you have the “middle term” of the terms you want. Then multiply by “the number you want” and you also have “the sum you want.” Multiplying by that number makes no difference here, so the last term is just 1 less than twice the number of terms. And “the first and the last” means the sum of the first and the last among the terms you want. Multiplying that by half the number of terms you want is the other way to get “the sum you want.”}{तस्मिन्नुत्तरेण द्वयेन गुणिते मुखेन रूपेण च सहिते इष्टमध्यगतफलं स्यात्\Dn{} तस्मिन्निष्टगुणिते पुनरिष्टधनमपि स्यात्\Dn{} तेन गुणिते न विशेष इति द्विघ्नपदं व्येकमेवात्रान्त्यधनमिति\Dn{} इष्टेष्वाद्यान्त्ययोरैक्यमेवाद्यन्तमपि\Dn{} तदिष्टार्धेन हतं वेष्टधनम्\Dn{}}
\Row{\Mk{mG04.427}{68}{68}{0}{0}Since you can picture a square number in another shape too, saying “A square is a figure with four equal sides” would narrow the scope of the statement. It would no longer face every way. But a rule like this has to face every way. For the learned say what such a rule, a sūtra, is: “few syllables, nothing doubtful, full of substance, facing every way.”}{एवमन्याकारतयापि वर्गस्य कल्प्यत्वाद् वर्गः समचतुरश्र इत्युक्तेर्विषयसङ्कोचः स्यात्\Dn{} तेन विश्वतोमुखत्वमपि हीयेत\Dn{} इष्यते हि विश्वतोमुखत्वमपि सूत्राणाम्\Dn{} ‘अल्पाक्षरमसन्दिग्धं सारवद् विश्वतोमुखमि’ति हि सूत्रलक्षणं वदन्ति सन्तः इति\Dn{}}
\Row{There is nothing wrong with that. What this is about is the figures on the base, upright, and hypotenuse. The operations of squaring and taking the square root are taught here only to find whichever of the base, upright, and hypotenuse is unknown when the other two are known. For the whole calculation of the planets rests on this principle and the principle of the rule of three. That is the only purpose of showing these operations here. In those calculations the figures on the base, upright, and hypotenuse are to be pictured as quadrilaterals. I will show why later, when we come to it.}{नैष दोषः\Dn{} अस्य भुजाकोटिकर्णक्षेत्रविषयत्वाद्\Dn{} भुजाकोटिकर्णेषु ज्ञातयोर्द्वयोरितरज्ञानार्थमेव ह्यत्र वर्गमूलपरिकर्मणी प्रोक्ते\Dn{} एतन्न्यायेन त्रैराशिकन्यायेन च व्याप्तमेव हि सकलं ग्रहगणितम् इति तदर्थमेवेह तत्प्रदर्शनम्\Dn{} तत्र च चतुरश्राकाराणि भुजाकोटिकर्णक्षेत्राणि परिकल्पनीयानि\Dn{} तद्युक्तिमुत्तरत्र स्वावसरे प्रदर्शयिष्यामः\DDn\,४\DDn{}}
\ifSan\else\par\needspace{285pt}\fi
\HeadC{pG05}{5. The cube root}{Verse 5}{The cube root}{आर्या ५}{घनमूलम्}
\Row{Now that he has shown the six operations, he takes the seventh, cubing, to follow by reversing the extraction of its root. To show the eighth, extracting a cube root, he says:}{एवं परिकर्मषट्कं प्रदर्श्य सप्तमस्य घनीकरणस्य स्वमूलवैपरीत्येन सिद्धिं मन्वानोऽष्टमं घनमूलीकरणं प्रदर्शयितुमाह—}
\VerseA{\Lat{aghanād bhajed dvitīyāt\\\relax triguṇena ghanasya mūlavargeṇa\\\relax vargas tripūrvaguṇitaḥ\\\relax śodhyaḥ prathamād ghanaś ca ghanāt}\Mk{mG05.2}{69}{69}{0}{0}Divide the second non-cube place by three times the square of the cube root. Subtract the square of the quotient, multiplied by three and by what came before, from the first non-cube place, and its cube from the cube place.}{अघनाद् भजेद् द्वितीयात् त्रिगुणेन घनस्य मूलवर्गेण\Dn{}\\ वर्गस्त्रिपूर्वगुणितः शोध्यः प्रथमाद् घनश्च घनात्\DDn\,५\DDn{}}
\Row{Here there is one cube place and then two non-cube places. So in every group of three places, the first is called a cube place and the other two are called non-cube places. That follows from the words “second non-cube place,” “first non-cube place,” and “cube place” right here.}{इति\Dn{} अत्र घनस्थानमेकं ततो द्वे अघने\Dn{} एवं स्थानत्रिकेषु सर्वेषु प्रथमं घनाख्यम् इतरद् द्वयमघनाख्यम् इत्येतदत्रैव सिद्धं द्वितीयादघनात् प्रथमादघनात् घनादिति\Dn{}}
\Row{\PrEn{G020}{20}What do you do at these places? He says, “Divide the second non-cube place.” By what? “By three times the square of the cube root.” Then from the “first non-cube place” subtract “the square,” “multiplied by three and by what came before.” The square of what? Of what you get when you divide, since the division comes immediately before. And “its cube from the cube place” means to subtract the cube from the place called the cube place. That is the rule here.}{\PrSa{G020}{20}एषु किं कार्यमित्याकाङ्क्षायामाह~— द्वितीयादघनाद् भजेत्\Dn{} केन\Dn{} घनस्य मूलवर्गेण त्रिगुणेन\Dn{} प्रथमादघनात् पुनर्वर्गस्त्रिपूर्वगुणितः शोध्यः\Dn{} कस्य वर्गः\Dn{} भजनानन्तर्याद् भङ्क्त्वा लब्धस्य\Dn{} घनश्च घनात् घनस्थानाद् घनश्च शोध्यः\Dn{} इतीह नियमः\Dn{}}
\Row{The cube of what? The cube of the quotient you get from the division. But the first subtraction is from the highest cube place itself. Why? Because he says to use “the square of the cube root.” What he means is that only once a cube has been subtracted do you divide the second non-cube place by three times the square of the root of the cube you subtracted.}{कस्य घनः\Dn{} हरणानन्तरं हृतफलस्य घनः\Dn{} प्रथममन्त्यादेव घनात्\Dn{} कुतः\Dn{} घनस्य मूलवर्गेणेत्युक्तत्वात्\Dn{} घने शुद्ध एव शुद्धस्य घनस्य मूलवर्गेण त्रिगुणेन द्वितीयादघनाद् भजनं विवक्षितम्\Dn{}}
\Row{What this says is: see how large a cube you can subtract from the first place of the highest group of three in the number whose cube root you want. Once you have subtracted that cube, one of 1, 8, 27, 64, and so on, take its root, one of 1 through 9, and square it, giving one of the squares from 1 to 81. Use 3 times that square to divide at the place below, the second non-cube place. Square the quotient, multiply it by 3 and by the cube root already found, and subtract it from the first non-cube place. Take the quotient you got by dividing at the second non-cube place and subtract its cube from the cube place below the place you just subtracted from. Keep doing this. Bhāskara too says:}{एतदुक्तं भवति—मूलीकार्यस्य घनराशेरन्त्यत्रिकस्याद्यस्थानाद् यावतां घनः शोध्यः तस्मिन्नेकाष्टसप्तविंशतिचतुष्षष्ट्यादिष्वन्यतमे शुद्धे तस्य मूलस्यैकादिनवान्तेष्वन्यतमस्य वर्गेणैकाद्येकाशीत्यन्तेष्वन्यतमेन त्रिगुणेन तदधःस्थानाद् द्वितीयादघनाद् भागं विभजेत्\Dn{} तत्र लब्धस्य वर्गः त्रिगुणितः सन् पूर्वेण घनमूलेन च गुणितः प्रथमादघनाच्छोध्यः\Dn{} द्वितीयादघनाद्धरणेन यल्लब्धं तस्य घनः शोधनस्थानादधो यद् घनस्थानं ततः शोध्यः\Dn{} एवं मुहुरिति\Dn{} भास्करश्चाह~—}
\VerseQ{First comes a cube place, then two non-cube places, and then the same again. Subtract a cube from the highest cube place, set its root down separately, and divide the next place by 3 times the square of that root to get the quotient.}{“आद्यं घनस्थानमथाघने द्वे पुनस्तथान्त्याद् घनतो विशोध्य\Dn{}\\ घनं पृथक्स्थं पदमस्य कृत्या त्रिघ्न्या तदाद्यं विभजेत् फलं तु\DDn{}}
\VerseQ{Enter it in the row. Multiply its square by what was already in the row and by 3, and subtract that from the first non-cube place. Subtract the cube of the quotient from the next cube place. That is how the row gives the cube root. Now repeat. \Src{\emph{Līlāvatī}}}{पङ्क्त्यां न्यसेत् तत्कृतिमन्त्यनिघ्नीं त्रिघ्नीं त्यजेत् तत्प्रथमात् फलस्य\Dn{}\\ घनं तदाद्याद् घनमूलमेवं पङ्क्तिर्भवेदेवमतः पुनश्च\DDn{}”}
\Row{\Mk{mG05.27}{70}{70}{0}{0}Here too, set the roots of the cubes you have subtracted one below the other, with no gaps. If you cannot divide at the place below the one you subtracted a cube from by 3 times the square of its root, go down to the next group of three and divide at its highest place, the second non-cube place, by 3 times the square of the root. Whenever you divide, take only as large a quotient as will let you make both subtractions: the square of the quotient multiplied by 3 and by the preceding root at the place below, and the cube of the quotient at the cube place. Wherever you have not divided, just put a zero sign in that place.}{इति\Dn{} अत्रापि शोधितघनानां मूलं निरन्तरमधोऽधः स्थाप्यम्\Dn{} यदा पुनर्घनशोधनाधःस्थानात् तस्य मूलवर्गेण त्रिगुणेन हर्तुं न शक्यते तदा पुनस्तदधस्तनत्रिकेऽप्यन्त्यादेव द्वितीयादघनान्मूलवर्गेण त्रिगुणेन भागं हरेत्\Dn{} त्रिपूर्वगुणितफलवर्गशोधनमपि तदधःफलस्य घनशोधनमपि घनस्थानाद् यथा कार्यं तावदेव हरणेऽपि सर्वत्र फलं ग्राह्यम्\Dn{} येषु स्थानेषु हरणं न कृतं तत्र तत्र शून्यचिह्नमेव स्थापयेदिति\Dn{}}
\HeadD{Cubing by working backward}
\Row{\PrEn{G021}{21}This also gives you cubing by the principle of working backward: “When you work backward, reversing the operations is the right thing to do.” Here, at the end, you subtract a cube from the first place and set down its root. So in cubing, begin by setting the cube of the first digit in the first place, since in extracting the root you subtract a cube from the first place. Before that, he told you to subtract the square of the first digit multiplied by 3 and by what came before. So once you have set down the cube of the first digit, put down its square multiplied by 3 times the part that comes last. That is because what came before in extracting the root comes last here in cubing. Before that, you divided by 3 times the square of the row of the cube root already found. Here you already know the quotient, the digit in the first place. So square the number made up of the digits from the second place onward, multiply by 3 and by that first digit, and add it. After all, division is just that subtraction:}{अतएव विपरीतन्यायेन घनीकरणमपि सिद्धं ‘विपरीते विपरीतं न्याय्यमि’ति\Dn{} इहान्ते प्रथमस्थानाद् घनं विशोध्य तन्मूलं स्थाप्यते\Dn{} तेन घनीकरणे प्रथमं प्रथमस्थानघन आद्ये स्थाने स्थाप्यः, मूले आद्यस्थानात् घनविशोधनात्\Dn{} प्रागाद्यस्थानवर्गस्य त्रिपूर्वगुणितस्य शोधनमुक्तमिति प्रथमस्थानघनस्थापनानन्तरं तद्वर्गोऽन्त्यत्रिगुणितः स्थाप्यः\Dn{} \PrSa{G021}{21}घनकर्मणि पूर्वस्येहान्त्यत्वात्\Dn{} ततः प्राक् पूर्वलब्धघनमूलपङ्क्तिवर्गेण त्रिगुणेन हरणं कृतम्, इह तत्फलभूतस्याद्यस्थानाङ्कस्य ज्ञातत्वात् तद्धतो द्वितीयाद्यङ्कवर्गस्त्रिगुणितः क्षेप्यः\Dn{} तच्छोधनमेव हरणमपीति\Dn{}}
\VerseQ{In division, the quotient is the number of times you can subtract the divisor from the dividend, starting at the highest place. \Src{\emph{Līlāvatī}}}{‘भाज्याद्धरः शुध्यति यद्गुणः स्यादन्त्यात् फलं तत् खलु भागहारे\Dn{}’}
\Row{That is how division was stated. So when you work backward, multiply the divisor by the quotient. Then above that, in the fourth place, put the cube of the digit in the second place as well. Or you can cube the number starting with the highest digit. Then the order of the steps is not reversed. It is only multiplication and division, and addition and subtraction, that trade places.}{इति हि भागहरणमुक्तम्\Dn{} ततो विपरीतकर्मणि हारकः फलेन हन्तव्यः\Dn{} पुनस्तदुपरि चतुर्थस्थाने द्वितीयस्थानघनश्च स्थाप्य इति\Dn{} अन्त्याङ्कात् प्रभृति वा घनीकरणं कार्यम्\Dn{} तदा तत्क्रमस्य वैपरीत्यं न स्यात्\Dn{} गुणनहरणयोः क्षेपशोधनयोरेव वैपरीत्यम्\Dn{}}
\Row{So in extracting the root, the first instruction was to subtract a cube. In cubing too, then, the first thing to do is to set the cube of the highest digit down somewhere. Next multiply its square by 3 and by the digit in the next place down, and set the product down starting in the place just below the cube. The rule for extracting the root was to divide by 3 times the square of the root of the cube you subtracted. Here, then, you multiply 3 times the square of the root so far by that quotient, which is the digit in the next place down, and add it at the second non-cube place. That is the very quantity taken away from there when you extract the root. Then put the square of the digit in the next place down, multiplied by 3 and by the cube root above it, in the first non-cube place. That reverses the instruction “Subtract the square of the quotient, multiplied by three and by what came before, from the first non-cube place.” Then put the cube of the next lower digit in the place below that. So Bhāskara says:}{तस्मान्मूले प्रथमं घनविशोधनमुक्तम्\Dn{} ततो घनीकरणेऽपि प्रथममन्त्यस्थानस्य घनः क्वचिद् देयः\Dn{} ततस्तद्वर्गः त्रिगुणस्तदधःस्थानाङ्कगुणितो न्यस्तघनाधस्थानात् प्रभृति न्यस्तव्यः\Dn{} तत्र शोधितघनमूलवर्गेण त्रिगुणेन हरणस्योक्तत्वाद् अत्र त्रिगुणितः पूर्वमूलवर्गः तत्फलेन तदधःस्थानगताङ्केन हतो द्वितीयेऽघने क्षिप्यते\Dn{} स एव मूले ततस्त्यज्यत इति\Dn{} ततोऽधःस्थानाङ्कवर्गः त्रिगुणितस्तदूर्ध्वगतघनमूलहतः प्रथमेऽघने स्थाप्यः, वर्गस्त्रिपूर्वगुणितः शोध्यः प्रथमादित्यस्य वैपरीत्याय\Dn{} अथोपान्त्यघनस्तदधःस्थाने स्थाप्यत इति\Dn{} तथाच भास्करः~—}
\VerseQ{\Mk{mG05.54}{0}{0}{14}{14}The product of three equal quantities is called a cube. Put down all of these: the cube of the highest digit, then its square multiplied by 3 times the lower digit, then the lower digit’s square multiplied by 3 times the highest digit, and then the cube of the lower digit.}{“समत्रिघातश्च घनः प्रदिष्टः स्थाप्यो घनोऽन्त्यस्य ततोऽन्त्यवर्गः\Dn{}\\ आदित्रिनिघ्नस्तत आदिवर्गस्त्र्यन्त्याहतोऽथादिघनश्च सर्वे\DDn{}}
\VerseQ{Add them in successive places and you have the cube. Then take those two parts together as the highest part, and repeat the procedure to find the square or cube. Or you can carry out this same procedure starting with the lowest digit. \Src{\emph{Līlāvatī}}}{स्थानान्तरत्वेन युता घनः स्यात् प्रकल्प्य तत्खण्डयुगं ततोऽन्त्यम्\Dn{}\\ एवं मुहुर्वर्गघनप्रसिद्ध्यै आद्याङ्कतो वा विधिरेष कार्यः\DDn{}”}
\HeadD{Why the products go in those places}
\Row{What is the reason for adding them in successive places? Here is why. Whatever place you put the cube of the highest digit in, put the square of that digit multiplied by the next lower digit in the place below it. The cube, after all, is the square of the highest digit multiplied by the highest digit itself. If you multiply that same square by the next lower digit, it moves down just one place. Of the three factors, only the next lower digit is one place lower, not the other two. The other two are both the same highest digit. So we know that multiplying the product of those two by the next lower digit puts it just one place below where it goes when multiplied by the highest digit.}{इति\Dn{} का पुनरत्र स्थानान्तरत्वेन योजने युक्तिः\Dn{} उच्यते\Dn{} अन्त्याङ्कस्य घनो यावतिथे स्थाने स्थाप्यः ततोऽधःस्थाने अन्त्याङ्कवर्ग उपान्त्यहतः स्थाप्यः\Dn{} यतो घनोऽप्यन्त्यस्थानवर्गोऽन्त्याङ्कहतः, ततोऽन्त्यवर्ग एवोपान्त्यहत एकेनैव स्थानेनापकृष्टः स्यात्\Dn{} उपान्त्यस्यैव त्रिष्वप्येकेन स्थानेन न्यूनत्वं नेतरयोः\Dn{} सदृशावन्त्याङ्कावेव हीतरौ\Dn{} ततस्तयोर्घातादन्त्याङ्कहतादेकेनैव स्थानेनोपान्त्यहतस्य न्यूनत्वं स्यादिति निर्णीयते\Dn{}}
\Row{\PrEn{G022}{22}\Mk{mG05.64}{71}{71}{0}{0}The place meant by “then the lower digit’s square multiplied by 3 times the highest digit” is likewise just one below the place meant by “then its square multiplied by 3 times the lower digit.” That is because the square of the next lower digit is two places below the square of the highest digit. And the highest digit itself has not moved down. So it is right to put this in the first non-cube place, with one place between it and the cube place. The third term thus rightly goes one place below the second. The cube of the next lower digit goes just one place below that in turn. For there are two places between the cube of the highest digit and the cube of the next lower digit.}{स्थाप्यो घनोऽन्त्यस्य ततोऽन्त्यवर्ग आदित्रिनिघ्न इत्युक्तस्य स्थानात् तत आदिवर्गस्त्र्यन्त्याहत इत्युक्तस्य स्थानमप्येकेनैव स्थानेनापकृष्टं स्यात्\Dn{} \PrSa{G022}{22}अन्त्यवर्गादुपान्त्यवर्गस्य स्थानद्वयापकृष्टत्वात्\Dn{} अन्त्याङ्कस्य चापकर्षाभावात्\Dn{} तस्माद् घनस्थानादेकान्तरिते अघने प्रथम एव तत्स्थापनं युक्तम् इत्येषु तृतीयस्यापि द्वितीयादेकान्तरितत्वं युक्तम्\Dn{} तत उपान्त्यघनस्याप्येकान्तरितत्वमेव\Dn{} अन्त्याङ्कघनात् स्थानद्वयान्तरितत्वाद् उपान्त्यघनस्य\Dn{}}
\Row{\Mk{mG05.70}{0}{0}{15}{15}But how can there be two places between the cubes of neighboring digits? Here is why. Set down the highest digit three times, each time in its own place, and multiply the three copies together. The place number of the cube is exactly 3 times the digit’s place number minus 2. For when you multiply two digits set down with their place values, all that doubles is the number of their zeros. It is not the highest place number that doubles. You put the zeros of one factor below the zeros of the other, and the product of the digits goes right in the digit place above the zeros. Since the highest place itself is not doubled, the place number of the product is 1 less than twice the original place number. When you multiply by the third factor, again you put only its zeros below. You do not move the digit you already multiplied up an extra place, so you put the new product right there. Each of the two multiplications therefore comes out one place short. So when you multiply three equal factors together, the highest place number is 2 less than 3 times the place number of a factor.}{कथं पुनर्निरन्तराङ्कयोर्घनयोरन्तरं स्थानद्वयं स्यात्\Dn{} उच्यते\Dn{} अन्त्याङ्कस्य त्रिषु स्थानेषु स्थापितस्येतरेतरं हनने तत्स्थानसङ्ख्यायास्त्रिगुणाया द्व्यूनैव घनस्थानसङ्ख्या स्यात्\Dn{} यतः स्थानाङ्कयोर्घाते तयोरङ्कयोर्यावन्ति शून्यानि तान्येव द्विगुणानि स्युः\Dn{} न पुनश्चरमस्य स्थानस्य द्विगुणत्वम्\Dn{} यतस्तच्छून्यानामध इतरस्यापि शून्यानि स्थापयित्वा शून्योपरि स्थिताङ्कस्थान एव तद्धतिः स्थाप्यत इत्यन्त्यस्थानस्य द्विगुणत्वाभावाद् द्विगुणस्थानादेकोनत्वं घातस्थानस्य\Dn{} पुनस्तृतीयहननेऽपि तच्छून्यानामेवाधःस्थापनं न पुनः पूर्वं गुणितोऽङ्क उत्कृष्यत इति तत्रैव तद्घातः स्थाप्यत इति\Dn{} संवर्गयोर्द्वयोरप्येकैकोनत्वात्\Dn{} सदृशत्रयसंवर्गे संवर्ग्यस्थानात् त्रिगुणाद् द्व्यूनत्वमन्त्यस्थानस्य\Dn{}}
\Row{So there are two places between the cubes of the highest digit and the next lower digit. Both are called non-cube places, because neither can be used to set down a cube. The same goes for digits farther down, one place at a time: their cube places have two places between them too. The rule does hold, then: in each group of three places, only the first is a cube place and the others are non-cube places. This is why the cube of the highest digit, its square times the next lower digit, the square of the next lower digit times the highest digit, and the cube of the next lower digit each go one place below the one before. Likewise, starting at the low end, the cube of the first digit, the product of its square and the second digit, and the rest each go one place higher than the preceding term.}{ततोऽन्त्योपान्त्यघनयोरन्तराले द्वे स्थाने स्तः\Dn{} ते उभे अप्यघनाख्ये\Dn{} घनस्थापनायोगात्\Dn{} एवं ततोऽप्येकैकोनानाम् अङ्कानां घनस्थानानि द्व्यन्तराणि स्युः\Dn{} ततः स्थानत्रिकेषु प्रथममेव घनस्थानम् अन्ये चाघने इति नियमोऽस्त्येव\Dn{} एवमन्त्यघनस्य तद्वर्गोपान्त्यघातस्य उपान्त्यवर्गान्त्याङ्कघातस्योपान्त्यघनस्य च क्रमादेकैकोनस्थानत्वं युक्तमिति\Dn{} एवमाद्याङ्कघनतद्वर्गद्वितीयाङ्कघातादीनामप्याद्यात् प्रभृत्येकैकस्थानोत्कर्षो विज्ञेयः\Dn{}}
\HeadD{Splitting squares and cubes into parts}
\Row{But how do we know that this gives the same number as multiplying the equal factors together? To see why, look at what happens when you square in parts. When you square in parts, the square has four pieces, because both the multiplicand and the multiplier are split in two. Two pieces are the squares of the parts. There are also two products. He will say later on:}{कथं पुनरत्र सदृशानामितरेतरं गुणने च सङ्ख्यासाम्यं स्यादिति\Dn{} तद्युक्तिः खण्डवर्गद्वारा निरूप्या\Dn{} खण्डवर्गे हि वर्गस्य चत्वारः खण्डाः स्युः\Dn{} गुण्यगुणकयोरुभयोरपि द्वेधा खण्डनात्\Dn{} तत्र खण्डयोर्वर्गौ द्वौ\Dn{} घातावपि द्वौ\Dn{} वक्ष्यति च~—}
\VerseQ{From the square of the sum subtract the sum of the squares. Half of what is left is the product of the two factors. \Src{\emph{Āryabhaṭīya} 2.23}}{“सम्पर्कस्य हि वर्गाद् विशोधयेदेव वर्गसम्पर्कम्\Dn{}\\ यत्तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम्\DDn{}”}
\Row{\PrEn{G023}{23}Here the “sum” is one quantity. Its two parts are the other two. When you subtract the “sum of the squares” from the “square of the sum,” the square of the whole quantity, two pieces are gone: the squares of the two parts. The remainder you halve has two pieces too. That makes four pieces. Half of what is left is just the product of the two parts. That is what he says: “Half of what is left is the product of the two factors.” In the product each of the two is a multiplier with respect to the other, which is why he calls them both “factors.” It means that half is to be taken as the product of the two parts.}{इति\Dn{} तत्र सम्पर्क एको राशिः\Dn{} तत्खण्डावितरौ\Dn{} तत्र सम्पर्कस्य कृत्स्नस्य राशेर्वर्गाद् वर्गसम्पर्के विशोधिते खण्डवर्गौ द्वौ भागावपास्तौ स्तः\Dn{} शिष्टस्यार्धे च द्वौ भागौ\Dn{} \PrSa{G023}{23}एवं चत्वारः खण्डाः\Dn{} तत्र शेषस्यार्धं तयोः खण्डयोर्घात एव\Dn{} तदुक्तं— यत्तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम् इति\Dn{} संवर्गे द्वयोरपीतरेतरापेक्षया गुणकारत्वात् तौ गुणकारावुक्तौ\Dn{} अर्धं तयोः खण्डयोः संवर्गं विद्यादित्यर्थः\Dn{}}
\Row{Once you have split the square into four this way, it is easy to see that if you multiply each of the four pieces by the original number, their sum is still the cube. A cube is just a square multiplied by its own root. Even when you multiply the four pieces separately by the root and add them up, you are still multiplying the whole square by the whole root:}{इत्युक्तखण्डवर्गन्यायेन वर्गं चतुर्धा विभज्य चतुर्णां मूलराशिना गुणनेऽपि तदैक्यं घनतुल्यं स्यादित्येतत् सुगमम्\Dn{} यतो वर्ग एव तन्मूलहतो घनः\Dn{} चतुरः खण्डान् पृथक् पृथङ् मूलेन निहत्य योजनेऽपि कृत्स्नस्य वर्गस्य कृत्स्नेन मूलेन हननं स्यादिति,}
\VerseQ{Or write the multiplicand down once for each part of the multiplier, one copy below another, multiply by those parts, and add. \Src{\emph{Līlāvatī}}}{“गुण्यस्त्वधोऽधो गुणखण्डतुल्य-\\ स्तैः खण्डकैः सङ्गुणितो युतो वा\Dn{}”}
\Row{That rule says the same thing. Just as the multiplicand and the multiplier in a square are equal, so all three factors in a cube are equal. Split them in the same way and see what happens. Of the four pieces of the square, two are squares and two are products. Multiply each pair by both parts. That gives eight pieces. Multiply the square of the smaller part by that same part and you get the cube of the smaller part. The same goes for the square of the larger part when multiplied by the larger part itself. So two of the pieces are accounted for by their respective cubes alone.}{इत्यनेनाप्युक्तम्\Dn{} यथा वर्गे गुण्यगुणकयोस्तुल्यता एवं घनेऽपि त्रयाणां तुल्यतया खण्डनं कृत्वा निरूप्यम्\Dn{} तत्र वर्गस्य चतुर्षु खण्डेषु यौ द्वौ वर्गात्मकौ यौ च संवर्गात्मकौ तौ द्विकावपि द्वाभ्यां खण्डाभ्यां गुणनीयौ\Dn{} तत्राष्टौ खण्डाः स्युः\Dn{} तत्राल्पखण्डवर्गस्य तत्सदृशेन गुणने अल्पखण्डघनतुल्यत्वं स्यात्\Dn{} एवं महतो वर्गस्य स्वसदृशखण्डगुणनेऽपि\Dn{} एवं द्वौ खण्डौ तत्तद्घनेनैव परिगृहीतौ स्याताम्\Dn{}}
\Row{Among the other six pieces are the two squares of the parts, each multiplied by the other part, since the cubes of those parts do not account for them. The cubes, after all, account only for the squares multiplied by their own parts, not for the squares multiplied by the other parts.}{ये पुनरितरे षट् खण्डास्तेषु द्वौ खण्डवर्गावितरखण्डहतौ तयोर्घनेनापरिगृहीतत्वात्\Dn{} स्वसदृशखण्डहतावेव हि घनेन परिगृहीतौ\Dn{} नेतरखण्डहतौ\Dn{}}
\HeadD{Counting the mixed products}
\Row{Now the square of the smaller part multiplied by the other part is just the product of the two parts multiplied by the smaller part. Changing the order of multiplication does not change the result. Whether you first multiply the smaller part by the larger and then by the smaller, or first multiply the smaller part by itself and then by the larger, the result is the same. Here too, multiplying the product by the smaller part gives just the square of the smaller part multiplied by the other. In multiplying the product by the smaller part, all that changes is the order: you multiply the smaller by the larger, then by another copy of the smaller. So one piece is just the product multiplied by the smaller part. And the square of the larger part multiplied by the smaller is just the product of the two multiplied by the larger. So the product of the two parts multiplied by the smaller, and that product multiplied by the larger, make two pieces.}{तत्राल्पखण्डवर्ग इतरखण्डहतः खण्डयोर्घातोऽल्पखण्डहत एव\Dn{} गुणने क्रमभेदेन फलभेदाभावात्\Dn{} प्रथम मल्पखण्डं महता खण्डेन हत्वा पुनरल्पेन च हते, प्रथममल्पखण्डं स्वसदृशेन हत्वा महता च हतेऽपि फलसाम्यं स्यात्\Dn{} अत्रापि संवर्गस्य चाल्पखण्डहननेऽल्पखण्डवर्ग इतरखण्डहत एव स्यात्\Dn{} घाते पुनरल्पेन हन्यमानेऽपि क्रमभेद एव स्याद् अल्पं महता हत्वा स्वसदृशेन हन्यत इति\Dn{} तस्माद् घात एवाल्पखण्डहत एकः खण्डः\Dn{} महतो वर्गोऽल्पेन हतश्च द्वयोर्घातो महता हत एव\Dn{} तस्मात् खण्डयोर्घातोऽल्पेन हतो महता हतश्च द्वौ खण्डौ\Dn{}}
\Row{\PrEn{G024}{24}Of the four pieces still left, two are also equal to the product multiplied by the smaller part. For of the pieces of the square, only the two equal to the product are still left. The other two, once multiplied by the whole number, have been accounted for by the cubes of the parts and by the product multiplied by each part. So each of the two products that remain must be multiplied by the whole number. If you follow the principle of multiplication by parts, multiplying separately by the two parts and adding the results, that accounts for the remainder too. So take the product and multiply it by each of the two parts separately. There are two copies of the product multiplied by the smaller part and two multiplied by the larger part. We have already accounted for one of each kind.}{ये पुनश्चत्वारोऽवशिष्टास्तेष्वप्यल्पखण्डहतघाततुल्यौ द्वौ\Dn{} यतो वर्गस्य खण्डेषु घाततुल्यौ द्वावेव खण्डाववशिष्टौ\Dn{} इतरयोः कृत्स्नराशिना हतयोः खण्डघनाभ्यां खण्डहतघाताभ्यां च परिगृहीतत्वात्\Dn{} \PrSa{G024}{24}तत्र शिष्टौ घातौ कृत्स्नेन राशिना हन्तव्यौ\Dn{} तत्र खण्डगुणनन्यायेन खण्डाभ्यां पृथक् पृथक् सङ्गुणय्य संयोजने क्रियमाणे शेषश्च परिगृहीत एव स्यात्\Dn{} तत्र घातस्य द्वाभ्यां खण्डाभ्यां पृथक् पृथग् गुणनं कार्यम्\Dn{} तत्राल्पखण्डेन हतौ घातौ द्वौ\Dn{} महता खण्डेन च हतौ द्वौ\Dn{} तत्तुल्यावेव च पूर्वमपि परिगृहीतौ\Dn{}}
\Row{So triple the product multiplied by the smaller part. Do the same for the product multiplied by the larger. Or just triple the square of the smaller part multiplied by the larger part, and the square of the larger part multiplied by the smaller. That is because we have shown that the square of a part multiplied by the other part equals the root of that square multiplied by the product of the parts. You can also do the tripling on the square itself. As we said, changing the order of multiplication does not change the result.}{एवमल्पेन खण्डेन हतो घातस्त्रिगुणीकार्यः\Dn{} महता खण्डेन हतश्च\Dn{} यद्वा अल्पखण्डवर्गो महता खण्डेन हत एव वा त्रिगुणीकार्यः\Dn{} महाखण्डवर्गोऽल्पखण्डहतश्च\Dn{} खण्डवर्गस्येतरखण्डहतस्य तद्वर्गपदात्मकखण्डस्य घातहतस्य च तुल्यत्वस्योपपादितत्वात्\Dn{} गुणनमपि वर्ग एव वा कार्यम्\Dn{} गुणने क्रमभेदेन फलभेदाभावस्योक्तत्वात्\Dn{}}
\Row{So if you multiply the square of the smaller part by 3 and by the larger part, you account for three of the eight pieces. You get three more by multiplying the square of the larger part by 3 and by the smaller part. The cubes of the parts account for two more. That accounts for all eight pieces and gives you the whole cube. So when he says, “Put down all of these: the cube of the highest digit, then its square multiplied by 3 times the lower digit, then the lower digit’s square multiplied by 3 times the highest digit, and then the cube of the lower digit,” there are four places to fill, and three pieces go in each of the two non-cube places. In the cube places go the two pieces equal to the cubes of the parts. This shows that you get the same result as when you cube by multiplying the equal factors together.}{तस्मादल्पवर्गे त्रिभिर्हते महता च हतेऽष्टसु त्रयः खण्डाः परिगृहीताः स्युः\Dn{} महतो वर्गेऽपि त्रिभिरल्पेन च हते त्रयः\Dn{} खण्डघनाभ्यामपि द्वौ\Dn{} एवमष्टानां खण्डानां परिग्रहेण घनः कृत्स्न एव सम्पद्यते\Dn{} तस्मात् ‘स्थाप्यो घनोऽन्त्यस्य ततोऽन्त्यवर्गः आदित्रिनिघ्नस्तत आदिवर्गस्त्र्यन्त्याहतः आदिघनश्चे’ति चतुर्षु स्थानेषु स्थाप्येषु अघनयोः स्थानयोस्त्रयस्त्रयः खण्डाः स्थाप्यन्ते\Dn{} घनस्थानयोश्च खण्डघनतुल्यौ इत्यन्योन्यहनने घनीकरणेऽपि फलसाम्यं सिद्धम्\Dn{}}
\Row{\PrEn{G025}{25}Now split the number in two, taking the highest two digits as one part and what remains as the other. Cube the two parts, and multiply 3 times the square of each by the other part. Then split the part made up of the highest two digits into two, one for each place. When you cube these two parts, you set their cubes at either end and, in the two places between, put 3 times the square of each multiplied by the other part. The cube of the highest two digits is thus laid out over four places. That accounts for the cube of the part made up of the highest two digits, one of the two parts we started with. Now from the other part take just the digit that is below those two and highest among the rest. Set out separately the cubes of this digit and of the part made up of the highest two digits, as well as the products made with the tripled squares of the two parts. That gives the cube for three places. The cube of the two-place part has already been accounted for. Triple its square and multiply by the other part, triple the square of the other part and multiply by the higher two-place part, and put down the cube of the other part. That gives you the cube of the three-place number. Keep taking the next lower place on its own. The cubes of that part and of the part you have already cubed, together with the products of 3 times the square of each by the other part, account for the cube of the whole number. That shows very clearly why the rule for the cube works.}{अत्रान्त्योपान्त्याङ्कद्वयमेकः खण्डः शेषोऽन्य इति द्वेधा विभज्य खण्डयोरुभयोर्घनीकरणं त्रिघ्नखण्डवर्गयोः खण्डान्तरहननं च कार्यम्\Dn{} तत्राप्यन्त्योपान्त्याङ्कद्वयात्मकः खण्डः स्थानविभागेन द्वौ खण्डौ क्रियेते\Dn{} तयोः खण्डयोर्घननेऽपि तयोर्घनयोस्तन्मध्ये च त्रिगुणवर्गयोर्मिथो हतयोः स्थानद्वये स्थापनादन्त्योपान्त्याङ्कघनः स्थानचतुष्कगतः\Dn{} एवं प्रथमं कल्पितयोः खण्डयोरन्त्योपान्त्यात्मकस्य खण्डस्य घनः परिगृह्यते\Dn{} इतरखण्डादप्यनयोरधोगतं तेषु चोर्ध्वगतमङ्कं पृथग् गृहीत्वा तस्य चान्त्योपान्त्याङ्कद्वयखण्डस्य च घनौ, घातहतौ त्रिगुणखण्डवर्गौ च विभज्य स्थानत्रयघनः सम्पाद्यते\Dn{} तत्र स्थानद्वयात्मकस्य खण्डस्य घनः पूर्वमेव परिगृहीतः\Dn{} ततस्तद्वर्गे त्रिगुणितेऽन्येन च हतेऽन्यवर्गे च त्रिगुणीकृतेऽन्त्येन स्थानद्वयेन च हते इतरखण्डस्य घने च स्थापिते स्थानत्रयं घनीकृतं स्यात्\Dn{} एवं पुनःपुनरपि तत्तदधोगतं स्थानं पृथगादाय तत्खण्डस्य घनीकृतखण्डस्य च घनाभ्यां त्रिघ्नवर्गेतराभ्यासाभ्यां च कृत्स्नस्य घनः परिगृह्यते\Dn{} \PrSa{G025}{25}इति घनस्य युक्तिरतिविशदं प्रदर्शिता\Dn{}}
\HeadD{Cutting a cube into pieces}
\Row{You can show the very same reasoning with a figure. Take a solid figure with 12 equal edges. Make cuts in three directions, dividing the edges alike, and separate the eight pieces to show them. I will show you with an example. Take a solid with 12 edges, measuring 9 in width, length, and thickness. Of an edge of length 9, take one part to be 4. The other is 5. Start at a corner touching the ground and mark off 4 cubits along each of its three edges. When you cut the solid at those marks, you get eight pieces.}{एषैव क्षेत्रकल्पनयापि प्रदर्श्या\Dn{} तद्यथा~— समद्वादशाश्रस्य कस्यचिद् घनक्षेत्रस्याश्राणां तुल्यतया त्रेधा खण्डनं कृत्वा अष्टौ खण्डाः पृथक्कृत्य प्रदर्श्याः\Dn{} तच्चोदाहरणपुरःसरं प्रदर्शयिष्यामः\Dn{} तत्र नवविस्तृतिदीर्घपिण्डे द्वादशाश्रे तावत् प्रदर्श्यते\Dn{} तत्र नवसङ्ख्यस्य बाहोश्चतुस्सङ्ख्य एकः खण्डः\Dn{} इतरः पञ्चसङ्ख्यः\Dn{} तत्र भूस्पृष्टादेककोणात् प्रभृति त्रिष्वप्यश्रेषु हस्तचतुष्कमितेऽङ्कं कृत्वा विभक्ते सत्यष्टौ खण्डाः स्युः\Dn{}}
\Row{Two of them have 12 equal edges. One measures 4 cubits in width, length, and thickness. The other measures 5 cubits in width, length, and thickness. It occupies the upper corner opposite that first corner. Of the six pieces left, one lies above the 4-cubit piece, and two touch the ground, right up against its sides. These three have the same size and shape. The other three too have the same shape as one another. One is the remaining piece on the ground, and the other two lie above the two pieces at the sides. The remaining solid with 12 edges, the one measuring 5 cubits, does not touch the ground. The one lying flat among those three supports it:}{तत्र द्वौ समद्वादशाश्रौ\Dn{} तयोरेकश्चतुर्हस्तविस्तृतिदीर्घपिण्डः\Dn{} इतरः पञ्चहस्तविस्तृतिदीर्घपिण्डः\Dn{} स चान्यकोणप्रतियोग्यूर्ध्वकोणगतः\Dn{} शिष्टेषु षट्सु खण्डेषु चतुस्सङ्ख्यस्योर्ध्वगत एकः इतरौ भूस्पृष्टौ तन्निरन्तरपार्श्वगतौ च इत्येतत्त्रयं समपरिमाणं समाकारं च\Dn{} इतरत्त्रयमपीतरेतरं समाकारं तेष्ववशिष्टभूगत एकः, पार्श्वगतयोरुपरिभागावितरौ\Dn{} अवशिष्टः पञ्चहस्तो द्वादशाश्रा न भूस्पृष्टः\Dn{} तेषु शयानः खण्डस्तस्याधारः\Dn{}}
\VerseQ{You can see the reason when a solid with 12 equal edges is cut in three directions. To lay out the cuts, draw two lines on the top.}{“समद्वादशबाहौ तु विभक्ते च घने त्रिधा\Dn{}\\ युक्तिर्बोध्या विभागाय पृष्ठे रेखाद्वयं लिखेत्\DDn{}}
\VerseQ{\Mk{mG05.173}{72}{72}{0}{0}One runs east to west and the other south to north. Set the first as far in from the north as the smaller part, and as far in from the south as the larger part.}{पूर्वापरायतं ह्येकमन्यद् याम्योत्तरायतम्\Dn{}\\ अल्पखण्डान्तरे सौम्याद् याम्याच्च महदन्तरे\DDn{}}
\VerseQ{Do the same from the west and east edges, respectively. Draw lines on the four side faces at a height equal to the smaller part.}{तथैव प्रत्यगश्राच्च प्रागश्राच्च यथाक्रमम्\Dn{}\\ अल्पखण्डोच्छ्रिते रेखाः कुर्यात् पार्श्वचतुष्टये\DDn{}}
\VerseQ{\Mk{mG05.175}{73}{73}{0}{0}Cut along those lines and you get eight pieces. The cube of the smaller part is the solid with 12 edges on the ground in the northwest.}{विदारिते च तैर्मार्गैरष्टौ खण्डा भवन्ति हि\Dn{}\\ अल्पखण्डघनो वायौ भूगतो द्वादशाश्रकः\DDn{}}
\VerseQ{East of it, south of it, and above it are three equal pieces. Two are as high as the smaller part, and the other is as high as the larger part.}{ततः प्राग्याम्ययोः खण्डावूर्ध्वगश्च समास्त्रयः\Dn{}\\ अल्पखण्डोच्छ्रिती द्वौ तु महाखण्डोच्छ्रितिः परः\DDn{}}
\VerseQ{\Mk{mG05.177}{74}{74}{0}{0}The piece at the upper southeast corner is the cube of the larger part. One piece lies below it and another on its north side.}{ऊर्ध्वभागेऽग्निकोणे यः खण्डः स महतो घनः\Dn{}\\ तदधोगत एकः स्यादुदक्पार्श्वगतः परः\DDn{}}
\VerseQ{A third lies on its west side, and these three are equal to one another. None of these six pieces has 12 equal edges.}{प्रत्यक्पार्श्वगतोऽन्यश्च त्रय एते मिथः समाः\Dn{}\\ षडेतेनैव खण्डाः स्युः समद्वादशबाहवः\DDn{}}
\VerseQ{\PrEn{G026}{26}That is because the two parts are unequal. If they were equal, the edges would be equal. But even in a solid whose 12 edges are not all equal, opposite sides have equal areas.}{\PrSa{G026}{26}खण्डयोः समताभावात् तत्समत्वे समा भुजाः\Dn{}\\ विषमे द्वादशाश्रेऽपि पार्श्वयोस्तु मिथः समम्\DDn{}}
\VerseQ{So do the top and the bottom. Thus among the six face areas there are three kinds, with equal areas in each pair of opposite faces.}{फलमूर्ध्वमधश्चापि षट्सु पृष्ठफलेषु तु\Dn{}\\ मिथः प्रतिदिशोस्तुल्यं त्रिविधं स्यात् फलं ततः\DDn{}}
\VerseQ{Take the width, length, and thickness two at a time: the area is just the product of the pair. For the top and bottom it is the product of the width and length.}{विस्तारायामपिण्डेषु वध एव द्वयोर्द्वयोः\Dn{}\\ विस्तारायामयोर्घात उपरिष्टात्तलेऽपि च\DDn{}}
\VerseQ{The product of the width and height gives the area of the two shorter sides. The product of the length and height gives the area of the two longer sides.}{विस्तारोच्छ्रितिघातः स्याद्ध्रस्वयोः पार्श्वयोर्द्वयोः\Dn{}\\ आयामोच्छ्रितिघातः स्याद् दीर्घयोः पार्श्वयोर्द्वयोः\DDn{}}
\VerseQ{Multiply any one of the three areas by the remaining dimension and you have the volume. Now use this to find the volumes of the three equal pieces mentioned earlier.}{त्रिष्वेकमितरेणापि हतं घनफलं भवेत्\Dn{}\\ तदत्र त्रिषु तुल्येषु पूर्वोक्तेषु घनाप्तये\DDn{}}
\VerseQ{In each of the three, multiply the square of the smaller part by the larger part. Look at the face where each piece fits against the cube of the smaller part.}{महता हन्यतेऽल्पस्य वर्गः खण्डस्य च त्रिषु\Dn{}\\ अल्पखण्डघनेनैषां सह सन्धीयते तु यः\DDn{}}
\VerseQ{The area of that face equals the square of the smaller part. So multiply it by the larger part to get the volume of each piece.}{भागस्तत्फलमल्पस्य वर्गतुल्यं यतस्ततः\Dn{}\\ महता हन्यते तत्तद्घनात्मकफलाप्तये\DDn{}}
\VerseQ{The three pieces that fit against the cube of the larger part and against these pieces are as thick as the smaller part. Their width and length, on the other hand,}{महतश्च घनेनैभिः सन्धीयन्ते त्रयोऽपि ये\Dn{}\\ पिण्डेऽल्पखण्डतुल्यास्ते विस्तारायामयोः पुनः\DDn{}}
\VerseQ{are equal to the larger part. So its square multiplied by the smaller part gives the volume of each, and 3 times that gives their total.}{खण्डेन महता तुल्यास्तद्वर्गेऽल्पहते ततः\Dn{}\\ प्रत्येकं स्यात् फलं तेषां त्रिघ्नं समुदितं भवेत्\DDn{}}
\VerseQ{So the six pieces divide into two groups, with each set of three taken together. The cube is the sum of the two squares, each multiplied by 3 and by the other part, and the two cubes of the parts.}{एवं द्वेधा विभागोऽत्र षट्सु चैकीकृते त्रिके\Dn{}\\ वर्गौ त्र्यन्यहतौ खण्डघनौ यौ तद्युतिर्घनः\DDn{}}
\HeadD{Finding the cube by rearrangement}
\VerseQ{\Mk{mG05.189}{0}{0}{16}{16}Cubing in parts like this helps you see why the cube rule works. Or else multiply the number by both parts and by 3, and add the sum of the cubes of the parts.}{घनयुक्त्युपयोगी स्यादेष खण्डघनस्त्विह\Dn{}\\ खण्डाभ्यां वा हतो राशिस्त्रिघ्नः खण्डघनैक्ययुक्\DDn{}}
\VerseQ{To see why that works too, take the two sets of three equal pieces and join one piece from each, pair by pair.}{इत्येतद्युक्तयेऽप्यत्र तुल्ययोस्त्रिकयोर्द्वयोः\Dn{}\\ एकैकं पृथगादाय संश्लिष्टे यत् त्रिकद्वयम्\DDn{}}
\VerseQ{Each pair has the thickness of the smaller part, the width of the larger part, and the length of the whole number. There are three such pairs.}{अल्पखण्डसमं पिण्डे विस्तारे महता समम्\Dn{}\\ कृत्स्नेन राशिना तुल्यमायामे तत्त्रयं त्विह\DDn{}}
\VerseQ{\PrEn{G027}{27}So the number is multiplied by the smaller part, then by the larger, and then by 3. The other two of the eight give the sum of the cubes.}{\PrSa{G027}{27}अल्पखण्डहतो राशिर्भूयोऽपि महता हतः\Dn{}\\ त्रिघ्नश्च स्याद् घनैक्यं च भवेदष्टासु च द्वयम्\DDn{}}
\VerseQ{\Mk{mG05.193}{0}{0}{17}{17}Or multiply together the number, the number less an amount of your choice, and the number plus that amount, and add the number times the square of the chosen amount. You can see why this gives the cube when you divide the figure in two this way.}{इष्टोनयुग्राशिवधो वेष्टवर्गघ्नराशियुक्\Dn{}\\ इति द्वेधा विभक्तेऽत्र क्षेत्रे युक्तिः स्फुरेद् घने\DDn{}}
\VerseQ{Cut the solid at the chosen distance. Take the piece you cut off and attach it to what is left, at just one of its two sides that measure the number less the chosen amount.}{इष्टभागे विदार्यैतं खण्डमादाय योजयेत्\Dn{}\\ शिष्टेनेष्टोनतुल्येऽस्य पार्श्वयोः क्वचिदेव च\DDn{}}
\VerseQ{Along one side its length is now the number plus the chosen amount. Its width in one part is still the number less the chosen amount.}{राशिनेष्टयुतेन स्यादायामोऽस्यैकपार्श्वगः\Dn{}\\ विस्तारोऽपीष्टहीनेन राशिनैव समः क्वचित्\DDn{}}
\VerseQ{Where you attached the piece, the width is the larger one. Cut off the bit that sticks out there and set it apart.}{यत्रैष निहितः खण्डस्तत्र स्यान्महता समः\Dn{}\\ विस्तारः शिखरे तस्मिन् खण्डयित्वा पृथक्कृते\DDn{}}
\VerseQ{This leaves a piece as wide as the number less the chosen amount, as long as the number plus it, and exactly as thick as the whole number.}{इष्टोनराशिना तुल्यो विस्तारस्तद्युतेन च\Dn{}\\ आयामे राशिना पिण्डे कृत्स्नेनैव समो ह्ययम्\DDn{}}
\VerseQ{The other piece, which you set apart, has a height equal to the number and a width and a length both equal to the chosen amount. Here are the volumes of the two:}{खण्डः पृथक्कृतोऽन्यो यः स च राशिसमोच्छ्रितिः\Dn{}\\ विस्तारायामयोरिष्टतुल्यं घनफलं द्वयोः\DDn{}}
\VerseQ{For the piece whose width and length are the number minus and plus the chosen amount, and whose height equals the number, take the product of those dimensions. For the other piece, multiply the square of the chosen amount by the number.}{इष्टोनयुक्तविस्तारदैर्घ्यो राशिसमोच्छ्रितिः\Dn{}\\ यस्तत्र तद्वधोऽन्यत्र राशिनेष्टकृतिर्हता\DDn{}}
\VerseQ{That is how cutting up the figure shows why the cube rule works.}{एवं क्षेत्रविभागेन घनयुक्तिरिहोदिता\Dn{}”}
\Row{Where do we use this, then? For the most part, what is taught in the chapter on mathematics comes into use in the rule that teaches the Sines. I will show how this is used when I explain that rule, in the discussion of Sines.}{इति\Dn{} क्व पुनरस्योपयोगः\Dn{} ज्यार्धोपदेशसूत्रे हि प्रायेण गणितपादोक्तानामुपयोगः\Dn{} तदुपयोगं तद्व्याख्याने ज्याप्रकरणे दर्शयिष्यामः\DDn\,५\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pG06}{6. The area of a triangle and the volume of a pyramid}{Verse 6}{The area of a triangle and the volume of a pyramid}{आर्या ६}{त्र्यश्रफलं षडश्रिघनफलं च}
\Row{Now, as he takes up the circle to show the reasoning for all the figures, he first gives the principle of the pyramid with six edges, which he will need for that:}{अथ वृत्तमवगाह्याशेषक्षेत्रयुक्तीः प्रदर्शयिष्यंस्तदुपयोगिषडश्रक्षेत्रन्यायं प्रथमं दर्शयति—}
\VerseA{\Lat{tribhujasya phalaśarīraṃ samadalakoṭībhujārdhasaṃvargaḥ\\\relax ūrdhvabhujātatsaṃvargārdhaṃ sa ghanaḥ ṣaḍaśrir iti}\Mk{mG06.2}{75}{77}{0}{0}The area of a triangle is the product of the upright that its two halves share and half its side. Half the product of this and the upright that rises from it is the solid with six edges.}{त्रिभुजस्य फलशरीरं समदलकोटीभुजार्धसंवर्गः\Dn{}\\ ऊर्ध्वभुजातत्संवर्गार्धं स घनः षडश्रिरिति\DDn\,६\DDn{}}
\Row{\PrEn{G028}{28}Here by “triangle” he means an equilateral triangle. It is the upright of just such a triangle that serves in dividing the circle into six. He also has in mind a connection in the order of the topics: once the area of the square and the volume of the cube have been shown, it is the turn of the triangle and the pyramid with six edges. What the verse means is that the area of the triangle is just the product of “the upright that its two halves share” and “half its side.”}{इति\Dn{} अत्र त्रिभुजमिति समत्रिभुजं विवक्षितम्\Dn{} तस्यैवोर्ध्वभुजाद्वारा वृत्तस्य षोढा विभाग उपयोगात्\Dn{} समचतुरश्रघनक्षेत्रयोः फलप्रदर्शनानन्तरं त्र्यश्रषडश्रघनयोः फलप्रदर्शनं प्राप्तावसरमित्ययं बाह्योऽपि संबन्धो विवक्ष्यते\Dn{} \PrSa{G028}{28}यः समदलकोटीभुजार्धसंवर्गस्तद्धि त्रिभुजस्य फलशरीरमित्यर्थः\Dn{}}
\Row{Do it like this. Cut the equilateral triangle along the upright that its two halves share, then take one piece, turn it the other way, and fit it to the other. Do it so that the upper side, too, is equal to half the ground. The other two sides are each equal to the shared upright, so the length is the shared upright and the width is half the side. Their product, then, gives the area of the triangle.}{तद्यथा— समत्र्यश्रं त्वेतत् समदलकोटिमार्गेण विभज्य एकं भागमादाय व्यत्ययेनान्येन सन्दध्यात्\Dn{} यथोपरिबाहुरपि भूम्यर्धतुल्यः स्यात्\Dn{} इतरौ च समदलकोटीतुल्यौ तदायामविस्तारौ समदलकोटीभुजार्धतुल्यौ\Dn{} ततस्तयोः संवर्गस्तत्फलतुल्यः स्यादिति\Dn{}}
\Row{But how do we find the upright that the two halves share? By the principle he will give later, I say: “The square of the base plus the square of the upright is the square of the hypotenuse.” That is already hinted at in the way he speaks of an upright and a side here.}{कथं पुनरिह समदलकोट्यानयनम्\Dn{} ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः स’ इति वक्ष्यमाणन्यायेनेति ब्रूमः\Dn{} तच्चेह कोटीभुजाशब्दाभ्यामेव सूचितम्\Dn{}}
\Row{In a triangle the upright is the line from where two sides meet to the nearest point on the third side. The two pieces of the side it cuts are the bases. Here, in an equilateral triangle, each half of the side is one of the two equal bases. But in any triangle the two right triangles within it have the very same upright. That is why he calls the upright common to both halves the upright “that its two halves share.”}{त्र्यश्रे बाहुद्वययोगादितरभुजासन्नप्रदेशावधिका या रेखा सा कोटिः\Dn{} तच्छिन्नाया भुजायाः खण्डौ च तद्बाहू\Dn{} समत्र्यश्रे त्वत्र भुजार्धे एव दलयोस्तुल्ये भुजे\Dn{} कोटिः पुनः सर्वत्रापि त्र्यश्रे तद्गतावान्तरजात्यत्र्यश्रयोस्तुल्यैव\Dn{} अतोऽत्रोभयोर्दलयोः साधारणी कोटिः समदलशब्देनोच्यते\Dn{}}
\Row{So we have two figures, each half a rectangle, of the same shape and the same size. The other two sides, each spanning the distance between the tips of a base and an upright, are their hypotenuses. The hypotenuse and the base are known, and from them we have to find the unknown upright. This is what the rule applies to: “The square of the base plus the square of the upright is the square of the hypotenuse.” Add the square of the base and the square of the upright, and you get the square of the hypotenuse. It follows, too, that if you subtract the square of either the base or the upright from the square of the hypotenuse, the square of the other is left. So here, when the square of the base is subtracted from the square of the hypotenuse, the remainder is the square of the upright. Its square root is the upright.}{एवमिदमर्धायतचतुरश्रं क्षेत्रद्वयं तुल्याकारं समपरिमाणं च\Dn{} भुजाकोट्यग्रान्तरावगाढावितरौ बाहू च तत्कर्णौ\Dn{} तत्र कर्णश्च बाहुश्च ज्ञातौ ताभ्यामिहाज्ञाता कोटिरानेया\Dn{} तद्विषयं चेदं सूत्रं ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः स’ इति\Dn{} यश्च भुजावर्गः यश्चैव कोटीवर्गः तौ समुच्चितौ कर्णवर्गः स्यात्\Dn{} कर्णवर्गाद् भुजाकोट्योरन्यतरस्य वर्गेऽपनीते इतरवर्गः शिष्यत इत्येतच्चेह सिद्धम्\Dn{} तेनात्र कर्णवर्गाद् भुजावर्गेऽपनीते यः शेषः स कोटिवर्गः\Dn{} ततस्तन्मूलं कोटिरिति\Dn{}}
\HeadD{When the sides are unequal}
\Row{All this is the same in a triangle with unequal sides. But there is no rule in that case that the base has to be half the side. The bases of the two pieces are unequal there. Even so, you can find them by the same principle of base, upright, and hypotenuse.}{एतत्सर्वं विषमत्र्यश्रेऽपि समानम्\Dn{} किन्तु तत्र भुजार्धमेव भुजेति न नियमः\Dn{} उभयोरवान्तरखण्डयोरतुल्ये एव हि तत्र भुजे\Dn{} तथापि तद्बाहू भुजाकोटिकर्णन्यायेनैव सेत्स्यतः\Dn{}}
\Row{\Mk{mG06.32}{78}{78}{0}{0}Here is how. The upright is the same on both sides. Add its square to the square of either base, and you get the square of the corresponding hypotenuse. So the squares of the two bases differ by exactly the same amount as the squares of the two hypotenuses. It is the difference between the squares of the bases that makes the squares of the hypotenuses differ. Nothing else does. For the other part, the square of the upright, is the same on both sides. So this much we know: the squares of the sides of the triangle that serve as hypotenuses differ by just as much as the squares of the ground segments that serve as bases.}{तद्यथा— यतः कोटिरुभयत्रापि समाना\Dn{} ततस्तद्वर्ग एव स्वस्वभुजावर्गे क्षिप्ते स्वस्वकर्णवर्गः स्यादिति\Dn{} भुजयोः कर्णयोरपि तुल्यमेव वर्गान्तरमपि\Dn{} कर्णवर्गभेदस्य भुजावर्गभेद एव कारणम्\Dn{} न पुनरन्यश्च\Dn{} कोटिवर्गस्येतरभागस्योभयत्रापि साम्यात्\Dn{} तस्मात् कर्णात्मकयोस्त्र्यश्रबाह्वोः आबाधात्मकयोर्भुजाख्ययोर्भूमिखण्डयोश्च वर्गान्तरं तुल्यमित्येतावज्ज्ञातम्\Dn{}}
\Row{\PrEn{G029}{29}What we do not yet know is how much that difference is. We also know the sum of the bases of the two smaller triangles. For the side called the ground is given in the problem itself. The sum of the bases is equal to the ground. After all, it is the two pieces of the ground that serve as bases. Here it is only the difference between the squares of the bases that is unknown, since the problem itself specifies the hypotenuses as sides of the triangle. So the difference between the squares of the hypotenuses can be found. And we know that this is also the difference between the squares of the ground segments, so the difference between the squares of the bases can be found as well.}{न पुनस्तत् कियदिति\Dn{} अवान्तरखण्डभुजायोगश्च ज्ञातः\Dn{} भूम्याख्याया भुजायाश्चोद्देशकेनैवोक्तत्वात्\Dn{} \PrSa{G029}{29}भूमितुल्यो हि बाहुयोगः\Dn{} तस्या एव खण्डयोर्बाहुत्वात्\Dn{} तत्र भुजावर्गान्तरमेवाज्ञातं कर्णयोरुद्देशकेनैव बाहुत्वेनोद्दिष्टत्वात्\Dn{} तद्वर्गान्तरमपि ज्ञेयम्\Dn{} तत्तुल्यत्वं चावगतं भूमिखण्डवर्गयोरिति भुजावर्गान्तरमपि ज्ञेयम्\Dn{}}
\Row{\Mk{mG06.47}{0}{0}{18}{18}How to find it is just what is stated here: “In a triangle, multiply the sum of the two sides by their difference.” For the difference of the squares is equal to the product of the sum and the difference. And Bhāskara says:}{तदानयनमेवात्रोक्तं~— ‘त्रिभुजे भुजयोर्योगस्तदन्तरगुण’ इति\Dn{} योगान्तरघाततुल्यं हि वर्गान्तरम्\Dn{} तच्चाह भास्करः~—}
\VerseQ{\Mk{mG06.50}{0}{0}{19}{19}Add the square of the difference of two quantities to twice their product, and you get the sum of their squares. Now take the product of their sum and their difference:}{“राश्योरन्तरवर्गेण द्विघ्ने घाते युते तयोः\Dn{}\\ वर्गयोगो भवेदेवं तयोर्योगान्तराहतिः\DDn{}}
\VerseQ{that gives the difference of their squares. A discerning person should know this in every case. \Src{\emph{Līlāvatī}}}{वर्गान्तरं भवेदेवं ज्ञेयं सर्वत्र धीमता\Dn{}”}
\HeadD{Making a rectangle from the difference}
\Row{But how do we know that multiplying the sum of two quantities by their difference gives the difference of their squares? The reasoning can be shown in two ways, by arithmetic alone and by constructing a figure. A drawing will make it clear.}{इति\Dn{} कथं पुनरिदमवसीयते— द्वयो राश्योर्योगस्तदन्तरेण गुणितस्तयोर्वर्गान्तरं स्यादिति\Dn{} अस्य युक्तिश्चोभयथा प्रदर्श्या गणनन्यायमात्रेण क्षेत्रकल्पनया च\Dn{} तत्र छेद्यके वैशद्यं स्यात्\Dn{}}
\Row{Take a square whose four sides are each the larger quantity in length, and remove a square whose sides are each the smaller quantity. The figure left is neither a square nor a rectangle. What shape is it, then? Start at one corner of the larger figure and mark off the smaller quantity on each of the two sides that meet there. Run strings into the figure from those marks and put a point where they meet. How do we know that they meet at a fixed point? If the two strings are straight, they meet at a fixed point. And we know they are straight because the distance between the edge of the large figure and the string stays the same from foot to top. The two lines that end at the crossing of the strings are two sides of the smaller figure. Its other two sides are equal to them.}{तद्यथा~— महतो वर्गात् तत्तुल्यचतुर्बाहोः क्षेत्रादल्पतुल्यबाहुके समचतुरश्रेऽपनीते यच्छिष्टं क्षेत्रं तन्न समचतुरश्रं नचाप्यायतचतुरश्रम्\Dn{} कथंभूतं तर्हि तत् क्षेत्रम्\Dn{} महतः क्षेत्रस्यैककोणाद् अल्पराशितुलितान्तरे तत्कोणस्पृष्टयोरुभयोरपि बाह्वोरङ्कं कृत्वा ताभ्यां सूत्रे क्षेत्रान्तर्नीत्वा तद्युतौ च बिन्दुं कुर्यात्\Dn{} कथं तद्युतेर्नियतदेशत्वम्\Dn{} सूत्रयोः ऋजुत्वे नियतदेशैव युतिः\Dn{} ऋजुत्वं च महाक्षेत्रगताश्रस्य सूत्रस्य चान्तरालस्यापादतलमस्तकं तुल्यत्वादेव सिद्धम्\Dn{} तत्र ये तत्सूत्रयोगान्ते रेखे ते एवाल्पस्य क्षेत्रस्य द्वे पार्श्वे\Dn{} इतरे च तत्तुल्ये\Dn{}}
\Row{Take away that inner figure, measured off by the distances from the corner to the two marks, and the shape left is neither kind of quadrilateral. So make a rectangle out of that very figure and work out its area. For that area is the difference of the squares. To put it together, follow one of the lines inside the larger figure and extend it past the crossing as far as the opposite side. Take the piece you cut off and fit it to the end of the other piece, so that only the length increases. The length is now the sum of the quantities, and the width is their difference. So the difference of their squares, the area of that rectangle, is exactly the product of their sum and their difference. And working backward, you can see that dividing the difference of the squares by the sum of the quantities gives their difference.}{कोणाङ्कद्वयान्तरमिते तस्मिन्नवान्तरक्षेत्रे विनाशिते या तद्विवरस्याकृतिः तस्या उभयविधचतुरश्रत्वं न स्यात्\Dn{} ततस्तेनैवायतचतुरश्रं सम्पाद्य तत्फलं निरूप्यम्\Dn{} तत्फलं हि वर्गान्तरमिति\Dn{} तदेकीकरणं च महाक्षेत्रस्यान्तर्गतरेखामार्गेण तद्युतेर्बहिरपि महाक्षेत्रेतरबाहुपर्यन्तं रेखां कृत्वान्यत् क्षेत्रं निष्कृष्य तदग्रे सन्धायायाममेव वर्धयेत्\Dn{} तथा सति राशियोगतुल्य आयामः, तदन्तरतुल्यो विस्तारः, इति राशियोगान्तरयोर्घात एव तत्फलात्मकवर्गान्तरमपि तयोरिति तद्वैपरीत्येन वर्गान्तरं राशियोगेन हृत्वा लब्धमेव राश्योरन्तरमिति च ज्ञेयम्\Dn{}}
\Row{\PrEn{G030}{30}\Mk{mG06.69}{0}{0}{20}{20}That is why he says “divided by the ground.” Here the quotient is the difference between the ground segments, and the ground itself is their sum. So add the quotient to the ground and halve it: that gives the larger ground segment. Subtract the quotient from the ground and halve it: that gives the smaller one. Adding the difference to the smaller segment makes it equal to the larger. So the ground with that difference added is twice the larger segment, and half of that is the larger segment alone. When you subtract the difference, the larger segment becomes equal to the smaller. The result is twice the smaller segment, so halving it gives the smaller segment. That is the operation for finding the bases in an unequal triangle.}{अत उक्तं भुवा हृत इति\Dn{} अत्र लब्धमाबाधान्तरम् आबाधायोगश्च भूरेव\Dn{} तस्माद् भुवि तल्लब्धं क्षिप्त्वार्धिते महत्याबाधा स्यात्\Dn{} \PrSa{G030}{30}भुवो लब्धं त्यक्त्वार्धितेऽल्पा च\Dn{} तत्राबाधयोरल्पस्यापि महत्या तुल्यत्वमल्पे स्वमहदन्तरयोगेन क्रियते\Dn{} ततस्तद्युक्ताया भुवो द्विगुणमहाबाधातुल्यत्वात् तदर्धं केवला महत्याबाधा स्यात्\Dn{} अन्तरत्यागेन महत्या अप्यल्पतुल्यत्वे द्विगुणाल्पतुल्यत्वं स्यादिति तदर्धीकरणेनाल्पाबाधा स्यादिति विषमे भुजाज्ञानोपायभूतं कर्म\Dn{}}
\Row{\Mk{mG06.76}{0}{0}{21}{21}In an equilateral triangle, though, the base is half the side, so there is no need to go to that trouble. This establishes that the upright shared by the two halves is the square root of the difference between the square of the side and the square of half the side.}{समे पुनर्भुजाया बाह्वर्धतुल्यत्वात् न तदर्थं यत्नः कार्यः\Dn{} इति बाहुतदर्धवर्गविवरमूलमेव समदलकोटिरिति सिद्धम्\Dn{}}
\HeadD{Setting up the three strings}
\Row{Now, to show how to find the volume of the pyramid with six edges that goes with the triangle, he gives the second half of the verse: “Half the product of this and the upright that rises from it is the solid with six edges.” Half the product of the rising upright and the area of the triangle is the solid with six edges. That is, it is the volume of the pyramid with six edges. But how do we find the rising upright here? By the principle of the lines to the crossing. He will give the rule for finding those lines:}{अथ तद्गतषडश्रक्षेत्रफलानयनायोत्तरार्धमाह~— ऊर्ध्वभुजातत्संवर्गार्धं स घनः षडश्रिरिति\Dn{} इति\Dn{} ऊर्ध्वभुजायास्त्र्यश्रफलस्य च संवर्गस्य यदर्धं स षडश्रिघनः\Dn{} षडश्रिक्षेत्रगतं घनफलमिति यावत्\Dn{} कथं पुनरिहोर्ध्वभुजानयनम्\Dn{} सा पुनः पातरेखान्यायेन सेत्स्यति\Dn{} वक्ष्यति च पातरेखानयनम्~—}
\VerseQ{\Mk{mG06.85}{79}{79}{0}{0}Multiply the two sides by the length and divide by their sum: these are its lines to the crossing. \Src{\emph{Āryabhaṭīya} 2.8}}{“आयामगुणे पार्श्वे तद्योगहृते स्वपातरेखे ते\Dn{}”}
\Row{What exactly is a line to the crossing? Here is the answer. Just as we drew a string from one corner here, draw a string from each of the other two corners. Where the three come together is called the “crossing.” For that is where they all cross. The two lines that run from it are the “lines to the crossing.”}{इति\Dn{} केयं पातरेखा नाम\Dn{} उच्यते\Dn{} यथेहैककोणात् सूत्रप्रसारणमुक्तम्, एवमन्याभ्यामपि कोणाभ्यां सूत्रद्वये प्रसारिते यस्त्रयाणां योगः स्यात् स पात इत्युच्यते\Dn{} तेषां सम्पातरूपत्वात्\Dn{} ततः प्रवृत्ते ये रेखे ते पातरेखे\Dn{}}
\Row{\Mk{mG06.92}{80}{80}{0}{0}To show where those two lines end and the rest of it, we need to set up an irregular quadrilateral inside an equilateral triangle. How? All three sides are equal. Set one of them north to south, and put the point where the other two sides meet, one from each end, due east of its midpoint. The north–south side is called the ground. The string let fall from where the other two sides meet is the perpendicular. It is the upright common to the two triangles whose bases are the halves of the ground.}{कियत्पर्यन्ते पुनस्ते इत्यादिप्रदर्शनाय समत्र्यश्रान्तर्भूतं विषमचतुरश्रं कल्पनीयम्\Dn{} कथम्\Dn{} समेषु त्रिष्वपि बाहुष्वेको याम्योत्तरायतः तदग्राभ्यां प्रवृत्तयोरितरयोर्योगस्तन्मध्यात् प्राग्दिशि कल्प्यः\Dn{} तत्र दक्षिणोत्तरायतास्य भूम्याख्या\Dn{} इतरबाहुयोगाद् अवलम्बितं सूत्रं लम्बः\Dn{} स च भूम्यर्धभुजकयोः साधारणी कोटिः\Dn{}}
\Row{The line from the north end of the ground to the middle of the southern side is also equal to the perpendicular. In either case the line spans the distance from where two sides meet to the middle of the opposite side. Likewise, the line spanning the distance from the south end of the ground to the middle of the left side is the same length. So there are three lines equal to the upright that the two halves share.}{भूमेरुदगग्रात् प्रभृति दक्षिणबाहुमध्यान्तं या रेखा सापि लम्बतुल्या\Dn{} बाहुद्वययोगप्रतिभुजमध्यान्तरालावगाढत्वेनाविशेषात्\Dn{} एवमेव दक्षिणाग्रात् प्रभृति सव्यभुजामध्यान्तरालावगाढस्यापि तत्तुल्यत्वम्\Dn{} एवं समदलकोटीतुल्यास्तिस्रो रेखाः स्युः\Dn{}}
\Row{The irregular quadrilateral formed by these lines has the very same ground as the triangle. Its face, though, is half as long as its ground, since the face is the line between the midpoints of the two sides. The ground of the piece of the triangle above the face is equal to the face of the quadrilateral below it, because they are one and the same. But how is it half the ground of the whole triangle? The left and right sides above the face are half the corresponding sides of the whole triangle, and since the triangle is equilateral, its ground is equal to its sides as well.}{आभिर्यद् विषमचतुरश्रमुत्पद्यते, त्र्यश्रभूमिरेव तस्यापि भूमिः\Dn{} मुखं तु भूम्यर्धतुल्यं, यतो बाहुद्वयमध्यान्तरालं मुखम्\Dn{} मुखादूर्ध्वगतो यस्त्र्यश्रभागः तद्भूमितुल्यं हि तदधोगतचतुरश्रमुखम् एकत्वादेवोभयोः\Dn{} कथं पुनस्तस्य भूम्यर्धसाम्यम्\Dn{} ऊर्ध्वगतसव्येतरभुजयोः कृत्स्नत्र्यश्रगतसव्येतरभुजार्धतुल्यत्वात् समत्र्यश्रत्वाच्च भुवोऽपि भुजासाम्यात्\Dn{}}
\Row{\PrEn{G031}{31}\Mk{mG06.107}{81}{81}{0}{0}Picture this figure inside a circle. For it is with the circle in view that he is showing the lines to the crossing and the rest. So carry the three strings let fall from the corners right across to the far side of the circumference. The halves of those strings, running from the crossing to the circumference, serve as spokes. This is how the circle is divided into six. The idea is to show how the divisions for the Sines are made on a circle set up like this. Now the crossing itself is the center of the circle. It is also the middle of the triangle in every direction. For the three corners are all equally far from it, and so are the midpoints of their respective sides.}{\PrSa{G031}{31}क्षेत्रं चैतद् वृत्तान्तर्भूततया कल्प्यम्\Dn{} वृत्तं प्रस्तुत्य हि पातरेखादिकं प्रदर्श्यते\Dn{} तेन कोणावलम्बितसूत्रत्रयं वृत्तापरपरिध्यन्तं नेयम्\Dn{} सम्पातात् प्रभृति वृत्तपर्यन्तं यानि तेषामर्धानि तान्यरस्थानीयानि च\Dn{} एवं षडश्रत्वं वृत्तस्य सम्पाद्यते\Dn{} तथाभूतेऽस्मिन् वृत्ते ज्याछेदविधानं प्रदर्शनीयमित्यभिप्रायः\Dn{} तत्र तत्संपात एव वृत्तकेन्द्रम्\Dn{} स एव त्र्यश्रस्यापि समन्तान्मध्यम्\Dn{} यतस्ततः कोणत्रयमितरेतरं तुल्यं स्वबाहुमध्यान्तरालत्रयं च\Dn{}}
\HeadD{Where the three strings meet}
\Row{But what keeps the crossings of the strings, taken two at a time, from being in different places, so that there is no point where all three meet? Here is the answer. From any point on the string let fall from the top corner, the two ends of the ground are equally far away. To begin with, the two ends of the ground are equally far from its midpoint. And that is just where the perpendicular falls, since this triangle is equilateral. Otherwise the left and right sides would no longer be equal. In that case the two ground segments would not be equal either.}{कथं पुनस्तेषु सूत्रेषु द्वयोर्द्वयोः सम्पाता नानादेशगता न स्युः, येन त्रयाणां सन्निपातो न स्यात्\Dn{} उच्यते\Dn{} ऊर्ध्वकोणावलम्बितसूत्रस्यावयवभूतात् तत्तत्प्रदेशाद् भूम्यग्रद्वयं तुल्यान्तरं स्यात्\Dn{} तथाहि—भूम्यर्धात् तावत् तदग्रद्वयं तुल्यान्तरालम्\Dn{} लम्बश्च तत्रैव पतति समत्र्यश्रत्वादस्य\Dn{} इतरथा सव्येतरबाह्वोः समत्वमेव हीयेत\Dn{} तथा सत्याबाधे अपि न तुल्ये\Dn{}}
\Row{To show this, take two rods as long as the ground, put one end of each at an end of the ground, and bring their tips together. As you bring them together, the two rods have to tilt by the same amount. Otherwise the tip of one would touch the other below its tip. And then the two sides would not be equal either. Besides, the bases of the two halves must be equal because they share an upright and their hypotenuses are equal to one another. That is hinted at in the words “the upright that its two halves share.” So in an equilateral triangle the two ends of the ground are equally far from where the perpendicular crosses it.}{तत्प्रदर्शनाय भूमितुल्ये द्वे शलाके भूम्यग्रस्पृष्टैकाग्रे विन्यस्य तयोः शिरसोः सन्धानं कार्यम्\Dn{} एवं सन्धीयमानयोस्तयोर्नमनमुभयोरपि तुल्यमेव स्यात्\Dn{} इतरथैकस्याग्राद् अध एवान्यस्याग्रसंस्पर्शः\Dn{} तथा तद्बाह्वोरपि तुल्यत्वमेव न स्यात्\Dn{} किञ्च दलयोरुभयोः कोटिसाम्यादेव भुजासाम्यमपि सिद्धं तत्कर्णयोश्च मिथस्तुल्यत्वात्\Dn{} तच्च सूचितं समदलकोटीशब्देन\Dn{} तस्माद् भूमिलम्बसम्पाताद् भूम्यग्रे उभे अपि तुल्ये समत्र्यश्रे\Dn{}}
\Row{And from points farther up the perpendicular string, the left and right ends of the ground are still equally far away. For the perpendicular goes straight up with respect to the ground, which lies straight across it. Only if the string leans toward one end would points higher up it be nearer to that end and farther from the other. If it favors neither end, the distances stay equal. In the same way, from every point on the string that touches the middle of the southern side, the two ends of that side are equally far away. And these two strings have to cross somewhere. For how could the string that starts from the left end of the ground reach the middle of the southern side without meeting the string that runs up from the middle of the ground? The string inclines away from the left side, so the line that ends at the midpoint has to lean farther over than the one that ends at the corner.}{तथा लम्बसूत्रोपरिभागेभ्यश्च भूमेः सव्याग्रं दक्षिणाग्रं च तुल्यमेव स्यात् समोर्ध्वगतत्वाल्लम्बस्य भूम्यपेक्षया समतिर्यक्त्वात्\Dn{} अग्रयोरन्यतरप्रावण्ये सत्येव तदूर्ध्वावयवेष्वेकाग्रस्य सन्निकर्ष इतराग्रस्य विप्रकर्षश्च स्यात्\Dn{} उदासीनत्वे पुनस्तुल्यत्वमेव स्यात्\Dn{} एवं दक्षिणबाहुमध्यस्पृष्टे सूत्रेऽपि सकलावयवेभ्यो दक्षिणसूत्राग्रद्वयविप्रकर्षौ मिथस्तुल्यावेव स्याताम्\Dn{} एतयोः संपातश्च क्वचिदवश्यंभावी\Dn{} यतो भूमिसव्याग्रात् प्रवृत्तं भूमध्यादूर्ध्वतः प्रवृत्तं सूत्रमप्राप्य कथं दक्षिणबाहुमध्यं प्राप्नोति\Dn{} सव्यभुजातः प्रावण्यादेवास्य सूत्रस्य प्रावण्यमेव हि युक्तमग्रावधिकान्मध्यावधिकस्य\Dn{}}
\Row{\PrEn{G032}{32}So all three corners are equally far from where the two strings cross. For anywhere on the upright string the two ends of the ground have to be equally far away. And anywhere on the string touching the middle of the southern side, the two ends of the southern side have to be equally far away too. So where the two strings meet, the distances to the ends of the ground are equal, and so are the distances to the ends of the southern side. Now the lower end of the southern side and the southern end of the ground are in exactly the same place. So the other ends of those two sides are at equal distances from the crossing. In this way, all three corners are equally far from the crossing of those two strings.}{तस्मात् तयोः सम्पातात् कोणत्रयमपि तुल्यम्\Dn{} यत ऊर्ध्वसूत्रे सर्वत्र भूम्यग्रद्वयस्य तुल्यतया भाव्यम्\Dn{} दक्षिणभुजामध्यस्पृष्टेऽपि सर्वत्र दक्षिणभुजाग्रयोर्विप्रकर्षस्यापि तुल्यतया भाव्यम्\Dn{} \PrSa{G032}{32}तस्मात् सूत्रद्वयसंयोगे भूम्यग्रयोर्दक्षिणभुजाग्रयोश्च तुल्यत्वमेव स्यात्\Dn{} दक्षिणभुजाधोग्रस्य भूमिदक्षिणाग्रस्य चैकत्रैवावस्थानम्\Dn{} अतः संपातात् तुल्यान्तरे एव तयोरितराग्रे\Dn{} एवं कोणत्रयस्यापि तद्द्वयसंपातात् तुल्यत्वम्\Dn{}}
\Row{By the very same principle, the string that goes to the middle of the left side comes to the crossing of the other two. For from every point along it, too, the upper and lower ends of that side are equally far away. So the crossing of the three strings is in the middle of the figure.}{अनेनैव न्यायेन सव्यभुजामध्यगतमपि सूत्रमितरयोः संयोग एव सम्पतति\Dn{} तत्प्रदेशेष्वपि सर्वत्र तदूर्ध्वाधोग्रयोः साम्यात्\Dn{} तस्मात् सूत्रत्रयसम्पातः क्षेत्रमध्यगः\Dn{}}
\HeadD{Finding the lines to the crossing}
\Row{Of the string called the perpendicular, we are finding just two parts here: the one from the crossing of the three strings down to the middle of the ground, and the one from the crossing up to the middle of the face. Both are called “lines to the crossing.” When he says, “Multiply the two sides by the length and divide by their sum: these are its lines to the crossing,” the line that touches the ground belongs to the ground and the one ending at the middle of the face belongs to the face. Each line belongs to its own side. By “their sum” he means the two sides added together. Not the sum of all three quantities. Nor the sum of either side and the length. There is no need to add all three, since two quantities are enough to make a sum. And that would mean supposing more than we need to.}{तत्र लम्बाह्वयसूत्रस्य सूत्रत्रयसम्पातादधोगतो यो भागो भूमध्यान्तः यश्चोर्ध्वगतो मुखमध्यान्तः तावेवेहानीयेते\Dn{} तदुभयमपि पातरेखाख्यम्\Dn{} ‘आयामगुणे पार्श्वे तद्योगहृते स्वपातरेखे ते’ इति या भूमिस्पृष्टा पातरेखा सा हि भूसम्बन्धिनी मुखमध्यान्ता च मुखसम्बन्धिनीति तयोः स्वभूते ते\Dn{} तद्योगशब्देन च पार्श्वद्वयैक्यमुच्यते\Dn{} न पुनस्त्रयाणां योगः\Dn{} नापि पार्श्वयोरन्यतरस्यायामस्य च योगः\Dn{} योगस्य द्वाभ्यामेव कृतार्थत्वात् त्रयाणां योगो निरस्यते\Dn{} कल्पनागौरवाच्च\Dn{}}
\Row{Multiply each of the two sides, distinct from the length, by the length and divide by their sum. What you get are their respective lines to the crossing. That is, multiply the side called the ground by the length and divide by the sum of ground and face: that is the line to the crossing that touches the ground. Multiply the face by the length and divide by the same sum: that is the line to the crossing that belongs to the face. What is the proof here? This calculation is a rule of three. And he will state the rule of three:}{आयामेतरभुजयोः ये द्वे पार्श्वे आयामगुणे तद्योगहृते ते स्वस्वपातरेखे स्याताम्\Dn{} आयामगुणं भूम्याख्यं पार्श्वं भूमुखयोगहृतं भूस्पर्शिनी पातरेखा, आयामगुणं च मुखं भूमुखयोगहृतं मुखसम्बन्धिनी चेत्यर्थः\Dn{} कीदृशीहोपपत्तिः\Dn{} त्रैराशिकं हीदं गणितकर्म\Dn{} वक्ष्यति च त्रैराशिकं~—}
\VerseQ{In the rule of three, multiply the fruit by the wish and divide what you get by the measure. That is the fruit of the wish. \Src{\emph{Āryabhaṭīya} 2.26}}{“त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वा\Dn{}\\ लब्धं प्रमाणभजितं तस्मादिच्छाफलमिदं स्यात्\DDn{}”}
\Row{Govindasvāmin explains what this means in his commentary on the \emph{Mahābhāskarīya}. But why call it a rule of three? Here is what it means. When three quantities are brought together to produce a quantity, we give the effect the name of its cause and call that quantity \emph{trirāśi}, “three quantities.” The calculation that has this quantity as its object is \emph{trairāśika}, the rule of three. The three quantities are the measure, the fruit, and the wish. The “measure” is what you point to when you say, “This much was obtained from that.” What was obtained is the “fruit.” The “wish” is what you have in mind when you ask, “How much can I get with this?” What you want to find out is the “fruit of the wish.” So multiply the fruit by the wish and divide by the measure. That gives the fruit of the wish.}{इति\Dn{} अस्यार्थो गोविन्दस्वामिना महाभास्करीयभाष्ये प्रदर्शितः\Dn{} कथमिदं त्रैराशिकं नाम\Dn{} इदमिह त्रैराशिकं~— त्रयो राशयः समाहृताः कारणं यस्य स राशिः कार्ये कारणोपचारात् त्रिराशिर्भवति, स प्रयोजनं यस्य तद्गणितं त्रैराशिकम्\Dn{} तत्र प्रमाणं फलमिच्छा चेति त्रयो राशयः\Dn{} तेषु तत् प्रमाणं नाम यत इदं लब्धमिति व्यपदिशति\Dn{} लब्धं तु फलम्\Dn{} यत् पुनरनेन कियल्लभ्यत इतीदमभिधीयते तदिच्छा\Dn{} यच्च पुनर्जिज्ञास्यं तदिच्छाफलं नाम\Dn{} तत्रेच्छाहतं फलं प्रमाणेन विभजेत् तदेच्छाफलावाप्तिरिति\Dn{}}
\Row{\PrEn{G033}{33}Here too the measure is the sum of the two sides. The fruit is the length. In one case the wish is the ground. In the other it is the face. If a distance between these two strings equal to the sum of ground and face gives a perpendicular equal to the length, how much do you get from a distance equal to the ground? That gives the line to the crossing for the ground. And how much do you get from a distance equal to the face? That gives the other line.}{इहापि पार्श्वद्वययोगः प्रमाणम्\Dn{} आयामश्च फलम्\Dn{} भूमिरेकत्रेच्छा\Dn{} इतरत्र च मुखम्\Dn{} यदि भूमुखयोगतुल्येनैतत्सूत्रद्वयविप्रकर्षेणायामतुल्यस्तदवलम्बो लभ्यते, तदा भूमितुल्येन तद्विप्रकर्षेण कियानिति भूमिपातरेखा लभ्यते\Dn{} \PrSa{G033}{33}मुखतुल्येन विप्रकर्षेण कियानिति चान्या\Dn{}}
\Row{But where in this figure do we actually find the two strings a distance apart equal to the sum of ground and face, with an upright between them, the perpendicular, equal to the length of the quadrilateral? That is what we need, you say, to establish those two quantities as the measure and the fruit. Both can be seen in this very quadrilateral. How? From the crossing of the three strings, the distance apart on one side is equal to the ground, and the distance apart on the other is equal to the face. So the full distance apart of the two strings cut off by the irregular quadrilateral is precisely the sum of the distances apart in the two parts. And the upright for the two whole hypotenuses is equal to the length.}{क्व पुनरिहानयोः सूत्रयोर्विप्रकर्षो भूमुखयोगतुल्योऽनुभूतः, तन्मध्यगता लम्बाह्वया कोटिश्च चतुरश्रगतायामतुल्या\Dn{} येन तयोः प्रमाणफलयोः सिद्धिरिति चेत्\Dn{} ते चास्मि न्नेव चतुरश्रेऽनुभूते\Dn{} कथम्\Dn{} सूत्रत्रयसंपातात् प्रभृति भूतुल्यस्तद्भागगतो विप्रकर्षः मुखतुल्यश्चेतरभागगतः\Dn{} एवं खण्डद्वयगतौ यौ विप्रकर्षौ तदैक्यतुल्यः खलु विषमचतुरश्रावच्छिन्नयोरेतयोः सूत्रयोः कृत्स्नयोर्विप्रकर्षः\Dn{} तयोः कृत्स्नयोः कर्णयोः कोटिश्चायामतुल्या\Dn{}}
\HeadD{Why the rule of three applies}
\Row{But don’t the figures for the wish and the measure have different shapes? The figure for the measure is a quadrilateral. The other is a triangle. The rule of three applies only when the figures for the wish and the measure have the same shape. There is nothing wrong with that. The two shapes are indeed the same. How can a quadrilateral and a triangle have the same shape?}{नन्वत्रेच्छाक्षेत्रस्य प्रमाणक्षेत्रस्य च तुल्याकारत्वं न स्यात्\Dn{} प्रमाणक्षेत्रं हि चतुरश्रम्\Dn{} त्र्यश्रं चान्यत्\Dn{} तुल्याकारयोर्हीच्छाप्रमाणक्षेत्रयोस्त्रैराशिकं युज्यते\Dn{} नैष दोषः\Dn{} तुल्याकारत्वादेवोभयोः\Dn{} कथं पुनश्चतुरश्रत्र्यश्रयोस्तुल्याकारत्वमुपपद्यते\Dn{}}
\Row{What makes the shape the same is just that the two strings spread apart in the same way. It does not depend on their lying in a circle or a quadrilateral or some other figure. Here the space between the strings really does have the same shape in both parts. For the corresponding stretches of string run in the same directions, and it is their straightness that makes their spread the same. As the two lower stretches that serve as hypotenuses get longer, the distance between them is everywhere the same fraction of their length. That same fraction holds everywhere for the upper stretches. That is the proof of the rule of three.}{सूत्रयोर्विप्रकर्षस्य तुल्यत्वादेव ह्येकाकारत्वम्\Dn{} न पुनर्वृत्तचतुरश्रादिक्षेत्रगतत्वेन\Dn{} अत्र पुनः खण्डयोरुभयोरपि तुल्याकारमेव हि सूत्रविवरम्\Dn{} यतः सूत्रखण्डयोरितरेतरमेकदिग्गतयोर्ऋजुत्वादेव विप्रकर्षसाम्यम्\Dn{} तेन सूत्राधःखण्डयोः कर्णभूतयोर्वर्धमानयोर्यावानंशः सर्वत्र विप्रकर्षः, ऊर्ध्वखण्डयोरपि तावानेव सर्वत्रेति त्रैराशिकोपपत्तिः\Dn{}}
\Row{If this reasoning still does not satisfy a student, show it another way. Extend the two strings down from the ends of the ground so that their full lengths now lie below the crossing, and show the measure and the fruit in the figure extended as a triangle. Now from the crossing onward each string that passes through an end of the ground follows the same line all the way, so the whole thing has one shape. The upright there is just as long as the two lines to the crossing put together. And that is why it is equal to the length of the quadrilateral. How?}{अनया युक्त्याप्यपरितुष्यतः शिष्यस्यैवं वा युक्तिः प्रदर्श्या~— भूम्यग्राभ्यामधः सूत्रद्वयमाकृष्य कृत्स्नमपि सूत्रद्वयं संपातादधोगतं कृत्वा त्र्यश्रतयैव वर्धिते क्षेत्रे प्रमाणफले प्रदर्श्ये\Dn{} तथा सति संपातात् प्रभृति भूम्यग्रद्वयस्पृक् सूत्रद्वयं कृत्स्नमप्येकमार्गगतमिति कृत्स्नस्याप्येकाकारता\Dn{} तत्र पातरेखाद्वयतुल्यैव कोटिः\Dn{} अत एवास्याश्चतुरश्रगतायामतुल्यत्वमपि स्यात्\Dn{} कथम्\Dn{}}
\Row{\Mk{mG06.201}{82}{82}{0}{0}Just as we let a string fall from where the hypotenuses meet to make the upright, so hang strings with weights tied to them from points marked off separately along each hypotenuse, a cubit at a time or in some other unit. The intervals between successive strings will all be equal. For the intervals between the points where they touch the hypotenuse are equal too. And that interval is as long as the upright for a hypotenuse of 1 unit. So the proof of the rule of three is simply that every unit on the hypotenuse has an equal upright.}{यथा कर्णाकारसूत्रयोगादेकं सूत्रं तत्कोट्याकारमवलम्बितम्, एवं कर्णयोरुभयोः पृथक् पृथगेकैकहस्तादितुलितेभ्यः प्रदेशेभ्यो गुरुद्रव्यबद्धानि सूत्राण्यवलम्ब्यन्ताम्\Dn{} तथा तेषां द्वयोर्द्वयोरन्तरालानां तुल्यत्वमेव स्यात्\Dn{} कर्णेऽपि तत्स्पृष्टान्तरालानां तुल्यत्वात्\Dn{} तच्चान्तरालमेकसंख्यस्य कर्णस्य कोट्या तुल्यमिति कर्णगतावयवानां प्रत्येकं तुल्यकोटित्वादेव त्रैराशिकोपपत्तिः\Dn{}}
\Row{\PrEn{G034}{34}The rule applies where the fruit increases in step with the wish and decreases in step with it too. That is hinted at in this very rule: “In the rule of three, multiply the fruit by the wish.” Here is what the wording brings out: take the fruit you have already observed and multiply it by the wish. Only then divide what you get by the measure and take that as the fruit of the wish, either to avoid the error of dropping fractional parts or to make the calculation easier. What order of operations, then, is he ruling out, whether to make the calculation easier or to avoid the error of dropping fractional parts? The very order that comes to us naturally, I say. What, then, is the natural way to do the calculation?}{यत्रेच्छावृद्ध्यनुसारेणैव फलस्यापि वृद्धिः स्यात्, ह्रासानुसारेणैव ह्रासश्च\Dn{} एतदप्यस्मिन्नेव सूत्रे सूचितं ‘त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वे’ति\Dn{} \PrSa{G034}{34}अत्रैवं वचनव्यक्तिः~— तं पूर्वानुभूतं फलराशिमिच्छाराशिना हतं कृत्वा अथ पश्चात् तस्मात् प्रमाणभजितं तदेवेच्छाफलतया गृह्यताम् अवयवोपेक्षादोषपरिहाराय लाघवाय वा क्रियायाः\Dn{} कः पुनरत्र प्रयोगक्रमः क्रियालाघवाय वावयवोपेक्षादोषपरिहाराय वा व्यावर्त्यते\Dn{} अञ्जसा प्राप्त एवेति ब्रूमः\Dn{} कथं पुनराञ्जस्येन सिद्धं कर्म\Dn{}}
\Row{Say we know, from repeated observation or from some other means of knowledge, that this much measure gives this much fruit. Surely the first thing to work out is how much fruit there is for each unit of the same kind as the measure. Anyone can see that the fruit for each unit is the whole fruit divided by the number of units in the measure, provided quantities of the two kinds, measure and fruit, stand in a fixed relation as to size. Without that, you cannot infer one from the other at all, since there is no relation. So because the fruit is the same for all the units, once you know the fruit of one unit, you always multiply it by the wish. That gives you all the fruits of the units in the wish added together, and so you obtain the fruit of the whole wish. This is the order that occurs to everyone of itself.}{एतावतः प्रमाणस्यैतावत् फलमिति यद् भूयोदर्शनेन वा प्रमाणान्तरेण वावगतं, तत्र प्रमाणजातीयव्यक्तीनां प्रत्येकं कियत् फलं स्यादिति हि प्रथमं निरूपयितुं युक्तम्\Dn{} तत्र प्रमाणगता व्यक्तयो यावत्यः स्युः फलस्य तावानेवांशः प्रत्येकं व्यक्तिफलं स्यादित्येतत् सर्वैरपि ज्ञातुं शक्यं, यदि प्रमाणफलजात्योः परिमाणतस्सम्बन्धनियमः स्यात्\Dn{} तदभावे पुनर्नैवैकेनेतरानुमानं शक्यं, सम्बन्धाभावात्\Dn{} तस्माद् व्यक्तीनां सर्वासां फलसाम्यात् ज्ञातमेवैकव्यक्तिफलं सर्वत्रेच्छाराशिना गुणनीयम्\Dn{} तदेच्छागतव्यक्तीनां सर्वासां फलानामैक्यं स्यादिति कृत्स्नस्येच्छाराशेः फलसिद्धिरित्ययं क्रम एव सर्वेषां स्वतः स्फुरति\Dn{}}
\Row{That is exactly why he says to “multiply the fruit by the wish” before you “divide what you get by the measure.” He does not say to divide the fruit by the measure first and multiply by the wish afterward. And it is this very reasoning that the instruction to “multiply the fruit by the wish” is there to bring out. Otherwise, to cover all the cases, it would be enough to say, “Divide the product of the wish and the fruit by the measure.” He says “multiply the fruit by the wish” to rule out multiplying the wish by the fruit. So the verse is meant to show the reasoning behind the rule of three, not just the order of operations. What he shows here, then, is the operation that follows that reasoning. The result would be the same the other way around too. As someone says:}{अत एवोक्तम् इच्छाराशिना फलराशिं हत्वैव प्रमाणराशिना ह्रियताम्\Dn{} न पुनः प्रमाणेन फलराशिं हृत्वा पश्चादिच्छागुणनं क्रियताम्\Dn{} इच्छाराशिना फलगुणनोक्तेश्चैषैव युक्तिः प्रदर्श्या\Dn{} इतरथा विषयव्याप्त्यर्थमिच्छाफलयोर्घातः प्रमाणेन ह्रियताम् इत्येव वक्तव्यम्\Dn{} इच्छायाः फलेन हननस्य व्यावृत्त्यर्थं च फलराशिमिच्छाराशिना हतं कृत्वेत्युक्तम्\Dn{} तस्मात् त्रैराशिकयुक्तिप्रदर्शनपरमिदं सूत्रं, नतु कर्मक्रममात्रप्रदर्शनपरम्\Dn{} तस्माद् युक्त्यनुसारिणः कर्मण एवात्र प्रदर्शनं कृतम्\Dn{} फलसाम्यं पुनरितरथापि स्यात्\Dn{} यथाह कश्चित्~—}
\VerseQ{Multiply the wish by the fruit and divide by the measure. The quotient is the fruit of the wish. That is what is understood by the rule of three.}{“इच्छां फलेन संहत्य प्रमाणेन विभाजयेत्\Dn{}\\ इच्छाफलं भवेल्लब्धमेवं त्रैराशिकं मतम्\DDn{}”}
\Row{So the idea is to show the reasoning itself, even at the cost of narrowing the scope of the wording. That is just what gives it substance. So the rule of three does apply to these two lines to the crossing: the fruits for the wish and for the measure grow and shrink in the same proportion.}{इति\Dn{} एवं विषयसंकोचेनापि युक्तिरेवात्र प्रदर्श्येति भावः\Dn{} अत एव ह्यस्य सारवत्त्वम्\Dn{} तस्मादत्र पातरेखयोर्युक्तमेव त्रैराशिकं, तुल्यवृद्धिह्रासवत्त्वादिच्छाप्रमाणफलयोरिति सिद्धम्\Dn{}}
\HeadD{From the crossing to the height}
\Row{\PrEn{G035}{35}\Mk{mG06.230}{0}{0}{22}{22}Here the upper line to the crossing is \Fr{1}{3} of the length. The other line is twice that, since the ground is twice the face. The length of the quadrilateral here is only half the length of the equilateral triangle. The other half lies in the upper triangle, for the hypotenuse in the whole triangle is twice the hypotenuse in the upper triangle. So divide the lower half of the upright of the whole triangle, the half inside the quadrilateral, into three: the ground’s line to the crossing is equal to two of those parts. It is therefore \Fr{1}{3} of the upright that the two halves share. For when you divide one half into three, you have to divide the other half into three as well. So if you divide the perpendicular into six, four pieces lie between the crossing of the three strings and the corner, and two lie between the crossing and the midpoint of the side. That is how it is divided.}{इह पुनरूर्ध्वगता पातरेखा आयामत्र्यंशतुल्या\Dn{} \PrSa{G035}{35}ततो द्विगुणा चान्या, मुखाद् द्विगुणत्वाद् भुवः\Dn{} समत्र्यश्रगतस्यायामस्यार्धमेवात्र चतुरश्रगतायामः\Dn{} अर्धमूर्ध्वत्र्यश्रगतम्, ऊर्ध्वत्र्यश्रगतकर्णाद् द्विगुणत्वात् कृत्स्नस्य त्र्यश्रकर्णस्य\Dn{} तस्मात् कृत्स्नत्र्यश्रगतकोट्यर्धस्याधोगतस्य चतुरश्रान्तर्भूतस्य त्रेधा विभक्तस्य भागद्वयतुल्या भूसंपातरेखा\Dn{} अतः समदलकोट्याश्च त्र्यंशतुल्या\Dn{} यस्माद् एकस्यार्धस्य त्रेधा विभागे इतरस्यापि त्रेधा विभागः कार्यः\Dn{} तस्मात् षोढा विभक्तस्य लम्बस्य चत्वारः खण्डाः सूत्रत्रयसंपातकोणान्तरगताः, तद्बाहुमध्यान्तरगतौ च द्वाविति विभागः\Dn{}}
\Row{So the piece of the perpendicular below the crossing is \Fr{1}{3} of the whole. Subtract its square from the square of the perpendicular, and what is left is the square of the rising upright. For the ground’s line to the crossing is the base that goes with the upright that rises. And the hypotenuse for these two is as long as the whole perpendicular. But what does this pyramid with six edges look like, the one said to contain a triangle with the rising upright as a leg and an upright equal to the perpendicular as its hypotenuse?}{तस्माल्लम्बस्य त्र्यंशतुल्यः पातादधःखण्डः\Dn{} ततस्तद्वर्गे लम्बवर्गाद् विशोधिते शिष्ट ऊर्ध्वभुजावर्गः\Dn{} ऊर्ध्वभुजायाः कोट्या भुजात्वाद् भूपातरेखायाः\Dn{} तयोः कर्णश्च कृत्स्नलम्बतुल्यः\Dn{} किमाकारं पुनरेतत् षडश्रिक्षेत्रं यद्गतमूर्ध्वभुजासमलम्बकोटिकर्णकं क्षेत्रमुच्यते\Dn{}}
\Row{To show it, stand three straight rods, each as long as a side of the triangle, up at its corners and bring their three tips together on the rising upright. The height at which their three tips meet is the rising upright, and the meeting point must be directly above the crossing of the three strings, since every point on that upright is equally far from the corners. Fill the space inside the rods with clay or the like and smooth off the three outer faces with an adze or a similar tool. There you have the figure with six edges, standing upright.}{तत्प्रदर्शनाय त्र्यश्रबाहुतुल्या ऋज्वीस्तिस्रः शलाकास्तत्कोणेषूर्ध्वायताः कृत्वा तस्यामग्रत्रयं योजयेत्\Dn{} यत्र तासामग्रत्रयं युक्तं यदुत्सेध ऊर्ध्वभुजा, तच्च सूत्रत्रयसंपातात् समोर्ध्वमेव स्यात्, ऊर्ध्वभुजाप्रदेशेषु सर्वत्रापि कोणविप्रकर्षसाम्यात्\Dn{} एवं शलाकान्तर्भागं मृदादिनापूर्य तत्पृष्ठभागत्रयं वास्यादिना समीकुर्यात्\Dn{} एवमिदं षडश्रिक्षेत्रमूर्ध्वायतमवतिष्ठते\Dn{}}
\Row{All six of its edges are equal. For three of the edges are exactly the length of the sides of the triangle. But the rising upright is shorter than those edges, because the edges equal to the sides of the triangle are its hypotenuses. The base and the upright are each shorter than the hypotenuse. For the hypotenuse is the square root of the sum of their squares. But are the edges the only hypotenuses for the rising upright? The three uprights that the two halves of each face share are its hypotenuses as well. So you have to find it both ways.}{तस्याश्राणां षण्णां तुल्यत्वमेव स्यात्\Dn{} यतस्त्र्यश्रबाहुतुल्यान्येव त्रीण्यश्राणि\Dn{} तत ऊर्ध्वभुजा तु तेभ्यो न्यूनपरिमाणैव, बाहुतुल्यानामश्राणां तत्कर्णत्वात्\Dn{} कर्णान्न्यूने एवहि भुजाकोट्यौ\Dn{} यतस्तद्वर्गयोगमूलं कर्णः\Dn{} केवलमश्राणामेवोर्ध्वभुजाकर्णत्वम्\Dn{} समदलकोटयश्च तिस्रस्तत्कर्णा एव\Dn{} तेनोभयथापि तदानयनं कार्यम्\Dn{}}
\Row{First, when the upright shared by the two halves is the hypotenuse, the ground’s line to the crossing is the upright and the rising upright is the base. The reasoning already given establishes this. For the upright shared by the two halves, starting at the midpoint of a side, could not serve as the hypotenuse if it did not go up in line with the tip of the rising upright. So the rising upright is shorter than this hypotenuse too.}{तत्र तावत् समदलकोट्याः कर्णत्वे भूपातरेखैव कोटिः, ऊर्ध्वभुजा च भुजेत्येतत् प्राक्प्रदर्शितयुक्त्यैव सिद्धम्\Dn{} समदलकोट्याः कर्णत्वं च भुजामध्यात् प्रवृत्तायास्त्वस्या ऊर्ध्वभुजाग्राभिमुख्येन समोर्ध्वत्वाभावे न युज्यते\Dn{} अतस्ततोऽपि न्यूनैवोर्ध्वभुजा\Dn{}}
\HeadD{Finding the square of the height}
\Row{\PrEn{G036}{36}First find the square of the upright shared by the two halves. Then find the square of the rising upright. We have already said how to find the square of the upright shared by the two halves. Subtract the square of half the side from the square of the side of the triangle, and just \Fr{3}{4} of the square of the side is left. For the square of the half is \Fr{1}{4} of the square of the whole. And it has been shown that when quantities increase by a factor, their squares increase by the square of that factor. We have also established that the ground’s line to the crossing is \Fr{1}{3} of the shared upright in the base of the solid.}{तत्र प्रथमं समदलकोटीवर्ग आनेयः\Dn{} तत ऊर्ध्वभुजावर्गश्च\Dn{} समदलकोटीवर्गानयनं तावत् पूर्वमेवोक्तम्\Dn{} यतस्त्र्यश्रबाहुवर्गात् तदर्धवर्गेऽपनीते बाहुवर्गपादत्रयमेवावशिष्यते\Dn{} कृत्स्नवर्गादर्धवर्गस्य चतुरंशत्वात्\Dn{} प्रदर्शितं च गुणोत्तरराशिवर्गाणां मूलगुणवर्गगुणोत्तरत्वम्\Dn{} \PrSa{G036}{36}तत्तलगतायाः समदलकोट्यास्त्र्यंशतुल्या भूपातरेखेति च प्रतिपादितम्\Dn{}}
\Row{So its square is exactly \Fr{1}{9} of the square of the shared upright. Take that away from the square of the shared upright, and just \Fr{8}{9} of that square remains. That is \Fr{8}{12} of the square of an edge. For \Fr{1}{12} of the square of the edge and \Fr{1}{9} of the square of the shared upright are equal. Why are they equal? The square of the shared upright is \Fr{3}{4} of the square of an edge, so it is also \Fr{9}{12} of the square of the edge. For \Fr{9}{12} and \Fr{3}{4} are equal. So if you take away \Fr{1}{9} of the shared upright’s square, you take away just \Fr{1}{12} of the edge’s square. Take 1 away from the 9 parts, and just 8 are left. So the square of the rising upright is \Fr{8}{12} of the square of the edge.}{ततस्तद्वर्गो दलकोटिवर्गनवांश एव\Dn{} तस्मिन् दलकोटिवर्गादपनीते दलकोटिवर्गनवांशाष्टकमेवावशिष्यते\Dn{} तच्चाश्रवर्गद्वादशांशाष्टकम्\Dn{} यतोऽश्रवर्गद्वादशांशस्य दलकोटीवर्गनवांशस्य च तुल्यत्वम्\Dn{} कुतस्तयोस्तुल्यत्वम्\Dn{} अश्रवर्गपादत्रयात्मकत्वाद् दलकोटिवर्गस्याश्रवर्गद्वादशांशनवकत्वमपि स्यात्\Dn{} यतो द्वादशांशनवकं च पादत्रयं च तुल्यमेव\Dn{} तस्मात् तन्नवांशेऽपनीते अश्रवर्गस्य द्वादशांश एवापनीतः स्यात्\Dn{} एवं नवभ्य एकस्मिन्नपनीतेऽष्टावेवावशिष्यन्त इत्यश्रवर्गद्वादशांशाष्टकत्वमूर्ध्वभुजावर्गस्य सिद्धम्\Dn{}}
\Row{Then by the rule of three, taking the square of the side of the triangle as the wish, you can find the square of the rising upright as the fruit of the wish. Here the measure is 12 and the fruit is 8. Reduce both by 4 and the measure is just 3 and the fruit 2. Sūryadeva, too, gives this very rule of three:}{ततस्त्रैराशिकेन त्र्यश्रबाहुवर्गेच्छाया इच्छाफलभूतोर्ध्वभुजावर्ग आनेतुं शक्यः\Dn{} तत्र द्वादशकं प्रमाणं फलमष्टसंख्यम्\Dn{} ततस्तयोश्चतुर्भिरपवर्तितयोः त्रिसंख्यकमेव प्रमाणं फलं च द्विसंख्यकम्\Dn{} तदेतत् त्रैराशिकं सूर्यदेवेनाप्युक्तं~—}
\VerseQ{\Mk{mG06.278}{0}{0}{23}{23}Twice the square of the hypotenuse divided by 3 is the square of the rising upright.}{“द्विघ्ना कर्णकृतिर्भक्ता त्रिभिरूर्ध्वभुजाकृतिः\Dn{}”}
\HeadD{Starting from an edge instead}
\Row{If you start from the square of a hypotenuse equal to the side of the triangle and work out the square of the rising upright, you come to just the same thing. Here is how. The hypotenuse running from a corner of the triangle to the tip of the rising upright is as long as a side of the triangle. The distance from the crossing of the three strings to the corner is the shared upright minus the ground’s line to the crossing. That is the upright here. So since this side is the shared upright less \Fr{1}{3} of itself, its square is just \Fr{4}{9} of the square of the shared upright. Take 3, whose square is 9. Take away \Fr{1}{3} of it, and 3 becomes 2, whose square is 4. There is just such a fixed relation in size in every case between the square of the whole quantity and the square of the quantity reduced by \Fr{1}{3}. So the rule of three is right here too. And we have said that the square of the shared upright is \Fr{9}{12} of the square of the hypotenuse.}{इति\Dn{} त्र्यश्रबाहुतुल्यकर्णवर्गादूर्ध्वभुजावर्गानयनमपि निरूप्यमाण एवमेव पर्यवस्यति\Dn{} तद्यथा— तत्र त्र्यश्रकोणादूर्ध्वभुजामस्तकान्तस्त्र्यश्रबाहुतुल्यः कर्णः\Dn{} भूपातरेखोना दलकोटिरेव सूत्रत्रयसंपातकोणान्तरालमितिः\Dn{} सा कोटिः\Dn{} तस्माद् दलकोट्यास्त्र्यंशोनत्वादस्या भुजाया वर्गो दलकोटिवर्गनवांशकचतुष्कतुल्य एव\Dn{} यथा त्रयाणां वर्गान्नवसंख्यात् स्वत्र्यंशोनत्रिकस्य द्विकत्वमापन्नस्य वर्गश्चतुस्संख्यो लभ्यते, एवं सर्वत्रापि कृत्स्नस्य त्र्यंशोनवर्गस्यापि परिमाणतः संबन्धो नियतः\Dn{} तेनेहापि त्रैराशिकं युज्यत एव\Dn{} कर्णवर्गद्वादशांशनवकतुल्यो दलकोटीवर्ग इति चोक्तम्\Dn{}}
\Row{\Mk{mG06.288}{83}{83}{0}{0}So to find the rising upright, the square of the hypotenuse less \Fr{1}{3} is the wish. The measure is 9. How is the rule of three put into words here? It is put like this. If the square of the whole quantity, 9, gives 4 as the square of the quantity less its third, what square of the shared upright less its third do we get from this square of the whole shared upright? That is how you get the square of the rising upright from the square of the hypotenuse.}{तत ऊर्ध्वभुजानयने त्र्यंशोनः कर्णवर्ग इच्छाराशिः\Dn{} नवसंख्यः प्रमाणराशिः\Dn{} कीदृशीह त्रैराशिकवाचोयुक्तिः\Dn{} ईदृशीह त्रैराशिकवाचोयुक्तिः\Dn{} यदि कृत्स्नराशिवर्गेण नवसंख्येन स्वत्र्यंशोनवर्गश्चतुस्संख्यो लभ्यते, तदा कृत्स्नाया दलकोट्या वर्गेणानेन त्र्यंशोनदलकोट्या वर्गः कियानिति कर्णवर्गादूर्ध्वभुजावर्गो लभ्यते\Dn{}}
\Row{\PrEn{G037}{37}Now the square of the shared upright is \Fr{9}{12} of the square of the hypotenuse. Multiply this by 4 and divide by 9, and just \Fr{4}{12} of the square of the hypotenuse remains, which is the square of the upright here. So it is exactly \Fr{1}{3} of the square of the hypotenuse. Subtract it from the square of the hypotenuse and \Fr{2}{3} of that square remains. That is the square of the rising upright. So the result is the same here too. It is the very rule of three stated in “Twice the square of the hypotenuse” and the rest. Its square root is the rising upright. What he means is that half the product of this upright and the area of the triangle stated in the first half of the verse is the volume of the pyramid with six edges.}{तस्माद् दलकोट्या वर्गस्य कर्णवर्गद्वादशांशनवकत्वात् तस्मिंश्चतुर्भिर्हत्वा नवभिर्हृते कर्णवर्गद्वादशांशचतुष्कमेवावशिष्यते, सोऽत्र कोटिवर्गः\Dn{} \PrSa{G037}{37}तस्मात् कर्णवर्गस्य त्र्यंश एव सः\Dn{} तस्मिन् कर्णवर्गादपनीते कर्णवर्गस्य त्र्यंशद्वितयं शिष्यते\Dn{} स चोर्ध्वभुजावर्गः\Dn{} तस्मात् तत्राप्येवमेव\Dn{} द्विघ्ना कर्णकृतिरित्यादिनोक्तमेव त्रैराशिकम्\Dn{} तन्मूलमूर्ध्वभुजा\Dn{} तस्याः पूर्वार्धोक्तत्र्यश्रफलस्य च संवर्गस्यार्धमेतत् षडश्रक्षेत्रघनफलमित्यर्थः\Dn{}}
\Row{\Mk{mG06.301}{84}{84}{0}{0}Why does he give only the volume of the six-edged figure and not mention the figure with nine edges? Because the principle for solids already gives it. For a nine-edged solid, whether regular or elongated, the principle itself tells you that multiplying the area of its corresponding triangle by its height gives the volume. So the verse also hints at this: “the product of this and the upright that rises from it” is itself the volume of the nine-edged figure. When you hear the words “the product of this and the upright that rises from it,” that is what first comes to mind. The idea is that, since half of that has been taken away, the six-edged solid that is left has exactly half the volume.}{कुतो नवाश्रक्षेत्रमनुक्त्वा षडश्रक्षेत्रफलमेवोक्तम्\Dn{} घनन्यायसिद्धत्वात् तस्य\Dn{} समनवाश्रस्यायतनवाश्रस्य वा तत्संबन्धित्र्यश्रफलस्य तदुच्छ्रितिहननेनैव घनफलं स्यादित्येतन्न्यायसिद्धम्\Dn{} तस्मादूर्ध्वभुजातत्संवर्ग एव नवाश्रफलम् इत्येतच्चाप्यनेनैव सूचितम्\Dn{} ऊर्ध्वभुजातत्संवर्गशब्दोच्चारणात् तत्र बुद्धिः प्रथमं प्रसरेत्\Dn{} तस्यार्धस्यापनीतत्वाद् अवशिष्टं षडश्रक्षेत्रमप्यर्धतुल्यमेवेति भावः\DDn\,६\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pG07}{7. The area of a circle and the volume of a sphere}{Verse 7}{The area of a circle and the volume of a sphere}{आर्या ७}{वृत्तफलं गोलघनफलं च}
\Row{Having given the areas of the triangle and the quadrilateral and the volumes of the solids that go with them, he gives the area of the circle and the volume of its solid in the two halves of an āryā:}{एवं त्र्यश्रचतुरश्रयोः फलं तत्संबन्धि घनफलं चोक्त्वा वृत्तक्षेत्रफलं तद्घनफलं चार्यार्धाभ्यामाह~—}
\VerseA{\Lat{samapariṇāhasyārdhaṃ viṣkambhārdhahatam eva vṛttaphalam\\\relax tan nijamūlena hataṃ ghanagolaphalaṃ niravaśeṣam}\Mk{mG07.2}{85}{85}{0}{0}Half the circumference of an evenly round circle, multiplied by half the diameter, is the area of the circle. Multiplied by its own root, this is the volume of the solid sphere, with nothing left over.}{समपरिणाहस्यार्धं विष्कम्भार्धहतमेव वृत्तफलम्\Dn{}\\ तन्निजमूलेन हतं घनगोलफलं निरवशेषम्\DDn\,७\DDn{}}
\Row{And he will tell us what makes it “evenly round”: “The circle is made by turning.” The circle is made by turning. What turns is a \emph{bhrama}, a pair of compasses or the like. You make the circle with that. Or else “by turning” means by the act of turning: you make the circle by turning a pair of compasses or the like.}{इति\Dn{} समपरिणाहं च वक्ष्यति~— ‘वृत्तं भ्रमेण साध्यमि’ति\Dn{} वृत्तं भ्रमेण साध्यम्\Dn{} भ्रमतीति भ्रमः कर्कटादिः\Dn{} तेन वृत्तं साध्यम्\Dn{} यद्वा भ्रामणेन कर्कटादेर्भ्रामणेन वृत्तं साध्यमित्यर्थः\Dn{}}
\Row{But why make it that way? Just let people skilled in painting trace it with the tip of a brush dipped in lampblack or the like. That is how people draw circles in ordinary life, you say. But then it would not be evenly round, since there is nothing to keep it so. When you draw with a rigid pair of compasses or the like, brace one point firmly at the center and turn the other. Then you know for sure that every part of the circumference is equally far from the center. Because the compasses are rigid, their points neither come any closer together nor move any farther apart at any time, so the gap between them stays the same throughout the turn. That is how you know the circle is evenly round.}{किमर्थं पुनरेवं साध्यते\Dn{} कज्जलादिरूषितेन वर्तिकाङ्कुरेणालेखनमात्रेणैव क्रियतां चित्रकर्मकुशलैः\Dn{} एवं हि लोके वृत्तमालिख्यत इति चेत्\Dn{} तत्र न समपरिणाहत्वं स्यात्, तन्नियामकाभावात्\Dn{} दृढेन कर्कटादिनालिख्यमाने तस्यैकमग्रं वृत्तकेन्द्रभाग एव दृढमवष्टभ्येतराग्रभ्रामणे क्रियमाणे परिध्यवयवानां सर्वेषां वृत्तकेन्द्रात् समविप्रकर्षत्वं निर्णीतमेव\Dn{} कर्कटस्य दृढत्वेन कादाचित्कस्य सन्निकर्षस्य विप्रकर्षस्याप्यभावाद् भ्रमतस्तस्याग्रान्तरालस्य सर्वदापि तुल्यत्वमेव स्यात्\Dn{} एवं समपरिणाहत्वनिर्णयः\Dn{}}
\Row{Multiply half the circumference of a circle like that by half the diameter. The result is exactly the area of the circle, no less and no more.}{एवंभूतस्य परिणाहस्यार्धं विष्कम्भार्धेन हन्यात्\Dn{} तत्र यत् फलं तदेव वृत्तफलं, न न्यूनं नाप्यतिरिक्तमिति निर्णीयते\Dn{}}
\HeadD{Turning the circle into a rectangle}
\Row{\PrEn{G038}{38}\Mk{mG07.18}{86}{87}{0}{0}How can we be sure? Here is the answer. All the pieces of the circular figure are needle-shaped: they run from its hub out to broad ends at its rim. Though there is no limit to their number, when you cut them as fine as you need, they are all needle-shaped, since each tip touches the center. Fit them together in pairs, with their broad ends and tips reversed, and every pair will make a rectangle. So the figure made from those pairs will also be a rectangle. Just as a thing comes into being in stages beginning with pairs of atoms, here too we think of the circle as formed from its tiniest pieces joined precisely in pairs.}{कथं निर्णीयते\Dn{} उच्यते\Dn{} वृत्तक्षेत्रावयवाः सर्वे हि सूच्याकाराः, यतस्तन्नाभितः प्रवृत्तास्तन्नेमिपर्यवसानाः पृथ्वग्राः\Dn{} \PrSa{G038}{38}तेषामनन्तत्वेऽपि यावदपेक्षं सूक्ष्मत्वमापाद्य छिद्यमानानां सर्वेषां केन्द्रस्पृष्टाग्रत्वेन हि सूच्याकारता\Dn{} तेषु द्वन्द्वशो व्यस्तमूलाग्रतया संश्लिष्टेषु द्वन्द्वानां सर्वेषामायतचतुरश्रत्वं स्यात्\Dn{} ततस्तैरारब्धं क्षेत्रमप्यायतचतुरश्रं स्यात्\Dn{} यथा द्व्यणुकादिक्रमेण कार्यमारभ्यते, एवमत्राप्यणीयसां तदवयवानां द्वन्द्वशः संहितानामेव वृत्तक्षेत्रारम्भकत्वं कल्प्यते\Dn{}}
\Row{The length is then half the circumference of the evenly round circle. And the width is half the diameter. But isn’t the length of the pieces joined in pairs half the diameter? Then the figure made from them ought to have half the diameter for its length too. No. When they are joined, two sides are long. And two are short. Of the two long sides and the two short sides, the length is that of a long side and the width that of a short one. So the length of the pieces joined in pairs is not half the diameter.}{तथा सति समपरिणाहार्धतुल्यस्तस्यायामः\Dn{} विष्कम्भार्धतुल्यश्च विस्तारः\Dn{} ननु द्वन्द्वशः श्लिष्टानामायामो विष्कम्भार्धतुल्यः\Dn{} ततस्तैरारब्धस्य क्षेत्रस्याप्यायामेन विष्कम्भार्धतुल्येन भाव्यम्\Dn{} नैतदस्ति\Dn{} योगे हि द्वे पार्श्वे दीर्घे\Dn{} द्वे च ह्रस्वे\Dn{} तत्र ये पार्श्वे दीर्घे ये च ह्रस्वे तत्र दीर्घतुल्य आयामः, ह्रस्वतुल्यो विस्तारः\Dn{} तस्मान्न द्वन्द्वशः श्लिष्टानां विष्कम्भार्धतुल्य आयामः\Dn{}}
\Row{The length of the figure made from them, though, is exactly half the circumference. For half the diameter is smaller than half the circumference. And as for its being smaller:}{तदारब्धस्य क्षेत्रस्य पुनः परिणाहार्धतुल्य एवायामः\Dn{} परिणाहार्धाद् विष्कम्भार्धस्य न्यूनत्वात्\Dn{} न्यूनत्वं च~—}
\VerseQ{Four more than 100, times 8, and 62,000 as well: that is close to the circumference of a circle with the diameter 20,000. \Src{\emph{Āryabhaṭīya} 2.10}}{“चतुरधिकं शतमष्टगुणं द्वाषष्टिस्तथा सहस्राणाम्\Dn{}\\ अयुतद्वयविष्कम्भस्यासन्नो वृत्तपरिणाहः\DDn{}”}
\Row{The principle he will give later establishes that. But how does the length come to half the circumference? Because the pieces are joined in pairs with their tips reversed, one half of the circumference goes on one side and the other half goes on the other. That is why the length is half the circumference. Cut the circular figure in two along the diameter. The rim of one half is bow-shaped. When you take both ends of the bow in your hands and straighten it out, the pieces come apart. All their tips had been gathered at the hub of the circle, so as the broad ends are brought into a straight line, gaps are bound to open between the pieces, with none of the pieces of the circle in them. Fit the two halves together to fill those gaps. The idea is that, once you do that, the two halves will have become a rectangle.}{इति वक्ष्यमाणन्यायेन सिद्धम्\Dn{} कथं पुनः परिणाहार्धतुल्यत्वमायामस्य\Dn{} व्यस्ताग्रतया द्वन्द्वशः श्लिष्टत्वात् परिणाहस्यैकमर्धमेकस्मिन् पार्श्वे इतरदन्यत्र चेति परिणाहार्धदीर्घत्वम्\Dn{} वृत्तक्षेत्रं हि व्यासमार्गेण द्वेधा विभज्य तदर्धगतस्य नेमिभागस्य धनुराकारत्वात् तदग्रे हस्ताभ्यां गृहीत्वा धनुराकारस्यर्जूक्रियमाणस्यावयवा विश्लिष्टाः स्युः\Dn{} सर्वाग्राणां वृत्तनाभावुपसंहृतानाम् ऋजूक्रियमाणास्यानां स्यादेवेतरेतरविवरं वृत्तावयवशून्यम्\Dn{} एवमुभयार्धाभ्यां संश्लिष्टाभ्यां तद्विवरपूरणं कार्यम्\Dn{} एवं सत्यायतचतुरश्रक्षेत्रतामापद्येतेति भावः\Dn{}}
\Row{And it is just such pieces that the signs and the like are. As someone has said:}{एवंभूताश्चावयवा एवहि राश्यादयः\Dn{} तथाचोक्तं~—}
\VerseQ{Just as the spaces between the spokes of an oil press wheel are wide at the rim, out from the hub, so the intervals of the signs are set out above. \Src{\emph{Pañcasiddhāntikā} 13.40}}{“तैलिकचक्रस्य यथा विवरमराणां भवति नाभ्याः\Dn{}\\ नेम्यां महत् तथैव स्थितानि राश्यन्तराण्यूर्ध्वम्\DDn{}”}
\Row{\PrEn{G039}{39}It means this: the spokes of an oil press wheel start from its hub, and the space between them grows steadily outward from the hub and is greatest at the rim all the way around. The intervals of the signs are set out in just that way upward. The “intervals of the signs” are the figures between the spokes that make up the signs. Or else they are the intervals from the beginning to the end of each sign. These too, in other words, are spaces between the spokes belonging to the signs. The idea is this. Imagine spokes running out from the hub of the sphere of the stars, 12, 360, and so on, to mark off signs, degrees, minutes, and so on. The gaps between those spokes are of different sizes where they pass through the orbits of the Moon and the other planets, and are greater on the surface of the sphere of the stars than anywhere else. With \emph{eva}, the emphasis in “is the area of the circle,” he rules out the thought that the curvature of the circumference might still be there in this rectangle.}{इति\Dn{} अस्यायमर्थः~— यथा तैलिकचक्रस्याराणां तन्नाभिप्रवृत्तानां नाभितः प्रभृति क्रमेण वर्धमानं तद्विवरं नेम्यां हि सर्वतो महत्, राश्यन्तराण्यप्यूर्ध्वं तथैव स्थितानि व्यवस्थितानि\Dn{} \PrSa{G039}{39}राश्यन्तराणि राश्यात्मकान्यराभ्यन्तराणि क्षेत्राणि\Dn{} यद्वा राशीनामन्तराणि राशीनामादेरन्तस्य चान्तराणि\Dn{} तान्यपि राशिसंबन्धीनि अरान्तराणीति यावत्\Dn{} अयमभिप्रायः~— भगोलनाभेः प्रभृति प्रवृत्तानां द्वादशषष्टिशतत्रयादिसंख्यानां राशिभागकलादिप्रविभागार्थं कल्प्यमानानामराणां चन्द्रादिकक्ष्याप्रदेशेषु विवरं नानापरिमाणं भगोलपृष्ठे इतरप्रदेशविवरेभ्यो महत् स्यादिति\Dn{} एवकारेण परिधिगतवक्रत्वमस्मिन्नायतचतुरश्रेऽप्याशङ्क्यमानं व्युदस्यते\Dn{}}
\HeadD{From the circle to the sphere}
\Row{Now multiply that “by its own root,” and you have “the volume of the solid sphere.” And it is “with nothing left over.” By “root” he means square root here. Why? The figure we have is a rectangle. We have to turn it into a square as well. Once it is a square, we want to know how long its four equal sides are, and for that we take the square root. Take the square root of the area and you have the side of the square made from it.}{तत् पुनर्निजमूलेन हतं घनगोलफलम्\Dn{} तच्च निरवशेषं स्यात्\Dn{} अत्र मूलशब्देन वर्गमूलमिष्यते\Dn{} कुतः\Dn{} एवमिदमायतचतुरश्रं क्षेत्रम्\Dn{} तस्य समचतुरश्रत्वमप्यापादनीयम्\Dn{} तस्य चतुरश्रत्वमापन्नस्य तुल्याश्चत्वारो बाहवः कियन्त इत्यत्र वर्गमूलीकरणस्येष्टत्वात्\Dn{} अस्मिन् फले मूलिते पुनस्तन्निर्मितचतुरश्रबाहुः स्यात्\Dn{}}
\Row{That is how you make a square from the circular figure. In the same way, when the solid sphere has been turned into a solid with 12 equal edges, each of its 12 edges is exactly as long as a side of that square. So the cube of that side itself is the volume of the sphere. That is to say, when you make the area of the circle into a square and multiply it by its own root, you get the cube of that root. For a cube is the product of three equal quantities, and so the area multiplied “by its own root” is just “the volume of the solid sphere.”}{एवं वृत्तक्षेत्रेण समचतुरश्रं सम्पादनीयम्\Dn{} एवं घनगोलस्य समद्वादशाश्रत्वमापन्नस्यापि तच्चतुरश्रबाहुतुल्य एव द्वादश बाहवः\Dn{} तस्मात् तद्बाहुघन एव गोलघनफलमितीदं वृत्तक्षेत्रफलं चतुरश्रे कल्प्यमानं स्वमूलेन हतं स्वमूलस्य घन एव सम्पद्यते\Dn{} यतः सदृशत्रयसंवर्गो घन इत्येतत् फलं स्वमूलहतमेव घनगोलफलमिति\DDn\,७\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pG08}{8. The figure with two parallel sides}{Verse 8}{The figure with two parallel sides}{आर्या ८}{विषमचतुरश्रफलम्}
\Row{Now he wants to set out the principles that govern irregular quadrilaterals, so he shows what is at the heart of them: what the lines to the crossing are and the rest:}{अथ विषमचतुरश्रगतं न्यायकलापं प्रदर्शयितुकामस्तत्सारभूतं पातरेखादिस्वरूपं दर्शयति~—}
\VerseA{\Lat{āyāmaguṇe pārśve tadyogahṛte svapātarekhe te\\\relax vistarayogārdhaguṇe jñeyaṃ kṣetraphalam āyāme}Multiply the two sides by the length and divide by their sum: these are its lines to the crossing. The length multiplied by half the sum of the widths is to be known as the area of the figure.}{आयामगुणे पार्श्वे तद्योगहृते स्वपातरेखे ते\Dn{}\\ विस्तरयोगार्धगुणे ज्ञेयं क्षेत्रफलमायामे\DDn\,८\DDn{}}
\Row{\Mk{mG08.3}{88}{89}{0}{0}There are three kinds of quadrilateral: the one with equal sides, the long one, and the irregular one. Each in turn is of two kinds, with fixed diagonals or with diagonals that are not fixed. In the long one, and in the one with equal sides as well, the two diagonals are equal when they are fixed. Only when they are not fixed are they unequal. But in an irregular quadrilateral with fixed diagonals, the two can be unequal even though they are fixed. That is what sets it apart from the other two kinds. The kind whose diagonals are not fixed is itself of two kinds, with equal perpendiculars or with unequal perpendiculars.}{इति\Dn{} त्रिविधं हि चतुरश्रं समचतुरश्रमायतचतुरश्रं विषमचतुरश्रं चेति\Dn{} तत् पुनः प्रत्येकं द्विविधं नियतकर्णमनियतकर्णं चेति\Dn{} तत्र नियतकर्णस्य समचतुरश्रस्य च तुल्यावेव कर्णौ, अनियतकर्णस्यैवातुल्यौ\Dn{} विषमचतुरश्रे पुनर्नियतकर्णे तयोर्नियतयोरपीतरेतरमतुल्यत्वं स्यादिति ताभ्यामस्य वैलक्षण्यम्\Dn{} अनियतकर्णं च द्विविधं समलम्बं विषमलम्बं चेति\Dn{}}
\Row{\PrEn{G040}{40}It is the inequality of the sides that makes the figure irregular. All four sides may differ from one another, or two or three may differ. At least one side must be different. The other three may be equal. An irregular quadrilateral of this sort depends entirely on the triangle shown earlier. It does not stand on its own.}{विषमत्वमपि बाहूनां वैषम्यात्\Dn{} तत्र चत्वारो बाहवोऽपि परस्परं भिन्नाः स्युः द्वौ वा त्रयो वा\Dn{} \PrSa{G040}{40}अवश्यमेकस्य भेदेन भवितव्यम्\Dn{} इतरत्रयस्य तुल्यत्वमपि संभवति\Dn{} एवम्भूतमिदं विषमचतुरश्रं पूर्वं प्रदर्शितत्र्यश्रपरतन्त्रमेवेति तस्य न स्वातन्त्र्यम्\Dn{}}
\Row{It is only for the irregular quadrilateral with equal perpendiculars that he tells us how to find the lines to the crossing. The reasoning for that has already been shown. The only difference is in the operation. It is still a rule of three, so we can leave it at that. He also gives the rule for finding the area, again for the case with equal perpendiculars: “The length multiplied by half the sum of the widths is to be known as the area of the figure.”}{तत्र यत् समलम्बं विषमचतुरश्रं तत्रैव पातरेखानयनमुच्यते\Dn{} तद्युक्तिः पूर्वमेव प्रदर्शिता\Dn{} ततः क्रियाभेद एव विशेषः\Dn{} तथापि त्रैराशिकत्वं न हीयेतेति ततो विरम्यते\Dn{} समलम्ब एव फलानयनमप्याह~— आयामे विस्तरयोगार्धगुणे क्षेत्रफलमपि ज्ञेयम्\Dn{}}
\Row{Multiply the common perpendicular by half the sum of the ground and the face, and you get the area of the irregular quadrilateral with equal perpendiculars. Here too the part between the two perpendiculars is a rectangle. Its length is just the perpendicular. Its other two sides are equal to the face. So its width is equal to the face as well.}{तस्मिन् समलम्बे भूमुखयोगार्धगुणे यत् स्यात् तत् समलम्बविषमचतुरश्रक्षेत्रगतं फलं स्यादित्यत्रापि लम्बद्वयान्तर्गतो भाग आयतचतुरश्र एव\Dn{} तत्र च लम्ब एवायामः\Dn{} मुखतुल्यौ पुनरितरौ बाहू\Dn{} तेन तत्तुल्य एव च विस्तारः\Dn{}}
\Row{The pieces to its left and right are each half a rectangle. Each has its own outer side for its hypotenuse. The perpendicular is its upright. The two pieces at the ends of the ground are their bases. Cut each piece at the middle of its base and fit the two halves of the hypotenuse together to make a rectangle. Its length, too, is just the perpendicular. Its width is half its own base. So both figures have widths equal to half their respective bases.}{यौ पुनस्ततः सव्येतरभागगतौ भागौ तौ चार्धायतचतुरश्रात्मकौ\Dn{} तयोः स्वस्वबाहुरेव कर्णः\Dn{} लम्ब एव कोटिश्च\Dn{} उभौ भूम्यग्रगतखण्डौ च तद्बाहू\Dn{} तच्च प्रत्येकं भुजामध्ये छित्त्वा कर्णार्धे उभे संश्लेप्यायतचतुरश्रीकृते तद्भागस्यापि लम्ब एवायामः\Dn{} स्वभुजार्धं विस्तारः\Dn{} एवमुभे अपि स्वभुजार्धविस्तारे क्षेत्रे\Dn{}}
\Row{Once that is done, the length of the entire rectangle is just the perpendicular. Its width is half the sum of the face and the ground. So their product gives the area.}{एवं कृते कृत्स्नस्याप्यायतचतुरश्रस्य लम्ब एवायामः\Dn{} मुखभूम्यर्धतुल्यो विस्तारः\Dn{} अतस्तद्घातः फलं स्यादिति\DDn\,८\DDn{}}
\ifSan\else\par\needspace{221pt}\fi
\HeadC{pG09}{9. The area of any figure, and the chord of a sixth}{Verse 9}{The area of any figure, and the chord of a sixth}{आर्या ९}{सर्वक्षेत्रफलं षड्भागज्या च}
\Row{We found the areas of the triangle, the circle, the irregular quadrilateral, and the like by turning them into rectangles and taking the product of length and width. In the same way, work out a length and width for the remaining figures and find their areas. This is the very principle he carries over to every case:}{एवं यथा त्र्यश्रवृत्तविषमचतुरश्रादिक्षेत्राणामायतचतुरश्रतामापाद्य तदायामविस्तारघातः फलत्वेनोक्तः, एवमवशिष्टानामपि विस्तारायामौ प्रसाध्य फलं नेयमित्ययमेव न्यायः सर्वत्रातिदिश्यते~—}
\VerseA{\Lat{sarveṣāṃ kṣetrāṇāṃ prasādhya pārśve phalaṃ tadabhyāsaḥ}In all figures, work out the two sides. The area is their product.}{सर्वेषां क्षेत्राणां प्रसाध्य पार्श्वे फलं तदभ्यासः\Dn{}}
\Row{That ends the discussion of areas, and he takes up the Sines:}{इति\DDn{} ८½\DDn{} एवं फलप्रकरणमुपसंहृत्य ज्याप्रकरणमारभ्यते~—}
\VerseA{\Lat{paridheḥ ṣaḍbhāgajyā viṣkambhārdhena sā tulyā}The chord of a sixth of the circumference is equal to half the diameter.}{परिधेः षड्भागज्या विष्कम्भार्धेन सा तुल्या\DDn\,९\DDn{}}
\Row{Divide the circumference into six: the full chord of one of those parts is exactly half the diameter. To show the reasoning, carry out the construction with the triangle and the rest in the circular figure shown earlier. Leave just the six spokes, and draw six chords in the six spaces between them, with both ends of each touching the circumference. Show the proof on that figure.}{इति\Dn{} षोढा विभक्तस्य वृत्तपरिधेर्य एको भागस्तद्गतसमस्तज्या या सा विष्कम्भार्धेन तुल्या\Dn{} तद्युक्तिप्रदर्शनाय पूर्वप्रदर्शितवृत्तक्षेत्रे त्र्यश्रादिकर्मार्जयित्वा अरषट्कावशेषे अरविवरेषु षट्सु षड् ज्याः परिधिस्पृष्टोभयाग्राः कार्याः\Dn{} तत्रास्य वासना प्रदर्श्या\Dn{}}
\Row{\PrEn{G041}{41}Doing this gives six equilateral triangles whose sides are each equal to half the diameter. For two sides of each of these triangles, it is already clear that they equal the radius. What has to be made clear here is that the sides that serve as grounds, the chords, are just as long as the radius. And what has to be settled is that a chord the length of the radius spans a sixth of the circumference.}{एवं कृते समत्र्यश्रे क्षेत्राणि विष्कम्भार्धतुल्यबाहुकानि च षड् भवन्ति\Dn{} तेषां बाहुद्वन्द्वानां व्यासार्धतुल्यत्वं सिद्धमेव\Dn{} \PrSa{G041}{41}भूम्यात्मकानामेव बाहूनां ज्यारूपाणां व्यासार्धतुल्यत्वमिह बोध्यते\Dn{} तत्रापि व्यासार्धतुल्यायाः परिधिषड्भागावगाढत्वमिह निर्णीयते\Dn{}}
\Row{Take a rod or a string as long as half the diameter and lay it as one side, with one end touching an end of the diameter and both ends touching the circumference. Make the radius that meets that end the ground, and make the line from the other end of the string to the center the other side. The perpendicular then falls exactly halfway along the radius, since the triangle is equilateral. Construct a triangle like this on each side, and the space between them is also equal to the radius, because two halves of grounds equal to the radius have been put together. The south half of the ground of the left triangle and the north half of the ground of the right triangle together span the gap between the perpendiculars. Bring that very length up between their tips, and it becomes the chord of the part of the upper semicircle left between the two side triangles. And it is equal to the radius.}{विष्कम्भार्धतुल्यां शलाकां जीवां वा व्यासाग्रस्पृष्टैकाग्रां परिधिस्पृष्टोभयाग्रामेकां भुजां प्रकल्प्य तदग्रस्पृष्टव्यासार्धं भूमित्वेन च कल्पयित्वा जीवाग्रान्तरात् प्रभृति केन्द्रान्तमन्यबाहुं च कल्पयेत्\Dn{} तदा व्यासार्धमध्य एव तल्लम्बः पतति, समत्र्यश्रत्वात् तस्य\Dn{} एवमुभयोः पार्श्वयोः कल्प्यमानयोरन्तरालमपि व्यासार्धतुल्यं, व्यासार्धतुल्ययोर्भुवोरर्धयोरेकीकृतत्वात्\Dn{} सव्यत्र्यश्रस्य भुवो दक्षिणार्धं, दक्षिणत्र्यश्रस्य भुव उत्तरार्धं चैकीकृतं लम्बविवरावगाढमिति तदेव लम्बाग्रान्तर्नीयमानं वृत्तस्योर्ध्वार्धे पार्श्वद्वयगतत्र्यश्रावशिष्टपरिधिभागज्यात्वमाप्नोति\Dn{} तच्च व्यासार्धतुल्यम्\Dn{}}
\Row{The two chords on either side, which are sides of the triangles, are equal to the radius too. Otherwise the perpendicular would not fall halfway along the string for the radius. So in one half of the circle, the arcs of the three chords as long as the radius cover the entire half of the circumference. In the other half, too, there are three equal chords as long as the radius. That settles it: the chord of a sixth of the circumference is equal to half the diameter.}{त्र्यश्रबाह्वात्मिके उभयपार्श्वगते उभे जीवे अपि व्यासार्धतुल्ये एव\Dn{} इतरथा लम्बोऽत्र न व्यासार्धसूत्रमध्ये पतति\Dn{} तस्माद् वृत्तस्यैकार्धे व्यासार्धतुल्याभिस्तिसृभिर्जीवाभिः कृत्स्नं परिध्यर्धं चापत्वेन स्वीकृतं स्यात्\Dn{} एवमितरार्धेऽपि तिस्रः समाना व्यासार्धतुल्या जीवाः स्युः\Dn{} तस्मात् परिधेः षड्भागज्या विष्कम्भार्धतुल्यैवेति निर्णीयत इति\DDn\,९\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pG10}{10. The circumference of a circle}{Verse 10}{The circumference of a circle}{आर्या १०}{वृत्तपरिणाहः}
\Row{He wants to show how the measures of the circumference and the diameter are related, so he begins by giving an approximate numerical relation between them:}{परिधिव्यासयोर्मिथः परिमाणतः सम्बन्धं प्रतिपिपादयिषुः प्रथमं प्रायिकं तयोः संख्यासम्बन्धं प्रतिजानीते~—}
\VerseA{\Lat{caturadhikaṃ śatam aṣṭaguṇaṃ dvāṣaṣṭis tathā sahasrāṇām\\\relax ayutadvayaviṣkambhasyāsanno vṛttapariṇāhaḥ}Four more than 100, times 8, and 62,000 as well: that is close to the circumference of a circle with the diameter 20,000.}{चतुरधिकं शतमष्टगुणं द्वाषष्टिस्तथा सहस्राणाम्\Dn{}\\ अयुतद्वयविष्कम्भस्यासन्नो वृत्तपरिणाहः\DDn\,१०\DDn{}}
\Row{He gives the numerical relation between the circumference and the diameter by saying that, in units of 1/20,000 of the diameter, the circumference measures 62,000 plus 8 times 104. The same relation also tells you that the diameter measures 20,000 in units of 1/62,832 of the circumference. The relation is the same for every circle, small or large. “Close”: this number for the circumference of a circle with a diameter of 20,000 is given only as one that comes close.}{इति\Dn{} व्यासस्यायुतद्वयांशैरष्टगुणितचतुरधिकशतोत्तरद्वाषष्टिसहस्रैर्मितः परिधिरिति परिधिव्यासयोः संख्यासम्बन्धः प्रदर्शितः\Dn{} तेनैव सिद्धं परिधेरष्टगुणितचतुरधिकशतद्वाषष्टिसहस्रांशैरयुतद्वयसंख्यैर्मितो व्यास इति च\Dn{} एवमनयोः संबन्धोऽल्पेषु महत्स्वपि वृत्तेषु सर्वत्र समान एव\Dn{} आसन्नः, आसन्नतयैवायुतद्वयसंख्यविष्कम्भस्येयं परिधिसंख्योक्ता\Dn{}}
\Row{\PrEn{G042}{42}\Mk{mG10.8}{0}{0}{24}{24}But why leave out the actual number and give only one close to it? Here is the answer. Because the actual number cannot be stated. Why not? Any unit that measures the diameter with nothing left over will leave something over when it measures the circumference. And any unit that measures the circumference with nothing left over will leave something over when it measures the diameter. So there is no case in which the same unit measures both with nothing left over. However far you carry the measuring, all you can get is a small part left over. You will never get a measure with nothing left over; that is the idea.}{कुतः पुनर्वास्तवीं संख्यामुत्सृज्यासन्नैवेहोक्ता\Dn{} उच्यते\Dn{} तस्या वक्तुमशक्यत्वात्\Dn{} कुतः\Dn{} येन मानेन मीयमानो व्यासो निरवयवः स्यात्, तेनैव मीयमानः परिधिः पुनः सावयव एव स्यात्\Dn{} येन च मीयमानः परिधिर्निरवयवस्तेनैव मीयमानो व्यासोऽपि सावयव एव, इत्येकेनैव मानेन मीयमानयोरुभयोः क्वापि न निरवयवत्वं स्यात्\Dn{} \PrSa{G042}{42}महान्तमध्वानं गत्वाप्यल्पावयवत्वमेव लभ्यम्\Dn{} निरवयवत्वं तु क्वापि न लभ्यमिति भावः\Dn{}}
\Row{But if these two numbers can be reduced, why give such large numbers without reducing them? Bhāskara, for his part, gives them reduced by 16:}{कुतः पुनरनयोः शक्यापवर्तनत्वेऽप्यनपवर्त्यैव महान्तौ राशी प्रतिपादितौ\Dn{} भास्करस्तु षोडशभिरपवर्त्यैवोक्तवान्~—}
\VerseQ{\Mk{mG10.18}{90}{91}{0}{0}Multiply the diameter by 3,927 and divide by 1,250. The result is a very exact value for the circumference. \Src{\emph{Līlāvatī}}}{“व्यासे भनन्दाग्निहते विभक्ते खबाणसूर्यैः परिधिः सुसूक्ष्मः\Dn{}”}
\Row{That would make the calculation easier. So couldn’t you object that there is a simpler way? Well, with those numbers you get something left over when you halve the circumference and so on. Here, though, halves and quarters of the circumference and the like come out with nothing left over. Besides, the radius, the chord of a sixth of the circumference, and quantities like them also come out with nothing left over. Multiplication is easier with these numbers too, since there are not so many digits to work with. So there is nothing wrong with it. On the contrary, those advantages make this the better way to state it.}{इति\Dn{} तथाच लाघवं स्याद् गणितस्य\Dn{} अतः संभवल्लघूपायत्वाख्यो दोषोऽपि स्यादिति चेत्\Dn{} तत्र हि परिधेरर्धीकरणादौ सावयवत्वं स्यात्\Dn{} अत्र तु परिध्यर्धपादादीनां निरवयवत्वमेव स्यात्\Dn{} किञ्च व्यासार्धषड्भागज्यादीनामपि निरवयवत्वं स्यात्\Dn{} गुणनाप्यत्रैव लघ्वी, अङ्कबाहुल्याभावादिति न कश्चिद् दोषः\Dn{} प्रत्युत उक्तगुणयोगादियमेवोक्तिः साधीयसी\Dn{}}
\HeadD{How close the numbers are}
\Row{The roughness that comes of the number’s only being close makes no difference in the calculation of the planets. For the discrepancy shows up only in the thirds. And when the roughness it causes in the radius carries over into the base results and the like, it is smaller still. Mādhava of Saṅgamagrāma, though, gave a much closer number for the circumference:}{यत् पुनरस्यासन्नतया जायमानं स्थौल्यं, तदपि न ग्रहगणिते फलति\Dn{} यतस्तत्परास्वेव वैषम्यं स्यात्\Dn{} व्यासार्धस्यापि तद्धेतुकं भुजाफलादिषु जायमानं स्थौल्यं पुनस्ततोऽप्यल्पमेव\Dn{} सङ्गमग्रामजो माधवः पुनरत्यासन्नां परिधिसंख्यामुक्तवान्~—}
\VerseQ{\Mk{mG10.31}{92}{93}{0}{0}When the width of the circle measures 900,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000, the learned say that its circumference measures 2,\allowbreak{}827,\allowbreak{}433,\allowbreak{}388,\allowbreak{}233.}{“विबुधनेत्रगजाहिहुताशनत्रिगुणवेदभवारणबाहवः\Dn{}\\ नवनिखर्वमिते वृतिविस्तरे परिधिमानमिदं जगदुर्बुधाः\DDn{}”}
\Row{\Mk{mG10.32}{94}{94}{0}{0}Here “2,\allowbreak{}827,\allowbreak{}433,\allowbreak{}388,\allowbreak{}233” is the circumference measured in units of \Fr{1}{900},\allowbreak{}000,\allowbreak{}000,\allowbreak{}000 of the diameter. So this is a remarkably exact value. The unit is smaller, and the part left over is small. With these two numbers as the fruit and the measure, you can infer the circumference from the diameter or the diameter from the circumference, whichever is known. For the invariable connection holds equally in both directions: either can be what entails and the other what is entailed, depending on which way you take it. That is why they say:}{इति\Dn{} अत्र व्यासनिखर्वनवकांशतुल्येन मापकेन मीयमानः परिधिर्विबुधेत्यादिनोक्तः\Dn{} अतोऽयमतिसूक्ष्मः\Dn{} मापकस्य न्यूनत्वादल्पावयवत्वाच्च\Dn{} ताभ्यां फलप्रमाणाभ्यामेव व्यासपरिध्योर्ज्ञातेनेतरोऽनुमेयः\Dn{} समव्याप्तिकत्वादुभयोर्यथाविवक्षं व्याप्यव्यापकभावात्\Dn{} अतएवाहुः~—}
\VerseQ{Diameter and circumference are invariably linked, as are being made and being impermanent.}{“कृतकानित्यवद् व्यासपरिधी नियतौ मिथः\Dn{}”}
\Row{That, then, is why he stated the fixed relation between them.}{इति\Dn{} अतस्तदर्थं तयोर्नियम उक्तः\DDn\,१०\DDn{}}
\ifSan\else\par\needspace{291pt}\fi
\HeadC{pG11}{11. The Sines from triangles and quadrilaterals}{Verse 11}{The Sines from triangles and quadrilaterals}{आर्या ११}{ज्यार्धानि}
\Row{\Mk{mG11.1}{95}{96}{0}{0}In the calculation of the planets, though, the circumference of the circle of the stars is fixed at 21,600 when measured in minutes, and at the corresponding numbers in other units. So it is the diameter you have to find, and from that the Sine and the arrow. To that end he shows how to cut up the figure:}{ग्रहगणिते पुनर्ज्योतिश्चक्रस्य लिप्तादिना मीयमानस्य परिधेः खखषड्घनादिसङ्ख्यत्वेन व्यवस्थितत्वात् तद्व्यास एवानेयः, तेन ज्याबाणौ चेति तदर्थं क्षेत्रच्छेदः प्रदर्श्यते~—}
\VerseA{\Lat{samavṛttaparidhipādaṃ chindyāt tribhujāc caturbhujāc caiva\\\relax samacāpajyārdhāni tu viṣkambhārdhe yatheṣṭāni}Cut up a quarter of the circumference of an evenly round circle with triangles and quadrilaterals. That gives, on half the diameter, the Sines of equal arcs, as many as you want.}{समवृत्तपरिधिपादं छिन्द्यात् त्रिभुजाच्चतुर्भुजाच्चैव\Dn{}\\ समचापज्यार्धानि तु विष्कम्भार्धे यथेष्टानि\DDn\,११\DDn{}}
\Row{\PrEn{G043}{43}Here in the calculation of the planets we use only the half-chords. He will say later:}{\PrSa{G043}{43}इति\Dn{} ग्रहगणिते त्विहार्धात्मकैरेव गुणैरुपयोगः\Dn{} वक्ष्यति च~—}
\VerseQ{In the half shell of the sphere of the observer, measure off the half of the sphere of the stars by Sines. \Src{\emph{Āryabhaṭīya} 4.23}}{“दृग्गोलार्धकपाले ज्यार्धेन विकल्पयेद् भगोलार्धम्\Dn{}”}
\Row{\Mk{mG11.7}{97}{97}{0}{0}So it is these alone that we use in finding the true positions and the like. That is why the verse in the gītikā chapter gives the Sine differences in minutes too. Now he sets out to show how to find them. Only 24 Sine differences are given there. Here he shows how to find more Sines than that, as many as you need. The principle is the same everywhere, and it is that principle that this rule is meant to show. There is no end to the Sines, but the principle applies to them all, so anyone who knows it can find as many more as they like. That is why he says “as many as you want.”}{इति\Dn{} ततस्तैरेव स्फुटक्रियादिषूपयोगः\Dn{} अतएव गीतिसूत्रेऽपि कलार्धज्याः पठिताः\Dn{} तासामिहानयनमारभ्यते\Dn{} तत्र चतुर्विंशतिरेव खण्डज्याः पठिताः\Dn{} अत्र पुनस्ततोऽपि भूयसां ज्यार्धानां यावदपेक्षमानयनं प्रदर्श्यते\Dn{} न्यायस्य सर्वत्र तुल्यत्वात्, न्यायप्रदर्शनपरत्वाच्चास्य सूत्रस्य\Dn{} ज्यार्धानामानन्त्येऽपि न्यायः कृत्स्नेऽपि प्रसरतीति न्यायविदा यावत्परितोषं भूयांस्यप्यानेयानीति यथेष्टानीत्युक्तम्\Dn{}}
\Row{\Mk{mG11.15}{98}{98}{0}{0}“Sines of equal arcs” means that you are to work out and set down the Sines for arc segments that are equal to one another. Or else a Sine whose own arc is equal to it is called \emph{samacāpa}, “equal to its arc.” It is both \emph{samacāpa}, “equal to its arc,” and \emph{jyārdha}, “a Sine,” so \emph{samacāpajyārdha} means a Sine equal to its arc. Find “as many as you want” of those. That hints at how to find the circumference. And you need only show the Sines as bases and uprights in one quarter of the circle divided into four. That quarter already contains them all, and the other quarters are the same. That is why he says “cut up a quarter of the circumference of an evenly round circle.”}{समचापज्यार्धानि इतरेतरं समानां चापखण्डानां ज्यार्धान्यानीय पठनीयानीत्यर्थः\Dn{} अथवा समं स्वचापं यस्य ज्यार्धस्य तत् समचापम्\Dn{} समचापं च तज्ज्यार्धं चेति समचापज्यार्धं, तानि समचापज्यार्धानि यथेष्टान्यानेयानीति\Dn{} तेन परिध्यानयनं सूचितम्\Dn{} अर्धज्याश्च भुजाकोटिरूपतया चतुर्धा विभक्तस्य वृत्तस्यैकस्मिन् पाद एव प्रदर्श्याः\Dn{} तत्रैव तासां परिसमाप्तत्वादितरेष्वपि तत्साम्याच्च\Dn{} अत उक्तं समवृत्तपरिधिपादं छिन्द्यादिति\Dn{}}
\Row{But how do you cut it up? “With triangles and quadrilaterals.” That is, by making triangular and quadrilateral figures inside it.}{कथं पुनस्तच्छेदः\Dn{} त्रिभुजाच्चतुर्भुजाच्च\Dn{} तदन्तस्त्रिभुजक्षेत्रकल्पनया चतुर्भुजक्षेत्रकल्पनया च\Dn{}}
\HeadD{Laying out Sines by subdivision}
\Row{But how do you make them? First I will show how to lay out the Sines by subdivision in the northeast quarter of the circle. A diameter divides the circle in two. Two diameters at right angles to each other mark off the quarters. So this quarter is bounded by the radius running east from the center and the one running north. The chord that forms their hypotenuse is the full chord of a quarter of the circumference. That is how you cut off a quarter of the circle with a triangle inside it. Half that chord, the triangle’s hypotenuse, is the Sine of a sign and a half, the 12th Sine. The Sine of one sign, on the other hand, is known to be half the radius, because he said that the full chord of a sixth of the circumference is equal to “half the diameter.” From these two Sines and the radius you can find the other 21 Sines.}{कथं पुनस्तत्कल्पना\Dn{} तत्र तावद् वृत्तक्षेत्रस्येशानकोणगते पादे ज्याच्छेदविधानं प्रदर्श्यते\Dn{} व्यासेन हि वृत्तं व्यस्यते\Dn{} मिथो व्यस्तदिक्काभ्यां द्वाभ्यां व्यासाभ्यां हि वृत्तपादाः परिच्छिद्यन्ते\Dn{} अतः केन्द्रात् प्रागायतेन व्यासार्धेनोदगायतेन चायं पादः परिच्छिद्यते\Dn{} ततस्तत्कर्णात्मिका ज्या परिधिपादस्य समस्तज्या\Dn{} तत्पादान्तर्गतेन त्र्यश्रक्षेत्रेण वृत्तपादस्य छेदः क्रियते\Dn{} तस्यास्तत्कर्णभूताया जीवाया अर्धमध्यर्धराशेरर्धज्या द्वादशी\Dn{} एकराशिज्या तु परिधेः षड्भागस्य समस्तज्याया विष्कम्भार्धतुल्यत्वोक्तेः सिद्धा व्यासार्धस्यार्धतुल्येति\Dn{} आभ्यां व्यासार्धेन चान्या एकविंशतिरर्धज्या आनीयन्ते\Dn{}}
\Row{\PrEn{G044}{44}Here is how. Start at the east end of the east–west line, measure off one sign in minutes northward along the circumference, and mark a point. Draw the hypotenuse from the center of the circle to that point. On the north line, at a distance from the center equal to the Sine of a sign, draw a line across to the tip of the hypotenuse. This is the upright. Now mark a point on the east line as far from the center as the upright is long, and draw the base from there to the tip of the hypotenuse. This makes a rectangle. So use the rectangle to find the upright from the known base. Once you know both, find the arrow by setting up the triangle for half that arc.}{तद्यथा~— पूर्वापरसूत्रपूर्वाग्रात् प्रभृत्युत्तरतः परिधौ राशिलिप्तान्तरे प्रदेशे बिन्दुं कृत्वा वृत्तकेन्द्रात् प्रभृति तत्पर्यन्तं सूत्रं नीत्वा कर्णरेखा कार्या\Dn{} वृत्तकेन्द्रात् प्रभृति पुनरुत्तरसूत्रे राश्यर्धज्यातुल्ये प्रदेशे तत्कर्णाग्रान्तरालावगाहिनी रेखा कोटिरूपा\Dn{} \PrSa{G044}{44}केन्द्रात् प्रभृत्येव पूर्वसूत्रेऽपि कोटितुल्यान्तरे बिन्दुं कृत्वा तत्कर्णाग्रावगाहिनी भुजारेखा च कार्या\Dn{} एवं सत्यायतचतुरश्रं क्षेत्रमुत्पद्यते\Dn{} एवं चतुरश्रद्वारा भुजायां ज्ञातायां कोट्यानयनं कार्यम्\Dn{} उभयोर्ज्ञातयोः पुनस्तद्बाणानयनं तु तदर्धचापात्मकगतत्र्यश्रकल्पनया\Dn{}}
\Row{Here the upright of the Sine of one sign is itself the Sine of an arc of two signs, the 16th. That gives us four Sines. Subtract the complementary Sine from the radius, and what is left is the arrow for the Sine you started with. So to find the arrow for the Sine of one sign, subtract the 16th Sine from the radius. You can see that in this same rectangle. Its south side is equal to the Cosine, and the piece of the radius beyond that is the arrow of one sign. Once you have the arrow, draw a line from where it meets the circumference to where its Sine meets the circumference. That is the full chord of a sign. Half of it is the Sine of half a sign, so it is the fourth Sine.}{तत्रैकराशिज्यायाः कोटिरेव राशिद्वयकाष्ठार्धज्या षोडशी\Dn{} एवं चतस्रो जीवाः सिद्धाः\Dn{} व्यासार्धादितरज्यायां शुद्धायां यः शेषः स एव हि स्वबाणः\Dn{} तस्मादेकराशिज्याबाणार्थं षोडशी ज्या व्यासार्धाच्छोध्या\Dn{} तदप्यस्मिन्नायतचतुरश्रे द्रष्टव्यम्\Dn{} तत्र दक्षिणबाहोः कोटिज्यातुल्यत्वात् तदतिरिक्तव्यासार्धखण्डस्यैकराशिबाणत्वात्\Dn{} एवं बाणे सिद्धे सति तत्परिधिसंयोगात् स्वज्यापरिधिसंयोगप्रापिणीं रेखां कुर्यात्\Dn{} सैव राशेः समस्तज्या\Dn{} तदर्धं च राश्यर्धस्य ज्यार्धम्, अतः सा चतुर्थी\Dn{}}
\Row{Take a rod as long as that full chord and set it with its middle touching the east line and both ends touching the circumference. Its northern half is then the Sine of the arc of half a sign. Draw a line for it, and draw another line from the center of the circle to its tip. That line is as long as the radius. It is the hypotenuse. On the north line too, mark a point at a distance from the center equal to the fourth Sine, and as before draw a line to the common tip of the hypotenuse and the base. On the east line too, the upright extends the same distance from the center. The piece beyond it is the fourth arrow.}{तत् समस्तज्यातुल्यां शलाकां पूर्वसूत्रस्पृष्टमध्यां परिधिस्पृष्टोभयाग्रां कुर्यात्\Dn{} तदा तस्योदगर्धं राश्यर्धचापस्य ज्यार्धम्\Dn{} तत्र च रेखां कृत्वा तत्केन्द्रात् तदग्रप्रापिणीं रेखां कुर्यात्\Dn{} सा च व्यासार्धतुल्या\Dn{} सैव श्रुतिः\Dn{} केन्द्रादुत्तरसूत्रेऽपि चतुर्थज्यातुल्येऽन्तरे बिन्दुं कृत्वा प्राग्वदेव कर्णभुजाग्रप्रापिणीं रेखां कुर्यात्\Dn{} पूर्वसूत्रेऽपि केन्द्रात् प्रभृति तावती कोटिः\Dn{} तदूर्ध्वखण्डश्च चतुर्थो बाणः\Dn{}}
\Row{\Mk{mG11.58}{0}{0}{25}{25}With the fourth Sine as the base, find its upright, the 20th Sine. Here too, cut across the figure of the arc with the full chord whose ends are where the arrow and the Sine meet the circumference. Half that hypotenuse gives you the second Sine. Keep cutting up a quarter of the circumference in this way with the triangles and quadrilaterals together, and you can find the 24 Sines. Or you can find more: 48, and so on, doubling the number each time. This gives two sets of 24, one running east to west and the other south to north.}{एवं चतुर्थ्या भुजात्मिकया तत्कोटिरूपा विंशी ज्या साध्या\Dn{} तत्रापि बाणज्यापरिधिसंयोगान्तया समस्तज्यया चापक्षेत्रं छित्त्वा तत्कर्णार्धतुल्या द्वितीया ज्याप्यानेया\Dn{} एवमुभाभ्यां त्रिभुजचतुर्भुजाभ्यां वृत्तपरिधिपादं मुहुर्मुहुः छित्त्वा चतुर्विंशतिरर्धज्याः साध्याः\Dn{} अतो वा भूयस्यः अष्टाचत्वारिंशदादितद्विगुणोत्तरसङ्ख्याः\Dn{} एवं पूर्वापरायता दक्षिणोत्तरायताश्चोभय्यश्चतुर्विंशतिसङ्ख्याः स्युः\Dn{}}
\HeadD{The differences on the diameters}
\Row{\PrEn{G045}{45}\Mk{mG11.63}{99}{101}{0}{0}Once the Sines have been laid out by subdivision, the Sine differences given by the syllables for 225 and the rest are there to be seen on half the diameter. That is what “on half the diameter” is there for. But how do we see the Sine differences in minutes, 225 and the rest, on “half the diameter”? Just open your eyes. The upright of the first Sine is the 23rd Sine, running east–west. Look where it touches the north radius line: the distance from there to the center measures 225. On that same northward line, the distance from the center of the circle to where the 22nd Sine touches is the second Sine. The piece of the half-diameter equal to the distance between the uprights of the second and third Sines is equal to 224. In the same way, the pieces marked off on that very half-diameter by successive Cosines are 225 and the rest, right there to be seen from the subdivision itself. You do not need to do anything else to find them.}{एवं ज्याच्छेदविधाने कृते खण्डज्याश्च मख्याद्यक्षरपठिता विष्कम्भार्धे द्रष्टव्याः\Dn{} तदुक्तं विष्कम्भार्ध इति\Dn{} कथं पुनर्मख्यादयः कलार्धज्या विष्कम्भार्धे दृश्याः\Dn{} चक्षुषोरुन्मीलनेनैव\Dn{} तत्र प्रथमज्यायाः कोटिस्त्रयोविंशी ज्या पूर्वापरायता उदग्व्यासार्धसूत्रे यत्र स्पृशति, तत्केन्द्रान्तरालं मखिपरिमाणम्\Dn{} यत्र च द्वाविंशी स्पृशति तस्यामेवोदगायतायां रेखायां वृत्तकेन्द्रात् प्रभृति तदन्ता द्वितीया ज्या\Dn{} \PrSa{G045}{45}द्वितीयातृतीययोः कोट्योरन्तरालतुल्यो विष्कम्भार्धगतो यः खण्डः स भखितुल्यः\Dn{} एवं तस्मिन्नेव विष्कम्भार्धे निरन्तरकोटिज्यापरिच्छिन्ना ये खण्डास्त एव मख्यादयो ज्याच्छेदविधानेनैव तत्र द्रष्टव्याः\Dn{} न पुनस्तदर्थमन्यो यत्नः कर्तव्यः\Dn{}}
\Row{\Mk{mG11.72}{102}{102}{26}{26}On the east line too, starting at the center, the pieces marked off by the base Sines are equal to 225 and the rest. The Sines themselves are the very lines drawn with an end on the circumference. Their differences, though, are visible on each of the two diameters. The Sines themselves are in different places, coming closer and closer to the center from the end of the diameter, in the order of their respective arrows. So the Sines, counted backward, give the arrow differences. Reckon the differences in reverse, beginning with 7, and they give the arrows called Versed Sines. The idea is that 225 and the rest serve for calculating the Versed Sines too.}{एवं प्राक्सूत्रेऽपि भुजाज्यापरिच्छिन्नाः खण्डाः केन्द्रात् प्रभृति मख्यादितुल्याः\Dn{} जीवाश्च परिधिस्पृष्टा लिखिता रेखा एव\Dn{} तत्खण्डाः पुनर्व्यासयोरुभयोरेव प्रत्येकं दृश्याः\Dn{} जीवाः पुनर्नानादेशस्थाः व्यासाग्रात् प्रभृति स्वस्वबाणानुसारेण क्रमेण वृत्तकेन्द्रासन्नाः\Dn{} एवं ज्या एवोत्क्रमेण गण्यमाना बाणखण्डाः\Dn{} तस्माच्छादय एवोत्क्रमेण खण्डा गणिता उत्क्रमज्याख्या बाणा इति मख्यादिभिरेवोत्क्रमज्याकार्यमपि सेत्स्यतीति भावः\Dn{}}
\Row{You can find the circumference along these same lines too. How so? In that calculation not even the third Sine or any of the others of its kind comes in. For there all you have to do is make the arc and the Sine small. Start with one sign and keep halving the arc: for that purpose you need only the corresponding bases, uprights, and arrows, so there should be less work. It would be more work to find the 24 Sines themselves. But for that purpose you have to find only eight of the 24. Then find the base, upright, and arrow for half the arc of the Sine 225. Then find the ones for half of that again.}{परिधिमानमप्यनयैव दिशा ज्ञेयम्\Dn{} कथं तत्र न तृतीयादिज्यास्वेकाप्यस्ति\Dn{} चापज्ययोरल्पत्वापादनमेव हि तत्र कार्यम्\Dn{} एकराशेः प्रभृति चापार्धपरम्परागतभुजाकोटिबाणा एव तदर्थमानेया इति तत्र क्रियालाघवं स्यात्\Dn{} चतुर्विंशतिज्यानयन एव ततो गौरवमिति\Dn{} तत्र चतुर्विंशतिज्यास्वष्टावेव तदर्थमानेयाः\Dn{} पुनरपि मख्यर्धचापगतभुजाकोटिबाणा आनेयाः\Dn{} पुनस्तदर्धगताः\Dn{}}
\Row{\Mk{mG11.86}{0}{0}{27}{27}At that point, with an arc of 56\,\Fr{1}{4} minutes, the Sine and the arc differ by only a little more than \Fr{1}{8} of a second. So multiply that first arc’s Sine by 384 to get the circumference. Even then the roughness would be only a matter of seconds. How much less if you halve it again? Besides, there is an easy way to get rid of that error too. That comes later. So the relation between the measures of the diameter and the circumference has been proved here as well. You will find it worked out further later on.}{तत्रैव सपादषट्पञ्चाशत्कलामिते ज्याचापयोर्भेदो विलिप्ताष्टांशादीषदधिक एव\Dn{} तस्मात् तत्र यत् प्रथमं चापज्यार्धं, तस्मिन्नेव चतुरशीत्युत्तरशतत्रयगुणिते परिधिमानं स्यात्\Dn{} तत्रापि काभिश्चिद् विकलाभिरेव स्थौल्यं स्यात्\Dn{} किं पुनस्ततोऽप्यर्धीकरणे\Dn{} किञ्च तत्परिहारेऽप्युपायो लघुर्विद्यते\Dn{} स उपरिष्टाद् वक्ष्यते\Dn{} एवं व्यासपरिध्योः परिमाणसम्बन्धोऽप्यत्रैवोपपादितः\Dn{} उत्तरत्रापि तत्प्रपञ्चो द्रष्टव्यः\DDn\,११\DDn{}}
\ifSan\else\par\needspace{308pt}\fi
\HeadC{pG12}{12. The Sines from their differences}{Verse 12}{The Sines from their differences}{आर्या १२}{खण्डज्याः}
\Row{So once you know the first and second Sines, with the circumference divided into 96 equal arcs or the like, find the others just by the rule of three. This is easier than the procedure shown before. There you have to set up a base, upright, and hypotenuse and do the two operations, squaring and taking a square root, each time. Here you only have to multiply and divide. To set out the rule of three, he says:}{एवं परिधिषण्णवत्याद्यंशेषु चापेषु प्रथमाद्वितीययोरर्धज्ययोर्ज्ञातयोरितरानयनं पुनस्त्रैराशिकेनैव कार्यमिति पूर्वप्रदर्शितात् कर्मणोऽस्यैव लाघवम्\Dn{} तत्र तु भुजाकोटिकर्णकल्पनया प्रत्येकं वर्गमूलपरिकर्मणी कार्ये\Dn{} अत्र पुनर्गुणनहरणे एव कार्ये इति तत्त्रैराशिकप्रदर्शनायाह~—}
\VerseA{\Lat{prathamāc cāpajyārdhād yair ūnaṃ khaṇḍitaṃ dvitīyārdham\\\relax tatprathamajyārdhāṃśais tais tair ūnāni śeṣāṇi}\Mk{mG12.4}{103}{103}{0}{0}The second Sine, cut down, falls short of the first, the Sine that is as long as its arc, by a certain number. The others fall short by that same number of the parts that division by the first Sine gives.}{प्रथमाच्चापज्यार्धाद् यैरूनं खण्डितं द्वितीयार्धम्\Dn{}\\ तत्प्रथमज्यार्धांशैस्तैस्तैरूनानि शेषाणि\DDn\,१२\DDn{}}
\Row{\PrEn{G046}{46}\Mk{mG12.5}{104}{104}{0}{0}“The Sine that is as long as its arc”: \emph{cāpajyārdha} means a Sine that is the arc itself. For only the first of the Sines can be equal to its arc. It is equality with the arc that the principle of subdivision calls for, so you have to go on finding the Sine of each successive half arc. That is why only the first Sine is as long as its arc, not the second and the rest. In the words about “the first, the Sine that is as long as its arc” and “the second Sine, cut down,” \emph{dvitīyārdha} means “the second Sine.” For the second Sine difference is the second Sine with the first taken away. By “a certain number” he means however much that difference falls short of the first Sine. “The others” are the third and later Sine differences, each diminished by that many of the parts that division by the first Sine gives in each case.}{इति\Dn{} चापमेव ज्यार्धं चापज्यार्धम्\Dn{} ज्यार्धेषु प्रथममेव हि चापतुल्यं स्यात्\Dn{} चापसाम्यमेव हि ज्याछेदविधानन्यायेनोक्तम्\Dn{} अतस्तत्तदर्धचापज्यानयनं कार्यमित्याद्यस्यैव ज्यार्धस्य चापसाम्यं, न पुनर्द्वितीयादीनामिति\Dn{} \PrSa{G046}{46}प्रथमाच्चापज्यार्धात् खण्डितं द्वितीयार्धं द्वितीयज्यार्धम्\Dn{} प्रथमज्यार्धोनं हि द्वितीयं खण्डज्यार्धम्\Dn{} तत् प्रथमज्यार्धाद् यैरूनं यावद्भिरूनं, तत्प्रथमज्यार्धांशैस्तैस्तैस्तावद्भिस्तावद्भिः तत्तत्प्रथमज्यार्धांशैरूनानि शेषाणि खण्डितानि तृतीयादिखण्डज्यार्धानि\Dn{}}
\Row{\Mk{mG12.12}{105}{105}{0}{0}But what are they less than by that amount? Their respective preceding Sine differences. Here we are finding only the differences between pairs of successive Sines. So you get each successive Sine difference by subtracting the result from the preceding one. You have to read “the parts that division by the first Sine gives” distributively too, since \emph{tais taiḥ}, “by those in each case,” is already distributive. Take the quotient of each tabular Sine divided by the first Sine. Take that quotient as many times as the second Sine difference falls short of the first.}{कुतः पुनस्तावद्भिरूनत्वम्\Dn{} स्वस्वपूर्वज्यार्धखण्डात्\Dn{} अत्र निरन्तरयोरुभयोर्ज्यार्धयोरन्तराण्येवानीयन्ते\Dn{} अतः पूर्वपूर्वखण्डज्यातः फलशोधनेनोत्तरोत्तरखण्डज्याः सिध्यन्ति\Dn{} तत्तत्प्रथमज्यार्धांशैरित्यत्रापि वीप्सा कार्या, यतस्तैस्तैरिति वीप्सा कृता\Dn{} तत्तत्पिण्डज्यायाः प्रथमज्यार्धेन हृतं फलम्\Dn{} तानि तावन्ति कार्याणि, यैः प्रथमखण्डाद् द्वितीयखण्डज्यार्धमूनमिति\Dn{}}
\Row{That is, multiply the tabular Sine by the difference between the first two Sine differences and divide by the first Sine. Subtract the quotient from the preceding Sine difference to get the next one. In other words, divide the second tabular Sine by the first Sine, multiply the quotient by the difference between the first two Sine differences, and subtract it from the second Sine difference. What is left is the third Sine difference. The order of multiplication and division makes no difference to the result, so multiply each tabular Sine by the difference between the first two Sine differences and divide by the first Sine itself. Subtract the result from the last of the Sine differences you have already found. That gives the Sine difference that comes next. Find all the remaining Sine differences in just the same way.}{अयमर्थः~— प्रथमद्वितीययोरन्तरेण गुणितपिण्डज्यार्धात् प्रथमज्याहृते यल्लब्धं, तेनोनं पूर्वखण्डज्यार्धं तदुत्तरखण्डज्यार्धं स्यात्\Dn{} एतदुक्तं भवति~— द्वितीयाज्ज्यापिण्डात् प्रथमज्यार्धेन भागं हृत्वा यदाप्तं तत् पुनः प्रथमद्वितीयान्तरेण च हत्वा द्वितीयात् खण्डज्यार्धाच्छोध्यम्\Dn{} तत्र शिष्टं तृतीयखण्डज्यार्धं स्यादिति\Dn{} तत्र गुणनहरणयोः क्रमभेदेन फलभेदाभावात् प्रथमद्वितीयज्याखण्डान्तरेण तत्तत्पिण्डजीवां हत्वा प्रथमज्यार्धेनैव विभजेत्\Dn{} तत्फलं चानीतेषु खण्डज्यार्धेषु चरमखण्डज्यातो विशोधयेत्\Dn{} ततस्तदनन्तरखण्डज्यार्धं स्यात्\Dn{} एवमेव शेषाणि सर्वाणि खण्डज्यार्धानि स्युः\Dn{}}
\Row{\Mk{mG12.26}{106}{107}{0}{0}So take the difference between 225 and 224, which is just under 1, multiply it by their sum, the second tabular Sine, and divide by 225 itself. Subtract the result from 224. What is left is the number 222. In the same way, take the sum of the first three numbers beginning with 225, the third tabular Sine, multiply by the same difference between 225 and 224, and divide by the same 225. The fourth Sine difference is 222 less the result; it comes to 219. So in every case multiply the tabular Sine by that very difference between the first and second Sine differences, divide by the first Sine, and subtract the quotient from the last of the differences you have found. Take what is left as the next difference. That is what he means by “the others.” Starting with the second, find the remaining Sine differences by subtracting the difference between each one and its predecessor from that predecessor.}{तस्मान्मखिभख्योरन्तरेणेषन्न्यूनेन रूपेण मखिभखियोगं द्वितीयज्यापिण्डं हत्वा मख्यैव विभजेत्\Dn{} फलमपि भखितः शोधयेत्\Dn{} तत्र शिष्टं फखिसंख्यं भवति\Dn{} एवं मख्यादित्रययोगं तृतीयज्यापिण्डं तेनैव मखिभख्यन्तरेण हत्वा तेनैव मखिसंख्येन विभजेत्\Dn{} तत्र लब्धफलहीनफखितुल्यं चतुर्थं खण्डज्यार्धं धखिसंख्यं स्यात्\Dn{} एवं तत्तज्ज्यार्धपिण्डमाद्यद्वितीयान्तरेणैव हत्वा प्रथमज्यार्धेनैव विभज्य लब्धं लब्धेष्वन्त्याद् विशोध्य शिष्टं तदनन्तरज्याखण्डतया ग्राह्यम्\Dn{} तदुक्तं शेषाणीति\Dn{} द्वितीयात् प्रभृति शेषाणि स्वपूर्वयोरन्तरस्य पूर्वशोधनेन साध्यानीति\Dn{}}
\HeadD{The proportion behind the rule}
\Row{The \emph{Sūryasiddhānta} has this same rule of three too:}{एतदेव त्रैराशिकं सूर्यसिद्धान्तेऽपि—}
\VerseQ{\PrEn{G047}{47}An eighth of the minutes in one sign is called the first Sine. Divide it by itself, take away the quotient, and add what is left to the first Sine: that gives the second.}{\PrSa{G047}{47}“राशिलिप्ताष्टमो भागः प्रथमज्यार्धमुच्यते\Dn{}\\ तत्तद्विभक्तलब्धोनमिश्रितं तद्वितीयकम्\DDn{}}
\VerseQ{In the same way, keep dividing the tabular Sine by the first. By adding in the Sine differences with the quotients taken out, you get the 24 tabular Sines in order. \Src{\emph{Sūryasiddhānta} 2.15–16}}{आद्येनैवं क्रमात् पिण्डाद् भङ्क्त्वा लब्धोनितैर्युतैः\Dn{}\\ खण्डकैः स्युश्चतुर्विंशज्यार्धपिण्डाः क्रमादमी\DDn{}”}
\Row{That is how the text sets it out. There the multiplication by the fruit is not shown, because the fruit is about 1. Here too the difference between 225 and 224 is just 1. When you find the first two Sine differences by the principle of subdivision, keeping the fractional parts, the difference between them is about 1 minute less \Fr{1}{27} of a minute. So there is nothing wrong with treating the fruit as 1. But not stating the fruit there leaves the rule of three hidden. Here, then, the honored Āryabhaṭa sets it out plainly so you can see the reasoning behind it.}{इत्यनेन ग्रन्थेन प्रदर्शितम्\Dn{} तत्र फलस्य प्रायेण रूपसंख्यत्वात् फलगुणनं न प्रदर्शितम्\Dn{} अत्रापि मखिभख्योरन्तरमेकमेव\Dn{} ज्याच्छेदविधानन्यायसिद्धयोः सावयवयोः प्रथमद्वितीयखण्डयोरेवान्तरं प्रायेण सप्तविंशांशोनैका कला\Dn{} अतः फलस्य रूपसंख्यत्वाश्रयणं न दुष्यति\Dn{} किन्तु तत्र फलाप्रदर्शनात् त्रैराशिकस्य निगूढत्वात् तद्युक्तिज्ञापनायेह भगवतार्यभटेन तत् त्रैराशिकं विस्पष्टं प्रदर्श्यते\Dn{}}
\Row{But how do you put this as a rule of three? Here is the answer. If this tabular Sine gives this much difference between the Sine differences for the two equal arcs on either side of it, how much difference will this other tabular Sine give between the Sine differences for two arcs of that same length on either side of it? So it is not only the first Sine that can serve as the measure, and not only the difference between the first two Sine differences that can serve as the fruit. Every Sine can take its turn as the measure. And of the two pieces of the circumference on either side of the tip of the Sine that serves as the measure, it is only when the pieces are equal that the difference between their Sine differences serves as the fruit. So there are many possible measures and fruits here. For the wish, though, what you have to find is the difference between the Sine differences for the two arcs on either side of whatever Sine you want. For that Sine is the one you want here.}{कथं पुनरत्र त्रैराशिकवाचोयुक्तिः\Dn{} उच्यते\Dn{} यद्येतावत्या पिण्डज्यया तामभितःस्थितयोस्तुल्यपरिमाणयोश्चापयोः खण्डज्यान्तरमेतावल्लभ्यते, तदैतावत्या पिण्डज्ययेमां पिण्डज्यामभितस्तत्तुल्ययोश्चापयोः खण्डज्यान्तरं कियत् स्यात्\Dn{} तस्मान्न केवलमाद्यज्याया एव प्रमाणत्वं, नाप्याद्ययोः खण्डज्ययोरन्तरस्य फलत्वं च, पर्यायेण सर्वासामपि जीवानां प्रमाणत्वं स्यात्\Dn{} प्रमाणभूतज्याग्रमभितः स्थितयोः वृत्तपरिधिखण्डयोस्तुल्ययोरेव खण्डज्यान्तरस्य फलत्वं च स्यात्\Dn{} अतोऽत्र बहूनि प्रमाणफलानि सम्भवन्ति\Dn{} इच्छा पुनरभीष्टज्यामभितश्चापखण्डयोः खण्डज्यान्तरं ज्ञेयम्\Dn{} सा हि तत्राभीष्टज्या\Dn{}}
\Row{But how can the rule of three work for Sines, when an arc and its Sine don’t increase and decrease in the same way? It is only when two things increase and decrease in the same way that either can serve as a sign from which to infer the other. Here the Sine does not increase in proportion to its arc, so the rule of three cannot be used. Isn’t that why he showed how to find it by making triangles and other figures instead? There is nothing wrong with that. It is only when you are finding the Sine from the arc or the arc from the Sine that the rule of three does not apply. For there it is the Sine and its arc that do not increase and decrease alike. But Sines can serve as signs of one another, so the rule of three works perfectly well with them. Just as you can find the Sines in one circle from the Sines in another, measured in the same units, as is shown in various places, so here too the differences between the Sine differences increase and decrease in proportion to the Sines. Since the Sines and the differences of their differences are invariably linked, you can perfectly well use the rule of three to find one from the other.}{कथं पुनर्ज्यासु त्रैराशिकं घटते, ज्याचापयोर्वृद्धिह्रासयोर्वैरूप्यात्\Dn{} ययोर्वृद्धिह्रासयोस्तुल्यरूपत्वं तयोरेवेतरेतरं लिङ्गलिङ्गिभाव उपपद्यते\Dn{} अत्र तु न चापवृद्ध्यनुरूपैव तज्ज्यावृद्धिरिति त्रैराशिकस्याप्रवृत्तेस्त्रिभुजादिक्षेत्रपरिकल्पनयैव तदानयनं प्रदर्शितमिति चेत्\Dn{} नैष दोषः\Dn{} चापेन ज्यानयन एव त्रैराशिकस्याप्रवृत्तिः, ज्यया चापानयनेऽपि\Dn{} तयोरेव वृद्धिह्राससाम्याभावात्\Dn{} जीवासु पुनः परस्परं लिङ्गलिङ्गिभावसंभवात् त्रैराशिकं युक्तमेव\Dn{} यथैकवृत्तगताभिर्ज्याभिरितरवृत्तगतानां ज्यानां तुल्यमानेन मीयमानानामानयनं तत्रतत्रोच्यमानं घटते, एवमत्रापि ज्यावृद्धिह्रासवशादेव तत्खण्डान्तरवृद्धिह्रासावपीति जीवानां खण्डान्तराणां च मिथो नियमाज्ज्ञातेनान्यानयनं युक्तमेव त्रैराशिकेनेति\Dn{}}
\HeadD{Finding differences with a chord}
\Row{\PrEn{G048}{48}You can see the proof by working out the Sine differences themselves. But how do you find the Sine differences, and what is the proof? Here is how:}{अत्र वासना खण्डज्यानयनद्वारा बोध्या\Dn{} \PrSa{G048}{48}कथं पुनः खण्डज्यानयनं तद्वासना वा\Dn{} उच्यते\Dn{}}
\VerseQ{For every arc segment here, take the full chord of one arc, as a hypotenuse, for the wish, and half the diameter for the measure.}{“एकचापसमस्तज्या श्रुतिरूपाखिलेष्वपि\Dn{}\\ चापभागेष्विहेच्छा स्यान्मानं व्यासदलं तथा\DDn{}}
\VerseQ{The Cosine and the base Sine at the midpoint of each arc are the two fruits. The fruits of the wish are the two Sine differences you want to find, for the base and for the upright.}{तत्तत्कार्मुकमध्याग्रे कोटिदोर्ज्ये फले उभे\Dn{}\\ इच्छाफले तु दोःकोट्योः खण्डज्ये ज्ञेयता ययोः\DDn{}}
\VerseQ{\Mk{mG12.64}{0}{0}{28}{28}With these, work two rules of three for the two differences, arc by arc.}{त्रैराशिकद्वयं कार्यं चापे चापे तयोश्च तैः\Dn{}”}
\Row{\Mk{mG12.65}{108}{108}{0}{0}To show this, draw an evenly round circle, make the mother and father lines, and mark the divisions of the arc on the circumference. Make a rod as long as the radius. Below its tip, at a distance equal to the arrow of half an arc, fasten a rod straight across it as long as the full chord of one arc. Put the foot of the first rod at the center of the circle and turn it. As the rod turns, show all the base Sines and Cosines that end at its tip, and all their Sine differences. When its tip touches the midpoint of the first arc segment, the two ends of the crosswise rod touch the two ends of the first arc. Then show the reasoning for finding the two Sine differences, for base and upright, on that first arc. Or you can work out the reasoning by drawing just two lines to match the two rods.}{तत्प्रदर्शनाय समवृत्तमालिख्य मातृपितृरेखे कृत्वा तत्परिधिं चापभागाङ्कितं कृत्वा व्यासार्धतुल्यां शलाकां निर्माय तदग्रादधः अर्धचापबाणान्तरे तत्समतिर्यक्शलाकामेकचापसमस्तज्यातुल्यां दृढीकृत्य तन्मूलं वृत्तकेन्द्रगं कृत्वा भ्रामयेत्\Dn{} तस्यां भ्राम्यमाणायां तदवधिकभुजाकोटिज्यास्तत्खण्डज्याश्च सर्वा एव प्रदर्श्याः\Dn{} तदग्रं यदा प्रथमचापखण्डमध्यं स्पृशति तदा तच्छलाकाग्रे अपि प्रथमचापाग्रद्वयं स्पृशतः\Dn{} तदा प्रथमचापगते ये दोःकोटिखण्डज्ये तयोरानयनयुक्तिः प्रतिपाद्या\Dn{} तत्र शलाकाद्वयानुसारिण्यौ द्वे एव रेखे कृत्वा वा तद्युक्तिर्निरूप्या\Dn{}}
\Row{The line that ends at the midpoint of the arc and is as long as the radius is one hypotenuse. The line at right angles to it, as long as the full chord and cutting across the arc segment, is the other. The one as long as the radius is the measure; the other is the wish. The Cosine and base Sine that touch the tip of the radius are the two fruits. The Sine of this arc, running south–north, is the fruit of the wish in one of the rules of three. And the arrow of this arc is the fruit of the wish in the other. With the other arc segments too, the line that ends at the midpoint of each arc is as long as the radius and is always the same measure. And the full chord, at right angles to it and equal to the distance between the ends of each arc, is likewise the same everywhere. The only things that change from place to place are the fruits of the wish.}{तत्र चापमध्याग्रा व्यासार्धतुल्या या रेखा, सा ह्येका श्रुतिः\Dn{} तद्विपरीता समस्तज्यातुल्या या तच्चापावगाहिनी रेखा, साप्यन्या\Dn{} तयोर्व्यासार्धतुल्यायाः प्रमाणत्वमिच्छात्वम् अन्यस्याश्च\Dn{} ये पुनर्व्यासार्धाग्रस्पृष्टे कोटिभुजज्ये ते एव फले\Dn{} या पुनस्तस्य चापस्यार्धज्या दक्षिणोत्तरायता, सा चैकस्मिंस्त्रैराशिक इच्छाफलम्\Dn{} यश्चास्य चापस्य बाणः स चान्यस्मिन्निच्छाफलम्\Dn{} एवमन्येष्वपि चापखण्डेषु तत्तच्चापमध्याग्रा रेखा व्यासार्धतुल्यैकैव सर्वत्र प्रमाणम्\Dn{} तद्व्यस्तदिक्का तत्तच्चापाग्रान्तरालतुल्या समस्तज्यापि सर्वत्र समानैव\Dn{} तत्रतत्रेच्छाफलयोरेव पुनर्विशेषः\Dn{}}
\Row{\PrEn{G049}{49}When you are finding the base Sine difference, the fruit of the measure is the Cosine ending at the midpoint of the arc. The fruit of the wish is the base Sine difference. For that is the one you want to find. To find the upright difference, though, it is the base Sine that is the fruit of the measure. The upright Sine difference is the fruit of the wish. But how can you use these in a rule of three? Because the two hypotenuses, the full chord that is the wish and the radius that is the measure, are at right angles to each other, and the fruit of the measure and the fruit of the wish are at right angles to each other too. The less the radius as hypotenuse runs east–west and the more it runs south–north, the less the full chord that is the wish runs south–north and the more it runs east–west.}{तत्र भुजाज्याखण्डे ज्ञेये\Dn{} तत्तच्चापमध्याग्रा कोटिज्या प्रमाणफलम्\Dn{} इच्छाफलं च भुजाखण्डज्या\Dn{} तस्या ज्ञेयत्वात्\Dn{} कोटिखण्डानयने पुनर्दोर्ज्यैव प्रमाणस्य फलम्\Dn{} कोटिखण्डज्या चेच्छाफलम्\Dn{} कथं पुनरत्रैभिस्त्रैराशिकं युज्यते\Dn{} कर्णरूपाया इच्छायाः समस्तज्यारेखायाः कर्णरूपाया व्यासार्धरेखायाश्चेतरेतरं व्यस्तदिक्कत्वे सति प्रमाणफलस्येच्छाफलस्य चेतरेतरं व्यस्तदिक्कत्वात्\Dn{} \PrSa{G049}{49}व्यासार्धात्मकस्य कर्णस्य यथा यथा पूर्वापरत्वं हीयते दक्षिणोत्तरत्वं वर्धते च इच्छात्मकसमस्तज्याया अपि तथा तथा दक्षिणोत्तरत्वं हीयते वर्धते च पूर्वापरत्वम्\Dn{}}
\Row{But what does it mean for these two lines to run east–west or south–north? And how does either extent increase or decrease? Here is what I mean. Everyone agrees that when a line runs exactly east–west it has no south–north extent at all, and when it runs exactly south–north it has no east–west extent at all. But when the hypotenuse you are turning slants even a little from east–west, it has some south–north extent as well. For the moving tip on the circumference lies north of the end at the center of the circle, so the line has a south–north extent too. Turn it a bit farther and it slants still more from east–west, since the east–west lines through the two ends are now farther apart. Keep turning it and the two south–north lines through the ends come closer and closer together as the gap between the east–west lines through the ends widens. So the east–west extent gets smaller and smaller. These two distances are the base and upright of the hypotenuse.}{किं पुनरनयोः पूर्वापरत्वं दक्षिणोत्तरत्वं वा\Dn{} कथं वा तयोर्वृद्धिह्रासौ\Dn{} उच्यते\Dn{} यदा तावत् पूर्वापरायतत्वं तदा न दक्षिणोत्तरत्वं मनागपि, यदा पुनर्दक्षिणोत्तरायतत्वं तदा पूर्वापरत्वमपि नैव स्यादित्येतत् सर्वेषां संप्रतिपन्नमेव\Dn{} यदा पुनस्तत्कर्णस्य भ्राम्यमाणस्य पूर्वापरदिगपेक्षयेषत्तिर्यक्त्वं तदा दक्षिणोत्तरत्वमपि तावत् स्यात्\Dn{} यतस्तयोर्वृत्तमध्यगताग्रात् परिधिगताग्रस्य भ्राम्यमाणस्योत्तरत एव स्थितिः, ततो दक्षिणोत्तरत्वमपि स्यात्\Dn{} पुनरपि भ्राम्यमाणं कियन्तंचित् प्रदेशं गत्वा पूर्वापरदिगपेक्षया ततोऽपि तिर्यक्त्वं प्राप्नोति यतस्तदग्रगयोः पूर्वापरसूत्रयोः विप्रकर्षस्तदानीं महान् स्यात्\Dn{} एवं पुनःपुनरप्यग्रगतपूर्वापरसूत्रविप्रकर्षानुरूपमग्रद्वयगतयोर्दक्षिणोत्तरसूत्रयोर्विप्रकर्षस्य क्रमेण ह्रासाच्च पूर्वापरत्वं क्रमेण हीयते\Dn{} तावेव विप्रकर्षौ तत्कर्णस्य भुजाकोटी स्तः\Dn{}}
\HeadD{Which sides give the differences}
\Row{If the base runs south–north, the upright runs east–west. The hypotenuse of the wish lies straight across the hypotenuse of the measure, so the base and upright in the wish figure are each at right angles to their counterparts in the measure figure. So if the east–west Sine is the upright for the radius as hypotenuse, it is the south–north line that is the upright for the full chord as hypotenuse. That is the base Sine difference. For by the bases we mean the Sines that run south–north here, so their differences have to run south–north too.}{तत्र यदि दक्षिणोत्तरत्वं भुजायास्तर्हि पूर्वापरता कोट्याः स्यात्\Dn{} प्रमाणकर्णादिच्छाकर्णस्य समतिर्यग्गतत्वात्\Dn{} प्रमाणक्षेत्रभुजाकोटिभ्यां व्यस्तदिक्के एव इच्छाक्षेत्रगते ते इति पूर्वापरायताया ज्याया व्यासार्धकर्णस्य कोटित्वाद् दक्षिणोत्तरायतैव समस्तज्याकर्णस्य कोटिः\Dn{} सैव भुजाखण्डज्या\Dn{} यतो दक्षिणोत्तरायतानां जीवानां भुजात्वमिह विवक्ष्यते, ततस्तत्खण्डानामपि दक्षिणोत्तरायतत्वमेव युज्यते\Dn{}}
\Row{For you see, the first Sine, with its tip touching the end of the first arc, runs due south–north. So does the second Sine, the Sine of two arcs. It touches the end of the second arc and runs due south–north. The uprights of both go due west from the tips of their respective bases, as far as the south–north line. Look where the upright of the first Sine touches the second Sine: the part of the second Sine north of that point is the second Sine difference. The part to the south is equal to the first Sine. So the Sine difference, the difference between the first and second Sines, runs south–north. The piece of the upright that extends beyond the second Sine is the upright Sine difference for that arc segment. So the upright Sine difference always runs east–west.}{तथाहि~— प्रथमार्धज्या तावत् प्रथमचापाग्रस्पृष्टाग्रा समदक्षिणोत्तरायतैव\Dn{} एवं चापद्वयार्धज्यापि द्वितीया\Dn{} सा च द्वितीयचापाग्रस्पृष्टा समदक्षिणोत्तरायतैव\Dn{} ये च पुनस्तयोरुभयोः कोट्यौ ते अपि तत्तद्भुजाग्रात् प्रभृति प्रत्यगायते एव दक्षिणोत्तरायतसूत्रावधिके स्तः\Dn{} तत्र प्रथमज्यायाः कोटिर्द्वितीयज्यां यत्र स्पृशति तत उत्तरतो यो द्वितीयज्यायाः खण्डः स एव द्वितीयो ज्याखण्डः\Dn{} दक्षिणखण्डश्च प्रथमज्यातुल्यः\Dn{} एवं प्रथमद्वितीयज्ययोरन्तरात्मकस्य ज्याखण्डस्य दक्षिणोत्तरायतत्वम्\Dn{} यत् पुनः कोटिखण्डो द्वितीयज्याया ऊर्ध्वगत एव तच्चापभागे कोटिज्याखण्डः\Dn{} ततः कोटिज्याखण्डस्य सर्वत्र पूर्वापरायतत्वम्\Dn{}}
\Row{\PrEn{G050}{50}These same two are the upright and the base, respectively, when you take the full chord as hypotenuse. For the full chord in that arc segment stretches from one end of the arc to the other, so its length is the distance between the tips of the base and upright. And the hypotenuse is just that distance between the tips of the base and upright. That is why the full chord of one arc is the hypotenuse here.}{\PrSa{G050}{50}तयोरेव समस्तज्याकर्णापेक्षया कोटिभुजात्मकत्वमपि\Dn{} यतः समस्तज्या च तस्मिंश्चापखण्डे तदग्रान्तरावगाहिनी सती भुजाकोट्यग्रान्तरालतुल्या\Dn{} भुजाकोट्यग्रविवरमेव हि कर्णश्च\Dn{} तस्मादेकचापसमस्तज्यायास्तत्र कर्णत्वम्\Dn{}}
\Row{\Mk{mG12.115}{109}{109}{0}{0}So here is the rule of three. If the radius as hypotenuse has for its upright the east–west Sine that touches its tip in the circle, how long is the upright of the full chord taken as hypotenuse at right angles to the radius, with its upright running south–north, at right angles to the upright of the radius? That is the rule of three for finding the base Sine difference. For the base Sine difference is the upright for the full chord as hypotenuse. The rule of three for finding the upright difference of that arc goes the same way. If the radius taken as hypotenuse, running at right angles to the middle stretch of this arc, has for its base the south–north base Sine in the circle, how long is the east–west base at right angles to that base when the hypotenuse is the full chord, which runs in the direction of the middle stretch of the arc and at right angles to the radius? This is how you also find the upright Sine difference, the base of the full chord that follows the direction at the midpoint of each arc. So the base and upright Sine differences decrease and increase in step with the Cosines and base Sines, respectively. That is why we use this procedure on the arcs here. Of the two Sine differences, the base and the upright, hidden in their respective arrows, find the south–north base Sine difference in the same way. It is the upright of the full chord taken as hypotenuse for each of the equal arc segments, whether in degrees or in minutes, as you go on from the start of the quadrant and the full chords follow the direction at each midpoint. The upright differences, which are the arrow differences and are the bases of those hypotenuses, are found in just the same way.}{तत इदं त्रैराशिकम्\Dn{} यदि व्यासार्धकर्णस्य वृत्तगता पूर्वापरायता ज्या स्वाग्रस्पृष्टा कोटिः तदास्याः समस्तज्यायाः कर्णरूपायास्तत्कर्णव्यस्तदिक्काया व्यासार्धकर्णकोटिव्यस्तदिक्का दक्षिणोत्तरायता कोटिः कियतीति भुजाखण्डज्यानयने त्रैराशिकम्\Dn{} समस्तज्याकर्णस्य कोटित्वाद् भुजाखण्डज्यायाः\Dn{} एवं पुनस्तच्चापगतकोटिखण्डानयने त्रैराशिकम्\Dn{} एतच्चापमध्यावयवविपरीतदिक्कस्य व्यासार्धतुल्यस्य कर्णस्य भुजा यदि वृत्तगता भुजाज्या दक्षिणोत्तरायता तदा तच्चापमध्यभागसमदिक्कायास्तत्कर्णव्यस्तदिक्कायाः समस्तज्यायाः कर्णरूपा या भुजा तद्भुजाविपरीतदिक्का पूर्वापरायता कियतीति समस्तज्यायास्तत्तच्चापमध्यदिगनुसारिण्या भुजारूपा कोटिखण्डज्याप्यानीयते\Dn{} एवं भुजाकोटिखण्डज्ययोः कोटिभुजाज्याह्रासवृद्ध्यनुरूपे ह्रासवृद्धी इति कर्मेदमिह चापानामिष्यते\Dn{} स्वेषुगूढयोः खण्डज्ययोर्भुजाकोट्योर्भागानां वा कलात्मनाम् एवं पदादेः प्रभृति समपरिमाणानां चापभागानां तत्समस्तज्याकर्णानां च तन्मध्यदिगनुसारेण वर्धमानानां कोटिरूपा दक्षिणोत्तरायता भुजाखण्डज्याप्यानेया\Dn{} तद्भुजारूपाणां कोटिखण्डानां बाणखण्डानामप्यानयनमेवमेव\Dn{}}
\Row{What I have said is not just for arcs that each measure \Fr{1}{24} of a quarter of the circumference. But if not, what fractions of the circumference is it meant for? There is no restriction. It is for any fractions you want, no matter how many parts you divide the circumference into. So even if the arcs measure just a degree or a minute, you still find the differences of the base Sines and Cosines for whichever arc segment you want in just the same way. That is how you find the Sine differences.}{यदेतदुक्तं तन्न केवलं परिधिपादचतुर्विंशांशचापानामेव\Dn{} नेष्यते कतिथानां पुनः परिध्यंशानामिति चेद् न\Dn{} यावतिथानां कतिथानांचित् सर्वेषामेवाभीष्टानाम्\Dn{} तेन भागकलामात्रमितानामपि चापानां मध्येऽभीष्टचापखण्डगतयोर्भुजाकोटिज्ययोः खण्डज्ययोरप्यानयनमेवमेवेष्यते\Dn{} इत्युक्तं खण्डज्यानयनम्\Dn{}}
\HeadD{How the midpoint Cosines differ}
\Row{\PrEn{G051}{51}Now how do you find, in order, the growing differences between successive Sine differences when those Sine differences themselves shrink from the first onward? I will show the reasoning for that right here too. We have established that the base Sine differences for the successive arcs decrease in step with the Cosines that end at their midpoints, and that the arrow differences of the base Sines, which equal the upright differences, increase step by step in proportion to the base Sines at those midpoints. Since the increases and decreases of each kind of Sine difference follow the increases and decreases of the other kind of Sine, the differences between the former must follow the differences between the latter. Take an example. To find the first Sine difference you use the Cosine of the base Sine for half an arc, which ends at the midpoint of the arc for that difference. In the same way, to find the second Sine difference you use the Cosine for the base Sine of an arc and a half, that is, the Sine at 22\,\Fr{1}{2} steps. The two correspond in the same way. So the difference between the first and second Sine differences is known from the difference between the Cosines at their midpoints. And you know the difference between the midpoint Cosines from the base Sine at the midpoint of the arc that connects them.}{कथं पुनराद्यात् प्रभृति ह्रसतां तत्तज्ज्याखण्डानामन्तराणि क्रमेण वर्धमानान्यानीयन्ते इति तद्युक्तिरप्यत्रैव प्रदर्श्यते\Dn{} स्वस्वचापमध्याग्रकोट्यनुसारेण तत्तच्चापभुजाखण्डानां ह्रासः, स्वचापमध्याग्रभुजानुसारेण कोटिखण्डतुल्यानां भुजाचापबाणखण्डानां क्रमेण वृद्धिश्च इत्येतदिह सिद्धम्\Dn{} यस्मात् खण्डज्यानां वृद्धिह्रासावितरेतरज्यावृद्धिह्रासानुसारेण तस्मात् तदन्तरानुसारेण च तदन्तराणां स्यात्\Dn{} \PrSa{G051}{51}तद्यथा~— यथा प्रथमखण्डज्यानयनसाधनं चापार्धभुजायाः कोटिज्या तत्खण्डज्यासंबन्धिचापमध्याग्रा तथा द्वितीयखण्डज्यायाश्चाध्यर्धभुजाचापकोटिज्या सार्धद्वाविंशतिज्यासाधनम्\Dn{} अनुरूपत्वात् तयोः\Dn{} तस्मादाद्यद्वितीयखण्डज्ययोरन्तरं तन्मध्यगतकोटिज्ययोरन्तरवशात् ज्ञायते\Dn{} चापमध्यगतयोः कोट्योरन्तरं च स्वसम्बन्धिचापमध्यगतभुजाज्यावशात्\Dn{}}
\Row{\Mk{mG12.135}{110}{110}{0}{0}Put the second half of the first arc together with the first half of the second, and the arc you get is equal to one whole arc. For it is the sum of the two halves. So its midpoint is the spot on the circumference that the tip of the first Sine touches. So use the first Sine to find the difference of the two Cosines, just as before. As I have said more than once, equal arcs everywhere have the same full chord. So multiply that full chord by the first base Sine and divide by the radius. What you get is the difference between the Cosines reaching the midpoints of the first and second arcs. Thus with the same operation as before, you find the upright difference here from the base Sines at the junctions of the arcs, the very ones given in the table. For it is the difference of the two midpoint Cosines that is being found here. Earlier, because it was the difference between the midpoint Cosines that was being found, the full chord was multiplied by the base Sine at the midpoint. That is the only difference. There is no difference, then, in either the rule of three or the reasoning for it. So the differences between the Cosines used to find the base Sine differences have been found by that very rule of three for the upright differences.}{प्रथमचापस्योत्तरार्धं द्वितीयचापस्याद्यार्धं चैकीकृत्य यश्चापभागः कल्प्यते स च कृत्स्नचापतुल्यः\Dn{} तदर्धद्वयैक्यात्\Dn{} तस्मात् तन्मध्यं प्रथमज्याग्रस्पृष्टः परिधिभागः\Dn{} तस्मात् प्रथमज्यया तयोः कोट्योरन्तरं प्राग्वदेवानेयम्\Dn{} समस्तज्या पुनस्तुल्येषु चापेषु सर्वत्रैव समाना इत्येतदसकृदावेदितम्\Dn{} तस्मात् तां समस्तज्यां प्रथमभुजज्यया निहत्य व्यासार्धेनैव हृत्वा प्रथमद्वितीयचापमध्याग्रयोः कोट्योरन्तरं लभ्यते\Dn{} एवं पूर्वोक्तेनैव कर्मणा चापभागसन्धिगताभिः पठिताभिरेव भुजाज्याभिरत्र कोटिखण्डानयनं क्रियते चापमध्यगतयोः कोट्योरन्तरं ह्यत्रानीयत इति\Dn{} पूर्वत्र चापमध्यगयोः कोट्योरन्तरस्यानीयमानत्वात् तन्मध्यगतभुजज्यया समस्तज्या हन्यत इत्येव केवलं विशेषः\Dn{} तेन त्रैराशिकस्य तद्युक्तेर्वा न विशेषः\Dn{} एवं भुजाखण्डानयनसाधनानां कोटीनामन्तराणि कोटिखण्डानयनोक्तत्रैराशिकेनैव सिद्धानि\Dn{}}
\HeadD{Finding the differences of differences}
\Row{Now here is how to use those to find the differences between the base Sine differences. Take the difference between the Cosine at the midpoint of the first arc and the one at the midpoint of the second, multiply it by the full chord, and divide it by the Radius. The quotient is the difference between the first and second Sine differences. Here is why. The larger of the two Cosines, the one that touches the midpoint of the first arc, multiplied by the full chord and divided by the Radius, gives the first Sine difference. That is the first Sine itself, since the first difference and the first tabular Sine are one and the same. You find the second base Sine difference in just the same way. Multiply the Cosine at the midpoint of the second arc by the same full chord and divide by the Radius. What you get is the second Sine difference.}{तैः पुनर्भुजाखण्डान्तरानयनमेवम्\Dn{} प्रथमचापमध्यगताया द्वितीयचापमध्यगतायाश्च कोट्या यदन्तरं तच्च समस्तज्यया निहत्य त्रिज्ययैव हरेत्\Dn{} तत्र यल्लब्धं तदेव प्रथमद्वितीयखण्डज्ययोरन्तरम्\Dn{} तद्युक्तिश्चैवम्\Dn{} तयोः कोट्योर्या महती प्रथमचापमध्यस्पृष्टाग्रा तया समस्तज्यां निहत्य त्रिज्ययैव हृत्वाप्तं प्रथमज्याखण्डः\Dn{} आद्यस्य खण्डस्य पिण्डस्य चैकत्वात् प्रथमज्यैव सा\Dn{} द्वितीयभुजाखण्डज्यानयनमप्येवम्\Dn{} या च पुनर्द्वितीयचापमध्यगता कोटिस्तया च समस्तज्यामेव निहत्य त्रिज्ययैव हृत्वाप्तं द्वितीयो ज्याखण्डः\Dn{}}
\Row{\PrEn{G052}{52}\Mk{mG12.153}{111}{111}{0}{0}So in working out the two cases the wish and the measure are the same. For the wish is just the full chord of a single arc, the same for every arc. And the measure is just the Radius. The Cosine at the midpoint of the first arc is the fruit for finding the first Sine difference, and the one at the midpoint of the second is the fruit for finding the second difference. So it is only the multiplicands that differ in the two cases, not the multiplier or the divisor. For he tells us to use the fruit as the multiplicand in the words, “In the rule of three, multiply the fruit by the wish.” So take out just the difference between the multiplicands, multiply it by the full chord, and divide by the Radius. The quotient is the difference between the two Sine differences that are the fruits of the wish. This follows from the principle of multiplication by parts explained earlier. And here the difference between the multiplicands is the difference between the Cosines. For to find a base Sine difference, it is the Cosine at the midpoint that serves as the fruit and is therefore the multiplicand. The difference between the Cosines is in proportion to the base Sine at the junction of the arcs. For it is that Sine that is the multiplicand in that calculation.}{इत्येतयोरुभयोरप्यानयनेऽपि तुल्ये एवेच्छाप्रमाणे\Dn{} यतः सर्वचापेषु समानैकचापसमस्तज्यैवेच्छा\Dn{} त्रिज्यैव च प्रमाणम्\Dn{} प्रथमज्यामध्यगता कोटिः प्रथमज्याखण्डानयने फलं द्वितीयज्यामध्यगता च द्वितीयखण्डानयने इति गुण्ययोरेव केवलमुभयत्र भेदः, न पुनर्गुणकारहारकयोः\Dn{} फलस्य हि गुण्यत्वमुक्तं ‘त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वे’ति\Dn{} \PrSa{G052}{52}अतो गुण्यान्तरमात्रं पृथगुद्धृत्य तत् समस्तज्यया निहत्य त्रिज्ययैव हृत्वाप्तमिच्छाफलभूतयोः खण्डज्ययोरन्तरमित्येतत् पूर्वोक्तेन खण्डगुणनन्यायेनैव सिद्धम्\Dn{} गुण्यान्तरं चेह कोट्यन्तरम्\Dn{} यस्माद् भुजाखण्डानयने तन्मध्यगतायाः फलात्मिकायाः कोटिज्याया एव गुण्यत्वम्\Dn{} तत्कोट्यन्तरं चापसन्धिगतभुजज्यानुरूपम्\Dn{} तस्याश्च तत्र गुण्यत्वात्\Dn{}}
\Row{And each junction of arcs, counting from the start of the quadrant, is the midpoint of an arc made up of two half arcs. So to find the differences between the midpoint Cosines that are the multiplicands for finding the base Sine differences, use the first base Sine and the others in turn as multipliers. Thus when you multiply the full chord by a base Sine and divide by the Radius, the result is a difference of Cosines. That difference is the multiplicand for finding the difference between the Sine differences of the two arc segments on either side of that base Sine’s tip. Multiply it in turn by the full chord and divide by the Radius, and you get the difference between the base Sine differences on either side of that same base Sine. So we find it by two rules of three. One rule of three finds the difference between the Cosines at the midpoints of the arcs. The other finds the difference between the base Sine differences.}{पदादितः प्रभृति चापसन्धिश्च चापदलद्वयात्मकस्य चापभागस्य मध्यम्\Dn{} तस्माद् भुजाज्याखण्डानयनगुण्यानां चापमध्यगतकोटीनामन्तरानयने प्रथमादिभुजज्यैव गुणकारः\Dn{} तस्मात् समस्तज्यां यया भुजज्यया निहत्य त्रिज्यया हरति तत्फलात्मकं कोट्यन्तरं भुजाज्याग्रमभितश्चापभागयोरुभयोर्ज्याखण्डयोरन्तरानयने गुण्यम्\Dn{} तच्च पुनः समस्तज्यया निहत्य त्रिज्यया हृतं तामेव भुजाज्यामभितो भुजज्याखण्डयोरन्तरम्\Dn{} एवमिदं द्वाभ्यां त्रैराशिकाभ्यामानीयते\Dn{} चापमध्यकोट्यन्तरानयनविषयमेकं त्रैराशिकम्\Dn{} इतरद् भुजाखण्डान्तरानयनविषयम्\Dn{}}
\Row{\Mk{mG12.170}{112}{112}{29}{29}In the first, the base Sine at the junction of the segments is the multiplier of the full chord. The divisor is the Radius. The result is the difference between the Cosines. The multiplier of that very difference is the full chord. The divisor is again the Radius. So for the base Sine at the junction of the arcs, the multiplier is the square of the full chord and the divisor is the square of the Radius. The result is the difference between the Sine differences, with the same multiplier and divisor everywhere. Since the base Sine at the junction is the multiplicand, and it is different at the different junctions, only the multiplicand varies. So the result increases and decreases in proportion to the multiplicand. The growth of the Sine differences, then, follows the base Sine alone. Since the two are invariably linked, you can infer one from the other, whichever you know. That is why the rule of three applies here.}{तत्र पूर्वत्र पदसन्धिगता भुजाज्या समस्तज्याया गुणकारः\Dn{} हारस्त्रिज्या\Dn{} तत्फलं कोट्यन्तरम्\Dn{} तस्यैव समस्तज्यैव गुणकारः\Dn{} त्रिज्यैव हारकः\Dn{} तस्माच्चापसन्धिगतभुजाज्यायाः समस्तज्यावर्गो गुणकारः त्रिज्यावर्गो भागहारः\Dn{} फलं खण्डज्यान्तरमिति समानावेव सर्वत्र गुणकारभागहारौ\Dn{} सन्धिगतभुजाज्याया गुण्यत्वात् तस्याश्च तत्तत्सन्धिषु नानात्वाद् गुण्यस्यैव केवलं भेदः\Dn{} तस्माद् गुण्यवृद्धिह्रासानुरूपावेव फलस्यापि वृद्धिह्रासाविति\Dn{} भुजाज्यानुसारिण्येव ज्याखण्डानां वृद्धिरिति तयोर्नियमात् ज्ञातेनान्यस्यानुमानं युक्तमेव\Dn{} अत एव तत्र त्रैराशिकं युज्यते\Dn{}}
\HeadD{Choosing a multiplier and divisor}
\Row{Or put it this way: the square of the full chord is always the multiplier, and the square of the Radius the divisor. Once the rule of three has been established, the difference between the first two Sine differences and the first Sine can serve as multiplier and divisor. How? Put the rule of three this way. If the multiplier is the square of the full chord when the divisor is the square of the Radius, what is the multiplier when the divisor is just the first Sine? In this calculation the square of the full chord is the multiplier of the first Sine. The square of the Radius is the divisor. The result is the multiplier that goes with the first Sine as divisor, and that multiplier is precisely the difference between the first and second Sine differences.}{यद्वा समस्तज्यावर्गः सर्वत्र गुणकारः, त्रिज्यावर्गो भागहार इति\Dn{} ततस्त्रैराशिकसिद्धौ गुणकारभागहारौ प्रथमद्वितीयखण्डज्यान्तरं प्रथमज्या च स्याताम्\Dn{} कथम्\Dn{} तत्रैवं त्रैराशिकम्\Dn{} यदि त्रिज्यावर्गे हारके समस्तज्यावर्गो गुणकारः तदा प्रथमज्यामात्रे हारके कियान् गुणकार इति\Dn{} तत्र प्रथमज्यायाः समस्तज्यावर्गो गुणकारः\Dn{} त्रिज्यावर्गो भागहारः\Dn{} फलं प्रथमज्याया हारकत्वेन जायमानो गुणकारः, स एव च गुणकारः प्रथमद्वितीयज्ययोरन्तरमेव\Dn{}}
\Row{\PrEn{G053}{53}Here is why it comes out like that: in finding the difference between Sine differences, the square of the full chord is the multiplier and the square of the Radius is the divisor. The result for any tabular Sine is the difference between the Sine differences on either side of it. So here too, when you multiply the first Sine itself by the square of the full chord and divide by the square of the Radius, the quotient is the difference between the first and second Sine differences. You could just as well make the second or any later Sine the divisor. In that case the multiplier found by the rule of three would be the difference between the Sine differences at that point. So if you know the difference between any two successive Sine differences, and you know the tabular Sine at the junction of the two arc segments, you can use those two as fruit and measure in the rule of three: If a Sine of this length gives this much difference between the Sine differences for the two arcs that meet at its tip, how much difference will this other tabular Sine give between the Sine differences for the two arcs that meet at its tip? We have shown all this in our \emph{Golasāra}:}{\PrSa{G053}{53}तदानयनमप्येवमेव यतः खण्डज्यान्तरानयने समस्तज्यावर्गो गुणकारः त्रिज्यावर्गो भागहारस्तत्तत्पिण्डज्यायाः फलं पिण्डज्यामभितः खण्डज्यान्तरम्\Dn{} एवमत्रापि प्रथमज्यामेव समस्तज्यावर्गेण हत्वा त्रिज्यावर्गेणैव हृत्वाप्तं फलमपि प्रथमद्वितीयखण्डज्ययोरन्तरमेव\Dn{} एवमेव द्वितीयादिज्यानामपि हारकत्वं यदीष्येत, तदापि त्रैराशिकेनानीतो गुणकारस्तत्र तत्र जायमानं खण्डज्यान्तरमेव\Dn{} तस्माद् ययोर्निरन्तरयोः खण्डज्ययोरन्तरं ज्ञातं, तच्चापखण्डद्वयसन्धिगतपिण्डज्या च ज्ञाता, तदा ताभ्यामपि फलप्रमाणाभ्यां त्रैराशिकं कार्यम्~— एतावत्या ज्यया तदग्रस्पृष्टचापभागयोरुभयोः खण्डज्ययोरन्तरमेतावल्लब्धं तदानया पिण्डज्यया तदग्रस्पृष्टचापद्वयज्याखण्डान्तरं कियदिति\Dn{} एतत्सर्वमस्माभिर्गोलसारे प्रदर्शितं,}
\VerseQ{\Mk{mG12.194}{0}{0}{30}{30}Multiply each Sine by twice the last Sine difference and divide by the Radius. Add the result to the corresponding Sine difference, starting with the last, and subtract the sum from that Sine to get each preceding Sine in turn.}{“द्विघ्नान्त्यखण्डनिघ्नात् तत्तज्ज्यार्धात् त्रिभज्याप्तम्\Dn{}\\ अन्त्यादिखण्डयुक्तं त्याज्यं स्यात् पूर्वपूर्वगुणसिद्ध्यै\DDn{}”}
\Row{That verse and those that follow show it. Here is what this means. It tells you how to find the Sine differences in reverse order. Given the last Sine and the one before it, use this procedure to find the others from those two. Twice the last Sine difference, or twice the first arrow difference, is the multiplier, since the two differences are the same. The divisor, though, is just the Radius. And for the shorter procedure this multiplier and divisor are derived from the two stated before.}{इत्यादिना\Dn{} अस्यायमर्थः\Dn{} अत्रोत्क्रमखण्डज्यानयनमुच्यते\Dn{} तत्रान्त्योपान्त्यज्ययोर्ज्ञातयोस्ताभ्यामितरज्यानयनार्थमिदं कर्म\Dn{} तत्र द्विघ्नान्त्यज्याखण्ड आद्यो वा बाणखण्डो द्विघ्नो गुणकारः, उभयोरेकत्वात्\Dn{} हारकः पुनस्त्रिज्यैव\Dn{} एतौ च गुणहारौ पूर्वोक्ताभ्यां लघुतन्त्रसिद्धौ\Dn{}}
\HeadD{Working backward through the Sines}
\Row{How do you shorten the calculation? Like this:}{कथं पुनर्लघुतन्त्रम्\Dn{}}
\VerseQ{\Mk{mG12.203}{0}{0}{31}{31}Multiply the divisor by any number you choose and divide by the multiplier to get the new divisor. Or multiply the multiplier by that number and divide by the divisor to get the new multiplier.}{“भाजकाद् गुणकारेण निहताद् येनकेनचित्\Dn{}\\ भाजको गुणकाराद् वा भाजकेनाप्यते गुणः\DDn{}}
\VerseQ{\Mk{mG12.204}{113}{113}{0}{0}The number thought of is the number you multiply the dividend by. When you use the number thought of for division instead, it trades places with the result.}{मतिर्भवति सा संख्या हर्तव्यो हन्यते यया\Dn{}\\ मतिरन्यत्वमाप्नोति फलतः खण्डनं प्रति\DDn{}”}
\Row{Here the number thought of is the Radius. If the square of the full chord is the multiplier when the divisor is the square of the Radius, what is the multiplier when the divisor equals the Radius? The quotient is twice the first arrow. That is why he says “multiplied by twice the last Sine difference.”}{इति\Dn{} अत्र त्रिज्या मतिः, यदि त्रिज्यावर्गे हारके समस्तज्यावर्गो गुणकारः तदा त्रिज्यातुल्ये हारके कियानिति\Dn{} तत्राप्तं द्विघ्नप्रथमबाणतुल्यम्\Dn{} अत उक्तं द्विघ्नान्त्यखण्डनिघ्नादिति\Dn{}}
\Row{\PrEn{G054}{54}\Mk{mG12.209}{0}{0}{32}{32}The honored teacher makes the Sine at each step the wish throughout. So the wish, when you want the difference between the last two Sine differences, is the next-to-last Sine. Multiply that Sine by twice the last Sine difference and divide by the Radius: that gives the difference between the last two Sine differences. Add the last Sine difference to it, and you have the next-to-last Sine difference, because the Sine differences get larger at each step as you go backward. Subtract it from the next-to-last Sine to get the tabular Sine below it. Keep going in the same way: add each new difference to the preceding Sine difference, and subtract that from the tabular Sine that is the wish at that step. This gives you each preceding Sine in turn.}{तत्तज्ज्यार्धं हि सर्वत्रेच्छात्वेन भगवतोक्तम्\Dn{} तस्मादन्त्योपान्त्यज्यैवान्त्योपान्त्यखण्डयोरन्तरानयन इच्छाराशिः\Dn{} तस्मादुपान्त्यज्याया द्विघ्नान्त्यखण्डहतायास्त्रिभज्याप्तमन्त्योपान्त्यखण्डयोरन्तरम्\Dn{} तस्मिन्नन्त्यखण्डयुक्ते उपान्त्यखण्डश्च स्यात्\Dn{} उत्क्रमखण्डानां क्रमेणाधिक्यात्\Dn{} \PrSa{G054}{54}तद्धीनोपान्त्यज्या तदधोगता पिण्डज्या स्यात्\Dn{} एवं पुनः पुनरपि तत्तदन्तरयुक्तः पूर्वखण्डः स्वेच्छायाः पिण्डज्यायास्त्याज्यः\Dn{} एवं पूर्वपूर्वगुणसिद्धिः\Dn{}}
\Row{Twice the last Sine difference itself serves as a difference of Sine differences. When one length is negative and the other positive, the sum of their lengths serves as their difference. On either side of the Radius, one of the two Sine differences is negative and the other positive. You add the last Sine difference to the next-to-last Sine to get the greatest Sine. Then you subtract that very same Sine difference from the greatest Sine to get the Sine immediately beyond it in the other quadrant. That is how the first difference is both negative and positive. And that is why the sum of the Sine differences on either side of the Radius serves as their difference. So put the rule of three this way: if a Sine equal to the Radius gives this much difference between the two Sine differences on either side of it, what difference does the Sine you want give between the two on either side of that Sine?}{द्विघ्नोऽन्त्यखण्डोऽपि खण्डान्तरस्थानीयः\Dn{} ऋणधनात्मकयोर्योगो हि खण्डान्तरस्थानीय इति त्रिज्यामभितः खण्डज्ययोरेकस्या ऋणत्वमन्यस्या धनत्वं च स्यात्\Dn{} यस्मादुपान्त्यज्यायामन्त्यखण्डं प्रक्षिप्य परमज्यानीयते पुनस्तस्याः परमज्यायास्तमेवान्त्यज्याखण्डं त्यक्त्वा इतरपदगता तदनन्तरज्यानीयत इति तस्यर्णत्वं धनत्वं च प्रथमस्य\Dn{} एवं त्रिज्यामभितः खण्डयोरुभयोर्योग एवान्तरस्थानीय इति चाशयः\Dn{} तस्मादत्रेयं त्रैराशिकवाचोयुक्तिः~— यदि त्रिज्यातुल्यया एतावत् खण्डज्यान्तरं लब्धं तदेष्टज्यया तामभितः खण्डयोरन्तरं कियदिति\Dn{}}
\Row{Wherever you use the rule of three, put it in words that follow the particular fixed relation. There are many kinds of fixed relation. That is why Pārthasārathi Miśra says, in his discussion of how to establish invariable connection:}{एवं तत्रतत्र नियमानुसारिणी त्रैराशिकवाचोयुक्तिः प्रदर्श्या\Dn{} नियमश्च बहुविधः\Dn{} अतएवोक्तं पार्थसारथिमिश्रेण व्याप्तिनिर्णये~—}
\VerseQ{If a thing of a given kind is invariably connected in a given way with something of a given kind, then in another case a thing of that same kind makes known, in that same way, only something of the kind it was connected with.}{“यो यथा नियतो येन यादृशेन यथाविधः\Dn{}\\ स तथा तादृशस्यैव तादृशोऽन्यत्र बोधकः\DDn{}”}
\Row{\Mk{mG12.226}{114}{115}{0}{0}The point is that this is just how the invariable connection between a sign and what it points to works in an inference. And the rule of three is an inference. That is why, in explaining this very point, he himself gives an example from mathematics, in the passage from “Or the Sun up in the sky casts the gnomon’s shadow on the ground” to “that same Sun’s position in mid-sky … that very shadow after 15\,\Fr{1}{2} nāḍikās have passed.” But enough of this digression. Let us get back to what we were doing.}{इति\Dn{} अनुमाने लिङ्गलिङ्गिनोर्व्याप्तिनियम एवमेवेत्यभिप्रायः\Dn{} त्रैराशिकं चानुमानम्\Dn{} अतएवैतद्विवरणे तेनैव गणितविषयोदाहृतिः कृता ‘शङ्कुच्छायां वा रविर्दिविष्ठो भूमिष्ठामि’त्यादिना तस्यैव नभोमध्ये स्थितिस्तामेवाध्यर्धपञ्चदशघटिकातिभ्रान्तामित्यन्तेन ग्रन्थेन\Dn{} इत्यलमतिविस्तरेण\Dn{} प्रकृतमनुसरामः\Dn{}}
\HeadD{Finding Sines between tabular divisions}
\Row{Even so, this only gives the Sines at the chosen arc divisions. It does not give the Sine at whatever point you want within those intervals. How do you get that one? Here is how. Do just the same thing: find the Sine difference for the piece of arc between the tabular division and the point you want. Add it to the Sine at the division, or subtract it, and you have the Sine you want as well.}{एवमप्यभीष्टचापभागसन्धिगता एव ज्याः सिध्येयुः\Dn{} नपुनः सर्वावयवेषु मध्येऽभीष्टस्य प्रदेशस्य ज्या\Dn{} कथं पुनस्तदानयनम्\Dn{} उच्यते\Dn{} एवमेव चापसन्ध्यभीष्टप्रदेशयोरन्तरालात्मकस्य चापखण्डस्य खण्डज्यामानीय चापसन्धिगतज्यायां धनमृणं वा कृत्वाभीष्टजीवापि नेया\Dn{}}
\Row{First you need the other Sine at the midpoint between the tabular division and the point you want. That is what gives you the Sine difference for this piece of arc. To get that other Sine, you need the Sine in the original direction at the midpoint of this new interval, since the Sine difference there depends on it. This may lead to a regress without end, but go on with the operations only as far as you need them. The result gets smaller and smaller at each step, so you need only do the first two or three operations. Here is Mādhava’s rule:}{तत्र प्रथमं चापसन्ध्यभीष्टप्रदेशयोर्मध्यगतेतरज्या ज्ञेया\Dn{} तया ह्यस्यास्तच्चापखण्डगतखण्डज्यानीयत इति\Dn{} तदर्थं च तन्मध्यगतैतद्दिगनुसारिणी ज्या ज्ञेया\Dn{} एतदनुसारिणी हि तत्खण्डज्येति\Dn{} यद्यप्येवमनवस्था प्रसज्येत तथापि यावदपेक्षमेव कर्माणि गृह्यन्ताम्\Dn{} तत्रोत्तरोत्तरं फलस्याल्पत्वादादितः प्रभृति द्वित्राण्येव कर्माणि कार्याणि\Dn{} तत्राह माधवः~—}
\VerseQ{\PrEn{G055}{55}Set down, with their fractional parts, the two Sines given nearest the base and upright arcs you want, and find the arc of shortfall or excess.}{\PrSa{G055}{55}“इष्टदोःकोटिधनुषोः स्वसमीपसमीरिते\Dn{}\\ ज्ये द्वे सावयवे न्यस्य कुर्यादूनाधिकं धनुः\DDn{}}
\VerseQ{\Mk{mG12.245}{116}{116}{0}{0}To correct each Sine by the other, set down as a divisor 13,751 divided by twice that arc in minutes.}{द्विघ्नतल्लिप्तिकाप्तैकशरशैलशिखीन्दवः\Dn{}\\ न्यस्याच्छेदाय च मिथस्तत्संस्कारविधित्सया\DDn{}}
\VerseQ{Divide one Sine and add the result to the other if the arc for that other Sine is greater, or subtract it if the arc is smaller. Then double that corrected Sine and do the same with it for the first one: that is its correction.}{छित्त्वैकां प्रक्षिपेज्जह्यात् तद्धनुष्यधिकोनके\Dn{}\\ अन्यस्यामथ तां द्विघ्नां तथास्यामिति संस्कृतिः\DDn{}}
\VerseQ{\Mk{mG12.247}{0}{0}{33}{33}With those corrections made, the two are the respective Sines of the two arcs. \Src{\emph{Tantrasaṅgraha}}}{इति ते कृतसंस्कारे स्वगुणौ धनुषोस्तयोः\Dn{}”}
\Row{Using the circumference and diameter he himself gives in the verse beginning with the digits for …233, he took the arc interval as \Fr{1}{24} of a quarter of the circumference measured in minutes. He calculated and set down these tabular Sines to thirds:}{इति\Dn{} तेनैव विबुधनेत्रादिना प्रोक्तपरिधिव्यासाभ्यां चक्रकलात्मकपरिधिपादचतुर्विंशांशे चापखण्डे समानीय पठिता यास्तत्परान्ता ज्यार्धपिण्डाः,}
\VerseQ{\Mk{mG12.250}{117}{120}{0}{0}224′ 50″ 22‴; 448′ 42″ 58‴; 670′ 40″ 16‴; 889′ 45″ 15‴.}{“श्रेष्ठं नाम वरिष्ठानां हिमाद्रिर्वेदभावनः\Dn{}\\ तपनो भानुसूक्तज्ञो मध्यमं विद्धि दोहनम्\DDn{}}
\VerseQ{\Mk{mG12.251}{121}{124}{0}{0}1,105′ 1″ 39‴; 1,315′ 34″ 7‴; 1,520′ 28″ 35‴; 1,718′ 52″ 24‴.}{धिगाज्योनाशनं कष्टं छन्नभोगाशयाम्बिका\Dn{}\\ मृगाहारो नरेशोयं वीरो रणजयोत्सुकः\DDn{}}
\VerseQ{\Mk{mG12.252}{125}{128}{0}{0}1,909′ 54″ 35‴; 2,092′ 46″ 3‴; 2,266′ 39″ 50‴; 2,430′ 51″ 15‴.}{मूलं विशुद्धं नाळस्य गानेषु विरळा नराः\Dn{}\\ अशुद्धिगुप्ता चोरश्रीः शङ्कुकर्णो नगेश्वरः\DDn{}}
\VerseQ{\Mk{mG12.253}{129}{132}{0}{0}2,584′ 38″ 6‴; 2,727′ 20″ 52‴; 2,858′ 22″ 55‴; 2,977′ 10″ 34‴.}{तनूजो गर्भजो मित्रं श्रीमानत्र सुखी सखे!\Dn{}\\ शशी रात्रौ हिमाहारो वेगज्ञः पथि सिन्धुरः\DDn{}}
\VerseQ{\Mk{mG12.254}{133}{136}{0}{0}3,083′ 13″ 17‴; 3,176′ 3″ 50‴; 3,255′ 18″ 22‴; 3,320′ 36″ 30‴.}{छायालयो गजो नीलो निर्मलो नास्ति सत्कुले\Dn{}\\ रात्रौ दर्पणमभ्राङ्गं नागस्तुङ्गनखो बली\DDn{}}
\VerseQ{\Mk{mG12.255}{137}{140}{0}{0}3,371′ 41″ 29‴; 3,408′ 20″ 11‴; 3,430′ 23″ 11‴; 3,437′ 44″ 48‴.}{धीरो युवा कथालोलः पूज्यो नारीजनैर्भगः\Dn{}\\ कन्यागारे नागवल्ली देवो विश्वस्थली भृगुः\DDn{}}
\VerseQ{\Mk{mG12.256}{141}{141}{0}{0}Those are the great Sines Mādhava gives, from thirds up to minutes.}{तत्परादिकलान्तास्ता महाज्या माधवोदिताः\Dn{}”}
\Row{These are the very Sines with their fractional parts that he means here. He is showing how to use them to find the Sine and Cosine at the point you want.}{ता एवेह सावयवा ज्या विवक्षिताः\Dn{} ताभिरभीष्टप्रदेशजयोः दोःकोटिजीवयोरानयनमिह प्रदर्श्यते\Dn{}}
\HeadD{The common arc and its divisor}
\Row{\PrEn{G058}{56}Set down somewhere, with their fractional parts, the Sine and Cosine tabulated at the divisions nearest the base and upright arcs you want, respectively. Then work out the one arc of shortfall or excess common to the two. But how is it common to both? It has the same numerical value. If the nearest division is below one of the two desired arcs, that very same division is above the other. The base starts from the equinox, you see, and the upright from the solstice. So in an odd quadrant the Sine is reckoned from the beginning of the quadrant and the Cosine from its end.}{तत्रेष्टदोर्धनुषः कोटिधनुषश्च स्वस्वसमीपचापसन्धिपठितां भुजाज्यां कोटिज्यां च सावयवे क्वचिद् विन्यस्य तयोरुभयोः साधारणमूनाधिकधनुः कुर्यात्\Dn{} कथं पुनरुभयोः साधारण्यं तस्य\Dn{} \PrSa{G058}{56}सङ्ख्यासाम्यात्\Dn{} दोःकोटिधनुषोरिष्टयोर्यस्य समीपश्चापसन्धिरधोगतः स्यात् स एव तदितरस्य तदैवोर्ध्वगतः स्यात्\Dn{} यतो विषुवतो भुजाप्रवृत्तिः कोटिप्रवृत्तिश्चायनात्, तत ओजे पदे पदादितःप्रभृति भुजाज्या प्रवर्तते\Dn{} पदान्तात् प्रभृति च कोटिज्या\Dn{}}
\Row{When the base arc has passed a tabular division and gone some distance farther, that division is below the point it has reached. The upright arc, though, stops short of that same division. Its arc begins at the end of the quadrant and is reckoned downward. So it is shorter than the arc made up of all the intervals up to that division. The nearby Sine tabulated there is the one you wrote down. On the other hand, the base arc is longer than all the full intervals it has passed. So the intervening arc is the excess over the arc of the Sine you wrote down. The desired upright arc falls short of the arc of the Cosine you wrote down by just as much. That is why the one interval is called the “arc of shortfall or excess.” And it is what “that arc” refers to.}{तत्र यदा भुजाधनुर्यंकञ्चिच्चापसन्धिमतिक्रम्य कियन्तंचित् प्रदेशं गत्वा तिष्ठति, तदा तत्प्रदेशस्याधोगतः सन्धिः\Dn{} कोटिधनुः पुनस्तमेव सन्धिमप्राप्य तिष्ठति\Dn{} यतस्तद्धनुषः पदान्त एवादिस्ततस्तस्याधोमुखत्वादेव तद्विवक्षा\Dn{} ततस्तत्सन्ध्यवधिकचापभागेभ्यो न्यूनमेव तद्धनुः\Dn{} तत्र पठिता हि तत्समीपज्या न्यस्ता\Dn{} भुजाधनुषः पुनरतीतचापखण्डेभ्यः कृत्स्नेभ्योऽधिकं स्वधनुः\Dn{} अतस्तदन्तरालन्यस्तभुजाज्याधनुषोऽतिरिक्तमिति तस्या अधिकधनुस्तत्\Dn{} तावतैव न्यस्तकोटिज्याधनुष इष्टकोटिधनुषोऽल्पत्वमित्येकमेव तदन्तरालमूनाधिकधनुरुच्यते\Dn{} तदेव च तच्छब्देन परामृश्यते\Dn{}}
\Row{“13,751” means 4 times the radius. The radius is given in minutes, so put the arc of shortfall or excess in minutes too. Divide the minutes in 4 times the radius by twice the minutes in the arc of shortfall or excess and set down the quotient somewhere. What for? To use as the divisor.}{एकशरशैलशिखीन्दव इति च चतुर्गुणं व्यासार्धमुच्यते\Dn{} तस्य लिप्तात्मकत्वादूनाधिकधनुरपि लिप्तीकार्यम्\Dn{} द्विगुणिताभिरूनाधिकधनुर्लिप्ताभिराप्ताश्चतुर्गुणव्यासार्धलिप्ताः क्वचिन्न्यस्याः\Dn{} किमर्थम्\Dn{} छेदाय\Dn{}}
\Row{But how do you divide by it, and what do you divide? One of the two Sines you wrote down, just as it is, without multiplying it by anything. Or multiply it by 1. In this shortened operation, 1 itself is the wish. That makes no difference, so divide the Sine unchanged. By what? By the number you wrote down for that purpose. Add the result to the other Sine, the one you did not divide, or subtract it from that Sine.}{कथं पुनस्तेन हरणं कस्य वा\Dn{} न्यस्तयोर्जीवयोरेकां केवलां केनाप्यहताम्\Dn{} यद्वा रूपेण हताम्\Dn{} रूपस्यैवात्र लघुकर्मणीच्छात्वात्\Dn{} तत्रापि विशेषाभावादविकृतां छित्त्वा\Dn{} केन\Dn{} यो राशिस्तदर्थं न्यस्तः तेन\Dn{} तत्फलमन्यस्यां जीवायां या हृता ततोऽन्यस्यां क्षिपेज्जह्याद् वा\Dn{}}
\Row{When do you add it, and when do you subtract it? If the arc in question is greater than the arc of the Sine you wrote down, add it; if it is smaller, subtract it. Then double that very Sine, divide it by the same divisor, and add the result to the first Sine or subtract it. If the arc for this Sine is greater than the arc of the Sine you wrote down, add; if smaller, subtract. That is how you correct it. Correct the other Sine in just the same way.}{कदा क्षिपेत् कदा वा जह्यात्\Dn{} तद्धनुषि न्यस्तज्याधनुषोऽधिके क्षिपेत्, तत ऊने जह्यात्\Dn{} पुनरपि तामेव द्विघ्नामेवं कृत्वा तेनैव छेदेन छित्त्वास्यां क्षिपेज्जह्याद्वा\Dn{} एतद्धनुषि न्यस्तज्याधनुषोऽधिके क्षिपेद् ऊने च जह्यात्\Dn{} अस्याः संस्कृतिरिति\Dn{} एवमन्यस्या अपि संस्कृतिः कार्या\Dn{}}
\Row{When both have been corrected, they are “the respective Sines” of the base and upright arcs you want. Each is the Sine of its own arc. In other words, this is how you get the Sine belonging to the arc you want.}{एवं कृतसंस्कारे ते उभे ज्ये तयोरभीष्टभुजाकोटिधनुषोः स्वगुणौ स्याताम्\Dn{} तस्य धनुषः स्वो गुणः स्यात्\Dn{} अभीष्टधनुःसम्बन्धी गुण एवं नेय इत्यर्थः\Dn{}}
\HeadD{Why the interpolation works}
\Row{\PrEn{G059}{57}But why does this work? Here is the proof. The first rule of three gives the other Sine at the midpoint of the arc of shortfall or excess. If it is the Sine you want, find the Cosine at that midpoint; if it is the Cosine, find the Sine there. Now the distance along the arc from that midpoint to the tabular division is half the arc of shortfall or excess. That is the arc interval spanned by the corresponding full chord. Take the arc itself for the full chord, multiply it by the Sine you ultimately want to correct, and divide by the radius. The quotient is the other Sine’s difference over half the arc of shortfall or excess. That is, the product of half the arc and the tabulated Sine you want to correct, divided by the Radius, gives the other Sine’s difference. The rule here is given with the multiplier and divisor simplified.}{का पुनरत्र युक्तिः\Dn{} इयमिहोपपत्तिः~— तत्र प्रथमेन त्रैराशिकेनोनाधिकधनुर्मध्यगतेतरज्यानीयते\Dn{} यदि भुजाज्यानेया तदा तन्मध्यगता कोटिः यदा वा कोटिज्यानेया तदा तन्मध्यगता भुजाज्यानीयते\Dn{} तत्रोनाधिकधनुर्मध्यचापसन्धिज्ययोरन्तरमूनाधिकधनुरर्धतुल्यम्\Dn{} \PrSa{G059}{57}तस्य तत्समस्तज्यायाश्चापान्तरत्वात्\Dn{} तदेव तत्समस्तज्यां कल्पयित्वा संस्कार्यज्यया हत्वा व्यासार्धेन विभज्य लब्धमूनाधिकधनुरर्धसम्बन्धिनी संस्कार्येतरखण्डज्या\Dn{} तत्रोनाधिकधनुरर्धसंस्कार्यपठितज्ययोर्घातात् त्रिज्याप्तं फलं हीतरज्याखण्डः\Dn{} तत्र गुणहारौ लघूकृत्येह कर्म प्रदर्शितम्\Dn{}}
\Row{Like this: half the arc of shortfall or excess is the multiplier of the Sine to be corrected, and the radius is the divisor. Apply “Multiply the divisor” and the rest of that rule, taking 1 as the number thought of, to simplify the divisor. If a multiplier of half the arc gives a divisor equal to the radius, what divisor does a multiplier of 1 give? For this division, multiply both half the arc and the radius by 4. Half the arc taken 4 times is twice the arc of shortfall or excess. And the radius taken 4 times is “13,751.” So divide 13,751 by twice the arc.}{तद्यथा~— ऊनाधिकधनुरर्धं हि संस्कार्याया जीवाया गुणकारः\Dn{} व्यासार्धं भागहारः\Dn{} तत्र भाजकादित्यादिनैकसंख्यां मतिं परिकल्प्य हारो लघूकृतः\Dn{} यदि तद्धनुरर्धतुल्येन गुणकारेण व्यासार्धतुल्यो भागहारो लभ्यते तदा रूपेण गुणकारेण कियानिति\Dn{} तत्रोनाधिकधनुरर्धस्य व्यासार्धस्य च चतुर्गुणनं कृत्वात्र हरणं क्रियते\Dn{} ऊनाधिकधनुरर्धं च चतुर्गुणितं हि द्विघ्नमूनाधिकधनुः\Dn{} व्यासार्धं च चतुर्गुणमेकशरशैलशिखीन्दुसंख्यम्\Dn{} अतस्तत्तेन ह्रियते\Dn{}}
\Row{\Mk{mG12.312}{142}{142}{0}{0}The multiplication by 4 is to bring the radius to a whole number of minutes. The radius is very nearly 3,438 minus a quarter, since it is tabulated as “3,437′ 44″ 48‴.” So here you just divide the Sine to be corrected by the divisor. You do not multiply the result, because the multiplier is 1.}{चतुर्गुणनं कलापरिपूर्त्त्यर्थम्\Dn{} पादोनं हि जलेवलं व्यासार्धं प्रायशः ‘देवो विश्वस्थलीभृगुरि’ति पठितत्वात्\Dn{} अतश्छेदेन हरणमेवात्र संस्कार्यज्यायाः कार्यम्\Dn{} न पुनः फलगुणनम्\Dn{} एकसंख्यत्वादेव तस्य\Dn{}}
\Row{When you correct the other Sine by the quotient, it becomes the Sine for the midpoint of the arc of shortfall or excess. Then use it to get the Sine difference between the desired Sine and the Sine to be corrected, this time over the whole arc of shortfall or excess. Now the multiplier is the whole arc, not half of it, because it is the Sine difference for the whole arc that you need for the correction. The full chord of that arc is the multiplier, so divide the radius by it. But the divisor you wrote down is the radius divided by half the arc. It is twice the divisor you need here, so you also double the other Sine. That is why he says “Then double that corrected Sine.” The correction works just the same way for both Sines.}{तत्र लब्धे संस्कार्येतरज्यायां संस्कृते सा ह्यूनाधिकधनुर्मध्योत्था स्यात्\Dn{} तया पुनरूनाधिकधनुषः कृत्स्नस्य संबन्धीष्टज्यासंस्कार्यज्याखण्ड आनीयते\Dn{} तत्र तूनाधिकधनुः कृत्स्नमेव गुणकारः\Dn{} न पुनस्तदर्धम्\Dn{} कृत्स्नसम्बन्धिनो ज्याखण्डस्य संस्कार्यत्वात्\Dn{} तत्समस्तज्या गुणकार इति तत्र तेन व्यासार्धं हर्तव्यम्\Dn{} तदर्धेन हृतं च व्यासार्धं छेदत्वेन न्यस्तम् इत्यत्राभीष्टहाराद् द्विगुणोऽयं छेद इतीतरज्यापि द्विगुणीक्रियते\Dn{} अत उक्तम् अथ तां द्विघ्नामिति\Dn{} एवमेवोभयोरपि संस्कार इति\Dn{}}
\HeadD{Adding steps for greater accuracy}
\Row{But to find the difference between the Sine at the midpoint and the Sine at the tabular division, don’t you need the Sine at the midpoint of that interval, rather than the Sines at the tabular division? If you use the Sine at the division to get the Sine difference here, this result is still rough. There is nothing wrong with that. Work that Sine out too. What have we lost? But isn’t the fault that he hasn’t told us how to work it out? No. You get it in just the same way: do one little rule of three before you start.}{ननु तत्रोनाधिकधनुर्मध्यचापसन्धिज्ययोरन्तरानयने तन्मध्यगतज्यैव साधनम्\Dn{} न पुनश्चापसन्धिगताः\Dn{} तयैवात्र तु ज्याखण्ड आनीयत इतीहापि स्थौल्यमेव\Dn{} नैष दोषः\Dn{} साप्यानीयतां, का नो हानिः\Dn{} तदानयनानुक्तिरेव दोष इति चेत्\Dn{} न\Dn{} तदानयनमप्येवमेव स्यादिति तदर्थं प्रागपि किञ्चित् त्रैराशिकं कार्यम्\Dn{}}
\Row{When it is the Sine you are correcting, first divide the Cosine by this same divisor and use half the quotient to correct the Sine. The multiplier here is a quarter of the arc of shortfall or excess. Dividing the radius by that gives twice this divisor, so the result is half the quotient you get with this divisor. Just divide by this one and halve the quotient. There is no need to work out another divisor for it.}{यदा भुजाज्या संस्क्रियते तदा प्रथमं कोटिज्यामनेनैव हारेण हृत्वा तत्फलार्धं भुजाज्यायां संस्कार्यम्\Dn{} तत्रोनाधिकधनुश्चतुर्भागस्य गुणकारत्वात् तेन हृतं व्यासार्धमेतच्छेदाद् द्विगुणं स्यादिति तत्फलमेतत्फलार्धतुल्यमित्यनेनैव हृतमर्धीकार्यम्\Dn{} न पुनस्तदर्थं हारकान्तरमानेयम्\Dn{}}
\Row{\PrEn{G060}{58}\Mk{mG12.337}{0}{0}{34}{34}But then again you should not use just the tabulated Cosine. You need the Cosine an eighth of the arc of shortfall or excess from the tabular division. To get around that objection too, do one more rule of three before that. First divide the very Sine you ultimately want to correct by this same divisor, and use just a quarter of the quotient to correct its Cosine. That gives you the Cosine an eighth of the arc of shortfall or excess from the tabulated one. Remember, half the arc of shortfall or excess is what gave you the divisor in the first place. Using an eighth gives 4 times the divisor you get with a half, so divide the multiplicand, or else the result, by 4. The result is the same either way. The idea is that you can use four applications of the rule of three instead.}{तत्रापि कोटिर्न केवलं पठिता ग्राह्या, किन्तु चापसन्धित ऊनाधिकधनुरष्टांशान्तरितज्यैव इत्येतद्दोषपरिहारार्थमपि ततः प्रागेकं त्रैराशिकं कार्यम्\Dn{} \PrSa{G060}{58}तत्र प्रथमं संस्कार्यामेव ज्यामनेनैव छेदेन हृत्वाप्तस्य फलस्य चतुरंश एव तत्कोट्यां संस्कार्यः पठिताया ऊनाधिकधनुरष्टांशान्तरितज्यासिद्ध्यै\Dn{} ऊनाधिकधनुरर्धेन हि पूर्वं छेद आनीतः\Dn{} अर्धेनानीतादष्टांशानीतस्य चतुर्गुणत्वाद् गुण्यस्यापि चतुर्हरणं कार्यं तत्फलस्य वा\Dn{} उभयथापि फलस्य तुल्यत्वाद् इति त्रैराशिकचतुष्टयं वा कार्यमिति भावः\Dn{}}
\Row{So the reasoning here is just the reasoning for finding Sine differences. Use those very Sines in the rule of three to find the Sine differences too. The rule of three therefore applies to Sines as well. The Sine differences of the base rise and fall with the Cosines, so in finding them it is a Cosine that serves as the wish and a Cosine that serves as the measure. The Cosine for a known Sine difference is the measure; the Cosine for the Sine difference you want is the wish.}{इति खण्डज्यानयनयुक्तिरेवात्रापि युक्तिरिति तज्ज्याभिरेव त्रैराशिकेन खण्डज्यानयनमपि कार्यम्\Dn{} तस्माज्जीवायामपि त्रैराशिकं प्रवर्तते\Dn{} तस्माद् भुजाखण्डज्याः कोटिज्यानुसारिवृद्धिह्रासा इति तदानयने कोटिज्याया एवेच्छात्वं प्रमाणत्वमपि\Dn{} तत्र ज्ञातभुजान्तरायाः प्रमाणत्वम्\Dn{} ज्ञेयभुजाखण्डज्यायाः पुनरिच्छात्वम्\Dn{}}
\Row{\Mk{mG12.347}{0}{0}{35}{35}When you are finding the differences between Sine differences, though, they follow the Cosine differences, and the Cosine differences follow the Sines. So the differences between Sine differences follow the Sines: their relation is that they rise and fall together. It is quite right, then, to take the Sines as wishes and one of them as the measure when finding those differences. That is what this rule shows. Go on in just the same way: the next differences follow the Cosines, so you can find them with the Cosines as the wishes; the differences of those follow the Sines, so you can find them with the Sines. So even when you keep taking differences, you can find the odd orders from the Cosines and the even orders from the Sines.}{खण्डज्यान्तरानयने पुनस्तेषां कोटिखण्डानुसारित्वात् कोटिखण्डानां च भुजानुसारित्वात् तदनुसार्येव खण्डज्यान्तरमिति भुजाज्यानां खण्डज्यान्तराणां च वृद्धिह्राससाम्यलक्षणः संबन्धः स्यादिति तदानयने भुजाज्यानाम् इच्छात्वं तासु कतमस्याश्चित् प्रमाणत्वं च युज्यत एवेत्येतदनेन सूत्रेण दर्शितम्\Dn{} अनयैव दिशा खण्डज्यान्तराणां कोट्यनुरूपत्वात् ताभिरिच्छात्मिकाभिस्तेषामानयनं युक्तं, तथा तदन्तराणां भुजानुसारित्वाद् भुजाभिश्च\Dn{} इत्यन्तरपरम्परायामप्योजानां युग्मानां च कोटिभिर्भुजाभिश्चानयनं युक्तमिति सिद्धम्\Dn{}}
\HeadD{Sines of sums and differences}
\Row{The same proof lets you use the rule of three to find the Sine of two arcs put together, once you know the Sine of each. The two arcs are next to one another on the same circle, whether they are equal or unequal. I saw this way of doing it without ever having heard it before. Afterward I heard a verse on the same subject, in vasantatilakā meter, composed by Mādhava of Saṅgamagrāma. Here it is:}{अनयैवोपपत्त्यैकवृत्तगतयोर्निरन्तरयोः परिधिखण्डयोस्तुल्ययोरतुल्ययोर्वा पृथक् पृथगर्धज्ययोर्विदितयोरेकीकृतस्य तच्चापद्वयस्यार्धज्यापि त्रैराशिकेनैवानेतुं शक्या\Dn{} सोऽयमुपायोऽस्माभिरश्रुतपूर्वो दृष्टः\Dn{} तदनन्तरं पुनस्तद्विषयं वसन्ततिलकं संगमग्रामजमाधवनिर्मितं पद्यं च श्रुतम्\Dn{} यथा~—}
\VerseQ{\Mk{mG12.354}{0}{0}{36}{36}When the two Sines, each multiplied by the complementary Sine of the other, are being divided by the Radius, the sum and difference give the Sines of the sum and difference of the arcs. Or find the two by taking the square root of the difference of squares using the corresponding perpendicular in each case. \Src{\emph{Tantrasaṅgraha}}}{“जीवे परस्परनिजेतरमौर्विकाभ्या-\\ मभ्यस्य विस्तृतिगुणेन विभज्यमाने\Dn{}\\ अन्योन्ययोगविरहानुगुणे भवेतां\\ यद्वा स्वलम्बकृतिभेदपदीकृते द्वे\DDn{}”}
\Row{\PrEn{G061}{59}There are two sentences here. The verse sets out two operations, one in each sentence. The first three quarters make up one sentence; the last quarter is the other. That is how to divide it. The first sentence shows how to find the Sines by the rule of three. The other does it by way of the base, upright, and hypotenuse, working out a square root.}{\PrSa{G061}{59}इति\Dn{} एतद्वाक्यद्वयात्मकम्\Dn{} तद्विषययोर्द्वयोः कर्मणोः प्रदर्शनात्\Dn{} तत्राद्यपादत्रयात्मकमेकं वाक्यम्\Dn{} चरमः पादो वाक्यान्तरमिति विभागः\Dn{} तत्राद्ये वाक्ये त्रैराशिकेन तदानयनं प्रदर्श्यते\Dn{} अन्यस्मिन् भुजाकोटिकर्णद्वारा वर्गमूलपरिकल्पनया\Dn{}}
\Row{To prove the rule of three, make two marks at equal distances on either side of the junction of the quadrants and draw a straight line from one mark to the other. The east–west diameter cuts that line in two. One of the pieces is the Sine of half the arc. Draw a line from the center to the tip of that Sine. It is the hypotenuse here. The inner piece of the radius cut by the Sine is the upright.}{तत्र त्रैराशिकोपपत्त्यर्थं पदसन्धितः प्रभृति तुल्यान्तरालविभक्तमङ्कद्वयं कृत्वा तदग्रद्वयान्तामृज्वीं रेखां लिखेत्\Dn{} तदा सा पूर्वापरायतव्यासच्छिन्ना द्वेधा विभक्ता स्यात्\Dn{} तयोरेको भागस्तच्चापार्धसम्बन्धिन्यर्धज्या\Dn{} केन्द्रादग्रान्तां च रेखां लिखेत्\Dn{} सा तत्र श्रुतिरूपा\Dn{} तज्ज्याविभक्तस्य व्यासार्धस्य योऽधरः खण्डः सा कोटिः\Dn{}}
\Row{\Mk{mG12.368}{143}{143}{0}{0}Now mark a point on the north radius as far from the center as the base Sine, and from it draw a line due east to where the Sine and hypotenuse meet. That line is also the upright. The piece of the north radius from the center to that line is the base. This gives you a rectangle. It also has a diagonal from the northwest corner to the southeast corner. Do not draw that one: we have no use for it here.}{केन्द्रात् पुनरुदग्व्यासार्धेऽपि भुजाज्यातुल्यान्तरे बिन्दुं कृत्वा ततः प्रागायतां रेखां ज्याकर्णाग्रयुगस्पृष्टां लिखेत्\Dn{} सा च कोटिः\Dn{} उदग्व्यासार्धस्य केन्द्रात् तदन्तो यः खण्डः सा च भुजा\Dn{} एवमिदमायतचतुरश्रं क्षेत्रम्\Dn{} तद्वायुकोणात् प्रभृत्यग्निकोणान्तं च कर्णः\Dn{} स पुनर्न लेखनीयः, तेनात्र प्रयोजनाभावात्\Dn{}}
\Row{\Mk{mG12.374}{144}{144}{0}{0}Go some distance north from the hypotenuse and mark a point. That piece of the circumference is one arc. Mark another point the same distance south of the hypotenuse and draw a line between the two points. Half that line is the Sine of half the arc between the points. From where the chord meets the hypotenuse, draw a north–south line going south and an east–west line going west, each as far as its diameter. From the tip of the second Sine draw just a north–south line, going south as far as the east–west diameter. This is the length we want. The westward line from the crossing of the second chord and the hypotenuse cuts it in two. The two pieces are found separately here, and their sum is the Sine of the two arcs together.}{तत्कर्णात् प्रभृत्युत्तरतश्च कियन्तंचिद् भागं विहाय बिन्दुं कुर्यात्\Dn{} स परिधिखण्ड एकश्चापभागः\Dn{} कर्णात् तावदन्तरे पुनर्दक्षिणतश्च बिन्दुं कृत्वा बिन्दुद्वयान्तरालावगाहिनीं रेखां कुर्यात्\Dn{} तदर्धं च तदर्धज्या\Dn{} सा च यत्र तत्कर्णं स्पृशति तत्प्रदेशाच्च दक्षिणतोऽधश्च व्याससूत्रावधिकां दक्षिणोत्तरायतां पूर्वापरायतां च रेखे कुर्यात्\Dn{} द्वितीयज्याग्राच्च दक्षिणतः पूर्वापरव्यासावधिकां दक्षिणोत्तरायतामेव रेखां कुर्यात्\Dn{} सात्र जिज्ञासिता\Dn{} तस्याश्च यौ खण्डौ द्वितीयज्याकर्णयोगात् प्रत्यगायतया रेखया खण्डितौ ताविह पृथक् पृथङ् नीयेते, तदैक्यं चापद्वयस्य ज्येति\Dn{}}
\HeadD{Finding the Sine of the sum}
\Row{How then do you find those two pieces? Here is how. For the southern piece, put the rule of three this way: if the first Sine is the base for a hypotenuse equal to the radius, what is the base for the part of that same hypotenuse from the center with the arrow of the second Sine taken off? That is just the length of the southern of the two pieces marked off in the Sine of the sum of the arcs. The two lengths are equal because they span the same space between the east half of the diameter and the upright for the hypotenuse equal to the radius less the second Sine’s arrow.}{कथं पुनस्तत्खण्डयोरानयनम्\Dn{} उच्यते\Dn{} तस्य दक्षिणखण्डानयन एवं त्रैराशिकं यदि व्यासार्धतुल्यस्य प्रथमज्या भुजा, तदा तस्यैव कर्णस्य द्वितीयज्याशरोनस्य केन्द्रावधिकस्य खण्डस्य कियतीति\Dn{} तत्तुल्य एव हि चापद्वयज्यायाः प्रदर्शितयोः खण्डयोर्दक्षिणः खण्डः\Dn{} यतस्तयोरुभयोः पूर्वविष्कम्भार्धस्य द्वितीयज्याशरोनव्यासार्धकर्णकोट्याश्चान्तरालावगाहित्वेन तुल्यत्वम्\Dn{}}
\Row{\PrEn{G062}{60}Now for the northern piece. If this is the east–west upright for the hypotenuse of the first Sine, which equals the radius, what is the north–south upright for a hypotenuse at right angles to it? Multiply the first Sine by the radius less the other Sine’s arrow, and the second Sine by the upright of the first. Divide both products by the Radius and add them. That gives the Sine of the sum of the arcs. Since the divisor of both products is the radius, you can add the products first and divide their sum by the radius instead. The present-participle ending \emph{śānac} in “being divided” hints that the quotient itself is the Sine of the sum of the arcs.}{यः पुनरुत्तरः खण्डः तदानयनमेवम्\Dn{} यदि प्रथमज्याकर्णस्य व्यासार्धतुल्यस्य पूर्वापरा कोटिरियती तदा तत्कर्णव्यस्तदिक्कायाः श्रुतिरूपाया दक्षिणोत्तरायता कोटिः कियतीति\Dn{} \PrSa{G062}{60}तत्र प्रथमज्याया इतरशरोनव्यासार्धस्य च घातो द्वितीयज्यायाः प्रथमज्याकोट्याश्च घातोऽपि त्रिज्यया हृतौ योज्यौ\Dn{} तदा चापद्वयज्या स्यात्\Dn{} तत्र घातयोरुभयोरपि हारकस्य व्यासार्धत्वाद् घातयोगो वा व्यासार्धेन ह्रियताम्\Dn{} तत्फलं चापयोगज्यैवेति शानचा सूचितम्\Dn{}}
\Row{Take the Sines of the two arcs, each multiplied by the other’s own complementary Sine. It is while they are “being divided by the Radius” that they give the Sines of the sum and difference of the arcs, not once the divisions have already been done. If you add first and then divide, you do not have to divide twice, so there is less work. In both cases, when you drop anything less than half of the last unit, whether that is minutes, seconds, or some finer place, the roughness is very small. If you divide first and then add, a fraction greater than half can make a difference of 1 in the last place. And dividing twice takes more work. That is the distinction he has in mind.}{चापयोर्द्वयोरर्धज्ये ये ते परस्परनिजेतरमौर्विकाभ्यामभ्यस्य विस्तृतिगुणेन विभज्यमाने एवान्योन्ययोगविरहानुगुणे भवेताम्\Dn{} न पुनर्विभक्ते एव\Dn{} तत्र युक्त्वा हरणे द्विर्हरणं न कार्यमिति क्रियालाघवम्\Dn{} उभयत्रापि कलाविकलादिष्वर्धोने तदवयवे चोपेक्ष्यमाणे स्थौल्यमप्यल्पमेव स्यात्\Dn{} हृत्वा युक्ते चरमेष्ववयवेष्वर्धाधिक्येनैकेन भेदः स्यात्\Dn{} द्विर्हरणात् क्रियागौरवं चेत्ययं विशेष इत्याशयः\Dn{}}
\Row{\Mk{mG12.399}{145}{145}{0}{0}“Complementary Sine” means the upright if you started with the base. The words “of the other” tell you to multiply by the other Sine’s upright. The same goes for the second Sine; if you start instead with the uprights, what the verse says is to multiply each by the other’s base. “Radius” is \emph{vistṛtiguṇa}, the diameter Sine, taken as a half. That half is the radius. Or read \emph{vistṛtidalena}, “by half the diameter.” In every case the upright is the diameter less the arrow. That is the proof for adding the two products.}{निजेतरशब्देन स्वयं भुजे चेत् कोट्यौ विवक्षिते\Dn{} परस्परनिजेतरेत्यत्र परस्परशब्देनेतरकोट्या हननं कार्यम्\Dn{} एवमन्यस्या अपि स्वयं कोट्यौ चेन्मिथो भुजाभ्यां हननं कार्यमित्युक्तं स्यात्\Dn{} विस्तृतिगुणश्चार्धात्मको विवक्षितः\Dn{} स च व्यासार्धम्\Dn{} विस्तृतिदलेनेति वा पाठः\Dn{} सर्वत्र शरोनव्यास एव कोटिरिति तयोः संयोगोपपत्तिः\Dn{}}
\HeadD{Finding the Sine of the difference}
\Row{For subtraction, lay out the figure differently. I did not show that drawing earlier, so the students looking at the figure would not get confused. Nor did I show the hypotenuse or the upright of the second figure. Too many lines would confuse anyone who did not know which was which. And since I did not draw the upright, I called it “the diameter less the arrow.”}{वियोगे पुनः क्षेत्रकल्पनाभेदः स्यात्\Dn{} लेख्यद्रष्टॄणां शिष्याणां व्यामोहो मा भूदिति तल्लेख्यं पूर्वं न प्रदर्शितम्\Dn{} द्वितीयक्षेत्रकर्णः कोटिश्च न प्रदर्शितौ\Dn{} रेखाबाहुल्याद्धि तद्विभागमजानतां व्यामोहः स्यादिति\Dn{} कोट्यप्रदर्शनाच्च सा शरोनव्यासशब्देनोक्ता\Dn{}}
\Row{For the proof by subtraction, take as the hypotenuse the other half of the second chord, the one that goes inside the larger arc. From its tip drop a line as far as the north–south diameter. The base you got by the first rule of three, for the hypotenuse equal to the radius less the second Sine’s arrow, has already been drawn. The east–west line you just drew now cuts it in two. Its northern piece is the upright here, with the second Sine as hypotenuse.}{वियोगोपपत्तौ पुनर्द्वितीयज्याया इतरदर्धं महाचापप्रविष्टं कर्णः\Dn{} तदग्राच्चाधःसूत्रमवलम्ब्य दक्षिणोत्तरव्यासपर्यन्तां रेखां कुर्यात्\Dn{} तत्र प्रथमत्रैराशिकसिद्धा भुजा या द्वितीयज्याशरोनव्यासार्धकर्णस्य भुजारूपा सा पूर्वमेव लिखिता\Dn{} सा चेदानीं द्विधा कृता इदानीमेव लिखितया पूर्वापरायतया रेखया\Dn{} तस्याः पुनरुदग्गतो यः खण्डः स एवात्र द्वितीयज्याकर्णस्य कोटिः\Dn{}}
\Row{It is equal to the upright you already found by the second rule of three. In that construction the northern half of the second chord was the hypotenuse; here it is the southern half. The two hypotenuses are equal, so the uprights must be equal too. The only difference is where you draw them.}{सा च द्वितीयत्रैराशिकेन पूर्वमानीतया कोट्या तुल्या\Dn{} यतस्तत्र द्वितीयज्याया उदगर्धं कर्णः\Dn{} अत्र च दक्षिणार्धम्\Dn{} उभयत्र कर्णयोः साम्यात् कोट्या अपि साम्येन भाव्यम्\Dn{} लेखनप्रदेशभेद एव केवलं द्वयोः\Dn{}}
\Row{\PrEn{G063}{61}\Mk{mG12.421}{146}{146}{0}{0}Subtract that upright from the base belonging to the diameter less the arrow, and you are left with its southern piece. In the figure for the sum, the Sine of the gap between the arcs is just as long as that piece. Its tip lies on the circumference. Those two lengths also span the space between the same two lines, so they are equal. That is how to give the proof for subtraction.}{ततस्तस्यां कोट्यां शरोनव्यासभुजायास्त्यक्तायां तद्दक्षिणखण्डश्च स्यात्\Dn{} योगे तत्तुल्या हि चापविवरज्या\Dn{} सा परिधिस्पृष्टाग्रा\Dn{} \PrSa{G063}{61}तयोरप्येतद्रेखाद्वयान्तरावगाहित्वेन तुल्यत्वादिति वियोगयुक्तिः प्रतिपाद्या\Dn{}}
\Row{Here too, you can subtract first and then divide, or divide the two products and then subtract. The result is the same either way. The procedure is the same for addition and subtraction. The only difference is whether you add or subtract, so the two results from the rule of three are the same in both cases.}{तत्रापि वियोगं कृत्वा वा हरेत्\Dn{} हृतयोर्वा वियोगं कुर्यात्\Dn{} उभयथापि फलसाम्यात्\Dn{} योगे वियोगे च न क्रियाभेदः\Dn{} योगवियोगभेदादेव केवलं भेद इति समाने एव त्रैराशिकफले उभयत्रापि\Dn{}}
\Row{That is why he says that when each Sine has been multiplied by the other’s upright and they are “being divided,” they give the Sines of the sum and difference of the arcs. The same two quantities serve for the sum and for the difference. So adding the results gives the Sine of the sum of the two arcs, and subtracting gives the Sine of the gap between them.}{अत उक्तम्~— इतरेतरकोट्याभ्यस्य विभज्यमाने ते अन्योन्ययोगविरहानुगुणे भवेतामिति\Dn{} ये योगानुगुणे ते एव वियोगानुगुणे च\Dn{} तस्मात् फलयोगे चापद्वययोगज्या स्यात्\Dn{} वियोगे तु तद्विवरज्या च स्यात्\Dn{}}
\HeadD{Why the same correction works}
\Row{But shouldn’t the Sine difference change from one part of the circumference to the next? How, then, can the Sine differences be equal for the two arcs that belong to the halves of the second chord? Only if they are equal can adding and subtracting give the Sines of the sum and difference of the arcs.}{ननु ज्याखण्डस्य परिधौ प्रत्यवयवं भेदेन भाव्यम्\Dn{} तत् कथमत्र द्वितीयज्यार्धसंबन्धिनोश्चापयोरुभयोरपि खण्डज्यासाम्यं स्यात्\Dn{} तत्साम्ये सत्येव हि तद्योगवियोगयोश्चापयोगवियोगज्ये स्याताम्\Dn{}}
\Row{How slow you are! The second rule of three is not just finding a Sine difference. If you want to mark off the two Sine differences separately, one for each half of the arc of the second chord, you need a different drawing, and the results will not be equal. Here you are finding just the uprights for the two halves of the second chord taken as hypotenuses. Those uprights are equal. Of the Sine differences for the two halves of its arc, though, one is greater than this upright and the other is smaller.}{मन्द! अत्र द्वितीयत्रैराशिकेन न केवलं खण्डज्यानीयते\Dn{} द्वितीयज्याया अर्धचापार्धखण्डज्ये यदि विभज्य प्रदर्शनीये तर्ह्यन्यादृशी परिलेखना\Dn{} फलं च न तुल्यम्\Dn{} अत्र द्वितीयज्यार्धयोः कर्णभूतयोः कोटी एवानीयेते\Dn{} ते च तुल्ये\Dn{} तच्चापार्धयोः खण्डज्ययोः पुनरेका अस्याः कोट्या महती\Dn{} इतरा चाल्पा\Dn{}}
\Row{To show it, draw a line straight west from the tip of the first Sine, and another from the northern tip of the second chord. The space between them is the Sine difference for the outer half of the arc of the second chord. Now take the westward line drawn from the tip of the second chord that goes into the other figure, and the line through the tip of the first Sine. The Sine difference between those lines, for the small half arc inside the larger arc, is greater than the result of the second rule of three. The other Sine difference is smaller.}{तत्प्रदर्शनाय प्रथमज्याग्रादेव प्रत्यग्रेखा कार्या\Dn{} द्वितीयज्याया उत्तराग्राच्च\Dn{} तयोरन्तरालं द्वितीयज्याचापार्धयोर्बहिरर्धस्य खण्डज्या\Dn{} द्वितीयज्याया इतरक्षेत्रावगाढाग्राद् या प्रत्यग्रेखा कृता, तस्याश्च प्रथमज्याग्रस्पृष्टायाश्च महाचापप्रविष्टाल्पचापार्धस्य खण्डज्या या, सा तु द्वितीयत्रैराशिकानीतफलादधिका\Dn{} अल्पा चेतरखण्डज्या\Dn{}}
\Row{That is just why you do not add that result to the first Sine or subtract it from the first Sine. The first Sine is the base whose hypotenuse is the radius. It is to the base whose hypotenuse is the radius less the second Sine’s arrow, the base you found by the first rule of three, that you add or subtract the result of the second rule of three. There is nothing wrong in adding and subtracting one and the same result.}{अतएव प्रथमज्यायां न तत्फलं योज्यते वियोज्यते च\Dn{} प्रथमज्या हि व्यासार्धकर्णस्य भुजा\Dn{} या तु द्वितीयज्याशरोनव्यासार्धस्य तस्यां हि प्रथमत्रैराशिकानीतायामत्र द्वितीयत्रैराशिकसिद्धफलं योज्यते वियोज्यते वा इत्येकस्यैव फलस्य संयोजनवियोजने न दोषाय\Dn{}}
\Row{\PrEn{G064}{62}But “the base and upright arcs you want” and the rest of that rule find separate Sine differences for the arc of shortfall or excess outside and inside the larger arc. You add to the Sine of the larger arc in one case and subtract from it in the other, so the two corrections differ. That is why you first divide the Sine, subtract the quotient from its Cosine, double what remains, and divide: you get the Sine difference for the leftover arc outside. If instead you add the quotient from dividing the Sine to that same Cosine, you get the Sine difference for the arc you are to cover inside the larger arc. That one is greater because adding the first result makes the Cosine greater. When, on the other hand, the base arc is greater, the upright arc is smaller, and subtracting that result from the Cosine makes the Sine difference for the leftover arc outside smaller. It is there that the amount added differs from the amount subtracted.}{इष्टदोःकोट्यादिना तु ऊनाधिकधनुषोर्महाचापबहिरन्तःप्रविष्टयोः पृथक् पृथक् खण्डज्यामानीय महाचापज्यायां योगो वियोगोऽपि क्रियत इति तत्र योगे वियोगे च फलभेदः स्यात्\Dn{} अतएव प्रथमं भुजाज्यां विभज्य लब्धं तत्कोट्यास्त्यक्त्वा शिष्टं द्विगुणीकृत्य हरणे बहिर्गतशिष्टचापखण्डज्या लभ्यते, भुजायाश्छेदेन लब्धं फलं तस्यामेव कोट्यां संयोज्य महाचापान्तर्गतगन्तव्यधनुःखण्डज्या\Dn{} \PrSa{G064}{62}सा च महती पूर्वफलसंयोजनेन कोट्या आधिक्यात्\Dn{} भुजाधनुष्यधिके पुनः कोटिधनुषश्चोनत्वात् कोट्यास्तत्फलत्यागाद् बहिर्गता शिष्टचापखण्डज्याल्पा इति तत्रैव योज्यस्य वियोज्यस्य च भेदः\Dn{}}
\Row{In that method you correct the whole Sine. Here you correct half the sum of the Sines of the sum and the difference of the two arcs. And the result of the first rule of three equals just that half sum. So the result of the second rule of three here is precisely half the Sine difference over the whole arc of the whole second chord. It is not the Sine difference for either the inside or the outside piece of that arc. If you find the Sine differences separately for the arcs of the two halves of the second chord, it is the greater Sine that you correct. And in “the base and upright arcs you want” and the rest of the rule, those are exactly the two differences you use to make the correction. That is why the amount added and the amount subtracted differ there, but not here. The reasoning by the rule of three is just the same in both.}{तत्र कृत्स्नज्यायां हि संस्क्रियते\Dn{} अत्रतु चापद्वययोगस्य वियोगस्य च ये ज्ये तयोर्योगार्धे हि संस्क्रियते\Dn{} तद्योगार्धतुल्यं च प्रथमत्रैराशिकानीतं फलम्\Dn{} अतो द्वितीयज्यायाः कृत्स्नाया यत् कृत्स्नं चापं तस्य या खण्डज्या तदर्धमेवात्र द्वितीयत्रैराशिकानीतं फलम्\Dn{} न पुनर्महाचापान्तर्बहिर्गतखण्डयोः\Dn{} द्वितीयज्यार्धचापयोः खण्डज्ये पृथक् पृथगानीय महत्यां ज्यायां संस्क्रियते\Dn{} इष्टदोःकोट्यादिना पुनस्ते एव संस्क्रियेते इति तत्रैव धनर्णयोर्भेदः नपुनरत्र इति त्रैराशिकयुक्तिसाम्यमेवोभयत्रापि\Dn{}}
\Row{When you find a Sine difference, the full chord of the piece of arc is the hypotenuse. The Sine differences of the base and upright are its upright and base. Here the two halves of that full chord have equal uprights, so the same reasoning applies. The only distinction is that the wish is a half, so the fruit is a half as well. The reasoning throughout is just what the rule about falling short “of the first, the Sine that is as long as its arc” shows. There is not the slightest difference, so all of this follows from that very rule.}{खण्डज्यानयने चापखण्डसमस्ता ज्या हि कर्णः\Dn{} भुजाकोटिखण्डज्ये च तत्कोटिबाहू\Dn{} अत्र पुनस्तस्याः समस्तज्याया अर्धयोः कोट्योस्तुल्यत्वाद् युक्तिसाम्यम्\Dn{} इच्छाया अर्धत्वात् फलमपि अर्धात्मकमित्येव केवलं विशेष इति प्रथमाच्चापज्यार्धादित्यादिसूत्रेण दर्शितैवात्र सर्वत्र युक्तिः न पुनर्मनागपि भेद इतीदं सर्वमप्यनेनैव सूत्रेण सिद्धम्\Dn{}}
\HeadD{From diameter to circumference}
\Row{Besides, the very same rule lets you find the circumference from the diameter. How? There are many bases, uprights, and hypotenuses in a circle that come out with nothing left over, so they give many figures of different shapes. Start this operation with one of those figures, using its base, upright, and hypotenuse that come out with nothing left over.}{अपिच व्यासात् परिध्यानयनमप्यनेनैव सिद्धम्\Dn{} कथम्\Dn{} वृत्तक्षेत्रे ये केचिद् बाहुकोटिकर्णा निरवयवाः, तेषां बहुत्वात् तत्क्षेत्राण्यपि नानाकाराणि बहूनि स्युः\Dn{} तेष्वन्यतमे क्षेत्रे तद्गतभुजाकोटिकर्णैर्निरवयवैरिदं कर्मारम्भणीयम्\Dn{}}
\Row{The figure is square in shape only when the base and upright are equal. From that point on, its width decreases in step with the growing difference between the base and the upright. The more its length exceeds its width, the more elongated the figure looks. Of the infinitely many figures of this kind, only some have bases, uprights, and hypotenuses with nothing left over. Even in those, the arcs of the base and upright can never come out with nothing left over. Keep all of this in mind.}{यत्र भुजाकोट्योः साम्यं स्यात् तस्यैव ह्याकारेण चतुरश्रत्वं स्यात्\Dn{} ततः प्रभृति भुजाकोटिविप्रकर्षानुरूपं विस्तारः क्रमेण ह्रसति\Dn{} विस्तारादायामस्य बाहुल्यक्रमेण द्राघीयस्त्वमपि क्षेत्रस्य प्रतीयेत\Dn{} एवं यान्यनन्तानि क्षेत्राणि तेषु कानिचिदेव निरवयवभुजाकोटिकर्णकानि\Dn{} तत्रापि भुजाकोटिचापयोर्निरवयवत्वमवश्यं न स्याद् इत्येतत् सर्वमवगन्तव्यम्\Dn{}}
\Row{When the base and upright are very far apart in size, the arc for the smaller one is easy to get. Why is it easy? Because there is a shortcut if you work it out by the principle of subdivision. How do you get a shortcut from it? Here is the principle:}{एवं भुजाकोट्योर्विप्रकर्षवशादतीव विप्रकृष्टयोरल्पस्य चापं सुगमम्\Dn{} कथं पुनस्तस्य सुगमत्वम्\Dn{} ज्याछेदविधानन्यायेनानीयमाने लघूपायत्वसम्भवात्\Dn{} कथं तस्य लघूपायत्वसम्भवः\Dn{} तन्न्या यश्च}
\VerseQ{In a circle, the product of the arrows of the two arcs is the square of the half-chord. \Src{\emph{Āryabhaṭīya} 2.17}}{“वृत्ते शरसंवर्गोऽर्धज्यावर्गः स खलु धनुषोः\Dn{}”}
\Row{\PrEn{G065}{63}\Mk{mG12.482}{147}{147}{0}{0}It follows from the principle of that rule, which we will come to later. Here is what it means. Cut an evenly round circle wherever you like. The only condition is that the cut run straight. The smaller piece is shaped like a bow. The other may be shaped like a mṛdaṅga drum.}{\PrSa{G065}{63}इति वक्ष्यमाणसूत्रन्यायेनैव सेत्स्यति\Dn{} तद्यथा अस्यायमर्थः\Dn{} समवृत्तं क्षेत्रं यत्र क्वापि भिन्द्यात्\Dn{} तत्र विदारणमार्गस्य ऋजुतया भाव्यमित्येव केवलं नियमः\Dn{} तत्राल्पखण्डश्चापाकारः\Dn{} अन्यो मृदङ्गाकारोऽपि स्यात्\Dn{}}
\Row{Draw a diameter across the whole circle in line with the arrow through the middle of the smaller piece. The cut divides the diameter in two: the shorter piece is the arrow of the smaller arc, and the other is the arrow of the larger arc. Their product is the square of the half-chord the two arcs share. That is, it is the square of half the line of the cut. The word \emph{khalu}, “as everyone knows,” hints at the proof by telling us that all who know the subject already accept this. It follows straightaway, since multiplying the sum of two quantities by their difference gives the difference of their squares. I have already shown why that product equals the difference of squares.}{तत्राल्पस्य मध्यगतो यः शरः तदनुसारेण कृत्स्नेऽपि वृत्ते व्यासरेखां कुर्यात्\Dn{} तस्या विदारणरेखया द्वेधा खण्डिताया अल्पः खण्डोऽल्पचापस्य शरः\Dn{} इतरः खण्डो महतश्चापस्य शरः\Dn{} तयोः संवर्गो धनुषोरुभयोः साधारणभूताया अर्धज्याया वर्गः\Dn{} तद्विदारणरेखार्धस्य वर्ग इत्यर्थः\Dn{} खल्विति एतत् सम्प्रतिपन्नमेव विदुषां सर्वेषामिति तदुपपत्तिः सूचिता\Dn{} सा च योगान्तरघातस्य वर्गान्तरत्वादेव सिद्धा\Dn{} योगान्तरघातस्य वर्गान्तरसाम्यं पूर्वमेव प्रदर्शितम्\Dn{}}
\Row{But the product of the arrows is the difference of the squares of which two lengths? What two lengths add up to the greater arrow, and what two differ by the smaller one? The hypotenuse and upright belonging to that half-chord, I say. You see, the part of the greater arrow equal to the radius is equal to the hypotenuse. Everywhere in a circle, when the base and upright are Sines, the radius is their hypotenuse. The other part is equal to the upright. Since the upright is the radius less the arrow, the sum of those two lengths is the greater arrow.}{शरसंवर्गः पुनः कयोर्वर्गान्तरं, कयोर्वा योगो महाशरः, कयोश्चान्तरमल्पशरः\Dn{} तदर्धज्याकर्णकोट्योरिति ब्रूमः\Dn{} तथाहि~— महाशरस्य व्यासार्धतुल्यो यो भागः स कर्णतुल्यः\Dn{} ज्यारूपयोर्बाहुकोट्योः कर्णस्य व्यासार्धात्मकत्वं वृत्ते सर्वत्रापि स्यात्\Dn{} यः पुनरितरो भागः स कोटितुल्यः\Dn{} शरोनव्यासार्धस्य कोटित्वादिति तद्योगो महाञ्छरः\Dn{}}
\Row{Or you can show their equality in the figure. Cut the greater arrow at the center and swing the tip of the longer piece until it touches the junction of the two arcs. That piece, equal to the radius, becomes the hypotenuse of the figure. There you can see quite plainly that the greater arrow is the sum of the hypotenuse and the upright. The difference between the upright and the hypotenuse is the arrow. So the product of the arrows is precisely the product of the sum and the difference of the upright and hypotenuse. That is just why it is also the difference of their squares, and why the result is accepted.}{तत्साम्यं क्षेत्रे वा प्रदर्शनीयम्\Dn{} महाशरस्य केन्द्रे छिन्नस्य महतः खण्डस्याग्रं भ्राम्यमाणं यावच्चापद्वयसन्धिं स्पृशति तदा व्यासार्धतुल्यः स खण्डोऽस्य क्षेत्रस्य कर्णतामापद्यते\Dn{} तत्र विस्पष्टं कर्णकोटियोगत्वं तस्य महाशरस्य\Dn{} कोटिकर्णान्तरं हि शरः\Dn{} अतः शरसंवर्गः कोटिकर्णयोगान्तरघात एव\Dn{} अतएव कोटिकर्णयोर्वर्गान्तरत्वं च स्यादिति सम्प्रतिपन्नतास्य\Dn{}}
\HeadD{Turning Sines into short arcs}
\Row{So when you know the square of the half-chord of a very small part of the circumference, increase the square of its arrow by a third and add that to the square of the half-chord. The square root gives half the arc. I gave the rule in my \emph{Golasāra}:}{एवं वृत्तपरिधेरल्पीयसोंऽशस्यार्धज्यावर्गे ज्ञाते तत्र तच्छरवर्गं सत्र्यंशं क्षिप्त्वा मूलीकृते तद्धनुरर्धं स्यात्\Dn{} उक्तं चैतदस्माभिर्गोलसारे~—}
\VerseQ{\Mk{mG12.510}{0}{0}{37}{37}Increase the arrow’s square by a third of itself, add the Sine’s square, and take the square root: that is approximately the arc.}{“सत्र्यंशादिषुवर्गाज्ज्यावर्गाढ्यात् पदं धनुः प्रायः\Dn{}”}
\Row{\PrEn{G066}{64}I will show why this works farther on. Once you know that arc, multiply it by the number of arcs of that size that fit in the circle. That gives the length of the whole set of those arcs along the circumference. Any arc still left is smaller than even one of those arcs. If you know its Sine, you can find its arrow too, so you can work out that arc in just the same way. Add its length to the length of the set, and you have the measure of the entire circumference. Both the number of small arcs that fit in the circle and the Sine of the leftover arc can be found by the very principle given in “the two Sines, each multiplied by the complementary Sine of the other.”}{इति\Dn{} अस्य युक्तिः पुनरेव प्रदर्शयिष्यते\Dn{} एवं तद्धनुषि ज्ञाते तावन्ति धनूंषि वृत्ते यावन्ति सन्ति, तस्मिंस्तावद्भिर्गुणिते परिधेस्तद्धनुःसमुदायसम्बन्धिनः परिमाणं स्यात्\Dn{} यच्च पुनस्ततोऽप्यल्पमवशिष्टं धनुः तस्य तेष्वेकस्मादपि न्यूनत्वात् तज्जीवायां च ज्ञातायां तच्छरस्यापि ज्ञेयत्वात् तद्धनुरप्येवमेवानेयम्\Dn{} तत्परिमाणमपि समुदायपरिमाणे क्षिप्ते सति कृत्स्नस्य परिधेः प्रमाणं स्यात्\Dn{} \PrSa{G066}{64}तत्र वृत्तगतानामल्पधनुषां सङ्ख्या चापशिष्टज्या च ‘जीवे परस्परे’त्युक्तन्यायेनैव ज्ञेया\Dn{}}
\Row{There is no restriction on the choice of a unit for the circle, so it is easy to get an exact result. In this way you can get a very high degree of exactness. How? You can start from any figure whose base, upright, and hypotenuse come out with nothing left over. By going through these operations again and again, you can make the arc smaller too. I will show the successive operations starting from the figure whose base, upright, and hypotenuse are consecutive, starting with 3.}{तत्र पुनर्वृत्तस्य मापकनियमपारतन्त्र्याभावाच्च सूक्ष्मत्वापादने लाघवम्\Dn{} एवं चातिसूक्ष्मतापि स्यात्\Dn{} कथम्\Dn{} तत्र यतःकुतश्चिदपि निरवयवभुजाकोटिकर्णक्षेत्रादारभ्याप्येतत्कर्मपरम्परयाल्पत्वमप्यापादनीयम्\Dn{} तत्र त्र्याद्येकोत्तरभुजाकोटिकर्णक्षेत्रात् प्रभृति कर्मपरम्परा प्रदर्श्यते\Dn{}}
\Row{In a circle with radius 5, the Sine that serves as the base is 3. The upright is 4. Now take the sum or the difference of their arcs. In both cases, use the operation in “the two Sines, each multiplied by the complementary Sine of the other.” Even without dividing by the radius, you can work your way around to the end of the circle by repeating the operation, either with arcs that double at each step or by way of the gap between the sum arc and the difference arc.}{तत्र पञ्चसङ्ख्यव्यासार्धवृत्ते त्रिसङ्ख्यार्धज्या बाहुः\Dn{} कोटिश्च चतुस्सङ्ख्या\Dn{} तत्र तयोर्योगो वियोगो वा क्रियताम्\Dn{} तत्र जीवे परस्परेत्युक्तं कर्मोभयत्रापि कार्यम्\Dn{} तत्र व्यासार्धहरणमकृत्वापि पुनरप्येतत्कर्मावृत्त्या द्विगुणोत्तराणां चापानां वा योगवियोगचापयोरन्तरालद्वारा वा वृत्तस्यान्तं गन्तव्यम्\Dn{}}
\Row{How? Multiply each of the two by the other’s upright. So the Sine of length 3 is multiplied by exactly 3, the upright of the one that is 4. The one that is 4, in turn, is multiplied by exactly 4, the upright of the other. Divide their sum or difference by 5, the radius.}{कथम्\Dn{} तत्रेतरेतरकोट्या हि द्वयं हन्तव्यम्\Dn{} तस्मात् त्रिकतुल्या ज्या चतुष्ककोट्या त्रिसङ्ख्ययैव हन्तव्या\Dn{} चतुस्सङ्ख्या चेतरकोट्या चतुस्सङ्ख्ययैव\Dn{} तद्योगो वियोगो वा व्यासार्धेन पञ्चकेन हर्तव्यः\Dn{}}
\Row{In the case of the sum, dividing gives back the radius itself. The product of 4 and 4 is 16, and the product of 3 and 3 is 9. Their sum is 25, so dividing by 5 gives exactly 5. And 5 is the hypotenuse here. Their difference, on the other hand, is 7. If you divide that by 5, the radius, the quotient has something left over.}{तत्र योगे हृते व्यासार्धमेव स्यात्\Dn{} यतश्चतुष्कयोर्घातः षोडशसङ्ख्यः\Dn{} त्रिकयोर्घातो नवसङ्ख्यः\Dn{} ततस्तद्योगः पञ्चविंशतिसङ्ख्यः\Dn{} ततः पञ्चभिर्हृते पञ्चैव फलम्\Dn{} पञ्चसङ्ख्यश्चात्र कर्णः\Dn{} वियोगः पुनः सप्तसङ्ख्यः\Dn{} तस्मिन् व्यासार्धेन पञ्चकेन ह्रियमाणे फलं सावयवं स्यात्\Dn{}}
\HeadD{Changing the unit of measure}
\Row{Then do not divide. Just take the radius to be 5 times the old radius instead. That makes the radius 25. And then you do not divide the sum either. The Sine of length 7 that you got is still the Sine of just the difference of the original arcs. Your unit of measure is \Fr{1}{5} of the old unit. That is why Bhāskara says:}{तर्हि हरणं न कार्यम् इति पूर्वव्यासार्धाद् व्यासार्धमेव पञ्चगुणं कल्प्यताम्\Dn{} तथा सति पञ्चविंशतिसङ्ख्यं व्यासार्धम्\Dn{} एवं योगोऽपि न हार्यः\Dn{} एवं सप्तसङ्ख्या या ज्येहानीता सा पूर्वचापयोरन्तरस्यैव ज्या\Dn{} मापकं च पूर्वमापकात् पञ्चांशतुल्यम्\Dn{} अतएवोक्तं भास्करेण~—}
\VerseQ{\Mk{mG12.546}{0}{0}{38}{38}Twice the product of two numbers you choose is the upright, and the difference of their squares is the base. The sum of their squares gives the hypotenuse, without a surd. \Src{\emph{Līlāvatī}}}{“इष्टयोराहतिर्द्विघ्नी कोटिर्वर्गान्तरं भुजः\Dn{}\\ कृतियोगस्तयोरेवं कर्णश्चाकरणीगतः\DDn{}”}
\Row{You do not have to start this operation with a base and upright whose hypotenuse is already free of surds. Any two numbers you choose will do. Instead of dividing by the hypotenuse where division would be called for, pass to another circle. On that circle the two results are free of surds. So their hypotenuse is free of surds as well.}{इति\Dn{} न केवलमकरणीगतकर्णाभ्यामेव भुजाकोटिभ्यामेतत् कर्म कार्यं\Dn{} स्वेच्छया कल्पिताभ्यां याभ्यांकाभ्यांचिदपि, किन्तु तत्र कर्णेन हर्तव्ये सति तदकरणेनान्यस्मिन् वृत्ते परिणम्यमाने ते अकरणीगते एव स्याताम्\Dn{} अतस्तत्कर्णोऽप्यकरणीगत एव स्यात्\Dn{}}
\Row{\PrEn{G067}{65}And which circle do they pass to? One whose radius is the square of the radius of the original circle. Why? You have chosen an upright and a base, and it is with those very two that you are to do the addition and subtraction. Take the rule for finding the corresponding Sines. When you add equal arcs, you multiply each Sine by the other’s own complementary Sine. The product of either Sine and the other’s complement is just the product of the two chosen lengths. So all you do is double that product.}{\PrSa{G067}{65}कस्मिन् पुनः परिणम्यते\Dn{} स्ववृत्तव्यासार्धवर्गव्यासार्धवृत्ते\Dn{} कुतः\Dn{} ये स्वकल्पिते इष्टकोटिभुजे तयोरेव योगवियोगयोः कर्तव्ययोस्तदानुगुण्याय यत्कर्मोक्तं, तत्र तुल्ययोर्योगे तयोः परस्परनिजेतरगुणने तद्घाततुल्य एव स्वपरेतरयोर्घातः\Dn{} अतो घात एव द्विगुणीक्रियते\Dn{}}
\Row{How so? If the Sines you are to add are equal, their uprights have to be equal too. And the base and upright are the lengths you chose. Given one Sine, the other has the same base, so its upright is equal to the first one’s upright. Thus the upright you chose is exactly what multiplies the other chosen length. So this product with the other Sine’s complement is just the product of the two chosen lengths. Both Sines have to be multiplied by the other’s upright. The second base is likewise one of your two chosen lengths, so multiply it by the other chosen length. In both cases, then, the product of a Sine that enters the sum and the other’s upright is just the product of the two lengths you chose. That is why he says “Twice the product of two numbers you choose.”}{कथम्\Dn{} योगार्हयोस्तुल्यत्वे सति तत्कोट्योरपि तुल्यत्वेन भाव्यम्\Dn{} भुजाकोटी चेष्टतया कल्पिते\Dn{} तत एकस्यां जीवायां समानभुजाया इतरस्याः कोट्या अपि स्वकोट्या साम्यादिष्टभूतया कोट्यैवेष्टान्तरं हन्तव्यम्\Dn{} तस्मादिष्टयोर्घात एव तत्र परस्परनिजेतरघातः\Dn{} द्वयोरपि परस्परकोट्या हन्तव्यत्वात्\Dn{} अन्यस्या अपि भुजायाः कल्पितयोरिष्टयोरन्यतरत्वात् तदेवान्यतरेणेष्टेन हन्तव्यम्\Dn{} तत उभयत्रापि कल्पितयोरिष्टयोरेव घातः परस्परकोट्या योगार्हज्यायाश्च घातः\Dn{} अत उक्तमिष्टयोराहतिर्द्विघ्नीति\Dn{}}
\HeadD{Doubling an arc without division}
\Row{That is precisely how we know that what we chose were the base and the upright. One chosen quantity is the base, the other is the upright. For the two Sines to be added are equal. The first number chosen is the number for the base in both. The other chosen number is the number for the upright in both. So when you multiply each Sine by the other’s upright, both products are just the product of the chosen quantities. If you add the two products before dividing, you have only to add that product to itself, so you double it. Then divide twice the product of the chosen quantities by the hypotenuse of the base and upright you chose.}{अत एव सिद्धं भुजाकोटी एवेष्टतया कल्पिते इति\Dn{} एकमिष्टं भुजा इतरदिष्टं कोटिः\Dn{} योगयोग्ययोर्द्वयोरपि तुल्यत्वात्\Dn{} प्रथमं कल्पितमिष्टं तयोर्द्वयोरपि दोःसङ्ख्या\Dn{} अन्यदिष्टं द्वयोरपि कोटिसङ्ख्या इत्यन्यकोट्या हते उभे अपीष्टाहती एवेति तयोर्हरणात् प्रागेव योगे तयोरेव योगः कार्यः इति द्विगुणीक्रियते\Dn{} एवमिष्टयोराहतिर्द्विघ्नी सती कल्पितेष्टयोर्भुजाकोट्यात्मनोः कर्णेन हर्तव्या\Dn{}}
\Row{Now that hypotenuse is quite likely to be a surd. For you choose the two quantities without examining them first. If you had to examine them beforehand, there would be a restriction, and they would no longer be yours to choose. Choose the base and upright as you please, then, and their hypotenuse may well be a surd. Since you cannot find its value, you cannot divide by it. If you leave out the division, what you would have got by dividing is multiplied by that very divisor. Twice the product of the chosen quantities is therefore the result you wanted multiplied by the hypotenuse, and the Sine passes from the circle of the chosen quantities to a circle enlarged by the hypotenuse. The surd hypotenuse is the radius of the circle of the chosen quantities, so multiply it by itself too. The result has been multiplied by that much, and its radius must match. So this radius is the old radius multiplied by itself. Thus, if you leave out the division by the hypotenuse, the hypotenuse becomes a multiplier of the radius, because it is the radius multiplied by the hypotenuse that you need to find.}{तत्कर्णस्य करणीगतत्वमपि प्रायेण सम्भवति\Dn{} अनिरूप्यैव कल्प्यमानत्वादिष्टयोः\Dn{} निरूप्य कल्प्यमानत्वे हीष्टत्वमेव हीयेत नियमसद्भावाद् इति\Dn{} यथेष्टं कल्पितयोर्भुजाकोट्योः कर्णः करणीगत एव स्यात्\Dn{} तस्य ज्ञातुमशक्यत्वात् तेन हरणं कर्तुं न शक्यम्\Dn{} तद्धरणे यत् फलं स्यात् तदेव तेनैवाहरणे तद्गुणं स्यादित्यपेक्षितात् फलात् तत्कर्णगुणत्वाद् द्विघ्न्या इष्टयोराहतेरिष्टसम्बन्धिवृत्तात् कर्णगुणिते वृत्ते परिणामः स्यात्\Dn{} ततः करणीगतो यः कर्णः कल्पितेष्टवृत्तव्यासार्धात्मकः सोऽपि स्वेन हन्तव्यः फलस्य तावद्गुणितत्वात् तत्सम्बन्धिव्यासार्धत्वाय\Dn{} तस्मात् पूर्वव्यासार्धात् स्वगुणमिदं व्यासार्धम्\Dn{} तस्मात् कर्णेनाहरणे गुण एव स्यात् कर्णो व्यासार्धस्य, कर्णगुणस्य च व्यासार्धस्य ज्ञेयत्वात्\Dn{}}
\Row{\PrEn{G068}{66}How then can we find it? If we do not know the small circle that is its root, how can we know the large circle that is its square? The arcs of the base and upright, added together, make up a whole quarter of the circumference. So the Sine of their sum is the radius itself. Here too, if you leave out division by the radius, the Sine passes to the large circle and comes out with nothing left over.}{कथं पुनरस्य ज्ञेयता\Dn{} अज्ञाते स्वमूलभूतेऽल्पे वृत्ते कथं तद्वर्गात्मकं महावृत्तं ज्ञायते\Dn{} भुजाकोटिचापयोर्योगे हि परिधिपादः कृत्स्नोऽपि स्यात्\Dn{} \PrSa{G068}{66}ततस्तद्योगज्यैव व्यासार्धम्\Dn{} तदानयनेऽपि व्यासार्धभागहाराकरणेन तदपि महति वृत्ते परिणतत्वात् निरवयवमेव स्यात्\Dn{}}
\HeadD{The radius of the larger circle}
\Row{\Mk{mG12.585}{148}{148}{0}{0}To make the base and upright fit for addition, you have to multiply each by the Sine complementary to the other. So multiply the upright by the complement of the other Sine, which is equal to the upright itself. For the other Sine to be added to the upright is the base. And the complement of the base is the upright itself. Multiply by that upright and you get a square. So one of the products is simply the square of the upright that is to be added. That is the product of the upright, one of the pair to be added, and the complement of the base that is to be added. The product of the base and the complement of the other Sine to be added, in turn, is just the square of the base. Their sum ought then to be divided by the hypotenuse, but it is not. The two have now passed to a circle whose radius is the square of the radius of their own circle. So the sum of the squares itself is the radius of that circle. For the radius of this circle, reckoned from the original circle, is equal to the square of the original radius. Since this radius is not a surd and can be found, the difference, too, passes to this large circle simply by not dividing by the radius.}{भुजाकोट्योर्योगार्हत्वाय तयोरपि परस्परनिजेतराभ्यां घाते कार्ये कोट्यास्तत्तुल्यया परेतरया हननं कार्यम्\Dn{} यतो योगयोग्यायाः कोट्याः परा भुजैव\Dn{} तदितरा च स्वा\Dn{} तया च कोट्या घातो वर्गः\Dn{} तस्माद् योगयोग्यायाः कोट्या वर्ग एवैको घातः\Dn{} एवं योगयोग्ययोः कोट्यात्मिकाया योगयोग्यभुजेतरायाश्च घातः\Dn{} योगयोग्यभुजायाः पुनर्योग्यापरनिजेतरायाश्च घातो भुजावर्ग एव\Dn{} ततस्तयोर्योगः कर्णेन हर्तव्योऽपि न ह्रियते\Dn{} स्ववृत्तव्यासार्धवर्गव्यासार्धवृत्तपरिणते च ते\Dn{} एवं वर्गयोग एव तद्वृत्तव्यासार्धम्\Dn{} यतः पूर्ववृत्तादस्य व्यासार्धं पूर्वव्यासार्धवर्गतुल्यम्\Dn{} तद्व्यासार्धस्यैवमकरणीगतत्वाज्ज्ञेयत्वाच्च तद्वियोगोऽपि व्यासार्धेन हरणाकरणेनैवास्मिन् महति वृत्ते परिणम्यत इति\Dn{}}
\Row{\Mk{mG12.597}{149}{149}{0}{0}So even with a base and upright of your own choosing that are not surds, the Sine of the sum of their arcs, found by the principle Mādhava and Bhāskara give, is equal to the radius and is not a surd. As for its base and upright: of the two quantities you chose, take the arc of the one that is the base. You can get the Sine of twice that arc by making the two chosen Sines fit for addition and adding them. Its Cosine, in turn, is precisely the Sine of the difference between the arcs of the two chosen Sines, the base and upright. So if you make those two chosen quantities, the base and upright, fit for subtraction and subtract, that Cosine too will not be a surd. Thus, even with a chosen base and upright that are not surds, if you make them fit to add to each other and leave out division by the radius, the radius that results, which serves as their hypotenuse, is not a surd either. The same goes for the Sine of the sum of two adjoining arcs each equal to the arc of the smaller of the chosen quantities, the base. Found this way, the Sine of twice the arc of the first chosen Sine passes to the large circle because you have not divided by the radius, and it is not a surd. Likewise, take two adjoining arcs each equal to the arc of the upright, which is equal to the second chosen quantity. The Sine of their sum equals the sum of the Sines of the two separate arcs, each equal to the second chosen quantity, once you make them fit for addition simply by multiplying each by the other’s complement, without dividing. That upright Sine, too, is not a surd when it passes to the large circle. It too is just twice the product of the chosen quantities.}{एवं स्वेष्टाभ्यामप्यकरणीगताभ्यां भुजाकोटिभ्यां तद्भुजाकोटिचापयोगस्य माधवभास्कराभ्यामुक्तन्यायेनानीता ज्या व्यासार्धतुल्या अकरणीगतैव स्यात्\Dn{} तद्भुजाकोटी च कल्पितेष्टयोर्भुजात्मकस्येष्टस्य यच्चापं तद्विगुणस्य ज्यापीष्टयोर्योगार्हत्वमापाद्य योगे कृते स्यात्\Dn{} तत्कोटिश्च पुनरिष्टयोर्भुजाकोटिज्ययोर्वियोगस्यैव ज्या\Dn{} तत इष्टयोरेव भुजाकोट्यात्मकयोर्विरहार्हत्वमापाद्य वियुक्तयोस्तत्कोटिश्चाकरणीगता स्यात्\Dn{} तस्मादकरणीगताभ्यामपीष्टाभ्यां भुजाकोट्यात्मकाभ्यामितरेतरयोगयोग्यतामापाद्य व्यासार्धहरणाकरणेन सिद्धं व्यासार्धं तत्कर्णात्मकमकरणीगतमेव स्यात्\Dn{} तथा कल्पितेष्टयोर्यदल्पं तद्भुजाचापतुल्ययोर्निरन्तरयोर्द्वयोश्चापयोर्योगस्य जीवापि\Dn{} एवमानीयमाना प्रथमेष्टज्या द्विगुणचापज्या च व्यासार्धाहरणेन महति वृत्ते परिणम्यमाना अकरणीगतैव स्यात्\Dn{} कल्पितद्वितीयेष्टतुल्यायाः कोट्याश्चापतुल्ययोरपि निरन्तरयोर्द्वयोश्चापयोर्योगस्य जीवापि द्वितीयेष्टतुल्ययोः पृथग्भूतचापज्ययोः परस्परनिजेतरहननमात्रेण हरणमकृत्वा योगयोग्यतामापन्नयोर्योगतुल्या ज्या महति वृत्ते परिणम्यमानापि तत्कोटिरकरणीगतैव स्यात्\Dn{} सापि द्विघ्नीष्टाहतिरेव\Dn{}}
\Row{\PrEn{G069}{67}\Mk{mG12.606}{150}{150}{39}{39}The radius of the circle they have passed to is what is meant by “The sum of their squares, in this way, is the hypotenuse, which is not a surd either.” “Twice the product of the chosen quantities” is one Sine of that circle, and the difference of the squares of the chosen quantities is the other. So it makes sense that none of the three is a surd. As they pass to circles enlarged by their respective radii, their numbers may grow large, but they still come out with nothing left over. They never become rough through dropping a leftover part or the like. Likewise, if you take the two unequal Sines that have passed to the larger circle, its base and upright, and find the Sine of the sum of their own arcs, you get the radius of the next large circle. So we have shown that without division by the hypotenuse, the sum of like Sines and the difference of like Sines, worked out this way, give its base and upright.}{तत्र परिणतवृत्तव्यासार्धं ‘कृतियोगस्तयोरेवं कर्णश्चाकरणीगत’ इत्युक्तम्\Dn{} इष्टयोराहतिर्द्विघ्नीति तद्वृत्तगतैका ज्या, इष्टयोर्वर्गान्तरं तदितरा, इति त्रयाणामकरणीगतत्वं युक्तम्\Dn{} \PrSa{G069}{67}एवमकरणीगतैस्तैरपि स्वस्वव्यासार्धगुणितवृत्ते परिणम्यमानानां सङ्ख्यामहत्त्वेऽपि निरवयवत्वमेव स्यात्, न पुनरवयवहानादिना स्थौल्यं कदाचिदपि स्यात्\Dn{} एवं परिणतज्याभ्यामप्युभाभ्यां विसदृशाभ्यां भुजाकोटिभ्यामानीता या भुजाकोटिस्वचापयोगज्या, सा स्वोर्ध्वमहावृत्तस्य व्यासार्धं स्यात्\Dn{} ततः कर्णहरणाभावात् सदृशयोर्योगोऽपि सदृशयोर्वियोगश्चैवंकृतस्तद्भुजा कोटी च स्त इति सिद्धम्\Dn{}}
\HeadD{The circle with radius five}
\Row{Do this same operation over and over. Let me show it from the beginning. In a circle where the base is 1 and the upright 2, the sum of their squares is 5. Since the square root of 5 does not come out, the hypotenuse is a surd. The two Sines of 1 and 2, serving as base and upright, therefore belong to a circle whose radius is the square root of 5. In finding the Sine of twice the arc whose Sine is 1, the two figures are of the same shape, whereas the distinct pieces in the two figures shown earlier were of different shapes. So here the only difference is this. One Sine of 1 starts at the beginning of the quadrant itself. The other Sine of 1 starts from the tip of that one as if it too were starting at the beginning of a quadrant. Both have an upright of 2.}{एतदेव मुहुर्मुहुः कर्म कार्यम्\Dn{} तत्रादितः प्रभृति प्रदर्श्यते, यस्मिन् वृत्त एकसङ्ख्या भुजा द्विसङ्ख्या च कोटिः तयोर्वर्गयोगः पञ्च\Dn{} पञ्चानां मूलाभावात् करणीगत एवास्य कर्णः\Dn{} ये पुनरिमे एकद्विसङ्ख्ये भुजाकोटिरूपे ज्ये, ततस्ते पञ्चपदव्यासार्धवृत्तभवे\Dn{} तयोरेकसङ्ख्याया यावच्चापं तद्द्विगुणचापस्य ज्यानयने क्षेत्रयोरुभयोस्तुल्याकारत्वात् पूर्वप्रदर्शितयोः क्षेत्रयोर्भिन्नानां नानाकारत्वाच्च\Dn{} ततोऽत्र विशेषः पुनरियानेव\Dn{} अत्र तु पदादित एव प्रवृत्तैकसङ्ख्या या ज्या या च पुनस्तदग्रतोऽपि पदादित इव प्रवृत्ता एकसङ्ख्या ज्या तयोरुभयोरपि कोटी द्विसङ्ख्ये\Dn{}}
\Row{Multiply the first Sine by 2, the radius less the arrow of the second Sine. The result is 2, which is to be divided by the hypotenuse. The second Sine is also 1. Multiply it by 2, the upright of the first Sine, and it comes to the same thing. This too is to be divided by the hypotenuse. Or add the two and divide their sum, 4, by the hypotenuse. The quotient is the Sine of twice the arc whose Sine is 1. Since you cannot divide the sum by the hypotenuse, the sum itself is the Sine of the same part of the circumference in a circle of radius 5. The result after division by the radius is for that same part in a circle whose radius is the square root of 5.}{तत्र या प्रथमज्याद्वितीयज्यासम्बन्धिशरोनव्यासार्धेन द्विकेन हता द्विसङ्ख्या सा च तत्कर्णेन हर्तव्या\Dn{} या पुनर्द्वितीयज्याप्येकसङ्ख्या सापि प्रथमज्याकोट्या द्विसङ्ख्यया हता सैव\Dn{} सा च तत्कर्णेन हर्तव्या\Dn{} तयोर्योगश्चतुस्सङ्ख्यो वा कर्णेन हर्तव्यः\Dn{} तत्र लब्धमेकसङ्ख्यायाश्चापाद् द्विगुणस्य चापस्य ज्या\Dn{} तद्योगस्य कर्णेन हर्तुमशक्यत्वात् तद्योग एव पञ्चसङ्ख्यव्यासार्धस्य परितस्तावतोंऽशस्य ज्या\Dn{} व्यासार्धेन हृतं फलं पञ्चमूलव्यासार्धवृत्ते तावतोंऽशस्य\Dn{}}
\Row{Someone might not be satisfied with leaving out the division. Here is what to tell them: we do divide by the square root of 5, the very division you were troubled to see left out. Then we multiply the result by that same square root of 5. Why? So that the hypotenuse will not be a surd. But how does that make it no longer a surd? The result, which is a Sine, has been multiplied by the square root of 5. So its radius, which is also the square root of 5, has to be multiplied by itself. Thus you take the square root of 5 that many times and make it the radius there. That makes it 5. So when you measure the Sine of the two arcs together in units of \Fr{1}{5} of the radius, it equals the sum of the two products, not the quotient you get by dividing that sum by the radius. And this is the Cosine of 4 found here by “twice the product of the chosen quantities” and the rest of the rule.}{तत्राहरणेन कस्यचिदपरितोषः स्यात्\Dn{} स एवं प्रतिबोद्धव्यः पञ्चमूलेन ह्रियते यदभावात् तव विषादोऽभूत्\Dn{} तत्फलं पुनस्तेनैव पञ्चमूलेन गुण्यत एव\Dn{} किमर्थम्\Dn{} तत्कर्णस्याकरणीगतत्वाय\Dn{} कुतः पुनस्तेन कर्णस्याकरणीगतत्वं स्यात्\Dn{} ज्यारूपस्य तत्फलस्य पञ्चमूलेन हतत्वात् तद्व्यासार्धमपि पञ्चमूलसङ्ख्यं स्वेन हन्तव्यम्\Dn{} तस्मात् पञ्चमूलं तावत् कृत्वा कृतं तत्र व्यासार्धम्\Dn{} ततः पञ्चसङ्ख्यम्\Dn{} तस्माद् व्यासार्धपञ्चांशतुल्येन मापकेन मिता तच्चापद्वयज्या तद्घातयोगतुल्यैव, न पुनस्तस्माद् व्यासार्धाप्तफलतुल्या\Dn{} सा च पुनरिहेष्टयोराहतिर्द्विघ्नीत्यादिनानीता चतुस्सङ्ख्या तत्कोटिज्या\Dn{}}
\Row{\PrEn{G070}{68}Now take the Sine of 1, equal to the first chosen quantity, and the upright of 2, equal to the second chosen quantity, in the circle whose radius is the square root of 5. The Sine of the difference between their arcs likewise passes to the circle of radius 5. Both operations given earlier apply here too. Take the Sine of 2 as starting from the boundary of the quadrant. Start the other from its tip. Here you have to take the difference, so keep in mind the drawing given for that. Multiply the Sine of 2 that starts from the boundary of the quadrant by 2, the Cosine of the Sine of 1, and divide by its hypotenuse, the surd that is the square root of 5. Then multiply the second Sine, 1, by 1, the Cosine of the first Sine, 2, and divide by the square root of 5. Subtract the two quotients, and you get the Sine of what is left when the arc of the Sine of 1 is taken away from the arc of the Sine of 2.}{\PrSa{G070}{68}या तु पञ्चमूलवृत्तभवा एकसङ्ख्या आद्येष्टतुल्या या च पुनर्द्वितीयेष्टतुल्या द्विसङ्ख्या कोटितयोश्च ये चापे यच्च तयोश्चापयोरन्तरं तज्ज्या पञ्चसङ्ख्यव्यासार्धपरिणतैव\Dn{} तत्राप्युभयोक्तकर्मणी योज्येते\Dn{} तत्र पदसन्धितः प्रभृति द्विसङ्ख्या ज्या कल्प्या\Dn{} इतरा च तदग्रतः\Dn{} तत्र विश्लेष एव कार्य इति तदुक्तं छेद्यकमनुसन्धेयम्\Dn{} तत्र तां पदसन्धितः प्रवृत्तां द्विसङ्ख्यां ज्यामेकसङ्ख्यायाकोट्या द्विसङ्ख्यया हत्वा पञ्चमूलेन करणीगतेन तत्कर्णेन हरेत्\Dn{} पुनर्द्वितीयज्यामेकसङ्ख्यां च प्रथमज्याया द्विसङ्ख्यायाः कोट्या एकसङ्ख्ययैव हत्वा पञ्चमूलेन हरेत्\Dn{} लब्धद्वये वियोजिते द्विसङ्ख्यज्याचापादेकज्याचापे विशोधिते यच्छिष्टं तज्ज्या स्यात्\Dn{}}
\Row{Here too, that very result multiplied by its own hypotenuse, the square root of 5, equals the dividend. And here the dividend is the difference of the products. The products here are just the squares of the two Sines. For in the first rule of three, the wish of 2 is to be multiplied by 2 itself, the Cosine of the first chosen Sine, which is 1. The two lengths are actually distinct in the figure, but because their numbers are equal, the product is a square all the same. So one product is the square of 2, which is 4. The other product is just 1. For both its factors are 1. The Sine of 1 is multiplied by 1, the Cosine of the Sine of 2, so this too is the square of one of the chosen quantities.}{तत्रापि पुनस्तदेव फलं स्वकर्णेन पञ्चमूलेन हतं तद्धार्यतुल्यम्\Dn{} हार्यश्चात्र घातयोर्वियोगः\Dn{} घातः पुनरत्र ज्ययोर्वर्ग एव\Dn{} प्रथमत्रैराशिके द्विसङ्ख्याया इच्छायाः प्रथमाया एकसङ्ख्यायाः कोट्या द्विसङ्ख्ययैव गुणनीयत्वात्\Dn{} तत्र वस्तुत आकारतो विभेदेऽपि तयोः सङ्ख्यासाम्याद् घातोऽपि वर्ग एव\Dn{} अतो द्विसङ्ख्याया वर्गश्चतुस्सङ्ख्य एको घातः\Dn{} इतरघातः पुनरेक एव\Dn{} तयोरुभयोरप्येकसङ्ख्यत्वात्\Dn{} यत एकसङ्ख्या ज्या द्विसङ्ख्यायाः कोट्यैकसङ्ख्ययैव हन्यते, ततः सोऽपीष्टयोरन्यतरस्य वर्गः\Dn{}}
\Row{Thus the difference of the squares of the chosen quantities, 2 and 1, is 3. Divide that very number by the square root of 5 and then multiply it again by the same thing. So it still comes to 3. Thus one Sine in the circle of radius 5 is 3. The other is 4.}{एवं द्विसङ्ख्यस्यैकसङ्ख्यस्य च इष्टयोर्वर्गान्तरं त्रिसङ्ख्यं स्यात्\Dn{} तदेव पुनः पञ्चमूलेन हृत्वा तेनैव गुण्यते\Dn{} अतः पुनरपि त्रिसङ्ख्यत्वं न हीयते\Dn{} अतस्त्रिसङ्ख्या पञ्चसङ्ख्यव्यासार्धस्यैका ज्या\Dn{} इतरा च चतुस्सङ्ख्या\Dn{}}
\HeadD{Passing to a larger circle}
\Row{Now transfer both in the same way to the circle of the square, as shown earlier. Its hypotenuse is 25. Transferred to it, the two are 24 and 7. How do they come to be 24 and 7? But surely, transferred to that circle, they ought to be 20 and 15? For the radius of 25 is 5 times the old radius. So both Sines should be multiplied by 5 as well: 4 times 5 would give 20, and 3 times 5 would give 15. True. But multiplying by 5 would be right only if the arcs in the two circles were equal when counted in minutes. Here the two are not equal.}{एवं पुनस्तद्वर्गवृत्ते उभे अपि परिणाम्येते पूर्वमेव प्रदर्शिते\Dn{} तत्कर्णश्च पञ्चविंशतिसङ्ख्यः\Dn{} तस्मिन् परिणते चतुर्विंशतिसप्तसङ्ख्ये स्तः\Dn{} कथं तयोश्चतुर्विंशतिसङ्ख्यत्वं सप्तसङ्ख्यत्वं चोपपद्यते\Dn{} ननु तत्र परिणतयोर्विंशतिसङ्ख्यत्वं पञ्चदशसङ्ख्यत्वं चोपपद्यते\Dn{} यतस्तद्व्यासार्धात् पञ्चविंशतिसङ्ख्यं व्यासार्धं पञ्चगुणम्\Dn{} ततस्तयोरपि पञ्चभिरेव गुण्यत्वाच्चतुस्सङ्ख्या पञ्चगुणिता विंशतिसङ्ख्या, त्रिसङ्ख्या च पञ्चगुणिता पञ्चदशसङ्ख्या च स्यात्\Dn{} सत्यम्\Dn{} तर्हि पञ्चगुणनैव युक्ता यदि द्वयोर्वृत्तयोः कलात्मकयोश्चापयोस्तुल्यत्वं स्यात्\Dn{} इह तु न तयोस्तुल्यत्वम्\Dn{}}
\Row{\PrEn{G071}{69}\Mk{mG12.668}{151}{151}{0}{0}It is the Sine of twice the arc whose Sine is 4 that you find and then transfer to the new circle. Not just the 4. That is why it comes to 24. Then you find the Sine of the difference between the arcs whose Sines are 4 and 3. It is that Sine, transferred there, that comes to 7. It is not the 3 itself that is transferred there. If you transferred just the 3, it would come to 15, and the 4 would come to 20. Take the two Sines for the doubled arc of the original circle as the chosen pair, and turn them, over and over, into Sines of a circle whose diameter is the square of the previous one. Here, then, the product of the chosen quantities 3 and 4 is 12. Doubled, that is 24. The difference of the squares of the chosen quantities 3 and 4 is 7. That is the Sine of what is left of the quadrant. Both these Sines are in the second quadrant.}{चतुस्सङ्ख्यज्याचापाच्चापस्य द्विगुणितस्य ज्यामानीय सैव पुनस्तत्र परिणम्यते\Dn{} \PrSa{G071}{69}न केवला चतुस्सङ्ख्या\Dn{} अतोऽस्याश्चतुर्विंशतिसङ्ख्यत्वम्\Dn{} चतुःसङ्ख्यज्यायास्त्रिसङ्ख्यज्यायाश्च चापान्तरस्य ज्यामानीय सैव तत्र परिणता सप्तसङ्ख्या\Dn{} न पुनस्त्रिसङ्ख्यैव तत्र परिणम्यते\Dn{} त्रिसङ्ख्यैव तत्र परिणम्यमाना पञ्चदशसङ्ख्या स्यात्, चतुस्सङ्ख्या च विंशतिसङ्ख्या\Dn{} मूलवृत्तचापद्विगुणचापज्ये द्वे इष्टद्वयं कृत्वा मुहुर्मुहुस्तद्वर्गव्यासवृत्तज्ये परिणम्येते\Dn{} अतोऽत्र त्रिकचतुष्कयोरिष्टयोराहतिर्द्वादशसङ्ख्या\Dn{} सा पुनर्द्विघ्नी चतुर्विंशतिसङ्ख्या\Dn{} त्रिकचतुष्कयोरिष्टयोर्वर्गान्तरं सप्तसङ्ख्यम्\Dn{} सा पुनस्तच्छिष्टपदज्या\Dn{} एते उभे च द्वितीयपदस्थे\Dn{}}
\Row{And how does this come out when you use Mādhava’s principle? You can show the passage to the next quadrant both with a radius of 5 and with a radius of 25. With a radius of 25, you get 24 and 7 if you divide by the hypotenuse. With a radius of 5, you get 24 and 7 even without dividing. So it is these very two that you have to transfer.}{कथं तदपि माधवोक्तन्यायेनानीयमाने सिध्यति\Dn{} तत्र पञ्चव्यासार्धे पञ्चविंशतिव्यासार्धे च एतत्पदान्तरप्रदर्शनं शक्यम्\Dn{} तत्र पञ्चविंशतिव्यासार्धे चेत् कर्णहृते चतुर्विंशतिसप्तसङ्ख्ये स्तः\Dn{} पञ्चसङ्ख्यव्यासार्धे अकृतहरणे अपि चतुर्विंशतिसप्तसङ्ख्ये स्तः\Dn{} परिणामोऽनयोरेव कार्य इति\Dn{}}
\HeadD{Drawing the sum of two arcs}
\Row{Here is how to draw it. With a radius of 25, draw a Sine of 20 running north from the beginning of the quadrant. Or mark the midpoint of a rod of length 40, set it with the mark touching the diameter line and both ends touching the circumference, and draw a line along its northern half. If the radius is 5, draw just the corresponding line of 4 in the same place, \Fr{1}{5} as long. It is that very line, transferred to a circle 5 times as large, that is now 20. Draw a hypotenuse of 25 from its tip to the center. Then mark the midpoint of another rod of length 40 and place it with its midpoint touching this hypotenuse and both ends touching the circumference. Draw a line half as long as the rod. This line is 20, corresponding to the 4. It runs past the first quadrant and into the second.}{तत्रैवं परिलेखनं~— पञ्चविंशतिव्यासार्धे पदादितः प्रभृत्युत्तरतो विंशतिसङ्ख्यार्धज्या लेख्या\Dn{} चत्वारिंशन्मितां शलाकां मध्येऽङ्कितां कृत्वा व्यासरेखास्पृष्टाङ्कां परिधिस्पृष्टोभयाग्रां कृत्वा तदुत्तरार्धे वा रेखां लिखेत्\Dn{} पञ्चव्यासार्धे चेदेतत्पञ्चांशतुल्या चतुस्सङ्ख्यैवैतत्स्थाने लेख्या\Dn{} सैव तत्पञ्चगुणे परिणतेयं विंशतिसङ्ख्या\Dn{} तदग्रात् प्रभृति केन्द्रान्तं पञ्चविंशतिसङ्ख्यां कर्णरेखां च कुर्यात्\Dn{} पुनरपि चत्वारिंशत्सङ्ख्यां शलाकां मध्येऽङ्कितां कृत्वा एतत्कर्णस्पृष्टमध्यां परिधिस्पृष्टोभयाग्रां विन्यस्य तत्सङ्ख्यार्धानुसारिणी च रेखा कार्या\Dn{} सा च विंशतिसङ्ख्या चतुस्सङ्ख्यास्थानीया\Dn{} सा प्रथमपदमुल्लङ्घ्य द्वितीयपदेऽपि प्रसृता\Dn{}}
\Row{Now mark two points on the circumference, one on either side of the western boundary point of the quadrant, each that far from it. Stretch a string from point to point and draw a line. Its northern half is the Sine of 24 that we have found here. That is why it lies in the next quadrant. Stretch a string from its tip to the center and draw a line. It is 25. The hypotenuse of that Sine is equal to the radius. It lies entirely in the second quadrant. The corresponding upright, though, can be seen on the other hypotenuse itself, for it is equal to the radius less this arrow.}{ततः प्रत्यक्पदसन्धितश्चाभितस्तावदन्तरिते परिधिभागे बिन्दू कृत्वा तदुभयाग्रप्रापि सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} तदुत्तरार्धमिहानीता चतुर्विंशतिसङ्ख्या ज्या\Dn{} ततोऽस्याः पदान्तरगतत्वम्\Dn{} तदग्रात् प्रभृति केन्द्रान्तं सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} सा पञ्चविंशतिसङ्ख्या\Dn{} तदर्धज्याकर्णो व्यासार्धतुल्यः\Dn{} स कृत्स्नशो द्वितीयपदगतः\Dn{} तत्कोटिः पुनरितरकर्ण एव दृश्या, यत एतच्छरोनव्यासार्धतुल्या सा\Dn{}}
\Row{\PrEn{G072}{70}\Mk{mG12.701}{152}{153}{0}{0}From the crossing of the second Sine of 20 with the other hypotenuse, draw a line due west, across the diameter and as far as the Sine in the second quadrant. From that same crossing draw a line due south as far as the diameter. That is the fruit of the wish in the first rule of three. The northern segment of the Sine in the second quadrant is the fruit of the wish in the second rule of three. Multiply the north–south Sine of 20 that starts from the boundary of the quadrant by 15, the Cosine of the second Sine of 20, and set it down. Multiply the second Sine of 20, the one that lies in both quadrants, by 15 as well, the Cosine of the eastward Sine of 20, and set it down. Add the two results, which are each 300. Divide the 600 by the radius of 25. The result is 24. That is the length of the Sine in the quadrant at the Wind’s corner. That is how we make the two fit for addition and add them.}{द्वितीयविंशतिज्येतरकर्णयोगात् प्रभृति प्रत्यगायता रेखा व्यासमुल्लङ्घ्यापि द्वितीयपदस्थज्याप्रापिणी कार्या\Dn{} तद्योगादेव दक्षिणतस्तु व्यासपर्यन्ता रेखा कार्या\Dn{} सा प्रथमत्रैराशिक इच्छाफलम्\Dn{} \PrSa{G072}{70}द्वितीयपदस्थज्याया उत्तरखण्डो द्वितीयत्रैराशिक इच्छाफलम्\Dn{} तत्र दक्षिणोत्तरायतां पदसन्धितः प्रवृत्तां विंशतिसङ्ख्यां विंशतिसङ्ख्यद्वितीयज्याकोट्या पञ्चदशसङ्ख्यया निहत्य क्वचिद्विन्यस्य द्वितीयज्यामपि विंशतिसङ्ख्यामुभयपदगतां प्रागायताया विंशतिसङ्ख्यायाः कोट्या पञ्चदशसङ्ख्ययैव हत्वा विन्यसेत्\Dn{} ते उभे फले प्रत्येकं शतत्रयसङ्ख्ये योजयेत्\Dn{} तत् षट्छतसङ्ख्यं पञ्चविंशतिसङ्ख्येन व्यासार्धेन हरेत्\Dn{} फलं चतुर्विंशतिसंख्यम्\Dn{} तत्तुल्या वायुकोणपदगता ज्या\Dn{} एवं योगयोग्यतामापाद्य तयोर्योगः कृतः\Dn{}}
\HeadD{Drawing the difference of two arcs}
\Row{Of the two to be subtracted, on the other hand, one is 15. The other is just the greater Sine of 20 that we drew before. The second runs north and south and measures half a rod of length 30 whose midpoint touches the hypotenuse of the other Sine. Take the southern half of the rod here. For we want the Sine of the arc that remains when you take the arc of the Sine of 15 from that of the Sine of 20. You have to make the two fit for subtraction and subtract. So multiply the Sine of 20 by 20, the Cosine of the other Sine, 15, and set it down. Then multiply the Sine of 15 by 15, the Cosine of the Sine of 20, and set it down. Subtract one of the squares of 20 and 15 from the other, and what is left is 25 less than 200. Divide by the hypotenuse of 25 and the result is 7. This, then, is the Cosine of the Sine we found earlier in the Wind’s quadrant. It runs west from the northern boundary of the quadrant.}{वियोगयोग्ययोः पुनरेका पञ्चदशसंख्या\Dn{} इतरा विंशतिसंख्यैव महती पूर्वं लिखिता\Dn{} याम्योत्तरायता द्वितीया तत्कर्णस्पृष्टमध्यत्रिंशन्मितशलाकार्धमिता\Dn{} तस्या दक्षिणार्धमिह ग्राह्यम्\Dn{} यतस्तच्चापहीनस्य विंशतिसंख्यज्याचापस्य ज्या एतयोर्वियोगयोग्यतामापाद्य विश्लेषणेन कार्या\Dn{} अतस्तत्र विंशतिसङ्ख्यां ज्यामितरस्याः पञ्चदशसंख्यायाः कोट्या विंशतिसंख्यया हत्वा स्थापयेत्\Dn{} तां पञ्चदशसंख्यां पुनर्विंशतिसंख्यायाः कोट्या पञ्चदशसंख्ययैव हत्वा स्थापयेत्\Dn{} एवं तयोर्विंशतिपञ्चदशवर्गयोर्विश्लेषं कृत्वा शिष्टं पञ्चविंशत्यूनशतद्वयसंख्यम्\Dn{} पञ्चविंशतिसङ्ख्येन कर्णेन हृत्वाप्तं फलं सप्तसङ्ख्यं स्यात्\Dn{} तथा वायुपदगतज्यायाः पूर्वमानीतायाः कोटिरुदक्पदसन्धितः प्रवृत्ता प्रत्यगायता\Dn{}}
\Row{These are the very upright and base you get by the method given in the \emph{Līlāvatī} when the chosen quantities are 3 and 4. There, “twice the product of the chosen quantities,” 3 and 4, is 24, the Sine running north and south in the Wind’s quadrant. The Sine running east and west in the same quadrant equals the difference of the squares of 3 and 4 and is 7. Mādhava’s method yields these very same two. Here you measure the very same lines in units of \Fr{1}{5} of the radius. Thus the two that measure 20 in the large circle measure 4 in the small one, and the two that measure 15 measure 3. And the radius is 5. That is the only difference.}{एते एव त्रिकचतुष्कयोरिष्टयोर्लीलावत्युक्तप्रकारेणानीते कोटिभुजे\Dn{} तत्रेष्टयोस्त्रिकचतुष्कयोराहतिर्द्विघ्नी चतुर्विंशतिसङ्ख्या वायुपदगता दक्षिणोत्तरायता ज्या\Dn{} त्रिकचतुष्कयोर्वर्गान्तरतुल्या तत्पदस्थैव पूर्वापरायता सप्तसङ्ख्या\Dn{} माधवोक्तप्रकारेणाप्येते एव सिध्यतः\Dn{} तत्राप्येता एव रेखा व्यासार्धपञ्चांशेन मेयाः\Dn{} तथा सति महति वृत्ते विंशतिसङ्ख्ये एवाल्पवृत्ते गते चतुस्सङ्ख्ये स्तः, पञ्चदशसङ्ख्ये त्रिसंख्ये च\Dn{} व्यासार्धं च पञ्चसंख्यमित्येव विशेषः\Dn{}}
\Row{\PrEn{G073}{71}To add the two Sines of 4, multiply one of them by 3, the Cosine of the other, and set it down. Multiply the other 4 by 3 as well, the Cosine of the first 4, and set it down. Both are 12. Their sum is 24, which is to be divided by the radius of 5. If you leave out the division, the Sine measures 24 in units of \Fr{1}{25} of the radius. That is the Sine that comes from addition. Now find the difference for the Sines of 3 and 4. Multiply the 4 by 4, the Cosine of the other Sine, 3, and you get the square of 4. Multiply the 3 by 3, the Cosine of the other Sine, 4, and you get the square of 3. Here you have to take their difference, so take 9, the square of 3, from 16, the square of 4, leaving 7. By not dividing by the hypotenuse, this is the length you get from the Sines of 3 and 4 for the east–west Sine in the second quadrant of the circle with the radius we drew before. So what Bhāskara and Mādhava say concerns the same thing, since the results are equal.}{तत्र चतुस्संख्ययोर्योगे कार्ये चतुस्संख्यामेकामितरकोट्या त्रिसङ्ख्ययैव हत्वा स्थापयेत्\Dn{} अन्यामपि चतुस्संख्यां प्रथमायाश्चतुस्संख्यायाः कोट्या त्रिसंख्ययैव हत्वा स्थापयेत्\Dn{} ते उभे अपि द्वादशसंख्ये\Dn{} तयोर्योगश्चतुर्विंशतिसंख्यः पञ्चसंख्येन व्यासार्धेन हर्तव्यः\Dn{} तदकरणे व्यासार्धस्य पञ्चविंशत्यंशमापकेन मिता स्यात् सा चतुर्विंशतिसंख्या इति योगजातेयम्\Dn{} \PrSa{G073}{71}त्रिकचतुष्कसंख्ययोः पुनर्वियोगः कार्यः\Dn{} तत्र चतुस्संख्या त्रिसंख्याया, इतरस्याः कोट्या चतुस्संख्ययैव हता सती चतुर्वर्गः स्यात्\Dn{} त्रिसङ्ख्यामपीतरस्याश्चतुस्सङ्ख्यायाः कोट्या त्रिसङ्ख्ययैव हत्वा त्रिवर्गत्वमापाद्य तयोर्विश्लेष इह कार्य इति चतुर्वर्गात् षोडशकात् त्रिवर्गे नवके विशोधिते शिष्टं सप्तसङ्ख्यम्\Dn{} तत्तुल्या त्रिचतुस्सङ्ख्ययोर्जीवयोः कर्णहरणाकरणात् पूर्वव्यासार्धगता द्वितीयपदस्था पूर्वापरायता ज्या स्यादिति भास्करमाधवोक्तयोः फलसाम्यादेकविषयत्वम्\Dn{}}
\Row{In Bhāskara’s procedure, you join two figures of the same shape, each with its base, upright, and hypotenuse, to get the Sine of twice the original arc. It is again with figures of one and the same shape that you get the Sine of the difference between the arcs of the base and upright. There is a third operation here as well. It finds the radius itself. Why find the radius too? Because, when you leave out the division, the Sines of the sum and the difference of the arcs belong to a circle whose radius is the square of the original radius. That radius is different from the original one, so you have to take some trouble to establish it. How then does the sum of the squares of the base and upright Sines come to belong to a circle whose radius is the square of the original radius? Here the Sine of the sum of the arcs of the upright and base is precisely the radius. For the arcs of the base and upright fill out a quadrant.}{तत्र भास्करोक्तं कर्म तुल्याकारयोर्भुजाकोटिकर्णक्षेत्रयोः संयोजनेन स्वधनुर्द्विगुणचापजत्वम् एकाकारक्षेत्रयोरेव भुजाकोट्योश्चापवियोगजत्वमापाद्यते\Dn{} अत्र पुनस्तृतीयमपि कर्मान्तरं विद्यते\Dn{} तेन व्यासार्धमेवानीयते\Dn{} किमर्थं पुनर्व्यासार्धमानीयते\Dn{} चापयोगजवियोगजज्ययोरकृतहरणयोः पूर्वव्यासार्धवर्गतुल्यव्यासार्धजत्वात् तद्व्यासार्धस्य पूर्वव्यासार्धतो भेदात् तत्सिद्ध्यर्थं यत्नः कार्य इति\Dn{} कथं पुनर्भुजाकोटिज्यावर्गयोगस्य पूर्वव्यासार्धवर्गजत्वं स्यात्\Dn{} अत्र कोटिजीवाया भुजाजीवायाश्च चापयोर्योगस्य जीवैव व्यासार्धम्\Dn{} दोःकोटिचापाभ्यां पदपरिपूर्तेः\Dn{}}
\HeadD{What the other Sine means}
\Row{Now when you make the base and upright Sines fit for addition, in each case the Sine complementary to its partner is equal to the Sine itself. But what does \emph{nijetara} mean? The word \emph{nija} means “one’s own.” Something that is both its own, \emph{nijā}, and the other, \emph{itarā}, is its “own other,” \emph{nijetarā}. Every Sine, without exception, must have just one other Sine. That is the Sine of the arc left over in the quadrant when you take away its own arc. That is the “other” of every Sine. So each of the two Sines to be added must have an other Sine too. For a given Sine, one of these is its own other, \emph{nijetarā}, and the second is its partner’s other, \emph{paretarā}.}{तत्र दोःकोटिज्ययोर्योगयोग्यतापादने परस्परनिजेतरमौर्विका स्वस्वसमैव\Dn{} कः पुनर्निजेतरशब्दस्यार्थः\Dn{} निजशब्द आत्मीयवाची\Dn{} निजा च सेतरा च निजेतरा\Dn{} सर्वासामपि जीवानां प्रत्येकमेकैकयेतरजीवया भाव्यम्\Dn{} सा च स्वचापावशिष्टपदचापज्या\Dn{} सा सर्वासामितरा\Dn{} तस्माद् योगयोग्ययोर्द्वयोरपीतरजीवया भाव्यम्\Dn{} तत्रैका निजेतरा अन्या परेतरा\Dn{}}
\Row{You do not multiply a Sine by its own other. By what, then? By the own other that belongs to its partner, \emph{paranijetarā}. The word \emph{para}, “partner,” means the other of the two Sines to be added. So you use the other Sine that each of the pair supplies to the other, each partner’s own other. That is, multiply your Sine not by its partner alone but by the other that belongs to that partner; then multiply the partner by what is both your Sine’s own and its other.}{तत्र स्वनिजेतरया न स्वा हन्यते\Dn{} कया पुनः\Dn{} परनिजेतरया\Dn{} परशब्देन योगयोग्ययोरितरा चोच्यते\Dn{} एवं जीवयोर्द्वयोर्योगयोग्ययोर्या परस्परमितरा तया परस्परनिजेतरया\Dn{} न केवलं परया तस्या, निजाया येतरा तया, स्वामभ्यस्य स्वनिजा च या या च पुनरितरा तया चान्यामभ्यस्येत्यर्थः\Dn{}}
\Row{\Mk{mG12.760}{154}{154}{0}{0}Or else take \emph{nija}, “one’s own,” to mean the other of the two Sines to be added. For they are related through taking part in one operation, and so each is the other’s own. Now as for that partner’s other, we have already said that it has to have some other Sine. And this Sine is not it. Which one is it, then? It is the Sine of the rest of the partner’s quadrant. That is its counterpart. And the counterpart of this Sine, too, is just the Sine of the rest of its quadrant, not its partner in the addition.}{यद्वा निजशब्देन योगयोग्ययोरितरोच्यते\Dn{} तयोर्ह्येकक्रियाकारकत्वेन सम्बन्धो विद्यत इति परस्परं स्वीयत्वम्\Dn{} तस्याः पुनर्या इतरा तस्याश्च कयाचिदितरया भाव्यमिति पूर्वमेवोक्तम्\Dn{} सा च नेयम्\Dn{} का पुनः\Dn{} तत्पदशिष्टज्या हि सा\Dn{} सा हि तस्याः प्रतियोगिनी\Dn{} अस्याश्च पदशिष्टज्यैव प्रतियोगिनी, नेतरा योगयोग्या\Dn{}}
\Row{\PrEn{G074}{72}The two Sines to be added are simply partners because they take part in the same operation; they are not each other’s counterparts. So each of the pair is only the other’s own. It is their counterparts, in turn, that are their others. The other of what is its own is its \emph{nijetarā}. The other of the other one is its \emph{anyetarā}. That is how we get \emph{parasparanijetaramaurvikābhyām}, “by the Sines complementary to their respective partners.”}{\PrSa{G074}{72}योगयोग्ययोस्सख्यमेवैकक्रियाकारकत्वात्, न पुनर्मिथः प्रतियोगित्वम्\Dn{} अतस्तयोर्निजत्वमेवेतरेतरम्\Dn{} तयोः प्रतियोगिन्यौ पुनरितरे\Dn{} निजाया इतरा निजेतरा\Dn{} अन्यस्या इतरा अन्येतरा\Dn{} एवं परस्परनिजेतरमौर्विकाभ्याम्\Dn{}}
\Row{Here is the idea. If you speak of both Sines to be added as bases, it is right to say “multiply each by the other’s upright.” If they are both spoken of as uprights, it is just as right to say “by each other’s base.” But if you speak of one as an upright and the other as a base, neither “by each other’s upright” nor “by each other’s base” will do. Then you have to say separately “multiply the upright by the other one’s upright, and the base by the other one’s base.” For the two are not alike as uprights or as bases. So to cover all three cases the wording is general: “by the Sines complementary to their respective partners.”}{अयमभिप्रायः~— ययोर्योगः कार्यः ते उभे अपि यदि भुजात्वेन विवक्ष्येते तदैव परस्परकोट्याभ्यस्येति वक्तुं युक्तम्\Dn{} यदा पुनरुभयोः कोटित्वमेव तदा परस्परभुजाभ्यामपिच इति वक्तुं युक्तम्\Dn{} यदा पुनरेका कोटित्वेन विवक्ष्यते इतरा पुनर्भुजात्वेन तदा पुनः परस्परकोटिभ्यां परस्परभुजाभ्यामित्युभयमपि वक्तुं न युक्तम्\Dn{} तदा कोटिं परकोट्या हत्वा भुजां परभुजया चेति विविच्य वक्तव्यम्\Dn{} द्वयोः कोटित्वेन वा भुजात्वेन वा साम्याभावात्\Dn{} एवं त्रिष्वपि प्रकारेषु व्याप्त्यर्थं साधारण्येनोच्यते परस्परनिजेतरमौर्विकाभ्यामिति\Dn{}}
\HeadD{Why the squares give a radius}
\Row{Now it is the base and upright themselves that are to be added here, so multiply the base by the complement of the upright. Here the complement of the upright is equal to the base itself. For the two stand to each other as base and upright. Without that relation, the multiplier and multiplicand would be different. With that relation of base and upright, the multiplier and multiplicand are equal. So one product is simply the product of the two bases. And as for the upright of the pair, multiply it by the complement of the other, the base, namely by that base’s upright, equal to the upright itself. So that product equals the square of the upright. The sum of the two is nothing but the square of the hypotenuse. This square of the hypotenuse is exactly the sum you get by multiplying the Sines by the complements of their respective partners and adding before you divide.}{एवमत्र भुजाकोट्योरेव योगयोग्यत्वात् तत्र या भुजा सा कोटीतरया हन्तव्या\Dn{} अत्र च कोटीतरा स्वतुल्या\Dn{} उभयोः परस्परं भुजाकोटित्वात्\Dn{} तदभावे हि गुणगुण्ययोर्भेदः\Dn{} भुजाकोटित्वसम्बन्धे सत्येवं साम्यमेव गुणगुण्ययोः स्यात्\Dn{} तदा भुजयोः संवर्ग एवैकः\Dn{} तयोः कोटिश्चेतरस्या भुजाया इतरया तस्याः कोट्या स्वतुल्ययैव हन्तव्या\Dn{} तस्मात् स कोटिवर्गतुल्यः\Dn{} तयोर्योगः कर्णवर्ग एव\Dn{} जीवे परस्परनिजेतरमौर्विकाभ्यामभ्यस्य हरणात् पूर्वमेव कृतो यो योगः स एवायं कर्णवर्गः\Dn{}}
\Row{\Mk{mG12.789}{155}{155}{40}{40}That sum, in turn, is to be divided by the radius. For the two products are fit for addition only when they have been divided. But why put off the addition? So we have added them beforehand. When you divide the sum by the hypotenuse, it is just the radius of the original circle. Before division, it is still a radius, but the radius of some other circle. That circle is this one taken as many times as the divisor says. So it is that many times as large as this one. Thus its radius is precisely the square of this circle’s radius.}{स पुनर्विस्तृतिगुणेन विभाज्यः\Dn{} विभज्यमानयोरेव योगयोग्यत्वात्\Dn{} किं योगस्य विलम्बनेनेति प्रागेव योगः कृतः\Dn{} स पुनर्यदा कर्णेन हृतस्तदा स्ववृत्तव्यासार्धमेव\Dn{} हरणात् प्राक् कस्यचिद् वृत्तस्य व्यासार्धमेव\Dn{} तच्च वृत्तमेतस्माद् वृत्ताद्धारकसंख्यया आवृत्तम्\Dn{} अतोऽस्मात् तावद्गुणत्वं तस्य\Dn{} अतोऽस्य व्यासार्धस्य वर्ग एव तस्य व्यासार्धम्\Dn{}}
\Row{\PrEn{G075}{73}Or else perform the division too, on the grounds that we are to find the radius to which this base and upright belong. Then, if you multiply by the same radius you divided by, you get the radius of a circle enlarged from the original by that factor. Why find that radius? Here is the answer. If the two Sines you are adding are equal, multiplying each by the complement of its partner gives the product of the chosen base and upright in either case. Twice that product is their sum. Dividing it by the radius might leave something over, so we have not divided. For the Sine then passes from its own circle to a circle enlarged by its own radius. So that is how the two that are fit for addition are added.}{यद्वा, हरणमपि क्रियते यद्व्यासार्धगते इमे भुजाकोट्यौ तद्व्यासार्धमानेयमिति\Dn{} स पुनर्येन व्यासार्धेन हृतस्तेनैव यदि गुण्येत तर्हि पूर्वव्यासार्धात् तद्गुणवृत्तव्यासार्धं स्यात्\Dn{} किमर्थं तदानीयते\Dn{} उच्यते\Dn{} यदा तुल्ययोरेव द्वयोर्जीवयोर्योगः क्रियते तदा निजेतरमौर्विकाभ्यां गुणिते प्रत्येकमिष्टयोर्भुजाकोट्योराहतिः स्यात्\Dn{} सा द्विघ्नी तद्योगश्च स्यात्\Dn{} तस्य विस्तृतिगुणेन हरणे सावयवत्वं स्यादिति हरणं न कृतम्\Dn{} यतः सा ज्या स्ववृत्तात् स्वव्यासार्धगुणे वृत्ते परिणता स्यात्\Dn{} \PrSa{G075}{73}एवं योगार्हयोर्योगः कृतः\Dn{}}
\Row{\Mk{mG12.806}{156}{156}{0}{0}In that same circle you now have to subtract the base and upright, for once you have found the Sine of twice the arc of the base, you have to find its Cosine too. When the base and upright are to be added, the difference you get after multiplying each by its partner’s complementary Sine equals the difference of the squares of the base and upright. That difference of squares is also to be divided by the radius. For fear that dividing might leave something over, you do not divide, and so you make this Sine belong to the large circle. Then to find the radius that belongs to the two Sines, do not divide the sum of the squares either.}{तत्रैव भुजाकोट्योर्वियोगः कार्यः, भुजाचापद्विगुणज्याया आनीतत्वात् तत्कोटिरप्यानेयेति\Dn{} भुजाकोट्योर्योगे कार्ये च तयोः परस्परनिजेतरमौर्विकाभ्यस्तयोर्भुजाकोटिवर्गान्तरतुल्यत्वात् तद्वर्गान्तरमपि व्यासार्धेन हार्यम्\Dn{} हरणात् सावयवत्वापत्तेर्भीतः सन् हरणमकुर्वन्नेवं महावृत्तसम्भवत्वमापादयति\Dn{} ततस्तयोः सम्बन्धिव्यासार्धसिद्ध्यर्थं तत्कृतियोगमपि न हरेत्\Dn{}}
\Row{So as the two Sines pass from each circle to the next, enlarged by the radius of the one before it, they move like a succession of waves. They turn back before reaching the two regions of the circumference in the other semicircle. They go inward from the two ends of that diameter and come close together, even reaching the other diameter. Then, in the other half too, they come near the ends of their respective diameters and draw away from one another. They turn back even after coming near the ends of the other diameter, and sometimes, either by chance or by the skill of the person doing the work, they come to a spot extremely close to the end of a diameter. Then the arc is very small indeed, so the arc you find by adding the square of its arrow, increased by a third, to the square of its Sine will be very exact. Then find how many times this arc fits even into the whole circle, multiply it by that number, find the remaining arc in the same way, and add it. That gives you the full quarter of the circumference or the whole circumference.}{अतः पूर्वपूर्ववृत्तात् पूर्वपूर्वव्यासार्धगुणे वृत्ते परिणम्यमाने ते उभे ज्ये वीचीमालावत् चक्रार्धान्तरपरिधिप्रदेशावप्राप्यैव निवर्तमाने तद्व्यासोभयाग्रात् प्रभृत्यन्तः प्रविशन्त्यावितरव्यासमासाद्यापि सन्निकृष्टे पुनरितरार्धेऽपि स्वस्वव्यासाग्रासन्नप्रदेशं प्राप्यान्योन्यं विप्रकृष्यमाणे इतरव्यासाग्रासन्नप्रदेशं प्राप्यापि निवर्तमाने कदाचिद् यदृच्छया वा कर्तृकौशलाद् वा व्यासाग्रात्यासन्नप्रदेशं प्राप्नुतः\Dn{} तदा तच्चापमल्पमेवेति तज्ज्यार्धवर्गे तच्छरवर्गं सत्र्यंशं क्षिप्त्वानीयमानं धनुः सुसूक्ष्मं स्यात्\Dn{} पुनः कृत्स्नेऽपि वृत्ते तदावृत्तिं ज्ञात्वा एतद्धनुस्तावद्गुणं कृत्वा तच्छिष्टचापमप्येवं नीत्वा संयोज्य तत्परिधिपादः कृत्स्नः परिधिर्वा ज्ञेयः\Dn{}}
\HeadD{Two ways to get smaller arcs}
\Row{\Mk{mG12.813}{157}{157}{0}{0}But what is this skill on the part of the person doing the work? Let me show that too with an example. In the circle of radius 25 we produced two Sines of 7 and 24. Follow that method, “twice the product of the chosen quantities” and the rest, and transfer them to a circle whose next radius is obtained by squaring. Keep going until the Sine is as small as you want. That is one way. We have to look for another way here too. There is the radius Sine of 25 and there is the upright of 24. Look for a similar method that uses those two as the chosen pair.}{तत्र पुनः किं कर्तृकौशलमिति तदप्युदाहरणेन प्रदर्श्यते\Dn{} अत्र तत्वव्यासार्धे ये सप्तचतुर्विंशतिसङ्ख्ये ज्ये उत्पादिते तन्मार्गेणेष्टयोराहतिर्द्विघ्नीत्यादिनैव वर्गगुणोत्तरव्यासार्धवृत्ते परिणमनं कार्यम्\Dn{} यावदल्पत्वेन परितोष इत्येको मार्गः\Dn{} मार्गान्तरं चात्र मृग्यम्\Dn{} अत्र या पञ्चविंशतिसङ्ख्या व्यासार्धज्या या च पुनश्चतुर्विंशतिसङ्ख्या कोटिः, तद्वदिष्टयोगद्वारोऽपि मार्गो मृग्यः\Dn{}}
\Row{\PrEn{G076}{74}\Mk{mG12.818}{158}{160}{0}{0}Now in the first method, the product of the chosen quantities 7 and 24 is 168. Double it and you get 336. The difference of their squares is 527. The square of 24 is 24 less than 600. The square of 7 is 49. Their sum is 25 more than 600. In the circle of that radius, the Sines of 336 and 527 stand as base and upright. In that circle of radius 625, take those two as the chosen quantities and make the transfer again. Keep transferring to a circle whose radius is the square of the last, until one Sine is as close to the radius and the other as small as you need. That is the first way.}{तत्र तावत् प्रथमे मार्गे सप्तकचतुर्विंशत्योरिष्टयोर्घातोऽष्टनृपसङ्ख्यः\Dn{} स द्विगुणः षड्देवसङ्ख्यः\Dn{} तयोर्वर्गान्तरं भेषुसङ्ख्यम्\Dn{} चतुर्विंशतिवर्गश्चतुर्विंशत्यूना षट्छती\Dn{} सप्तवर्ग एकोनपञ्चाशत्\Dn{} तद्योगश्च पञ्चविंशत्युत्तरा षट्छती\Dn{} तद्व्यासार्धे वृत्ते षड्देवसङ्ख्या भेषुसङ्ख्या च भुजाकोटिरूपेणावस्थिते ज्ये\Dn{} पुनरपि ताभ्यामिष्टाभ्यां पञ्चविंशत्युत्तरषट्छतीव्यासार्धवृत्ते परिणामः कार्यः\Dn{} \PrSa{G076}{74}एवमुत्तरोत्तरं वर्गगुणे व्यासार्धे परिणम्यमानयोरेकस्या यदा व्यासार्धासन्नत्वम् इतरस्या अत्यल्पीयस्त्वं च यावदपेक्षं स्यातां तावदेवं कुर्यादित्यादिरेको मार्गः\Dn{}}
\Row{The other way starts from the radius of 25 and its upright of 24 as the two chosen quantities. Their product is 600. Doubled, that is 1,200. The difference of their squares is 49, since their difference is 1 and so their sum is itself the difference of their squares. That is the base. The sum of their squares is 1 more than 1,200. For the square of 25 is 25 more than 600. The other square is 24 less than that same 600. All you need to make up the shortfall is 1 less than 25, so you get twice 600 plus 1. Thus the upright is close to the radius: there is only 1 between them.}{अन्यस्तु पञ्चविंशतिव्यासार्धतत्कोटिचतुर्विंशतिसङ्ख्ये इष्टे आश्रित्य प्रवर्तमानः\Dn{} तत्रेष्टयोराहतिः षट्छती\Dn{} सा द्विघ्नी पुनर्द्वादशशतसङ्ख्या\Dn{} तद्वर्गान्तरमेकोनपञ्चाशद्, यतस्तदन्तरस्यैकत्वात् तद्योग एव वर्गान्तरम्\Dn{} सा भुजा\Dn{} तद्वर्गयोग एकाधिकं शतद्वादशकम्\Dn{} यतः पञ्चविंशतिवर्गः पञ्चविंशत्युत्तरा षट्छती\Dn{} इतरश्चतुर्विंशत्यूना सैव षट्छती\Dn{} तन्निम्नपूरणायैकोना पञ्चविंशतिरेवालमिति षट्छतीद्वयमेकाधिकं स्याद् इति तत्र कोट्या व्यासार्धासन्नत्वं स्याद्, यत एकमेवान्तरम्\Dn{}}
\Row{\Mk{mG12.836}{161}{163}{0}{0}From there you again have two ways to go: take the base and upright as the chosen pair, or take the hypotenuse and upright. In the second of these ways, to multiply the upright by the hypotenuse, multiply 1,200 by that same number increased by 1. Split it by place: multiply 1,200 by 1,200 and also by the other piece, 1. Multiplied by 1, the 1,200 is still 1,200. When you multiply 1,200 by 1,200, you get 144 in the ten-thousands place. For what you have in that place is the square of 12. So the product is 1,441,200. Doubled, it is 2,882,400. That is the upright. The difference of the squares, being equal to the sum of the two quantities, is 2,401.}{ततोऽपि द्वौ मार्गौ विद्येते भुजाकोटीष्टद्वारश्च कर्णकोटीष्टद्वारश्च\Dn{} तत्रापि द्वितीये कोट्याः कर्णगुणने शतद्वादशकमेकाधिकेन तेनैव गुणनीयम्\Dn{} तत्र स्थानविभागे शतद्वादशकं शतद्वादशकेन गुणनीयम् एकेन चेतरखण्डेन\Dn{} तत्रैकेन गुणितं शतद्वादशकं शतद्वादशकमेव\Dn{} शतद्वादशकं शतद्वादशकेन गुणितमयुतस्थाने चतुश्चत्वारिंशदधिकं शतम्\Dn{} द्वादशकवर्गतुल्यत्वात् तत्र\Dn{} ततः खद्वयद्वादशकाब्धिमनुसङ्ख्यो घातः\Dn{} स द्विगुणः खद्वयजिनाहिमनुयुक्सङ्ख्यः\Dn{} सा कोटिः\Dn{} तयोर्योगतुल्यं वर्गान्तरं भूव्योमजिनसङ्ख्यम्\Dn{}}
\Row{\Mk{mG12.846}{164}{166}{0}{0}Now in the sum of the squares, the square of the upright is 144 times 10,000. Twice that plus 1 is the sum of the squares. For the rule says, “Add the square of the difference of the two quantities to twice their product. That is how you get the sum of their squares.” The hypotenuse is 2,882,401. Here again the difference between the hypotenuse and upright is only 1. In the same way, at each further step that takes the hypotenuse and upright in succession, the upright and hypotenuse differ by 1. That makes this the better way.}{कृतियोगे पुनः कोटिकृतिरब्धिमनुगुणितमयुतम्\Dn{} तद् द्विघ्नं सैकं वर्गयोगः\Dn{} ‘राश्योरन्तरवर्गेण द्विघ्ने घाते युते तयोः वर्गयोगो भवेदेवमि’त्युक्तत्वात्\Dn{} रूपाकाशजिनाष्टाष्टयमसङ्ख्यः स कर्णः\Dn{} तत्राप्येकमेव कर्णकोट्यन्तरम्\Dn{} एवमुत्तरोत्तरमपि कर्णकोटिपरम्परामार्गे एकान्तरावेव कोटिकर्णाविति तन्मार्गः साधीयान्\Dn{}}
\HeadD{Keeping the gap at one}
\Row{\Mk{mG12.852}{0}{0}{41}{41}How then do we know that all those pairs differ by 1? Here is the answer. Take this pair of upright and hypotenuse that differ by 1. Twice the product of that very upright and hypotenuse is the upright in the next circle. And the sum of their squares is the hypotenuse. Now the sum of the squares is just twice the product with the square of the difference added. And that is the hypotenuse. So the hypotenuse exceeds the upright, which is twice the product, by the square of 1, which is 1. Since these two, too, differ by 1, the two in the circle beyond them also differ by 1. And for that very reason the same holds beyond that. So every pair of hypotenuse and upright has a difference of just 1. That establishes that in this method every hypotenuse and upright pair differs by 1.}{कथं पुनस्तत्र सर्वेषामेकान्तरत्वं निर्णीतम्\Dn{} उच्यते\Dn{} यदेतदेकान्तरितं कोटिकर्णद्वयम् एतयोः कोटिकर्णयोरेव घातो द्विघ्नस्तदूर्ध्वगा कोटिः\Dn{} तद्वर्गयोगश्च कर्णः\Dn{} वर्गयोगश्चान्तरवर्गयुतो द्विघ्न एव घातः\Dn{} स च कर्णः\Dn{} तस्माद् द्विघ्नघाततुल्यायाः कोट्या रूपवर्गेणैकेनाधिक एव कर्णः\Dn{} तयोरप्येकान्तरितत्वात् तदूर्ध्वगावप्येकान्तरितौ\Dn{} तत एव ततश्चोर्ध्वमपि\Dn{} इत्येकान्तरमेव कर्णकोटियुगं सर्वत्रापि\Dn{} इत्यस्मिन् मार्गे एकान्तरि तत्वं कर्णकोटियुगलानां सर्वेषामिति निर्णीतम्\Dn{}}
\Row{\PrEn{G077}{75}\Mk{mG12.863}{167}{167}{0}{0}If that still does not satisfy you, jump ahead some distance and take up this same method there. How do you jump ahead? Like this. Set one chosen quantity in any square place as high up as you need, and for the other put a 1 in another place as well. For instance, take 1,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000 as one chosen quantity. The other is that very number plus 1. In the product of the chosen quantities there is a 1 in the first place of the third block of 18 places, the 37th place from the beginning, and another in the first place of the second block of 18, in the 19th place. Double that and the upright has a 2 in both places.}{अनेन मार्गेणापरितुष्यतामुत्प्लुत्य कियन्तं चित् प्रदेशं गत्वा एष एव मार्ग आश्रयणीयः\Dn{} कथमुत्प्लवनम्\Dn{} एवं ह्यत्रोत्प्लवनम्\Dn{} वर्गस्थानेषु यावदपेक्षमूर्ध्वं यत्र क्वाप्येकमिष्टं कल्पयित्वा इतरदन्यस्थानेऽप्येकं कल्पयेत्\Dn{} \PrSa{G077}{75}तद्यथा—परार्धदशकमेकमिष्टम्\Dn{} अन्यद् रूपाधिकमेतदेव\Dn{} तत्रेष्टयोराहतिस्तृतीये स्थानाष्टादशके द्वितीये स्थानाष्टादशकेऽप्याद्यस्थाने आदितः सप्तत्रिंशे एका सङ्ख्या एकोनविंशे स्थानेऽपि\Dn{} सा द्विघ्नी तत्रोभयत्र द्विसङ्ख्या कोटिः\Dn{}}
\Row{The difference between the squares of those chosen quantities is 2,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}001. So there is a 2 in the 19th place and a 1 in the first. The sum of the squares is 1 more than twice the product. So it has a 1 in the first place and a 2 in each of the 19th and 37th places. Thus in the three initial places of the three blocks of 18, the digits are 1, 2, and 2, in that order. That very number is the radius. Here again do the same operation, “twice the product of the chosen quantities” and the rest. And here again take the upright and hypotenuse as the two chosen quantities and repeat the operation. All of this is hinted at in the rule for the Sines itself, and is brought out by showing the rule of three for the differences between the Sine differences.}{तयोरिष्टयोः पुनर्वर्गान्तरं सैका परार्धविंशतिः\Dn{} तस्मादेकोनविंशे स्थाने द्वयमाद्यस्थाने चैकम्\Dn{} तद्वर्गयोगश्च द्विघ्नघातादेकाधिकः\Dn{} ततस्तस्याङ्का आद्यस्थान एकसङ्ख्यः एकोनविंशे सप्तत्रिंशे च द्विसङ्ख्यः\Dn{} तस्मादष्टादशकत्रिकाद्यस्थानत्रिके क्रमादेकद्विसङ्ख्याः\Dn{} तदेव व्यासार्धम्\Dn{} तत्रापीष्टयोराहतिर्द्विघ्नीत्याद्येव कर्म कार्यम्\Dn{} तत्रापि कोटिकर्णावेवेष्टराशी कल्पयित्वा एतत्कर्मावर्तनीयम्\Dn{} एतत्सर्वं ज्यार्धसूत्रेणैव सूचितं खण्डज्यान्तरविषयत्रैराशिकप्रदर्शनेन विवृतं च\Dn{}}
\HeadD{What the rule for the Sines explains}
\Row{But surely this rule does not suffice on its own for finding the Sines? It depends on the one that tells us how to lay out the Sines by subdivision, for the first and second Sines used here are found by that principle. You might say that it merely takes those two as given when it says “The second Sine, cut down, falls short of the first, the Sine that is as long as its arc, by a certain number,” and shows only how to find the rest. No. The first and second Sines can be found by this very principle too. The same principle, with the help of the verse that lists the Sines, gives them. But look, that verse itself lists all the Sines. Why bring in this rule again to find them? If that is what you are asking, this rule is not here merely to establish their numerical values. What is it for, then? Just to show the reasoning behind them. Once you know the reasons, the parts are easy to grasp. Carry that principle over, and the whole calculation of the planets comes to light. Since this rule is meant to give the reasoning for the verse that lists the Sines, there is nothing wrong with its depending on it.}{नन्वेतत्सूत्रं न निरपेक्षं ज्यानयने ज्याछेदविधानसूत्रसापेक्षत्वाद्, यतस्तन्न्यायानीते प्रथमाद्वितीयज्ये इह साधनतयोक्ते\Dn{} ‘प्रथमाच्चापज्यार्धाद् यैरूनं खण्डितं द्वितीयार्धमि’ति ते एवानूद्य शेषानयन एवेहोपायप्रदर्शनादिति चेन्न\Dn{} प्रथमाद्वितीययोरानयनमप्यनेनैव न्यायेन सिध्यति\Dn{} अनेनैव ज्यार्धोपदेशसहकृतेन सिध्यति\Dn{} हन्त ज्यार्धोपदेशेनैव सर्वा जीवाः पठिताः\Dn{} किमर्थं पुनस्तेषामानयनायेदं सूत्रमारभ्यत इति चेत्, तेषां सङ्ख्यामात्रसिद्ध्यर्थमेव नैतत्सूत्रमारभ्यते\Dn{} किमर्थं तर्हि\Dn{} तद्युक्तिप्रदर्शनायैव हि केवलम्\Dn{} ज्ञातयुक्तीनां पुनरवयवाः सुग्रहाः\Dn{} तन्न्यायातिदेशेन कृत्स्नमपि ग्रहगणितं स्फुरेदिति ज्यार्धसूत्रयुक्तिपरत्वादस्य तदपेक्षत्वं न दोषः\Dn{}}
\Row{And the point is precisely the reasoning. Otherwise there would be no point in reciting what has already been recited. The Sines are already listed in the \emph{Sūryasiddhānta} and other works. You could find the Sine differences just from those Sines. Besides, those very works tell you how to find them:}{तच्च युक्तिपरमेव\Dn{} अन्यथा पठितस्य पुनःपाठादानर्थक्यमेव\Dn{} पठितानि हि ज्यार्धानि सूर्यसिद्धान्तादिषु\Dn{} तैरेव खण्डज्या अपि सिध्येयुः\Dn{} अपिच तदानयनं च तेष्वेवोक्तं—}
\VerseQ{An eighth of the minutes in one sign is called the first Sine. Divide it by itself, take away the quotient, and add what is left to the first Sine: that gives the second.}{“राशिलिप्ताष्टमो भागः प्रथमज्यार्धमुच्यते\Dn{}\\ तत्तद्विभक्तलब्धोनमिश्रितं तद्वितीयकम्\DDn{}}
\VerseQ{\Mk{mG12.896}{0}{0}{42}{42}In the same way, divide the tabular Sines in order by the first Sine. Subtract the quotients from the Sine differences and keep adding the diminished differences. That gives these 24 tabular Sines in order. \Src{\emph{Sūryasiddhānta} 2.15–16}}{आद्येनैवं क्रमात् पिण्डान् भङ्क्त्वा लब्धोनितैर्युतैः\Dn{}\\ खण्डकैः स्युश्चतुर्विंशज्यार्धपिण्डाः क्रमादमी\DDn{}”}
\Row{\PrEn{G078}{76}\Mk{mG12.897}{168}{168}{0}{0}The rule of three is hidden there, and this verse brings it out. How then do you get the first and second Sines from this same verse? That too is hinted at by the word “arc”: in \emph{cāpajyārdha}, “the Sine that is as long as its arc,” it is the arc itself that is the Sine. That also shows what the \emph{Sūryasiddhānta} has in mind. When Maya says, “An eighth of the minutes in a sign is called the first Sine,” he means that the arc and its Sine are nearly equal at \Fr{1}{96} of the circle of the stars. So take just an eighth of the minutes in a sign as the first Sine. That is his point, and here the word “arc” hints at it.}{इति\Dn{} तत्र त्रैराशिकं निगूढमिति तदाविष्करणमनेन क्रियते\Dn{} कथं तर्ह्यनेनैवाद्यद्वितीयज्ये सिध्यतः\Dn{} तदपि चापशब्देन सूचितं, चापमेव ज्यार्धं चापज्यार्धमिति\Dn{} \PrSa{G078}{76}तेनापि सूर्यसिद्धान्ताभिप्रायः प्रदर्शितः\Dn{} ‘राशिलिप्ताष्टमो भागः प्रथमज्यार्धमुच्यते’ इति वदतो मयस्य ज्योतिश्चक्रस्य षण्णवत्यंशे प्रायेण चापज्ययोः साम्यं स्यात्\Dn{} तेन राशिलिप्ताष्टमो भाग एव प्रथमज्यार्धतया ग्राह्य इत्यभिप्राय इत्येतच्चात्र चापशब्देन सूच्यते\Dn{}}
\Row{But for us “the Sine that is as long as its arc” does not mean just that particular arc. Even that arc differs from its Sine by 9 seconds. If you think that is still rough, take a smaller arc for the first Sine. The point is only to bring out the rule of three hidden there so that it can be carried over to that case too. That is precisely why no number is specified. There, of course, a number is given by saying “an eighth of the minutes in a sign.” That already establishes that the piece of arc is \Fr{1}{96} of the circumference, since the circle consists of 12 signs. We do not want to prescribe a fixed part of the arc, so that you are free to make it as small as you please. However small you make it, for practical purposes you have to take some portion of arc to be equal to its Sine, though it is not really equal. The wording, which specifies no particular arc, also hints that this is precisely what the author of the \emph{Sūryasiddhānta} meant.}{अस्माकं पुनस्तदेव चापज्यार्धमित्यत्र न तात्पर्यम्\Dn{} तस्यापि विलिप्तानवकान्तरितत्वेन स्थौल्यं मन्यमानानां ततोऽप्यल्पस्य चापस्य प्रथमज्यार्धतया ग्रहणमस्त्विति तत्रापि त्रैराशिकप्रसरणाय तन्निगूढत्रैराशिकाविष्करण एव तात्पर्यम्\Dn{} अत एव सङ्ख्याविशिष्टतया नोक्तम्\Dn{} तत्र हि राशिलिप्ताष्टमांशत्वेनैव सङ्ख्या प्रदर्शिता\Dn{} तेनैव चापभागस्य परिधिषण्णवत्यंशत्वमपि सिद्धं, द्वादशराश्यात्मकत्वाच्चक्रस्य\Dn{} अस्माभिः पुनश्चापभागनियमो नेष्यते यावत्परितोषमल्पीकरणानुग्रहाय\Dn{} अल्पीकृत्यापि कतिथस्य चिदंशस्य चापस्य ज्यासाम्यमतात्त्विकमप्येष्टव्यं व्यवहारार्थमित्येव सूर्यसिद्धान्तकारस्याभिप्राय इत्यविशेषेणोक्त्यापि सूचितम्\Dn{}}
\Row{So whatever someone chooses as the first Sine, they take that Sine to be equal to its arc. Here we show the principle for finding the others from just that one, without needing the second Sine. Once the reasoning behind the rule of three is established, that same rule serves to find the second Sine too. And in explaining this rule of three for finding Sine differences, we have shown why it works, since it is that very same rule that applies here too.}{तस्माद् यस्य यत् प्रथमज्यार्धतयेष्टं तत् तस्य चापतुल्यमेवाभिमतम्\Dn{} तेनैकेनैवेतरेषामानयनन्यायोऽत्र प्रदर्श्यते, न पुनर्द्वितीयज्यापेक्षास्ति\Dn{} तत्रैराशिकयुक्तौ सिद्धायां तदानयनमपि तयैव सिध्यति\Dn{} तत्सिद्धिश्चैवं खण्डज्यानयने त्रैराशिकमेतद् व्याचक्षाणैरस्माभिः प्रदर्शिता, तस्यैवात्रापि योज्यत्वात्\Dn{}}
\HeadD{From the arc to its chord}
\Row{\Mk{mG12.915}{0}{0}{43}{43}If you grant that the first arc is itself also its Sine, you must grant that the full chord too is equal to that arc, since the full chord is not as rough as the Sine. For the Sine of half that arc, doubled, is its full chord. The difference between half the arc and its Sine is only \Fr{1}{8} of the difference between the whole arc and its Sine. When you double the former difference, it is still only \Fr{1}{4} of the latter. So now that you have that full chord too, find the upright rising from the midpoint of the second arc, and the one rising from the midpoint of the first.}{प्रथमचापस्य तावत् तदेव ज्यार्धमपीति येनाङ्गीकृतं तेन समस्तज्यापि तत्तुल्यैवेत्येतदवश्यमङ्गीकार्यं, यतो ज्यार्धात् कृत्स्नाया एव स्थौल्याभावः\Dn{} यतस्तदर्धज्या द्विगुणीकृतास्य समस्तज्या स्यात्\Dn{} कृत्स्नचापज्यार्धान्तराद् अष्टांशतुल्यमेव हि तदर्धचापज्यान्तरम्\Dn{} तस्मिन् द्विगुणीकृते पुनरेतदन्तरचतुरंश एव\Dn{} तेन तत्समस्तज्यायाश्च सिद्धत्वाद् द्वितीयचापमध्योत्था कोटिर्ज्ञेया, प्रथमचापमध्योत्था च\Dn{}}
\Row{\PrEn{G079}{77}\Mk{mG12.920}{0}{0}{44}{44}How? Draw the full chord with its midpoint touching the hypotenuse of the first Sine and both its ends touching the circumference, and show the reasoning just as before. Here too you have the rule of three. If the upright for the radius as hypotenuse is the Cosine of the first Sine, what upright does half the full chord give? That is one. If the base for the radius as hypotenuse is the Sine of the arc itself, what base does the radius less the arrow of the full chord give? That is the other. Their sum is the base Sine at the midpoint of the second arc. Their difference is the Sine at the midpoint of the first arc. It is that very Sine, doubled, that is called the full chord. Use that doubled Sine to find the first Sine too. If the hypotenuse of length equal to the radius, with its tip at the midpoint of the first arc, has this much for the upright touching its tip, how much upright does the full chord as hypotenuse give? That gives you the first Sine difference too.}{कथम्\Dn{} तां समस्तज्यां प्रथमज्याकर्णस्पृष्टमध्यां परिधिस्पृष्टोभयाग्रां विलिख्य तद्युक्तिः प्राग्वदेव प्रदर्श्या\Dn{} तत्रापीदं त्रैराशिकं—व्यासार्धकर्णस्य प्रथमज्याकोटिरेव कोटिस्तदा समस्तज्यार्धस्य कियतीत्येकम्\Dn{} व्यासार्धकर्णस्य चापज्यैव भुजा तदा समस्तज्याशरोनव्यासार्धस्य कियतीत्यपरम्\Dn{} तद्योगो द्वितीयचापमध्यगता भुजाज्या\Dn{} तद्वियोगः प्रथमचापमध्यगतार्धज्या\Dn{} सैव द्विगुणीकृता समस्तज्येत्युच्यते\Dn{} तया द्विगुणितया प्रथमज्यार्धमप्यानेयम्\Dn{} \PrSa{G079}{77}प्रथमचापमध्याग्रस्य व्यासार्धकर्णस्य स्वाग्रस्पृष्टा कोटिरियती, तदा समस्तज्याकर्णस्य कियतीति प्रथमज्याखण्डोऽपि लभ्यः\Dn{}}
\HeadD{Cosines at the arc midpoints}
\Row{\Mk{mG12.929}{0}{0}{45}{45}Or else, take just half the first arc Sine as the full chord of half an arc interval. Start it at the eastern end of the diameter, with both ends on the circumference. Multiply it by the base Sine equal to half the chord itself, that is, to a quarter of the arc interval, and divide by the Radius. What comes out is the Versed Sine of half the arc. Subtract it from the radius. What is left is the Cosine at the midpoint of the first arc. But how is that result the Versed Sine difference for half the arc? Because it is the base belonging to the full chord of half the arc. You multiply by the Sine at the midpoint and divide by the Radius, so what you get is the base with the full chord as hypotenuse. That is the Cosine difference over the interval spanned by the full chord. And I have pointed out more than once that the base is the Versed Sine difference. So this Cosine follows from the very principle built into the rule on the first Sine. No other Sine or Cosine is needed here, since the Sine of the arc alone gives it.}{यद्वा प्रथमं चापज्यार्धमेव चापभागार्धस्य समस्तज्यां कल्पयित्वा पूर्वव्यासाग्रात् प्रभृति परिधिस्पृष्टोभयाग्रां तां स्वार्धतुल्यया परिधिभागचतुर्थांशतुल्यभुजज्यया हत्वा त्रिज्ययैव विभज्य लब्धं चापार्धस्योत्क्रमज्या\Dn{} तां व्यासार्धात् त्यक्त्वा यच्छिष्टं लभ्यते सैव प्रथमचापमध्योत्था कोटिः\Dn{} कथं पुनस्तत्फलस्य चापार्धोत्क्रमखण्डत्वम्\Dn{} चापार्धसम्बन्धिसमस्तज्याबाहुत्वात्\Dn{} यतस्तन्मध्यभुजज्यया हत्वा त्रिज्यया ह्रियत इति समस्तज्याकर्णस्य भुजैव सा समस्तज्याखण्डस्य कोटिज्याखण्डः\Dn{} भुजा चोत्क्रमखण्ड इत्यसकृदावेदितम्\Dn{} तस्मात् प्रथमज्यासूत्रगर्भेणैव न्यायेन सिद्धा कोटिरियमिति न कोटिरूपा वा भुजज्यारूपा वान्या काचिदिह जीवापेक्ष्यते, चापज्ययैव सिद्धत्वात्\Dn{}}
\Row{Now use the full chord of the whole arc, the Sine of the whole arc, this Cosine just found for the midpoint of the first arc, and the radius to find the Cosine at the midpoint of the second arc as well. How? By the same rule of three as before. Earlier we took equal intervals of an eighth of a sign, \Fr{1}{30} of a sign, or whatever equal parts we wanted. To find the Sine difference and the arrow difference for any interval counted from the start of the quadrant, we used the upright and base at its midpoint, because the Sine difference stands in a fixed relation to the upright, and the arrow difference to the base. Now we want the differences between the Sines and between the arrows at the midpoints of two intervals. That is the only difference. The rule of three and the reasoning for it are unchanged.}{पुनस्तत्समस्तज्यया कृत्स्नचापभवया कृत्स्नचापार्धज्यया चानया प्रथमचापमध्याग्रगतयानीतया कोट्या च व्यासार्धेन च द्वितीयचापमध्योत्था कोटिरप्यानेया\Dn{} कथम्\Dn{} अत्रापि पूर्वोक्तमेव त्रैराशिकम्\Dn{} पूर्वं राश्यष्टमांशतुल्यतया वा राशित्रिंशांशमितेषु वा यथेष्टांशेषु तुल्यतया कल्पितेषु पदादितः प्रभृति यावतिथे चापखण्डे ज्याशरखण्डौ जिज्ञास्येते, तन्मध्यगतकोटिभुजाभ्यां भुजाकोट्योर्ज्याखण्डस्य च परस्परं नियमाच्छरखण्डस्य भुजायाश्च, इदानीं चापखण्डमध्यगतयोर्ज्ययोः शरयोश्चेत्येतावानेव विशेषः, न पुनस्त्रैराशिकस्य तद्युक्तेश्च\Dn{}}
\Row{\PrEn{G080}{78}\Mk{mG12.940}{0}{0}{46}{46}What difference does that make to the calculation? Here you multiply by the base and upright at the junction of two arcs. The multiplicand is still the same full chord: the quantity being multiplied has not changed. Here we take it, or draw it, with its two ends at the midpoints of consecutive arcs, since what we now want are the differences between the two base Sines and between the two Cosines at those midpoints. We are not looking for the differences between Sines at the arc junctions. So take the second half of the earlier arc and the first half of the next arc as one interval. It is equal to the others we took, so the full chord stays the same. Multiply it separately by the two Sines at the midpoint of the interval made from the two halves, that is, at the known junction, and divide each product by the Radius. That gives the two differences. The base difference for the new interval comes from multiplying by the tabular Cosine, and the arrow difference from multiplying by the base Sine. So multiply the full chord by the first Sine, divide by the Radius, and subtract the resulting arrow difference from the Cosine already found for the midpoint of the first arc. What is left is the Cosine at the midpoint of the second arc, since the arrow difference is itself the Cosine difference.}{कः पुनस्तेन जायमानो विशेषः क्रियायां फलति\Dn{} चापसन्धिगतभुजाकोटिभ्यामत्र गुणनं क्रियते\Dn{} अत्र सैव समस्तज्या गुण्या इति गुण्यराशेर्न विशेषः\Dn{} अत्र निरन्तरचापद्वयमध्यस्पृष्टोभयाग्रा सा कल्प्यते वा लिख्यते वा, इदानीं चापमध्यगतयोर्भुजयोः कोट्योश्च खण्डयोरत्र जिज्ञास्यत्वात्\Dn{} न पुनश्चापसन्धिगतयोर्जीवयोः खण्डयोरत्र जिज्ञास्यत्वम्\Dn{} अतः पूर्वचापोत्तरार्धं चोत्तरचापपूर्वार्धं चैकीकृत्यान्यैः कल्पितैः समेऽप्यस्मिन् समस्तज्याया विशेषाभावात् ताभ्यामर्धाभ्यां निष्पादितस्यास्य मध्यगताभ्यां प्रसिद्धचापसन्धिगताभ्यां ताभ्यां पृथक् पृथगाहत्य त्रिज्ययैव हृत्वा तौ खण्डौ लभ्येते\Dn{} कल्पितचापसम्बन्धी यो भुजाखण्डः स पठितकोटिहताया लभ्यते शरखण्डश्च भुजाहतायाः\Dn{} \PrSa{G080}{78}एवं प्रथमज्याहतायाः समस्तज्यायास्त्रिज्याप्तः शरखण्डः प्रथमचापमध्योत्थायाः कोट्याः पूर्वमानीतायाः शोध्यः\Dn{} तत्र शिष्टं यत् सा द्वितीयचापमध्याग्रा कोटिः, शरखण्डस्यैव कोटिखण्डत्वात्\Dn{}}
\Row{\Mk{mG12.949}{169}{169}{0}{0}Here is the figure. Draw a straight line the length of a radius from the end of the first arc to the center. Draw the full chord with its midpoint on that line and its ends at the midpoints of the arcs on either side of that hypotenuse. Draw the base Sines and Cosines at the two midpoints as well. Where the bases and uprights from those midpoints meet, they cut off two pieces at their ends, which are the base and upright with the full chord as hypotenuse. The north–south base from the midpoint of the second arc meets the east–west upright from the midpoint of the first. The piece beyond that crossing runs north to the tip of the second base. From the same crossing the piece that runs east goes to the tip of the Cosine. The base difference is the upright with the full chord as hypotenuse, and the upright difference is its base. This half-rectangle, formed by the tips of the base Sines and Cosines and by the full chord as hypotenuse, has a different shape for each arc interval: the base and upright vary from arc to arc, while the hypotenuse stays the same.}{तच्चैवं क्षेत्रं—प्रथमचापाग्रात् केन्द्रान्तां व्यासार्धसमरेखां लिखित्वा समस्तज्यां तत्स्पृष्टमध्यां तत्कर्णचापमध्यस्पृष्टोभयाग्रां लिखेत्, चापद्वयमध्यगते भुजाकोटिज्ये च\Dn{} तत्र तयोर्मध्यगतयोर्भुजाकोट्योः परस्परयोगात् खण्डितयोर्यावग्रगतखण्डौ तौ तस्य समस्तज्याकर्णस्य भुजाकोट्यात्मकौ\Dn{} तत्र दक्षिणोत्तरायतायाः द्वितीयचापमध्यगताया भुजायाः प्रथमचापमध्यगतायाः कोट्याः पूर्वापरायतायाश्च संयोगाद् बहिरुदगायतः खण्डो द्वितीयभुजाग्रगः\Dn{} तद्योगादेव पूर्वायतः खण्डः कोटिज्याग्रगः\Dn{} तत्र भुजाखण्डः समस्तज्याकर्णस्य कोट्यात्मकः, कोटिखण्डश्च भुजात्मकः\Dn{} एवं भुजाकोटिज्याग्राभ्यां समस्तज्यया च कर्णभूतयोत्पन्नमिदमर्धायतचतुरश्रं क्षेत्रं प्रतिचापभागमन्यादृशं, भुजाकोट्योः प्रतिचापं भेदात् कर्णस्य तुल्यत्वाच्च\Dn{}}
\HeadD{Turning the radius and chord}
\Row{In triangles of the same shape, large or small, the base, upright, and hypotenuse all grow or shrink in the same proportion. So if one side is large, the other two must be correspondingly large. They are all alike in being small as well. Here, though, the hypotenuse always stays the same. When one of the base and upright is large, the other must be small. In the other case they grow and shrink together. Here it is the other way around: as one gradually grows, the other shrinks, and as one shrinks, the other grows.}{एकाकारेषु त्र्यश्रेषु महत्स्वणुषु च भुजाकोटिकर्णास्त्रय एव समानवृद्धिह्रासाः\Dn{} तस्माद् बाहुष्वेकस्य महत्त्वे इतरयोरपि तदनुरूपं महत्त्वमेव स्यात्\Dn{} अणुत्वमपि त्रयाणां तुल्यमेव\Dn{} अत्र पुनः कर्णस्य सदा साम्यमेव\Dn{} भुजाकोट्योरन्यतरस्या महत्त्वे इतरस्या अल्पत्वमेव स्यात्\Dn{} अन्यत्र सहैव वर्धेते ह्रसतश्च\Dn{} अत्रतु व्यस्तमेव, एकस्यां क्रमेण वर्धमानायामन्यस्याः क्रमेण ह्रासाद् एकह्रासे चेतरवृद्धेः\Dn{}}
\Row{It is like the radius that serves as hypotenuse in a circle: it always has the same length. But the Cosines and base Sines have different lengths. Even so, they do not cease to have the radius as their hypotenuse. The radius is always the hypotenuse of the base Sine and the Cosine. So too here: the full chord spans the two ends of its arc and stays the same for all the arcs, yet never ceases to be the hypotenuse of the base and upright formed by the Sine and arrow differences. It follows those sides wherever they go, tilting down and up. All it takes to be the hypotenuse is for its two ends to meet the ends of the base and the upright. And the base and upright, joined to one another at their other ends, never leave the ends of the hypotenuse either.}{यथैकस्मिन् वृत्ते सदैव तुल्य एव व्यासार्धकर्णः\Dn{} कोटिभुजज्ये पुनर्नानापरिमाणे\Dn{} तथापि ते व्यासार्धकर्णतां न जहीतः\Dn{} सदापि भुजाकोटिज्ययोर्व्यासार्धमेव कर्णः\Dn{} एवमत्रापि ज्याशरखण्डयोर्भुजाकोट्योः स्वचापोभयाग्रावगाहिनी समस्तज्या सर्वेषु चापेषु तुल्यरूपा सती खण्डकर्णत्वं न जहाति, नमनोन्नमनाभ्यां सर्वदा तावेवानुसरति\Dn{} भुजाकोट्यग्रस्पृष्टोभयाग्रत्वमेव कर्णत्वम्\Dn{} भुजाकोट्योरपीतरेतरसंश्लिष्टेतराग्रे कर्णाग्रे न त्यजतः\Dn{}}
\Row{\PrEn{G081}{79}The figure with the radius as hypotenuse and the one with the full chord of the arc as hypotenuse have more in common than that both change shape from arc to arc. They are also always of the same shape as each other. More exactly, one figure has as its hypotenuse the radius drawn to the midpoint of the arc that the full chord spans. The other has the full chord as hypotenuse and the Sine and arrow differences over that interval as upright and base. The two figures are always of the same shape. To show just that, make one rod the length of the radius and another the length of the full chord. Fasten the midpoint of the chord rod firmly to the radius rod, below its tip by the length of the arrow of the full chord, and turn them. As the two rods turn, the two ends of the chord rod always stay on the circumference. The foot of the radius rod always stays at the center. As it turns, its slant relative to the four directions depends on which way it faces. It is this that lets the base and upright grow and shrink. The rods themselves always keep the same lengths.}{व्यासार्धकर्णक्षेत्रस्य तच्चापसमस्तज्याकर्णस्य च प्रतिचापं नानाकारतयैव केवलं साम्यम्\Dn{} इतरेतरतुल्याकारत्वमपि सदैव स्यात्\Dn{} \PrSa{G081}{79}तच्च पुनः साम्यं समस्तज्यासम्बन्धिचापमध्याग्रव्यासार्धकर्णक्षेत्रस्य तद्गतज्याशरखण्डकोटिभुजाकर्णस्य समस्तज्याकर्णक्षेत्रस्य च सर्वदा मिथः समानाकारत्वमेव\Dn{} तत्प्रदर्शनार्थमेव व्यासार्धतुल्यां शलाकां समस्तज्यातुल्यशलाकां च कृत्वा समस्तज्यातुल्यशलाकामध्यं व्यासार्धतुल्यशलाकाग्रतः समस्तज्याशरतुल्येऽन्तरेऽधस्ताद् दृढीकृत्य भ्राम्यते\Dn{} एवं भ्राम्यमाणे शलाकाद्वये तदग्रद्वयं सदा परिधिस्पृष्टमेव\Dn{} व्यासार्धतुल्यशलाकाया मूलं सदा केन्द्रगमेवेति तस्यां भ्राम्यमाणायां यथा यथं दिक्चतुष्टयाभिमुखत्वं विज्ञाय दिगपेक्षया तिर्यक्त्वं स्यात्\Dn{} तद्वशाद्धि भुजाकोट्योर्वृद्धिह्रासौ संभवतः\Dn{} शलाके सदापि समपरिमाणे एव\Dn{}}
\Row{As their respective bases and uprights change, the figure with the radius as hypotenuse and the figure with the full chord as hypotenuse always change shape in the same way. But the shapes they take differ from one part of the circumference to the next, or from one instant to the next, according to which parts of the circumference they touch. So although both are changing all the time, at any given instant the change is the same in both. As one figure is now, so is the other. At another instant they both take a different shape. Yet they are still of the same shape as each other. Even though at each instant they differ from what they were at other instants, they agree with each other at that instant. Turn the rod, then, to show how the two agree in each position. Show also how both figures differ at different instants, when they lie in different positions because they touch different parts of the circumference. So if you know one of the three lengths in one figure—the base, upright, or hypotenuse—and all three in the other, use the known lengths in the other figure to find the two you do not yet know. At the same instant the three lengths stand in the same proportions in both figures.}{व्यासार्धकर्णस्य समस्तज्याकर्णस्य च स्वस्वभुजाकोटिवशाज्जायमानो विकारः सर्वदा क्षेत्रयोरुभयोः समान एव\Dn{} तयोर्विकारः पुनस्तत्तत्परिध्यवयवस्पर्शवशात् प्रत्यवयवं प्रतिक्षणं वा नानाभूतः\Dn{} एवमुभयोरपि सदा विक्रियमाणत्वेऽपि तत्तत्क्षणे समान एव विकारः\Dn{} यथैकस्य क्षेत्रस्येदानीं विकारः अन्यस्यापीदानीं तथाभूत एव\Dn{} इदानीं पुनरन्यावन्याकारौ\Dn{} तथापि परस्परं समानाकाराविति प्रतिक्षणं क्षणान्तरेभ्यो भेदे विद्यमानेऽपीतरेतरं साम्यमेव स्यादतस्तयोरवस्था शलाकायां भ्रमन्त्यां तुल्यतया प्रदर्शनीया\Dn{} तत्स्पृष्टपरिधिप्रदेशभेदवशात् क्षणभेदेषु देशान्तरस्थिताभ्यामुभयोर्भेदश्च दर्शनीय इति तयोरेकस्मिन् क्षेत्रे भुजाकोटिकर्णेषु त्रिष्वेकस्मिन् ज्ञातेऽन्यत्र त्रिष्वपि ज्ञातेषु ज्ञातैकैकक्षेत्रेऽपीतरयोरानयनमन्यक्षेत्रभवैर्ज्ञातैरेव कार्यम्, उभयोरपि त्रयाणां तुल्यकालं मिथः परिमाणसंबन्धः एकप्रमाकार इति\Dn{}}
\Row{When the base of the figure with the radius as hypotenuse is half its hypotenuse, the base of the figure with the full chord as hypotenuse is half its hypotenuse as well. At that moment the relation between the lengths of the base and hypotenuse is the same in both figures, as half and double. In both, the base is half the hypotenuse and the hypotenuse is twice the base.}{यदा व्यासार्धकर्णस्य स्वभुजा स्वार्धतुल्या, तदा समस्तज्याकर्णस्यापि स्वभुजा स्वार्धतुल्या\Dn{} तेन तदानीं कर्णभुजयोः परस्परं परिमाणतः संबन्धोऽर्धद्विगुणलक्षण उभयोः क्षेत्रयोः समान एव\Dn{} भुजायाः कर्णार्धत्वं कर्णस्य भुजाद्विगुणत्वं च तदानीमुभयोः स्यादेव\Dn{}}
\HeadD{Differences across a sign boundary}
\Row{That is precisely why the arrow differences for pairs of arcs straddling the end of the first sign are equal to the first Sine and those that follow it. You can establish that equality also by taking differences of the tabulated values and checking that the numbers agree. Reasoning is not the only way.}{अत एव प्रथमराश्यन्तमभितः स्थितानां चापयुगलानां शरखण्डाः प्रथमादिज्यातुल्याः\Dn{} तत्तुल्यत्वं च पठितानां विश्लेषणेन सङ्ख्यासाम्यादपि निर्णेयम्\Dn{} न पुनर्युक्त्यैव\Dn{}}
\Row{\PrEn{G082}{80}\Mk{mG12.990}{170}{173}{0}{0}Take the table of 24 Sines. The eighth and ninth arc intervals lie on either side of the end of the first sign. The arrow difference for the pair is the sum of the eighth and ninth arrow differences. Take the eighth arrow difference first. It is just the 17th Sine difference, 106, since that comes eighth when you count backward from 7. The ninth arrow difference in turn is the 16th Sine difference. It is 119, since that comes ninth counting from 7. Their sum is the Sine difference for the pair of arc intervals, the eighth and ninth. It is just the sum of the 16th and 17th Sine differences. You can get it simply by subtracting the 15th Sine from the 17th. It is equal to the first Sine.}{तद्यथा—अष्टमनवमचापभागौ हि चतुर्विंशत्यर्धज्यापक्षे प्रथमराश्यन्तमभितः स्थितौ\Dn{} तद्युगलशरखण्डोऽष्टमनवमयोः शरखण्डयोर्योगः\Dn{} एवमष्टमः शरखण्डः\Dn{} \PrSa{G082}{80}स पुनः सप्तदशो ज्याखण्ड एव स्तसङ्ख्यः, तस्यैव छात् प्रभृत्युत्क्रमेणाष्टमत्वात्\Dn{} षोडशो ज्याखण्डः पुनर्नवमः शरखण्डः\Dn{} स च धाहसङ्ख्यः, तस्य छात् प्रभृति नवमत्वात्\Dn{} तद्योगोऽष्टमनवमचापखण्डयुगलस्य ज्याखण्डः\Dn{} स च षोडशसप्तदशज्याखण्डयोर्योग एव\Dn{} स च सप्तदश्या जीवायाः पञ्चदश्याश्च विश्लेषमात्रेणैवोत्पाद्यः\Dn{} स पुनः प्रथमज्यार्धतुल्यः\Dn{}}
\Row{\Mk{mG12.1000}{174}{174}{0}{0}Likewise, the sum of the arrow differences for two pairs of arcs, one on each side of the end of the first sign, is equal to 225 plus 224. So if you subtract the 14th Sine from the 18th, what remains equals the second tabular Sine. Keep taking the difference between Sines one place farther down and one place farther up. The differences between pairs of arrows straddling the end of the sign are equal to the third and subsequent tabular Sines. This does not hold only for the table of 24 Sines. Where else, then? In all the other tables too, the one with 90 Sines and so on.}{एवं प्रथमराश्यन्तमभितश्चापयुगलयोः शरखण्डयोगो मखिभखियोगतुल्यः\Dn{} तस्मादष्टादश्याश्चतुर्दश्यां विशोधितायां शिष्टं द्वितीयपिण्डज्यातुल्यम्\Dn{} एवं पुनः पुनरधश्चोर्ध्वं चैकैकान्तरितयोर्ज्ययोर्भेदा राश्यन्तमभितः स्थितानां शरयुगलानां खण्डास्तृतीयादिपिण्डज्यातुल्याः स्युः\Dn{} न केवलं चतुर्विंशतिज्यापक्ष एवैवं स्यात्\Dn{} क्व पुनस्तर्हि\Dn{} अन्यत्रापि नवत्यादिज्यापक्षेष्वखिलेष्वपि\Dn{}}
\Row{So you need only calculate and list the Sines for two signs. Those for the third sign can be found by addition alone. Thus in the table of 90 you need only determine 60. The 30 belonging to the third sign follow just by addition. Add the 59th and the first to get the 61st. And so on: take the Sines of the second sign in descending order and those of the first sign in ascending order, and just add each pair in turn.}{तेन राशिद्वयजीवा एवानीय निबध्याः, तृतीयराशिभवानां पुनः संकलितपरिकर्मणैव साध्यत्वात्\Dn{} तेन नवतिपक्षे षष्टिरेवावधार्या\Dn{} तृतीयराशिभवास्त्रिंशत् संकलनेनैव सिद्धाः\Dn{} एकोनषष्टितमप्रथमयोरेकषष्टितमा स्यात्\Dn{} एवं द्वितीयराशिभवानामधोधोगतया प्रथमराशावुपरिगतया च तास्तास्तत्तत्संयोजनमात्रेणैव साध्याः\Dn{}}
\Row{What is the reason for this? When the radius rod reaches the end of the first sign, the two ends of the other rod touch the midpoints of the eighth and ninth arcs. The Cosine running west from the midpoint of the eighth arc is the Sine of 16\,\Fr{1}{2} intervals. The base running south from the midpoint of the ninth arc is the Sine of 8\,\Fr{1}{2} intervals. Where the two meet, the pieces left at their tips are the base and upright of this figure. In the larger figure the base is the eighth Sine, equal to half the radius. Likewise, when the full chord is the hypotenuse, the base is half of it. The arrow difference here is the arrow difference for just this one interval, with half of it on each side of the end of the sign.}{का पुनरत्र युक्तिः\Dn{} यदा व्यासार्धतुल्या शलाका प्रथमराश्यन्तगता स्यात् तदेतरशलाकाग्रे अष्टमनवमचापमध्यस्पृष्टे स्याताम्\Dn{} तदा अष्टमचापमध्यात् प्रभृति प्रत्यगायता या कोटिज्या अध्यर्धषोडशचापज्या या च पुनर्नवमचापमध्यात् प्रभृति दक्षिणायता भुजा अर्धनवमचापज्या तद्योगाद् यौ तदग्रगौ खण्डौ तद्भुजाकोटिगतमेतत् क्षेत्रम्\Dn{} तत्र महाक्षेत्रे अष्टमी ज्या व्यासार्धार्धसमा भुजा\Dn{} तथा समस्तज्याया अपि कर्णभूतायाः तदर्धसमा सैव भुजा\Dn{} शरखण्डोऽर्धशो राश्यन्तमभितः स्थितस्यैकस्यैव चापभागस्यास्य शरखण्डः\Dn{}}
\Row{\PrEn{G083}{81}\Mk{mG12.1017}{0}{0}{47}{47}Here is the rule of three for finding it: if the base for the radius as hypotenuse is the Sine of a sign, what is the base for the full chord as hypotenuse? The divisor is twice the multiplier, so the result is just half the wish. That is half the full chord, which is just the Sine of half the interval, since twice the Sine of half an arc is the full chord of the whole arc. That is why, with intervals of \Fr{1}{16} of a sign, the arrow difference for an arc of \Fr{1}{8} of a sign straddling the end of the sign equals the first Sine. In the same way, the arrow difference over an arc centered at the end of the sign equals the Sine of half that arc, counted from the start of the quadrant. The reason is that the relation of half and double between the base and hypotenuse is the same in both figures.}{तदानयन एवं त्रैराशिकं—यदि व्यासार्धकर्णस्य राशिज्या भुजा तदा समस्तज्याकर्णस्य कियतीति\Dn{} तत्र गुणकाराद् द्विगुणत्वाद्धारकस्येच्छार्धमेव फलम्\Dn{} सा च समस्तज्यार्धतुल्या चापभागदलस्यार्धज्यैव, यतो दलस्यार्धज्या द्विगुणा कृत्स्नस्य समस्तज्या\Dn{} यस्माद् राशिषोडशांशचापेषु प्रथमज्यातुल्यः राश्यन्तमभितः स्थितस्य राश्यष्टमचापस्य शरखण्डः\Dn{} एवं राश्यन्तमभितः स्थितस्य चापस्य शरखण्डः पदादितः प्रभृति तदर्धचापज्यातुल्यः\Dn{} \PrSa{G083}{81}तन्निमित्तं भुजाकर्णयोर्दलद्विगुणभावस्य संबन्धस्य तुल्यत्वम्\Dn{}}
\HeadD{Comparing parts, wholes, and ratios}
\Row{Here, in turn, the hypotenuse and base are related as four times and a quarter. Elsewhere the two stand to each other as \Fr{3}{4} and \Fr{4}{3}. In that case the base is \Fr{3}{4} as long as the hypotenuse, and the hypotenuse is \Fr{4}{3} as long as the base. That is the relation between their lengths: the base is \Fr{3}{4} of the hypotenuse and the hypotenuse \Fr{4}{3} of the base. It is like a word and its meaning. The meaning stands to the word as what the word expresses, because it can be expressed by the word; the word in turn stands to the meaning as what expresses it. Their mutual relation is that of what is expressed and what expresses it. Here too there are two relations, that of being \Fr{3}{4} and that of being \Fr{4}{3}. A relation has two terms, and the same two things are the terms of both these relations. So we should speak of the mutual relation as one, the relation of \Fr{3}{4} and \Fr{4}{3}, just as we speak of the relation between what is expressed and what expresses it. It is precisely the distinction between referring each quantity to the other and referring both to just one that matters in this rule for working backward:}{अत्र पुनश्चतुरंशचतुर्गुणभावः कर्णभुजयोः संबन्धः\Dn{} अन्यत्र पुनर्मिथः पादत्रयत्र्यंशचतुष्कभावः\Dn{} तत्र कर्णापेक्षया पादत्रयमितो बाहुः तत्र बाहोस्त्र्यंशचतुष्कमितश्च कर्ण इति कर्णपादत्रयभावो बाहोः तत्त्र्यंशचतुष्कभावः कर्णस्येत्येवंरूप उभयोः परिमाणतः संबन्धः\Dn{} यथा शब्देन सहार्थस्य वाच्यभावः संबन्धः अर्थस्य शब्दवाच्यत्वात्, शब्दस्यार्थेन च स्वापेक्षया वाचकभाव इति परस्परं संबन्धो वाच्यवाचक भावः, एवमत्रापि पादत्रयभावस्त्र्यंशचतुष्कभावश्चेति द्वौ संबन्धौ\Dn{} संबन्धस्य च द्विनिष्ठत्वादुभयोरपि संबन्धयोस्तावेव संबन्धिनाविति परस्परसंबन्धोऽयमेकीकृततया वाच्यवाचकभावः संबन्ध इतिवद् पादत्रयत्र्यंशचतुष्कभावः संबन्ध इति च वक्तव्यमेव एवमितरेतरावधिकयोः संबन्धयोरन्यतरावधिकयोश्च भेदादेव विपरीतकर्मणि,}
\VerseQ{\Mk{mG12.1028}{0}{0}{48}{48}When a quantity is increased or decreased by a fraction of itself, the denominator with the numerator added or subtracted is the new denominator. The numerator stays unchanged when you work backward, and the rest is as stated. \Src{\emph{Līlāvatī}}}{“अथ स्वांशाधिकोने तु लवाढ्योनो हरो हरः\Dn{}\\ अंशस्त्वविकृतस्तत्र विलोमे शेषमुक्तवत्\DDn{}”}
\Row{In explaining “what is added is subtracted, and what is subtracted is added,” he makes this distinction: if you add \Fr{1}{3} going forward, subtract \Fr{1}{4} going backward; if you subtract \Fr{1}{4} going forward, add \Fr{1}{3} going backward.}{इति ‘यः क्षेपः सोऽपचयोऽपचयः क्षेपश्चे’त्यमुमंशं विवृण्वता आनुलोम्ये त्र्यंशसंयोजने प्रातिलोम्ये पुनश्चतुरंशवियोजनं कार्यम्, आनुलोम्ये चतुरंशवियोजने पुनः प्रातिलोम्ये त्र्यंशसंयोजनं चेत्ययं विशेषः प्रदर्शितः\Dn{}}
\Row{\Mk{mG12.1030}{175}{175}{0}{0}So too with the two figures in the circle that have the radius and full chord as hypotenuses: at any one time the relation between the three sides is the same in both. Whatever the relation between the base and upright in the circle and the radius as hypotenuse at a given instant, at that same instant the same relation holds between the full chord touching the radius rod and its base and upright, one of which is the arrow difference. When the relation between the three lengths in one figure changes, the relation between the three in the other changes in just the same way. So if you know all three lengths in one figure and one length in the other, you can find the other two by the rule of three. This principle is the same wherever you use the rule of three with figures. Still, since the figures here are separate, people who are slow to grasp it might get confused. That is why I have explained it at length.}{एवं वृत्तभवयोः क्षेत्रयोर्व्यासार्धसमस्तज्याकर्णकयोस्त्रयाणामैककालिकः संबन्ध उभयोस्तुल्य एव\Dn{} यदैकदा वृत्तगतभुजाकोटिव्यासार्धकर्णानां त्रयाणां परस्परं संबन्धो यादृशः तदैव व्यासार्धशलाकास्पृष्टसमस्तज्याकर्णस्य तद्भुजाकोट्योः शरखण्डस्य च त्रयाणां तादृश एव संबन्धः\Dn{} यदा पुनरन्यादृश एकक्षेत्रगतानां संबन्धः तदेतरक्षेत्रगतानामपि त्रयाणां मिथः संबन्धश्च तादृश एव\Dn{} अतस्तयोः क्षेत्रयोरेकस्मिंस्त्रिषु परिमितेष्वन्यस्मिन् ज्ञातपरिमाणेनैकेनान्ययोः परिमाणं त्रैराशिकेन ज्ञातुं शक्यमिति सर्वत्राप्ययं न्यायः समान एव क्षेत्रत्रैराशिके\Dn{} तथाप्यत्र क्षेत्रपृथक्त्वान्मन्दमतीनां व्यामोहो जायेत\Dn{} तन्मा भूदिति विस्तरेणैतत् प्रतिपादितम्\Dn{}}
\Row{\PrEn{G084}{82}\Mk{mG12.1036}{176}{176}{0}{0}When the figure is one, the reasoning behind the rule of three is easy to see. In that case we distinguish the figures only as part and whole. Take a planet on the eccentric circle. From the base and upright for its distance from the line of apogee and perigee, and from the radius, you can also find the base and its upright for the separation between the planet line and the line of apogee and perigee in the circle of high and low at the center of the eccentric circle. Use the radius of the circle of high and low as the wish. If you take that circle itself as the wish, the circumference of the eccentric circle is the measure. Even then the fruit is still the base Sine and Cosine on the eccentric circle. The fruit of the wish is the base Sine and Cosine on the circle of high and low, because that is the circle they belong to. The eccentric circle is the whole, and the figure inside its circle of high and low is part of it. They have the same hypotenuse line and the same line of apogee and perigee. So the relation between the two bases, which span the gaps between those two lines, is as easy to see as the relation between a part and the whole. Or take this very figure: when the base for the radius as hypotenuse is the eighth Sine, what is the base for the part of the hypotenuse left after subtracting the arrow? The relation in that rule of three is easy to see too.}{क्षेत्रैक्ये पुनः सुगमैव त्रैराशिकयुक्तिः\Dn{} तत्रावयवावयविभावेनैव केवलं क्षेत्रभेदः कल्प्यते\Dn{} यथा—प्रतिमण्डलगतग्रहोच्चनीचरेखाविप्रकर्षभुजाकोटिभ्यां व्यासार्धेन च प्रतिमण्डलमध्यगतोच्चनीचवृत्तेऽपि उच्चनीचरेखाग्रहसूत्रविप्रकर्षभुजातत्कोट्योरानयनमिच्छात्मकेनोच्चनीचव्यासार्धेन क्रियते\Dn{} \PrSa{G084}{82}तद्वृत्तस्येच्छात्वे प्रतिमण्डलपरिणाहस्यैव प्रमाणत्वम्\Dn{} तदापि प्रतिमण्डलगतभुजाकोटिज्ये एव फले\Dn{} इच्छाफले चोच्चनीचवृत्तगतभुजाकोटिज्ये, तत्रोच्चनीचवृत्तगतत्वात्\Dn{} प्रतिमण्डलस्यावयवित्वात् तद्वृत्तस्य उच्चनीचवृत्तान्तर्गतक्षेत्रस्य तु तदवयवत्वं चेत्यवयवावयविभावात् कर्णसूत्रस्यैकत्वाच्चोभयत्राप्युच्चनीचरेखायाश्चैकत्वात् तद्द्वयविवरात्मकभुजयोरप्यवयवावयविनोरिव मिथः संबन्धः सुगम एव\Dn{} यदा वात्रैव व्यासार्धकर्णस्याष्टमी ज्या भुजा तदा तत्कर्णैकदेशस्य शरोनितस्य भुजा कियतीति त्रैराशिकमित्यत्रापि सुगमः संबन्धः\Dn{}}
\HeadD{A second circle for the chord}
\Row{In the same way, take the figure with the full chord as hypotenuse as a part, and construct another figure as the whole. How? Take the very point where the full chord and the radius hypotenuse meet as the center, and draw another circle the same size as this one. Since the circles are the same size, their hypotenuses are equal too. The new hypotenuse follows the line of the full chord exactly. Since it is straight across the earlier hypotenuse, its base and upright are straight across the base and upright in the first circle as well. So if the base in the first circle runs south–north, the corresponding base in the second runs east–west. And the upright runs south–north.}{एवं समस्तज्याकर्णस्य क्षेत्रस्यावयवभूतस्यावयविक्षेत्रमन्यदुत्पाद्यम्\Dn{} कथम्\Dn{} समस्तज्याव्यासार्धकर्णयोर्योग एव केन्द्रं कृत्वैतद्वृत्तसममन्यद् वृत्तमालिखेत्\Dn{} तथा सत्युभयोरपि वृत्तयोः साम्यात् कर्णश्च तुल्य एव\Dn{} समस्तज्यानुसार्येव तत्कर्णश्च\Dn{} तस्य पूर्वकर्णापेक्षया समतिरश्चीनत्वात् पूर्ववृत्तभुजाकोट्यपेक्षया तद्भुजाकोट्योरपि समतिरश्चीनत्वं स्यात्\Dn{} ततः पूर्ववृत्ते भुजा दक्षिणोत्तरायता यदि तत्स्थानीया द्वितीयवृत्तभुजा पूर्वापरायता\Dn{} कोटिश्च दक्षिणोत्तरायता\Dn{}}
\Row{Take these two as the fruit here. The radius in that circle is the measure. And the full chord is the wish. The fruit of the wish is just the Sine and arrow differences, which are the upright and base there.}{ते एवात्र फले कल्प्ये\Dn{} तद्गतं व्यासार्धं च प्रमाणम्\Dn{} समस्तज्या चेच्छा\Dn{} तद्गतकोटिभुजात्मकौ ज्याशरखण्डावेवेच्छाफले\Dn{}}
\Row{To show this, draw an east–west line and a south–north line in that circle too. Draw them at each instant. As that circle, attached to the hypotenuse rod, turns with the planet, so does the rod of radius length fitted to it along the full chord. Use that rod as the hypotenuse there at that instant. When the hypotenuse in the first circle runs east–west, the other runs south–north. The hypotenuse in the second circle is always straight across the hypotenuse in the first in just this way. So however far north the tip of the first circle’s hypotenuse has turned from its east–west line, the southern tip of the other hypotenuse is just as far east of the south–north line in its circle. The base Sine there is thus the same as in the first circle. The only difference is that one runs south–north and the other east–west. The reason is simply that the hypotenuses are at right angles to each other. So the figures in the two circles are of the same shape.}{तत्प्रदर्शनाय तत्रापि पूर्वापररेखां दक्षिणोत्तररेखां च कुर्यात्\Dn{} ते च प्रतिक्षणं कार्ये\Dn{} यदा तद्वृत्तं कर्णशलाकाबद्धं ग्रहानुरूपं भ्रमति तद्बद्धा समस्तज्यानुरूपिणी व्यासार्धतुल्या शलाका च\Dn{} सा च तत्र तदा कर्णतया कल्प्या\Dn{} प्रथमवृत्तगतकर्णो यदा पूर्वापरायतः तदेतरकर्णो दक्षिणोत्तरायतः\Dn{} एवं सर्वदापि पूर्ववृत्तकर्णसमतिरश्चीनो द्वितीयवृत्तकर्णः\Dn{} ततः पूर्वापरसूत्रात् प्रथमवृत्तकर्णाग्रं भ्रमदुत्तरतो यावद् विप्रकृष्टम् अन्यकर्णदक्षिणाग्रमपि तद्गतदक्षिणोत्तररेखायाः प्राक् तावद्विप्रकृष्टं स्यादिति पूर्ववृत्तभुजज्यैव तत्रापि भुजाज्या\Dn{} एकस्या दक्षिणोत्तरायतत्वमितरस्याः पूर्वापरायतत्वमित्येव केवलं विशेषः\Dn{} तत्र च कर्णयोर्मिथो व्यत्यस्तदिक्कतैव हेतुः\Dn{} तस्मादुभयत्रापि तुल्याकारं क्षेत्रम्\Dn{}}
\Row{\PrEn{G085}{83}\Mk{mG12.1066}{177}{178}{0}{0}Put the rule of three into words like this. In the second circle, if the base is this long when the radius is the hypotenuse, how long is it when the full chord, which is part of that radius, is the hypotenuse? That gives the base that runs south–north. This makes no difference either, since the base there is just the same as the base in the first circle. When the eighth Sine is the south–north base in the northeast quarter of the first circle, the base in the second circle is the eighth Sine too. In that circle it is in the southeast quarter and runs east–west. Put it this way and even someone slow to understand will be sure of it. So there is nothing wrong with finding the Sine differences from the full chord.}{तत्रैवं त्रैराशिकवाचोयुक्तिः\Dn{} द्वितीयवृत्ते व्यासार्धकर्णस्येयती भुजा तदा तदंशभूतस्य समस्तज्याकर्णस्य कियती भुजेति दक्षिणोत्तरायता भुजा लभ्यते\Dn{} एवमपि न कश्चिद्विशेषः, यतः पूर्ववृत्ततुल्यैव तत्रापि भुजेति\Dn{} यदा पूर्ववृत्तेऽष्टमी ज्या दक्षिणोत्तरायता भुजा ईशपादस्था तदा द्वितीयवृत्तेऽपि भुजा अष्टमी ज्यैव\Dn{} \PrSa{G085}{83}सा तस्मिन्नग्निकोणपदस्था पूर्वापरायता च\Dn{} एवं प्रदर्शिते मन्दबुद्धेरपि प्रत्ययः स्यात्\Dn{} तस्मात् समस्तज्यया खण्डज्यानयनमनवद्यम्\Dn{}}
\Row{\Mk{mG12.1073}{179}{179}{0}{0}By this very rule of three we have also shown how to find the second and subsequent Sines from the Sine of the first arc alone. By showing how to find the base Sine and Cosine at the midpoint of an arc, we have also shown how the base segment varies in proportion to the base Sine. And for just that reason we have shown that the differences between Sine differences vary in proportion to the base Sines. That is just what this rule is about.}{तत्र प्रथमया चापज्ययैव द्वितीयादिज्यानयनमप्येतेनैव त्रैराशिकेन प्रदर्शितम्\Dn{} चापमध्यभुजाकोट्यानयनद्वारं तत्र भुजाखण्डस्य भुजानुरूपत्वं च प्रदर्शितम्\Dn{} प्रदर्शितं च खण्डज्यान्तराणामतएव भुजानुरूपत्वम्\Dn{} तत्परमेव चेदं सूत्रम्\Dn{}}
\HeadD{The rule in everyday language}
\Row{\Mk{mG12.1077}{180}{182}{0}{0}It is perfectly clear. He sets it out just as an ordinary person would, without explicitly bringing in the rule of three behind the calculation. In everyday life you might say that a prastha or some other measure of paddy yields this much husked rice, measured in kuḍubas or the like. Once they know the measure of husked rice per prastha of paddy, even ordinary people can tell how much husked rice they will get from a given quantity of paddy from the same field. They know that the first prastha yields this much and that the second yields as much again. So for a khārī or any such measure, they just multiply the yield by the number of prasthas it contains to find the yield for the whole. They also know that when the paddy takes up only part of a prastha, the yield is the same fraction of the full yield as the paddy is of the prastha. The only difference is that they do not know this is the rule of three. So he shows how to find it as an ordinary person would, without laying out the rule of three. This is just to make it perfectly clear.}{तच्च विस्पष्टं, तत्र प्राकृतवदेव निरूप्यते, न पुनरस्य गणितस्य त्रैराशिकमङ्गीकृत्य\Dn{} यथा लोके प्रस्थादिमात्रव्रीहीणां कुडुबादिमापकेनैतावन्तस्तण्डुलाः स्युरिति प्रतिव्रीहिप्रस्थं तण्डुलमाने ज्ञाते तत्क्षेत्रभवानां तथा नियतानां व्रीहीणां तण्डुलज्ञानं प्राकृतानामपि स्यात्\Dn{} एकैकस्य व्रीहिप्रस्थस्यैतावन्तस्तण्डुला इति ज्ञात्वा द्वितयिप्रस्थस्य च तावन्त इत्येवं खार्यादिषु यावन्तः प्रस्थाः सन्ति तत्फलस्यापि तावद्गुणनं कृत्वा तत्फलं ज्ञेयम्\Dn{} पुनः प्रस्थैकदेशस्यापि प्रस्थाद् यावानंशो व्रीहिभागः फलस्यापि तावानंशस्तत्फलमिति च ज्ञायते\Dn{} ते पुनरेतत्त्रैराशिकमिति न जानन्तीत्येव विशेषः\Dn{} अतस्त्रैराशिकमप्रदर्श्यैव प्राकृतबुद्ध्यनुसारेणैव तदानयनं प्रदर्श्यते\Dn{} तच्च विस्पष्टत्वायैव\Dn{}}
\Row{For you see, when people hear, “The second Sine, cut down, falls short of the first, the Sine that is as long as its arc, by a certain number,” their minds turn to the differences between 225 and 224 and the rest. Even before hearing this, it may already have occurred to someone that some of those differences start at 1 and go up by 1 at a time. How are they to notice that? That is why the Sine differences were given in the table. But the Sine differences themselves are large, so even the differences between them are hard to make out. How, then, are people to think of the differences between the differences? The Sine differences were put in the table to get them to think of those differences too. As soon as they see that the differences start at 1 and go up by 1 at a time, they want to know why. That is already what they have in mind when they so much as move their lips to ask. How much more when it is shown to them? How could they fail to understand it?}{तथाहि—प्रथमाच्चापज्यार्धाद् यैरूनं खण्डितं द्वितीयार्धम् इत्युच्यमाने श्रोतॄणां मखिभख्याद्यन्तरेषु बुद्धिः प्रसरेत्\Dn{} तदा तेषां मध्ये कतिपयानामन्तराणामेकाद्येकचयत्वमप्येतच्छ्रवणात् प्रागपि कस्यचित् प्रतिभाति\Dn{} तत्प्रतिभानं तेषां कथं स्यादिति खण्डजीवाः पठिताः\Dn{} खण्डजीवानां पुनर्महत्त्वात्तदन्तरमेव दुर्ज्ञानम्\Dn{} कुतः पुनस्तदन्तरान्तरे बुद्धिः प्रसरतीत्यन्तरान्तरेष्वपि बुद्धिप्रसरणार्थं खण्डज्याः पठिताः\Dn{} तत् कस्य हेतोरिति जिज्ञासा चैकाद्येकचयत्वज्ञानानन्तरमेव स्यादिति तज्जिज्ञासूनामोष्ठपरिस्पन्देऽप्येतद्विषयोऽयं व्यापारः\Dn{} किं पुनस्तस्मिन् प्रदर्श्यमाने\Dn{} तद्विषयज्ञानं कुतो न स्यात्\Dn{}}
\Row{\PrEn{G086}{84}And once this much has been said, they may wonder why he brought up the difference between the first and second. When they hear \emph{yaiḥ}, “by a certain number,” they expect to hear what is being said about that number. Once they hear “the parts that division by the first Sine gives,” they can see too that the first Sine is the divisor, since only what has been divided by it can give parts of that kind. They also get a general idea of the dividend: it is some quantity which, when divided by the first Sine, gives what he calls “the parts that division by the first Sine gives.” Then they want to know which quantity it is. The plural in “the parts that division by the first Sine gives” also tells them that there are several wishes. Otherwise the result, taken as a whole, would be one, and he would have used the singular. So whatever wish gives “the parts that division by the first Sine gives,” what are they to do with them? The words “fall short” answer that. They see how the two phrases go together: “fall short by that same number of the parts that division by the first Sine gives.” And when they hear \emph{tais taiḥ}, “by that same number,” they recognize \emph{tad}, “that,” as referring back to what has already been mentioned.}{तथैतावत्युच्यमान आकाङ्क्षा स्यात् प्रथमद्वितीयान्तरं किमर्थमनूदितमिति\Dn{} यच्छब्दश्रवणाद् विधेयाकाङ्क्षा जायेत, तस्यां जातायां तत्प्रथमज्यार्धांशैरित्येतावति श्रुते प्रथमज्यार्धस्य हारकत्वमपि प्रतीयेत यतस्तदंशत्वं तद्धृतस्यैव स्यात्\Dn{} यतःकुतश्चित् प्रथमज्यार्धेन हृतं फलं यत् तत् प्रथमज्यार्धांशशब्देनोच्यत इति हार्यबुद्धिरपि सामान्येन स्यात्\Dn{} ततस्तद्विशेषाकाङ्क्षा च स्यात्\Dn{} \PrSa{G086}{84}प्रथमज्यार्धांशैरिति बहुवचनेनेच्छानां बहुत्वमपि प्रतीयेत\Dn{} इतरथा तत्फलस्य समुदायतयैकत्वादेकवचनमेव प्रयुज्येतेति\Dn{} तस्माद् यस्याःकस्याश्चिदिच्छायाः प्रथमज्यार्धांशा ये तैः किमित्याकाङ्क्षा ऊनानीत्यनेन परिपूर्यते\Dn{} तत्तत्प्रथमज्यार्धांशैरूनानि इति तयोरन्वयप्रतीतिः, तैस्तैरिति तच्छब्दश्रवणादनुदितस्यैवायं परामर्श इति च प्रतीतिः स्यात्\Dn{}}
\Row{\Mk{mG12.1100}{183}{183}{0}{0}So take the number by which “the second Sine, cut down, falls short of the first,” and take that many of “the parts that division by the first Sine gives.” In other words, multiply the parts by that number. For each time the first Sine fits into the wish, the fruit equals the difference between the first and second Sine differences. For all the first Sines that fit into it, the fruit is that many times as much. So multiply by 4. But which ones “fall short” by those amounts? He answers, “The others.” What has already been used, then, for these to be “the others”? The first and second Sine differences have been used. So you have to supply that “the others” are the third and subsequent ones. When you ask, “Fall short of what?” you take the second, which has just been mentioned, as the point of comparison.}{तस्मात् प्रथमज्यार्धात् खण्डितं द्वितीयार्धं यैरूनं तावद्भिः प्रथमज्यार्धांशैः तावद्गुणितैः प्रथमज्यार्धांशैः\Dn{} तस्मादिच्छाराशौ यावन्ति प्रथमज्यार्धानि मान्ति तेषां सर्वेषां फलं प्रत्येकं प्रथमद्वितीयखण्डज्यान्तरतुल्यं तावतां सर्वेषां स्यादिति चतुर्गुणनं कार्यम्\Dn{} तैरूनानि पुनः कानि स्युरित्याकाङ्क्षायां शेषाणीत्युच्यते\Dn{} अत्र किमुपयुक्तं यस्येमानि शेषाणि\Dn{} प्रथमं च द्वितीयं च खण्डज्यार्धमुपयुक्तम्\Dn{} तस्मात् तृतीयादीनि शेषाणि जायन्त इति चाध्याहर्तव्यम्\Dn{} कुत ऊनानीति तदवध्यपेक्षायामनन्तरप्रकृतमेव द्वितीयं तदवधित्वेन गृह्णाति\Dn{}}
\HeadD{Finding and testing the wish}
\Row{What, then, is the wish? You can answer that by seeing that the wish and the measure are of the same kind. With the first Sine as the wish, the fruit is the difference between the first two Sine differences. The very fact that he makes the first Sine the divisor tells you he has taken it as the measure. After the first difference between Sine differences, the next excess is 2. They have long had the desire to know why in their minds. So the second wish must be roughly twice the first. It makes sense, then, to take the second Sine as the wish here, since both are tabular Sines formed by addition. That way the wish and the measure will also be of the same kind. So the wishes for finding the second and subsequent differences are the second and subsequent tabular Sines.}{तत्र का पुनरिच्छा, इतीयमाकाङ्क्षा इच्छाप्रमाणयोः समानजातित्वेनैव पूर्येत\Dn{} प्रथमज्यायामिच्छायां प्रथमद्वितीययोः खण्डयोरन्तरं हि फलमिति प्रथमज्यैव प्रमाणत्वेनाङ्गीकृतेति तस्या हारकत्वोक्तेरेव ज्ञेयम्\Dn{} तत्र खण्डज्यान्तरात् प्रथमात् प्रभृति द्व्यधिकत्वात् तज्जिज्ञासा चिरोषिता बुद्धौ\Dn{} अतः प्रायेण पूर्वेच्छाया द्वितीयेच्छया द्विगुणीकृतया भाव्यम्\Dn{} तस्माद् द्वितीयज्यैवात्रेच्छा स्यादिति युज्येत, द्वयोः पिण्डरूपत्वात्\Dn{} इच्छाप्रमाणयोः समानजातीयत्वमपि तथा सति स्यात्\Dn{} तस्माद् द्वितीयाद्याः पिण्डज्या एव द्वितीयाद्यन्तरानयने इच्छाराशयः स्युः\Dn{}}
\Row{\Mk{mG12.1114}{184}{184}{0}{0}The second difference here is the difference between the second and third Sine differences. So to find it, divide the second tabular Sine by the first Sine. You get about 2. And 224, less that, becomes 222. So what the verse means is this: divide each tabular Sine by the first Sine, multiply the quotient by 1, the difference between the first and second Sine differences, and subtract the result from the Sine difference just found.}{द्वितयितृतीयखण्डज्यान्तरं हि द्वितीयान्तरम्\Dn{} ततस्तदानयने सा प्रथमज्यया हर्तव्या\Dn{} तत् प्रायेण द्विकं स्यात्\Dn{} तदूना च भखिः फखिः संपद्येत\Dn{} एवं तत्तत्पिण्डज्यायाः प्रथमज्ययैव हृतं फलं प्रथमद्वितीयान्तरेणैकेन हतमनन्तरानीताच्छोध्यमित्यर्थः प्रतीयेत\Dn{}}
\Row{\PrEn{G087}{85}You can see, then, that this rule of three applies to arc intervals both smaller and larger than this one. Where the difference between the first and second Sine differences is greater or smaller than it is here, you really do have to multiply the quotient by it. You can see why he specifies multiplication by that difference: he wants to make the proof clear. Even so, you may want to test it for agreement. When the results agree, you can be sure of the meaning. So you could test it with arc intervals twice or four times as large. At four times the interval the arc is 15 degrees, and the difference between the first and second Sine differences will be quite large. Multiply the Sine of a sign by that difference and divide by the Sine of half a sign. Subtract the result from the second Sine difference. What is left is the third Sine difference, equal to the difference between the 12th and eighth tabular Sines in the table of 24. That settles that this is indeed what the verse means.}{तस्मादिदं त्रैराशिकमेतस्मात् चापभागादल्पेषु महत्स्वपि चापभागेषु साधारणमेवेति ज्ञात्वा यत्र प्रथमाद्वितीययोः खण्डज्ययोरन्तरमितो महद्वाल्पं वा स्यात् तत्र फलगुणनमवश्यं कार्यमेवेति प्रथमद्वितीयान्तरेणात्र गुणनमुक्तम् उपपत्तिज्ञापनायेति बुद्ध्वापि तत्र परीक्षेच्छा स्यात् तत्संवादार्थात्\Dn{} फलसंवादे ह्यर्थनिश्चयः स्यात्\Dn{} तेनेतो द्विगुणेषु चापखण्डेषु चतुर्गुणेषु वा परीक्षापि क्रियेत\Dn{} \PrSa{G087}{85}चतुर्गुणत्वे पञ्चदशभागात्मकत्वाच्चापस्य प्रथमाद्वितीययोः खण्डज्ययोरन्तरं महदेव स्यात्\Dn{} ततस्तदन्तरेण राशिज्यां हत्वार्धराशिज्यया ह्रियेत\Dn{} तत्र लब्धं फलं च द्वितीयखण्डज्यातः शोधयेत्\Dn{} तत्र शिष्टं तृतीयज्याखण्डः चतुर्विंशतिपक्षपठितद्वाविंशाष्टादशपिण्डगुणयोरन्तरतुल्यो जायेत\Dn{} तेनैवमेवार्थ इति च निर्णयः स्यात्\Dn{}}
\Row{\Mk{mG12.1127}{185}{185}{0}{0}So this rule really does have one clear meaning, as the old definition asks: “few syllables, nothing doubtful.” That you have to reason it out is no fault. For those who know the principles say that reasoning supports the means of knowledge. So having to reason things out is rather a merit in statements meant to show why a rule is right. And the merit is this: if it were all stated explicitly, you would know what was meant without thinking it through, and you would not see the reasoning.}{अतोऽल्पाक्षरमसन्दिग्धमित्युक्तमसन्दिग्धार्थत्वमपि स्यादेवास्य सूत्रस्य\Dn{} तर्कापेक्षा पुनर्दोषाय न भवति\Dn{} प्रमाणानुग्राहकस्तर्क इति हि न्यायविदो वदन्ति\Dn{} अतो गुणायैव तर्कापेक्षा युक्तिपराणां वाक्यानाम्\Dn{} विस्पष्टमुच्यमाने हि युक्तिप्रतीतिर्न स्यादनिरूप्यैवार्थज्ञानोत्पत्तेरित्ययमत्र गुणः\Dn{}}
\HeadD{Choosing the first arc}
\Row{So 225 and the rest follow by this rule of three alone, without relying on any other operation. It is precisely to make the rule stand on its own that he names “the first, the Sine that is as long as its arc” as the measure. Otherwise, if some particular Sine were the measure and he did not tell you its length, you would have to go to other trouble to find it. That is why he takes the Sine equal to its arc as the measure. Any of the others can take its turn as the measure, but there is still the question of how short an arc has a Sine equal to the arc. Since it is clear that the Sine of an arc of a minute or the like is equal to its arc, start from there. Or else, consider what you can see in the table beginning with 225. The differences between Sine differences are successive multiples starting with 1, each multiplier 1 more than the last. That reflects a property of the tabular Sines. As you go to smaller intervals this property is less and less approximate, so the result near the beginning of the quadrant is more exact. That too follows from the principle of the product of the arrows.}{तस्मादनेनैव त्रैराशिकेनेतरकर्मनिरपेक्षेणैव मख्यादयः सिध्यन्ति\Dn{} निरपेक्षत्वायैव हि प्रथमाच्चापज्यार्धादिति चापतुल्याया एव प्रथमज्यायाः प्रमाणत्वेनोक्तिः\Dn{} इतरथा कतिपयजीवायाः प्रमाणत्वे तत्परिमाणानुक्तौ च तज्ज्ञानाय यत्नान्तरं कर्तव्यमिति चापज्यैव प्रमाणतया गृहीता\Dn{} इतरासां सर्वासामपि पर्यायेण प्रमाणत्वसंभवेऽपि क्रियतश्चापस्य पुनर्ज्या चापतुल्येत्येतदपि कलादिचापस्य स्वज्यातुल्यत्वनिश्चयात् ततः प्रभृत्येवारभ्यताम्\Dn{} यद्वा मख्यादिषु दृष्टेन खण्डज्यान्तराणामादितः प्रभृत्येकाद्येकोत्तरगुणितत्वेन पिण्डज्याधर्मेणेतोऽधस्तात् तद्धर्मस्य प्रायिकत्वं क्रमेण हीयेतेति पदादौ सूक्ष्मतरं स्यादिति तदपि शरसंवर्गन्यायेनैव सिद्धम्\Dn{}}
\Row{\Mk{mG12.1137}{0}{0}{49}{50}For this, take an arc of \Fr{1}{30} of a sign or some other such fraction, whichever you like, and find its arrow by repeating until nothing changes. But how do you repeat until nothing changes here? Square the Sine you have chosen for the arc and divide by the diameter. Take the quotient as the arrow, subtract it from the diameter, and divide the same square again by what is left. Do the same again and again with each new arrow, until nothing changes. The arrow is then exact. Add the square of that arrow to the square of the Sine and take the square root. That is the full chord of half the arc.}{तदर्थं राशेस्त्रिंशांशादिषु यंकञ्चिच्चापं परिगृह्याविशेषकर्मणा तच्छरो ज्ञेयः\Dn{} कथं पुनरत्राविशेषकर्म\Dn{} तस्याः स्वमतिकल्पितायाश्चापज्याया वर्गं व्यासेनैव हृत्वाप्तं तच्छरत्वेन गृहीत्वा तदूनेन व्यासेन पुनरपि तमेव वर्गं हृत्वा लब्धेन शरेण मुहुरेतत् कुर्याद् यावदविशेषः\Dn{} तदा शरः सूक्ष्म एव\Dn{} तच्छरवर्गं ज्यावर्गे युक्त्वा मूलीकृतं तत् चापार्धसमस्तज्या स्यात्\Dn{}}
\Row{\Mk{mG12.1142}{186}{186}{0}{0}If this exceeds the Sine first assumed for the arc by too much, go on finding the Sines of successive halves in the same way. Keep going until the Sine you get equals half the preceding one. That gives you the first arc Sine. If you are satisfied sooner, take that very arc as its Sine. That should be understood too. So it is this very rule that Mādhava too has explained in this verse in the Vasantatilakā meter.}{तस्याः पूर्वकल्पितचापज्यार्धाद् आधिक्यमधिकं चेत् पुनस्तदर्धपरम्परास्वेवमेव ज्या आनेयाः\Dn{} जायमानस्य पूर्वदलसाम्यं यदा स्यात् तावदन्तं पुनरप्येवमानेयम्\Dn{} एवं प्रथमचापज्या लभ्या\Dn{} यदि ततः प्रागेव परितोषः स्यात् तर्हि तच्चापमेव चापज्याङ्गीकार्येति तदपि ज्ञेयम्\Dn{} अत एतत्सूत्रविवरणमेव माधवेनाप्यनेन वसन्ततिलकेन कृतम्\Dn{}}
\HeadD{Adding arcs by a second method}
\Row{\PrEn{G090}{86}Now what does the second statement mean? What is the operation, and why does it work? Here is the meaning. “Or else” tells you that what he has just said and what he is about to say concern the same thing. That is precisely why there is a choice. So this is another way of doing the very same thing. It is the same two Sines that you turn into the square roots of the differences between their squares and the square of their perpendicular. The two so obtained are likewise fit to be added to or subtracted from one another. What you can add or subtract is the square root of the difference between the square of the Sine itself and the square of its perpendicular. So subtract one and the same square of the perpendicular from the two squares, take the roots, and add or subtract them.}{तत्र द्वितीयवाक्यस्य कोऽर्थः कीदृशं वा कर्म कीदृशी वा युक्तिरिति चेदयमर्थः—यद्वेत्यनेन पूर्वोक्तस्य वक्ष्यमाणस्य चैकविषयत्वमुच्यते\Dn{} \PrSa{G090}{86}अतएव विकल्पः\Dn{} तस्मात् तत्रैव पक्षान्तरमेतत्\Dn{} स्वलम्बकृतिभेदपदीकृते द्वे ते एव द्वे जीवे\Dn{} ये स्वलम्बकृतिभेदपदीकृते ते अप्यन्योन्ययोगविरहानुगुणे स्याताम्\Dn{} स्वस्याः स्वलम्बकस्य च वर्गान्तरमूलं योगवियोगार्हम्\Dn{} तस्मादेकमेव लम्बवर्गं द्वयोरपि वर्गाभ्यां विशोध्य मूलीकृत्य योजयेद् वियोजयेद् वा\Dn{}}
\Row{But how can we be sure that the two roots are the same as the two lengths we found before? Even with one larger and the other smaller, the sum could be the same. True. The sum could be the same. But you have shut your eyes to the difference. The difference would change a great deal. Just making the larger one smaller would make the remainder smaller. Making what you subtract larger also makes the remainder smaller. If the larger one is made larger and the smaller one is made smaller, both changes make the difference greater. So the two roots and the two results match exactly. This other method therefore gives the very same lengths as the earlier one, not just the same sum or the same difference. It follows that there are two ways to get the lengths ready for addition or subtraction.}{तन्मूलद्वयमपि पूर्वानीतद्वयमेव स्यादिति कथं तत्तुल्यत्वं निश्चीयते\Dn{} एकस्याधिकत्वेऽन्यस्याल्पत्वेऽपि योगस्य तुल्यत्वमेव स्यात्\Dn{} सत्यम्\Dn{} योगस्तुल्य एव स्यात्\Dn{} अन्तरे निमीलितदृष्टिः खलु भवान्, यतोऽन्तरे महानेव भेदः\Dn{} महतोऽल्पत्वेनैव शिष्टस्य फलस्याल्पत्वं स्यात्\Dn{} त्याज्यस्य महत्त्वे च शिष्टस्याल्पत्वमेव स्यात्\Dn{} महतो महत्वेऽल्पस्य न्यूनत्वे चोभयमप्याधिक्यहेतुः स्यात्\Dn{} तस्मात् तत्तुल्यमेव फलद्वयं मूलद्वयं च\Dn{} तस्मात् तत्र यदानीयते तदेव प्रकारान्तरेणानीयते इति न केवलं योगस्यैव साम्यं वियोगस्य वा\Dn{} तस्माद् योगवियोगयोग्यत्वापादकं कर्मापि द्विविधं विद्यत इत्यायातम्\Dn{}}
\Row{But how do we show that the two calculations give the same results? You can see it either by working with the numbers or by constructing a different figure. First let us look at it by way of the numbers. Take the larger Sine drawn from the junction of the quadrants, and then the second Sine, which touches the hypotenuse of the larger one. Multiply the larger Sine by the part of the radius left after subtracting the arrow of the second Sine, and divide by the radius. How can we get that same result by squaring and taking roots? That is what we have to see here. In the first operation both Sines come out smaller too, since each is multiplied by a quantity smaller than the divisor, the radius. Here too, if you subtract something from the two squares and take the roots, both will get smaller. But how do we know they will come out the same? Why do they get smaller in the first place? Because they are not multiplied by the part by which the multiplier falls short of the divisor. So from each Sine you could instead subtract its product with the arrow of the other Sine, divided by the Radius. We have now established that the lengths left over can also be added or subtracted.}{कथं पुनरत्र गणितयोर्द्वयोः फलसाम्यमिति सङ्ख्या युक्त्वापि ज्ञातुं शक्यं क्षेत्रान्तरकल्पनयापि च\Dn{} तत्र प्रथमं सङ्ख्याद्वारा निरूप्यते\Dn{} तत्र या पदसन्धितः प्रवृत्ता महती ज्या परिकल्प्यते या पुनर्द्वितीया च तत्कर्णस्पर्शिन्यर्धज्या च तस्याः शरोनेन भागेन महतीं ज्यां हत्वा व्यासार्धेन हृत्वाप्तं फलं कथं पुनर्वर्गमूलाभ्यामानेतुं शक्यमिति ह्यत्र निरूपणीयम्\Dn{} अत्र ज्ययोरुभयोरप्यल्पत्वमेव प्रथमे कर्मण्यपि स्याद् व्यासार्धाद्धारकादल्पेनैव गुण्यत इति\Dn{} अत्रापि द्वयोर्वर्गाभ्यां यत्किञ्चिद् विशोध्य मूलीकृतावुभयोरप्यल्पत्वमेव स्यात्\Dn{} कथं पुनः साम्यमपि\Dn{} किं पुनस्तयोरल्पत्वे निमित्तं गुणकारस्य हारकादूनेन भागेन गुणनस्याकृतत्वात्\Dn{} तस्मादितरेतरशरगुणितत्रिज्याप्तभागो वा स्वस्याः स्वस्यास्त्याज्यः\Dn{} शिष्टस्यापि योगविरहयोग्यत्वं स्यादेवेति चेदानीं निर्णीतम्\Dn{}}
\HeadD{The common perpendicular and its figure}
\Row{\PrEn{G091}{87}But this will work only if you can get the multiplier, which is smaller than the divisor, by subtracting the square of some quantity from the square of the divisor and taking the root. So first see what you have to square and subtract to get it. What good does it do to know that? You will know what takes its place here. Once you know that, you see why the operation works. The multiplier is smaller than the divisor, and we have already said that the radius less the other Sine’s arrow is just the Cosine. So, because it is the Cosine of the second Sine, you can find it just as well by subtracting the square of the second Sine from the square of the radius and taking the root. Subtracting the arrow is not the only way.}{तत्र हारकान्न्यूनो गुणकारोऽपि यदि हारकवर्गाद् यस्यकस्यचिद् वर्गं विशोध्य मूलीकृते स्यात् तर्ह्येवेदं युज्येत\Dn{} तस्मात् कस्य वर्गविशोधनेन तदानेतुं शक्यमिति प्रथमं निरूप्यम्\Dn{} किं पुनस्तज्ज्ञाने फलम्\Dn{} तत्स्थानीयं किमत्रापीति ज्ञानम्\Dn{} तस्मिन् ज्ञाते तद्युक्तिरेव ज्ञाता स्यात्\Dn{} \PrSa{G091}{87}हारकान्न्यूनो गुणकारः, इतरशरोनं व्यासार्धं कोटिरेवेति च पूर्वमेवोक्तम्\Dn{} तस्मात् तस्य द्वितीयज्याकोटित्वाद् व्यासार्धवर्गाद् द्वितीयज्यावर्गं विशोध्य मूलीकृत्यापि स्वा कोटिर्ज्ञेया, न शरत्यागेनैव\Dn{}}
\Row{\Mk{mG12.1181}{187}{188}{0}{0}To see what takes the place of that Sine here, use the rule of three again. If the base when the radius is the hypotenuse is the second Sine, how long is that Sine when the first Sine is the hypotenuse? The square of what you find is to be subtracted from the first Sine. The radius stands to the Cosine of the second Sine as the first Sine stands to the result obtained in this way. So the square of the length you found is to be subtracted from the square of the first Sine. Here the second Sine is the fruit. The radius itself is the measure. And the first Sine is the wish. So multiply the first Sine by the second and divide by the radius. Looking at how the first Sine is reduced thus shows that what he means here by “perpendicular” is the product of the two base Sines divided by the radius.}{तस्मादत्रापि तत्स्थानीयं किमित्यत्राप्येवं त्रैराशिकम्\Dn{} यदि व्यासार्धकर्णस्य भुजा द्वितीया ज्या तदा प्रथमज्याकर्णस्य कियती ज्येत्यानीतं यत् तस्येह वर्गः प्रथमज्याया विशोध्यः\Dn{} यथा व्यासार्धस्य द्वितीयज्याकोट्या सह सम्बन्धः तथा प्रथमज्याया एवमानीतफलेनापि सम्बन्धः\Dn{} तस्मात् तस्य वर्गः प्रथमज्यावर्गाद् विशोध्यः\Dn{} तत्र द्वितीयज्या फलम्\Dn{} व्यासार्धमेव प्रमाणम्\Dn{} प्रथमज्या चेच्छा\Dn{} तस्मात् प्रथमज्यां द्वितीयज्यया निहत्यात्र व्यासार्धेन ह्रियते\Dn{} तस्माद् भुजज्ययोरेव संवर्गो व्यासार्धहृत इह लम्बत्वेन विवक्षित इति प्रथमज्याह्रासनिरूपणन्यायेन सिद्धम्\Dn{}}
\Row{\Mk{mG12.1190}{189}{189}{51}{51}Looking at why the second Sine is reduced will also show that the perpendicular is the product of the two Sines divided by the radius. In the first operation the second Sine is multiplied by the Cosine of the first. It is because that multiplier is smaller that the second Sine is reduced. But how does the Cosine of the second Sine fall short of the divisor? If you look into it, it falls short of the radius because you get it by subtracting the square of the first Sine from the square of the radius and taking the root. So what takes the place of the first base Sine here? The rule of three goes like this: if the base for the radius is the first Sine, what is it for the shorter, second Sine? Here the second Sine is the wish and the first Sine is the fruit. The only change is that the wish and the fruit have swapped places. Here too the measure is the radius, and the product of the wish and the fruit is the same either way. The divisor is the same too. That is why he says the result is the same as well. So here too you take the same perpendicular as before. That is the proof of the calculation for the perpendicular.}{द्वितीयज्याह्रासकारणगवेषणयापि ज्ययोः संवर्गो व्यासार्धहृत एव लम्ब इति सेत्स्यति\Dn{} तत्र द्वितीयज्या प्रथमज्यायाः कोट्या प्रथमकर्मणि हन्यते\Dn{} तद्ध्रासवशाद्धि तद्धानिः\Dn{} द्वितीयज्याकोट्याः कथं पुनर्हारकाद्धानिः स्यादिति निरूपणे तद्वर्गात् प्रथमज्यावर्गविशोधनमूलीकरणवशाद् व्यासार्धात् तद्धानिः\Dn{} तस्मादत्र प्रथमभुजास्थानीयं किमित्यत्राप्येवं त्रैराशिकं—व्यासार्धस्य प्रथमज्या भुजा अत्राल्पीयस्या द्वितीयज्यायाः कियतीति\Dn{} अत्र द्वितीयज्यैवेच्छा प्रथमज्या फलमितीच्छाफलयोर्व्यत्यास एव केवलम्\Dn{} तत्रापि प्रमाणं व्यासार्धमेवेतीच्छाफलयोर्घातस्तुल्य एवोभयत्र\Dn{} हारकश्च तुल्यः\Dn{} अतएव फलस्यापि तुल्यत्वमुक्तम्\Dn{} तस्मात् तत्रापि पूर्वोक्तमेव लम्बतया ग्राह्यमिति लम्बानयनगणितवासना\Dn{}}
\Row{How do you construct a figure for this, then? Let us show it first for the sum. What we are looking for here is the Sine of the two arcs taken as one. That is the ground of the figure. The second Sine that goes into finding it is the left side. And of the two Sines that go into it, the larger is the right side. But how can it be the right side? It starts at the tip of the radius that serves as its hypotenuse, runs due south, and ends at a radius. It lies entirely above the ground. Every part of it is the same distance from the ground. Not one part of it touches the ground. How can you call it a side, then?}{कथं पुनरत्र क्षेत्रकल्पना\Dn{} सापि योगविषया तावत् प्रदर्श्यते\Dn{} तत्र तयोरुभयोश्चापयोरेकीकृता ज्येह साध्या\Dn{} सैवात्र भूमिः\Dn{} या पुनर्द्वितीयज्या तत्साधनभूता सैव सव्यभुजा\Dn{} या च पुनः साधनभूतयोर्महती सैव दक्षिणभुजा\Dn{} कथं सा दक्षिणभुजा स्यात्\Dn{} सा हि तत्कर्णभूतव्यासार्धाग्रात् प्रभृति प्रवृत्ता समदक्षिणतो गता व्यासार्धपर्यवसिता भूम्या उपर्येव स्यात्\Dn{} तस्याः सर्वेऽवयवा अपि भुवस्तुल्यविप्रकर्षाः, न कश्चिद् भागो भुवं स्पृशति\Dn{} सा कथं भुजेति युज्यते\Dn{}}
\Row{\PrEn{G092}{88}Here is the answer. Set down a rod of the same length, with its foot touching the south end of the ground and its tip touching the point where the hypotenuse meets the second Sine. That is the right side. So when I said it was the same Sine, I meant that it is equal to that Sine. Take that same length as a string, draw it taut, and tie it to the tip of the ground and the tip of the left side. It then becomes a side of a triangle. Before that it was a side of a quadrilateral.}{उच्यते\Dn{} तत्तुल्यां शलाकां भूमिदक्षिणाग्रस्पृष्टमूलां कर्णद्वितीयज्यायोगस्पृष्टाग्रां विन्यसेत्\Dn{} सा दक्षिणभुजा\Dn{} \PrSa{G092}{88}तस्मात् सा तत्तुल्येति सैवेत्युक्तम्\Dn{} तामेव ज्यारूपेण बद्धामाकृष्य भूमिसव्यभुजाग्रयोर्बध्यमाना त्र्यश्रबाहुत्वं प्राप्नुयात्\Dn{} सा पूर्वं चतुरश्रभुजाभूत्\Dn{}}
\Row{But why is the distance from the south end of the ground to the upper end of the left side equal to that Sine? The answer was given before: we showed that its ground segment is equal to its base as found by the rule of three in the first statement. It follows from that very reasoning that the square root of the sum of the squares of the southern ground segment and the perpendicular equals the first Sine. That proves the fourth quarter of verse 12.}{कथं पुनर्भूमिदक्षिणाग्रस्य सव्यभुजोर्ध्वाग्रस्य चान्तरालं तज्ज्यातुल्यमित्यस्योत्तरं पूर्वमेव दत्तं, तदाबाधायाः प्रथमवाक्योक्तत्रैराशिकेनानीतायास्तद्भुजायाश्च तुल्यत्वप्रतिपादनात्\Dn{} दक्षिणाबाधावर्गस्य लम्बवर्गस्य च योगमूलं प्रथमज्यातुल्यमिति च तत एव सिद्धम्\Dn{} इति चतुर्थपादोपपत्तिः\DDn\,१२\DDn{}}
\ifSan\else\par\needspace{273pt}\fi
\HeadC{pG13}{13. Circle, triangle, quadrilateral, level, and plumb line}{Verse 13}{Circle, triangle, quadrilateral, level, and plumb line}{आर्या १३}{वृत्तत्रिभुजचतुर्भुजसाधनम्}
\Row{In the rule of three for finding Sine differences, the wish and the measure, and their fruits as well, lie in two different figures. That makes the reasoning hard to see. So, to show how to find either of two parts from the other by the rule of three in one and the same figure, he first shows how to get the figure right:}{खण्डज्यानयनत्रैराशिके इच्छाप्रमाणयोस्तत्फलयोरपि क्षेत्रद्वयगतत्वाद् अस्पष्टत्वादेकस्मिन्नेव क्षेत्र उभयोरंशयोः परस्परं त्रैराशिकेनानयनं प्रदर्शयितुं प्रथमं तावत् क्षेत्रसिद्धिं दर्शयति—}
\VerseA{\Lat{vṛttaṃ bhrameṇa sādhyaṃ tribhujaṃ ca caturbhujaṃ ca karṇābhyām\\\relax sādhyā jalena samabhūr adha ūrdhvaṃ lambakenaiva}The circle is made by turning, the triangle by its hypotenuse and the quadrilateral by its diagonals, level ground by water, and down and up by the plumb line alone.}{वृत्तं भ्रमेण साध्यं त्रिभुजं च चतुर्भुजं च कर्णाभ्याम्\Dn{}\\ साध्या जलेन समभूरध ऊर्ध्वं लम्बकेनैव\DDn\,१३\DDn{}}
\Row{The figure we are about to discuss, the one made by the gnomon, its shadow, and the hypotenuse, is itself a triangle inside a rectangle in a circle. So he shows here how to keep errors in making the circle and the other figures from throwing them out of shape. We have already explained “The circle is made by turning.” The triangle is made “by its hypotenuse” and the quadrilateral “by its diagonals.” If the person who sets the problem gives just the base and upright of a triangle, you can make the figure. But even then you work out the hypotenuse yourself: only when the gap between the tips matches that length can you tell that the base and upright are at right angles. If you draw the base and upright any which way, without checking that gap against the hypotenuse, and then draw a line joining their tips, you may lose the very thing that makes this a triangle with a base, upright, and hypotenuse. So use the hypotenuse itself to check that you have it right.}{इति\Dn{} वक्ष्यमाणस्यापि शङ्कुच्छायाकर्णक्षेत्रविशेषस्य वृत्तगतायतचतुरश्रान्तर्भूतत्र्यश्रात्मकत्वाद् वृत्तादीनां कर्तृदोषजनितासमीचीनतापरिहारोपायोऽनेन प्रदर्श्यते\Dn{} तत्र तावद् वृत्तं भ्रमेण साध्यमित्येतत् पूर्वमेव व्याख्यातम्\Dn{} त्रिभुजं च चतुर्भुजं च कर्णाभ्यां साध्यम्\Dn{} त्र्यश्रस्य भुजाकोट्योरेवोद्देशकेनोद्दिष्टयोः सत्योस्तत् क्षेत्रं शक्यं कर्तुम्\Dn{} तत्रापि कर्णं स्वयमानीय ज्ञात्वा तदग्रान्तरालस्य तत्तुल्यत्वेनैव भुजाकोट्योर्मिथः समतिर्यक्त्वनिर्णयः\Dn{} कर्णेनान्तरालमप्रमाय यथाकथञ्चिल्लिखितयोर्भुजाकोट्योरुभयाग्रप्रापिण्या रेखाया लेखने भुजाकोटिकर्णत्र्यश्रत्वमेव हीयेतेति कर्णेनैव तत्साधुत्वनिर्णयः कार्यः\Dn{}}
\Row{\Mk{mG13.10}{190}{190}{0}{0}In just the same way, with a long quadrilateral or one with equal sides, it is the two diagonals that tell you whether the width and length make a base and upright. Their equality is what settles it, since opposite sides are already equal. If the diagonals are unequal, you have an irregular quadrilateral.}{तथैवायतचतुरश्रस्य समचतुरश्रस्यापि कर्णाभ्यामेव विस्तारायामयोर्भुजाकोटिरूपत्वनिर्णयः\Dn{} तत्र कर्णयोस्तुल्यत्वादेव तन्निर्णयः कार्यः, भुजप्रतिभुजयोर्मिथस्तुल्यत्वात्\Dn{} तयोश्चातुल्यत्वे विषमचतुरश्रत्वापत्तेः\Dn{}}
\Row{“Level ground” is made “by water” alone. You have to level the ground before you draw on it or do anything of that sort. Especially when you work with shadows or draw Sines and the like, a gradual slope from any point onward can introduce an error. Here too you must fill in the low spots. In work with shadows, a shadow pointing downhill is too long, and one pointing uphill is too short. That is a serious error, so only water can settle whether the ground is level.}{समभूः पुनर्जलेनैव साध्या\Dn{} परिलेखनादौ भुवः समीकरणमवश्यं कार्यम्\Dn{} विशेषतस्तु छायाकर्मणि जीवादिपरिलेखने पुनः कुतश्चिद् भागात् प्रभृति क्रमेण प्रावण्येन दोषः स्यात्\Dn{} निम्नप्रतिपूरणं च तत्राप्यवश्यं कार्यम्\Dn{} छायाकर्मणि प्रवणभागाभिमुख्यां छायायां तस्या आधिक्यमुन्नताभिमुख्यां च ह्रस्वत्वमिति महान् दोष इति तत्र जलेनैव समीकरणनिर्णयः\Dn{}}
\Row{Govindasvāmin shows how to make that test in his commentary:}{तन्निर्णयप्रकारो गोविन्दस्वामिना भाष्ये प्रदर्शितः\Dn{}}
\Row{\PrEn{G093}{89}In a place sheltered from the wind, on ground you have leveled by eye and string, set a pot full of strained water on three wooden supports. Make a hole in its bottom so that the water runs out in a single stream. You know the ground is level if the water that runs out spreads in a circle.}{यथा—चक्षुस्सूत्रसमीकृते धरातले निर्वाते त्रिकाष्ठोपर्युत्पूतजलपूर्णं घटं निधायाधः छिद्रं कुर्याद् यथा तदुदकमेकधारं प्रस्रवति\Dn{} \PrSa{G093}{89}तत्प्रस्रुतोदकवृत्तभावेन धरातलसमत्वावगतिरिति\Dn{}}
\Row{But that does not tell you how to level the ground. This is only a way to test a surface you have already leveled. The master says “level ground by water,” so he has told us what to level it with, too. How do you do that? Dig all the way around the patch you want to level, just outside it, and pour water into the trench. Keeping a long saw or something of the kind level with the water, cut away and remove what stands above the water in the middle. Then stretch a string straight and use it to make the whole surface even. Finally, test it by the method just described. That is the idea.}{नन्वत्र न समीकरणमुक्तम्\Dn{} समीकृतस्य धरातलस्य समत्वनिर्णय एवोपायोऽयं प्रदर्शितः\Dn{} ‘साध्या जलेन समभूरि’ति ह्याचार्येण तत्साधनमप्युक्तम्\Dn{} तत् कथम्\Dn{} यावतो भूतलस्य समीकरणं कार्यं ततो बहिः समन्तात् खात्वा तत्र जलमासिच्य तन्मध्यगतां स्थलीं तज्जलसमतया क्रकचादिरूपेण द्राघीयसा जलादुपरिगतं भागं विदार्यापनीय पुनः ऋजूकृतसूत्रेणापि कृत्स्नस्य तत्तलस्य साम्यमुत्पाद्य पुनरुक्तप्रकारेण परीक्षणमपि कार्यमिति भावः\Dn{}}
\HeadD{Down, up, and across}
\Row{“Down and up by the plumb line alone”: any figure that extends down and up must be set out with the plumb line alone. There are only three directions anywhere in the world. And the Veda speaks of just those three. Mādhava also sets out how the directions called across, down, and up are distinguished:}{अध ऊर्ध्वं लम्बकेनैव अध ऊर्ध्वं यत् क्षेत्रं तल्लम्बकेनैव साध्यम्\Dn{} तिस्र एव हि जगति सर्वत्रापि दिशः\Dn{} श्रूयन्ते च तास्तिस्र एव श्रुतौ\Dn{} तासां तिर्यगधऊर्ध्वसंज्ञानां विभागोऽपि माधवेन प्रदर्शितः\Dn{}}
\VerseQ{\Mk{mG13.30}{191}{192}{0}{0}There are three directions in the world: across, up, and down. The first of these takes many forms here, depending on what you take as a reference. For down, look where things go: at the center of the egg of the world, the Earth comes to rest without any support.}{“तिस्रो दिशो जगति तिर्यगुपर्यधस्तास्वाद्या ह्युपाधिभिरनेकविधेह भाति\Dn{}\\ तत्राध इत्यनुगतेर्जगदण्डमध्ये यत्र स्थितिं क्षितिरुपैति निराश्रयैव\DDn{}”}
\VerseQ{The downward direction has a definite end, and the upward direction has a definite beginning. East and west have neither; north and south have both.}{इति\Dn{} “अस्त्यन्तोऽधोदिशः कश्चिदादिरूर्ध्वदिशस्तथा\Dn{}\\ पूर्वापरदिशोर्नोभावुभावुदगवाग्दिशोः\DDn{}”}
\Row{The eight divisions of the direction across, beginning with east, all depend on a reference. In itself it is of just one kind: it runs across. It is the turning of the lights in the sky that divides it up. The division does not belong to it by nature. Of the three directions, the one called down lies at the very center of the egg of the world, of the shell of Brahmā’s egg. But a direction is relative. How can it be fixed at one particular spot? The next verse answers that with “The downward direction has a definite end” and what follows.}{इति\Dn{} तत्र तिर्यग्दिशः प्राच्यादयोऽष्टौ भेदा औपाधिका एव\Dn{} तिरश्चीनात्मकतयैकविधत्वमेव स्वतः\Dn{} ज्योतिर्भ्रमणनिमित्त एव तद्भेदः न स्वाभाविकः\Dn{} तत्र तिसृषु मध्ये या दिगध इत्याख्यायते जगदण्डस्य ब्रह्माण्डकटाहस्य समन्तान्मध्ये\Dn{} आपेक्षिकी हि दिक्\Dn{} सा कथं क्वचिदेव प्रदेशेऽवस्थाप्या इत्येतत्परिहारोऽस्त्यन्तोऽधोदिशः कश्चिदित्यादावुत्तरपद्ये दृश्यः\Dn{}}
\Row{\PrEn{G094}{90}It is only its end that is located at the center of the egg of the world. “The upward direction has a definite beginning”: there is a particular place where up begins. That too is the very center of the egg of the world. The orbits of Jupiter and the others may be below Saturn’s orbit and above the Earth, but the center of the egg of the world is not above any point at all. Whatever points you take all around that center, the center is below every one of them. So the center of the egg of the world itself is where down ends. All points out from there, on every side, lie in the upward direction. So up begins right there too.}{तस्यान्त एवात्र जगदण्डमध्येऽवस्थाप्यते\Dn{} आदिरूर्ध्वदिशस्तथा ऊर्ध्वदिशः कश्चिदादिरस्ति\Dn{} स च तथा जगदण्डमध्य एव\Dn{} यद्यपि शनैश्चरकक्ष्यापेक्षया गुर्वादिकक्ष्याणामधोगतत्वमपि स्याद् भूम्यपेक्षया चोर्ध्वदिग्गतत्वं, तथापि न जगदण्डमध्यस्य कञ्चित् प्रदेशमपेक्ष्याप्यूर्ध्वत्वम्\Dn{} जगदण्डमध्यात् समन्ततो ये प्रदेशास्तेभ्यः सर्वेभ्योऽप्यध एव जगदण्डमध्यमिति जगदण्डमध्यमेवाधोदिशः पर्यवसानम्\Dn{} \PrSa{G094}{90}ततः समन्तात् प्रदेशाः सर्वेऽपि ऊर्ध्वदिग्गता एव\Dn{} इत्यूर्ध्वदिशोऽपि आदिरपि तत्रैव\Dn{}}
\Row{\Mk{mG13.47}{193}{194}{0}{0}East and west, by contrast, have no such beginning or end. North and south have both: they each have a beginning and an end. North ends at Meru, and south begins there. At the part of Meru that comes out on the other side, south ends and north begins.}{पूर्वापरदिशोः पुनरेवं न कश्चिदादिरन्तश्च विद्येते\Dn{} उदगवाग्दिशोरुभौ स्तः आद्यन्तौ भवत एव\Dn{} तत्र मेरावुदग्दिशोऽन्तः, तत्रैवादिश्च दक्षिणदिशः\Dn{} यः पुनरन्यभागे विनिर्गतो मेरुभागः तत्रैव दक्षिणदिशोऽन्तः उत्तरदिश आदिश्चेति\Dn{}}
\HeadD{Why the Earth needs no support}
\Row{But why should the center of the egg of the world be below every point around it? That is why he says “where things go.” It is to that very place that heavy bodies go. What marks the downward direction is the fall of heavy bodies. “The Earth comes to rest without any support”: it is there that the Earth stands with nothing holding it up. The reason it can stand without support is that it is below everything else. Everything tends to fall toward the very center of the egg of the world. So all the parts of the Earth fall toward it, each vying to get there first. Since they block one another, they pack the Earth itself into a sphere. At any two places half a circle apart, the parts would hold one another back simply because their weights are equal, like two wrestlers each trying to get the better of the other. So with equal weight on every side, the shape can only be spherical.}{कुतः पुनर्जगदण्डमध्यं तत् समन्ततः प्रदेशानां सर्वेषामध एव स्यादित्यत आह—अनुगतेरिति\Dn{} गुरुद्रव्याणां तत्रैवानुगतेः\Dn{} गुरुद्रव्यपतनं ह्यधोदिशो लक्षणम्\Dn{} यत्र च क्षितिरपि निराश्रयैव स्थितिमुपैति तत्र हि भूमिर्निराधारैव तिष्ठति\Dn{} तस्या निराधारत्वेऽपि सर्वाधोगतत्वमेव हेतुः\Dn{} यतो जगदण्डमध्य एव सर्वेषां द्रव्याणां पिपतिषा ततो भूम्यवयवाश्च सर्वेऽप्यहमहमिकया तत्र पतन्तः परस्परं प्रतिबद्धत्वात् तामेव गोलाकारां पिण्डीकुर्वन्ति\Dn{} मण्डलार्धान्तरितप्रदेशयोर्द्वयोः द्वयोर्मल्लयोरिव परस्परं विजिगीषतोर्गुरुत्वसाम्यादेव परस्परं प्रतिबन्धः स्यादिति समन्ततो गौरवसाम्ये गोलाकारत्वमेव स्यात्\Dn{}}
\Row{And we hear in the Veda that the sky and the Earth are spherical, and so are the lights in the sky. So the Earth is round on every side, and it has no support. The \emph{Sūryasiddhānta} also says:}{श्रूयते च गोलाकारत्वं दिवः पृथिव्याश्च ज्योतिषां च\Dn{} तस्मात् परिमण्डलैव पृथिवी निराधारा च\Dn{} सूर्यसिद्धान्तेऽप्युक्तं—}
\VerseQ{\Mk{mG13.61}{195}{195}{0}{0}At the center of the egg, equally far from its shell on every side, the globe of the Earth stands in space. It bears the highest power of brahman, the power that holds. \Src{\emph{Sūryasiddhānta} 12.32}}{“मध्ये समन्तादण्डस्य भूगोलो व्योम्नि तिष्ठति\Dn{}\\ बिभ्राणः परमां शक्तिं ब्रह्मणो धारणात्मिकाम्\DDn{}”}
\Row{So the Earth is below everything. That is why he will say in the chapter on the reckoning of time:}{इति\Dn{} एवं सर्वेषामध एव भूः\Dn{} अत एव च कालक्रियापादे वक्ष्यति—}
\VerseQ{Below the stars are Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon, and below these is the Earth, in the middle of space, like the stake on a threshing floor. \Src{\emph{Āryabhaṭīya} 3.15}}{“भानामधः शनैश्चरसुरगुरुभौमार्कशुक्रबुधचन्द्राः\Dn{}\\ एषामधश्च भूमिर्मेथीभूता खमध्यस्था\DDn{}”}
\Row{So it is the Earth that is below them all, those that move through the sky and those that live on the ground, whether fixed or moving. That is also why living things can inhabit the whole surface of the Earth. That this is possible will be shown in the chapter on the sphere:}{इति\Dn{} तस्मात् सर्वेषां भूरेवाधः खगानां भूगतानां च स्थावरजङ्गमानाम्\Dn{} अत एव भूपृष्ठे समन्ततः प्राणिनिवासश्च सम्भवति\Dn{} तत्सम्भवश्च गोलपादे वक्ष्यते—}
\VerseQ{\Mk{mG13.70}{196}{196}{0}{0}As the head of a kadamba flower is covered with blossoms all around, so the globe of the Earth is covered with all living things, those of the water and those of the land. \Src{\emph{Āryabhaṭīya} 4.7}}{“यद्वत् कदम्बपुष्पग्रन्थिः प्रचितः समन्ततः कुसुमैः\Dn{}\\ तद्वद्धि सर्वसत्त्वैर्जलजैः स्थलजैश्च भूगोलः\DDn{}”}
\Row{\PrEn{G095}{91}\Mk{mG13.71}{197}{197}{0}{0}Vyāsa too says that not even an eighth of a fingerbreadth of ground is without living things. In Bhīmasena’s speech in the Haravāda discussion, Vyāsa also shows that there are many tiny living things that we cannot see but can know by reasoning. Down and up, then, are different for each observer. Even so, wherever you are on the Earth, you can determine down and up with a suspended string that has a weight tied to it.}{इति\Dn{} भूमावङ्गुलस्याष्टभागोऽपि न प्राणिरहित इति व्यासेनाप्युक्तम्\Dn{} अदृश्या अणीयांसः प्राणिनस्तर्कगम्या बहवः सन्तीति भीमसेनवाक्येनापि व्यासेन हरवादे प्रदर्शितः\Dn{} \PrSa{G095}{91}तस्मात् प्रतिद्रष्टृभिन्ने एवाधऊर्ध्वदिशौ\Dn{} तथापि भूप्रदेशेषु सर्वत्रापि गुरुद्रव्यबद्धेन सूत्रेणावलम्बितेनाधऊर्ध्वत्वं निर्णेयम्\DDn\,१३\DDn{}}
\ifSan\else\par\needspace{290pt}\fi
\HeadC{pG14}{14. The circle of the shadow}{Verse 14}{The circle of the shadow}{आर्या १४}{स्ववृत्तविष्कम्भार्धम्}
\Row{Set a straight gnomon on ground leveled in this way. A light nearby casts its shadow. Once you know the straight-line distance to the gnomon’s top from the measures of the shadow and the gnomon, and know the straight-line distance to the body giving off the rays as well, you want to find how far apart the two are across and how far apart they are down and up. To show the particular figure to set up for this, he says:}{एवं समीकृतभूतले स्थापितस्य शङ्कोः ऋजोः ज्योतिःसन्निधानाज्जायमानायाश्छायायाः परिमाणेन शङ्कुपरिमाणेन च तस्य रश्मिमतो वस्तुनश्चर्जुतया विप्रकर्षे ज्ञाते तयोस्तिरश्चीनविवरमधऊर्ध्वदिगनुसारिविवरं च ज्ञातुं यः क्षेत्रविशेषः कल्पनीयस्तं दर्शयितुमाह—}
\VerseA{\Lat{śaṅkoḥ pramāṇavargaṃ chāyāvargeṇa saṃyutaṃ kṛtvā\\\relax yat tasya vargamūlaṃ viṣkambhārdhaṃ svavṛttasya}Add the square of the gnomon’s measure to the square of its shadow. The square root of the sum is the radius of its own circle.}{शङ्कोः प्रमाणवर्गं छायावर्गेण संयुतं कृत्वा\Dn{}\\ यत् तस्य वर्गमूलं विष्कम्भार्धं स्ववृत्तस्य\DDn\,१४\DDn{}}
\Row{He says “the square of the gnomon’s measure,” not the square of the gnomon. Take the unit in which the gnomon is measured, a fingerbreadth or the like, and square the number of those units in the gnomon. Add “the square of its shadow,” that is, the square of the shadow’s measure. Take the square with four sides as long as the gnomon and the square with four sides as long as the shadow, fit them together to make a single square, and take its square root. What comes out is “the radius of its own circle.” The gnomon and its shadow are the base Sine and the upright Sine in a certain circle. That is their “own circle,” and that length is its radius.}{इति\Dn{} शङ्कोः प्रमाणवर्गं न पुनः शङ्कुवर्गम्\Dn{} येनाङ्गुलादिना मापकेन शङ्कुर्मीयते शङ्कोस्तदङ्गुलादिसंख्यावर्गं छायावर्गेण छायाप्रमाणवर्गेण संयुतं कृत्वा शङ्कुतुल्यचतुर्बाहुकं यच्चतुरश्रं क्षेत्रं छायातुल्यचतुर्बाहुकं च यत् ते उभे सम्यग्युते चतुरश्रात्मनैकीकृते कृत्वा तस्य वर्गमूलं यल्लभ्यते तत् स्ववृत्तस्य विष्कम्भार्धम्\Dn{} यद्वृत्तगते भुजाकोटिज्ये शङ्कुच्छाये तद्धि तयोः स्ववृत्तं तस्य विष्कम्भार्धं तत्\Dn{}}
\Row{The word “own” sets another circle apart. Here is how the two are laid out. This circle stands upright, centered at the tip of the shadow, with its circumference touching the top of the gnomon. Set up a second circle in the same way, upright and centered at the same shadow tip, but with its circumference touching the very top of the light. We set up the two figures to show the calculation that gives the other quantities in the second circle once one of its quantities and all three in the first circle are known.}{अत्र स्वशब्देन यद् वृत्तं व्यावर्त्यते तच्चैवंरूपम्\Dn{} तत्रेदं वृत्तं छायाग्रनाभिकं शङ्कुमस्तकस्पृष्टपरिधिकमधऊर्ध्वायितम्\Dn{} एवमन्यदप्येतच्छायाग्रनाभिकम् अधऊर्ध्वायितं तज्ज्योतिरूर्ध्वाग्रस्पृष्टपरिधिकं कल्पनीयम्\Dn{} तद्गतेनैकेन ज्ञातेनैतद्गतैस्त्रिभिरपि ज्ञातैः तद्गतेतरज्ञानोपायभूतगणितकर्मोक्तिप्रदर्शनायेदं क्षेत्रद्वयं कल्प्यते\DDn\,१४\DDn{}}
\ifSan\else\par\needspace{308pt}\fi
\HeadC{pG15}{15. The shadow in lamplight}{Verse 15}{The shadow in lamplight}{आर्या १५}{प्रदीपच्छाया}
\Row{Now that both figures have been shown, students should carry over for themselves the principle of the rule of three given in the rule for finding the differences between successive Sine differences. So he does not show that calculation here. Still, he wants us to see what is different when the Sun casts the shadow. So in the next verse he shows how to find it under the guise of finding the shadow cast by a lamp:}{एवं क्षेत्रद्वये प्रदर्शिते खण्डज्यान्तरानयनसूत्रदर्शितत्रैराशिकन्यायोऽत्रापि स्वयमेवातिदेश्यः शिष्यैरिति तत्कर्म न प्रदर्श्यते\Dn{} तथाप्यादित्यच्छायानयने यो विशेषः तत्स्फुरणं स्यादिति तदर्थं प्रदीपच्छायानयनच्छलेन तदानयनमुत्तरसूत्रेण प्रदर्शयति—}
\VerseA{\Lat{śaṅkuguṇaṃ śaṅkubhujāvivaraṃ śaṅkubhujayor viśeṣahṛtam\\\relax yal labdhaṃ sā chāyā jñeyā śaṅkoḥ svamūlād dhi}Multiply the distance between the gnomon and the base by the gnomon and divide by the difference between the gnomon and the base. What comes out is to be known as the gnomon’s shadow, from its own foot.}{शङ्कुगुणं शङ्कुभुजाविवरं शङ्कुभुजयोर्विशेषहृतम्\Dn{}\\ यल्लब्धं सा छाया ज्ञेया शङ्कोः स्वमूलाद्धि\DDn\,१५\DDn{}}
\Row{“Base” here means the lampstand. Take the horizontal length of the figure between the stand and the gnomon and multiply it by the gnomon. Divide by “the difference between the gnomon and the base,” that is, the difference in height between the top of the gnomon and the light. What comes out is the familiar shadow of the gnomon, “from its own foot.”}{इति\Dn{} भुजाशब्देन दीपस्तम्भ उक्तः\Dn{} तस्य च शङ्कोश्च यदन्तरालक्षेत्रं तिर्यगायतं तच्छङ्कुगुणं शङ्कुभुजयोर्विशेषेण शङ्कुमस्तकस्य ज्योतिषश्चोत्सेधान्तरेण हृतं कृत्वा यल्लब्धं सा हि शङ्कोः स्वमूलात् प्रवृत्ता छाया प्रसिद्धा\Dn{}}
\Row{\PrEn{G096}{92}\Mk{mG15.7}{198}{198}{0}{0}With the Sun, on the other hand, the shadow does not start from a point level with the foot of the great gnomon. That is the difference from the lampstand. Where does it start, then? It starts right at the horizon, at a point straight across from the side of the Earth. So in this case “the difference between the gnomon and the base” is the difference between the Earth’s radius in minutes and the great gnomon. It is not the difference between the 12-fingerbreadth gnomon and the great gnomon. That too comes out when the rule is put this way. That is the idea.}{आदित्यस्य पुनर्महाशङ्कुभूतलसमतिरश्चीनात् प्रदेशात् न प्रवृत्तेति दीपस्तम्भाद् विशेषः\Dn{} कुतस्तर्हि तस्याः प्रवृत्तिः\Dn{} भूपार्श्वसमतिरश्चीनात् क्षितिजप्रदेशादेव प्रवृत्ता\Dn{} \PrSa{G096}{92}ततस्तत्र शङ्कुभुजयोर्विशेषः कलात्मकस्य भूव्यासार्धस्य महाशङ्कोश्च विशेष एव\Dn{} न पुनर्द्वादशाङ्गुलशङ्कोः महाशङ्कोश्च विशेषः\Dn{} तदप्येतस्मिन्नुच्यमाने स्फुरतीति भावः\DDn\,१५\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pG16}{16. Two shadows, and the square of the hypotenuse}{Verse 16}{Two shadows, and the square of the hypotenuse}{आर्या १६}{छायाद्वयं कर्णवर्गश्च}
\Row{The same principle shows how, given any one of the distance from the lampstand to the shadow tip, the height of the stand, and the hypotenuse, you can find the other two. So the next verse sets out to find all three:}{तन्न्यायेन दीपस्तम्भच्छायाग्रविवरस्तम्भोत्सेधतत्कर्णानामन्यतमेन ज्ञातेनेतरानयनमेवं सिध्यतीति तेषां त्रयाणामप्यानयनायोत्तरसूत्रमारभ्यते—}
\VerseA{\Lat{chāyāguṇitaṃ chāyāgravivaram ūnena bhājitā koṭī\\\relax śaṅkuguṇā koṭī sā chāyābhaktā bhujā bhavati}Multiply the distance between the tips of the shadows by the shadow and divide by the difference: that is the upright. The upright, multiplied by the gnomon and divided by the shadow, is the base.}{छायागुणितं छायाग्रविवरमूनेन भाजिता कोटी\Dn{}\\ शङ्कुगुणा कोटी सा छायाभक्ता भुजा भवति\DDn\,१६\DDn{}}
\VerseA{\Lat{yaś caiva bhujāvargaḥ koṭīvargaś ca karṇavargaḥ saḥ}The square of the base plus the square of the upright is the square of the hypotenuse.}{यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः\Dn{}}
\Row{The three half-verses in āryā meter show how to find the upright, the base, and the hypotenuse, in that order. Set up a gnomon on level ground where the rays of a lamp or other light reach it. Run a string along the line of its shadow, and on that same line, well beyond the shadow tip, set up another gnomon of the same height. The first shadow is shorter and the second longer. Measure both shadows with the same measure you used for the gnomon and set down the two lengths somewhere. Remove the second gnomon. Use that same measure to measure the stretch of leveled ground from the first shadow tip to the second. For the first gnomon, multiply this distance between the tips of the shadows by the first shadow, then divide by the amount by which that shadow falls short of the second. That is, subtract the first shadow from the second and use what is left.}{इति\Dn{} आर्यार्धैस्त्रिभिः क्रमात् कोटिभुजाकर्णानामानयनं प्रदर्श्यते\Dn{} प्रदीपादे रश्मिगोचरे समीकृते भूतले एकं शङ्कुं स्थापयित्वा तच्छायामार्गेण सूत्रं नीत्वा तच्छायाग्राद् दूरत एव तन्मार्गेणेतरमपि तत्समानं शङ्कुं स्थापयेत्\Dn{} तत्र पूर्वस्य छायाल्पा द्वितीयस्य च महती\Dn{} तच्छायाद्वयं शङ्कुमापकेनैव प्रमाय क्वचिद्विन्यस्य द्वितीयं शङ्कुमुद्धृत्य पूर्वशङ्कोः छायाग्रात् प्रभृति द्वितीयशङ्कुच्छायाग्रान्तं भूभागं समीकृतमपि तेनैव मापकेन प्रमाय तच्छायाग्रविवरं प्रथमं प्रथमशङ्कुच्छायया गुणितं कृत्वा तस्य यो भागो द्वितीयच्छायाया ऊनः तेन\Dn{} प्रथमशङ्कुच्छायां द्वितीयशङ्कुच्छायायास्त्यक्त्वा शिष्टेनेत्यर्थः\Dn{}}
\Row{What comes out is the upright that spans the space between the first shadow tip and the lampstand. Find the upright from the tip of the second gnomon’s shadow to the stand in just the same way. That is how to find the upright. Multiply that upright by the gnomon and divide by the shadow belonging to it. The result is the “base,” the height of the lamp.}{तत्र यल्लब्धं सा कोटिः प्रथमच्छायाग्रदीपस्तम्भयोर्विवरावगाहिनी\Dn{} एवमेव द्वितीयशङ्कुच्छायाग्रात् प्रभृत्यपि स्तम्भान्तानेया\Dn{} एवं कोट्यानयनमुक्तम्\Dn{} सा कोटी शङ्कुगुणा स्वच्छायया भक्ता भुजा दीपोत्सेधश्च भवति\Dn{}}
\Row{And what is its hypotenuse? That is why he says, “The square of the base plus the square of the upright is the square of the hypotenuse.” But isn’t this a repetition? The square of the hypotenuse has already been given in “Add the square of the gnomon’s measure” and what follows. There is nothing wrong with that. The earlier verse is about the radius of the figure’s own circle. This one shows the reasoning that holds for every figure with a base, upright, and hypotenuse. So it is not a repetition.}{कः पुनरस्य कर्ण इत्यत आह—यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः स इति\Dn{} नन्विदं पुनरुक्तं शङ्कोः प्रमाणवर्गमित्यादिना कर्णवर्गस्योक्तत्वादिति चेत्\Dn{} नैष दोषः\Dn{} तत्सूत्रं स्ववृत्तविष्कम्भार्धपरम्, एतत्तु भुजाकोटिकर्णक्षेत्रेषु या सामान्यात्मिका युक्तिस्तत्प्रदर्शनपरमिति पौनरुक्त्याभावः\Dn{}}
\HeadD{The large and small figures}
\Row{\Mk{mG16.18}{199}{199}{0}{0}What is the reasoning here? To show it, put the gnomon you took away back where it was. Run a string for the hypotenuse from the point at the tip of its shadow, past the top of the gnomon, all the way to the tip of the lamp flame. Run a hypotenuse string from the first shadow tip in the same way. That string, the two lengths from the foot of the lampstand to the respective shadow tips, and the one lampstand make four quantities. The length of the gap between the shadow tips is a fifth quantity. So there are five quantities to set out in this figure with one triangle inside the other.}{का पुनरत्र युक्तिः\Dn{} तत्प्रदर्शनाय पूर्वमुद्धृतं शङ्कुं तत्रैव स्थापयित्वा तच्छायाग्राद् बिन्दोः प्रभृति तन्मस्तकप्रापि दीपज्वालाग्रान्तं कर्णसूत्रं कल्पयेत्\Dn{} एवं प्रथमच्छायाग्रात् प्रभृति च तत्कर्णसूत्रं, दीपस्तम्भमूलात् प्रभृति च तत्तच्छायाग्रान्तं, दीपस्तम्भश्चैक इत्येते चत्वारो राशयः\Dn{} छायाग्रविवरसङ्ख्यश्च पञ्चमो राशिः\Dn{} एवमस्मिन्नन्तर्गर्भक्षेत्रे पञ्च राशयः कल्प्याः\Dn{}}
\Row{\PrEn{G097}{93}Now draw another figure like it on the ground, but with a base the length of one of the gnomons you set up. How? Draw a line upward as long as the gnomon, then draw a line straight across from its foot, as long as the second gnomon’s shadow. On that line mark a point as far from the foot as the first shadow is long. Draw one line from that point and another from the tip of the second shadow, both to the top of the gnomon. This too is a figure with one triangle inside the other, of the same shape as the figure drawn before. The only difference is that this one is small and the other is large.}{एवं पुनरेतादृशं क्षेत्रं स्थापितशङ्कुतुल्यभुजकं भूतले लिखेत्\Dn{} \PrSa{G097}{93}कथम्\Dn{} स्थापितशङ्कुतुल्यामूर्ध्वायतां रेखां लिखित्वा द्वितीयशङ्कुच्छायातुल्यां रेखां शङ्कुमूलात् प्रभृति समतिरश्चीनां लिखेत्\Dn{} तस्यां शङ्कुमूलात् प्रथमच्छायातुल्ये प्रदेशे बिन्दुं कृत्वा तस्माद् द्वितीयच्छायाग्राच्च शङ्कुमस्तकप्रापिण्यौ रेखे कुर्यात्\Dn{} तदप्यन्तर्गर्भं पूर्वलिखितक्षेत्रतुल्याकारम्\Dn{} इदं पुनरल्पम् अन्यन्महदित्येव केवलं विशेषः\Dn{}}
\Row{Here again there are the gnomon, the two shadows, their two hypotenuses, and the gap between the shadow tips, making six quantities. But here they are all known. We know the gnomon and the two shadows because they match the lengths we measured. Subtract one shadow from the other to find the gap between their tips. Add the square of the gnomon to each of the two shadow squares and take the square roots to find the two hypotenuses.}{अत्रापि शङ्कुश्च छाये च तत्कर्णौ च छायाग्रविवरं चेति षड् राशयः सन्ति\Dn{} अत्र पुनस्ते सर्वेऽपि विदिताः\Dn{} शङ्कुश्च छाये च तत्तुल्यतया विदिताः\Dn{} छाययोर्विश्लेषं कृत्वा तद्विवरं च छाययोर्वर्गयोः शङ्कुवर्गं क्षिप्त्वा मूलीकृत्य तत्कर्णौ च ज्ञेयौ\Dn{}}
\Row{Once we know these, we can work out the quantities in the large figure too. We know the gap between the shadow tips in that figure from measurement. But the lamp is too far away for us to find the other quantities by measuring them. So all five must be found by calculation. The gap between the shadow tips is the only one we need to know, since in the small figure we know them all. The lengths stand in the same ratios to one another in the other figure too.}{एवं विदितैरेतैर्महाक्षेत्रगताश्च वेद्याः\Dn{} तत्र छायाग्रविवरं प्रमाय विदितम्\Dn{} अन्ये पुनरतिदूरत्वाद् दीपस्य प्रमाय ज्ञातुं न शक्याः\Dn{} तस्माद् गणितेनैव ते पञ्चापि वेदितव्याः\Dn{} एकेनैव छायाग्रविवरेण विदितेनाल्पक्षेत्रे सर्वेषां विदितत्वात्\Dn{} तद्वदेवान्यत्रापि मिथः परिमाणसंबन्धः\Dn{}}
\Row{\Mk{mG16.39}{0}{0}{52}{52}The gap between the tips in the large figure stands in a certain ratio to what the verse calls “the difference” in the small figure, the difference between the shadows. Each of the other five lengths in the large and small figures stands in that same ratio to its counterpart. So that is how the lengths of the two figures as wholes are related. And the gap between the shadow tips stands in the same relation to each of the other five quantities in the large figure as “the difference” does to the other five in the small one. Any two of the six quantities in the small figure are in the same ratio as the two in the corresponding positions in the large figure. So with all six known in the small figure and just one known in the other, the other five in the large figure can all be found by the rule of three alone. None of those five calculations needs a square root.}{यथा महाक्षेत्रे छायाग्रविवरस्याल्पक्षेत्रे छायाविवरस्योनशब्दोक्तस्य च मिथः सम्बन्धः, एवमेवान्येषामप्यल्पक्षेत्रगतानां महाक्षेत्रगतानां च पञ्चानां मिथः सम्बन्धः\Dn{} तस्मात् तयोः क्षेत्रयोः कृत्स्नयोरपि तथैव परिमाणतस्सम्बन्धः\Dn{} यथा पुनर्महाक्षेत्रगतस्य छायाग्रविवरस्य तद्गतैरन्यैः पञ्चभिः सम्बन्धः, एवमल्पक्षेत्रेऽप्यूनस्येतरैः पञ्चभिः सम्बन्धः\Dn{} यथा पुनरल्पक्षेत्रगतानां षण्णां द्वयोर्द्वयोः, एवं तत्स्थानगतयोर्महाक्षेत्रगतयोरपि द्वयोर्द्वयोः\Dn{} एवमल्पक्षेत्रगतैः षड्भिर्विदितैरन्येष्वेकेनैव च विदितेन तद्गता इतरे पञ्चापि त्रैराशिकेनैव ज्ञेयाः\Dn{} तत्र न कस्यचिदपि वर्गमूलापेक्षा\Dn{}}
\Row{\Mk{mG16.45}{200}{200}{0}{0}Here are the five applications of the rule of three. If the difference in the small figure gives the shorter upright, the shorter shadow, what shorter upright does the gap between the shadow tips give in the large figure? Again, if what he calls “the difference” in the small figure gives the longer upright, equal to the second gnomon’s shadow, what longer upright does the gap between the shadow tips give in the other figure? If the difference in the small figure gives a base equal to the gnomon, what base does the corresponding gap between shadow tips give in the other figure? If the difference in the small figure gives the shorter hypotenuse, equal to the sum of the squares of the shorter shadow and the gnomon, what shorter hypotenuse does the gap between the shadow tips give? And if the difference gives the longer hypotenuse, equal to the square root of the sum of the squares of the second shadow and the gnomon, what longer hypotenuse does the gap between the shadows give? All five can be found by the rule of three alone.}{तत्रैवं त्रैराशिकपञ्चकं—यद्यल्पक्षेत्रगतेनोनेनाल्पा कोटिरल्पच्छाया लभ्यते तदा महाक्षेत्रगतेन छायाग्रविवरेणाल्पा कोटी कियतीति, एवं यद्यल्पक्षेत्रगतेनोनशब्दोक्तेनैव महती कोटिर्द्वितीयशङ्कुच्छायातुल्या लभ्यते तदान्यस्मिन् क्षेत्रे छायाग्रविवरेण कियती लभ्या, तथाल्पक्षेत्रे ऊनेन शङ्कुतुल्यो भुजो लब्धः अन्यक्षेत्रे तत्स्थानीयेन छायाग्रविवरेण कियान् भुजो लभ्यः, एवमल्पक्षेत्रगतेनोनेनाल्पच्छायाशङ्कुवर्गयोगतुल्योऽल्पः कर्णो लभ्यः तदा छायाग्रविवरेणाल्पः कर्णः कियान् लभ्य इति, तथैवोनेन द्वितीयच्छायाशङ्कुवर्गयोगमूलतुल्यः कर्णो महाँल्लभ्यः तदा छायाविवरेण महान् कर्णः कियान् लभ्य इत्येते सर्वेऽपि त्रैराशिकेनैव ज्ञातुं शक्याः\Dn{}}
\Row{\PrEn{G098}{94}The two hypotenuses can also be found by taking the square root of the sum of the squares of their respective bases and uprights. This is the place, then, to show the reasoning behind taking the square root of a sum of squares when two of the base, upright, and hypotenuse are known and we want the third. That is what this verse is here to show. The two hypotenuses are already established by the rule of three alone, so it follows that the verse is not meant to find those in particular.}{\PrSa{G098}{94}कर्णौ पुनस्तत्तद्भुजाकोटिवर्गयोगमूलेन च वेद्यावित्यवसरप्राप्ता भुजाकोटिकर्णेषु ज्ञातयोर्द्वयोर्द्वयोरितरज्ञानार्थं क्रियमाणस्य वर्गयोगमूलीकरणस्य युक्तिरत्रैव प्रदर्श्येति तत्प्रदर्शनपरतैवास्य सूत्रस्य\Dn{} कर्णयोस्त्रैराशिकेनैव सिद्धत्वात् न तत्परत्वमिति सिद्धम्\Dn{}}
\HeadD{Why the figures are similar}
\Row{But how do we know that the large and small figures have the same shape? It is only once that is settled that we can tell how one serves as a sign of the other. The difference in shape is easy enough to see. Take the smaller triangle nested in the large figure. It is certainly not the same shape as the larger triangle there, because their widths differ. They have the same base, but their uprights differ. And so do their hypotenuses. With one side equal and the other two different, the shapes differ. That is also why you cannot use the rule of three to go from the quantities in one of those triangles to the quantities in the other. So in each of the two figures the inner triangle and the outer triangle are of different shapes.}{कथं पुनरनयोर्महाक्षेत्राल्पक्षेत्रयोः परस्परतुल्याकारत्वं निर्णीतं, येन निर्णीतेन तयोर्लिङ्गलिङ्गिभावो निर्णीयते\Dn{} अतुल्याकारत्वं हि सुगममेवानयोः\Dn{} यन्महाक्षेत्रे तदन्तर्गर्भितमल्पं त्र्यश्रं तस्य च महतश्च तावन्नानाकारत्वमेव, यतस्तत्र विस्तृतिभेदाद् भेदः\Dn{} तुल्या ह्युभयोर्भुजा, कोटी तु भिद्येते\Dn{} अत एव कर्णौ च\Dn{} एकस्य तुल्यत्वेऽन्ययोर्भेदाद्धि आकारभेदः स्यात्\Dn{} अत एव च द्वयोः क्षेत्रगतानां परस्परं त्रैराशिकयोग्यत्वाभावश्च\Dn{} तस्मादत्रोभयोः क्षेत्रयोरप्यन्तस्त्र्यश्रस्य बहिस्त्र्यश्रस्य च परस्परमाकारभेदः सिद्धः\Dn{}}
\Row{But the two inner triangles, one in each figure, do have the same shape. The inner triangle in the small figure is simply a part of the smaller triangle in the large figure. Look where the top of the corresponding gnomon touches the shorter hypotenuse in the large figure. Below that point is a triangle with the gnomon and its shadow as base and upright, and with a piece of that hypotenuse as its hypotenuse. It is part of the whole triangle. The figure above it is another part. These two parts have the same shape too.}{एतयोः क्षेत्रयोरुभयोरप्यन्तस्त्र्यश्रयोः परस्परं तुल्याकारत्वमस्त्येव, यतो महाक्षेत्रगतस्याल्पत्र्यश्रस्यैकदेश एवाल्पक्षेत्रगतान्तस्त्र्यश्रम्\Dn{} महाक्षेत्रस्याल्पकर्णे यत्र स्वशङ्क्वग्रं स्पृशति तदधोगतं तच्छङ्कुच्छायाभुजाकोटिकं तत्कर्णैकदेशकर्णं तस्य कृत्स्नस्य त्र्यश्रस्यांश एव\Dn{} तदूर्ध्वगतं क्षेत्रमन्योंऽशः\Dn{} तयोरुभयोरप्याकारसाम्यं स्यात्\Dn{}}
\Row{But those two pieces do not cover the whole inner triangle. There is still another piece left, a rectangle with the gnomon as its base. The triangle with the gnomon as its base makes up the other piece, as against the upper piece, only if you include that rectangle with it. The cut runs straight across from the top of the gnomon. That divides the figure into just two pieces. So the two pieces are not of the same shape: the upper one is a triangle, and the other is an irregular quadrilateral.}{नन्वेताभ्यामेव खण्डाभ्याम् अन्तस्त्र्यश्रं कृत्स्नं न व्याप्तम् अवशिष्टोऽपि कश्चिदंश आयतचतुरश्रशङ्कुभुजकोऽवशिष्यते\Dn{} तत्सहितस्यैव शङ्कुभुजकत्र्यश्रस्योर्ध्वगतखण्डापेक्षयेतरखण्डत्वम्\Dn{} शङ्कुमस्तकात् प्रभृति तिर्यक् छिद्यते\Dn{} तेन द्विधैव विभज्यते क्षेत्रम्\Dn{} तत उभयोर्न तुल्याकारत्वं, यत ऊर्ध्वगतं त्र्यश्रम् अन्यद् विषमचतुरश्रम्\Dn{}}
\Row{Let those be different in shape. What does that have to do with the two triangles? Does that make the lower triangle, the one with the gnomon as its base, any less the same shape as the upper triangle, whose upright is the distance between the gnomon and the base? The third piece, with a side as long as the gnomon and an upright equal to the difference between the uprights, is of no use here. If we wanted the area of the whole triangle, we could not leave that piece out. But it is of no use just now, so leave it aside. To prove the rule of three, though, imagine a number of figures inside the hypotenuse, each with an upright one unit long and the base that goes with it. That is why the rule of three was shown earlier with the example of the toothed edge of a saw. Keep all of that in mind here.}{तयोराकारभेदोऽस्तु तेन किं त्र्यश्रयोरायातम्\Dn{} तथापि शङ्कुभुजकस्येतरत्र्यश्रस्याधोगतस्योर्ध्वगतस्य च शङ्कुभुजाविवरकोटिकस्य किं तुल्याकारत्वं हीयते\Dn{} यः पुनस्तृतीयः खण्डः शङ्कुतुल्यबाहुः कोट्यन्तरतुल्यकोटिः स पुनरत्र नोपयोगी\Dn{} अत्र त्र्यश्रस्य कृत्स्नस्य फलज्ञाने स खण्डो नोपेक्षणीयः\Dn{} इदानीं तूपयोगाभावादुपेक्षणीय एव\Dn{} त्रैराशिकोपपत्तौ पुनः कर्णान्तर्भागे एकैककोटिकं तदुचितभुजमनेकं क्षेत्रं कल्पनीयम्\Dn{} अत एव क्रकचधारादृष्टान्तेन पूर्वं तत् त्रैराशिकं प्रदर्शितम्\Dn{} तत्सर्वमत्रानुसन्धेयम्\Dn{}}
\Row{\PrEn{G099}{95}So the two triangles inside the inner triangle, marked off at the top of the gnomon, really are of the same shape. That is why the rule of three works in “Multiply the distance between the gnomon and the base by the gnomon.” Take the piece of lampstand above the gnomon, which belongs to the upper figure. Whatever fraction of it the distance between the gnomon and the base is, the shadow is that same fraction of the gnomon, with the same numerator and the same denominator. The relation is of this kind everywhere. It is just this sort of relation between the wish and the measure that makes the rule of three work here.}{तस्मादत्रान्तस्त्र्यश्रगतयोः शङ्कुमस्तकपरिच्छिन्नयोस्तुल्याकारत्वमस्त्येव\Dn{} अत एव शङ्कुगुणं शङ्कुभुजाविवरमित्येतत्रैराशिकं प्रवर्तते\Dn{} तत्रोर्ध्वगतक्षेत्रस्य शङ्कोरतिरिक्तो यो दीपस्तम्भस्य खण्डः तस्य यावच्छेदस्य यावन्तोंऽशाः शङ्कुभुजाविवरं शङ्कोरपि तावच्छेदस्य तावन्तोंऽशाः छाया\Dn{} \PrSa{G099}{95}सर्वत्रैवंरूप एव सम्बन्धः\Dn{} एवम्भूत एव सम्बन्ध इहेच्छाप्रमाणयोस्त्रैराशिकोपयोगी\Dn{}}
\Row{\Mk{mG16.78}{201}{201}{0}{0}When two quantities stand in a fixed relation that we know, the rule of three is simply inferring how large one is from knowing how large the other is. That is what is hinted at in the verse that sums up the settled view on how an invariable connection is established, the one beginning “If a thing of a given kind.” The same relation holds between the entire triangle in the large figure, which we laid out with a triangle inside it and which reaches the farther shadow tip, and the triangle made by the farther gnomon, its shadow, and its hypotenuse, which is part of it. Once that relation has been established between the small triangles and the large ones, the rule of three is justified.}{ज्ञातनियमेन नियतपरिमाणयोः परिमाणविशिष्टतया ज्ञातेनान्यतरेणान्यतरस्यापि परिमाणविशिष्टस्यानुमानमेव हि त्रैराशिकम्\Dn{} एतदेव यो यथा नियत इत्यादिना व्याप्तिनिर्णयगतेन सिद्धान्तसंक्षेपपद्येन सूचितम्\Dn{} एवमेव महाक्षेत्रस्यान्तर्गर्भतया कल्पितस्य कृत्स्नस्य विप्रकृष्टच्छायान्तस्य क्षेत्रस्य विप्रकृष्टशङ्कुच्छायाकर्णक्षेत्रस्य तदंशभूतस्यापि मिथः संबन्धः\Dn{} एवम्भूते संबन्धेऽल्पयोर्महतोश्च निर्णीते एतत्त्रैराशिकं युज्यत इति सिद्धम्\Dn{}}
\HeadD{Two ways to use shadows}
\Row{So this is how the author of the verse means us to state the rule of three when we want the upright that reaches the farther shadow tip: “The difference gives a distance equal to the gap between the tips of the shadows. What distance does the longer shadow give?” It is just the same for the upright that reaches the first shadow tip. This is the only difference: “The difference gives the gap between the shadow tips. What distance does the shorter shadow of the nearer gnomon give?”}{अतः सूत्रकारेण विवक्षिता त्रैराशिकवाचोयुक्तिरीदृशी—ऊनेन छायाग्रविवरतुल्यो विप्रकर्षो लब्धः, कियान् पुनर्महत्या छायया लभ्य इति विप्रकृष्टच्छायाग्रान्तायाः कोट्या आनयने\Dn{} प्रथमच्छायाग्रान्ताया अप्येवमेव\Dn{} इयानेव विशेषः\Dn{} ऊनेन छायाग्रविवरं लब्धं सन्निकृष्टशङ्कुच्छायाह्रासेन कियदिति\Dn{}}
\Row{Here is what he has in mind when he says “by the difference.” If a gnomon is lower than the lamp, its shadow is shorter or longer according as it stands nearer to or farther from the point below the lamp. If the gnomon is taller than the lampstand, though, its shadow does not end on the ground. It ends up on the roof of a building or some such surface. If that surface is level, the rule of three still works there. It is because the rays spread in straight lines that you can find the shadow in every case.}{ऊनेनेति वदतोऽयमभिप्रायः—दीपस्य योऽधोगतो भागस्तत्सन्निकर्षविप्रकर्षवशात् शङ्कोर्दीपोत्सेधाद् अल्पोत्सेधस्य छायाया ह्रासवृद्धी\Dn{} दीपस्तम्भादधिकोत्सेधस्य पुनः शङ्कोर्भूमौ न पर्यवस्यति प्रासादादितल एव तत्पर्यवसानम्\Dn{} तत्रापि समीकृते तत्तले त्रैराशिकं प्रवर्तत एव\Dn{} रश्मीनां प्रसरतामृजुत्वादेव सर्वत्र छायाया ज्ञेयत्वम्\Dn{}}
\Row{\Mk{mG16.90}{0}{0}{53}{53}The base and upright for the lamp can be found not just from the gap between the shadow tips but from the distance between the gnomons as well. If the nearer gnomon’s shadow falls short of the farther one’s by this much, the gnomon with the shorter shadow is this far from the other. Now if the difference is the entire length of the long shadow, so that the other shadow is zero, how far is that gnomon from the other one? The two distances between gnomon and base can be found by the rule of three in this way too. So there can be seven applications of the rule of three to the large figure. Measure the gap between the shadow tips and the distance between the gnomons with the same measure, the one in the gnomon’s fingerbreadths. Those two distances are the wishes. So there are nine quantities in all.}{इह न केवलं छायाग्रविवरेणैव दीपसंबन्धिभुजाकोटी ज्ञेये, शङ्कुविवरेणापि\Dn{} दीपाद् विप्रकृष्टस्य छायापरिमाणात् सन्निकृष्टशङ्कुच्छायापरिमाणे एतावता न्यूने, अल्पच्छायाशङ्कुरितरस्माद् एतावता विप्रकृष्टः, महत्या छायया कृत्स्नयापि शून्यभूतायामन्यस्यां छायायां तच्छङ्कोरितरस्मात् कियान् विप्रकर्ष इति शङ्कुभुजाविवरे अपि द्वे त्रैराशिकेनैवानेये\Dn{} अतोऽत्र महाक्षेत्रविषयाणि सप्त त्रैराशिकानि स्युः\Dn{} छायाग्रविवरं शङ्कुविवरं च शङ्क्वङ्गुलमितेन मापकेनैव प्रमाय ज्ञेये\Dn{} ते द्वे विवरे इच्छाराशी\Dn{} एवं तत्र नव राशयः सन्ति\Dn{}}
\Row{\PrEn{G100}{96}With the distance between the shadow tips as one wish and the distance between the gnomons as the other, we get the two pairs of distances to the base, from the gnomons and from the shadow tips. Even with the same wish and the same measure in both applications of the rule of three, the fruit of the wish differs just because the fruit differs. The distance between the gnomons falls short of the gap between the shadow tips by the same fraction by which a gnomon’s distance from the base falls short of its shadow tip’s distance from the base. That too is established by “Multiply the distance between the gnomon and the base by the gnomon.” So there is nothing wrong with either of the two applications of the rule of three for the distances between the gnomons and the base.}{तत्र छायाग्रविवरेणेच्छाभूतेन शङ्कोः परस्परं विवरेणेच्छात्मकेन द्वे अपि शङ्कुभुजाविवरे छायाग्रभुजाविवरे च\Dn{} त्रैराशिकयोरिच्छाप्रमाणयोस्तुल्यत्वेऽपि फलभेदादेवेच्छाफलभेदः\Dn{} छायाग्रविवराद् यावता शङ्कुविवरस्य ह्रासः तावतैवांशेन छायाग्रभुजाविवरात् शङ्कुभुजाविवरस्यापि ह्रास इत्येतदपि ‘शङ्कुगुणं शङ्कुभुजाविवरमि’त्यनेनैव सिद्धम्\Dn{} \PrSa{G100}{96}तेन शङ्कुभुजाविवरविषयत्रैराशिकद्वयमनवद्यमिति\Dn{}}
\HeadD{The square on the hypotenuse}
\Row{Now for the proof of “The square of the base plus the square of the upright is the square of the hypotenuse.” Here is what spells it out:}{अथ यश्चैव भुजावर्ग इत्यस्योपपत्तिः प्रदर्श्यते\Dn{} एतद्विवरणभूतं हि,}
\VerseQ{From the square of the sum subtract the sum of the squares. Half of what is left is the product of the two factors.}{“सम्पर्कस्य हि वर्गाद् विशोधयेदेव वर्गसम्पर्कम्\Dn{}\\ यत्तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम्\DDn{}}
\VerseQ{Multiply the product by the square of 2, add the square of the difference between the two, and take the root. Add the difference, subtract the difference, and halve: those are the two factors. \Src{\emph{Āryabhaṭīya} 2.23–24}}{द्विकृतिगुणात् संवर्गाद् द्व्यन्तरवर्गेण संयुतान्मूलम्\Dn{}\\ अन्तरयुक्तं हीनं तद् गुणकारद्वयं दलितम्\DDn{}”}
\Row{Those are the two rules. How do they explain it? The “square of the sum” means the square of the sum of the base and upright. It is the area of the figure whose four sides each equal the base and upright together. What you take out of it is the “sum of the squares,” a square figure whose area is that sum. The rule beginning “The square of the base” tells us that this is a square whose sides equal the hypotenuse. But where do we put this square that is to be taken from the square of the sum?}{इति सूत्रद्वयम्\Dn{} कथम्\Dn{} सम्पर्कस्य भुजाकोट्योर्योगस्य यो वर्गः, यस्य क्षेत्रस्य भुजाकोटियोगतुल्याश्चत्वारो बाहवः तत्फलं हि तद्योगवर्गः, तस्माद् वर्गसम्पर्कं वर्गसम्पर्कफलात्मकं चतुरश्रं क्षेत्रम्\Dn{} कर्णतुल्यबाहुकं समचतुरश्रं क्षेत्रमित्येतद् यश्चैवेत्यादि सूत्रेणोक्तम्\Dn{} तत्क्षेत्रं पुनरत्र क्व वा कल्प्यते यत्सम्पर्कवर्गात् त्याज्यम्\Dn{}}
\Row{To show where, take the figure with sides as long as the base and upright together. Starting at the southeast corner, go north along the east side by the length of the base belonging to the hypotenuse we want to find, and mark a point. Mark a point at the same distance from the northeast corner along the north side, at a base’s length from the northwest corner along the west side, and the same distance from the southwest corner along the south side. The other part of each of the four sides is then equal to the upright belonging to the hypotenuse we want.}{तत्प्रदर्शनाय भुजाकोटिसंयोगतुल्यबाहुक्षेत्रस्याग्नेयकोणादुत्तरतः प्राग्बाहौ जिज्ञासितकर्णभुजातुल्यान्तरे बिन्दुं कुर्यात्\Dn{} एवमीशकोणात् प्रभृत्युत्तरबाहौ तावदन्तरे, वायुकोणात् प्रभृति पश्चिमबाहावपि भुजान्तरे, नैर्ऋत्तादपि याम्यबाहौ तावदन्तरे\Dn{} एवं चतुर्णां बाहूनामितरखण्डा जिज्ञासितकर्णकोटितुल्याः\Dn{}}
\Row{Start at the point on the south side, one upright’s length west of the southeast corner, and draw a line from there to the point on the east side. Draw another from there to the point on the north side. Then draw to the point on the west side, and from there back to the point on the south side. This makes a figure in the middle with four sides as long as the hypotenuse we want to find. The two rules that explain it show the division into what is outside that figure and what is inside. The first shows the square inside, the other the four triangles around it. Those are precisely the triangles of base, upright, and hypotenuse in which we are looking for the hypotenuse.}{तत्राग्निकोणात् प्रत्यग्याम्यबाहौ कोटितुल्यान्तरे यो बिन्दुः तत आरभ्य प्राक्सूत्रगतबिन्द्वन्तां रेखां लिखेत्\Dn{} ततःप्रभृत्युत्तरबाहुबिन्द्वन्तां च\Dn{} ततः प्रत्यग्बिन्द्वग्रां पुनर्याम्यबिन्द्वन्तां च\Dn{} एवं कृते तत्क्षेत्रमध्ये जिज्ञासितकर्णतुल्यचतुर्बाहुकं क्षेत्रं यदुत्पन्नं तद्बहिर्भागोऽन्तर्भागश्च विभज्य प्रदर्श्यत एतद्विवरणसूत्राभ्याम्\Dn{} तत्र प्रथमेनान्तर्गतं चतुरश्रं क्षेत्रमितरेण चत्वारि त्र्यश्राणि परितः स्थितानि\Dn{} तान्येव भुजाकोटिकर्णक्षेत्राणि, यत्र कर्णो जिज्ञास्यते\Dn{}}
\Row{\PrEn{G101}{97}\Mk{mG16.118}{202}{202}{0}{0}The square inside needs to be divided up again. How? Each of the triangles around it is half a rectangle. Divide the interior so you can see the other halves needed to make those triangles into rectangles. Do it like this: from the point on the east side draw a line west as long as its upright. Likewise, from the north point draw south, from the west point draw east, and from the south point draw north. The ends of the lines will meet. In the middle there will then be another square, with sides equal to the difference between the base and the upright. That is how to cut up the figure.}{अन्तर्गतस्य चतुरश्रस्य पुनरपि विभागः कार्यः\Dn{} कथम्\Dn{} यानि परितस्त्र्यश्राणि तान्यर्धायतानि\Dn{} तेषामायतचतुरश्रत्वाय यानीतरार्धान्यपेक्षितानि तानि यथा दृश्यानि स्युस्तथैव विभागः कार्यः\Dn{} तद्यथा—प्राग्बाहुगतबिन्दोः प्रत्यगायता तत्कोटितुल्या रेखा लेख्या\Dn{} एवमुत्तरबिन्दोर्याम्यायता प्रत्यग्बिन्दोः पूर्वायता याम्यबिन्दोरुदगायता च\Dn{} \PrSa{G101}{97}तथा सति तेषामग्राणि संहितानि स्युः\Dn{} तेनैव तदन्तर्भागे भुजाकोट्यन्तरतुल्यबाहुकमपि समचतुरश्रं क्षेत्रं स्यात्\Dn{} इति क्षेत्रच्छेदः\Dn{}}
\HeadD{What the two rules show}
\Row{With the figure laid out like this, he gives the two rules that begin “From the square of the sum.” Cut the central square with sides equal to the hypotenuse we are looking for out of the square of the sum, and draw it separately. Now look at what is left and what has been taken out. What is left has four half-rectangles. What has been taken out has four like them and a square with sides equal to the difference between the base and upright, making five pieces in all. “Half of what is left”: when he says to subtract, it is always what remains that is meant. Half of what remains is two half-rectangles. Join them along their hypotenuses, with the ends reversed. That makes one complete rectangle. Its width equals the base. Its length equals the upright. Know that to be the “product” of the base and the upright.}{एवं स्थिते सूत्रद्वयमारभ्यते सम्पर्कस्य हि वर्गादित्यादि\Dn{} तस्मात् सम्पर्कवर्गक्षेत्रान्मध्यगते जिज्ञासितकर्णचतुर्बाहुके उद्धृत्यान्यत्र लिखिते यच्छिष्टमुद्धृतं च तत्र शिष्टं यत् तत्र ह्यर्धायतचतुरश्राणि चत्वारि सन्ति, उद्धृते तानि च भुजाकोट्यन्तरचतुरश्रबाहुकं चेति पञ्च खण्डास्तदवयवभूताः स्युः\Dn{} यत्तस्य भवत्यर्धं, विशोधन उक्ते शिष्टस्य हि सर्वत्र ग्रहणमिति शिष्टस्य यदर्धं, ते द्वे अर्धायतचतुरश्रक्षेत्रे\Dn{} तस्मिन् संश्लिष्टकर्णे व्यत्यस्ताग्रे संयोजयेत्\Dn{} तदैकमायतचतुरश्रं पूर्णं स्यात्\Dn{} तस्य विस्तारो भुजातुल्यः\Dn{} आयामश्च कोटितुल्यः\Dn{} तत् तयोर्भुजाकोट्योः संवर्गं विद्यात्\Dn{}}
\Row{He calls them both “factors” because in taking the product either of them can serve as the multiplier. The two quantities meant here are the base and the upright, and it is their sum that he calls the “sum.” Do the same with the other half. The rectangle that comes of putting the two triangles together has an area equal to the product of the base and the upright. For its width and length match those two. So when the sum of the squares is subtracted from the square of the sum, what is left equals twice the product.}{उभयोरपि गुणकारत्वोक्तिरभ्यास उभयोरपि गुणकारत्वसम्भवात्\Dn{} भुजाकोटी इह राशी विवक्षितौ\Dn{} ययोः सम्पर्कश्च सम्पर्क उक्तः\Dn{} एवमन्यस्मिन्नर्धेऽपि\Dn{} एवं त्र्यश्रक्षेत्रयोरेकीकृतयोरप्यायतचतुरश्रं यदुत्पद्यते तत्फलमपि भुजाकोट्यभ्यासतुल्यम्\Dn{} तद्विस्तारायामयोरपि तत्तुल्यत्वात्\Dn{} एवं योगवर्गाद् वर्गयोगे विशोधिते द्विघ्नघाततुल्यं शिष्टम्\Dn{}}
\Row{The other square, the one with sides equal to the hypotenuse, can also be made to yield two such rectangles, since it too contains four triangles of the same size as those. But that is not all it contains. There is also a square in the middle with sides equal to the difference between the base and upright. That gives the division into five pieces. The two rules make all this clear. The first deals with the four pieces, the second with the five pieces, or with the figure as a whole.}{अन्येन कर्णबाहुकचतुरश्रेणाप्येवंभूतमायतचतुरश्रद्वयमुत्पादयितुं शक्यं, यतस्तत्रापि तावन्त्येव चत्वारि त्र्यश्राणि सन्ति\Dn{} न पुनस्तान्येव तत्र सन्ति, ततोऽतिरिक्तं भुजाकोट्यन्तरबाहुचतुर्भुजं तन्मध्यगतमपि विद्यते\Dn{} एवं तस्य पञ्चखण्डत्वमुक्तम्\Dn{} एतत्सर्वं द्वाभ्यां सूत्राभ्यां विस्पष्टीक्रियते\Dn{} तत्र पूर्वसूत्रं चतुःखण्डविषयम् उत्तरसूत्रं पञ्चखण्डविषयं कृत्स्नविषयं वा\Dn{}}
\Row{\PrEn{G102}{98}For, you see, in “Multiply the product by the square of 2,” the “product” is each single rectangle. The words “A square is a figure with four equal sides” themselves also establish that the product is a rectangle. That is why he says, “In all figures, work out the two sides. The area is their product.” So “by the square of 2” means multiplied by 4, the square of 2. What else does he say to do to it? “Add the square of the difference between the two”: add the square of the difference between the base and upright and take the square root. Write down the root twice, add the difference between the base and upright to one copy, and subtract it from the other. Halve both: those are the two “factors,” the base and the upright. This is how you tell them apart: adding and halving gives the larger, subtracting and halving gives the smaller.}{तथाहि—द्विकृतिगुणात् संवर्गात् संवर्ग एकैकमायतचतुरश्रम्\Dn{} वर्गः समचतुरश्र इत्यनेनैव संवर्ग आयतचतुरश्र इत्यपि सिद्धम्\Dn{} अत उक्तं ‘सर्वेषां क्षेत्राणां प्रसाध्य पार्श्वे फलं तदभ्यासइति\Dn{} तस्माद् द्विकृतिगुणाद् द्वयोः कृत्या चतुःसङ्ख्यया गुणितात्\Dn{} पुनरपि किंविशिष्टात्\Dn{} द्व्यन्तरवर्गेण संयुताद् द्वयोर्भुजाकोट्योरन्तरस्य वर्गेण संयुताद् यन्मूलं लभ्यते तत् प्रतिराश्यैकस्मिन् भुजाकोट्यन्तरं योजयेद् इतरस्माद् विशोधयेत्\Dn{} तद् द्वयं दलितं गुणकारद्वयं स्याद् भुजाकोटी स्याताम्\Dn{} \PrSa{G102}{98}संयोज्यार्धीकृतं तयोर्महती वियोज्य चार्धीकृतमल्पेति विभागः\Dn{}}
\Row{What this says is that if you multiply the product of two quantities by 4 and add the square of their difference, the square root is the sum of those two quantities. So there are four products and one square of the difference in the square of the sum: five pieces. Take away two of the products, and the other three pieces equal the sum of the squares. That is why Bhāskara says:}{एतदुक्तं भवति\Dn{} ययो राश्योः संवर्गश्चतुर्भिर्गुणितस्तयोरेवान्तरवर्गेण संयुक्तश्च तन्मूलं तयोरेव राश्योः सम्पर्कः स्यात्\Dn{} तस्माद् योगवर्गे घाताश्चत्वारः सन्ति अन्तरवर्गश्चैक इति पञ्चखण्डाः\Dn{} तत्र घातद्वयं विनान्यत् त्रयं वर्गयोगतुल्यम्\Dn{} अत एवाह भास्करः—}
\VerseQ{Add the square of the difference of two quantities to twice their product. That is how you get the sum of their squares. \Src{\emph{Līlāvatī}}}{“राश्योरन्तरवर्गेण द्विघ्ने घाते युते तयोः\Dn{}\\ वर्गयोगो भवेदेवम्”}
\Row{That also establishes how to square a quantity by splitting it into parts. And where does he say this? Not in the section on squaring. It comes at the beginning of his treatment of measuring figures, right after he shows how to calculate the base, upright, and hypotenuse. For this is the order of the text:}{इति\Dn{} अनेनैव खण्डयित्वा वर्गीकरणमपि सिद्धम्\Dn{} क्व पुनरिदमुक्तम्\Dn{} न तावद् वर्गपरिकर्मणि\Dn{} इदं हि क्षेत्रव्यवहारादौ भुजाकोटिकर्णविषयगणितप्रदर्शनानन्तरम्\Dn{} एवं ह्यत्र पाठक्रमः—}
\VerseQ{Given any side, the other side that runs at right angles to it … \Src{\emph{Līlāvatī}}}{“इष्टाद् बाहोर्यत् स्यात् तत्समतिर्यग्दिशीतरो बाहुः\Dn{}”}
\Row{This comes right after the passage beginning with those words. That itself hints that the rule is meant to show the reasoning behind the calculation of the base, upright, and hypotenuse.}{इत्यस्यानन्तरमेतत् पठ्यते\Dn{} अतएव भुजाकोटिकर्णयुक्तिप्रदर्शनपरत्वमप्यस्य सूचितम्\Dn{}}
\HeadD{Putting the squares back together}
\Row{Now cut the product rectangle along its diagonal. Set down a square for the square of the difference, and fit four half-rectangles around it. How? Take one side of that square and fit it to an equal stretch of a triangle’s longer leg, starting where it meets the shorter leg. Then put the point where another triangle’s base and upright meet at the next corner of the square, and fit that triangle to the first one. The whole second side of this triangle will then be joined to the piece that extends beyond the square of the difference. The second side of the square will be joined to an equal stretch of this triangle’s upright, starting from where its base and upright meet. Fit the whole corresponding part of the third triangle to the part of the second triangle’s upright that extends beyond the square of the difference. Then fit the extra stretch of the third to a side of the fourth, and make a square with the hypotenuse we want as its side. That is how you can use the entire sum of the squares to make a square whose side is the hypotenuse you are looking for.}{तत्र घातक्षेत्रं कर्णानुसारेण छित्त्वान्तरवर्गक्षेत्रं चतुरश्रात्मकं क्वचित् कृत्वा तस्मिंश्चत्वार्यर्धायतचतुरश्रक्षेत्राणि संयोजयेत्\Dn{} कथम्\Dn{} तस्यैकतमबाहुना द्राघीयसो बाहोरल्पबाहुना योगात् प्रभृति तावत्प्रदेशं संश्लिष्टं कृत्वा पुनरन्यस्य त्र्यश्रस्य भुजाकोटियोगप्रदेशं तत्कोणे कृत्वा संश्लिष्टं कुर्यात्\Dn{} तथा सत्यन्तरचतुरश्रातिरिक्तेन खण्डेनास्य द्वितीयबाहुः कृत्स्नः संश्लिष्टः स्यात्\Dn{} तस्य चतुरश्रस्य द्वितीयं पार्श्वमस्य भुजाकोटियोगात् प्रभृति तत्तुल्येन कोट्यवयवेन संश्लिष्टं स्यात्\Dn{} तस्य द्वितीयस्य कोट्या अन्तरचतुरश्रातिरिक्तो यो भागस्तेन सह तृतीयस्य भागं कार्त्स्न्येनाभिसन्धाय तृतीयस्याप्यतिरिक्तप्रदेशेन चतुर्थस्य बाहुं सन्धाय जिज्ञासितकर्णबाहुं चतुरश्रं कुर्यात्\Dn{} तथा सति वर्गयोगेन कृत्स्नेन ज्ञेयकर्णबाहुं चतुरश्रमेवं कुर्यादिति भावः\Dn{}}
\Row{\PrEn{G103}{99}\Mk{mG16.177}{203}{203}{0}{0}But how do you get two products and the square of the difference out of the square on the base and the square on the upright? Bring a corner of each square together so the squares touch. On the larger square, look at the piece of the side beyond the part that touches the shorter side. Starting from the corner at the far end of that piece, mark a point on the other side too, at a distance equal to the difference between the base and the upright. Use a fish between the two points to stretch a string across the inside of the figure. Cut the larger square along the string and set the outer piece aside. That piece will be a rectangle with the base and upright for its length and width.}{कथं पुनर्भुजातुल्यचतुरश्रेण कोटितुल्यचतुरश्रेण च घातद्वयमन्तरवर्गश्चोत्पाद्येते\Dn{} तदपि कोटिचतुर्बाहुकस्य भुजाचतुर्बाहुकस्य च कोणद्वयं संयोज्य श्लिष्टं कृत्वा तत्र महतश्चतुरश्रस्याल्पबाहुसंश्लिष्टभागादितरः खण्डो यस्तदग्रकोणात् प्रभृत्यपरपार्श्वेऽपि भुजाकोट्यन्तरभागे बिन्दुं कृत्वा बिन्दुमध्यमत्स्येन क्षेत्रान्तः सूत्रं प्रसारयेत्\Dn{} \PrSa{G103}{99}तन्मार्गेण महच्चतुरश्रं छित्त्वा तद्बहिर्भागं पृथक् कुर्यात्\Dn{} तद् भुजाकोट्यायामविस्तारमायतचतुरश्रं स्यात्\Dn{}}
\Row{\Mk{mG16.181}{204}{204}{0}{0}The other piece is neither a rectangle nor a square. It has a projection, so it has five sides. Cut the projection off and the rectangle left will match the other one. The projection you have cut off has four sides, each equal to the difference between the base and the upright. So there are two rectangles, each equal to the product. The third piece is a square with the difference as its side. That is the idea.}{तदितरभागो यः तस्य पुनर्नायतचतुरश्रत्वं नापि समचतुरश्रत्वम्\Dn{} शिखरसद्भावात् पञ्चबाहुकमेव तत्\Dn{} तच्छिखरे छिन्ने आयतचतुरश्रमितरतुल्यं स्यात्\Dn{} छिन्नः शिखरभागश्च भुजाकोट्यन्तरचतुर्बाहुः\Dn{} एवमायतचतुरश्रे द्वे घाततुल्ये\Dn{} तृतीयमन्तरबाहुचतुरश्रमिति भावः\Dn{}}
\HeadD{Finding any one of the three}
\Row{So this rule is not just meant to give the hypotenuse for the base and upright we found here. It holds in general. What it shows is the general principle by which, in any figure with a base, upright, and hypotenuse, whichever one is unknown can be found from the other two. That is why it is not meant to show a particular case, unlike “Add the square of the gnomon’s measure” and what follows. That rule is only for finding the radius of its own circle. This one is about what holds in general. That is why he phrases it as if simply stating an established fact: “The square of the base plus the square of the upright is the square of the hypotenuse.” He is not just giving a calculation for one of the three, the base, upright, or hypotenuse.}{तस्मान्न केवलमत्रानीतभुजाकोट्योः कर्णप्रदर्शनमात्रपरमिदं सूत्रं, सामान्यविषय एव\Dn{} ततः सर्वेषां भुजाकोटिकर्णक्षेत्राणां सामान्येनैकस्याज्ञातस्येतराभ्यां ज्ञाताभ्यामानयेन यो न्यायः तत्प्रदर्शनपरमेवेदम्\Dn{} अतएव शङ्कोः प्रमाणवर्गमित्यादिवन्न विशेषप्रदर्शनपरमेतत्\Dn{} तद्धि स्ववृत्तविष्कम्भार्धानयनपरमेव\Dn{} इदं तु सामान्यनिष्ठम्\Dn{} अतएव सिद्धवस्तुप्रदर्शनपरवदुक्तं ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः स’ इति\Dn{} न पुनर्भुजाकोटिकर्णानाम् अन्यतमानयनमात्रं प्रदर्श्यते\Dn{}}
\Row{In “divide,” \emph{bhāgaṃ haret}, and expressions like it, he uses the optative and similar forms. Here there is no optative, no imperative, no form in \emph{-tavya} saying what is to be done, or anything of the kind. So it is like saying, “This piece of ground holds a buried treasure.” But if you say that even those words tell you to do something, very well, let us grant the same here.}{यथा पुनर्भागं हरेदित्यादिषु लिङादयः प्रयुज्यन्ते नैवमत्र लिङ्लोट्तव्यादिकं प्रयुज्यते\Dn{} तस्मान्निधिमानेष भूभाग इत्यादिवाक्येन सदृशमेतत्\Dn{} तत्रापि कार्यपरत्वं विद्यत इति चेदस्तु तदत्रापीष्यताम्\Dn{}}
\Row{\Mk{mG16.197}{205}{205}{0}{0}If you want the hypotenuse, take the square root of the sum of the squares of the other two sides. If you want the base, subtract the square of the upright from the square of the hypotenuse and take the square root of what is left. If you want the upright, subtract the square of the base from the square of the hypotenuse, and take the root in the same way. So whenever you want one of the three, do what is needed for that one. The rule is meant to cover them all. And this works the same way for every figure with a base, upright, and hypotenuse. Now, in the rule of three, we need not even have any particular shape of this kind in mind for the figures that furnish the wish and the measure. Here what matters is only that we have the shape given by a base and an upright. It is only where that shape is missing that this rule does not apply. So the rule is not too narrow, since it holds in every figure with a base, upright, and hypotenuse. Nor is it too broad, since the words “base” and “upright” are used.}{यदि कर्णो ज्ञेयस्तर्हि तयोर्वर्गयोगो मूलीकार्यः\Dn{} यदा पुनर्बाहोर्ज्ञेयत्वं तदा कर्णवर्गात् कोटिवर्गमपास्य शिष्टं मूलीकार्यम्\Dn{} यदा पुनः कोटिर्ज्ञेया तदा कर्णवर्गाद् बाहुवर्गमपास्य\Dn{} तस्माद् यस्य यदा यदिष्टं तदा तत् कुर्यादिति सामान्यपरमेवैतत्\Dn{} तच्च भुजाकोटिकर्णक्षेत्रेषु सर्वत्रापि समानमेव\Dn{} यदा पुनस्त्रैराशिके इच्छाप्रमाणक्षेत्रयोरेवमाकारविशेषविवक्षापि न विद्यते, भुजाकोट्याकारत्वमेव केवलमत्रेष्टं यत्र भुजाकोट्याकारता हीयेत तत्रैवैतन्न व्याप्नोति\Dn{} तस्माद् भुजाकोटिकर्णक्षेत्रे सर्वत्र व्याप्तत्वान्नाव्याप्तिः, नाप्यतिव्याप्तिः, भुजाकोटिशब्दोच्चारणात्\Dn{}}
\Row{\PrEn{G104}{100}What, then, is the shape common to figures with a base, upright, and hypotenuse? And what about the shape can change? What they have in common is that the base and the upright run straight across from each other, at right angles. That is why even an irregular triangle, if it does not have the shape of a base, upright, and hypotenuse, can be measured only by laying out triangles of that shape within it. The perpendicular is drawn precisely to make that division. The perpendicular and the ground necessarily run at right angles to each other. For the ground, once leveled, runs straight across. There is not even the slightest upward tilt in such a surface, since none of its parts stands higher or lower. The perpendicular, on the other hand, runs only down and up. That is why he said “down and up by the plumb line alone.” This is precisely why the two are called “ground” and “perpendicular”: the names show that the two make a base and an upright because they run at right angles to each other.}{कः पुनर्भुजाकोटिकर्णक्षेत्राणां सामान्याकारः को वा विक्रियमाण आकारः\Dn{} भुजाकोट्योरितरेतरसमतिर्यगायतत्वं सामान्याकारः\Dn{} अतएव विषमत्र्यश्रेऽपि यत्र भुजाकोटिकर्णाकारत्वं न स्यात् तत्रापि तदन्तर्भूतभुजाकोटिकर्णकल्पनयैव तत्परिच्छेदः\Dn{} तद्विभागार्थमेव च लम्बः कल्प्यते\Dn{} \PrSa{G104}{100}लम्बभूम्योः पुनः परस्परं व्यस्तदिक्कत्वं स्यादेव\Dn{} यतो भूः समीकृता समतिरश्चीनैव\Dn{} न पुनस्तादृशभूतलस्य मनागप्यूर्ध्वायतत्वम् उन्नत्यवनत्यभावादवयवानाम्\Dn{} लम्बश्चाधऊर्ध्वायत एव\Dn{} अतएवोक्तमधऊर्ध्वं लम्बकेनैवेति\Dn{} एवमेतयोः परस्परं व्यस्तदिक्कत्वाद् भुजाकोटित्वं युज्यत एवेत्येतज्ज्ञापनार्थमेव भूमिलम्बशब्दाभ्यां तयोरुक्तिः\Dn{}}
\HeadD{Two principles of planetary calculation}
\Row{The principle of base, upright, and hypotenuse and the principle of the rule of three together run through the entire calculation of the planets. That is precisely why, to show the shape given by a base and an upright right from the start, he began with “The area of a triangle.” There the shape is established by the very principle for finding the area. He says that the area is “the product of the upright that its two halves share and half its side.” From there he makes a rectangle of the triangle. It is because the figure is a rectangle that its area equals the product. He showed that in many ways and made the point firm when he brought the treatment of areas to a close: “In all figures, work out the two sides. The area is their product.”}{भुजाकोटिकर्णन्यायेन त्रैराशिकन्यायेन चोभाभ्यां सकलं ग्रहगणितं व्याप्तम्\Dn{} अत एवादितो भुजाकोट्याकारप्रदर्शनायैव हि त्रिभुजस्य फलशरीरमित्यारब्धम्\Dn{} यतस्तत्र क्षेत्रफलन्यायेनैव तदाकारः सिध्यति, भुजार्धस्य समदलकोट्याश्च संवर्गः फलमिति ह्यत्रोक्तं, ततस्तस्यायतचतुरश्रत्वापादनं क्रियते\Dn{} आयतचतुरश्रत्वे हि घाततुल्यफलत्वम्\Dn{} तच्च बहुधा प्रदर्श्य फलप्रदर्शनमुपसंहरता दृढीकृतं च ‘सर्वेषां क्षेत्राणां प्रसाध्य पार्श्वे फलं तदभ्यास’ इति\Dn{}}
\Row{\Mk{mG16.219}{206}{206}{0}{0}With those words he carries the principle for finding the area over to every figure: “Just as I showed the areas of circles and other figures by turning them into rectangles, so with other figures too you should work out the area by first making a rectangle.” Here too the rectangular shape should come into view. Its width is equal to half the side of the quadrilateral. That is what the expression \emph{caturbhujārdha}, “half the side of the quadrilateral,” shows. So in the corresponding triangle, the perpendicular from one corner to the middle of the opposite side, the side that meets both the others, is at right angles to that side. Just so with the base and upright elsewhere. From there to here he has had us study nothing but figures with a base and an upright.}{यथा वृत्तादिक्षेत्राणां मया आयतचतुरश्रत्वमापाद्यैव फलं प्रदर्शितम्, एवमन्यत्राप्यायतचतुरश्रतामापाद्य फलं चिन्त्यमित्यनेन सर्वेषु क्षेत्रेषु फलन्यायोऽतिदिश्यते\Dn{} तदत्राप्यायतचतुरश्रत्वं स्फुरेत्\Dn{} तद्विस्तारश्चतुर्भुजार्धसम\Dn{} इति चतुर्भुजार्धशब्देन प्रदर्शितम्\Dn{} तस्मात् तत्तुल्यत्र्यश्रे एकस्मात् कोणात् तदुभयस्पृष्टेतरबाहुमध्ये च तल्लम्बो यथा तद्भुजापेक्षया व्यस्तदिक्कः, एवमन्यत्रापि भुजाकोट्योरिति\Dn{} तत आरभ्यैतावत्पर्यन्तं सर्वत्र भुजाकोटिक्षेत्रपरिशीलनमेव कार्यते\Dn{}}
\Row{Bhāskara puts it plainly:}{एतद् विस्पष्टमुक्तं भास्करेण—}
\VerseQ{Given any side, the other side that runs at right angles to it, in a triangle or a quadrilateral, is what those who know call the upright.}{“इष्टाद् बाहोर्यत् स्यात् तत्समतिर्यग्दिशीतरो बाहुः\Dn{}\\ त्र्यश्रे चतुरश्रे वा सा कोटिः कीर्तिता तज्ज्ञैः\DDn{}}
\VerseQ{The square root of the sum of their squares is the hypotenuse. The square root of the difference between the squares of the base and the hypotenuse is the upright, and the square root of the difference between the squares of the upright and the hypotenuse is the base. \Src{\emph{Līlāvatī}}}{तत्कृत्योर्योगपदं कर्णो दोःकर्णवर्गयोर्विवरात्\Dn{}\\ मूलं कोटिः कोटिश्रुतिकृत्योरन्तरात् पदं बाहुः\DDn{}”}
\Row{He has shown the shape common to all triangles with a base, upright, and hypotenuse and set out the calculation. And the proof of it is this:}{इति\Dn{} भुजाकोटिकर्णात्मकत्र्यश्रक्षेत्रस्य सर्वत्र तुल्यमाकारं प्रदर्श्य तत्कर्म चोक्त्वा तदुपपत्तिश्च—}
\VerseQ{Add the square of the difference of two quantities to twice their product, and you get the sum of their squares. Now take the product of their sum and their difference:}{“राश्योरन्तरवर्गेण द्विघ्ने घाते युते तयोः\Dn{}\\ वर्गयोगो भवेदेवं तयोर्योगान्तराहतिः\DDn{}}
\VerseQ{that gives the difference of their squares. A discerning person should know this in every case. \Src{\emph{Līlāvatī}}}{वर्गान्तरं भवेदेवं ज्ञेयं सर्वत्र धीमता\DDn{}”}
\Row{That is how plainly he gives the proof.}{इति विस्पष्टं प्रदर्शिता\DDn{} १६ १/२\DDn{}}
\ifSan\else\par\needspace{306pt}\fi
\HeadC{pG17}{17. The arrows of a circle}{Verse 17}{The arrows of a circle}{आर्या १७}{वृत्तशरसंवर्गः}
\Row{\PrEn{G105}{101}What was shown in that half verse is also useful for finding Sines by subdivision. When you cut up a quarter of the circumference with a triangle, add the squares of the base and the upright. I already showed this when I worked out the twelfth Sine. There it is the hypotenuse we want. But when you have the hypotenuse and one of the two sides, the base or the upright, and want the other, set up a quadrilateral. When you subdivide with a quadrilateral, take the square root of the difference of the squares. I showed that when I worked out the sixteenth Sine from the Sine of one sign. Next he shows the principle behind the way of finding Sine differences just given:}{\PrSa{G105}{101}यदेतदार्यार्धेन प्रतिपादितं तज्ज्याछेदविधानोपयोगि च\Dn{} तत्र परिधिपादस्य त्रिभुजेन छेदने भुजाकोटिवर्गयोगः कार्यः\Dn{} तत् पूर्वमेव मया प्रदर्शितं द्वादशज्यानयने\Dn{} तत्र हि कर्णः साध्यः\Dn{} यत्र पुनः कर्णेन भुजाकोट्योरन्यतरेण चेतरानयनं तत्र चतुरश्रं कल्प्यते\Dn{} तत्र चतुर्भुजाछेदने वर्गविश्लेषमूलं कार्यम्\Dn{} तच्चैकराश्यर्धज्यया षोडश्या आनयने प्रदर्शितम्\Dn{} अनन्तरमनन्तरोक्तखण्डज्यानयनोपयोगिन्यायः प्रदर्श्यते—}
\VerseA{\Lat{vṛtte śarasaṃvargo 'rdhajyāvargaḥ sa khalu dhanuṣoḥ}\Mk{mG17.9}{207}{207}{0}{0}In a circle, the product of the arrows of the two arcs is the square of the half-chord.}{वृत्ते शरसंवर्गोऽर्धज्यावर्गः स खलु धनुषोः\DDn\,१७\DDn{}}
\Row{Of the two arcs here, take the smaller one and halve it. What we find here is the square of the Sine belonging to that half arc. The square of the full chord of the half arc, divided by the diameter, is just the smaller arrow. Now the full chord of the whole arc to which the smaller arrow belongs is twice the Sine we get by taking the square root here. So the square of that full chord, divided by the diameter, gives the arrow at this doubled arc.}{इति\Dn{} अत्र द्वयोर्धनुषोर्यदल्पं यत् तदर्धमर्धचापाकारं तत्सम्बन्धिज्यावर्गोऽत्रानीयते, तस्य या समस्तज्या तद्वर्गो व्यासहृत एवाल्पः शरः\Dn{} यत् पुनरल्पशरस्य समस्तचापं तस्य समस्तज्या अत्रानीतवर्गमूलज्यया द्विगुणया तुल्या\Dn{} अतस्तस्याः समस्तज्याया वर्गो व्यासहृत एतद्द्विगुणचापशरः स्यात्\Dn{}}
\Row{The same rule lets us find an unknown diameter when both the Sine and the arrow are known. Bhāskara puts it this way:}{ज्याशरयोरुभयोर्ज्ञातयोरप्यज्ञातव्यासानयनमनेनैव सिद्धम्\Dn{} तदुक्तं भास्करेण—}
\VerseQ{\Mk{mG17.16}{0}{0}{54}{54}In a circle, divide the square of the Sine by the arrow and add the arrow. That, they say, is the measure of the diameter. \Src{\emph{Līlāvatī}}}{“जीवार्धवर्गे शरभक्तयुक्ते व्यासप्रमाणं प्रवदन्ति वृत्ते\Dn{}”}
\Row{The square of the Sine is the product of the arrows. So once we know the square of the Sine and the arrow of either arc, we divide that square by the known arrow to get the other. The product of two quantities divided by either one gives the other. Once we have both arrows, add them to get the diameter, since the two arrows are the two pieces of the diameter.}{इति\Dn{} जीवार्धवर्गस्य शरसंवर्गत्वात् जीवार्धवर्गे धनुषोरन्यतरस्य शरे च ज्ञाते तद्वर्गाच्छरहृतोऽन्यः शरः, यत उभयोः संवर्गोऽन्यतरेण हृतोऽन्यतरः स्यादिति\Dn{} एवमुभयोः शरयोर्ज्ञातयोः तद्योगं कृत्वा व्यासो ज्ञेयः, यतो व्यासखण्डावेवोभौ शरौ\Dn{}}
\Row{\Mk{mG17.20}{208}{208}{55}{55}Also, if we add the square of the arrow to the product of the arrows, which equals the square of the Sine, we get the square of the full chord. The arrow and the Sine are the base and the upright, and the full chord is the hypotenuse. Of the two parts of that square, the Sine square is the smaller arrow multiplied by the larger, and the arrow square is the smaller arrow multiplied by itself. Their sum is just the smaller arrow multiplied by the diameter. That is because, to get the full chord square, we add the two products of the smaller arrow by the separate pieces of the diameter. Multiplying by the two pieces of the diameter separately and adding gives exactly the same result as multiplying by the whole diameter. So divide the full chord square by the smaller arrow and you get the entire diameter. This proves that when you know the measure of an even arc, the square of its full chord divided by the diameter gives its arrow. That is exactly what the \emph{Sundarī}, the commentary on the \emph{Laghubhāskarīya}, says:}{किञ्च शरसंवर्गेऽर्धज्यावर्गतुल्ये शरवर्गे च युक्ते समस्तज्यावर्गः स्यात्, शरार्धज्ययोर्भुजाकोटित्वात् कर्णत्वाच्च समस्तज्यायाः\Dn{} तत्र यौ द्वौ भागौ तत्रार्धज्यावर्गे महाशरगुणितोऽल्पशरः, शरवर्गश्चाल्पशरगुणितोऽल्पशरः\Dn{} तद्योगः पुनर्व्यासगुणितोऽल्पशर एव, यतोऽल्पशर एव व्यासखण्डाभ्यामुभाभ्यां पृथग्घातौ योज्येते समस्तज्यावर्गसिद्ध्यर्थम्\Dn{} व्यासखण्डाभ्यां पृथक् पृथग्गुणितस्य योगः, समस्तेन व्यासेन गुणितश्च तुल्यावेव स्याताम्\Dn{} तस्मात् समस्तज्यावर्गेऽल्पशरहृते कृत्स्नो व्यासः स्यात्\Dn{} एवं समचापस्य प्रमाय विदितस्य समस्तज्यावर्गो व्यासहृतस्तच्छरः स्यादिति सिद्धम्\Dn{} तदेव लघुभास्करीयव्याख्यायां सुन्दर्यामुक्तं—}
\VerseQ{\PrEn{G106}{102}\Mk{mG17.27}{0}{0}{56}{56}Multiply the Sine of a sign by the arrow of an even arc. The square root of the product is the Sine of half the arc belonging to that arrow.}{\PrSa{G106}{102}“राशिजीवासमभ्यस्तसमबाणसमुत्थितम्\Dn{}\\ कृतिमूलं भवेज्ज्यार्धं तद्बाणधनुषोऽर्धके\DDn{}}
\VerseQ{Take the square root of the difference between the square of that Sine and the square of the Radius. That is the Sine of what is left of the quadrant. Subtract it from half the diameter to get the arrow for the arc in the quadrant.}{तत्त्रिज्यावर्गविश्लेषान्मूलं ज्या तत्पदाहतेः\Dn{}\\ तयोनं विस्तरस्यार्धं बाणः पदगतो भवेत्\DDn{}”}
\HeadD{The Sine and its arc}
\Row{But before you said to multiply the arrow by the diameter, and here you say to multiply it by the Sine of a sign. Aren’t the two accounts at odds? There is nothing wrong with that. There we said to multiply by the diameter to get the full chord of half the arc belonging to that arrow. Here we want half that chord. The square of that half-chord is just a quarter of the product of the arrows plus the square of the arrow. What we are finding here is the Sine of half the arc whose Sine is the square root of the product of the arrows. Its square is exactly a quarter of the square of its full chord. So to get that quarter, multiply by the Sine of a sign, which is a quarter of the diameter.}{इति\Dn{} ननु पूर्वं शरस्य व्यासगुणनमुक्तम्, इह तु राशिजीवागुणनम्, अतो विषम उपन्यास इति चेत्\Dn{} नैष दोषः\Dn{} तत्र तद्बाणधनुषोऽर्धस्य समस्तज्यानयने व्यासगुणनमुक्तम्\Dn{} इह तु तदर्धस्य\Dn{} शरसंवर्गाद् बाणवर्गयुताच्चतुरंश एव पुनस्तदर्धज्यावर्गः\Dn{} शरसंवर्गमूलज्यासम्बन्धिनश्चापार्धस्यार्धज्यानयनमिहोच्यते\Dn{} तद्वर्गश्च तत्समस्तज्यावर्गात् चतुरंश एवेति चतुरंशत्वाय व्यासचतुरंशतुल्यया राशिज्यया गुण्यते\Dn{}}
\Row{That is why he says, “The square root of the product is the Sine of half the arc belonging to that arrow.” And that is why he says “even.” For however many arcs you want the Sine, use the method just given on the arrow of twice as many arcs. This rule gives the Sine of half the arc belonging to the arrow, so it is quite right that the doubled arc should be even. Double any quantity with nothing left over and it will be even. If the quantity being doubled is already even, surely the doubled quantity is even too. Even if it is odd, doubling the last one left over after the pairs makes a pair of it. So all the Sines here are to be found using only the arrows of even arcs.}{अत उक्तं—‘कृतिमूलं भवेज्ज्यार्धं तद्बाणधनुषोऽर्धके’ इति\Dn{} अतएव समशब्दोपादानम्\Dn{} यावतां चापानामर्धज्याया आनिनीषा ततो द्विगुणचापस्य शरादेवोक्तप्रकारेण तदानयनं कार्यम्\Dn{} बाणसम्बन्धिनोऽर्धचापस्यानेनार्धज्यानयनमुच्यत इति द्विगुणत्वाद् युग्मत्वमेवास्य युज्यते\Dn{} यस्यकस्यचिदपि निरवयवस्य राशेर्द्विगुणीकृतस्य युग्मत्वमेव स्यात्\Dn{} द्विगुणीक्रियमाणस्य युग्मत्वे तावद् द्विगुणितस्यापि युग्मत्वमेव युक्तम्\Dn{} ओजत्वेऽपि द्वन्द्वेभ्योऽतिरिक्तस्य चरमस्य द्विगुणीकरणाद् युग्मत्वमेव स्यादिति युग्मचापानां बाणेनैव सर्वा ज्या इहानेया इति\Dn{}}
\Row{\Mk{mG17.44}{209}{209}{57}{57}So we have shown that the arrow is the full chord square divided by the diameter. The difference between the square of the Sine and the square of the full chord is just the square of the arrow. So a quarter of the sum of the Sine square and the arrow square is the Sine square for half the arc. For the Sine belongs to the arc represented by half the full chord. So that very half of the full chord is the Sine of half the arc. Half the full chord of the whole arc is, you see, the Sine of half the arc. It is “half the bow and half the string”: the two are called “half arc” and “half string.” But we do not call the latter “half the string of the whole arc.” We take it only in relation to the half arc. For when you use the arc between the mean planet and its apogee, what you want is the planet’s distance from the line of apogee and perigee, not its distance from the apogee.}{अतः सिद्धं समस्तज्यावर्गाद् व्यासहृतः शर इति\Dn{} अर्धज्यावर्गस्य समस्तज्यावर्गस्य चान्तरं शरवर्ग एव\Dn{} एवमर्धज्याशरवर्गयोगश्चतुर्भिर्हृतस्ततोऽर्धस्यार्धज्यावर्गः\Dn{} यतः समस्तज्यार्धात्मकचापसम्बन्धिनी ततस्तदर्धमेव तदर्धस्यार्धज्या\Dn{} कृत्स्नस्य चापस्य समस्तज्यार्धं ह्यर्धचापस्यार्धज्या\Dn{} धनुषश्चार्धं जीवायाश्चार्धमेवेति द्वे अप्यर्धचापमर्धजीवेति चोच्यते, न पुनस्तदर्धं कृत्स्नचापज्यार्धमित्युच्यते, चापार्धसम्बन्धितयैवाङ्गीकारः, यतो मध्यमोच्चविवरगतेन चापेनोच्चनीचरेखाया ग्रहस्य च विप्रकर्षो ज्ञेयः, न पुनरुच्चस्य ग्रहस्य च\Dn{}}
\Row{\PrEn{G107}{103}\Mk{mG17.50}{210}{210}{0}{0}In the same way, the Sine of the altitude in the vertical circle is not the distance from the middle of the horizon. What is it then? Just the height above the line of the horizon’s diameter. The full chord spanning the gap between the end of that diameter and the Sun, on the other hand, is its height. As the Sun approaches the zenith, that full chord gradually leans over and ceases to stand upright. It stands upright only at the moment of rising. In the afternoon it leans farther over, until at sunset it lies straight across, and then it has become the diameter of the horizon. So that is not what makes the shadow of a 12-fingerbreadth gnomon grow and shrink. What makes the shadow grow and shrink is only the base and the upright of the line extended to the Sun’s disk in proportion to the radius of its own circle. Those two sides are the Sines in the vertical circle.}{एवं दृङ्मण्डलगतशङ्कुरपि न क्षितिजार्धान्तरम्\Dn{} किन्तर्हि\Dn{} क्षितिजव्याससूत्रादुत्सेध एव\Dn{} तद्व्यासाग्रस्य रवेश्च विवरगता समस्तज्या पुनस्तस्योत्सेधः\Dn{} \PrSa{G107}{103}खमध्यमासादयतः सूर्यस्य तत्समस्तज्या क्रमेणानमन्ती क्रमादूर्ध्वायतत्वं जहाति, उदयक्षण एव तस्या ऊर्ध्वायतत्वं, पुनरपराह्णेऽपि क्रमेणानमन्ती अस्तमये समतिरश्चीना स्यादिति तदानीं क्षितिजव्यासतामापन्ना\Dn{} अतस्तद्वशान्न द्वादशाङ्गुलच्छायावृद्धिह्रासौ\Dn{} स्ववृत्तविष्कम्भार्धानुसारेण तद्बिम्बान्तं प्रसारितस्य सूत्रस्य भुजाकोटिवशादेव तद्वृद्धिह्रासौ\Dn{} तद्भुजाकोट्यौ च दृङ्मण्डलगते ज्ये\Dn{}}
\Row{Here the Sine of the zenith distance is the Sine from the zenith to the Sun’s disk. It meets the line straight up and down, not the circumference of its circle at the zenith. Here is how to lay it out in the vertical circle. Mark a point the same distance from the zenith on the opposite side from the Sun. From that point run a line inside the sphere as far as the Sun’s disk. Half that line is the Sine of the arc from the zenith to the Sun, not of the arc between the two endpoints. It is indeed half the string of the whole arc, but we do not call it the half string of the whole arc. What do we call it then? The half string of the half arc. It is the same when you turn a Sine into its arc. What you get from it is just that half arc. That is why I said “half the bow and half the string.”}{तत्र दृग्ज्या खमध्यात् प्रभृति सूर्यबिम्बान्तार्धज्या\Dn{} सा समोर्ध्वाधःसूत्रमेव स्पृशति न खमध्यगतदृग्ज्यामण्डलपरिधिप्रदेशम्\Dn{} एवं हि तद्बन्धनं दृङ्मण्डले खमध्यात् सूर्यापरभागे च तावदन्तरे बिन्दुं कृत्वा ततो गोलान्तः सूर्यबिम्बप्रापि यत् सूत्रं नीयते तदर्धमिह खमध्यात् प्रभृति सूर्यान्तस्य चापस्यैव ज्यार्धं, न पुनस्तदुभयाग्रावधिकस्य\Dn{} यद्यपि कृत्स्नचापस्य ज्याया अर्धमेव तत्, तथापि तस्य ज्यार्धमिति न व्यपदेशः\Dn{} कथं तर्हि\Dn{} चापार्धस्य ज्यार्धमिति हि व्यपदिश्यते\Dn{} एवं चापीकरणेऽपि\Dn{} तेन तदर्धचापमेवानीयते\Dn{} अत उक्तं—धनुषश्चार्धं जीवायाश्चार्धमिति\Dn{}}
\Row{We say “half string of the half arc” because both are halves. Now take the full chord of that half arc. The Sine of half that arc equals half that full chord. So the square of the Sine is exactly a quarter of the square of the full chord. That is how you get the Sine of the half arc. Do the same again to find the Sine of each successive half arc.}{अर्धत्वसाम्याच्चापार्धस्यार्धज्येत्युच्यते\Dn{} तस्यार्धस्य या पुनः समस्तज्या तच्चापार्धस्यार्धज्यापि तदर्धतुल्या\Dn{} अतस्तद्वर्गाद् अर्धज्यावर्गश्चतुरंश एव\Dn{} एवं तदर्धज्यानयनम्\Dn{} पुनरप्येवमेव तत्तच्चापार्धस्य ज्यार्धानयनम्\Dn{}}
\HeadD{Halving the arc repeatedly}
\Row{\Mk{mG17.72}{211}{211}{0}{0}So to find the Sine squares for a succession of half arcs, keep adding the square of the arrow for each arc in turn. Add the arrow square and divide by 4. To that result add its arrow square and divide by 4 again. So there are only two operations at each step: adding the arrow square and dividing by 4. To add each arrow square you must first find the arrow itself, so the arrows have to be worked out at each step too. Even so, the square of each full chord has only two parts, both quarters: a quarter of the Sine square of twice its arc and a quarter of the square of that arc’s arrow. We now have to see how these two parts shrink. One track is the succession of quarters of the initial full chord square. The successive arrow squares that are added in have to be followed separately.}{एवं चापार्धपरम्पराणामर्धज्यावर्गानयने तत्तच्छरवर्गः पुनः पुनः क्षेप्यः\Dn{} शरवर्गं क्षिप्त्वा पुनश्चतुर्भिर्हृत्वा तत्रापि तच्छरवर्गं क्षिप्त्वा पुनरपि चतुर्भिर्हार्यम्\Dn{} एवं प्रतिज्यावर्गानयनं शरवर्गक्षेपश्चतुर्हरणं चेति द्वे एव कर्मणी स्तः\Dn{} तत्तच्छरमानीयैव तच्छरवर्गः क्षेप्तुं युक्त इति शरश्च तत्र तत्रानेयः\Dn{} तथापि तत्तत्समस्तज्यावर्गस्य द्वावेवांशौ चतुरंशौ स्वद्विगुणचापार्धज्यावर्गचतुरंशस्तच्छरवर्गचतुरंशश्चेति\Dn{} तयोर्ह्रासप्रकारोऽत्र निरूप्यः\Dn{} तत्र प्रथमस्य समस्तज्यावर्गस्य चतुरंशपरम्परामार्ग एकः\Dn{} तत्र क्षिप्यमाणस्य तत्तच्छरवर्गस्य गतिर्हि पृथङ् निरूप्या\Dn{}}
\Row{\PrEn{G108}{104}Take twice the starting Sine, which is the corresponding full chord. Divide its square by the diameter to get its arrow. Then add the square of that arrow to the starting Sine square and divide by the diameter. This gives the arrow belonging to the starting Sine itself. The second arrow is nearly a quarter of the first. In the same way, the arrow of each half arc is a quarter of the preceding arrow, since the full chord of each half arc equals half the preceding full chord. So with the arrows going down to quarters, each successive arrow square is a sixteenth of the preceding one. The succession of sixteenths of the arrow squares thus makes up one part. Besides the succession of quarters of the first Sine square, there is the succession of sixteenths of the previous arrow square, along with the successions of sixteenths of the arrow squares of each half arc. That follows another track. There are many branches to that succession, so you have to pay close attention as you work it out.}{तत्र प्रथमभूताया अर्धज्याया द्विगुणायास्तत्समस्तज्याभूताया वर्गाद् व्यासहृतः स्वशरः पुनः स्वशरवर्गयुक्तात् प्रथमभूतार्धज्यावर्गाद् व्यासहृतस्तस्यैवार्धज्यासम्बन्धिनः शरः\Dn{} \PrSa{G108}{104}स पुनः प्रायेण चतुरंश एव\Dn{} एवं तत्तदर्धस्य शरस्तत्तच्छराच्चतुरंश एव, यतस्तदर्धस्य समस्तज्या पूर्वपूर्वसमस्तज्याया अर्धतुल्या\Dn{} तस्माच्छराणां चतुरंशत्वात् पूर्वशरवर्गात् षोडशांश एवोत्तरोत्तरशरवर्ग इति शरवर्गषोडशांशपरम्परैवैको भागः\Dn{} एवं प्रथमार्धज्यावर्गचतुरंशपरम्परापूर्वशरवर्गषोडशांशपरम्परा तत्तदर्धशरवर्गषोडशांशपरम्परायुक्ता अन्यमार्गगता\Dn{} तस्याः परम्पराया बहुशाखत्वात् तन्निरूपणे प्रणिहितमनसा भाव्यम्\Dn{}}
\Row{\Mk{mG17.86}{212}{213}{58}{58}How does it branch so much that it is hard to follow? Add the first arrow square to the first Sine square and divide by 4. The part that is a quarter of the arrow square goes into the other succession, because it is of the same kind. Only the quarter from the Sine is left. So that succession is pure: nothing else is mixed into it. Once the Sine square has these two parts, add the second arrow square and divide by 4 again. This second square is about a sixteenth of the preceding arrow square. The arrow itself, though, is obtained by dividing the Sine square, with the two quarters mixed together, by half the diameter. So it is a little larger than a quarter of the previous arrow. The excess comes from dividing by the diameter the part that is a quarter of the previous arrow square. And so at each step the arrow square is a little more than a sixteenth of the preceding one.}{कथं पुनस्तस्या बहुशाखत्वं येन दुर्निरूपणत्वं तस्याः\Dn{} तत्राद्येऽर्धज्यावर्गे तच्छरवर्गं क्षिप्त्वा चतुर्भिर्ह्रियते\Dn{} तत्र योंऽशस्तच्छरवर्गचतुरंशभूतः स पुनरितरपरम्परायै देयः, तज्जातीयत्वात् तस्य\Dn{} तत्र शिष्टः केवल एवार्धज्याचतुरंश इति सा शुद्धैव, अन्यसम्पर्काभावात्\Dn{} एवमुभयाशात्मके सम्पन्नार्धज्यावर्गे पुनर्द्वितीयशरवर्गं क्षिप्त्वा चतुर्भिर्ह्रियते\Dn{} स पुनः पूर्वशरवर्गात् प्रायशः षोडशांशः\Dn{} तच्छरस्य तदुभयात्मकार्धज्यावर्गादुभयचतुरंशमिश्रिताद् व्यासार्धाप्तत्वात् तस्य पूर्वशरचतुरंशादीषदाधिक्यम्\Dn{} पूर्वशरवर्गचतुरंशभूताद् व्यासहृतेनाधिकत्वात्\Dn{} एवं पुनः पुनरपि शरवर्गस्य षोडशांशाद् ईषदाधिक्यं स्यात्\Dn{}}
\Row{\Mk{mG17.95}{214}{214}{0}{0}The smaller the arcs get, the smaller that excess gets, in keeping with their size. How small the arc is shows in how close one arrow is to the diameter and how close the smaller one is to zero. That is why I showed how to jump ahead. Start where the larger arrow is 1,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000 and the other is 1. From there, even if you take the square of each arrow to be a sixteenth of the one before, you can still get an exact result. This very rule, “In a circle, the product of the arrows,” was given precisely to show that.}{तस्याधिक्यस्य चापाल्पत्वानुरूपं क्रमेणाल्पत्वं स्यात्\Dn{} चापस्याल्पत्वं चैकस्य शरस्य व्यासासन्नतया अल्पस्य शून्यासन्नतया च\Dn{} अतएव महतः शरस्य परार्धदशकत्वमितरस्यैकत्वं च यत्र स्यात्, तत आरभ्य निरूप्यमाणे शरवर्गपरम्पराया अपि षोडशांशत्वमेवांशीकृत्य निरूप्यमाणेऽपि सूक्ष्मता स्यादित्यूर्ध्वमुत्प्लुत्य निरूपणं प्रदर्शितम्\Dn{} तत्प्रदर्शनायैव हीदं सूत्रमप्यारब्धं ‘वृत्ते शरसंवर्ग’ इति\Dn{}}
\HeadD{Working back from small arcs}
\Row{So down the succession of half arcs, the Sine squares and the arrow squares go down to successive quarters and sixteenths, respectively. If you go backward from the last term in geometric progression, then from the last arrow square onward, each one farther down is 16 times the one before. The next-to-last arrow square is 16 times the last. And so each successive arrow square farther down is 16 times its predecessor. Thus when the arcs double at each step, the arrow squares grow by a factor of 16 right at the beginning. From there on, the multiplier gradually gets smaller.}{एवं चापार्धपरम्परागतार्धज्याशरयोर्वर्गाश्चतुरंशतया षोडशांशतया च क्रमान्न्यूनाः\Dn{} अन्त्यादुत्क्रमेण चेद् गुणोत्तरतया अन्त्यशरवर्गात् प्रभृत्यधोधः षोडशगुणाः\Dn{} अन्त्याच्छरवर्गात् षोडशगुण उपान्त्यशरवर्गः\Dn{} एवं तत्तदधोधोगताः ततस्ततः षोडशगुणिताः\Dn{} एवं द्विगुणोत्तराणां चापानां शरवर्गाः पदादावेव षोडशगुणाः\Dn{} ततः प्रभृति क्रमेण न्यूनगुणाः\Dn{}}
\Row{\PrEn{G109}{105}The smaller the arcs get, the smaller the difference between the arc and the Sine gets. So in working out the Sines and arrows of the successive half arcs, there is nowhere that either succession stops, because there is no end to subdivision. Go far enough to make the arc and the Sine very small and get their difference close to zero. Then, if you still reckon there is a difference, however tiny, you can determine it if you know how. Gather up what all those separate operations at the successive half arcs would contribute, endless as they are, and find it all at once in a single operation. How does the calculation of the Sine squares still to come follow two tracks from there too? One is the track of their successive quarters. The other is the succession of sixteenths of their respective arrow squares. It is by working backward through them by multiplication that you find the difference between the Sine and this arc.}{तत्र ज्याचापयोरन्तरस्य पुनः पुनर्न्यूनत्वं चापपरिमाणाल्पत्वक्रमेणेति तत्तदर्धचापानामर्धज्यापरम्परा शरपरम्परा चानीयमाना न क्वचिदपि पर्यवस्यति आनन्त्याद् विभागस्य\Dn{} \PrSa{G109}{105}ततः कियन्तंचित् प्रदेशं गत्वा चापस्य जीवायाश्चाल्पीयस्त्वमापाद्य चापज्यान्तरं च शून्यप्रायं लब्ध्वा पुनरपि कल्प्यमानमन्तरमत्यल्पमपि कौशलाज् ज्ञेयम्\Dn{} पुनरपि तत्तदर्धभवानां क्रियाविशेषाणामनन्तानामपि भवन्तं फलविशेषं समुच्चित्य युगपदेकेनैव कर्मणानेयम्\Dn{} कथं ततःप्रभृत्यपि कर्तव्यानामर्धज्यावर्गाणां परम्परयोरपि द्विधैवैवं गतिः\Dn{} स्वस्वचतुरंशमार्ग एका\Dn{} स्वस्वशरकृतिषोडशांशपरम्परा चान्या\Dn{} तेषां पुनरुत्क्रमेण गुणनं कृत्वैव एतच्चापगतज्याचापान्तरं ज्ञेयम्\Dn{}}
\Row{It goes like this. Take an arc as the whole. A quarter of its full chord square gives the Sine of its half in squared form. Add a sixteenth of its arrow square to get the full chord square for that half arc. Then take the root and double it to get back to the whole arc. The whole arc comes out a little longer than the chord. Why? Because we added the arrow square before taking the root and doubling it. Now if you want the square of the whole arc, do not take the root.}{यथा—तत्र कृत्स्नतया कल्पितस्य चापस्य कृत्स्नज्यावर्गाच्चतुरंशस्तदर्धस्यार्धज्या\Dn{} तत्र तच्छरवर्गात् षोडशांशश्च योज्यस्तद्गतसमस्तज्यावर्गत्वाय\Dn{} पुनस्तन्मूलीकृत्य द्विगुणं कृत्वैव तत्कृत्स्नचापो लभ्येत\Dn{} तदा कृत्स्नचापस्य जीवाया ईषदधिकत्वं च स्यात्\Dn{} कुतः\Dn{} शरवर्गयुक्तस्य मूलीकृत्य द्विगुणीकृतत्वात्\Dn{} तत्र कृत्स्नचापस्यापि वर्ग एव ज्ञेयः तर्हि मूलीकरणं न कार्यम्\Dn{}}
\Row{Just add the part from the arrow square to a quarter of the Sine square of the whole arc, and multiply by 4. Do the same again and again. So there is no need to divide the Sine square by 4 if you have to multiply it by 4 afterward. Leaving out both operations makes no difference to the result. At each step you were to add a sixteenth of the arrow square to a quarter of the Sine square and then multiply the sum by 4. If you do not divide the Sine square, add only a quarter of the preceding arrow square instead. That is because the sixteenth added to the quartered Sine square would have had to be multiplied by 4 along with it. Four times a sixteenth is a quarter of what you started with. So add the succession of quarters of the arrow square directly to the initial Sine square. There is no need for successive doublings after that.}{कृत्स्नस्यार्धज्यावर्गतश्चतुरंशे शरवर्गांशं प्रक्षिप्य चतुर्गुणनमेव कार्यम्\Dn{} एवं पुनः पुनः\Dn{} तस्माज्जीवावर्गस्य न चतुर्भिर्हरणं कार्यं, चतुर्गुणनस्य कार्यत्वात्\Dn{} उभयस्याप्यकरणेऽपि फलविशेषाभावात्\Dn{} तत्र शरवर्गस्य पुनः पुनः षोडशांशस्यैव योज्यत्वाद् ज्यावर्गचतुरंशे युक्त्वा तेन सह चतुर्गुणनस्यापि कार्यत्वाज्ज्यावर्गस्य हरणाभावे पूर्वशरवर्गाच्चतुंरश एव तत्र क्षेप्यः, चतुर्हृतज्यावर्गे क्षिप्तस्य षोडशांशस्य पुनस्तेन सह चतुर्गुणनस्य कार्यत्वात्\Dn{} षोडशांशस्य चतुर्गुणितस्य पूर्वापेक्षया चतुरंशत्वात्\Dn{} एवं शरवर्गस्य चतुरंशपरम्परैव योज्या प्रथम एव ज्यावर्गे\Dn{} ततः पुनर्द्विगुणनपरम्परा न कार्या\Dn{}}
\HeadD{Collecting the arrow squares}
\Row{\PrEn{G110}{106}But how does that give the same result as doing it in stages? Take the initial Sine square and add its whole arrow square. Halve the sum, add a sixteenth of the preceding arrow square, then halve it again, adding at each halving a sixteenth of the arrow square added at the preceding step. Finally double the resulting square as many times as you halved it. How do the results come out the same? Here is the answer. The last term in the succession of Sine squares is one part of the result. To restore the square of the arc that has been halved that many times, without taking the root, you simply multiply by 4 that many times. It is the arc itself that you double, since the square of its half is just a quarter of the square of the whole arc. So if you take the root of the last quarter and turn it into its arc, simply double it to recover each previous arc in turn. When the roots double from one term to the next, their squares grow by a factor of 4. So going backward through the squares means multiplying by 4 at every step. Since leaving out both division and multiplication gives the same result, what is the point of doing them over and over? Leave the Sine square unchanged.}{कथं पुनरेवमानीतस्यान्तरान्तरा आद्ये ज्यावर्गे स्वशरवर्गं कृत्स्नं क्षिप्त्वा पुनरर्धीकृत्य पूर्वशरवर्गषोडशांशं क्षिप्त्वा पुनरप्यर्धीकृत्यार्धीकृते पूर्वपूर्वक्षिप्तशरवर्गषोडशांशं तत्र तत्र क्षिप्त्वानीतस्य वर्गराशेर्यावत्कृत्वोऽर्धीकृतस्तावत्कृत्वो द्विगुणनं कृत्वानीतस्यापि फलसाम्यं स्यात्\Dn{} उच्यते\Dn{} तत्र ज्यावर्गपरम्परायां यश्चरमः स एकोंऽशः\Dn{} तावत्कृत्वो दलितस्य चापवर्गस्य तस्य तन्मूलीकरणमकृत्वा तद्वर्गस्यैव प्रत्यापादने क्रियमाणे ताव त्कृत्वश्चतुर्गुणनमेव कार्यम्\Dn{} \PrSa{G110}{106}चापस्य च द्विगुणनमेव यतस्ततोऽर्धचापस्य कृत्स्नचापवर्गाच्चतुरंशत्वमेव स्यात्\Dn{} अतश्चरमस्य चतुरंशस्य मूलीकृतस्य तच्चापत्वमापन्नस्य पूर्वपूर्वचापत्वप्राप्तये द्विगुणीकरणमेव कार्यम्\Dn{} द्विगुणोत्तराणां मूलानां वर्गस्य चतुर्गुणोत्तरत्वाद् वर्गपरम्पराया उत्क्रमेण चतुर्गुणनमेव कार्यम्\Dn{} तस्माद्धरणस्य गुणनस्य चाकरणेऽपि फलसाम्यात् किमर्थं बहुकृत्वो हरणं गुणनं च क्रियत इत्यर्धज्यावर्गोऽविकृत एव स्थाप्यः\Dn{}}
\Row{Any excess of the arc square over that comes from adding the arrow squares at each step. Find that part separately and add it to the unchanged Sine square to get the square of the whole arc. How do you bring all those successive arrow squares together? First add the whole arrow square to the Sine square to get the square of their hypotenuse, the full chord. Now if you take a quarter of that, the arrow of the half arc is a quarter of the previous arrow, so its square is just a sixteenth of the previous arrow square. So after dividing the sum of the Sine square and the arrow square by 4, add just a sixteenth of the arrow square you added before. To make the work easier, leave out the division by 4. Add just a quarter of the preceding arrow square to the full chord square you got by adding the Sine square and the arrow square. The amount you would add after division by 4 would in turn have to be multiplied by 4 to bring it back to the whole arc.}{यत्पुनस्ततोऽधिकृतं चापवर्गस्य तत्र तत्र शरवर्गक्षेपेण स्यात् तमंशं पृथगानीयाविकृते तज्ज्यावर्गे क्षिप्त्वा कृत्स्नश्चापवर्ग आनेयः\Dn{} तत्र तत्र शरवर्गपरम्पराया एकीकरणं कथम्\Dn{} प्रथमं तावदर्धज्यावर्गे शरवर्ग एव कृत्स्नः क्षेप्यः तयोः कर्णभूतायाः समस्तज्याया वर्गसिद्धये\Dn{} पुनस्तच्चतुरंशे चेद् अर्धचापशरस्य चतुरंशत्वात् तद्वर्गः पूर्वशरवर्गात् षोडशांश एव\Dn{} तस्मिन् ज्याशरवर्गयोगे चतुर्भिर्हृते चेत् पूर्वं क्षिप्तस्य शरवर्गस्य षोडशांश एव क्षेप्यः\Dn{} चतुर्भिर्हरणमकृत्वा ज्याशरवर्गयोगेनानीते समस्तज्यावर्गे लाघवाय पूर्वशरवर्गचतुरंश एव क्षेप्यः\Dn{} तथा तस्यापि चतुर्हृते क्षेप्यस्य चतुर्गुणनेन कृत्स्नचापसंबन्धित्वं स्यात्\Dn{}}
\Row{So at each step it is a quarter that you add in place of the sixteenth. It is just a quarter of the amount added at the preceding step. So add the square of the arrow in full to the bare Sine square. Then, because the successive sixteenths arising from the successive halvings must be multiplied by 4 as many times to bring them back to the whole arc, add only the successive quarters to the unchanged square. The successive sixteenths of the arrow square were to be added only in the succession of quarters of the Sine square, not to the unchanged square. So add the entire succession of quarters of the first arrow square to that square itself. Add the result to the unchanged Sine square and you have the square of the whole arc. To get the entire succession of quarters, just divide the arrow square by 3. The total of all those successive quarters comes to exactly a third.}{एवं पुनः पुनः षोडशांशचतुरंश एव क्षेप्यः\Dn{} पूर्वपूर्वचतुरंश एव सः\Dn{} तस्मात् केवले ज्यावर्गे तच्छरवर्गं कृत्स्नं च पुनस्तत्तदर्धभवषोडशांशपरम्पराणां प्रत्यापत्त्या कृत्स्नचापभवत्वाय तावत्कृत्वश्चतुर्गुणनस्यापि कार्यत्वात् चतुरंश एवाविकृते क्षेप्यः स्यात्\Dn{} ज्यावर्गचतुरंशपरम्परायामेव शरवर्गषोडशांशपरम्पराणां क्षेप्यत्वमुक्तं, न पुनरविकृते\Dn{} तस्मात् प्रथमशरवर्गे तच्चतुरंशपरम्परां कार्त्स्न्येन क्षिप्त्वा पुनरविकृते ज्यावर्गे संयोज्य तत्कृत्स्नचापस्य वर्गो लभ्यः\Dn{} चतुरंशपरम्परायाः पुनः कार्त्स्न्येन लाभाय त्रिभिरेव शरवर्गो हर्तव्यः, यतश्चतुरंशपरम्परासमुदायः कृत्स्नोऽपि त्र्यंशत्वमेवापद्यते\Dn{}}
\HeadD{Summing an endless succession}
\Row{\Mk{mG17.148}{0}{0}{59}{59}But how do we know it grows that far, and no farther? Here is the answer. Take an endless succession of parts of parts, always using the same denominator. When you add all those infinitely many parts, the sum is in every case the fraction of the original whole whose denominator is 1 less than the denominator at each step. Let me show it first for the succession of quarters.}{कथं पुनस्तावदेव वर्धते तावद्वर्धते च\Dn{} उच्यते\Dn{} एवं यस्तुल्यच्छेदपरभागपरम्पराया अनन्ताया अपि संयोगः तस्यानन्तानामपि कल्प्यमानस्य योगस्याद्यावयविनः परम्परांशच्छेदादेकोनच्छेदांशसाम्यं सर्वत्रापि समानमेव\Dn{} तद्यथा— चतुरंशपरम्परायामेव तावत् प्रथमं प्रतिपाद्यते\Dn{}}
\Row{\PrEn{G111}{107}Take the twelfths of a quantity. Three of them make a quarter. Four of them make a third. So the group of three falls a quarter short of filling the group of four that makes the third. Now take a quarter of that third. Three quarters of it leave it short too, by a quarter of that quarter. Each quarter of any of the first three twelfths is the same size as a quarter of the fourth twelfth, since it too is a twelfth of the whole. So a quarter of the first three twelfths equals three quarters of the fourth twelfth, and only its last quarter is left. The part left over is equal to each of the other parts, so their quarters are equal one for one as well. Thus a quarter of those three parts is exactly three quarters of the fourth part, and there too only its last quarter is left. That alone is what the original third still lacks.}{\PrSa{G111}{107}ये राशेर्द्वादशांशास्तेषां त्रिकं हि चतुरंशः\Dn{} चतुष्कं च त्र्यंशः\Dn{} तच्चतुष्टये त्र्यंशात्मके भागत्रयं चतुरंशेनापूर्णम्\Dn{} यः पुनस्तस्य चतुर्थोंऽशः तस्यापि पादत्रयं चतुरंशस्य चतुरंशेनापूर्णम्\Dn{} द्वादशांशानां त्रयाणां ये पादास्तत्तुल्या एव तस्यापि चतुर्थस्य, तस्याप्यवयविनो द्वादशांशत्वात्\Dn{} तस्मात् त्रयाणां तुर्यांशः तत्तुर्यांशत्रयतुल्य इति तस्य चरमः पाद एवावशिष्टः\Dn{} तत्राप्यवशिष्टस्यान्येषां च परस्परं साम्यात् तुरीयोंऽशोऽपि प्रत्येकं तुल्यः\Dn{} इति त्रयाणां तुर्यांशश्चतुर्थपादत्रयतुल्य एवेति तत्रापि तत्तुरीयांश एवावशिष्टः\Dn{} ततस्तेनैवावयविनस्तृतीयांशस्यापरिपूर्तिः\Dn{}}
\Row{\Mk{mG17.161}{215}{215}{60}{60}At every step, the combined quarters of the preceding three parts fill three quarters of the gap that is still left in the third. So in taking the successive quarters of the twelfth, the sum of the parts already taken always falls short of a third by just the last part left over. Do not count the succession of those last quarters in the sum. The denominator of the part left over is the product of as many 4s as the number of times you have added the successive quarters. Its numerator is just 1. So the shortfall from a third of the arrow square is just one such fraction of a twelfth, with the product of those successive 4s in the denominator. We take the sum to be a third not merely because the shortfall keeps getting exceedingly small, but because the process, whether you follow it in thought or carry it out, has no end. It is just because the operation goes on without end, with some of it always left to do, that the sum appears not to fill the third. But gather that whole succession of operations together here, each of them leaving something still to do, and the third is filled. You can see this too from the calculation called geometric progression, with a multiplier of 4.}{एवमवशिष्टस्य तृतीयांशनिम्नभागस्य पूर्वपूर्वपादत्रयतुर्यांशसमुदायेन शिष्टांशस्य सर्वदापि पादत्रयपूरणं स्यादिति द्वादशांशस्य चतुरंशभागप्राग्भागेषु चरमांशेनैकेनैव सर्वदा त्र्यंशस्य निम्नता\Dn{} तत्र न चतुर्थाङ्घ्रिपरम्परा ग्राह्या\Dn{} तत्र यावत्कृत्वस्तत्तच्चतुरंशाः क्षिप्ताः तावत्कृत्वो न्यस्तानां चतुष्काणां राशीनां तेषां घातच्छेदस्तस्य\Dn{} अंशः पुनरेक एव\Dn{} तस्माद् द्वादशांशस्य चतुष्कपरम्पराघातांशक एक एव शरवर्गत्र्यंशान्निम्नोंऽशः\Dn{} तस्य पुनः पुनरतिसूक्ष्मत्वादेव न केवलं त्र्यंशत्वेनाङ्गीकारः, निरूप्यमाणस्य वा क्रियमाणस्य वानन्त्यात्\Dn{} आनन्त्यादेव शिष्टत्वादेव कर्मणस्तस्यापरिपूर्तिर्भाति\Dn{} एवं सर्वदापि सावशेषाणां कर्मणां परम्परायां कार्त्स्न्येनाकृष्यात्र सन्निहितायां परिपूर्तिः स्यादेवेति निश्चीयते चतुर्गुणोत्तरे गुणोत्तराख्ये गणितेऽपि\Dn{}}
\Row{There the far end is broad, since you start from 1. Here you start from the large quantity, so terms do not grow by a factor of 4. Each is a quarter of the one before. So as many times as the last fraction fits into the whole sum here, just so many times does 1 fit into it there. Take that series backward too and each term is a quarter of the last instead of 4 times as large. That is why it is like the tip of a needle. That is all the difference between the two. That series ends at 1. So it is not infinite. Hence the “less 1” there. Here, though, there are infinitely many terms. To take them all in, you simply add the fraction with a denominator 1 less. That is why the rule for a geometric progression says “less 1”: it says to reduce by 1.}{तत्र पृथ्वग्रत्वं रूपात् प्रभृत्यारभ्यमाणत्वात्\Dn{} अत्र महतः प्रभृति चतुरंशानां न चतुर्गुणोत्तरत्वं चतुरंशोत्तरत्वमेव स्यात्\Dn{} तेनात्र चरमांशस्य कृत्स्नधने यावत्य आवृत्तयः स्युस्तत्र रूपस्य तावदावृत्तिः\Dn{} तस्याप्युत्क्रमेण निरूप्यमाणस्य चतुरंशोत्तरत्वमेव न चतुर्गुणोत्तरत्वम्\Dn{} अत एव सूच्यग्रतुल्यत्वं च\Dn{} तत्रेयानेवोभयोर्विशेषः\Dn{} तस्य पर्यवसानं स्याद् रूपे\Dn{} अतो नानन्त्यम्\Dn{} अत एकोनत्वं तस्य\Dn{} अत्र पुनरानन्त्याद् अनन्तानां कार्त्स्न्येन परिगृहीतत्वायैकोनच्छेदांशक्षेपणमेव कार्यमिति\Dn{} अत एव तत्र गुणोत्तरे व्येकमिति व्येकत्वोक्तिः\Dn{}}
\HeadD{Finite geometric sums}
\Row{\PrEn{G112}{108}\Mk{mG17.180}{216}{216}{61}{61}You can see this clearly in a series that doubles, so I will show the reasoning for that too. With eight terms, the result of the multiplying and squaring is the product of as many 2s as there are terms, not the last term. The last term is the product of seven 2s, since in a series that starts at 1 and doubles, the first 2 is in the second place. The third place has twice that. So in the third place you have the product of two 2s, not of three 2s. Thus the last term is the product of as many 2s as there are terms less 1, since the first term is 1. Or put down 1 first and then put down a 2 in every remaining place. Multiply all the entries, one for each term, to get the last term. It makes no difference which way you do it. Multiplying a number by 1 makes no difference to the number itself. When you count meters, on the other hand, even a single syllable can take two forms, heavy and light. So put down as many 2s as there are syllables and multiply them together to get the number of meters.}{तत्र तावद् द्विगुणोत्तरपरम्परायां विस्पष्टतास्तीति तद्युक्तिरपि प्रदर्श्यते\Dn{} तत्र यदाष्टसङ्ख्यो गच्छस्तत्र गच्छतुल्यानां द्विकानां घात एव गुणवर्गजं फलं न तच्चरमधनम्\Dn{} \PrSa{G112}{108}सप्तानां द्विकानां घात एव तत्र चरमधनम्, यत एकादिद्विगुणोत्तरे द्वितीयपद एव द्विकं स्यात्\Dn{} ततस्तद्विगुणं तृतीये\Dn{} अतो द्विकयोर्घात एव तृतीये, न त्रयाणां द्विकानां घातः\Dn{} तस्मादेकोनगच्छतुल्यानां द्विकानां घातोऽन्त्यधनम्, आदे रूपतुल्यत्वात्\Dn{} यद्वा आदौ रूपं विन्यस्य पुनरेकोनगच्छतुल्येषु स्थानेषु द्विकानि च विन्यस्य गच्छतुल्यानां तेषां द्विकानां संवर्गोऽन्त्यधनम् उभयोर्विशेषाभावात्\Dn{} एकगुणितस्य केवलस्य च विशेषाभावात्\Dn{} वृत्तसङ्ख्यायां पुनरेकाक्षरस्यापि गुरुलघुभेदेन भेदद्वय संभवाद् अक्षरसङ्ख्यातुल्यस्थानेषु द्विकानि विन्यस्य तेषां परस्परगुणनेन वृत्तसङ्ख्यानेया\Dn{}}
\Row{Here, though, applying the multiplying and squaring with the number of terms equal to a given position gives the value in the next position. So with eight terms it gives just twice 128, the value in the eighth position. Subtract 1 from that and you have the sum of the eight terms of the geometric progression. For as you add the values in the next-to-last place and the places before it, the sum falls short of the value in the eighth place by the value in whichever place you have reached. Look at the next-to-last term: it is 64. It falls short of the last term by just that much, so the two are not equal. Going on back, at each step what you add is half the preceding amount, and that is just how much is still lacking. Even when you add the first term, which is 1, the sum is short by 1. So the sum of all the terms before the last is 1 less than the last. That is why twice the last term less 1 gives the whole sum.}{अत्र पुनः पदतुल्येन गच्छेन तदनन्तरपदधनमेव गुणवर्गजं स्यादित्यष्टमपदगतादष्टाविंशत्युत्तरशताद् द्विगुणमेवाष्टसङ्ख्येन गच्छेनानीतं गुणवर्गफलम्\Dn{} तत् पुनर्व्येकमष्टपदस्थगुणोत्तरसमुदायः\Dn{} अष्टमपदे उपान्त्यादिपदगतधनसंयोगे अष्टमात् पदात् तत्तत्पदधनतुल्येन न्यूनत्वात्\Dn{} तथाहि~— उपान्त्यपदगतं चतुष्षष्टिसङ्ख्यम्\Dn{} तस्यान्त्येन साम्याभावस्तावतैव न्यूनत्वात्\Dn{} एवं तदुपर्युपर्यर्धं तावता तावता न्यूनमित्येकसङ्ख्ये आदिमे क्षिप्तेऽप्येकेन न्यूनता स्यादिति पूर्वसमुदायस्यान्त्याद् व्येकत्वम्\Dn{} अत एवान्त्यधनं द्विघ्नं व्येकं सर्वधनं स्यात्\Dn{}}
\Row{\Mk{mG17.196}{217}{217}{62}{62}Here, instead of using the multiplier less 1 as in a geometric progression, you divide by the denominator less 1, since you start from the large quantity. There is no multiplying from one term to the next. So this is just a succession of parts of parts. What happens with the successive quarters here also happens with a geometric progression whose terms grow by a factor of 4 if you read it backward: each term is just a quarter of the one before. So to get the whole sum at once you divide by the multiplier less 1: by 3 when the multiplier is 4, and so on. Here too you just divide by the denominator less 1. It is because this succession is endless that we say “less 1.” The only difference is that you have to subtract 1. If there too you start at the upper end and carry the succession of parts of parts past 1, going on below it without end, then do not perform the operation “less 1” when you take in the whole succession.}{तत्र व्येकगुणोत्तरस्थाने पुनरत्र व्येकच्छेदहरणमेव युक्तं, महतो राशेरारभ्यमाणत्वात्\Dn{} न पुनरुत्तरोत्तरं गुणितत्वम्\Dn{} अतो भागप्रभागपरम्परैवेयम्\Dn{} अत्र यथा चतुरंशपरम्परा एवं गुणोत्तरेऽपि प्रातिलोम्येन निरूप्यमाणस्य चतुर्गुणोत्तरत्वे चतुरंशपरत्वमेव स्यात्\Dn{} अतो व्येकेन गुणेन चतुर्गुणोत्तरादौ त्र्यादिभिरेव सर्वेषां युगपदानयने हरणं कार्यम्\Dn{} एवमत्रापि व्येकच्छेदेनैव हर्तव्यम्\Dn{} अस्यानन्त्याद् व्येकमित्युक्तम्\Dn{} एकशोधनमेव कार्यमित्येव विशेषः\Dn{} यदि तत्राप्यूर्ध्वत एवारभ्य भागप्रभागादिपरम्पराया रूपमतीत्यापि तदधोऽप्यानन्त्यं कल्प्यते तर्हि कार्त्स्न्येनाकर्षणाय व्येकमित्येतत् कर्म न कर्तव्यम्\Dn{}}
\Row{\PrEn{G113}{109}Let me give an example with four terms growing by a factor of 3. With a factor of 2, the factor less 1 is just 1, so you cannot see the effect. It is with a factor of 3, or a succession of thirds, that division by the factor less 1 makes a difference. Put down 4 for the number of terms and halve it twice. Set down two squaring marks. You cannot halve again, so just drop the 1. That is why you always put a multiplication mark at the end of the row of marks. The multiplication mark tells you first to multiply by 3. That turns 1 into 3. Square that 3 twice and you get 81. Subtract 1 and 80 remains. The multiplier less 1 is 2. Divide 80 by that 2 and you get 40. You can also check it by addition. Add 1 and 3 and you get 4. Add 9 to that and you get 13. Add 27 to that and you get 40.}{त्रिगुणोत्तरे चतुर्गच्छे तावदुदाहरिष्यामः\Dn{} द्विगुणोत्तरे व्येकगुणस्यैकत्वाद् अस्पष्टत्वात् त्रिगुणोत्तर एव त्र्यंशपरम्परायां वा व्येकगुणहरणे विशेषः स्यादिति\Dn{} \PrSa{G113}{109}तत्र चतुस्सङ्ख्यं गच्छं विन्यस्य द्विरर्धीकरणं कार्यम्\Dn{} ततो वर्गचिह्नद्वयं च स्थाप्यम्\Dn{} पुनरर्धीकर्तुमशक्यत्वात् तदेकत्याग एव कार्यः\Dn{} अत एव सर्वत्र चिह्नेष्वन्ते गुणचिह्नस्थापनं क्रियते\Dn{} तत्र गुणनचिह्ननिमित्तं प्रथमं त्रिभिर्गुणनं कार्यम्\Dn{} रूपस्य तस्य त्रिकस्य पुनर्द्विर्वर्गीकरणे कृते एकाशीतिः संपद्यन्ते\Dn{} तस्या व्येकत्वेऽशीतिः शिष्यते\Dn{} तत्र व्येकगुणो द्विकः, तेन द्वाभ्यां हृताशीतिश्चत्वारिंशत्\Dn{} तत् सङ्कलितेनापि निर्णेतुं शक्यम्\Dn{} एकस्य त्रिकस्य च सङ्कलितं चतुष्कं तस्य नवकस्य च त्रयोदशकं तस्य सप्तविंशतेश्च चत्वारिंशत्\Dn{}}
\HeadD{Taking in the whole tail}
\Row{Now go backward from 27, with each term a third of the one before, and go even past 1. Take a third of it and then a third again, over and over. In the 40 already added, the last term of this series of thirds is 1. Divide it by 2, the denominator less 1. The result is half of 1. Add that to 40 and you get 40\,\Fr{1}{2}, the sum of all those infinitely many quantities. That is how you take in the whole tail. In just the same way here, when you add a third of the arrow square to the arrow square itself, you have added the entire succession of quarters.}{तत्र यदि सप्तविंशतेः प्रभृत्युत्क्रमेण पूर्वपूर्वत्र्यंशात्मकानां रूपमतिक्रम्यापि तत्त्र्यंशत्वम् एवं पुनः पुनरपि तत्त्र्यंशः\Dn{} एवं त्र्यंशपरम्परायां तत्र चत्वारिंशत्सङ्ख्ये यच्चरममेकरूपं तद्व्येकेन छेदेन द्विसंख्येन हरेत्\Dn{} तत्फलं रूपस्यार्धम्\Dn{} तस्मिंश्चत्वारिंशति प्रक्षिप्ते सार्धचत्वारिंशत् तेषामनन्तानां सकलानामपि राशीनां संयोगः स्यात्\Dn{} एवं पुच्छभागस्य कार्त्स्न्येनाकर्षः\Dn{} एवमत्रापि चतुरंशपरम्परायास्तस्य शरवर्गे स्वत्र्यंशे क्षिप्ते चतुरंशपरम्परा कार्त्स्न्येन संयुक्ता स्यात्\Dn{}}
\Row{Let me give an example with a factor of 10 too. It is especially easy in that case. Take 9 as the first term of an 18-term series whose terms grow by a factor of 10. Read backward from 900,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000. Each lower place has just one digit, a 9. It is just by being in a different place that it is a tenth in one direction and 10 times as much in the other. So the digits are the same in all 18 places. Take the succession of tenths from the 9 in the 18th place down to the 9 in the units place, and suppose that the parts in the still lower places taper like the tip of a needle and go on without end. Take the multiplier or denominator less 1: all you need to add is a ninth of the 9 in the units place, since that whole succession comes to exactly one unit.}{दशगुणोत्तरेऽप्युदाहरिष्यामः, तत्रातिलाघवं स्यादिति\Dn{} तद्यथा~— नवकमादिं प्रकल्प्य दशगुणोत्तरराशयोऽष्टादशकगच्छस्य प्रातिलोम्येन गण्यमानाः परार्धनवकात् प्रभृत्यधोधःस्थानेऽप्यङ्कानां नवकमेकः स्यात्\Dn{} स्थानान्तरगतत्वादेव दशांशत्वं दशगुणोत्तरत्वं च\Dn{} अतोऽष्टादशसु स्थानेषु समा एवाङ्काः\Dn{} एवमष्टादशस्थाननवकात् प्रभृत्येतत्स्थानगतनवकान्तं या दशांशपरम्परा तत्रापि सूच्यग्रतया तत्तदधोधोंशानामप्यानन्त्यं कल्प्येत\Dn{} गुणकस्य वा छेदस्य वापि व्येकस्य एकस्थानगतनवांश एव प्रक्षेप्यः, तत्परम्परायाः सकलस्यापि रूपस्यैकस्मिन् रूप एव परिसमाप्तत्वात्\Dn{}}
\Row{\PrEn{G114}{110}Add that 1 to the 9 in the units place and carry over the resulting 10. The odd place is left at zero. The second 9 and the carry also make 10, so that place too is zero. And so the 9s in the hundreds and higher places make 10 with what is carried from each preceding place. Carry the whole amount forward and all 18 places are left at zero. In just this way a 1 is carried out of the 18th place into the 19th as well. So the sum of the whole infinite succession of tenths beginning at 900,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000 is exactly 1,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000, no more and no less. Thus we have established that it is not smaller or larger by even the tiniest amount. Only when you cut off the tail and make some term or other the first term should you subtract 1. Not when the terms are without number. There you only divide by the denominator less 1.}{आदिस्थानगतनवके तस्मिन् रूपे क्षिप्ते सति तत्र शिष्टाया दशक आरोपणेन विषमस्थानं शून्यमेव स्यात्\Dn{} द्वितीयनवकेऽप्यारोपितेन सह दशकत्वात् तत्स्थानमपि शून्यमेव\Dn{} एवं शतादिस्थानगतानां नवकानां पूर्वपूर्वारोपितेन सह दशकत्वापत्तेस्ततः कार्त्स्न्येनारोपणात् शून्यत्वमेव स्थानाष्टादशकानाम्\Dn{} एवमष्टादशात् स्थानादप्यारोपितमेकमेकोनविंशेऽपि स्थाने स्यात्\Dn{} एवं परार्धनवकात् प्रभृति या दशांशपरम्परानन्ता तत्सकलयोगे परार्धदशकमेव नाप्यधिकं नाप्यूनम्\Dn{} \PrSa{G114}{110}एवमणुमात्रेणापि न्यूनत्वमतिरिक्तत्वं वा न स्यादिति निर्णीतम्\Dn{} पुच्छच्छेदेन यस्यकस्यचिदादित्व एव व्येकत्वं कार्यम्\Dn{} न पुना राशीनामसङ्ख्येयत्वे\Dn{} तत्र व्येकच्छेदोद्धरणमेव केवलं युक्तम्\Dn{}}
\HeadD{Finding the arc from its Sine}
\Row{By the principle just given, add the arrow square increased by its third to the Sine square. You will then have taken in the full succession of parts of the Sine square and the full succession of parts of the arrow square. That is why the root is the arc belonging to that Sine, the half arc. Multiply it by the number of such arcs in the circle and you get the measure of the circumference too. So this makes it clear how to find the circumference as well. The method of finding Sines by subdivision in “In a circle, the product of the arrows” already gives the circumference. I put it this way too to make it easier and clearer. That is also why I gave the operation in the \emph{Golasāra}:}{एवमुक्तन्यायेन जीवार्धवर्गे सत्र्यंशं शरवर्गं क्षिप्त्वा ज्यावर्गांशपरम्परा शरवर्गांशपरम्परा च कार्त्स्न्येन गृहीते स्याताम्\Dn{} अत एव तन्मूलं तदर्धज्याया अर्धात्मकं धनुः स्यात्\Dn{} तद्वृत्ते पुनस्तावन्ति धनूंषि यावन्ति स्युः, तावद्गुणिते तस्मिंस्तत्परिधिसङ्ख्यापि स्यात्\Dn{} एवं परिध्यानयनमपि तत्र विस्पष्टं स्यात्\Dn{} वृत्ते शरसंवर्ग इति ज्याछेदविधानेनैव परिध्यानयने सिद्धे लाघवाय विस्पष्टत्वाय चैवमप्युक्तम्\Dn{} अत एव तत्कर्म मया गोलसारेऽप्युक्तं~—}
\VerseQ{\Mk{mG17.244}{0}{0}{63}{63}The square root of the arrow square increased by its third and by the Sine square is approximately the arc.}{“सत्र्यंशादिषुवर्गाज्ज्यावर्गाढ्यात् पदं धनुः प्रायः\Dn{}”}
\Row{But how can it be approximate if we have taken in the whole succession of parts? True. We have taken in the whole succession of quarters, insofar as they are quarters. It is approximate only because the terms are themselves only approximately quarters. What makes it approximate is the slight excess of the parts over their quarters. So the actual arc is larger than the arc found this way. For a larger arc the discrepancy is considerable. So the operation is only appropriate for a small arc. That is why “the arrow square increased by its third” is said only where one arrow is extremely small and the other extremely close to the diameter.}{इति\Dn{} कथं पुनरंशपरम्परायां कार्त्स्न्येन गृहीतायामप्यस्य प्रायिकत्वम्\Dn{} सत्यम्\Dn{} चतुरंशपरम्परा कार्त्स्न्येन गृहीता चतुरंशत्वस्यैव\Dn{} तत्परम्परायाश्चतुरंशत्वस्य प्रायिकत्वादेव प्रायिकत्वम्\Dn{} प्रायिकत्वमपीषदधिकत्वेनांशानां चतुरंशत आधिक्यादेव\Dn{} तत एवमानीताद् धनुषोऽप्यधिकमेव वास्तवं धनुः\Dn{} चापस्याधिक्ये पुनरन्तरं महदेव स्यात्\Dn{} अतोऽल्पत्व एवैतत् कर्म युक्तम्\Dn{} अत एवैकस्यात्यल्पत्वमितरस्य शरस्य व्यासात्यासन्नत्वं च यत्र स्यात् तत्रैवेदमुच्यते सत्र्यंशादिषुवर्गादिति\Dn{}}
\Row{The earlier passage puts it this way:}{तच्च प्राक्तनेन ग्रन्थेनोक्तं,}
\VerseQ{Find the Sine and the rest in a circle by this reasoning, over and over.}{“अर्धज्यादिकमेवं युक्तयानेयं मुहुर्मुहुर्वृत्ते\Dn{}”}
\Row{\Mk{mG17.257}{218}{218}{0}{0}Since all the Sines and arrows are in the form of surds, you cannot avoid the roughness that comes of leaving out their fractional parts. Even the principle of multiplying by a large square does not let you keep everything. It only gives you different degrees of exactness. With so many digits and so many repeated operations, the work is heavy and you may make a mistake. To avoid that, you can choose the diameter from the start so that the two arrows are very far apart and do not involve surds. Then the result is very exact and the calculation easy. That is why this rule was given.}{इति\Dn{} तत्र ज्याशराणां सर्वेषां करणीगतत्वाद् अवयवोपेक्षया जायमानस्य स्थौल्यस्य न परिहारः\Dn{} महावर्गगुणनन्यायेनापि न कृत्स्नपरिग्रहः स्यात्, सौक्ष्म्यतारतम्यमेव स्यात्\Dn{} तथाप्यङ्कबाहुल्यात् क्रियावृत्तिबाहुल्याच्च यत्नगौरवात् प्रमादश्च स्यात्\Dn{} तन्मा भूदिति प्रथमत एवातिविप्रकृष्टशरद्वयव्यासकल्पनया तेषामकरणीगतत्वेन चातिसूक्ष्मत्वं क्रियालाघवं च स्यादितीदं सूत्रमारब्धम्\Dn{}}
\HeadD{The difference between arc and Sine}
\Row{There is more. When working out a Sine, the very same rule lets you find either the Sine difference for the part of the arc already gone or still to go, or its full chord. How? It follows from the rule about “the arrow square increased by its third.” When you add the arrow square increased by its third to the Sine square, you get the arc square. So the amount added is just the difference between the squares of the Sine and the arc. Divide it by twice the Sine or by twice the arc and the quotient gives the difference between the Sine and the arc, by the principle explained earlier.}{अपिच ज्याग्रहणे चापगतगन्तव्यांशज्याखण्डानयनं वा तत्समस्तज्यानयनं वानेनैव सिध्यति\Dn{} कथम्\Dn{} सत्र्यंशादिषुवर्गादित्येतद्द्वारा तत्सिद्धिः\Dn{} तत्रार्धज्यावर्गे सत्र्यंशशरवर्गे युक्ते सति चापवर्गः स्यात्\Dn{} तेनार्धज्याचापयोर्वर्गान्तरमेवैतत्\Dn{} तदेव द्विघ्नया ज्यया द्विघ्नेन चापेन वा हृत्वाप्तं ज्याचापयोरन्तरं स्यादित्येतत् पूर्वप्रतिपादितन्यायेन सिध्यति\Dn{}}
\Row{\PrEn{G115}{111}\Mk{mG17.268}{0}{0}{64}{64}When you divide by twice the Sine, subtract the square of the quotient from the remainder. Or add the quotient to the divisor, divide by that, and add the new quotient. When you divide by twice the arc, add the square of the quotient to the remainder. Or subtract the quotient from the divisor, divide by what you get, and then subtract the new quotient. Both ways have already been shown. Or simply divide by the sum of the Sine and the arc. Then there is nothing to subtract or add. For the difference of the squares is just the product of the sum and the difference. That too has been shown.}{\PrSa{G115}{111}तत्र द्विघ्नया ज्यया ह्रियमाणे तत्फलवर्गः शेषाच्छोध्यः\Dn{} तत्सहितेन हारेण हृत्वा पुनरपि तत्फलं क्षेप्यं वा\Dn{} द्विघ्नचापेन ह्रियमाणे तत्फलवर्गः शेषे क्षेप्यः\Dn{} यद्वा हारात् फलं विशोध्य तेन हृत्वा पुनरपि तत्फलं शोध्यमित्येवं द्वयी गतिः पूर्वमेव प्रदर्शिता\Dn{} ज्याचापयोगेन वा ह्रियताम्\Dn{} तदा न शोधनक्षेपणे कार्ये\Dn{} यतो योगान्तराहतिरेव वर्गान्तरम्\Dn{} तच्च प्रतिपादितम्\Dn{}}
\Row{\Mk{mG17.276}{219}{219}{0}{0}But here we still have to see where the square of the arrow comes from. How do we get the arrow whose square, with a third added, has to be divided by the sum of the Sine and the arc? The arrow is just the square of the full chord of that arc divided by the diameter. Multiply the arrow by itself and you have its square. So the arrow square is the product of the two quotients you get by dividing the full chord square by the diameter. When multiplying two quotients, you can also divide the product of the dividends by the product of the divisors. We have already shown that changing the order makes no difference to the result. So the arrow square is just the fourth power of the full chord divided by the square of the diameter.}{कथं पुनः शरवर्गो जात इति चात्र निरूपणीयम्\Dn{} यस्य सत्र्यंशवर्गस्य ज्याचापयोगेन हरणं कार्यं तन्मूलभूतः शरोऽपि कथमानीत इति\Dn{} तस्यैव चापस्य समस्तज्यावर्गाद् व्यासेन हृतः खलु शरः\Dn{} स एव स्वेनैव हतः पुनस्तद्वर्गश्च\Dn{} तस्मात् समस्तज्यावर्गाद् व्यासहृतयोर्द्वयोर्घातः शरवर्गः\Dn{} तत्र फलयोः संवर्गे कार्ये हार्ययोर्घातात् हारघातेनापि हरणं कार्यम्, क्रमविशेषात् फलभेदाभावस्य पूर्वमेव प्रदर्शितत्वात्\Dn{} तस्मात् समस्तज्यावर्गवर्गो व्यासवर्गेण हृत एव शरवर्गः\Dn{}}
\Row{\Mk{mG17.283}{220}{221}{0}{0}To increase it by its third, multiply by 4 and divide by 3. A quantity increased by its third is 4 times its third. So with 3 also a divisor, the square of the diameter multiplied by 3 is the dividend. Since you have to multiply by 4, the dividend is the fourth power of the full chord multiplied by 4. Or divide the fourth power of the full chord by the divisor divided by 4. The diameter squared divided by 4 is just the radius squared. So use the square of the radius as divisor, not the square of the diameter. The fourth power of the full chord divided by that gives just the arrow square increased by its third. That in turn has to be divided by the sum of the Sine and the arc. Or first divide the fourth power of the full chord by the square of the Sine and the arc, and then divide by the square of the radius, since changing the order makes no difference to the result.}{तस्य पुनः स्वत्र्यंशाढ्यत्वाय चतुभिर्गुणनं त्रिभिर्हरणं च कार्यम्\Dn{} स्वत्र्यंशचतुष्कं हि सत्र्यंशम्\Dn{} तस्मात् त्रिकस्यापि हारकत्वाद् व्यासवर्गस्त्रिभिर्गुणितो हार्यः\Dn{} यत्पुनश्चतुर्भिर्गुणनं कार्यमिति तेन समस्तज्यावर्गवर्गश्चतुर्गुणितो हार्यः\Dn{} यद्वा चतुर्भिर्हृतेन हारकेण समस्तज्यावर्गवर्गो हर्तव्यः\Dn{} व्यासवर्गश्चतुर्भिर्हृतो व्यासार्धवर्ग एव\Dn{} तस्माद् व्यासार्धवर्गेणैव हर्तव्यः न व्यासवर्गेण\Dn{} तेन हृतो यः समस्तज्यावर्गवर्गः स एव सत्र्यंशः शरवर्गः\Dn{} स पुनर्ज्याचापयोगेनापि हर्तव्यः\Dn{} तत्रापि प्रथमं समस्तज्यावर्गवर्गो ज्याचापवर्गेणैव हृत एव वा व्यासार्धवर्गेण हर्तव्यः क्रमभेदेऽपि फलभेदाभावात्\Dn{}}
\HeadD{The cubic correction for the Sine}
\Row{\PrEn{G116}{112}\Mk{mG17.293}{0}{0}{65}{65}The divisor, the sum of the Sine and the arc, is about the same as twice the full chord. So it comes down to dividing the fourth power of the full chord by twice the full chord and then by the square of the radius. Now if you divide just by the full chord, the other divisor must be multiplied by 2. Twice the full chord was the divisor, and moving the doubling to the other divisor makes no difference to the result. The divisor, as we said, is 3 times the square of the radius. Double that and you have 6 times the square of the radius. That is the divisor here. What does it divide? The result obtained by dividing by the full chord alone. What you are dividing by the full chord is its fourth power. A fourth power divided by its own root is the cube, since the fourth power is the product of four equal factors. Divide by the original factor and you have what you had before multiplying by that fourth equal factor. Multiplying by it and then dividing by it takes you back to the same quantity. So a fourth power divided by its own root is just the product of three equal factors. Thus the cube of the full chord divided by 6 times the square of the radius is the difference between the arc and the Sine.}{अर्धज्याचापयोगो हारः प्रायेण द्विघ्नसमस्तज्यातुल्य एव\Dn{} तेन समस्तज्यावर्गवर्गो द्विघ्नया समस्तज्यया हृतो व्यासार्धवर्गेण हर्तव्य इत्यायातम्\Dn{} एवं हर्तव्ये यदि केवलयैव समस्तज्यया हरणं क्रियते तर्हि हारको द्वाभ्यां हन्तव्यः, यतः समस्तज्या द्विघ्ना हारक एवेति तस्मिन् कार्यं द्विगुणीकरणमन्यस्मिन् हारके कृतेऽपि फलस्य विशेषाभावात्, त्रिघ्नो व्यासार्धवर्गो हार इत्युक्तः\Dn{} स पुनर्द्विगुणितः षड्गुणो व्यासार्धवर्गः स्यात्\Dn{} स एवास्य हारः\Dn{} कस्य\Dn{} समस्तज्ययैव केवलया हृतस्य\Dn{} \PrSa{G116}{112}समस्तज्यावर्गवर्गस्यैव वर्गवर्गः पुनर्मूलेन हृतस्तस्या एव घनः स्यात्, यतः सदृशचतुष्कसंवर्गो वर्गवर्गः\Dn{} तस्मिन् पुनर्मूलेन हृते चतुर्थेन सदृशेन गुणनात् प्राग् यावान् तावानेव पुनस्तेन हत्वा तेनैव हृतेऽपि\Dn{} तस्मात् सदृशत्रयसंवर्ग एव वर्गवर्गः स्वमूलेन हृतः\Dn{} तस्मात् समस्तज्याघनात् षड्गुणितेन व्यासार्धवर्गेण हृतं धनुर्ज्यान्तरमेव\Dn{}}
\Row{That is why I said in the \emph{Tantrasaṅgraha}:}{अत एवोक्तं मया तन्त्रसङ्ग्रहे~—}
\VerseQ{\Mk{mG17.305}{0}{0}{66}{66}Take a sixth of the cube of the remaining arc and divide it by the square of the radius. Subtract this from the remaining arc and you get the Sine, with accuracy in proportion to how small the arc is. \Src{\emph{Tantrasaṅgraha}}}{“शिष्टचापघनषष्ठभागतो विस्तरार्धकृतिभक्तवर्जितम्\Dn{}\\ शिष्टचापमिह शिञ्जिनी भवेत् स्पष्टता भवति चाल्पतावशात्\DDn{}”}
\Row{When you use a sixth of the cube as the dividend, there is no need to multiply the square of the radius by 6, because the dividend has already been divided by 6. But the reasoning just given led to the cube of the full chord. Why did I say “cube of the remaining arc”? The full chord is always greater than half the sum of the Sine and the arc. So dividing by it gives a quotient that is too small. That is why the dividend needs to be a little larger than the cube. The principle you see in the differences of the Sine differences also shows that the dividend is a little larger than the cube.}{इति\Dn{} तत्र घनषष्ठांशस्य हार्यत्वे व्यासार्धवर्गस्य षड्गुणनं न कार्यं षड्भिर्हृतत्वाद्धार्यस्य\Dn{} समस्तज्याघन इत्येव पूर्वोक्तन्यायेनायातं तत् किं शिष्टचापघन इत्युक्तम्\Dn{} अर्धज्याचापयोगार्धात् समस्तज्यायाः सदैवाधिक्यमेव स्यात्\Dn{} ततस्तया हृतफलस्याल्पत्वं स्यात्\Dn{} तस्माद् घनादीषदधिकस्यैव हार्यत्वं युक्तम्\Dn{} खण्डज्यान्तरदृष्टेन न्यायेनापि हार्यस्य घनादीषदधिकत्वं सिद्धम्\Dn{}}
\Row{\Mk{mG17.313}{222}{222}{0}{0}What is this principle you see in the differences of the Sine differences? Take the difference between the Sine differences for each pair of successive arcs. You find that these differences start at 1 and increase by 1. So the amounts by which the second and later Sine differences fall short of the Sine of the first arc are just the running sums of the series that starts at 1 and increases by 1. Thus the differences between arcs of 2, 3, and more steps and their tabular Sines equal the sums of those running sums. And that is a little larger than the cube. For this is how you are told to find it:}{कः पुनः खण्डज्यान्तरदृष्टो न्यायः\Dn{} निरन्तरचाप द्वयखण्डान्तरमेकाद्येकोत्तरतया दृष्टम्\Dn{} ततः प्रथमचापज्यार्धाद् द्वितीयादिज्याखण्डस्य न्यूनांशा एकाद्येकोत्तरसङ्कलिततुल्या एव\Dn{} ततो द्वित्र्यादिचापानां तत्पिण्डज्यायाश्चान्तरमेकाद्येकोत्तरसङ्कलितैक्यतुल्यम्\Dn{} तच्च घनादीषदधिकम्\Dn{} यस्मात् तदानयनमेवमुक्तम्,}
\VerseQ{For a pile that begins with 1 and grows by 1, multiply three numbers, the first the number of terms and each 1 more than the one before. A sixth of the product is the pile. Or subtract from the cube of the number of terms plus 1 its root, and take a sixth of that. \Src{\emph{Āryabhaṭīya} 2.21}}{“एकोत्तराद्युपचितेर्गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{}\\ षड्भक्तः स चितिघनः सैकपदघनोविमूलो वा\DDn{}”}
\Row{Why do the differences of the Sine differences start at 1 and go up by 1? Because they increase as the base increases. That is why.}{इति\Dn{} कः पुनः खण्डज्यान्तराणामेकाद्येकोत्तरत्वे हेतुः\Dn{} भुजानुसारेण वर्धमानत्वमेव तद्धेतुः\Dn{}}
\HeadD{Sine differences and the cube rule}
\Row{But how could the gaps between successive Sine differences start at 1 and go up by 1 unless they grew in step with the base arc? Those gaps grow in proportion to the base Sine, not the arc, because it is the base Sine, not the arc, that is the wish here. So the fruit is not the same for each arc interval, and the increment must get smaller as you go, rather than staying the same from beginning to end as it does in the figure for a series. The Sine differences for the successive arcs get smaller and smaller, and the increment follows them. You can see it in the arc intervals themselves.}{ननु भुजाचापसमानवृद्धित्व एव एकाद्येकोत्तरत्वं युक्तम्\Dn{} नैव चापानुसारिणी खण्डज्यान्तरवृद्धिः भुजाज्यानुसारिण्येव, यतो भुजाज्याया एवात्रेच्छात्वं नतु चापस्य\Dn{} तस्मात् प्रतिचापखण्डमस्य फलस्य तुल्यत्वाभावाच्चयस्य क्रमेण न्यूनत्वमेव स्यात्, न पुनः श्रेढीक्षेत्रवदाद्यन्तमेकरूप एव\Dn{} चापज्याखण्डानां पुनःपुनर्न्यूनत्वात् तदनुसारेणैवास्य चयोऽपि\Dn{} तच्चापखण्डेष्वेव द्रष्टव्यम्\Dn{}}
\Row{\PrEn{G117}{113}\Mk{mG17.328}{223}{227}{0}{0}It only goes up by 1 as far as 210. The gap between 215 and 210 is the same as the gap between 210 and 205. And the gap between 22 and 7 is still only 15. If the gaps went up by 1 each time, the gap between the 23rd and 24th entries would have to be 23. The gap between the first and second is 1, you see, and if the gaps went up by 1 each time from there, this would be the 23rd gap. But the increment keeps falling short, so you must not subtract the full amount the rule of three gives when you take the corresponding cube as the wish. So at each step the wish has to be smaller than the cube. That is why Mādhava says:}{ञख्यन्तमेव ह्येकोत्तरत्वम्\Dn{} णाखिञख्योर्यावदन्तरं तावदेव पुनर्ञखिङख्योरपि\Dn{} \PrSa{G117}{113}एवं फछयोरन्तरमपि पञ्चदशैव\Dn{} एकोत्तरत्वे त्रयोविंशचतुर्विंशयोरन्तरेण त्रयोविंशत्या भाव्यम्\Dn{} यस्मात् प्रथमद्वितीयान्तरमेकं ततः पुनः क्रमेणैकोत्तरत्वेऽन्तरेषु त्रयोविंशं हि तत्, तस्मात् पुनःपुनश्च यस्य न्यूनत्वात् तत्तद्धनेच्छायास्त्रैराशिकानीतं कृत्स्नं न त्याज्यं स्यात्\Dn{} तस्मात् पुनःपुनः घनान्न्यूनयैवेच्छया भाव्यम्\Dn{} अत एवाह माधवः~—}
\VerseQ{\Mk{mG17.335}{228}{232}{67}{67}Here are the five numbers in order: 44 thirds; 33 seconds and 6 thirds; 16 minutes, 5 seconds, and 41 thirds; 273 minutes, 57 seconds, and 47 thirds; and 2,220 minutes, 39 seconds, and 40 thirds. Start with the bottom number. Multiply it by the square of the arc you want and divide by the square of the last arc. Subtract the quotient from the number just above it, and repeat, going up one number at a time. At the end do the same with the cubes and subtract from the arc itself. \Src{\emph{Tantrasaṅgraha}}}{“विद्वांस्तुन्नबलः कवीशनिचयः सर्वार्थशीलस्थिरो\\ निर्विद्धाङ्गनरेन्द्ररुङ्निगदितेष्वेषु क्रमात् पञ्चसु\Dn{}\\ आधस्त्याद् गुणितादभीष्टधनुषः कृत्या विहृत्यान्तिम-\\ स्याप्तं शोध्यमुपर्युपर्यथ घनेनैवं धनुष्यन्ततः\DDn{}”}
\Row{So right at the beginning of the quadrant, the difference between the Sine and the arc is greater than what the rule of three gives from the cube, and it follows the cube of one more than the number of terms, with its root subtracted. Farther along, you see it falling below what the cube gives. So somewhere the two must be equal as well. And that is near the beginning of the quadrant. So for an arc shorter than an eighth of a sign, the difference between Sine and arc that the rule of three gives from its cube is exact. Only farther on does it get rougher and rougher. That is what is meant by “with accuracy in proportion to how small the arc is.”}{इति\Dn{} तस्मात् पदादावेव घनात् त्रैराशिकानीताद् आधिक्यं ज्याचापान्तरस्य, विमूलसैकपदघनानुसारित्वं च\Dn{} उपर्युपरि घनायातादल्पत्वं च दृष्टम्\Dn{} तस्मात् क्वचित् साम्येनापि भाव्यम्\Dn{} तच्च पदादिसमीप एव\Dn{} तस्माद् राश्यष्टमांशचापादूनस्य चापस्य स्वघनात् त्रैराशिकानीतं ज्याचापान्तरं सूक्ष्ममेव\Dn{} तत उपर्युपर्येव स्थौल्यम्\Dn{} तदुक्तं~— ‘स्पष्टता भवति चाल्पतावशादि’ति\Dn{}}
\Row{\Mk{mG17.344}{233}{234}{0}{0}So to find the difference between Sine and arc for a shortfall or excess arc, divide the cube of that arc by 6 times the square of the radius. Subtract the quotient from the shortfall or excess arc itself, and what is left is its Sine. That also lets you find the Sine you want: multiply this Sine and the tabular Sine by each other’s Cosines and take the sum or difference of the products. But what is the reasoning behind the rule that begins “For a pile that begins with 1 and grows by 1”? Look there for all of that. I set out the reasoning for some of the rules here and had a wealthy Kauṣītaki named Nārāyaṇa write the explanation. That is the very explanation I am setting down here.}{तस्मादूनाधिकधनुषोर्ज्याचापान्तरानयने चापघनाद् व्यासार्धवर्गेण षड्गुणितेन हृत्वाप्तम् ऊनाधिकधनुष एव त्यक्तवा शिष्टं तस्यार्धज्यैव\Dn{} ततस्तस्याश्च पठितज्यायाश्च मिथः कोटिहतयोर्योगवियोगतोऽभीष्टज्यानयनमप्यनेनैव सिद्धम्\Dn{} का पुनरेकोत्तरादिसूत्रस्य युक्तिः\Dn{} तत्सर्वं तत्र द्रष्टव्यम्\Dn{} यन्मयात्र केषाञ्चित् सूत्राणां तद्युक्तीः प्रतिपाद्य कौषीतकिनाढ्येन नारायणाख्येन व्याख्यानं कारितम् अतस्तदेवात्र लिख्यते\Dn{}}
\HeadD{Finding a gnomon’s shadow}
\Row{Now he tells us how to find the shadow of a gnomon standing near a lamp post with the lamp at its top:}{अथ समस्तगतप्रदीपस्य दीपस्तम्भस्य समीपवर्तिनः शङ्कोश्छायानयनोपायमाह~—}
\VerseA{\Lat{śaṅkuguṇaṃ śaṅkubhujāvivaraṃ śaṅkubhujayor viśeṣahṛtam\\\relax yal labdhaṃ sā chāyā jñeyā śaṅkoḥ svamūlād dhi}Multiply the distance between the gnomon and the base by the gnomon and divide by the difference between the gnomon and the base. What comes out is to be known as the gnomon’s shadow, from its own foot.}{शङ्कुगुणं शङ्कुभुजाविवरं शङ्कुभुजयोर्विशेषहृतम्\Dn{}\\ यल्लब्धं सा छाया ज्ञेया शङ्कोः स्वमूलाद्धि\DDn{}}
\Row{\PrEn{G118}{114}The idea is that you find the unknown shadow once you know the heights of the lamp post and the gnomon and the distance between them. In “the distance between the gnomon and the base,” the word “base” means the lamp post, which serves as the base here. “Distance” means the space between. That is, the space between the foot of the gnomon and the foot of the lamp post. “Difference” means the amount by which they differ.}{इति\Dn{} ततः दीपस्तम्भस्य शङ्कोस्तयोरन्तरालस्य चेयत्तायामवगतायामज्ञातायाश्छायाया आनयनं क्रियत इति द्रष्टव्यम्\Dn{} शङ्कुभुजाविवरमिति भुजाशब्देन तद्रूपेण स्थितो दीपस्तम्भ उच्यते\Dn{} \PrSa{G118}{114}विवरशब्दोऽन्तरालवचनः\Dn{} शङ्कुमूलदीपस्तम्भमूलयोरन्तरालमित्यर्थः\Dn{} विशेषो विश्लेषः\Dn{}}
\Row{Here is the proof. You are simply using the known base and upright of a figure of the same nature to find the upright in another figure, just as you find the shadow of a 12-fingerbreadth gnomon from the great gnomon and the great shadow. But what figure is of the same nature as the one with the gnomon as its base and the shadow as its upright? Here it is. The part of the lamp post above the level of the gnomon’s tip is the base here. That is just the difference between the gnomon and the lamp post. The upright is the distance from the tip of the gnomon to the foot of that base. That is precisely the distance between the feet of the gnomon and the lamp post, since the distance between them is the same all the way up. Now use those two quantities in the rule of three: if the base in the other figure gives this much upright, how much does the base we want give?}{इयमत्रोपपत्तिः~— तुल्यस्वभावे क्षेत्रान्तरे ज्ञाताभ्यां भुजाकोटिभ्यां क्षेत्रान्तरगतायाः कोटेरानयनमेवात्र क्रियते, यथा महाशङ्कुमहाछायाभ्यां द्वादशाङ्गुलशङ्कोः छायायाः\Dn{} किं पुनस्तत्क्षेत्रं, यच्छङ्कुभुजकेन छायाकोटिकेन क्षेत्रेण तुल्यस्वभावम्\Dn{} उच्यते\Dn{} शङ्कुपरिमितात् प्रदेशाद् ऊर्ध्वगतो यो भागो दीपस्तम्भस्य सोऽत्र भुजा\Dn{} स पुनः शङ्कुदीपस्तम्भयोर्विश्लेष एव\Dn{} शङ्क्वग्रभुजामूलान्तरालं कोटिः\Dn{} तच्च शङ्कुमूलदीपस्तम्भमूलयोरन्तरालमेव, तयोरन्तरालस्य सर्वत्र तुल्यत्वात्\Dn{} ततस्ताभ्यां त्रैराशिकं~— यदि क्षेत्रान्तरगताया भुजाया इयती कोटिः, तदेष्टभुजायाः कियतीति\Dn{}}
\Row{But how are the two figures of the same nature? Here is the answer. In every case, what makes two figures of the same nature is that their bases and uprights grow or shrink in the same way. Suppose an increase or decrease in the upright of one figure gives a certain increase or decrease in the base. If the same increase or decrease in the upright of the other figure gives the same increase or decrease in its base, the two figures are of the same nature. Otherwise they are not. And that depends on the hypotenuse and the like. If the hypotenuses slant the same way in both, the base and upright also grow and shrink in the same way in both. Otherwise they do not.}{कथं पुनरनयोः क्षेत्रयोस्तुल्यस्वभावत्वम्\Dn{} उच्यते\Dn{} एतदेव हि सर्वत्रापि क्षेत्रयोस्तुल्यस्वभावत्वं, यदुभयत्रापि भुजाकोट्योर्वृद्धिह्रासयोरैकरूप्यम्\Dn{} एकस्मिन् क्षेत्रे कोटेर्यावत्याधिक्ये न्यूनत्वे वा जाते भुजाया यावदाधिक्यं न्यूनत्वं वा जातम्, अन्यस्मिन्नपि कोटेस्तावत्याधिक्ये न्यूनत्वे वा जाते भुजाया अपि तावदाधिक्यं न्यूनत्वं वा यदि स्यात् तर्हि तयोः क्षेत्रयोस्तुल्यस्वभावत्वं स्यात्\Dn{} इतरथा न\Dn{} तच्च कर्णादिना\Dn{} यदि कर्णस्य तिर्यक्त्वमुभयत्रापि समानं स्यात् तर्हि भुजाकोट्योर्वृद्धिह्रासयोरेकरूपत्वमपि स्यात्\Dn{} अन्यथा न\Dn{}}
\Row{\Mk{mG17.373}{235}{235}{0}{0}Look at it this way. Where the base and upright in two figures grow and shrink in the same way, the ratio of base to upright must also be the same. If the base is half the upright in one, it is half the upright in the other. Or if the base is a third of the upright in one, it is a third of the upright in the other. The same holds for other ratios. But how do we know that? Here is how. Take an upright of a given length in one figure and look at the base that goes with it. In the other figure, an upright of that same length gives a base of exactly the same length, because the base and upright grow in just the same way in both. So their ratio has to be the same too. And so we know that, wherever two figures have the same ratio of base to upright, those sides do grow and shrink in the same way. And the ratios of base to upright are equal only when the slant of the hypotenuse is the same in both figures.}{तद्यथा~— यस्मिन् क्षेत्रद्वये भुजाकोट्योर्वृद्धिह्रासयोरैकरूप्यं तत्र भुजाकोट्योर्विभागोऽपि तुल्य एव स्यात्\Dn{} यद्येकस्मिन् कोट्यर्धतुल्या भुजा तर्ह्यन्यस्मिन्नपि कोट्यर्धतुल्यैव भुजा\Dn{} यदि वैकस्मिन् कोटेस्त्र्यंशतुल्या भुजा तर्ह्यन्यस्मिन्नपि कोटेस्त्र्यंशतुल्यैव भुजा\Dn{} एवं विभागान्तरेष्वपि द्रष्टव्यम्\Dn{} कथं पुनरिदमवसीयत इति चेत्\Dn{} उच्यते\Dn{} एकस्मिन् क्षेत्रे यावत्यां कोट्यां यावती भुजा, अन्यस्मिन्नपि तावत्यां कोट्यां तावत्येव भुजा भवति, उभयत्रापि भुजाकोट्योरेकेनैव प्रकारेण प्रवृद्धत्वात्\Dn{} अतस्तयोर्विभागोऽपि तुल्य एव स्यात्\Dn{} अतो यस्मिन् क्षेत्रद्वये भुजाकोट्योर्विभागस्य तुल्यत्वं तत्र तयोर्वृद्धिह्रासयोरैकरूप्यमस्त्येवेति निश्चीयते\Dn{} भुजाकोटिविभागतुल्यत्वं च कर्णतिर्यक्त्वं चोभयत्रापि तुल्यत्व एव भवति\Dn{}}
\HeadD{Why equal slants give equal ratios}
\Row{\PrEn{G119}{115}You can show this with a drawing. On level ground draw a line 20 fingerbreadths long running due east and west. From its western end draw a line 10 fingerbreadths long running due north and south. The first line is the upright, and the second is the base. Now draw a line from the tip of the upright to the tip of the base. That is the hypotenuse. Here the base is half the upright.}{तदिदं छेद्यके प्रदर्श्यते\Dn{} \PrSa{G119}{115}समे भूपृष्ठे विंशत्यङ्गुलपरिमितां समपूर्वापरदिशा स्थितां रेखां कृत्वा तस्याः पश्चिमाग्रात् प्रवृत्तां समदक्षिणोत्तरदिशा स्थितां दशाङ्गुलपरिमितां रेखां कुर्यात्\Dn{} तत्र प्रथमा कोटिः, द्वितीया भुजा\Dn{} पुनः कोट्यग्रात् प्रवृत्तां भुजाग्रप्रापिणीं रेखां कुर्यात्, सा कर्णः\Dn{} अत्र कोट्यर्धतुल्या भुजा\Dn{}}
\Row{Now lay a straight rod as long as the hypotenuse along that line. Hold down with a finger either the end touching the upright or the end touching the base, and move the other end a little toward the crossing of the base and upright. If you move the end that touches the base, the hypotenuse slants a little less. If instead you move the end that touches the upright, it slants a little more. So too, moving the end that touches the base makes the base a little shorter, and moving the end that touches the upright makes the upright a little shorter. So whether the hypotenuse slants less or more, the ratio of base to upright in the new figure is not the same as in the first. The two sides therefore do not grow and shrink as they did in the first figure either. So the change in the slant of the hypotenuse gives a figure unlike the first.}{पुनः कर्णपरिमितामृज्वीं काञ्चिच्छलाकां कर्णरेखायां विन्यस्य तस्याः कोट्या संस्पृष्टमग्रं वा भुजया संस्पृष्टमग्रं वाङ्गुल्यावष्टभ्यान्यदग्रं भुजाकोटिसम्पाताभिमुखं किञ्चित् सारयेत्\Dn{} तत्र यदि भुजया संस्पृष्टमग्रं सार्येत तदा कर्णस्य तिर्यक्त्वं किञ्चिन्न्यूनं भवति\Dn{} यदि पुनः कोट्या संस्पृष्टमग्रं सार्येत तदा कर्णतिर्यक्त्वं किञ्चिदधिकं स्यात्\Dn{} तथा भुजया संस्पृष्टस्याग्रस्य सारणे कृते भुजायाः किञ्चिन्न्यूनत्वं स्यात्, कोट्या संस्पृष्टस्याग्रस्य सारेण कोटेः\Dn{} तेन कर्णतिर्यक्त्वस्य न्यूनत्वेऽधिकत्वे च तस्मिन् क्षेत्रे भुजाकोट्योर्विभागः पूर्वक्षेत्रवन्न स्यात्\Dn{} अत एव तयोर्वृद्धिह्रासावपि पूर्वक्षेत्रवन्न स्याताम्\Dn{} तस्मात् कर्णतिर्यक्त्वस्य वैलक्षण्यात् पूर्वक्षेत्रविलक्षणमेवैतत् क्षेत्रम्\Dn{}}
\Row{But suppose you slide the rod lying on the hypotenuse a little toward the crossing without changing its slant, so as to make another figure. The rod will then meet the base and upright a little short of their tips. So both the base and the upright are now a little shorter. The base has shortened by just half as much as the upright. How do we know that? Here is how. If you slide the rod all the way to the crossing without changing its slant, the base and upright both shrink away entirely. At that point the base has shrunk by half as much as the upright, since the base is half the upright. So even before the rod reaches the crossing, we know that the base shrinks by half as much as the upright. So the ratio of base to upright in the second figure is the same as in the first, since the lengths have decreased in that very ratio. The same reasoning applies to every other ratio.}{यदि पुनः कर्णरेखायां विन्यस्तां शलाकां तिर्यक्त्वमबाधित्वा भुजाकोटिसम्पाताभिमुखं किञ्चिदुत्सार्य क्षेत्रान्तरं सम्पाद्येत, तदा भुजाकोट्योरग्राभ्यां किञ्चिदध एव शलाकायाः संयोगः स्यात्\Dn{} तेन भुजाकोट्योरुभयोरप्यत्र किञ्चिन्न्यूनत्वं जातम्\Dn{} तत्र कोटेर्यावन्न्यूनत्वं जातं तदर्धतुल्यमेव भुजाया न्यूनत्वम्\Dn{} कथं पुनरिदमवसीयते\Dn{} उच्यते\Dn{} यदि शलाकातिर्यक्त्वमबाधित्वैव भुजाकोटिसम्पातावधि सार्येत तर्हि भुजाकोट्योरुभयोरपि साकल्येनैव ह्रासः स्यात्\Dn{} तत्र कोटिह्रासार्धतुल्यो भुजाह्रासः, कोट्यर्धतुल्यत्वाद् भुजायाः\Dn{} अतो भुजाकोटिसंपातप्राप्तेः प्रागपि कोटिह्रासार्धतुल्यो भुजाह्रास इति निश्चीयते\Dn{} अतो द्वितीये क्षेत्रेऽपि प्रथमक्षेत्रतुल्य एव भुजाकोट्योर्विभागः, विभागानुसारेणैव ह्रासस्य जातत्वात्\Dn{} एष एव न्यायो विभागान्तरेष्वपि द्रष्टव्यः\Dn{}}
\Row{\PrEn{G120}{116}So wherever the hypotenuses have the same slant, the ratio of base to upright must also be the same. That is why the base and upright also grow and shrink in the same way. And here the hypotenuses of the two figures do have the same slant. The string from the top of the lamp post to the tip of the shadow is the hypotenuse of the figure whose base is the lamp post and whose upright is the distance from the foot of the lamp post to the tip of the shadow. The part of the string below the tip of the gnomon is the hypotenuse of one of our two figures. The part above the tip of the gnomon is the hypotenuse of the other. So the two hypotenuses are just parts of one and the same hypotenuse. That is why they have the same slant. And that is why you can use the rule of three with the two figures. So the whole rule is clear.}{तदेवं सर्वत्रापि कर्णतिर्यक्त्वस्य तुल्यत्वे भुजाकोटिविभागस्यापि तुल्यत्वमेव स्यात्\Dn{} अत एव भुजाकोट्योर्वृद्धिह्रासयोरपि तुल्यत्वं स्यात्\Dn{} अत्र च क्षेत्रद्वयगतयोः कर्णयोस्तिर्यक्त्वं तुल्यमेव\Dn{} दीपस्तम्भाग्रच्छायाग्रान्तरालवर्ति यत् सूत्रं दीपस्तम्भभुजकस्य दीपस्तम्भमूलच्छायाग्रान्तरालकोटिकस्य क्षेत्रस्य कर्णात्मकं तस्य शङ्क्वग्रादधोगतो यो भागः स एवात्रैकस्य क्षेत्रस्य कर्णः\Dn{} \PrSa{G120}{116}शङ्क्वग्रादूर्ध्वगतो यो भागः तस्य स एवान्यस्य कर्णः\Dn{} अत एकस्यैव कर्णस्यांशावेव तौ कर्णौ\Dn{} तस्मात् तयोस्तिर्यक्त्वं तुल्यमेव भवति\Dn{} अत एव तयोः क्षेत्रयोस्त्रैराशिकयोग्यत्वमप्यस्त्येव\Dn{} तस्मात् सर्वमवदातम्\Dn{}}
\HeadD{Finding the lamp post’s height}
\Row{Next he tells us how to find the unknown base and upright from two gnomons of equal height near a lamp post, their shadows, and the distance between the tips of those shadows:}{अथ दीपस्तम्भसमीपवर्तिनोस्तुल्यपरिमाणयोर्द्वयोः शङ्क्वोः छायाभ्यां छायाग्रयोरन्तरालेन शङ्कुभ्यां चाज्ञातयोर्भुजाकोट्योरानयनोपायमाह~—}
\VerseA{\Lat{chāyāguṇitaṃ chāyāgravivaram ūnena bhājitā koṭī\\\relax śaṅkuguṇā koṭī sā chāyābhaktā bhujā bhavati}Multiply the distance between the tips of the shadows by the shadow and divide by the difference: that is the upright. The upright, multiplied by the gnomon and divided by the shadow, is the base.}{छायागुणितं छायाग्रविवरमूनेन भाजिता कोटी\Dn{}\\ शङ्कुगुणा कोटी सा छायाभक्ता भुजा भवति\DDn{}}
\Row{Multiply the distance between the shadow tips by whichever shadow you choose and divide by the smaller quantity, the difference between the shadows. The quotient is the upright, that is, the distance from the tip of the shadow you multiplied by to the foot of the lamp post. Multiply that upright by the gnomon and divide by the corresponding shadow. This gives the base, which is the height of the lamp post. Here one gnomon stands near the lamp post, and the other stands a little farther away. All three, mind you, lie on a single line.}{इति\Dn{} छायाग्रयोरन्तरालमभीष्टया छायया गुणितं कृत्वा तस्मादूनेन छाययोर्विश्लेषेण विभज्य लब्धा कोटिर्भवति, यया छायया छायाग्रविवरं गुणितं तदग्रस्य दीपस्तम्भमूलस्य चान्तरालं भवतीत्यर्थः\Dn{} सा कोटी पुनः शङ्कुना गुणिता तच्छायया विभक्ता भुजा भवति, दीपस्तम्भपरिमाणं भवति\Dn{} अत्रैकः शङ्कुः दीपस्तम्भसमीपवर्ती, अन्यस्तु ततः किञ्चित् विप्रकृष्टदेशस्थः\Dn{} एते त्रयोऽप्येकसूत्रगताश्चेति द्रष्टव्यम्\Dn{}}
\Row{Here is the proof in a drawing. On level ground draw a line 80 fingerbreadths long running due north and south. From its northern end draw a line 60 fingerbreadths long running east. The first line is the longer upright. The second is the lamp post. Now from points 40 and 64 fingerbreadths south of the foot of the lamp post draw two lines 12 fingerbreadths long running east. These are the gnomons. Then start 10 fingerbreadths south of the foot of the nearer gnomon and draw a line through its tip to the top of the lamp post. From the southern end of the upright draw another line through the tip of the farther gnomon, again reaching the top of the lamp post. These two lines are hypotenuses. In both cases the shadow is the stretch between the hypotenuse and the foot of the gnomon.}{अत्र वासना छेद्यके प्रदर्श्यते~— समायामवनौ समदक्षिणोत्तरदिशा स्थितामशीत्यङ्गुलपरिमितां रेखामालिख्य तस्या उत्तराग्रात् प्रवृत्तां प्रागग्रां षष्ट्यङ्गुलपरिमितां रेखां कुर्यात्\Dn{} तत्र प्रथमाधिका कोटिः\Dn{} द्वितीया दीपस्तम्भः\Dn{} पुनर्दीपस्तम्भमूलाद् दक्षिणतश्चत्वारिंशदङ्गुलपरिमितात् चतुष्षष्ट्यङ्गुलपरिमिताच्च प्रदेशात् प्रवृत्ते प्रागग्रे द्वादशाङ्गुलपरिमिते रेखे\Dn{} तयोः शङ्कुत्वं च द्रष्टव्यम्\Dn{} पुनरासन्नस्य शङ्कोर्मूलाद् दक्षिणतो दशाङ्गुलपरिमितात् प्रदेशात् प्रवृत्तां तच्छङ्क्वग्रसंस्पर्शिनीं दीपस्तम्भाग्रप्रापिणीं रेखां कृत्वा कोटेर्दक्षिणाग्रात् प्रवृत्तां विप्रकृष्टशङ्क्वग्रसंस्पर्शिनीं दीपस्तम्भाग्रप्रापिणीमेव रेखां कृत्वा कुर्यात्\Dn{} तयोः कर्णत्वं च द्रष्टव्यम्\Dn{} उभयत्रापि कर्णशङ्कुमूलान्तरालं छाया\Dn{}}
\Row{Now draw a line from a point 10 fingerbreadths south of the foot of the farther gnomon to its tip. The part of the north–south line lying south of this new line is the difference between the shadows.}{पुनर्विप्रकृष्टस्य शङ्कोर्मूलाद् दक्षिणतो दशाङ्गुलपरिमितात् प्रदेशात् प्रवृत्तां तच्छङ्क्वग्रप्रापिणीं रेखामालिखेत्\Dn{} तस्या दक्षिणतः स्थितो यो दक्षिणोत्तररेखाभागः स छाययोर्विश्लेषः\Dn{}}
\HeadD{Comparing the two shadow figures}
\Row{\PrEn{G121}{117}\Mk{mG17.431}{236}{236}{0}{0}The smaller figure with the farther gnomon as its base and its shadow as its upright is of the same nature as the large figure. Its hypotenuse is part of the large figure’s hypotenuse, so the two have the same slant. Now the smaller figure is divided by its inner hypotenuse, the line drawn from 10 fingerbreadths past the foot of the farther gnomon to its tip. This divides it in the same way as the large figure’s inner hypotenuse, drawn from 10 fingerbreadths past the foot of the nearer gnomon to the top of the lamp post, divides the large figure. For the two inner hypotenuses also have the same slant. To begin with, the part of the large figure’s inner hypotenuse below the tip of the nearer gnomon has exactly the same slant as the inner hypotenuse in the smaller figure. How so? That part is the hypotenuse of the figure with the nearer gnomon as its base and its shadow as its upright. And the smaller figure’s inner hypotenuse is the hypotenuse of just such a figure. For the farther gnomon is equal to the nearer one, and the upright in this figure is equal to the nearer gnomon’s shadow. Equal bases and uprights therefore give the two hypotenuses the same slant.}{अत्र विप्रकृष्टशङ्कुभुजकं तच्छायाकोटिकं यदवान्तरं क्षेत्रं तन्महाक्षेत्रेण तुल्यस्वभावम्, अस्य कर्णस्य महाक्षेत्रैकदेशत्वेनोभयत्रापि कर्णतिर्यक्त्वस्य तुल्यत्वात्\Dn{} \PrSa{G121}{117}यः पुनरस्य शङ्कुमूलाद् दशाङ्गुलतः प्रवृत्तेन शङ्क्वग्रप्रापिणावान्तरकर्णेन कृतो विभागः स च सन्निकृष्टशङ्कुमूलाद् दशाङ्गुलतः प्रवृत्तेन दीपस्तम्भाग्रप्रापिणा महाक्षेत्रावान्तरकर्णेन कृतेन महाक्षेत्रविभागेन सरूप एव स्याद्, अवान्तरकर्णयोरपि तिर्यक्त्वस्य तुल्यत्वात्\Dn{} तथाहि~— सन्निकृष्टस्य शङ्कोरग्रादधोगतो यो भागो महाक्षेत्रावान्तरकर्णस्य तस्य तावदवान्तरक्षेत्रावान्तरकर्णतुल्यमेव तिर्यक्त्वम्\Dn{} कथम्\Dn{} स खलु सन्निकृष्टशङ्कुभुजकस्य तच्छायाकोटिकस्य क्षेत्रस्य कर्ण एव\Dn{} अवान्तरक्षेत्रावान्तरकर्णोऽपि तथाविधस्यैव क्षेत्रस्य कर्णः\Dn{} विप्रकृष्टशङ्कोः सन्निकृष्टशङ्कुतुल्यत्वात् तच्छायातुल्यत्वाच्च तत्कोटेः\Dn{} अतो भुजाकोट्योस्तुल्यत्वात् कर्णयोस्तिर्यक्त्वमपि तुल्यमेव स्यात्\Dn{}}
\Row{That is why the part above the gnomon’s tip also has the same slant as the smaller figure’s inner hypotenuse. One and the same hypotenuse cannot change its slant. So we have established that the inner hypotenuse of the large figure has the same slant as the inner hypotenuse of the smaller one. It follows that the upright is divided in the same way in both figures, since the division depends on the slant of the inner hypotenuse. If the two parts of the upright on either side of the inner hypotenuse in the large figure were equal, they would be equal in the smaller figure too. If instead the part north of the inner hypotenuse in the large figure were twice the part south of it, the part north of the inner hypotenuse in the smaller figure would also be twice the part south of it. The divisions match in every such case. So since the figures are of the same shape and are divided in the same way, we know we can apply the rule of three to them.}{अत एव शङ्क्वग्रादूर्ध्वगतस्यापि भागस्यावान्तरक्षेत्रावान्तरकर्णतुल्यमेव तिर्यक्त्वम्\Dn{} नह्येकस्मिन्नेव कर्णतिर्यक्त्वं भिद्यते\Dn{} अतो महाक्षेत्रावान्तरकर्णस्यावान्तरक्षेत्रावान्तरकर्णस्य च तिर्यक्त्वं तुल्यमेवेति स्थितम्\Dn{} तेन तत्कृतः कोटेर्विभागश्च क्षेत्रद्वयेऽपि सरूप एव स्याद्, अवान्तरकर्णतिर्यक्त्वाधीनत्वात् तस्य\Dn{} यदि महाक्षेत्रावान्तरकर्णोभयपार्श्वगतौ कोटिभागौ तुल्यौ स्यातां तर्ह्यवान्तरक्षेत्रावान्तरकर्णोभयपार्श्वगतौ कोटिभागावपि तुल्यावेव स्याताम्\Dn{} यदि पुनर्महाक्षेत्रावान्तरकर्णोत्तरतः स्थितः कोटिभागो दक्षिणतः स्थिताद् द्विगुणः, तर्ह्यवान्तरक्षेत्रावान्तरकर्णोत्तरतः स्थितः कोटिभागोऽपि दक्षिणतः स्थिताद् द्विगुण एव भवति\Dn{} एवं सर्वेष्वपि विभागेषु सारूप्यं द्रष्टव्यम्\Dn{} तस्मात् क्षेत्रयोस्तद्विभागस्य च सरूपत्वाद् त्रैराशिकयोग्यत्वमनयोरस्त्येवेति निश्चीयते\Dn{}}
\Row{\PrEn{G122}{118}In the smaller figure we know both parts of the upright on either side of the inner hypotenuse. The part to the south is the difference between the shadows. The part to the north is equal to the nearer gnomon’s shadow, so knowing that shadow gives us this part too. In the large figure we know the part of the upright south of the inner hypotenuse, since it is the distance between the tips of the shadows. So here is the rule of three. If the southern part of the upright in the smaller figure, which is the difference between the shadows, gives a whole upright as long as the farther gnomon’s shadow, how much is the whole upright in the large figure when its southern part is the distance between the shadow tips? This gives the whole upright in the large figure. The difference between the shadows is the measure. The farther gnomon’s shadow is the fruit. The distance between the tips of the shadows is the wish.}{तत्रावान्तरक्षेत्रे कर्णोभयपार्श्वगतौ कोटिभागौ ज्ञातौ, दक्षिणतः स्थितः छाययोर्विश्लेषः उत्तरतः स्थितश्च सन्निकृष्टशङ्कुच्छायातुल्यत्वात् तज्ज्ञानेनैवागतः\Dn{} महाक्षेत्रे तु कर्णाद् दक्षिणतः स्थितः कोटेर्भागो ज्ञातः, तस्य छायाग्रविवरात्मकत्वात्\Dn{} तत इदं त्रैराशिकं~— यद्यवान्तरक्षेत्रे कर्णाद् दक्षिणतः स्थितेन छायाविश्लेषात्मकेन कोटिभागेन विप्रकृष्टशङ्कुच्छायातुल्या सकला कोटिर्लभ्यते, तदा महाक्षेत्रे कर्णाद् दक्षिणतः स्थितेन छायाग्रविवरात्मकेन कोटिभागेन कियती सकला कोटिरिति\Dn{} तत्र महाक्षेत्रगता सकला कोटिर्लभ्यते\Dn{} \PrSa{G122}{118}अत्र छायाविश्लेषः प्रमाणराशिः\Dn{} विप्रकृष्टशङ्कुच्छाया फलराशिः\Dn{} छायाग्रविवरमिच्छाराशिः\Dn{}}
\Row{\Mk{mG17.454}{237}{237}{0}{0}Here is another rule of three: if the portion of the upright south of the inner hypotenuse in the smaller figure gives a northern portion equal to the nearer gnomon’s shadow, how much does the southern portion give for the northern portion in the large figure? This gives the part of the upright that ends at the tip of the nearer gnomon’s shadow. Here again the wish and the measure are the same as before. Draw those two lines so that their tips meet.}{अथापरं त्रैराशिकं~— यद्यवान्तरक्षेत्रे कर्णाद् दक्षिणतः स्थितेन कोटिभागेनोत्तरतः स्थितः सन्निकृष्टशङ्कुच्छायातुल्यः कोटिभागो लभ्यते, तदा महाक्षेत्रे कर्णाद् दक्षिणतः स्थितेन कोटिभागेनोत्तरतः स्थितः कियानिति\Dn{} अत्र सन्निकृष्टशङ्कुच्छायावधिकः कोटिभागो लभ्यते\Dn{} अत्रापीच्छाप्रमाणराशी पूर्वोक्तावेव ........ ते सम्बद्धाग्रे रेखे कुर्यात्\Dn{}}
\HeadD{Breaking a square into pieces}
\Row{\Mk{mG17.457}{238}{238}{0}{0}That gives a figure with an upright of 5 fingerbreadths. Next draw a figure with base and upright of 20 fingerbreadths each, with its southwest corner joined to the northeast corner of the first figure. From the northeast corner of this next figure draw two lines 100 fingerbreadths long, one due east to the eastern side of the large figure and one due north to its northern side. That gives a figure with a base and upright of 100 fingerbreadths. All three of these smaller figures thus lie within the large figure drawn before. The first, with base and upright of 5, is the square for the first place of 125. The second, with base and upright of 20, is the square for the second place. You can see that the third, with base and upright of 100, is the square for the third place. So all three of these figures are squares.}{तथाकृते तत् पञ्चाङ्गुलकोटिकं क्षेत्रं भवति\Dn{} पुनस्तदीशकोणसम्बद्धनिर्ऋतिकोणं विंशत्यङ्गुलभुजाकोटिकं क्षेत्रमालिखेत्\Dn{} पुनस्तदीशकोणात् प्रवृत्ते समपूर्वापरदिशा समदक्षिणोत्तरदिशा च स्थिते शताङ्गुलायते क्षेत्रे पूर्वोत्तररेखाप्रापिण्यौ रेखे कुर्यात्\Dn{} तच्छताङ्गुलभुजाकोटिकं क्षेत्रं भवति\Dn{} एवमेतानि त्रीण्यपि पूर्वलिखितमहाक्षेत्रान्तर्वर्तीन्यवान्तरक्षेत्राणि भवन्ति\Dn{} तत्र प्रथमं क्षेत्रं पञ्चभुजाकोटिकत्वात् पञ्चविंशत्युत्तरशतसङ्ख्यस्य राशेः प्रथमपदवर्गक्षेत्रं भवति\Dn{} द्वितीयं विंशतिभुजाकोटिकत्वाद् द्वितीयपदवर्गक्षेत्रम्\Dn{} तृतीयं शतभुजाकोटिकत्वात् तृतीयपदवर्गक्षेत्रमिति द्रष्टव्यम्\Dn{} एवमेतानि त्रीण्यपि वर्गक्षेत्राणि\Dn{}}
\Row{Now for the figures that are not squares. From the northwest corner of the second square draw two lines, one of 100 fingerbreadths to the northern side of the large figure and one of 5 fingerbreadths to its western side. Then from the southeast corner of that same square draw two lines of the same lengths as before to the eastern and southern sides of the large figure. That gives six figures that are not squares. North of the first square is a rectangle with base 5 and upright 20, and north of that is one with base 5 and upright 100. The same two lie east of the first square. North and east of the second square are rectangles with base 20 and upright 100. Together with the squares, that makes nine figures.}{अथावर्गक्षेत्राणि प्रदर्श्यन्ते~— द्वितीयवर्गक्षेत्रवायव्यकोणात् प्रवृत्ते शताङ्गुलपञ्चाङ्गुलायते महाक्षेत्रोत्तरपश्चिमरेखाप्रापिण्यौ रेखे कुर्यात्\Dn{} पुनस्तदाग्नेयकोणात् प्रवृत्ते महाक्षेत्रपूर्वदक्षिणरेखाप्रापिण्यौ पूर्वरेखातुल्ये रेखे कुर्यात्\Dn{} तथा सति षडवर्गक्षेत्राणि भवन्ति\Dn{} प्रथमवर्गक्षेत्रादुत्तरतः पञ्चभुजकं विंशतिकोटिकं तदुत्तरतः पञ्चभुजकं शतकोटिकम्\Dn{} प्रथमवर्गक्षेत्रात् पूर्वतोऽप्येवम्\Dn{} द्वितीयवर्गक्षेत्रादुत्तरतः पूर्वतश्च विंशतिभुजके शतकोटिके\Dn{} एवं वर्गक्षेत्रैः सह नव क्षेत्राणि भवन्ति\Dn{}}
\Row{\PrEn{G123}{119}Or else draw the large figure as before. From points 5 and 25 fingerbreadths north of its southwest corner draw lines due east to the eastern side of the figure. Then from points 5 and 25 fingerbreadths east of that same corner draw lines due north to the northern side of the figure. That gives the figures shown before. The three squares lie along the diagonal; the rest are not squares.}{अथवा पूर्ववन्महाक्षेत्रमालिख्य तन्निर्ऋतिकोणादुत्तरतः पञ्चाङ्गुलपरिमितात् पञ्चविंशत्यङ्गुलपरिमिताच्च प्रदेशात् प्रवृत्ते समपूर्वापरायते क्षेत्रपूर्वरेखाप्रापिण्यौ रेखे कुर्यात्\Dn{} पुनस्तस्मादेव कोणात् पूर्वतः पञ्चाङ्गुलपरिमितात् पञ्चविंशत्यङ्गुलपरिमिताच्च प्रदेशात् प्रवृत्ते समदक्षिणोत्तरायते क्षेत्रोत्तररेखाप्रापिण्यौ रेखे कुर्यात्\Dn{} \PrSa{G123}{119}एवं कृते पूर्वप्रदर्शितानि क्षेत्राणि भवन्ति\Dn{} तत्र कोणदिशा स्थितानि समचतुरश्राणि त्रीणि वर्गक्षेत्राणि, शिष्टान्यवर्गक्षेत्राणि\Dn{}}
\Row{Work out the areas of these smaller figures by the principle given in “the product of two equal quantities.” Once you have worked out their areas, you have the area of the large figure too, since the smaller figures fill it completely. When you follow “Set down the square of the last place” and put down that square, the last square, with base and upright of 100, has an area of 10,000. Although putting it in the hundreds place makes its value 100 at first, the two shifts you make to square the other two places, as in “then shift the number again,” do bring its value to 10,000.}{एतेषामवान्तरक्षेत्राणां क्षेत्रफलानि ‘समद्विघात’ इत्युक्तन्यायेन सम्पाद्यन्ते\Dn{} तेषु सम्पादितेषु महाक्षेत्रक्षेत्रफलान्यपि सम्पादितान्येव, अवान्तरक्षेत्रपरिपूर्णत्वान्महाक्षेत्रस्य\Dn{} तत्र ‘स्थाप्योऽन्त्यवर्ग’ इत्यन्त्यवर्गे स्थापिते शतभुजाकोटिकस्यान्त्यवर्गक्षेत्रस्यायुतसङ्ख्यानि क्षेत्रफलानि भवन्ति\Dn{} यद्यपि शतस्थाने स्थापितत्वेनास्य शतसङ्ख्यत्वं, तथा‘प्युत्सार्य पुनश्च राशिमि’तीतरयोः पदयोर्वर्गीकरणे द्विरुत्सारणे कृतेऽयुतसङ्ख्यत्वं भवत्येव\Dn{}}
\Row{Of the two rectangles due west of the last square, the first has upright 100, since it is as long as the last square, and base 20, since it is as wide as the second square. So 20 times 100 gives its area, 2,000, for we have already shown that the product of the base and upright is the area. So multiplying the second place, 20, by the last place, 100, gives the area of that rectangle. The other rectangle also has upright 100, since it is as long as the last square, and base 5, since it is as wide as the first square. So 5 times 100 gives its area, 500. Its area is therefore the first place multiplied by the last. That gives the areas of the two rectangles by multiplying each of the other two places by the last.}{ये पुनरन्त्यवर्गक्षेत्रस्य समपश्चिमतः स्थिते अवर्गक्षेत्रे तयोः प्रथममन्त्यवर्गक्षेत्रतुल्यायामत्वात् शतकोटिकं, द्वितीयं वर्गक्षेत्रविस्तारत्वाद् विंशतिभुजकं च भवति\Dn{} तेन शतगुणिता विंशतिः तत्क्षेत्रक्षेत्रफलं द्विसहस्रसङ्ख्यं भवति, भुजाकोटिसंवर्गः क्षेत्रफलमिति प्राक् प्रदर्शितत्वात्\Dn{} अतोऽन्त्यपदेन शतसङ्ख्येन विंशतिसंख्ये द्वितीयपदे गुणिते तत्क्षेत्रक्षेत्रफलं भवति\Dn{} द्वितीयमप्यन्त्यवर्गक्षेत्रतुल्यायामत्वात् शतकोटिकं प्रथमवर्गक्षेत्रतुल्यविस्तारत्वात् पञ्चभुजकं च भवति\Dn{} तेन शतगुणिता पञ्चसङ्ख्या तत्क्षेत्रफलं पञ्चशतसंख्यं भवति\Dn{} अतस्तत्रान्त्यपदगुणितं प्रथमपदं क्षेत्रफलम्\Dn{} एवमन्त्यपदेनेतरपदद्वये गुणिते क्षेत्रद्वयसंबन्धि क्षेत्रफलं स्यात्\Dn{}}
\Row{Work out the areas of the two rectangles due south of the last square in just the same way, since their bases and uprights match those of the two just described. That is why the multiplicand has to be doubled. Since doubling the multiplicand or doubling the multiplier gives the same result, it is the multiplier that was doubled. So multiply the other two places by twice the last place and set each result above its own place. That gives the area of all four rectangles. This is what he says in “Likewise, set the other digits, multiplied by twice the last, above their own places.” Here too the shifts have the effect of multiplying by 100.}{एवमेवान्त्यवर्गक्षेत्रस्य समदक्षिणतः स्थितयोरपि क्षेत्रयोः क्षेत्रफलानि सम्पादनीयानि, पूर्वोक्तक्षेत्रद्वयतुल्यभुजाकोटितुल्यत्वात् तयोः\Dn{} तेन गुण्यो राशिः द्विगुणः कर्तव्यः\Dn{} तत्र गुण्ये द्विगुणिते गुणकारे द्विगुणिते वा फलवैषम्याभावाद् गुणकारस्य द्विगुणनं कृतम्\Dn{} तस्माद् द्विगुणितेनान्त्यपदेनेतरपदद्वयं हत्वा स्वस्वोपरि स्थापयेत्\Dn{} तथा सति क्षेत्रचतुष्टयसंबन्धि क्षेत्रफलं स्यात्\Dn{} तदिदमुक्तं ‘द्विगुणान्त्यनिघ्नाः स्वस्वोपरिष्टाच्च तथापरेऽङ्का’ इति\Dn{} अत्राप्युत्सारणेन शतगुणितत्वं द्रष्टव्यम्\Dn{}}
\Row{\PrEn{G124}{120}\Mk{mG17.495}{0}{0}{68}{68}Shift again and set down the square of the second place. That gives the area of the second square. Work out the areas of the two rectangles west and south of the second square as before. They have the upright of the second square and the base of the first. Shift once more to get the area of the first square. The large square is then complete as well. The same applies in other cases.}{पुनरुत्सार्य द्वितीयपदवर्गे स्थापिते द्वितीयवर्गक्षेत्रक्षेत्रफलं स्यात्\Dn{} द्वितीयवर्गक्षेत्रात् पश्चिमतो दक्षिणतश्च स्थितस्य द्वितीयवर्गक्षेत्रकोटिकस्य प्रथमवर्गक्षेत्रभुजकस्य क्षेत्रद्वयस्य क्षेत्रफलानयनं पूर्ववद् द्रष्टव्यम्\Dn{} पुनरप्युत्सार्य प्रथमवर्गक्षेत्रसम्बन्धि क्षेत्रफलं स्यात्\Dn{} \PrSa{G124}{120}एवं कृते महाक्षेत्रमपि सम्पूर्णं स्यात्\Dn{} एवमन्यत्रापि द्रष्टव्यम्\Dn{}}
\HeadD{Squaring by place value}
\Row{Or else, the procedure that begins “the product of two equal quantities” simply multiplies two numbers of equal value. For when you multiply 125 by itself, start by multiplying the last place by the last place. Since the two last places have the same value, their product is the square of the last place. That is what he says in “Set down the square of the last place.” Then in the next place set down the second place multiplied by the last, and in the place after that set down the first place multiplied by the last.}{यद्वा समद्विघात इत्याद्यया प्रक्रियया तुल्यसङ्ख्ययो राश्योः संवर्ग एव क्रियते\Dn{} तथाहि~— पञ्चविंशत्यधिकशतसङ्ख्यस्य राशेः स्वेनैव गुणने क्रियमाणे प्रथममन्त्यपदमन्त्यपदेन गुणनीयम्\Dn{} तत्रान्त्यपदयोस्तुल्यसङ्ख्यत्वाद् अन्त्यपदवर्गस्तयोराहतिः स्यात्\Dn{} तदेतदुक्तं ‘स्थाप्योऽन्त्यवर्ग’ इति\Dn{} पुनस्तदनन्तरे स्थानेऽन्त्यपदेन गुणितं द्वितीयपदं स्थाप्यं, तदनन्तरे चान्त्यपदेन गुणितं प्रथमपदम्\Dn{}}
\Row{Now shift the multiplier and set down the product of the second and last places. Since you have shifted the multiplier, this product goes in the place immediately after the one where you set down the product of the two last places. So the product of the second and last places is set down twice in the place immediately after the product of the two last places. On the same principle the product of the first and last places is also set down twice in the next place after that. This is what he says in “Likewise, set the other digits, multiplied by twice the last, above their own places.”}{पुनर्गुणकारराशिमुत्सार्य द्वितीयान्त्ययोः संवर्गः स्थाप्यः\Dn{} स च गुणकारस्योत्सारितत्वाद् अन्त्ययोः पदयोः संवर्गो यत्र स्थापितस्तदनन्तर एव स्थाने स्थाप्यः\Dn{} एवमन्त्यपदसंवर्गादनन्तरे स्थाने द्वितीयान्त्ययोः संवर्गो द्विः स्थाप्यो जातः\Dn{} अनेन न्यायेन ततोऽप्यनन्तरे स्थाने प्रथमान्त्ययोः संवर्गोऽपि द्विः स्थाप्यः स्यात्\Dn{} तदिदमुक्तं ‘द्विगुणान्त्यनिघ्नाः स्वस्वोपरिष्टाच्च तथापरेऽङ्का’ इति\Dn{}}
\Row{\Mk{mG17.510}{239}{239}{0}{0}Once you have done that, the last place of the multiplicand has been multiplied by the whole multiplier and doubled. The other two places have also been multiplied by the last place of the multiplier. What is left is to multiply the second place by the second and the first, and the first place by the second and the first. Setting down the square of the second place takes care of multiplying the second place by the second, since the two have the same value. You must leave one place between this square and the square of the last place that you set down first. The second place comes immediately after the last in both the multiplicand and the multiplier, so the product of the two second places goes immediately after the product of the second and last, which itself went immediately after the product of the two last places. This is what he says in “then shift the number again.”}{एवं कृते गुण्यस्यान्त्यं पदं सकलेन गुणकारेण द्विगुणितं भवति\Dn{} इतरपदद्वयमपि गुणकारस्यान्त्येन पदेन गुणितं स्यात्\Dn{} पुनर्द्वितीयस्य द्वितीयेन प्रथमेन च गुणनं प्रथमस्य द्वितीयेन प्रथमेन च गुणनं परिशिष्टं जातम्\Dn{} तत्र द्वितीयवर्गस्थापनेन द्वितीयस्य द्वितीयेन गुणनं क्रियते तुल्यसङ्ख्यत्वात् तयोः\Dn{} स च प्रथमस्थापितादन्त्यवर्गादेकान्तरिते स्थाने स्थाप्यो भवति, द्वितीयेन द्वितीये गुण्यमाने गुण्यस्य गुणकारस्य चान्त्यात् पदाद् अनन्तरत्वेनान्त्यसंवर्गाद् अनन्तरे स्थाने स्थापितस्य द्वितीयान्त्यसंवर्गस्याप्यनन्तरे स्थाने स्थाप्यत्वात् तत्संवर्गस्य\Dn{} तदेतदाह~— उत्सार्य पुनश्च राशिमिति\Dn{}}
\Row{Next multiply the first place by twice the second and set the result above the first place. By the same principle as before, this sets down the products of the second with the first and of the first with the second. The product of the first places goes two places after the product of the second places. So shift the first place once more and set its square above it: that sets down the product of the two first places. The same applies in every case. So in every case the square is simply the number giving the area of a square figure.}{पुनर्द्विगुणितेन द्वितीयपदेन निहते प्रथमपदे स्वोपरि स्थापिते पूर्वोक्तन्यायेन द्वितीयप्रथमयोः प्रथमद्वितीययोश्च पदयोराहतिः स्थापिता स्यात्\Dn{} प्रथमयोः संवर्गस्य द्वितीययोः संवर्गादेकान्तरिते स्थाने स्थाप्यत्वात् प्रथमपदं पुनरप्युत्सार्य तद्वर्गे स्वोपरि स्थापिते प्रथमपदयोराहतिः स्थापिता स्यात्\Dn{} एवं सर्वत्र द्रष्टव्यम्\Dn{} तदेवं सर्वत्र समचतुरश्रक्षेत्रक्षेत्रफलसङ्ख्यैव वर्गः\Dn{}}
\HeadD{The square on the hypotenuse}
\Row{\PrEn{G125}{121}So the half of the verse that begins “The square of the base” says that the sum of the areas of the squares on the base and the upright gives the area of the square on the hypotenuse. Now if all the units of area from the squares on the base and the upright fit into the square on the hypotenuse without remainder and without gaps, then the sum of their areas is indeed its area. And the units of area do fit inside if the figures themselves fit inside, because those units are parts of the figures. Since the parts fit inside when the whole fits inside, what we have to fit into the square on the hypotenuse is the two squares on the base and the upright. Here is how it is done.}{तस्माद् यश्चैवेत्यादिना सूत्रार्धेन भुजाक्षेत्रस्य कोटिक्षेत्रस्य च क्षेत्रफलयोगः कर्णक्षेत्रक्षेत्रफलसङ्ख्या भवतीत्युक्तं स्यात्\Dn{} तत्र यदि भुजाक्षेत्रजानि कोटिक्षेत्रजानि च क्षेत्रफलानि निश्शेषाणि कर्णक्षेत्रे निरन्तरमन्तर्भवेयुः तर्हि तयोः क्षेत्रफलयोगस्य कर्णक्षेत्रक्षेत्रफलत्वमुपपन्नं स्यात्\Dn{} \PrSa{G125}{121}क्षेत्रफलान्तर्भावश्च क्षेत्रयोरन्तर्भावे भवत्येव, क्षेत्रावयवत्वात् क्षेत्रफलानाम्\Dn{} अवयविनोऽन्तर्भावेऽवयवानामप्यन्तर्भावाद् इति कर्णक्षेत्रे भुजाकोटिक्षेत्रयोरन्तर्भावः\Dn{} तत्प्रकारः प्रदर्श्यते\Dn{}}
\Row{On level ground draw a rectangle with base 12 and upright 16, its length running east and west. Draw a line from its southeast corner to its northwest corner. That is its diagonal. From the two ends of the diagonal draw two lines at right angles to it, each the same length as the diagonal. Then draw a line from the end of one of those lines to the end of the other. That gives a figure whose base and upright both equal the diagonal of the first figure. Now use clay or wood or something of the kind to make two squares, one with base and upright equal to the base of the first figure, the other with base and upright equal to its upright. Cut the square on the upright at a distance equal to the base of the first figure. That gives the following figure.}{तद्यथा~— समायामवनौ पूर्वापरायतं द्वादशभुजकं षोडशकोटिकं क्षेत्रमालिख्य तदाग्नेयकोणात् प्रवृत्तां वायव्यकोणप्रापिणीं रेखां कुर्यात्\Dn{} सा हि तस्य कर्णः\Dn{} पुनस्तदग्राभ्यां प्रवृत्ते तद्विपरीतदिशा स्थिते तत्तुल्यपरिमाणे रेखे कुर्यात्\Dn{} पुनस्तयोरन्यतरस्याग्रात् प्रवृत्तामितराग्रप्रापिणीं रेखां कुर्यात्\Dn{} तथा कृते तत् पूर्वक्षेत्रकर्णतुल्यभुजाकोटिकं क्षेत्रं स्यात्\Dn{} पुनः प्रथमक्षेत्रभुजातुल्यभुजाकोटिकं कोटितुल्यभुजाकोटिकं च मृद्दार्वादिना क्षेत्रद्वयं निर्माय तयोः कोटिक्षेत्रं प्रथमक्षेत्रभुजातुल्ये प्रदेशे छिन्द्यात्\Dn{} तथा कृते तत्क्षेत्रं भवति\Dn{}}
\Row{The first piece, having been cut off at the length of the base of the first figure, has that same base. Since it came from a square whose base and upright were both as long as the original upright, it still has that same upright. So it matches the first figure. The second piece has a base equal to the difference between the original base and upright, and an upright equal to the original upright, since the square on the upright was cut at the length of the base. Now cut this second piece too, at a distance equal to the base of the first figure. Both pieces you get have a base equal to the difference between the original base and upright, since that was their base before the cut. The upright of one of them equals the original base, because the cut was made at that length. The other is what remains, so its upright too equals the difference between the base and the upright. So both its base and its upright are equal to that difference. The first piece, by contrast, has an upright as long as the original base and a base as long as the difference between the original base and upright.}{तत्र प्रथमं प्रथमक्षेत्रभुजातुल्ये प्रदेशे छिन्नत्वात् तत्तुल्यभुजकं प्राक् प्रथमक्षेत्रकोटितुल्यभुजाकोटिकत्वात् तत्तुल्यकोटिकम्\Dn{} अतस्तत् प्रथमक्षेत्रतुल्यम्\Dn{} द्वितीयं तु प्रथमक्षेत्रभुजाकोट्यन्तरतुल्यभुजकं तत्कोटितुल्यकोटिकं च भवति, कोटितुल्यस्य भुजातुल्यप्रदेशे छिन्नत्वात्\Dn{} पुनस्तद्द्वितीयं क्षेत्रमपि प्रथमक्षेत्रभुजातुल्यप्रदेशे छिन्द्यात्\Dn{} तथा कृते ये क्षेत्रे भवतः तयोरुभयोरपि भुजाकोट्यन्तरतुल्या भुजा, प्रागेव तत्तुल्यभुजकत्वात्\Dn{} कोटिस्तु प्रथमक्षेत्रभुजातुल्ये प्रदेशे छिन्नत्वेन तत्तुल्यैकस्य\Dn{} इतरस्य तु तच्छेषत्वाद् भुजाकोट्यन्तरतुल्यैव कोटिरपि\Dn{} अतस्तद् भुजाकोट्यन्तरतुल्यभुजाकोटिकम्\Dn{} प्रथमं तु प्रथमक्षेत्रभुजातुल्यकोटिकं भुजाकोट्यन्तरतुल्यभुजकम्\Dn{}}
\Row{\PrEn{G126}{122}\Mk{mG17.541}{240}{240}{0}{0}Take the first of those two pieces and lay it with its upright against part of the square on the base. Fasten it snugly to that square with lac or the like. This too makes a figure like the first one, because the piece fastened onto the square has a base equal to the difference between the original base and upright, and adding that difference to the base makes it equal to the upright. The upright of this figure too equals the upright of the first figure. Since the attached piece has an upright equal to the original base and was joined along that upright, the base of this figure is exactly as long as the base of the first figure. So this figure too matches the first one. We have now made three figures out of the squares on the base and the upright. Two of them match the first figure. The other has base and upright equal to the difference between the base and the upright of that first figure.}{तयोः प्रथममादाय भुजाक्षेत्रस्य केनचिद् भागेन संबद्धकोटिकं कृत्वा निधाय लाक्षादिना भुजाक्षेत्रेण सुश्लिष्टं कुर्यात्\Dn{} एवं कृते तदपि प्रथमक्षेत्रतुल्यं क्षेत्रं भवति, भुजाक्षेत्रेण संश्लिष्टस्य क्षेत्रस्य प्रथमक्षेत्रभुजाकोट्यन्तरभुजकत्वाद् भुजाकोट्यन्तरयुक्ताया भुजायाः कोटितुल्यत्वाच्च\Dn{} प्रथमक्षेत्रकोटितुल्यास्यापि कोटिः, संश्लिष्टस्य प्रथमक्षेत्रभुजातुल्यकोटिकत्वात् कोट्या च संश्लेषात्\Dn{} प्रथमक्षेत्रभुजातुल्यैवास्यापि भुजा\Dn{} अतः प्रथमक्षेत्रतुल्यमेवैतदपि क्षेत्रम्\Dn{} तदेवं भुजाकोटिक्षेत्राभ्यां सम्पादितानि त्रीणि क्षेत्राणि भवन्ति\Dn{} \PrSa{G126}{122}तत्र क्षेत्रद्वयं प्रथमक्षेत्रतुल्यम्\Dn{} अन्यत् प्रथमक्षेत्रभुजाकोट्यन्तरतुल्यभुजाकोटिकम्\Dn{}}
\HeadD{Fitting the pieces together}
\Row{\Mk{mG17.549}{241}{241}{0}{0}Cut the two figures that match the first one along a diagonal. This gives four half-rectangles. Their bases, uprights, and hypotenuses are equal to the base, upright, and diagonal of the first figure. For they were cut along the diagonals of figures like the first one. Their hypotenuses also equal the base and upright of the square on the hypotenuse drawn earlier, since those sides and these hypotenuses all equal the diagonal of the first figure.}{तेषु प्रथमक्षेत्रतुल्यं क्षेत्रद्वयं कर्णाकारेण खण्डयेत्\Dn{} ततस्तान्यर्धायतचतुरश्राणि चत्वारि क्षेत्राणि भवन्ति\Dn{} तेषां च भुजाकोटिकर्णाः प्रथमक्षेत्रभुजाकोटिकर्णतुल्याः\Dn{} प्रथमक्षेत्रतुल्य ........ संबद्धकर्णाकारेण खण्डितत्वात्\Dn{} पूर्वलिखितकर्णक्षेत्रभुजाकोटितुल्याश्चैतेषां कर्णाः, तस्य भुजाकोट्योरेतेषां कर्णानां च प्रथमक्षेत्रकर्णतुल्यत्वात्\Dn{}}
\Row{Take one of the pieces and lay it with its hypotenuse against a side of the square on the hypotenuse. Then take the second piece and lay it with its base against the upright of the first piece and its hypotenuse against the next side of the square. Lay the third piece with its base against the upright of the second and its hypotenuse against the third side of the square. Lay the fourth with its base against the upright of the third, its upright against the base of the first, and its hypotenuse against the fourth side of the square. That mostly fills the square on the hypotenuse. What is still unfilled at the center is a figure whose base and upright both equal the difference between the base and the upright.}{तेष्वेकमादाय बाहुना संबद्धकर्णं निदध्यात्\Dn{} पुनर्द्वितीयमादाय प्रथमनिहितस्य कोट्या संबद्धभुजकं कर्णक्षेत्रस्य पूर्वस्मादनन्तरेण बाहुना संबद्धकर्णं च निदध्यात्\Dn{} तृतीयं पुनर्द्वितीयस्य कोट्या संबद्धभुजकं कर्णक्षेत्रतृतीयबाहुसंबद्धकर्णं निदध्यात्\Dn{} चतुर्थमपि तृतीयस्य कोट्या संबद्धभुजकं प्रथमस्य भुजया संबद्धकोटिकं कर्णक्षेत्रचतुर्थबाहुसंबद्धकर्णं च निदध्यात्\Dn{} तथा सति कर्णक्षेत्रं प्रायेण तैः परिपूर्णं स्यात्\Dn{} मध्ये भुजाकोट्यन्तरतुल्यभुजाकोटिकं क्षेत्रमपरिपूर्णं स्यात्\Dn{}}
\Row{Here is why. The base of the second piece lies against the upright of the first. The part of the first upright that the second base does not cover is one side of the unfilled figure, because the second base covers the rest. That side equals the difference between the base and the upright: the part covered by the base is just as long as the base, so the part left over is the difference between them. The part of the second upright that the third base does not cover is the second side. The part of the third upright that the fourth base does not cover is the third side. The part of the fourth upright that the first base does not cover is the fourth side. Each of these is the difference between the base and the upright, just as before. This leaves an unfilled figure with base and upright equal to that difference. Put into it the piece left over from cutting up the square on the upright, which also has base and upright equal to that difference, and it fills the gap. The squares on the base and the upright now fill the square on the hypotenuse completely.}{तथाहि~— प्रथमनिहितस्य कोट्या संबद्धा खलु द्वितीयस्य भुजा\Dn{} तत्र द्वितीयस्य भुजयानवगाढो यो भागः प्रथमस्य कोटेः स एवापरिपूर्णस्य क्षेत्रस्यैको बाहुः, इतरस्य द्वितीयभुजाव्याप्तत्वेन पूर्णत्वात्\Dn{} स च भुजाकोट्यन्तरतुल्यः, भुजयावगाढस्य भागस्य भुजातुल्यत्वेन शिष्टस्य कोटिभागस्य भुजाकोट्यन्तरतुल्यत्वात्\Dn{} तृतीयस्य भुजयानवगाढो द्वितीयकोटिभागो यः स द्वितीयो बाहुः\Dn{} चतुर्थस्य भुजयानवगाढस्तृतीयस्य कोटेर्यो भागः स तृतीयबाहुः\Dn{} प्रथमभुजयानवगाढश्चतुर्थकोटिभागश्चतुर्थो बाहुः\Dn{} सर्वत्र भुजाकोट्यन्तरत्वं पूर्ववद् द्रष्टव्यम्\Dn{} एवं यद् भुजाकोट्यन्तरतुल्यभुजाकोटिकमपरिपूर्णं क्षेत्रं स्यात् तत् पूर्वं खण्डितेन कोटिक्षेत्रशेषेण भुजाकोट्यन्तरतुल्यभुजाकोटिकेन तस्मिन्निहितेन परिपूर्णं स्यात्\Dn{} तथा सति कर्णक्षेत्रं भुजाकोटिक्षेत्राभ्यां परिपूर्णं भवति\Dn{}}
\HeadD{Finding a chord from its arrows}
\Row{In the second half of the verse he tells us how to find half a chord in a circle from the arrows on either side of it:}{उत्तरार्धेन वृत्तक्षेत्रस्थजीवाया उभयभागस्थिताभ्यां शराभ्यां तज्ज्यार्धानयनोपायमाह~—}
\VerseA{\Lat{vṛtte śarasaṃvargo 'rdhajyāvargaḥ sa khalu dhanuṣoḥ}In a circle, the product of the arrows of the two arcs is the square of the half-chord.}{‘वृत्ते शरसंवर्गोऽर्धज्यावर्गः स खलु धनुषोः’\Dn{}}
\Row{\PrEn{G127}{123}What this means is that the product of the two arrows in the circle is the square of half the chord shared by their two arcs. To give the proof, let me first show the figure. On level ground draw a circle with compasses and draw an east–west and a north–south line in it. Start at the eastern crossing of the east–west line and the circumference. Mark a point where you want it along the circumference to the north of that crossing, and a second point at the same distance to the south. Stretch a string through the two points and draw a line along it. That is the chord the two arcs share. The parts of the circumference cut off by it to the east and west are the two arcs. The two parts of the east–west line lying east and west of the chord are the arrows. Now draw a line from either end of the chord to the center of the circle.}{इति\Dn{} वृत्ते स्थितयोः शरयोर्यः संवर्गः स खलु तद्धनुषोः साधारणभूताया जीवाया अर्धस्य वर्गो भवतीत्यर्थः\Dn{} अत्र वासनां वक्तुं प्रथमं क्षेत्रं प्रदर्श्यते~— समायां भूमौ कर्कटकेन वृत्तमालिख्य तस्मिन् पूर्वापरदक्षिणोत्तररेखे कुर्यात्\Dn{} \PrSa{G127}{123}ततः पूर्वापररेखापरिध्योः प्राक्सम्पातादुत्तरतः परिधावभीष्टप्रदेशे बिन्दुं कृत्वा दक्षिणतोऽपि तावत्येवान्तरे द्वितीयं बिन्दुं कुर्यात्\Dn{} पुनस्तद्बिन्दुद्वयसंस्पर्शि सूत्रं प्रसार्य तदनुसारिणीं रेखां कुर्यात्\Dn{} सा खलु धनुषोः साधारणभूता ज्या\Dn{} तदवच्छिन्नौ परिधेः प्राक् पश्चाद्भागौ धनुषी\Dn{} जीवायाः पूर्वतः पश्चिमतश्च स्थितौ पूर्वापररेखाभागौ शरौ\Dn{} पुनर्जीवाया अन्यतराग्रात् प्रवृत्तां वृत्तकेन्द्रप्रापिणीं रेखां कुर्यात्\Dn{}}
\Row{With the figure laid out like this, here is the proof. The half-chord is the base. The part of the east–west line lying between the center of the circle and the chord is the upright. The line from the end of the chord to the center is the hypotenuse. So the figure is a half-rectangle. Subtract the square of the upright from the square of the hypotenuse. What is left is the square of the half-chord, which is the base. For the first half of the verse showed that the square of the hypotenuse is exactly the sum of the squares of the base and the upright. So the difference between the squares of the hypotenuse and the upright is the square of the base. The distance from the center to the circumference is everywhere equal to the radius, so the hypotenuse here is as long as the radius. The square of the base is therefore the difference between the squares of the radius and the upright.}{एवं स्थिते वासना प्रदर्श्यते~— अत्र हि ज्यार्धं भुजा\Dn{} वृत्तकेन्द्रजीवान्तरालवर्ति पूर्वापररेखाखण्डं कोटिः\Dn{} जीवाग्रात् प्रवृत्ता वृत्तकेन्द्रप्रापिणी रेखा कर्णः\Dn{} एवमिदमर्धायतचतुरश्रं क्षेत्रम्\Dn{} तत्र कर्णवर्गात् कोटिवर्गेऽपनीते शिष्टं भुजात्मकस्य ज्यार्धस्य वर्गो भवति\Dn{} कर्णवर्गो नाम भुजाकोटिवर्गयोग एवेति पूर्वार्धे प्रदर्शितत्वात्\Dn{} अतः कर्णकोट्योर्वर्गान्तरमेव भुजावर्गः\Dn{} वृत्तकेन्द्रपरिध्यन्तरालस्य सर्वत्र व्यासार्धतुल्यत्वाद् व्यासार्धतुल्य एवात्र कर्णः\Dn{} ततो व्यासार्धकोट्योर्वर्गान्तरं भुजावर्गो भवति\Dn{}}
\HeadD{The difference between two squares}
\Row{The difference between their squares is their sum multiplied by their difference. Here is how. To find the difference between the squares of two numbers, you have to subtract the square of the smaller number from the square of the larger. For that you have to work out both squares. To do that, multiply the larger number by itself and the smaller number by itself. Split the multiplicand and multiplier as in multiplication by parts. Take the larger number as both multiplicand and multiplier and split each into two parts, making one part in each equal to the smaller number. That leaves the difference between the two numbers as the other part.}{तयोर्वर्गान्तरं च योगेऽन्तरेण गुणिते स्यात्\Dn{} तद्यथा~— द्वयो राश्योर्वर्गान्तरे सम्पादयितव्ये तयोरधिकसङ्ख्यस्य राशेर्वर्गान्न्यूनसङ्ख्यस्य वर्गः शोधनीयः\Dn{} तदर्थं तयोर्वर्गौ सम्पादनीयौ\Dn{} तत्सम्पादने चाधिकसङ्ख्यो राशिरधिकसङ्ख्येन राशिना गुणनीयः, न्यूनसङ्ख्यो न्यूनसङ्ख्येन गुणनीयः\Dn{} तत्र गुण्यं गुणकारं च खण्डगुणनन्यायेन खण्डयेत्\Dn{} तद्यथा~— अधिकस्य राशेर्गुण्यगुणकारौ द्वेधा खण्डयेद्, उभयत्राप्येकः खण्डो न्यूनराशितुल्यः कार्यः\Dn{} तेनान्यो राश्यन्तरतुल्यो जातः\Dn{}}
\Row{Now multiply both parts of the multiplicand, the part equal to the smaller number and the part equal to the difference, by the part equal to the smaller number. Then multiply both parts of the multiplicand by the part of the multiplier equal to the difference. This gives four products to make. The first is the product of the two parts that equal the smaller number. The sum of all four is the square of the larger number. But since the square of the smaller number is to be subtracted from the square of the larger, there is no need to make the product of the two parts equal to the smaller number. So there are only three products to make. Two of them are products of the smaller number and the difference. One is the product of the difference with itself.}{एवं स्थिते गुण्यस्य न्यूनराशितुल्यः खण्डो राश्यन्तरतुल्यः खण्डश्च न्यूनराशितुल्येन खण्डेन निहतौ कार्यौ\Dn{} पुनश्च गुण्यखण्डद्वयं गुणकारस्य राश्यन्तरतुल्येन खण्डेन निहतं कार्यम्\Dn{} एवं चत्वारः संवर्गाः कार्याः\Dn{} तत्र प्रथमो न्यूनराशितुल्ययोः संवर्गः\Dn{} एतेषां योगोऽधिकस्य राशेर्वर्गो भवति\Dn{} तत्राधिकराशिवर्गान्न्यूनराशिवर्गस्य शोधनीयत्वाद् न्यूनराशितुल्ययोः संवर्गोऽत्र न कर्तव्यः\Dn{} तेन त्रय एव संवर्गाः कार्याः\Dn{} तत्र द्वौ न्यूनराश्यन्तरयोः संवर्गौ\Dn{} एको राश्यन्तरयोः संवर्गः\Dn{}}
\Row{\PrEn{G128}{124}Since the difference occurs in all three products, take it as the multiplier in each, and take the smaller number twice and the difference once as the multiplicands. Then all three multiplicands have the difference as their multiplier. So what you have to multiply by the difference is the sum of the multiplicands. And their sum is just the sum of the two numbers. For what we are adding here is the difference and two copies of the smaller number. Add the difference to one copy of the smaller number and you get the larger number, since the smaller number plus the difference is the larger number. Then add the other copy of the smaller number to that. So the sum of all three is just the larger number plus the smaller. Their difference is the multiplier of this sum. So it is right that multiplying the sum of the two numbers by their difference gives the difference between their squares.}{त्रिष्वपि संवर्गेषु राश्यन्तरस्य विद्यमानत्वात् सर्वत्र राश्यन्तरं गुणकारत्वेन परिकल्पयेत्, न्यूनराशिद्वयं राश्यन्तरं च गुण्यत्वेन\Dn{} \PrSa{G128}{124}तथा सति त्रयाणामपि गुण्यानां राश्यन्तरमेव गुणकारः\Dn{} तेन गुण्यानां योगो राश्यन्तरेण गुणनीयो जातः\Dn{} तेषां योगश्च राश्योर्योग एव\Dn{} तथाहि~— राश्यन्तरस्य द्वयोर्न्यूनराश्योश्चात्र योगः कर्तव्यः\Dn{} तत्रैकस्य न्यूनराशेः राश्यन्तरस्य च योगे कृते सोऽधिकराशिर्भवति, अन्तरसहितस्य न्यूनराशेरधिकराशित्वात्\Dn{} तस्मिन् पुनरितरो न्यूनराशिर्योजनीयः ततोऽधिकराशिर्न्यूनराशिसहितस्तेषां योग एव\Dn{} अस्य राश्यन्तरं गुणकारः\Dn{} तस्माद्राश्योर्योगेऽन्तरेण गुणिते तयोर्वर्गान्तरं स्यादिति युक्तमेतत्\Dn{}}
\Row{Here the larger arrow is the sum of the radius and the upright, and the smaller arrow is their difference. Look at the part of the east–west line to the west of the chord. That is the larger arrow here. We have already seen that the part of it between the center of the circle and the chord is the upright. The part between the center of the circle and the western crossing is the radius. So the larger arrow is just the sum of the radius and the upright. The distance between the center of the circle and the eastern crossing is the radius. The distance between the center and the chord is the upright. The amount by which the radius exceeds the upright is the difference between them. And since the upright ends at the chord, that difference is the stretch between the chord and the eastern crossing. That is just the smaller arrow. So multiplying the larger arrow by the smaller is multiplying the sum of the radius and the upright by their difference. That is why this calculation is right.}{अत्र पुनर्व्यासार्धकोट्योर्योग एवाधिकः शरः, अन्तरं न्यूनः शरः\Dn{} तद्यथा~— जीवायाः पश्चिमतः स्थितो यः पूर्वापररेखाभागः स खल्वत्राधिकः शरः\Dn{} तस्य वृत्तकेन्द्रजीवान्तरालवर्ति खण्डं कोटिरिति प्रागेव प्रदर्शितम्\Dn{} वृत्तकेन्द्रपश्चिमसम्पातान्तरालखण्डं व्यासार्धमेव हि\Dn{} अतो व्यासार्धकोट्योर्योग एवाधिकः शरः वृत्तकेन्द्रप्राक्सम्पातान्तरालं व्यासार्धम्\Dn{} केन्द्रजीवान्तरालं कोटिः\Dn{} तत्र यावतांशेन कोटेरधिकं व्यासार्धं स एव तयोरन्तरम्\Dn{} स च कोटेर्जीवावधिकत्वाद् जीवाप्राक्सम्पातान्तरालात्मकः\Dn{} स एव च न्यूनः शरः\Dn{} अतोऽधिकशरे न्यूनशरेण गुणिते व्यासार्धकोट्योर्योगस्तयोरन्तरेण गुणितः स्यात्\Dn{} तस्माद् युक्तमिदं गणितकर्म\DDn\,१७\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pG18}{18. Two circles that overlap}{Verse 18}{Two circles that overlap}{आर्या १८}{ग्राससम्पातशरौ}
\Row{\Mk{mG18.1}{242}{243}{0}{0}Next he tells us how to find the arrows at the crossing of two unequal circles that overlap in part, using their diameters and the bite:}{अथान्योन्यस्मिन्नन्तर्भूतैकदेशयोर्विषमयोर्वृत्तयोर्व्यासाभ्यां ग्रासेन च सम्पातशरयोरानयनमाह~—}
\VerseA{\Lat{grāsone dve vṛtte grāsaguṇe bhājayet pṛthaktvena\\\relax grāsonayogalabdhau sampātaśarau parasparataḥ}Subtract the bite from each of the two circles, multiply by the bite, and divide each by the sum of the two without the bite. What comes out are the arrows at the crossing, each belonging to the other circle.}{ग्रासोने द्वे वृत्ते ग्रासगुणे भाजयेत् पृथक्त्वेन\Dn{}\\ ग्रासोनयोगलब्धौ सम्पातशरौ परस्परतः\DDn\,१८\DDn{}}
\Row{The “bite” is the part of the diameter that the two circles have in common. The word “circle” means its diameter here. “What comes out” refers to the two results obtained using “the sum of the two without the bite,” that is, the sum of the diameters with the bite subtracted from each. The divisor is indicated by the way the results are described. “Each belonging to the other circle” means that what you get from the diameter of the larger circle is the arrow of the smaller circle, and what you get from the diameter of the smaller circle is the arrow of the larger one.}{इति\Dn{} ग्रास इत्यन्योन्यस्मिन्नन्तर्भूतो व्यासैकदेश उच्यते\Dn{} वृत्तशब्दो व्यासवचनः\Dn{} ग्रासोनयोगलब्धौ ग्रासोनयोर्व्यासयोर्योगेन लब्धौ\Dn{} अनेनानुवादरूपेण भाजको दर्शितः\Dn{} परस्परत इति महतो वृत्तस्य व्यासाल्लब्धोऽल्पस्य वृत्तस्य शरः, अल्पस्य व्यासाल्लब्धो महतः शर इत्यर्थः\Dn{}}
\Row{\PrEn{G129}{125}\Mk{mG18.9}{244}{244}{0}{0}Here is a drawing for the proof. On level ground, draw a circle with compasses. Then, to its east, use a smaller compass opening to draw a second circle with part of it inside the first. Draw an east–west line through both circles, stretch a string through the two points where the circles cross, and draw a line along it. The parts of the two circumferences that lie inside one another are the arcs at the crossing, since the two crossings mark their ends. The north–south line through both crossings is the chord at the crossing: it is the string of those two arcs. The parts of the bite to its east and west are the arrows at the crossing, since they lie between the middle of each arc and its string.}{अत्र वासनाछेद्यकं प्रदर्श्यते~— समायां भूमौ कर्कटकेन वृत्तमालिख्य तत्पूर्वतः पूर्वस्मात् न्यूनपरिमाणेन कर्कटकेन प्रथमवृत्तान्तर्भूतैकदेशं द्वितीयं वृत्तमालिखेत्\Dn{} \PrSa{G129}{125}पुनस्तद्वृत्तद्वयव्यापिनीं पूर्वापररेखां कृत्वा वृत्तसंपातद्वयसंस्पर्शि सूत्रं प्रसार्य तदनुसारिणीं रेखां कुर्यात्\Dn{} तत्रान्योन्यस्मिन्नन्तर्भूतौ परिधिभागौ सम्पातद्वयावच्छिन्नत्वात् सम्पातधनुषी\Dn{} सम्पातद्वयसंस्पर्शिनी दक्षिणोत्तरायता रेखा सम्पातधनुषोर्जीवारूपेण स्थिता सम्पातजीवा\Dn{} तस्याः पूर्वापरभागगतौ ग्रासभागौ धनुर्मध्यजीवान्तरालवर्तित्वात् सम्पातशरौ\Dn{}}
\Row{The part to the west is the smaller circle’s arrow. So that is the longer arrow. The part to the east is the larger circle’s arrow. So that is the shorter arrow.}{तत्रापरगतो भागोऽल्पस्य वृत्तस्य शरः\Dn{} तेन सोऽधिकशरः\Dn{} पूर्वगतो भागो महतः शरः\Dn{} तेन स न्यूनशरः\Dn{}}
\Row{But isn’t that the wrong way around, the longer arrow for the smaller circle and the shorter arrow for the larger one? When a circle is smaller, its circumference curves more. When it is larger, it curves less. So the arc of the smaller circle curves more and that of the larger circle less, since the arc is part of the circumference itself. The arrow is longer or shorter according as the arc curves more or less. So the smaller circle has the longer arrow and the larger circle the shorter one. These are the two arrows we are finding here.}{ननु विरुद्धमिदम् अल्पस्य वृत्तस्य शरोऽधिकः, महतो वृत्तस्य शरो न्यून इति\Dn{} वृत्तस्याल्पत्वे तत्परिधेर्वक्रताधिका भवति\Dn{} महत्त्वे न्यूना स्यात्\Dn{} अतोऽल्पस्य वृत्तस्य धनुषो वक्रताधिका स्यात् महतो न्यूना, परिध्येकत्वाद्धनुषः\Dn{} धनुर्वक्रताया आधिक्यं न्यूनत्वं च शरस्याधिक्ये न्यूनत्वे च भवति\Dn{} अतोऽल्पस्य वृत्तस्य शरोऽधिकः महतो न्यूनः, तावेतौ शरावत्रानीयेते\Dn{}}
\HeadD{The ratio of the arrows}
\Row{\Mk{mG18.24}{245}{245}{0}{0}Whatever fraction of the longer arrow the shorter arrow is, the smaller diameter less its own arrow is that very fraction of the larger diameter less its own arrow. If the shorter arrow is half the longer, then, with the arrows subtracted, the smaller diameter is half the larger. If the shorter arrow is a third of the longer, then, with the arrows subtracted, the smaller diameter is likewise a third of the larger. If the shorter arrow is a fifth of the longer, then, with the arrows subtracted, the smaller diameter is a fifth of the larger. It is always like that: the diameters less their arrows are in exactly the same ratio as the arrows.}{तत्राधिकशरस्य यावानंशो न्यूनशरः, तावानेवांशः स्वशरोनस्याधिकव्यासस्य स्वशरोनो न्यूनव्यासः\Dn{} यद्यधिकशरस्यार्धं न्यूनशरः तर्ह्यधिकस्य शरोनव्यासस्य अर्धं न्यूनशरोनव्यासः\Dn{} यदा पुनरधिकशरस्य त्र्यंशो न्यूनशरः तदाधिकशरोनव्यासस्यापि त्र्यंशो न्यूनशरोनव्यासः\Dn{} यदाधिकशरपञ्चांशतुल्यो न्यूनशरः तदाधिकशरोनव्यासपञ्चांशतुल्यो न्यूनशरोनव्यासः\Dn{} एवं सर्वत्र शरसमानयोगक्षेमावेव शरोनव्यासौ\Dn{}}
\Row{For multiplying the smaller diameter less its arrow by the longer arrow gives the same result as multiplying the larger diameter less its arrow by the shorter arrow. Now the longer arrow and the smaller diameter less its arrow are themselves the two arrows of the smaller circle for the chord at the crossing. Likewise, the shorter arrow and the larger diameter less its arrow are the two arrows of the larger circle. We showed earlier that the product of the two arrows is exactly the square of the half-chord. Here the chord at the crossing is the chord in both circles. So the product of the longer arrow and the smaller diameter less its arrow, and the product of the shorter arrow and the larger diameter less its arrow, are both the square of half that very chord. So the results really are equal.}{तथाहि~— अत्राधिकशरेण न्यूने शरोनव्यासे गुणिते न्यूनशरेणाधिके शरोनव्यासे गुणिते च फलसाम्यं स्यात्\Dn{} अधिकशरन्यूनशरोन व्यासौ नाम सम्पातजीवापेक्षयाल्पस्य वृत्तस्य शरावेव\Dn{} तथा न्यूनशराधिकशरोनव्यासावपि महतो वृत्तस्य शरौ\Dn{} शरयोः संवर्गोऽर्धज्यावर्ग एवेति पूर्वं प्रदर्शितम्\Dn{} अत्र पुनरुभयोर्वृत्तयोः सम्पातजीवैव जीवा\Dn{} अतोऽधिकशरन्यूनशरोनव्यासयोः संवर्गो न्यूनशराधिकशरोनव्यासयोः संवर्गश्च तस्या एवार्धस्य वर्गो भवति\Dn{} तस्मादस्त्येव फलसाम्यम्\Dn{}}
\Row{\PrEn{G130}{126}The results could not be equal unless the diameters less their arrows were in the same ratio as the arrows. For suppose the shorter arrow is half the longer. Multiplying the larger diameter less its arrow by the shorter arrow can give the same result as multiplying the smaller diameter less its arrow by the longer arrow only if what is left of the smaller diameter is half of what is left of the larger. Here is why. If the two diameters less their arrows were equal as multiplicands, the results would not be equal, since the arrows, the multipliers, are unequal. Instead, multiplying by the shorter arrow would give just half the result of multiplying by the longer one, because the shorter arrow is half the longer. So the multiplicand for the shorter arrow has to be greater than the other one. How much greater? If you look, you will see that it has to be twice as great.}{तदेतत्फलसाम्यं शरोनव्यासयोः शरसमानयोगक्षेमत्वेन विना न सम्भवति\Dn{} तथाहि~— यदाधिकशरार्धतुल्यो न्यूनशरस्तदा तेनाधिकशरोनव्यासे गुणितेऽधिकशरेण न्यूनशरोनव्यासे गुणिते च यत्फलसाम्यं तन्न्यूनशरोनव्यासस्याधिकशरोनव्यासार्धतुल्यत्व एव भवति\Dn{} तद्यथा~— यदि गुण्यौ शरोनव्यासौ समौ स्यातां तर्हि फलसाम्यं न स्याद्, गुणकारयोः शरयोरसमत्वात्\Dn{} किन्तु अधिकशरगुणितफलार्धतुल्यमेव न्यूनशरगुणितं फलम्, अधिकशरार्धतुल्यत्वात् न्यूनशरस्य\Dn{} \PrSa{G130}{126}अतो न्यूनशरगुण्यस्येतरस्मादाधिक्यमेव युक्तम्\Dn{} तत्रापि कियदाधिक्यमिति वीक्षायां द्विगुणितत्वमेवेति स्यात् प्रत्ययः\Dn{}}
\Row{For we said that if the diameters less their arrows were equal, multiplying by the shorter arrow would give just half the result of multiplying by the longer. If that result were doubled, the results would be equal. But here multiplying the larger diameter less its arrow by the shorter arrow alone gives equal results. So that multiplicand must already have been twice the other. So with the arrows subtracted, the smaller diameter is half the larger.}{तथाहि~— शरोनव्यासयोः साम्ये सत्यधिकशरगुणितफलार्धतुल्यमेव न्यूनशरगुणितं फलमित्युक्तम्\Dn{} अतस्तस्मिन् द्विगुणिते फलसाम्यं स्यात्\Dn{} अत्र अधिकशरोनव्यासे न्यूनशरेणैव गुणिते फलसाम्यात् प्रागेव तस्य द्विगुणितत्वं कल्प्यम्\Dn{} अतोऽधिकशरोनव्यासार्धतुल्यो न्यूनशरोनव्यासः\Dn{}}
\Row{Again, where the shorter arrow is a third of the longer, the results would not be equal if the diameters less their arrows were equal. Instead, multiplying by the shorter arrow would give a third of the result of multiplying by the longer. So tripling that result would make the results equal. Here too we see that the results are equal with the shorter arrow alone as multiplier, so its multiplicand must already have been triple the other. So in this case, with the arrows subtracted, the smaller diameter is a third of the larger. You can see the same thing in every case. So it is the impossibility of equal results otherwise that shows that the diameters less their arrows are in the same ratio as the arrows.}{यत्र पुनरधिकशरत्र्यंशतुल्यो न्यूनशरस्तत्रापि शरोनव्यासयोः साम्ये सति फलसाम्यं न स्यात्\Dn{} किन्तु अधिकशरगुणितफलत्र्यंशतुल्यं तत्र न्यूनशरगुणितं फलम्\Dn{} अतस्तस्मिंस्त्रिभिर्गुणिते फलसाम्यं स्यात्\Dn{} अत्रापि न्यूनशरेणैव गुणिते फलसाम्यदर्शनात् प्रागेव तस्य त्रिगुणितत्वं कल्प्यम्\Dn{} अतस्तत्राधिकशरोनव्यासत्र्यंशतुल्यो न्यूनशरोनव्यासः\Dn{} एवं सर्वत्र द्रष्टव्यम्\Dn{} तदेवं फलसाम्यानुपपत्तिः शरोनव्यासयोः शरसमानयोगक्षेमत्वं गमयति\Dn{}}
\HeadD{The diameters less the bite}
\Row{\Mk{mG18.53}{246}{246}{0}{0}Like the diameters less their arrows, the diameters less the bite are in the same ratio as the arrows. For the bite is just the sum of the two arrows. The bite is the part of the diameter that the two circles have in common. And we have already shown that the two parts of the bite, one on either side of the chord at the crossing, are the arrows. So the diameter less the bite is just the diameter less both arrows.}{शरोनव्यासवद् ग्रासोनव्यासावपि शरसमानयोगक्षेमौ\Dn{} तथाहि~— ग्रासो नाम शरयोर्योग एव\Dn{} अन्योन्यस्मिन्नन्तर्भूतो व्यासैकदेशो ग्रासः\Dn{} सम्पातजीवाया उभयपार्श्वस्थितौ ग्रासभागौ शराविति प्राक् प्रदर्शितत्वात्\Dn{} अतः शरद्वयरहितो व्यास एव ग्रासोनव्यासः\Dn{}}
\Row{Subtracting the longer arrow from the larger diameter with its own arrow already subtracted gives the larger diameter less the bite. We said that the larger circle has the shorter arrow. So it is the shorter arrow that you subtract from the larger diameter to get the larger diameter less its arrow. If you then also subtract the longer arrow, you will have subtracted both arrows. By the same reasoning, subtracting the shorter arrow from the smaller diameter with its own arrow already subtracted gives the smaller diameter less the bite. This also establishes that the diameters less the bite are in the same ratio as the arrows.}{तथा सत्यधिकशरहीनोऽधिकशरोनव्यासोऽधिको ग्रासोनव्यासः स्यात्\Dn{} महतो वृत्तस्य शरो न्यून इत्युक्तम्\Dn{} अतस्तेन हीनोऽधिको व्यासोऽधिकशरोनव्यासः\Dn{} स पुनरधिकशरेण च हीनः शरद्वयहीन एव स्यात्\Dn{} अनेनैव न्यायेन न्यूनशरहीनो न्यूनशरोनव्यासो न्यूनग्रासोनव्यास इत्यपि सिद्धम्\Dn{} तत एव ग्रासोनव्यासयोः शरसमानयोगक्षेमत्वमपि सिध्यति\Dn{}}
\Row{\PrEn{G131}{127}\Mk{mG18.64}{0}{0}{69}{69}For we have already shown that where the shorter arrow is half the longer, the smaller diameter with its arrow subtracted is also half the larger with its arrow subtracted. To get the diameters less the bite, subtract the shorter arrow from what is left of the smaller diameter and the longer arrow from what is left of the larger. You are taking double from double and half from half, since the diameters less their arrows are in the same ratio as the arrows. So the two will still be in the same proportion as before. One is double, the other its half: by taking double from double and half from half, you make the subtraction follow exactly the proportion of double and half that the diameters less their arrows had before the subtraction. So the proportion stays just as it was. By the same reasoning, you can see in every case that the diameters less the bite are in the same ratio as the arrows.}{तथाहि~— यत्र न्यूनशरोऽधिकशरार्धतुल्यस्तत्र न्यूनशरोनव्यासोऽप्यधिकशरोनव्यासार्धतुल्य इति प्रागेव प्रदर्शितम्\Dn{} तत्र ग्रासोनव्याससम्पादनार्थं न्यूनशरोनव्यासान्न्यूनशरेऽधिकशरोनव्यासादधिकशरे च शोधिते द्विगुणाद्द्विगुणमर्धादर्धं च शोधितं स्यात्, शरोनव्यासयोः शरयोश्च समानयोगक्षेमत्वात्\Dn{} तेन पुनरपि तयोः पूर्ववदेव विभागः स्यात्\Dn{} अधिको द्विगुणः अन्यस्तदर्धमिति द्विगुणाद्द्विगुणेऽर्धादर्धे च शोधिते शोधनात् प्राग् यः शरोनव्यासयोर्द्विगुणितत्वार्धत्वलक्षणो विभागस्तदनुसारेणैव शोधनं कृतं स्यात्\Dn{} \PrSa{G131}{127}अतो विभागः पुनरपि तदवस्थ एव स्यात्\Dn{} अनेनैव न्यायेन ग्रासोनव्यासयोः शरसमानयोगक्षेमत्वं सर्वत्र द्रष्टव्यम्\Dn{}}
\Row{An example will make this clear. Let the diameters of the circles be 21 and 36. The bite is 6. The calculation gives 2 and 4 for the arrows at the crossing. Here the shorter arrow is half the longer. Subtract its arrow, 2, from the diameter of the larger circle, 36. The larger diameter less its arrow is 34. Subtract its arrow, 4, from the diameter of the smaller circle, 21. The smaller diameter less its arrow is 17. So with the arrows subtracted, the smaller diameter is half the larger.}{तदिदमुदाहरणेन स्पष्टीक्रियते\Dn{} तत्र वृत्तव्यासावेकविंशतिषट्त्रिंशत्संख्यौ\Dn{} ग्रासः षट्संख्यः\Dn{} गणितानीतौ सम्पातशरौ द्विचतुस्संख्यौ\Dn{} अत्राधिकशरार्धतुल्यो न्यूनशरः\Dn{} महतो वृत्तस्य व्यासात् षट्त्रिंशत्संख्यात् तच्छरे द्विसंख्ये शोधिते शेषोऽधिकशरोनव्यासश्चतुस्त्रिंशत्संख्यः\Dn{} अल्पस्य वृत्तस्य व्यासादेकविंशतिसंख्यात् तच्छरे चतुस्संख्ये शोधिते शेषो न्यूनशरोनव्यासः सप्तदशसंख्यः\Dn{} अतोऽधिकशरोनव्यासार्धतुल्यो न्यूनशरोनव्यासः\Dn{}}
\Row{Subtract the bite, 6, from the larger diameter, 36, or subtract the longer arrow, 4, from the larger diameter less its arrow, 34. The remainder, 30, is the larger diameter less the bite. Subtract the bite, 6, from the smaller diameter, 21, or subtract the shorter arrow, 2, from the smaller diameter less its arrow, 17. The remainder, 15, is the smaller diameter less the bite. So with the bite subtracted, the smaller diameter is half the larger. You can give an example like this in every case. It is quite clear that the diameters less the bite are always in the same ratio as the arrows.}{अधिकव्यासात् षट्त्रिंशत्संख्यात् षट्संख्ये ग्रासेऽधिकशरोनव्यासात् चतुस्त्रिंशत्संख्याच्चतुस्संख्येऽधिकशरे वा शोधिते शेषोऽधिको ग्रासोनव्यासस्त्रिंशत्संख्यः\Dn{} न्यूनव्यासादेकविंशतिसंख्यात् षट्संख्ये ग्रासे न्यूनशरोनव्यासात् सप्तदशसंख्याद्द्विसंख्ये न्यूनशरे वा शोधिते शेषो न्यूनग्रासोनव्यासः पञ्चदशसंख्यः\Dn{} अतोऽधिकग्रासोनव्यासार्धतुल्यो न्यूनो ग्रासोनव्यासः\Dn{} एवं सर्वत्रोदाहरणीयं स्यात्\Dn{} सर्वत्र शरसमानयोगक्षेमावेव ग्रासोनव्यासाविति सुव्यक्तम्\Dn{}}
\Row{So multiplying the larger diameter less the bite by the shorter arrow gives the same result as multiplying the smaller diameter less the bite by the longer arrow. Take the case where the shorter arrow is half the longer. As we said, with the bite subtracted the smaller diameter is then half the larger. So the inequality of the two multiplicands, the diameters less the bite, would make the results unequal. To make the results equal, you would have to halve the larger diameter less the bite or double the smaller one. If it is the larger one that has to be halved, that is already taken care of: its multiplier, the shorter arrow, is half the other multiplier, and it makes no difference to the result whether you halve the multiplicand or the multiplier. Or if the smaller one has to be doubled, that too is already taken care of: its multiplier, the longer arrow, is twice the other multiplier, and it makes no difference to the result whether you double the multiplicand or the multiplier. So the results really are equal when you multiply the larger diameter less the bite by the shorter arrow and the smaller diameter less the bite by the longer arrow.}{अतो न्यूनशरेणाधिके ग्रासोनव्यासे गुणिते अधिकशरेण न्यूने ग्रासोनव्यासे गुणिते च फलयोः साम्यं स्यात्\Dn{} तद्यथा~— यत्राधिकशरार्धतुल्यो न्यूनशरः तत्राधिकग्रासोनव्यासार्धतुल्यो न्यूनग्रासोनव्यास इत्युक्तम्\Dn{} अतस्तस्य गुण्ययोर्ग्रासोनव्यासयोर्वैषम्यात् फलवैषम्यं स्यात्\Dn{} तेनाधिकस्य ग्रासोनव्यासस्यार्धीकरणे वा न्यूनस्य द्विगुणने वा कृत एव फलसाम्यं स्यात्\Dn{} तत्र यद्यधिकस्यार्धीकरणं कर्तव्यं तद् गुणकारस्य न्यूनशरस्येतरगुणकारार्धतुल्यत्वात् कृतमेव, गुण्येऽर्धीकृते गुणकारेऽर्धीकृते वा फलवैषम्याभावात्\Dn{} यदि वा न्यूनस्य द्विगुणनं कर्तव्यं तदपि तद्गुणकारस्याधिकशरस्येतरगुणकाराद् द्विगुणितत्वात् कृतमेव, गुण्ये द्विगुणिते गुणकारे द्विगुणिते वा फलवैषम्याभावात्\Dn{} अतोऽत्र न्यूनशरेणाधिके ग्रासोनव्यासे अधिकशरेण न्यूने ग्रासोनव्यासे च गुणिते फलसाम्यं भवत्येव\Dn{}}
\Row{You can see the same principle at work in other ratios between the arrows. So in every case the product of the shorter arrow and the larger diameter less the bite is exactly the product of the longer arrow and the smaller diameter less the bite. It is settled, then, that the product of one pair is the product of the other.}{एष एव न्यायः शरयोर्विभागान्तरेष्वपि द्रष्टव्यः\Dn{} तदेवं सर्वत्र न्यूनशराधिकग्रासोनव्यासयोः संवर्गः अधिकशरन्यूनग्रासोनव्यासयोः संवर्ग एव\Dn{} तयोश्च संवर्गोऽन्ययोः संवर्ग इति स्थितम्\Dn{}}
\HeadD{From the ratio to the rule}
\Row{\PrEn{G132}{128}With that established, here is the proof of the calculation given earlier. First subtract the bite from the diameters of the circles to get the two diameters less the bite. Then multiply those remainders by the bite. What you have are the two arrows multiplied by the sum of the remainders. In particular, multiplying the larger diameter less the bite by the bite amounts to multiplying the longer arrow by the sum of the two remainders. For we said that the bite is just the sum of the arrows. So multiplying by the bite is the same as multiplying by the sum of the arrows. Thus when you multiply the two remainders by the bite, it is the sum of the arrows that you are multiplying them by.}{एवं स्थिते पूर्वोक्तगणितवासना प्रदर्श्यते~— तत्र प्रथमं वृत्तयोर्व्यासाभ्यां ग्रासे शोधिते ग्रासोनव्यासौ भवतः\Dn{} \PrSa{G132}{128}पुनस्तयोर्ग्रासेन गुणने कृते शरौ ग्रासोनव्यासयोगेन गुणितौ स्याताम्\Dn{} तत्राधिके ग्रासोनव्यासे ग्रासेन गुणितेऽधिकशरो ग्रासोनव्यासयोगेन गुणितः स्यात्\Dn{} तथाहि~— ग्रासो नाम शरयोर्योग एवेत्युक्तम्\Dn{} तथा सति ग्रासेन गुणनं शरयोगेन गुणनमेव\Dn{} अतो ग्रासेन तयोर्गुणने कृते शरयोगेन गुणनमेव कृतं स्यात्\Dn{}}
\Row{Now the multiplier and the multiplicand each multiply the other. So when you multiply the larger diameter less the bite by the bite, you are multiplying the sum of the arrows by the larger diameter less the bite. One part of that product is the product of the larger diameter less the bite and the longer arrow. The other part is the product of the larger diameter less the bite and the shorter arrow. The second part is exactly equal to the product of the smaller diameter less the bite and the longer arrow. We showed earlier that these are equal. So in both products the multiplicand is the longer arrow. The multiplier in one is the larger diameter less the bite, and in the other it is the smaller diameter less the bite. So multiplying the longer arrow by their sum gives you the two products together.}{तत्राधिके ग्रासोनव्यासे ग्रासेन गुणिते गुणगुण्ययोः परस्परगुणकारत्वाद् अधिकेन ग्रासोनव्यासेन शरयोग एव गुणितः स्यात्\Dn{} तथा सति तस्य संवर्गस्यैकोंऽशोऽधिकग्रासोनव्यासाधिकशरसंवर्गात्मकः\Dn{} अन्योंऽशोऽधिकग्रासोनव्यासन्यूनशरसंवर्गात्मकः\Dn{} तत्र द्वितीयो न्यूनग्रासोनव्यासाधिकशरसंवर्गतुल्य एव स्यात्\Dn{} तत्तुल्यत्वं च प्रागेव प्रदर्शितम्\Dn{} अतः संवर्गद्वयेऽपि गुण्योऽधिकशर एव\Dn{} गुणकार एकत्राधिको ग्रासोनव्यासः, अन्यत्र न्यूनो ग्रासोनव्यासः\Dn{} अतस्तयोर्योगेनाधिकशरे गुणिते तत्संवर्गद्वयं स्यात्\Dn{}}
\Row{So when you multiply the larger diameter less the bite by the bite, what you have done is multiply the longer arrow by the sum of the two diameters with the bite subtracted from each. Divide by that sum and you get the longer arrow, since you are dividing by its own multiplier. By the same reasoning, if you multiply the smaller diameter less the bite by the bite and divide by the sum of the two remainders, you get the shorter arrow.}{तस्माद् ग्रासेनाधिके ग्रासोनव्यासे गुणिते ग्रासोनव्यासयोगेनाधिकशर एव गुणितः स्यात्\Dn{} तस्मिन् पुनर्ग्रासोनव्यासयोगेन हृतेऽधिकः शरः स्यात्, गुणकारेणैव हृतत्वात्\Dn{} अनेनैव न्यायेन न्यूने ग्रासोनव्यासे ग्रासेन गुणिते ग्रासोनव्यासयोगेन हृते च न्यूनशरः स्यात्\Dn{}}
\Row{Or else this is just the rule of three. Take the sum of the two diameters, each less the bite. If its smaller and larger parts are the smaller and larger diameters less the bite, what are the smaller and larger parts of the bite, which is the sum of the arrows? Here the bite is the wish. The smaller or larger diameter less the bite is the fruit. The sum of the two diameters with the bite subtracted from each is the measure. So multiply the smaller or larger diameter less the bite by the bite and divide by the sum of the two remainders. You get the shorter or longer arrow, respectively, since we have shown that the diameters less the bite are in the same ratio as the arrows. The rule of three really does apply here, too. So the calculation is justified either way.}{अथवा त्रैराशिकमेवेदम्\Dn{} यदि ग्रासोनव्यासयोगस्य न्यूनाधिकावंशौ न्यूनाधिकग्रासोनव्यासतुल्यौ तदा शरयोगात्मकस्य ग्रासस्य न्यूनाधिकावंशौ कियन्ताविति\Dn{} अत्र ग्रास इच्छाराशिः\Dn{} न्यूनोऽधिको ग्रासोनव्यासः फलराशिः\Dn{} ग्रासोनव्यासयोगः प्रमाणराशिः\Dn{} अतो न्यूनेऽधिके वा ग्रासोनव्यासे ग्रासे न गुणिते ग्रासोनव्यासयोगेन विभक्ते क्रमान्न्यूनोऽधिको वा शरः स्यात्, ग्रासोनव्यासयोः शरसमानयोगक्षेमत्वस्य प्रदर्शितत्वात्\Dn{} त्रैराशिकयोग्यत्वमप्यत्रास्त्येव\Dn{} तस्मादुभयथाप्युपपन्नमेवेदं गणितम्\Dn{}}
\HeadD{How much of the disk is covered}
\Row{Some people say this: “This calculation is useful only in everyday mathematics, not in the calculation of the planets. You never see this kind of calculation when working out the number of days elapsed, or anywhere else in the calculation of the planets.” Here is our answer. You may not see this kind of calculation when working out the number of days elapsed or the like in the calculation of the planets, but it certainly has a use in eclipses. How? Here is how. In a solar or lunar eclipse, if the eclipse is not total and you want to know how much of the disk will be seized, this calculation is how you find out.}{अत्र केचिदाहुः\Dn{} लौकिकगणितोपयोग्येवैतद्गणितं, न ग्रहगणितोपयोगि, अहर्गणानयनादौ ग्रहगणिते क्वचिदप्येवंविधस्य गणितस्यादृष्टत्वाद् इति\Dn{} अत्र ब्रूमः\Dn{} यद्यप्यहर्गणानयनादौ ग्रहगणित एवंविधस्य गणितस्यादृष्टत्वं तथापि ग्रहणे विद्यत एवास्योपयोगः\Dn{} कथम्\Dn{} उच्यते\Dn{} सूर्यग्रहणे चन्द्रग्रहणे वा समस्तग्रहणाभावे बिम्बस्य कियान् भागो ग्रस्तो भविष्यतीति जिज्ञासायां तदवगतिसाधनत्वेनास्य ग्रहण उपयोगः\Dn{}}
\Row{\PrEn{G133}{129}\Mk{mG18.125}{247}{247}{0}{0}But isn’t it easy to tell how much is seized without this? Subtract the latitude from half the sum of the diameters. Whatever fraction of the disk to be covered the remainder is, that is the fraction of it that will be seized. That will not do. What the calculation gives as the disk is just its diameter. What is left when you subtract the latitude from half the sum of the diameters is the part of the diameter of the disk being covered that overlaps the diameter of the covering disk, not the part of the disk being covered that overlaps the covering disk itself. Only the latter is the part seized. So all this tells you is how much of the diameter of the disk being covered will be seized, not how much of the disk itself will be seized.}{\PrSa{G133}{129}ननु ग्रस्तस्य भागस्येयत्तानेन विनापि सुगमैव\Dn{} सम्पर्कार्धाद् विक्षेपेऽपनीते यः शेषः स ग्राह्यबिम्बस्य यावानंशस्तावानेवांशस्तस्य ग्रस्तो भविष्यतीति\Dn{} नैतत् सारम्\Dn{} गणितानीतं बिम्बं तद्व्यास एव\Dn{} ग्राहकबिम्बव्यासे संसृष्टो यो भागो ग्राह्यबिम्बव्यासस्य स एव विक्षेपहीनं सम्पर्कार्धं, न ग्राहकबिम्बेन संसृष्टो ग्राह्यबिम्बभागः\Dn{} स एव तस्य ग्रस्तो भागः\Dn{} तेन ग्राह्यबिम्बव्यासस्यैतावान् भागो ग्रस्तो भविष्यतीत्येव तत्र लभ्यते, न पुनर्ग्राह्यबिम्बस्यैतावान् भागो ग्रस्तो भविष्यतीति\Dn{}}
\Row{But if that fraction of the diameter is seized, isn’t the same fraction of the disk itself seized too? So it does not matter that what the calculation gives is a diameter. No. The part of the disk being covered that overlaps the covering disk is the part seized, and nothing else. It is the portion of the disk being covered cut off by the circumference of the covering disk. If subtracting the latitude from half the sum of the diameters left exactly the radius of the disk being covered, half the diameter would be seized, but not half the disk. For on both sides of that diameter, the circumference of the covering disk curves farther and farther away from the midline of the disk being covered. So that alone cannot tell you how much is seized.}{ननु व्यासस्य तावत्यंशे ग्रस्ते बिम्बस्यापि तावान् स्वांशो ग्रस्तो भवति\Dn{} अतो गणितानीतस्य व्यासत्वेऽपि न कश्चिद् दोषः\Dn{} मैवम्\Dn{} ग्राहकबिम्बेन संसृष्टो यो भागो ग्राह्यबिम्बस्य स एव हि ग्रस्तो भवति, नान्यः\Dn{} स च ग्राहकबिम्बपरिध्यवच्छिन्नो ग्राह्यबिम्बैकदेशः\Dn{} तत्र यदि विक्षेपहीनं सम्पर्कार्धं ग्राह्यबिम्बव्यासार्धतुल्यं स्यात् तदा व्यासस्यार्धमेव ग्रस्तं स्याद् न बिम्बस्य, व्यासात् प्रभृत्युभयतोऽपि ग्राहकबिम्बपरिधेर्वक्रतया ग्राह्यबिम्बमध्यरेखातः क्रमेण विप्रकृष्टत्वात्\Dn{} अतो नैतावन्मात्रेण ग्रस्तभागेयत्ता ज्ञातुं शक्यते\Dn{}}
\Row{How do you find out, then? Here is how. Half the sum of the diameters with the latitude subtracted is exactly the bite of the two overlapping disks. So use it and the diameters of the two disks to find the arrows at the crossing by the principle given above. Then use either arrow to find the chord at the crossing by the principle stated in “In a circle, the product of the arrows,” since we have shown that the chord at the crossing is just such a chord. Now multiply the Radius by that half-chord. Divide one copy of the product by the radius of the disk being covered and the other by the radius of the covering disk.}{कस्तर्हि तज्ज्ञानोपायः\Dn{} उच्यते\Dn{} विक्षेपहीनं सम्पर्कार्धं संसृष्टयोर्बिम्बयोर्ग्रास एव\Dn{} अतस्तेन बिम्बव्यासाभ्यां चोक्तन्यायेन सम्पातशरावानीय तयोरन्यतरेण ‘वृत्ते शरसंवर्ग’ इत्युक्तन्यायेन सम्पातजीवानेया\Dn{} सम्पातजीवायास्तथाविधत्वस्य दर्शितत्वात्\Dn{} पुनस्तेन निहतां त्रिज्यां प्रतिराश्यैकां ग्राह्यबिम्बार्धेनान्यां ग्राहकबिम्बार्धेन च हरेत्\Dn{}}
\Row{But what does this rule of three do? It transfers the half-chord we found earlier to the circle of the Radius. How? If the half-chord is this much when the radius is that of the disk, how much is it when the radius is the Radius? But what is the point of transferring it to the circle of the Radius? It makes it easier to turn a Sine into its arc. Only the Sines of the circle of the Radius are commonly known, so it is easy to turn a Sine into its arc using those Sines. Otherwise you would have to work out the Sines as well. So the calculation would not be as easy.}{ननु किमनेन त्रैराशिकेन कृतं स्यात्\Dn{} पूर्वानीतस्य ज्यार्धस्य त्रिज्यावृत्ते परिणमनम्\Dn{} कथम्\Dn{} यदि बिम्बार्धतुल्ये व्यासार्ध इयत् ज्यार्धं तदा त्रिज्यातुल्ये कियदिति\Dn{} किं पुनरस्य त्रिज्यावृत्ते परिणमनेन प्रयोजनम्\Dn{} चापीकरणसौकर्यम्\Dn{} त्रिज्यावृत्तजानामेव जीवानां लोके प्रसिद्धत्वात् ताभिरेव चापीकरणं सुकरं स्यात्\Dn{} अन्यथा जीवानामप्यानयनं कर्तव्यं स्यात्\Dn{} अतो गणितलाघवं न स्यात्\Dn{}}
\Row{\PrEn{G134}{130}\Mk{mG18.153}{0}{0}{70}{70}Now turn both Sines into their arcs. Multiply the arc for the one you previously divided by the radius of the disk being covered by that same radius, and the arc for the one you divided by the radius of the covering disk by that disk’s radius. Divide each by the Radius to transfer the two arcs to the circles of their respective disks. These are then the half arcs corresponding to the half-chord at the crossing, each on the circle of its own disk. Here is the rule of three: if the half arc is this much on the circle of the Radius, how much is it on the circle of the disk?}{पुनस्तज्ज्यार्धद्वयं चापीकृत्य प्राग्ग्राह्यबिम्बार्धेन हृतं ग्राह्यबिम्बार्धेन ग्राहकबिम्बार्धेन च हृतं ग्राहकबिम्बार्धेन च निहत्य त्रिज्यया विभज्य बिम्बार्धवृत्तयोः परिणमयेत्\Dn{} तथा सति ते बिम्बार्धवृत्तगते सम्पातजीवार्धसम्बन्धिनी चापार्धे भवतः\Dn{} \PrSa{G134}{130}अत्रेदं त्रैराशिकं~— यदि त्रिज्यावृत्त इयच्चापार्धं तदा बिम्बार्धवृत्ते कियदिति\Dn{}}
\HeadD{Finding the areas of the sectors}
\Row{Then multiply each half arc by the radius of its own disk. The two products give the areas in the two disks between the lines drawn from the ends of each arc at the crossing to the center of its own disk. The product of the covering disk’s radius and its half arc is the area of that part of the covering disk. Likewise, take the product of the radius of the disk being covered and its half arc as the area of that part of the disk being covered.}{पुनस्ते चापार्धे स्वस्वबिम्बार्धनिहते कार्ये\Dn{} तथा कृते तत्संवर्गद्वयं द्वयोरपि सम्पातधनुषोऽग्राभ्यां प्रवृत्तयोः स्वस्वबिम्बकेन्द्रप्रापिण्यो रेखयोरन्तरालवर्ती यः प्रदेशो बिम्बयोस्तत्संबन्धि क्षेत्रफलं स्यात्\Dn{} ग्राहकबिम्बार्धतच्चापार्धयोः संवर्गस्तद्बिम्बैकदेशस्य क्षेत्रफलम्\Dn{} ग्राह्यबिम्बार्धतच्चापार्धयोः संवर्गस्तद्बिम्बैकदेशस्य क्षेत्रफलमिति ज्ञेयम्\Dn{}}
\Row{But what is the proof of that? Here it is. Whenever you make a rectangle out of the space between the lines that run from the ends of an arc to the center, its base and upright are equal to the radius and the half arc. Do it like this. Cut the space between the lines from the middle of the arc all the way to the center. Cut each of the two pieces you get in the same way. Then cut the pieces you get from that the same way again. Keep cutting like this until the pieces of arc no longer curve. The pieces are then triangles. Their sides running from the center are all as long as the radius, since the distance from the center to the circumference is everywhere the radius.}{का पुनरत्रोपपत्तिरिति चेत्\Dn{} उच्यते\Dn{} सर्वत्रापि धनुषोऽग्राभ्यां प्रवृत्तयोः केन्द्रप्रापिण्यो रेखयोरन्तरालेन कस्मिंश्चिच्चतुरश्रक्षेत्रे कृते तस्य भुजाकोटी व्यासार्धचापार्धतुल्ये भवतः\Dn{} तद्यथा~— रेखयोरन्तरालं धनुर्मध्यादारभ्य केन्द्रावधि खण्डयेत्\Dn{} तत्र यत् खण्डद्वयं जातं तदपि पुनस्तथैव खण्डयेत्\Dn{} पुनस्तत्र जातान् खण्डानपि तथैव खण्डयेत्\Dn{} भूयोऽप्येवं खण्डयेद् यावच्चापखण्डानां वक्रता निवर्तते\Dn{} तथा कृते तानि त्र्यश्राणि क्षेत्राणि भवन्ति\Dn{} तेषां सर्वेषां पार्श्वानि च व्यासार्धतुल्यानि, केन्द्रपरिध्यन्तरालस्य सर्वत्र व्यासार्धतुल्यत्वात्\Dn{}}
\Row{Now make a rectangle out of them. How? Lay the pieces with their sides touching and their tips pointing alternately in opposite directions, and they make a rectangle. Its base is the radius, since the pieces are as long as the radius. Its upright is the half arc, since it is made up of the grounds of the pieces joined together. And the grounds are just the pieces of the arc. Half the arc makes one upright and the other half makes the other, because the tips have been laid in opposite directions in turn. So the product of the half arc and the radius is the product of the base and upright of that figure. And we said that the area is the product of the base and the upright.}{तैः पुनश्चतुरश्रं क्षेत्रं कुर्यात्\Dn{} कथम्\Dn{} तेष्वन्योन्यसंस्पृष्टपार्श्वेषु व्यत्यस्ताग्रेषु च विन्यस्तेषु चतुरश्रं क्षेत्रं स्यात्\Dn{} तस्य भुजा व्यासार्धं, तेषां व्यासार्धतुल्यायामत्वात्\Dn{} कोटिश्चापार्धं, परस्परसम्बद्धास्तेषां भूमय एव हि कोटिः\Dn{} ताश्च चापखण्डान्येव\Dn{} तदर्धमेका कोटिः अन्यदर्धमितरा कोटिः, व्यत्यस्ताग्रतया विन्यस्तत्वात्\Dn{} तेन चापार्धव्यासार्धयोः संवर्गस्तत्क्षेत्रभुजाकोट्योः संवर्ग एव\Dn{} भुजाकोटिसंवर्गः क्षेत्रफलमित्युक्तम्\Dn{}}
\Row{\PrEn{G135}{131}\Mk{mG18.178}{0}{0}{71}{71}This area is also the area of the figure we started with, the space between the lines drawn from the ends of the arc, since the two figures are equal in area. The only difference is that the triangles we showed before make a rectangle when they are laid with their tips pointing alternately in opposite directions. The author of the verse already hints at all this when he shows how to find the area of a circle: “Half the circumference of an evenly round circle, multiplied by half the diameter, is the area of the circle.” There the areas to be found are for whole circles, so it is half the whole circumference that has to be multiplied by the radius. Here the only areas to be found are for parts of circles. So you multiply the radius by half the arc alone, the part of the circumference in question. That is the only difference. The proof is exactly the same in both cases. So the product of each disk’s radius and its half arc is indeed the area of the figure described in that disk.}{एतच्च पुनः क्षेत्रफलं चापाग्राभ्यां प्रवृत्तयो रेखयोरन्तरालात्मकस्य पूर्वोक्तस्य क्षेत्रस्य क्षेत्रफलमेव, तुल्यत्वात् क्षेत्रयोः\Dn{} पूर्वप्रदर्शितेषु त्र्यश्रेषु खण्डेषु व्यत्यस्ताग्रतया विन्यस्तेषु चतुरश्रं क्षेत्रं स्याद् इत्येतावानेव विशेषः\Dn{} ‘समपरिणाहस्यार्धं विष्कम्भार्धहतमेव वृत्तफलमि’ति वृत्तक्षेत्रफलसम्पादनोपायं प्रदर्शयता सूत्रकारेणाप्येतत्सर्वं सूचितमेव\Dn{} तत्र सकलवृत्तसम्बन्धिनां क्षेत्रफलानां सम्पादनीयत्वात् सकलस्य परिधेरर्धं व्यासार्धेन गुणनीयम्\Dn{} अत्र तु वृत्तैकदेशसम्बन्धीन्येव क्षेत्रफलानि सम्पादनीयानि\Dn{} अतस्तत्सम्बन्धिपरिध्येकदेशात्मकस्य चापस्यार्धमेव व्यासार्धेन गुणनीयम् इत्येष एव विशेषः\Dn{} उभयत्राप्येकैव वासना\Dn{} \PrSa{G135}{131}अतस्तत्तद्बिम्बार्धचापार्धयोः संवर्गस्तत्तद्बिम्बगतस्य पूर्वोक्तक्षेत्रस्य क्षेत्रफलमेवेति सिद्धम्\Dn{}}
\Row{But these are only areas of portions of plane circles, not of portions of solid spheres. And those are what we ought to find here, since the Sun and Moon are evenly round solid spheres. True. But what we want to know here is how much is seized. So we need to find only the quantities that tell us that, not the others, which would serve no purpose.}{ननु वृत्तक्षेत्रैकदेशसम्बन्धीन्येवैतानि क्षेत्रफलानि नतु घनवृत्तक्षेत्रैकदेशसम्बन्धीनि\Dn{} तानि चात्र सम्पादयितव्यानि, अर्केन्दुबिम्बयोः समघनवृत्तत्वात्\Dn{} सत्यम्\Dn{} ग्रस्तभागेयत्तावगतिः खल्वत्र साध्या\Dn{} तेन तत्साधनभूतानामेव सम्पादनं कर्तव्यं नेतरेषां, प्रयोजनाभावात्\Dn{}}
\HeadD{From sectors to the eclipsed area}
\Row{Even among these areas, the only ones we need are those between the arcs and the chord. So the other areas, between the chord and the centers, have to be subtracted from these, since we have no use for them. You get those by multiplying the half-chord by the radius of each disk less its own arrow. How? Here is why. What we have is an isosceles triangle. In the part of the figure just described between the chord and the center, the two sides are as long as the radius, the ground is the chord at the crossing itself, and the line from the center to the middle of the chord is the perpendicular. That perpendicular, together with the arrow, which is the distance from the chord to the middle of the arc, makes up the radius. So subtract the arrow from the radius and what is left is the perpendicular. Multiply half the ground by this and you have the area of the figure.}{एतेषु पुनः क्षेत्रफलेषु चापजीवान्तरालसम्बन्धीन्येवात्र ग्राह्याणि\Dn{} अतोऽन्यानि जीवाकेन्द्रान्तरालसम्बन्धीन्येतेभ्यः शोधनीयानि, अनुपयोगित्वात्\Dn{} तानि च तत्तच्छरोनेन तत्तद्बिम्बार्धेन ज्यार्धे निहते स्युः\Dn{} कथम्\Dn{} उच्यते\Dn{} द्विसमत्र्यश्रं क्षेत्रमेवेदम्\Dn{} यत् पूर्वोक्तस्य क्षेत्रस्य जीवाकेन्द्रान्तरालं तस्य पार्श्वद्वयं व्यासार्धतुल्यं, भूमिसंपातजीवैव केन्द्रात् प्रवृत्ता ज्यामध्यप्रापिणी रेखावलम्बः\Dn{} सैव ज्याचापमध्यान्तरालरूपेण शरेण युता व्यासार्धम्\Dn{} अतो व्यासार्धाच्छरेऽपनीते शेषोऽवलम्बः\Dn{} अतस्तेन भूम्यर्धे निहते तत्क्षेत्रक्षेत्रफलानि स्युः\Dn{}}
\Row{\Mk{mG18.201}{248}{248}{0}{0}Here is how. Cut the triangle from the middle of its ground along the perpendicular. That gives you two figures, each half of a rectangle. Their bases are equal to half the ground, since the cut starts from the middle of the ground. Their uprights are equal to the perpendicular, since the cut follows it. Now make a rectangle out of the two of them. How? Make their bases point in opposite directions and join their hypotenuses together. Then you have a rectangle. Its base and upright are both equal to half the ground, since making a rectangle does not change the base or the upright. So multiplying half the ground by the perpendicular gives the area of this figure.}{तद्यथा~— त्रिभुजं क्षेत्रं भूमध्यादारभ्यावलम्बानुसारेण खण्डयेत्\Dn{} तथा खण्डितेऽर्धायतचतुरश्रे द्वे क्षेत्रे भवतः\Dn{} तयोर्भुजे भूम्यर्धतुल्ये, भूमध्यादारभ्य खण्डितत्वात्\Dn{} कोटी लम्बतुल्ये, तदनुसारेण खण्डितत्वात्\Dn{} पुनस्ताभ्यां चतुरश्रं क्षेत्रं कुर्यात्\Dn{} कथम्\Dn{} तयोर्भुजे विरुद्धदिग्गते कार्ये, कर्णौ च परस्परसम्बद्धौ कार्यौ\Dn{} तथा सति तच्चतुरश्रं क्षेत्रं भवति\Dn{} तस्य भुजाकोटी भूम्यर्धतुल्ये एव, चतुरश्रीकृतेऽपि भुजाकोट्योर्विशेषाभावात्\Dn{} अतो लम्बेन भूम्यर्धे गुणिते तत्क्षेत्रक्षेत्रफलानि स्युः\Dn{}}
\Row{That is the area of the triangle as well, since the two figures are equal in area. When the bases point in opposite directions and the hypotenuses are joined, you get a rectangle. When instead the bases point in the same direction and the uprights are joined, you get the triangle. That is the only difference. So the area of a triangle is exactly the product of half the ground and the perpendicular.}{तान्येव त्रिभुजस्य क्षेत्रस्यापि क्षेत्रफलानि, तुल्यत्वात् क्षेत्रयोः\Dn{} यदा भुजे विरुद्धदिग्गते कर्णौ च परस्परसम्बद्धौ तदा तच्चतुरश्रं क्षेत्रं स्यात्\Dn{} यदा पुनरेकदिग्गते भुजाकोटी च परस्परसम्बद्धे तदा तत् त्रिभुजं क्षेत्रं स्यादित्येव विशेषः\Dn{} तस्माद् भूम्यर्धलम्बयोः संवर्ग एव त्रिभुजक्षेत्रक्षेत्रफलम्\Dn{}}
\Row{And so he says: “The area of a triangle is the product of the upright that its two halves share and half its side.”}{तथाचोक्तं~— ‘त्रिभुजस्य फलशरीरं समदलकोटीभुजार्धसंवर्गः’ इति\Dn{}}
\Row{\PrEn{G136}{132}\Mk{mG18.216}{0}{0}{72}{72}So when you subtract these areas from the ones found earlier, the areas you have taken away are the ones between the chord and the centers. The areas left are therefore the ones between the chord and the arcs. Find them this way for both disks. Then add them to get the area of the part seized. For the part of the disk being covered that lies between the arcs at the crossing is precisely the part seized, and nothing else. The chord at the crossing divides it into two parts, and it is their areas that we have found here. So their sum is exactly the area of the part seized.}{अत एतेषु क्षेत्रफलेषु पूर्वानीतेभ्यः क्षेत्रफलेभ्यः शोधितेषु जीवाकेन्द्रान्तरालसम्बन्धीनि क्षेत्रफलानि शोधितानि भवन्ति\Dn{} \PrSa{G136}{132}तस्माच्छिष्टानि जीवाचापान्तरालसम्बन्धीनि क्षेत्रफलानि\Dn{} एवं बिम्बद्वयगतान्यपि सम्पादनीयानि\Dn{} पुनस्तेषां योगे कृते ग्रस्तभागसम्बन्धीनि क्षेत्रफलानि भवन्ति\Dn{} सम्पातधनुषोऽन्तरालवर्ती यो भागो ग्राह्यबिम्बस्य स एव हि ग्रस्तो भवति, नान्यः\Dn{} तस्य सम्पातजीवावच्छिन्नौ यावंशौ तयोः क्षेत्रफलान्येवात्रानीतानि\Dn{} अतस्तेषां योगे कृते ग्रस्तभागसम्बन्धीन्येव क्षेत्रफलानि भवन्ति\Dn{}}
\Row{Now use the fruit and the measure given by the rule beginning “Four more than 100” to find the circumference of the disk being covered. Multiply half of that by the radius of the disk to find its area. Divide that area by the area of the part seized. Divide the disk being covered into as many parts as the quotient: one such part is what is seized.}{पुन“श्चतुरधिकं शतमि”त्यादिसूत्रेण प्रदर्शिताभ्यां फलप्रमाणाभ्यां ग्राह्यबिम्बपरिधिमानीय तदर्धं बिम्बार्धेन निहत्य ग्राह्यबिम्बगतानि क्षेत्रफलान्यानयेत्\Dn{} तेषु ग्रस्तभागक्षेत्रफलैर्हृतेषु यत् फलं लभ्यते तावानंशो ग्राह्यबिम्बस्य ग्रस्तो भवति\Dn{}}
\Row{\Mk{mG18.225}{249}{249}{0}{0}But even if this works in a lunar eclipse, it is not right in a solar eclipse. How so? The Moon’s orbit is smaller than the Sun’s, since the Moon is below the Sun. So a minute on the Moon’s orbit is smaller than a minute on the Sun’s disk. So the areas worked out in the former minutes are smaller than the areas worked out in minutes of the Sun’s disk. The areas making up the part seized are therefore on different scales, so this calculation cannot be right for a solar eclipse.}{ननु चन्द्रग्रहणे भवत्वेवं, सूर्यग्रहणे पुनर्नैतद् युक्तम्\Dn{} कथम्\Dn{} चन्द्रकक्ष्या खल्वर्ककक्ष्यातो न्यूनपरिमाणा, अर्कस्याधःस्थितत्वात् चन्द्रस्य\Dn{} तेन चन्द्रकक्ष्यागताः कला अप्यर्कबिम्बगताभ्यः कलाभ्यो न्यूनपरिमाणाः\Dn{} तेन ताभिरानीतानि क्षेत्रफलान्यप्यर्कबिम्बकलाभिरानीतेभ्यः क्षेत्रफलेभ्यो न्यूनपरिमाणानि\Dn{} अतो ग्रस्तभागसम्बन्धिनां क्षेत्रफलानां भिन्नपरिमाणत्वाद् अयुक्तमेवेदं गणितं सूर्यग्रहण इति\Dn{}}
\Row{\Mk{mG18.231}{250}{250}{0}{0}There is nothing wrong with that. All the areas here are worked out using minutes on the Sun’s orbit, not minutes on the Moon’s. But how can areas worked out in minutes of the Moon’s disk have been worked out in minutes on the Sun’s orbit? Here is the answer. There is a region on the Sun’s orbit that the Moon’s disk covers. It is using the minutes of that region alone that the areas were found, not using minutes of the Moon’s disk. That region is a circular figure in its own right, since the Moon’s disk that covers it is circular. So the arrows at the crossing and all the rest belong to that region, not to the Moon’s disk. It is only because the Moon’s disk and the circle it covers have the same number of minutes that we said the calculated minutes of the Moon’s disk could be used to find these quantities.}{नैष दोषः\Dn{} अर्ककक्ष्यागताभिः कलाभिरेव सर्वाण्यपि क्षेत्रफलान्यत्रानीयन्ते न चन्द्रकक्ष्यागताभिः\Dn{} ननु कथं चन्द्रबिम्बगताभिः कलाभिरानीतानाम् अर्ककक्ष्यागताभिः कलाभिरानीतत्वम्\Dn{} उच्यते\Dn{} अर्ककक्ष्यागतो यः प्रदेशः चन्द्रबिम्बेनाच्छाद्यते तद्गताभिः कलाभिरेव क्षेत्रफलान्यानीतानि न चन्द्रबिम्बगताभिः\Dn{} स च वृत्तक्षेत्रविशेषः, आच्छादकस्य चन्द्रबिम्बस्य वृत्ताकारत्वात्\Dn{} तेन सम्पातशरादिकं सर्वं तद्गतमेव, न चन्द्रबिम्बगतम्\Dn{} गणितानीतानां चन्द्रबिम्बगतानां कलानां तत्साधनत्वं चन्द्रबिम्बे तदाच्छाद्ये वृत्ते च कलानां तुल्यसङ्ख्यत्वादेवोक्तम्\DDn\,१८\DDn{}}
\ifSan\else\par\needspace{234pt}\fi
\HeadC{pG19}{19. The sum of a series}{Verse 19}{The sum of a series}{आर्या १९}{श्रेढीगणितम्}
\VerseA{\Lat{iṣṭaṃ vyekaṃ dalitaṃ sapūrvam uttaraguṇaṃ samukhamadhyam\\\relax iṣṭaguṇitam iṣṭadhanaṃ tv athavādyantaṃ padārdhahatam}Take the number of terms you want, subtract 1, halve it, add the terms that come before, multiply by the common difference, and add the first term: that is the middle term. Multiplied by the number you want, it is the sum you want. Or else add the first and the last and multiply by half the number of terms.}{इष्टं व्येकं दलितं सपूर्वमुत्तरगुणं समुखमध्यम्\Dn{}\\ इष्टगुणितमिष्टधनं त्वथवाद्यन्तं पदार्धहतम्\DDn\,१९\DDn{}}
\Row{\PrEn{G137}{133}\Mk{mG19.2}{251}{251}{0}{0}… is the sum you want. That is what it means. When instead you want the sum of some or all of the terms starting from the beginning, leave out “add the terms that come before” when you do the calculation, since there are no terms that come before. If instead you want the value of just one term other than the first, use the first half of the verse without the words “halve it” and “middle term.” And in “the number of terms you want,” what is meant here is one.}{........इष्टधनं भवतीत्यर्थः\Dn{} यदा पुनरादित आरभ्य केषाञ्चिद्वा सर्वेषां वा पदानां धनं ज्ञातुमिष्टं तदा पूर्वस्याभावात् सपूर्वमित्यनेन विना कर्म कर्तव्यम्\Dn{} \PrSa{G137}{133}यदि पुनः प्रथमपदव्यतिरिक्तस्यैकस्यैव पदस्य धनं ज्ञातुमिष्टं स्यात्, तदा दलितं मध्यमित्याभ्यां पदाभ्यां हीनेन पूर्वार्धेन कर्म कर्तव्यम्\Dn{} इष्टमित्यत्रैकत्वं च विवक्षितम्\Dn{}}
\Row{Here the proof is shown in a particular figure for a series with first term 2, common difference 5, and 15 terms. First, here is how to make the figure. On level ground draw a rectangle stretching north–south, with a base of 15 fingerbreadths and an upright of 72 fingerbreadths. Divide it into 15 strips with 14 north–south lines a fingerbreadth apart. You will then have the 15 terms in it. Now cut it the other way as well, with east–west cuts dividing it into 72 parts. Then each of the 15 terms contains 72 squares. Take the westernmost term as the first and keep two squares at its south end. In the second term and every term after that, keep five more squares at the south end than in the preceding term. Erase the others. Then you have a figure for a series with the properties we stated. And take the nine terms beginning with the fifth as the ones you want.}{अत्र वासना द्विमुखे पञ्चोत्तरे पञ्चदशगच्छे श्रेढीक्षेत्रविशेषे प्रदर्श्यते\Dn{} तत्र प्रथमं तत्क्षेत्रसम्पादनप्रकारः कथ्यते~— समायां भूमौ दक्षिणोत्तरायतं पञ्चदशाङ्गुलभुजकं द्विसप्तत्यङ्गुलकोटिकं चतुरश्रं क्षेत्रमालिख्य तत्क्षेत्रमेकैकाङ्गुलान्तरिताभिश्चतुर्दशभी रेखाभिर्दक्षिणोत्तरदिशा पञ्चदशधा खण्डयेत्\Dn{} ततस्तस्मिन् पञ्चदश पदानि स्युः\Dn{} पुनः पूर्वापरदिशापि द्विसप्ततिधा खण्डयेत्\Dn{} तथा सति तानि पञ्चदशापि पदानि प्रत्येकं द्विसप्ततिसङ्ख्यक्षेत्रयुतानि भवन्ति\Dn{} पुनस्तेषु पदेषु पश्चिमं प्रथमं पदं परिकल्प्य तस्मिन् क्षेत्रद्वयं द्वितीयादिषु च पूर्वस्मात् पूर्वस्मात् पञ्चपञ्चोत्तराणि क्षेत्राणि दक्षिणतोऽवशेषयेद्, अन्यानि परिमार्जयेत्\Dn{} ततस्तद् उक्तलक्षणं श्रेढीक्षेत्रं स्यात्\Dn{} अस्मिन् क्षेत्रे पञ्चमादीनि नवपदानीष्टानीति च कल्पयेत्\Dn{}}
\Row{As we said, the first half of the verse starts by finding the value of the middle of the chosen terms. For that, “Take the number of terms you want, subtract 1, halve it, add the terms that come before” gives the count from the second term through that middle term. Here is how. What we need to count are the terms from the second through the middle of those chosen. So the terms above the middle have to be taken out of the chosen terms. And the terms from the second onward that lie below the chosen terms have to be added. That is just what this step does.}{तत्र प्रथमं तन्मध्यगतस्य पदस्य धनमानीयते पूर्वार्धेनेत्युक्तम्\Dn{} तदर्थं द्वितीयादीनां तदवधिकानां पदानां सङ्ख्या सम्पाद्यते इष्टं व्येकं दलितं सपूर्वमित्यनेन\Dn{} तच्चैवम्\Dn{} द्वितीयादीनि इष्टमध्यपर्यन्तानि पदानि खल्वत्र सम्पादनीयानि\Dn{} अतो मध्यमादूर्ध्वगतानि पदानीष्टेभ्यः शोधनीयानि\Dn{} द्वितीयादीनीष्टाधःस्थितानि क्षेप्याणि च भवन्ति\Dn{} तदेवानेन क्रियते\Dn{}}
\Row{“Subtract 1, halve it” removes the terms above the middle term. If you halved the chosen terms as they stand, half the middle term would be taken away too. And that is not to be done, since the middle term belongs among those to be kept. That is why he says to take it out first and halve what is left. That way the terms above the middle term are removed, since there are just as many terms above it as below it.}{तत्र व्येकं दलितमित्यनेन मध्यमपदादूर्ध्वगतानां पदानां शोधनं क्रियते\Dn{} यदि यथास्थितानामिष्टानां दलनं क्रियते तदा मध्यमात् तदप्यर्धमपनीतं स्यात्\Dn{} तच्च न कर्तव्यं मध्यमस्य पदस्य ग्राह्यकोटिनिक्षिप्तत्वात्\Dn{} तेन तदुद्धृत्य शिष्टानां दलनमुक्तम्\Dn{} तथा सति मध्यमादूर्ध्वगतानि पदानि शोधितानि भवन्ति, मध्यमपदादूर्ध्वमधश्च पदानां तुल्यसङ्ख्यत्वात्\Dn{}}
\Row{“Add the terms that come before” adds the terms below those chosen, starting with the second. But he doesn’t say to add only those starting with the second, does he? “Add the terms that come before” makes no distinction, so it says to add the first term too. There is nothing wrong with that. The middle term was taken out when you halved the rest, so you know that it has to be put back too. It is the middle term, in the guise of the first, that he is telling you to add here, not the first term itself. That gives the count from the second term through the middle of those chosen.}{सपूर्वमित्यनेन द्वितीयादीनामिष्टाधःस्थितानां पदानां क्षेपः क्रियते\Dn{} ननु नात्र द्वितीयादीनामेव क्षेपोऽभिहितः सपूर्वमित्यविशेषेणाभिधानात् प्रथमपदस्यापि क्षेप्यत्वोक्तेः\Dn{} नैष दोषः\Dn{} अर्धीकरणे मध्यमपदस्योद्धृतत्वात् तस्यापि क्षेप्यत्वं ज्ञातम्\Dn{} तेन तस्यैवात्र प्रथमपदव्याजेन क्षेप्यत्वमुक्तं न प्रथमपदस्य\Dn{} एवं कृते द्वितीयादीनाम् इष्टमध्यमावधिकानां पदानां सङ्ख्या स्यात्\Dn{}}
\HeadD{Finding and using the middle term}
\Row{\PrEn{G138}{134}Then use that count to find the value of the middle of the chosen terms with “multiply by the common difference, and add the first term.” “Multiply by the common difference” gives the increments in that term. With “and add the first term” you get the part called the first term. Think of each term as having one part equal to the first term and another made up of increments.}{तया पुनरिष्टमध्यमपदधनं सम्पाद्यते उत्तरगुणं समुखमित्यनेन\Dn{} \PrSa{G138}{134}तत्रोत्तरगुणमित्यनेन तद्गताश्चयाः सम्पाद्यन्ते\Dn{} समुखमित्यनेन मुखमिति विभागः\Dn{} सर्वेष्वपि पदेषु प्रथमपदतुल्यो भागो मुखम् अन्यश्चयात्मक इति द्रष्टव्यम्\Dn{}}
\Row{Here is the proof. In the second term of the series there is one increment to start with. The second term counting from that one has two. The third, counting the same way, has three. And so it goes for the fourth and the ones after it. For beginning with the second term, each has one more increment than the one before. So whatever number the term you want is when you count from the second, that is how many increments are in it. Multiply the common difference by the count from the second term through the term you want, and you get the part of that term’s value made up of increments. Add the first term to it and you have the value of the term. Here it is the middle of the chosen terms that we want, so he tells you to multiply the count from the second term through that term by the common difference.}{इयमत्रोपपत्तिः~— द्वितीये पदे तावदेकश्चयो भवति\Dn{} द्वितीयाद् द्वितीये द्वौ\Dn{} तृतीये त्रयः\Dn{} एवं चतुर्थादिष्वपि द्रष्टव्यम्\Dn{} द्वितीयपदात् प्रभृत्येकैकाधिकत्वाच्चयानाम्\Dn{} अतो द्वितीयात् पदाद् यावतिथमभीष्टं पदं तावन्त एव तस्मिंश्चया भवन्ति\Dn{} अतो द्वितीयादितत्तदभीष्टपदपर्यन्तानां पदानां सङ्ख्यया चये गुणिते तत्तत्पदगतं चयात्मकं धनं भवति\Dn{} पुनस्तद् मुखेन च संयुक्तं तत्पदधनं स्यात्\Dn{} अत्र पुनरिष्टमध्यमपदस्याभीष्टत्वाद् द्वितीयादीनां तत्पर्यन्तानां पदानां सङ्ख्यायाश्चयेन गुणनमुक्तम्\Dn{}}
\Row{Once you have found the value of the middle of the chosen terms this way, he says, multiply it by the number of terms you want to get the sum you want. Here is the proof. The sum we work out here as the sum you want is the sum you would have if all the chosen terms had the value of the middle term, since you can use the sum you want to make them all that size. For the term immediately above the middle is one increment greater than the middle term. The term immediately below it is one increment smaller. So take the extra increment off the upper term and join it to the end of the lower term. Then both terms equal the middle term. For the upper term has had its excess taken away, and the lower term has had its shortfall added.}{एवमानीतम् इष्टमध्यमपदधनमिष्टेन गुणितमिष्टधनं स्यादित्युक्तम्\Dn{} तत्रैषा वासना~— इष्टानां सर्वेषामपि पदानां मध्यमपदतुल्यधनत्वे यद् धनं तदिहेष्टधनमित्यानीयते, इष्टधनेन तेषां मध्यमपदतुल्यधनत्वस्य सम्पादयितुं शक्यत्वात्\Dn{} तथाहि~— मध्यमपदाद् ऊर्ध्वगतमनन्तरं यत् तत् पदं मध्यमपदादेकेन चयेनाधिकं भवति\Dn{} अधोगतमनन्तरं पदमेकेन चयेन न्यूनम्\Dn{} अत ऊर्ध्वगतस्य पदस्याधिकं चयमुद्धृत्याधोगतस्य पदस्यान्तेन योजयेत्\Dn{} तथा सति ते द्वे अपि मध्यमतुल्ये भवतः\Dn{} ऊर्ध्वगतस्याधिकेन हीनत्वादधोगतस्य न्यूनेन सहितत्वाच्च\Dn{}}
\Row{The term two places above the middle is greater than the middle by two increments, and the term two places below it is smaller by two increments. So join those two extra increments to the shorter term as well. Then those two terms too are equal to the middle term. Go on in just the same way, transferring the extra increments from the terms farther and farther above to the terms farther and farther below. Then every one of the chosen terms equals the middle term. Multiplying the value of the middle term by the number of chosen terms gives the sum of the terms made equal in this way. And that is equal to the sum you want, since it was from the sum you want that these terms were made. So he is quite right to say, “Multiplied by the number you want, it is the sum you want.”}{मध्यमपदात् पुनरेकान्तरितमूर्ध्वगतं पदं मध्यमपदाच्चयद्वयेनाधिकम्, अधोगतमेकान्तरितं पदं चयद्वयेन न्यूनम्\Dn{} अतस्तदप्यधिकं चयद्वयं न्यूनेन योजयेत्\Dn{} तथा सति ते अपि मध्यमपदतुल्ये भवतः\Dn{} पुनरप्येवमेवोपर्युपरि स्थितानधिकांश्चयानधोऽधःस्थितेषु पदेषु क्षिपेत्\Dn{} तथा सति सर्वाण्यपीष्टपदानि मध्यमपदतुल्यानि भवन्ति\Dn{} तत्रेष्टेन मध्यमपदधने गुणित एवं सम्पादितानां पदानां धनं भवति\Dn{} तच्चेष्टधनेन तुल्यमिष्टधनेन सम्पादितत्वादेतेषां पदानाम्\Dn{} तस्मात् साधूक्तमिष्टगुणितमिष्टधनमिति\Dn{}}
\Row{\PrEn{G139}{135}\Mk{mG19.60}{252}{252}{0}{0}But this may work when the number chosen is odd. When it is even there is no middle term, so how can you find its value first and then get the sum you want? Here is the answer. When the number chosen is even there is no actual middle term, but you can imagine one in the middle, find its value, and use that to get the sum you want. Suppose the figure is for a series with first term 2, common difference 4, and five terms, and you want the four terms beginning with the second. Take the region from the middle of the third term to the middle of the fourth as one term. Then it exceeds the third term by half the common difference, since it extends as far as the middle of the fourth term. So count the second and third terms and half a term, and multiply that count by the common difference to get its value. You can see it the same way whenever the number chosen is even.}{ननु विषमेष्विष्टेषु भवत्वेवं, समेषु पुनर्मध्यमस्य पदस्याभावात् कथं तद्धनपूर्वकमिष्टधनं सम्पद्येत\Dn{} उच्यते\Dn{} यद्यपि समेष्विष्टेषु पारमार्थिकस्य मध्यमपदस्याभावस्तथापि तन्मध्य एकं परिकल्प्य तद्धनमानीयेष्टधनं सम्पादयितुं शक्यम्\Dn{} तत्र यदा द्विमुखे चतुरुत्तरे पञ्चगच्छे क्षेत्रे द्वितीयादीनि चत्वारि पदानीष्टानि स्युस्तदा तृतीयपदमध्यादारभ्य चतुर्थमध्यावधिकं प्रदेशमेकं पदं परिकल्पयेत्\Dn{} \PrSa{G139}{135}ततस्तृतीयपदाच्चयार्धेनाधिकं भवति, चतुर्थपदमध्यावधिकत्वात्\Dn{} अतः सार्धयोर्द्वितीयतृतीययोः पदयोश्चयेन गुणितयोस्तद्धनं स्यात्\Dn{} एवं सर्वेषु समेष्विष्टेषु द्रष्टव्यम्\Dn{}}
\HeadD{Pairing terms from the ends}
\Row{Here is the proof of the second method. If you multiply the sum of the first and last terms by half the number of terms, you have half as many terms, each with the value of the first and last added together. And those terms can be made out of the sum you want. Here is how. Lift out the first of the chosen terms and join it to the end of the last. You now have a term whose value is the sum of the first and last terms. Then join the second term to the next-to-last. This one too now has the value of the first and last terms added together.}{द्वितीयस्य प्रकारस्येयं वासना~— आद्यान्त्यधनयोगे पदार्धेन गुणिते आद्यान्त्यधनयोगतुल्यधनानि पदार्धतुल्यसङ्ख्यानि पदानि भवन्ति\Dn{} तानि चेष्टधनेन सम्पादयितुं शक्यानि\Dn{} तद्यथा~— इष्टाद्यं पदमुद्धृत्यान्त्यपदान्तेन संयोजयेत्\Dn{} तथा सति तदाद्यान्त्यधनयोगतुल्यधनं पदं भवति\Dn{} पुनर्द्वितीयं पदमुपान्त्येन पदेन संयोजयेत्\Dn{} ततस्तदप्याद्यान्त्यधनयोगतुल्यधनं पदं भवति\Dn{}}
\Row{How? The second term, you see, has two parts. One is equal to the first term, and the other is the common difference. Add the common-difference part to the next-to-last term and it equals the last, since the next-to-last is one common difference short of the last. Add the part equal to the first term as well, and you get the sum of the first and last terms. Then join the third and the following terms in turn to the terms farther and farther below the next-to-last. This is how you join the terms in the lower half of those chosen to the terms in the upper half. By the principle we just showed, they will each have the value of the first and last terms added together.}{कथम्\Dn{} द्वितीयस्य पदस्य हि द्वावंशौ\Dn{} प्रथमपदतुल्य एकोंऽशोऽन्यश्चयात्मकः\Dn{} तत्र चयात्मकेनांशेन युतमुपान्त्यं पदमन्त्यपदतुल्यं भवति, अन्त्यादुपान्त्यस्यैकेन चयेन हीनत्वात्\Dn{} तत् पुनः प्रथमपदतुल्येनांशेन च युक्तमाद्यान्त्यधनयोगतुल्यधनं भवति\Dn{} पुनस्तृतीयादीनि पदान्युपान्त्यादधोऽधोगतैः पदैः क्रमेण संयोजयेत्\Dn{} एवमिष्टाधोऽर्धगतानि पदान्यूर्ध्वार्धगतैः पदैः संयोजयेत्\Dn{} तथा सति तानि पूर्वोक्तन्यायेनाद्यान्त्यधनयोगतुल्यधनानि स्युः\Dn{}}
\Row{So from the sum you want you can make half as many terms as you chose, each worth as much as the first and last together. So the sum of those terms is just the sum you want. And if you need the sum of all the terms, take all the terms as the ones you want and work out their sum in exactly the same way.}{तदेवमिष्टधनेनाद्यान्त्यधनयोगतुल्यधनानीष्टार्धतुल्यसङ्ख्यानि पदानि सम्पादयितुं शक्यानि\Dn{} तस्मात् तद्धनमिष्टधनमेव स्यात्\Dn{} यदि पुनः सर्वधनं सम्पादनीयं भवेत् तदा सर्वाण्यपि पदानीष्टानि परिकल्प्य तैरेवमेव सर्वधनं सम्पादयेत्\DDn\,१९\DDn{}}
\ifSan\else\par\needspace{276pt}\fi
\HeadC{pG20}{20. The number of terms}{Verse 20}{The number of terms}{आर्या २०}{गच्छानयनम्}
\Row{Now he tells us how to use the sum of all terms, however it was found, to work out the unknown number of terms:}{अथ सर्वधने यथाकथञ्चिज्ज्ञाते तेनाज्ञातस्य गच्छस्यानयनमाह~—}
\VerseA{\Lat{gaccho 'ṣṭottaraguṇitād dviguṇādyuttaraviśeṣavargayutāt\\\relax mūlaṃ dviguṇādyūnaṃ svottarabhajitaṃ sarūpārdham}Multiply the sum by 8 and by the common difference, and add the square of the difference between twice the first term and the common difference. Take the root, subtract twice the first term, divide by the common difference, add 1, and halve it: that is the number of terms.}{गच्छोऽष्टोत्तरगुणिताद्द्विगुणाद्युत्तरविशेषवर्गयुतात्\Dn{}\\ मूलं द्विगुणाद्यूनं स्वोत्तरभजितं सरूपार्धम्\DDn\,२०\DDn{}}
\Row{The sum of all terms was also under discussion in the preceding verse, so it is understood to be the quantity these instructions apply to. What he means is this: multiply the sum of all terms by 8 and by the common difference, and add the square of the difference between twice the first term and the common difference. Take the root of that, subtract twice the first term, divide by the series’ own common difference, add 1, and halve it. That gives the number of terms.}{इति\Dn{} पूर्वसूत्रे सर्वधनस्यापि प्रकृतत्वात् सर्वधनमत्र विशेष्यत्वेन विवक्षितम्\Dn{} अष्टाभिरुत्तरेण च गुणिताद् द्विगुणितस्यादेरुत्तरस्य च यो विशेषः तद्वर्गेण संयुक्तात् सर्वधनाद् यन्मूलं तद् द्विगुणादिना रहितं स्वीयेनोत्तरेण भक्तं रूपेण सहितमर्धीकृतं गच्छो भवतीत्यर्थः\Dn{}}
\Row{\PrEn{G140}{136}Here is the proof. The sum of all terms is just the series figure. So multiplying it by 8 gives eight series figures. Make four rectangles out of them. Here is how: set one of the figures in front of you, join the last term of another figure to its first term, the next-to-last term to its second term, and so on. This makes a rectangle. Make three more rectangles in the same way from the other six figures. Those are the four figures you get when the sum of all terms is multiplied by 8. Their length is the sum of the last and first terms, because the first term of each series figure is joined to the last term of the other. Their width is the number of terms.}{इयमत्र वासना~— सर्वधनं नाम श्रेढीक्षेत्रमेव\Dn{} अतस्तस्मिन्नष्टाभिर्गुणितेऽष्टौ श्रेढीक्षेत्राणि स्युः\Dn{} तैः पुनश्चत्वारि दीर्घचतुरश्राणि क्षेत्राणि सम्पादयेत्\Dn{} तत्सम्पादनप्रकारश्चैवं~— प्रथमन्तेष्वेकं पुरतो विन्यस्य तस्य मुखेनान्यस्यान्त्यं पदं, द्वितीयादिभिः पदैरुपान्त्यादीनि पदानि च संश्लेषयेत्\Dn{} \PrSa{G140}{136}एवं कृते तद् दीर्घचतुरश्रं क्षेत्रं भवति\Dn{} एवमेवान्यैः षड्भिरपि क्षेत्रैस्त्रीणि क्षेत्राणि सम्पादयेत्\Dn{} तान्येतानि चत्वार्यपि क्षेत्राणि सर्वधने अष्टाभिर्गुणिते भवन्ति\Dn{} तेषामायामोऽन्त्यपदमुखयोगतुल्यः, परस्परमन्त्यपदाभ्यां मुखयोः संश्लिष्टत्वात्\Dn{} विस्तारो गच्छतुल्यः\Dn{}}
\Row{When the sum of all terms, already multiplied by 8, is multiplied by the common difference as well, it is these same figures that are multiplied by the common difference. Since all four are multiplied by the common difference, the number of figures of this shape is now 4 times the common difference. Use them to make a new set of four figures. Take one first and join another to it along their long sides. Then join the long side of another figure to the long side of the result. Make one figure this way from as many rectangles as there are units in the common difference, and make the other three in the same way.}{अष्टगुणिते सर्वधने पुनरुत्तरेण गुणिते तान्येवोत्तरेण गुणितानि\Dn{} तदा तेषां चतुर्णामप्युत्तरेण गुणितत्वात् तथाविधानि चतुर्गुणितोत्तरसङ्ख्यानि क्षेत्राणि भवन्ति\Dn{} तैः पुनः क्षेत्रचतुष्टयं सम्पादयेत्\Dn{} प्रथममेकमादाय तस्यायतेन प्रदेशेनान्यस्यायतं प्रदेशं संश्लेषयेत्\Dn{} पुनस्तस्यायतेन प्रदेशेनान्यस्यायतं प्रदेशम्\Dn{} एवमेवोत्तरसंख्यैः क्षेत्रैरेकं क्षेत्रं संपाद्यान्यानि त्रीण्यपि क्षेत्राण्येवमेव सम्पादयेत्\Dn{}}
\Row{Two sides of each figure equal the product of the number of terms and the common difference, because each figure was made from as many rectangles as there are units in the common difference, each as wide as the number of terms. The other two sides equal the sum of the last and first terms, since that was the length of the rectangles they were made from. So if the product of the number of terms and the common difference exceeds the sum of the last and first terms, that product is their length. The sum of the last and first terms is their width. If, on the other hand, the product is less than the sum of the last and first terms, that sum is the length. The product of the number of terms and the common difference is the width. If the sum of the last and first terms and the product of the number of terms and the common difference are equal, you can see that the figures are squares. In the rectangles, call the length the upright and the width the base.}{तेषां च द्वे द्वे पार्श्वे गच्छोत्तरघाततुल्ये, गच्छतुल्यविस्तारैरुत्तरतुल्यसंख्यैः क्षेत्रैः सम्पादितत्वात्\Dn{} अन्ये त्वन्त्यधनमुखयोगतुल्ये, तत्तुल्यायामैः क्षेत्रैः सम्पादितत्वात्\Dn{} अतोऽन्त्यधनमुखयोगादधिके गच्छोत्तरघाते गच्छोत्तरघाततुल्यस्तेषामायामः\Dn{} अन्त्यधनमुखयोगतुल्यो विस्तारः\Dn{} यदा पुनरन्त्यधनमुखयोगाद् न्यूनो गच्छोत्तरघातस्तदान्त्यधनमुखयोगतुल्य आयामः\Dn{} गच्छोत्तरघाततुल्यो विस्तारः\Dn{} यदा त्वन्त्यधनमुखयोगगच्छोत्तरघातौ तुल्यौ स्यातां तदा समचतुरश्राणि तानि क्षेत्राणीति द्रष्टव्यम्\Dn{} दीर्घचतुरश्रेष्वायामः कोटिः विस्तारो भुजेति च कल्पनीयम्\Dn{}}
\HeadD{Making and filling the square}
\Row{\PrEn{G141}{137}Now make a square out of these figures. Here is how: first lay one on the east, running north–south. Then lay the second on the south, running east–west, so that the eastern part of its upright, equal in length to the base, joins the southern base of the first rectangle. This leaves a part extending to the west, equal in length to the difference between the base and the upright. Lay the third on the west, running north–south, with a part of its upright equal to the base joined to the western base of the second rectangle. This leaves a part extending to the north, equal in length to the difference between the base and the upright. Lay the fourth on the north, running east–west. Join a part of its upright equal to the base to the northern base of the third rectangle, and join its eastern base to a part of the first rectangle’s upright equal to the base. These two rectangles also have portions left over, to the east and to the south respectively, each as long as the difference between the base and the upright. This makes a square.}{तैः पुनः समचतुरश्रं क्षेत्रं सम्पादयेत्\Dn{} तच्चैवं~— प्रथमं तेष्वेकं पूर्वस्यां दिशि दक्षिणोत्तरदिशा निदध्यात्\Dn{} पुनस्तस्य दक्षिणभुजया संश्लिष्टः कोटेर्भुजातुल्यः प्राग्भागो यथा स्यात् तथा द्वितीयं दक्षिणस्यां दिशि पूर्वापरदिशा निदध्यात्\Dn{} अतस्तस्य भुजाकोट्यन्तरतुल्यः पश्चाद्गतो भागः परिशिष्टो भवति\Dn{} तृतीयं पुनर्द्वितीयस्य पश्चिमभुजासंश्लिष्टभुजातुल्यकोटिभागं पश्चिमायां दिशि दक्षिणोत्तरदिशा निदध्यात्\Dn{} अतस्तस्य भुजाकोट्यन्तरतुल्यो भाग उत्तरतः परिशिष्टः स्यात्\Dn{} चतुर्थं च तृतीयस्योत्तरभुजया संश्लिष्टभुजातुल्यकोटिभागं प्रथमस्य भुजातुल्यकोटिभागेन संश्लिष्टपूर्वभुजकमुत्तरस्यां दिशि पूर्वापरदिशा निदध्यात्\Dn{} अतस्तयोरपि भुजाकोट्यन्तरतुल्यौ भागौ प्राग्दक्षिणतश्च परिशिष्टौ भवतः\Dn{} \PrSa{G141}{137}एवं कृते तत् समचतुरश्रं क्षेत्रं स्यात्\Dn{}}
\Row{\Mk{mG20.38}{253}{253}{0}{0}In the middle there is an unfilled figure whose base and upright are both equal to the difference between the base and the upright of a rectangle, since that is the length left over on every side. So to fill it in you have to add the square of the difference between the base and the upright. That is what you add when you add the square of the difference between twice the first term and the common difference. For the difference between the base and the upright is equal to the difference between twice the first term and the common difference. Here is why. We have already shown that the four figures used to make this one have equal sides when the product of the number of terms and the common difference equals the sum of the last and first terms. When the product is smaller, their upright equals the sum of the last and first terms and their base equals the product of the number of terms and the common difference. So either way, the difference between the base and the upright is just the difference between that product and the sum of the last and first terms.}{तस्य च मध्ये भुजाकोट्यन्तरतुल्यभुजाकोटिकं क्षेत्रमपरिपूर्णं भवति, सर्वत्रापि भुजाकोट्यन्तरतुल्यस्य भागस्य परिशिष्टत्वात्\Dn{} अतस्तत्परिपूर्त्यर्थं भुजाकोट्यन्तरवर्गस्तस्मिन् क्षेप्यो जातः\Dn{} स च द्विगुणाद्युत्तरविशेषवर्गे क्षिप्ते क्षिप्तो भवति\Dn{} भुजाकोट्यन्तरस्य द्विगुणाद्युत्तरविशेषस्य च तुल्यत्वात्\Dn{} तथाहि~— यैश्चतुर्भिः क्षेत्रैरेतत्क्षेत्रं सम्पादितं तानि गच्छोत्तरघातेऽन्त्यधनमुखयोगतुल्ये तुल्यभुजकानि, न्यूनेऽन्त्यधनमुखयोगतुल्यकोटिकानि गच्छोत्तरघाततुल्यभुजकानीति प्रागेव प्रदर्शितम्\Dn{} तेनोभयथापि गच्छोत्तरघातान्त्यधनमुखयोगान्तरमेव भुजाकोट्यन्तरम्\Dn{}}
\Row{Now the sum of the last and first terms is just the product of the number of terms reduced by 1 and the common difference, with twice the first term added. How? In the proof of the preceding rule we already showed that you get the last term by taking 1 from the number of terms, multiplying by the common difference, and adding the first term. Here we want the sum of the last and first terms, so we have to add twice the first term to the product of the common difference and the number of terms reduced by 1. So the difference between the base and the upright is the difference between two quantities: the product of the number of terms and the common difference, and the product of the number of terms reduced by 1 and the common difference, with twice the first term added to the latter. And those two quantities differ by just the difference between twice the first term and the common difference.}{तत्र द्विगुणमुखसहितो व्येकस्य गच्छस्योत्तरस्य च घात एवान्त्यधनमुखयोगः\Dn{} कथम्\Dn{} व्येकगच्छोत्तरघाते मुखसंयुतेऽन्त्यधनं स्यादिति पूर्वसूत्रवासनायामेव प्रदर्शितम्\Dn{} अत्र पुनरन्त्यधनमुखयोगस्य सम्पाद्यत्वाद् द्विगुणितं मुखं व्येकगच्छोत्तरघाते क्षेप्यं जातम्\Dn{} अतो गच्छोत्तरघातस्य द्विगुणमुखसंयुतव्येकगच्छोत्तरघातस्य चान्तरमेवास्य भुजाकोट्यन्तरम्\Dn{} तयोरन्तरं च द्विगुणितस्य मुखस्योत्तरस्य चान्तरमेव\Dn{}}
\Row{Suppose the product for the number of terms reduced by 1, with twice the first term added, falls short of the product for the full number of terms. It has the common difference less, since it lacks 1 multiplied by the common difference. But it has twice the first term more, since that is not in the other quantity. So it already contains as much of the common difference as equals twice the first term. It falls short not by the whole common difference, but only by the amount by which the common difference exceeds twice the first term. So here the difference between the base and the upright is just the difference between twice the first term and the common difference. If, on the other hand, the common difference times the number of terms reduced by 1, with twice the first term added, exceeds the common difference times the full number of terms, it still has the common difference less and twice the first term more. It does not exceed the other quantity by all of twice the first term. It lacks one common difference, so the excess is only what twice the first term has over that. So here too the difference between the base and the upright is just the difference between twice the first term and the common difference.}{यदा गच्छोत्तरघाताद् द्विगुणमुखसहितो व्येकगच्छोत्तरघातो न्यूनः, तदा सोऽन्यस्मादुत्तरेण न्यूनः, उत्तरगुणितेनैकेन रहितत्वात्\Dn{} द्विगुणितेन मुखेनाधिकः, तस्यान्यस्मिन्नविद्यमानत्वात्\Dn{} अतो द्विगुणितेन मुखेन तुल्यो योंऽश उत्तरस्य सोऽस्मिन्नप्यस्त्येवेति न सर्वेणोत्तरेणासौ न्यूनः, किन्तु द्विगुणितान्मुखादधिको योंऽश उत्तरस्य तेनैव\Dn{} अतो द्विगुणाद्युत्तरविशेष एवात्र भुजाकोट्यन्तरम्\Dn{} यदा पुनर्गच्छोत्तरघातादधिको द्विगुणमुखसहितो व्येकगच्छोत्तरघातः तदापि सोऽन्यस्मादुत्तरेण न्यूनः, द्विगुणमुखेनाधिकः\Dn{} तत्र न सर्वेणासौ द्विगुणमुखेनाधिकः, किन्तु एकस्योत्तरस्यास्मिन्नविद्यमानत्वात् ततोऽधिकेनांशेनैव\Dn{} अतस्तत्रापि द्विगुणाद्युत्तरविशेष एव भुजाकोट्यन्तरम्\Dn{}}
\Row{\PrEn{G142}{138}If the base and the upright are equal, then twice the first term and the common difference must also be equal. Otherwise the base and the upright could not be equal. Take one common difference from the product of the full number of terms and the common difference, and twice the first term from the other quantity: the two remainders must be equal, since both are now the product of the common difference and the number of terms reduced by 1. So when those amounts are added back, the resulting quantities cannot be unequal unless the amounts added are unequal. This also shows that when the common difference exceeds twice the first term, the product of the number of terms and the common difference is greater, and when twice the first term exceeds the common difference, the other quantity is greater. So in every case the difference between the base and the upright is equal to the difference between twice the first term and the common difference.}{यदा पुनर्भुजाकोट्योस्तुल्यत्वं, तदा द्विगुणाद्युत्तरयोरपि तुल्यत्वमेव स्यात्\Dn{} भुजाकोट्योस्तुल्यत्वस्यान्यथानुपपत्तेः\Dn{} एकेनोत्तरेण रहितस्य गच्छोत्तरघातस्य द्विगुणादिना रहितस्यान्यस्य च तुल्यत्वमेव स्यात्, तदा द्वयोरपि व्येकगच्छोत्तरघातत्वात्\Dn{} अतस्ताभ्यां सहितयोर्वैषम्यं तयोर्वैषम्येण विना न स्यात्\Dn{} \PrSa{G142}{138}अत एव द्विगुणितमुखादुत्तरेऽधिके गच्छोत्तरघातस्याधिक्यम्, उत्तराद् द्विगुणमुखेऽधिकेऽन्यस्याधिक्यमित्यपि द्रष्टव्यम्\Dn{} तदेवं सर्वथापि द्विगुणाद्युत्तरविशेषतुल्यमेव भुजाकोट्यन्तरम्\Dn{}}
\HeadD{Reading off the number of terms}
\Row{\Mk{mG20.63}{0}{0}{73}{73}Add the square of that difference and the figure is filled in. Its base and upright are each equal to the sum of two quantities: the common difference times the number of terms, and the common difference times the number of terms reduced by 1, with twice the first term added to the latter. For those were the lengths of the bases and uprights of the figures it was made from. So its square root equals the sum of the product of the number of terms and the common difference and the product of the number of terms reduced by 1 and the common difference, with twice the first term added to the latter. Subtract twice the first term, and you have the sum of the two products: the common difference times the number of terms and the common difference times the number of terms reduced by 1. Divide by the common difference and you get the sum of the number of terms and that number reduced by 1. Add 1 to this and you get twice the number of terms. So halve it to get the number of terms.}{अतस्तद्वर्गे प्रक्षिप्ते तत्क्षेत्रं परिपूर्णं स्यात्\Dn{} तस्य च भुजाकोटी गच्छोत्तरघातस्य द्विगुणमुखसहितस्य व्येकगच्छोत्तरघातस्य च योगेन तुल्ये, तत्तुल्यभुजाकोटिकैः क्षेत्रैः सम्पादितत्वात्\Dn{} तस्माद् गच्छोत्तरघातस्य द्विगुणमुखसहितस्य व्येकगच्छोत्तरघातस्य च योगेन तुल्यं तन्मूलम्\Dn{} तत् पुनर्द्विगुणादिना रहितं गच्छोत्तरघातस्य व्येकगच्छोत्तरघातस्य च योगः स्यात्\Dn{} तस्मिन्नुत्तरेण भक्ते गच्छस्य व्येकगच्छस्य च योगो भवेत्\Dn{} स पुनरेकेन युक्तो द्विगुणितो गच्छः स्यात्\Dn{} अतस्तस्मिन्नर्धीकृते गच्छो भवति\DDn\,२०\DDn{}}
\ifSan\else\par\needspace{260pt}\fi
\HeadC{pG21}{21. The pile}{Verse 21}{The pile}{आर्या २१}{चितिघनः}
\Row{Now he shows how to find the pile:}{अथ चितिघनानयनोपायमाह~—}
\VerseA{\Lat{ekottarādyupaciter gacchādyekottaratrisaṃvargaḥ\\\relax ṣaḍbhaktaḥ sa citighanaḥ saikapadaghano vimūlo vā}For a pile that begins with 1 and grows by 1, multiply three numbers, the first the number of terms and each 1 more than the one before. A sixth of the product is the pile. Or subtract from the cube of the number of terms plus 1 its root, and take a sixth of that.}{एकोत्तराद्युपचितेर्गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{}\\ षड्भक्तः स चितिघनः सैकपदघनो विमूलो वा\DDn\,२१\DDn{}}
\Row{\Mk{mG21.3}{254}{254}{0}{0}The words go together like this: a sixth of the product of the three numbers starting with the number of terms and increasing by 1 is the pile for “a pile that begins with 1 and grows by 1.” The expression \emph{gacchādyekottaratrisaṃvarga}, “multiply three numbers, the first the number of terms and each 1 more than the one before,” means the product of three quantities beginning with the number of terms and each 1 greater than the preceding one. The first quantity is the number of terms itself, the second is the number of terms plus 1, and the third is the number of terms plus 2. Here “pile,” \emph{upaciti}, means the figure of a series made up of the terms piled together. The pile “that begins with 1 and grows by 1” is one whose common difference and first term are both 1. This shows that the calculation is valid only when both the common difference and the first term are 1, not otherwise.}{इति\Dn{} गच्छाद्येकोत्तरत्रिसंवर्गो यः स षड्भक्तः एकोत्तराद्युपचितेश्चितिघनो भवतीति योजना\Dn{} गच्छादीनामेकैकोत्तराणां त्रयाणां राशीना संवर्गो गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{} गच्छ एवैको राशिः, सैको गच्छो द्वितीयः, द्वियुतो गच्छस्तृतीयः\Dn{} उपचितिरित्युपचितधनसमूहात्मकं श्रेढीक्षेत्रमुच्यते\Dn{} एकसंख्यावुत्तरादी यस्या उपचितेः सा तथोक्ता\Dn{} अनेन यत्रोत्तरस्यादेश्चैकसंख्यत्वं तत्रैवैतद् गणितं युक्तं नान्यत्रेति द्योत्यते\Dn{}}
\Row{\Mk{mG21.10}{0}{0}{74}{74}To the sum of all terms, add the sum of the series figure with its last term left out. Then add to that the sum of the figure without its last and next-to-last terms. Keep working back from the last term, dropping one more term at a time and adding the sum of each remaining figure to the running total. The resulting quantity is what he calls “the pile” here.}{सर्वधनेऽन्त्यपदविहीनस्य क्षेत्रस्य धनं प्रक्षिपेत्\Dn{} तद्योगे पुनरन्त्योपान्त्याभ्यां विहीनस्य क्षेत्रस्य धनं प्रक्षिपेत्\Dn{} एवमन्त्यपदादारभ्यैकैकेन पदेन विहीनस्य क्षेत्रस्य धनानि पूर्वस्मिन् पूर्वस्मिन् योगे प्रक्षिपेत्\Dn{} एवं जातो यो राशिः सोऽत्र चितिघन इत्युच्यते\Dn{}}
\Row{Now he gives another way to find the pile: “Or subtract from the cube of the number of terms plus 1 its root.” What he means is: add 1 to the number of terms and cube it, subtract its own root, the number of terms plus 1, and divide by 6. This also gives the pile.}{पुनः प्रकारान्तरेण चितिघनानयनमाह~— सैकपदघनो विमूलो वेति\Dn{} सैकस्य पदस्य गच्छस्य घनः स्वमूलेन सैकपदेन विहीनः षड्भक्तो वा चितिघन इत्यर्थः\Dn{}}
\HeadD{Preparing the pieces of the pile}
\Row{\PrEn{G143}{139}Now for the proof. He has said that if you take the product of the three numbers beginning with the number of terms and each increasing by 1, and divide it by 6, you get the pile. This is right only if 6 times the pile equals the product of those three numbers, so let me show that they are equal. By the principle stated in “The product of three equal quantities,” the product of the three quantities beginning with the number of terms and increasing by 1 is just a figure whose height is the number of terms, whose width is the number of terms plus 1, and whose length is the number of terms plus 2. The only difference is that the height and the other dimensions are equal in a product of three equal factors and unequal in a product of three unequal factors. But this same figure can also be made from 6 times the pile.}{अथ वासना~— अत्र हि गच्छाद्येकोत्तरत्रिसंवर्गे षड्भक्ते चितिघनो भवतीत्युक्तम्\Dn{} तच्च षड्गुणितस्य चितिघनस्य गच्छाद्येकोत्तरत्रिसंवर्गस्य च तुल्यत्व एव युक्तमिति तयोस्तुल्यत्वं प्रदर्श्यते\Dn{} \PrSa{G143}{139}‘सदृशत्रयसंवर्ग’ इत्युक्तन्यायेन गच्छतुल्योत्सेधं सैकगच्छतुल्यविस्तारं द्वियुतगच्छतुल्यायामं क्षेत्रमेव हि गच्छाद्येकोत्तरत्रिसंवर्गः\Dn{} समत्रिघात उत्सेधादयस्तुल्याः, विषमत्रिघाते विषमा इत्येतावानेव विशेषः\Dn{} एतत् पुनः क्षेत्रं षड्गुणितेन चितिघनेनापि सम्पादयितुं शक्यम्\Dn{}}
\Row{For, you see, multiplying the sum of all terms by 6 gives six series figures. Use them to make three rectangles by the method in the preceding rule. So their upright is the sum of the last and first terms, and their base is the number of terms, as we showed under the preceding rule. Here we take each unit of area in the series figures to be 1 fingerbreadth in height, length, and width. So think of these figures as 1 fingerbreadth high.}{तथाहि~— सर्वधने षड्गुणिते षट् श्रेढीक्षेत्राणि भवन्ति\Dn{} तैः पुनः पूर्वसूत्रोक्तप्रकारेण त्रीणि दीर्घचतुरश्राणि क्षेत्राणि सम्पादयेत्\Dn{} अतस्तेषां कोटिरन्त्यधनमुखयोगतुल्या, भुजा गच्छतुल्या इति पूर्वसूत्रे प्रदर्शितम्\Dn{} अत्र श्रेढीक्षेत्रफलानामुत्सेधायामविस्तारा एकाङ्गुलपरिमिताः कल्पिताः\Dn{} तेनैतानि क्षेत्राण्येकाङ्गुलोत्सेधानि द्रष्टव्यानि\Dn{}}
\Row{Next, take the sum of all terms without the last term and multiply it by 6. This gives six series figures with the last term left out. Make three rectangles from these too, just as before. They are 1 fingerbreadth shorter and 1 fingerbreadth narrower than the preceding ones. For this time the length is the sum of the next-to-last term and the first term. And the next-to-last term is 1 less than the last. That is why the length is 1 fingerbreadth less. It is clear why the width is 1 fingerbreadth less. The height of every figure is still just 1 fingerbreadth, because all the units of area have that height.}{पुनरन्त्यधनहीने सर्वधने षड्गुणितेऽन्त्यपदहीनानि षट् श्रेढीक्षेत्राणि भवन्ति\Dn{} तैरपि पूर्ववदेव त्रीणि क्षेत्राणि कुर्यात्\Dn{} तेषामायामविस्तारौ पूर्वेभ्य एकाङ्गुलोनौ\Dn{} उपान्त्यधनमुखयोगतुल्यो ह्यत्रायामः\Dn{} उपान्त्यधनं चान्त्यधनादेकोनम्\Dn{} अत एकाङ्गुलोनत्वमायामाङ्गुलस्य\Dn{} विस्तारस्यैकाङ्गुलोनत्वं स्पष्टम्\Dn{} सर्वेषामप्येकाङ्गुलपरिमित एवोत्सेधः, सर्वेषां क्षेत्रफलानां तथात्वात्\Dn{}}
\Row{Next, take the sum of all terms without the last and next-to-last terms and multiply it by 6. This gives six series figures with those two terms left out. Make three rectangles from them as before. By the same reasoning, these are 1 fingerbreadth shorter and 1 fingerbreadth narrower than the set before them. Keep doing the same thing: take the successive parts of the series figure, each with one more term omitted and each still starting at the first term, and multiply each by 6. Make three figures from each of these, 1 fingerbreadth shorter and 1 fingerbreadth narrower than the figures in the preceding set. So there are as many sets of three as there are terms. These are the figures you get when the pile is multiplied by 6.}{पुनरन्त्योपान्त्यधनहीने सर्वधने षड्गुणितेऽन्त्योपान्त्यपदहीनानि षट् श्रेढीक्षेत्राणि स्युः\Dn{} तैरपि पूर्ववत् त्रीणि क्षेत्राणि कुर्यात्\Dn{} तानि चोक्तन्यायेन स्वपूर्वेभ्य एकाङ्गुलोनायामविस्ताराणि\Dn{} पुनरप्येवमेव पूर्वस्मात् पूर्वस्मादेकैकपदहीनैर्मुखावधिकैः षड्गुणितैः श्रेढीक्षेत्रावयवैः स्वस्वपूर्वेभ्य एकैकाङ्गुलोनायामविस्ताराणि त्रीणि त्रीणि क्षेत्राणि कुर्यात्\Dn{} अतएव तेषां त्रिकाणि गच्छतुल्यसङ्ख्यानि भवन्ति\Dn{} एवं चितिघने षड्गुणित एतानि क्षेत्राणि भवन्ति\Dn{}}
\HeadD{Assembling the outside of the solid}
\Row{Now use them to make the figure that represents the product of the three numbers beginning with the number of terms and increasing by 1. Here is how. Take the figures made from the sum of all terms. Lay one on the ground, running north–south, and set the second on the ground to its west, touching it along the side. The point here is to stand the second on edge like a wall, with its width running up and down and its length running north–south. Stand the third like a wall to the north of the first, running east–west, with its east side flush with the first figure’s east side. Fit it against the north side of the first figure and the whole north side of the western figure. This gives you the north and west sides of the figure representing the product of the three numbers beginning with the number of terms and increasing by 1.}{तैः पुनर्गच्छाद्येकोत्तरत्रिसंवर्गात्मकं क्षेत्रं सम्पादयेत्\Dn{} तद्यथा~— प्रथमं सर्वधनेन कृतानि क्षेत्राण्यादाय तेष्वेकं भूमौ दक्षिणोत्तरायतं विन्यस्य द्वितीयं तस्य पश्चिमतस्तत्पार्श्वेन संस्पृष्टं कृत्वा भूमौ विन्यसेत्\Dn{} तत्रायं विशेषः~— यथा तस्य विस्तार ऊर्ध्वाधोदिशा स्थितो भवेद्, आयामश्च दक्षिणोत्तरदिशा, तथा भित्तिरूपेण विन्यस्याधः कर्तव्यः\Dn{} तृतीयं पुनः प्रथमस्योत्तरतः तत्पूर्वपार्श्वेन समपूर्वपार्श्वमुत्तरपार्श्वेन संश्लिष्टं पूर्वापरायतं पश्चिमस्योत्तरपार्श्वेन सकलेन संश्लिष्टं कृत्वा भित्त्याकारेण निदध्यात्\Dn{} तथा सति गच्छाद्येकोत्तरत्रिसंवर्गात्मकस्य क्षेत्रस्योत्तरपश्चिमगते पार्श्वे भवेताम्\Dn{}}
\Row{\PrEn{G144}{140}The north side is as long as the number of terms plus 1, since that is the length of the figure set along it. How? We showed earlier that the figures made from the sum of all terms have the sum of the last and first terms for their length. In a pile that begins with 1 and grows by 1, the sum of the last and first terms is exactly the number of terms plus 1. Since the first term and the common difference are both 1, the last term equals the number of terms, and adding the first term, 1, makes it the number of terms plus 1.}{तत्रोत्तरपार्श्वं सैकगच्छतुल्यायामम्, उत्तरपार्श्वतया विन्यस्तस्य क्षेत्रस्य तथात्वात्\Dn{} \PrSa{G144}{140}कथम्\Dn{} सर्वधनेन कृतानां क्षेत्राणामायामोऽन्त्यधनमुखयोगतुल्य इति प्राक् प्रदर्शितम्\Dn{} अन्त्यधनमुखयोगश्चैकोत्तराद्युपचितौ सैकगच्छतुल्य एव स्यात्, तत्रादेरुत्तरस्य चैकसङ्ख्यत्वेनान्त्यधनस्य गच्छेन तुल्यत्वाद्, एकेन मुखेन युक्तस्य तस्य सैकगच्छतुल्यत्वाच्च\Dn{}}
\Row{The west side is as long as the number of terms plus 2. For that side consists of the length of the western figure plus the width at the west side of the northern figure. We said that the length of the western figure is the number of terms plus 1. The other measure is 1 fingerbreadth: it is the original height of the northern figure. And we said that this height is 1 fingerbreadth. So the length of that side is the number of terms plus 2. Both sides are as high as the number of terms, since that is the width of each of the two figures. So these three figures fill 1 fingerbreadth of the height, width, and length of the solid with twelve edges, since each of them, as we showed earlier, was originally 1 fingerbreadth high.}{पश्चिमपार्श्वं द्वियुतगच्छतुल्यायामम्\Dn{} पश्चिमक्षेत्रायामस्योत्तरक्षेत्रपश्चिमपार्श्वविस्तारस्य च योग एव हि तत्पार्श्वम्\Dn{} तत्र पश्चिमक्षेत्रायामः सैकगच्छतुल्य इत्युक्तम्\Dn{} अन्यस्त्वेकाङ्गुलपरिमितः, उत्तरक्षेत्रस्य प्राक्तन उत्सेधो हि सः\Dn{} स चैकाङ्गुलपरिमित इत्युक्तम्\Dn{} अतो द्वियुतगच्छतुल्यस्तत्पार्श्वायामः\Dn{} द्वयोरपि पार्श्वयोरुत्सेधो गच्छतुल्यः, क्षेत्रयोर्विस्तारस्य तथात्वात्\Dn{} एवमेतैस्त्रिभिः क्षेत्रैर्द्वादशाश्रस्य क्षेत्रस्योत्सेधविस्तारायामेष्वेकैकाङ्गुलपरिमितः प्रदेशः परिपूर्णो जातः, तेषामेकाङ्गुलोत्सेधस्य प्राक् प्रदर्शितत्वात्\Dn{}}
\HeadD{Fitting in the smaller pieces}
\Row{Here is how to go on. Take the figures made from the sum of all terms without the last term. Stand one of them like a wall on top of the figure laid down first, running east–west, against the south side of the figure on the north and the east side of the figure on the west. Its top is then level with the tops of the northern and western figures. Its width is 1 fingerbreadth less, which might have made it lower, but that difference is made up by setting it on the first figure, which is 1 fingerbreadth high. Its east side is also flush with the east sides of the first and the northern figures. For it is 1 fingerbreadth shorter than the figure set on the north. Its west side lies exactly 1 fingerbreadth east of that figure’s west side, since the earlier piece reaches to the west side of the western figure, while this one starts at its east side. So their east sides are flush. And that is why the east sides of the figure laid down first and of this one are flush too.}{तत्प्रकारश्चैवम्~— अन्त्यधनहीनेन सर्वधनेन कृतानि क्षेत्राण्यादाय तेष्वेकमुत्तरतो विन्यस्तस्य दक्षिणपार्श्वेन, पश्चिमतो विन्यस्तस्य पूर्वपार्श्वेन च संश्लिष्टं पूर्वापरायतं प्रथमतो विन्यस्तस्योपरि भित्त्याकारेण विन्यस्येत्\Dn{} तदा तदुत्सेध उत्तरपश्चिमयोरुत्सेधेन समो भवति\Dn{} तद्विस्तारस्यैकाङ्गुलोनत्वेन संभाव्यमानस्योत्सेधवैषम्यस्यैकाङ्गुलोत्सेधस्य प्रथमतो विन्यस्तस्योपरि विन्यस्तत्वेन परिहृतत्वात्\Dn{} प्राग्भागोऽपि प्रथमोत्तरयोः प्राग्भागाभ्यां समः\Dn{} उत्तरतो विन्यस्तादेकाङ्गुलोनो ह्यस्यायामः\Dn{} तत्पश्चिमपार्श्वात् पूर्वत एकाङ्गुलपरिमिते प्रदेश एवास्य पश्चिमपार्श्वं भवति, तस्य च पश्चिमपार्श्वावधिकत्वादस्य च तत्पूर्वपार्श्वावधिकत्वात्\Dn{} अतस्तयोः पूर्वपार्श्वे समे एव भवतः\Dn{} अतएव प्रथमं विन्यस्तस्यास्य च पूर्वपार्श्वे अपि समे\Dn{}}
\Row{\PrEn{G145}{141}Stand the second piece like a wall on top of the figure laid down first, running north–south, against the east side of the western figure and the south side of the second northern figure. It then comes up to the same height as the others too. Its south side is flush with the south sides of the first figure and the western figure. For it is 1 fingerbreadth shorter than the western figure. And its north side lies 1 fingerbreadth south of the western figure’s north side. The first western figure reaches as far as the north side of the second northern figure, while this one reaches only to its south side. So their south sides must be flush.}{द्वितीयं पुनः पश्चिमस्य पूर्वपार्श्वेन द्वितीयोत्तरस्य दक्षिणपार्श्वेन च संश्लिष्टं दक्षिणोत्तरायतं प्रथमस्योपरि भित्त्याकारेणैव विन्यस्येत्\Dn{} ततस्तस्याप्युत्सेधोऽन्यैः समो भवति\Dn{} दक्षिणपार्श्वं च प्रथमपश्चिमयोर्दक्षिणपार्श्वाभ्यां समं भवति\Dn{} पश्चिमादेकाङ्गुलोनो ह्यस्यायामः\Dn{} पश्चिमस्योत्तरपार्श्वाद् दक्षिणत एकाङ्गुलपरिमिते प्रदेशे चास्योत्तरं पार्श्वम्\Dn{} तत्र द्वितीयोत्तरपार्श्वावधिकत्वाद् अस्य च तद्दक्षिणपार्श्वावधिकत्वात्\Dn{} \PrSa{G145}{141}अतस्तयोर्दक्षिणपार्श्वयोः साम्यमेव स्यात्\Dn{}}
\Row{The solid is now filled to a depth of 2 fingerbreadths in both its length and its width. So the space still unfilled is as long as the number of terms and as wide as the number of terms less 1. Now lay the third piece on top of the figure laid down first, running north–south and aligned with it. Fit its west and north sides against the two pieces just set on the west and north, respectively. Its east and south sides are then flush with those of the figure laid down first, since the space still unfilled has the same length and width as this piece. So fitting in the second set of three fills another 1 fingerbreadth of the solid’s height, length, and width. You can see that the remaining sets of three, fitted in the same way in order, each fill in another 1 fingerbreadth.}{एवं कृते क्षेत्रस्यायामे विस्तारे च द्व्यङ्गुलपरिमितः प्रदेशः परिपूर्णः स्यात्\Dn{} अतोऽपरिपूर्णस्य प्रदेशस्यायामो गच्छतुल्यः, विस्तारो व्येकगच्छतुल्यः\Dn{} तत्र पुनस्तृतीयं प्रथमद्वितीयाभ्यां पश्चिमोत्तराभ्यां क्रमेण संश्लिष्टपश्चिमोत्तरपार्श्वं दक्षिणोत्तरायतं प्रथमस्योपरि तदनुसारेण विन्यस्येत्\Dn{} तदा तस्य पूर्वदक्षिणे पार्श्वे प्रथमस्य पूर्वदक्षिणपार्श्वाभ्यां समे भवतः, अपरिपूर्णस्य प्रदेशस्य च तुल्यायामविस्तारत्वात्\Dn{} एवं द्वितीये त्रिके विन्यस्तेऽपि क्षेत्रस्योत्सेधायामविस्ताराणामेकैकाङ्गुलपरिपूर्तिर्जाता\Dn{} एवमन्येष्वपि त्रिकेषु क्रमेणैवमेव विन्यस्तेष्वेकैकाङ्गुलपरिपूर्तिर्द्रष्टव्या\Dn{}}
\Row{Once you have placed as many sets of three as the number of terms less 1, that same number of fingerbreadths of the height, length, and width is filled. The space still unfilled is then 3 fingerbreadths long, since the length of the solid is the number of terms plus 2. It is 2 fingerbreadths wide, since the width of the solid is the number of terms plus 1. It is 1 fingerbreadth high, since the height of the solid is the number of terms. Now set the northern and western pieces in place. The space still unfilled is 2 fingerbreadths long. Its width and height are each 1 fingerbreadth. The pieces in the last set of three are themselves each 2 fingerbreadths long, 1 wide and 1 high. So when the third piece is set there, the solid is filled. Thus the product of the three numbers beginning with the number of terms and increasing by 1 is equal to 6 times the pile. So it is proved that dividing this product by 6 gives the pile.}{तत्र व्येकगच्छसंख्येषु त्रिकेषु विन्यस्तेषु क्षेत्रस्योत्सेधायामविस्तारेषु व्येकगच्छतुल्यो भागः परिपूर्णो भवति\Dn{} तदानीमपरिपूर्णः प्रदेशस्त्र्यङ्गुलायामः, द्वियुतगच्छतुल्यायामत्वात् क्षेत्रस्य\Dn{} तस्य विस्तारो द्व्यङ्गुलपरिमितः, क्षेत्रस्य सैकगच्छतुल्यविस्तारत्वात्\Dn{} उत्सेध एकाङ्गुलपरिमितः, गच्छतुल्योत्सेधत्वात् क्षेत्रस्य\Dn{} पुनरुत्तरपश्चिमयोर्विन्यस्तयोरपरिपूर्णस्य प्रदेशस्यायामो द्व्यङ्गुलपरिमितः\Dn{} विस्तारोत्सेधावेकाङ्गुलपरिमितौ\Dn{} अन्त्यत्रिकमपि द्व्यङ्गुलायामम् एकाङ्गुलविस्तारोत्सेधम्\Dn{} अतस्तत्त्रितये तत्र विन्यस्ते क्षेत्रं परिपूर्णं स्यात्\Dn{} तस्माद् गच्छाद्येकोत्तरत्रिसंवर्गः षड्गुणितेन चितिघनेन तुल्यः\Dn{} अतस्तस्मिन् षड्भिर्भक्ते चितिघनो भवतीत्युक्तमुपपन्नम्\Dn{}}
\HeadD{A cube with a piece missing}
\Row{Here is the proof of the second method. The cube of the number of terms plus 1 is just a cubical figure whose height, length, and width all equal the number of terms plus 1. Subtracting the number of terms plus 1 from the cube leaves that figure without a piece as long as the number of terms plus 1 and 1 fingerbreadth high and wide. This figure can be made from the solid we just showed.}{द्वितीयस्य प्रकारस्येयं वासना~— सैकपदतुल्योत्सेधायामविस्तारं घनक्षेत्रमेव हि सैकपदघनः\Dn{} अतस्तस्मात् सैकपदे शोधिते तत्क्षेत्रं सैकपदतुल्यायामेनैकाङ्गुलोत्सेधविस्तारेण खण्डेन हीनं स्यात्\Dn{} तच्च क्षेत्रं पूर्वप्रदर्शितेन क्षेत्रेण सम्पादयितुं शक्यम्\Dn{}}
\Row{\PrEn{G146}{142}Here is how. Cut the solid we just showed east–west, 1 fingerbreadth north of its south side. The northern piece is then as long and as wide as the number of terms plus 1. Now lay the southern piece flat. Its height is 1 fingerbreadth, its width is the number of terms, and its length is the number of terms plus 1. Lay it east–west on top of the northern piece, with their south sides flush. Its east and west sides are then flush with the east and west sides of the northern piece too, since the width of the northern piece and the length of the piece laid on it are both the number of terms plus 1. But its north side lies 1 fingerbreadth south of the other’s north side, because this piece is as wide as the number of terms and the northern piece is as long as the number of terms plus 1. So there is a piece missing, 1 fingerbreadth wide and high and as long as the number of terms plus 1. South of that gap, the height is the number of terms plus 1 as well, since a piece 1 fingerbreadth high has been laid on top of the solid whose height is the number of terms. So the earlier solid has given us a figure whose height, width, and length are all the number of terms plus 1, but which is missing a piece as long as the number of terms plus 1 and 1 fingerbreadth high and wide.}{तद्यथा~— पूर्वप्रदर्शितं क्षेत्रं दक्षिणपार्श्वादुत्तरत एकाङ्गुलपरिमिते प्रदेशे पूर्वापरदिशा खण्डयेत्\Dn{} तथा सत्युत्तरं खण्डं सैकपदतुल्यायामविस्तारं भवति\Dn{} दक्षिणे खण्डे पुनः शायिते तस्योत्सेध एकाङ्गुलपरिमितः, विस्तारः पदतुल्यः, आयामः सैकपदतुल्यः\Dn{} एतत् पुनरुत्तरस्योपरि पूर्वापरायतं तद्दक्षिणपार्श्वेन समदक्षिणपार्श्वं कृत्वा विन्यसेत्\Dn{} ततोऽस्य पूर्वापरे पार्श्वे अपि तस्य पूर्वापरपार्श्वाभ्यां समे स्यातां, तस्य विस्तारस्यायामस्य च सैकपदतुल्यत्वात्\Dn{} \PrSa{G146}{142}उत्तरं पार्श्वं तु तस्योत्तरपार्श्वाद् दक्षिणत एकाङ्गुलपरिमिते प्रदेशे भवति, अस्य विस्तारस्य पदतुल्यत्वात् तस्यायामस्य च सैकपदतुल्यत्वात्\Dn{} अतस्तत्रैकाङ्गुलविस्तारोत्सेधं सैकपदतुल्यायामं खण्डमपरिपूर्णं भवति\Dn{} ततो दक्षिणत उत्सेधोऽपि सैकपदतुल्यः, क्षेत्रस्य गच्छतुल्योत्सेधस्योपर्येकाङ्गुलोत्सेधस्य विन्यस्तत्वात्\Dn{} एवं पूर्वप्रदर्शितेन क्षेत्रेण सम्पादितं सैकपदायामेनैकाङ्गुलोत्सेधविस्तारेण खण्डेन हीनं सैकपदतुल्योत्सेधविस्तारायामं क्षेत्रमिदं जातम्\Dn{}}
\Row{Or look at what is done here: the number of terms plus 1 is cubed and its own root is subtracted from the cube. This is another way of forming the product of the three numbers beginning with the number of terms and increasing by 1. For, you see, to form that product of three numbers, you first multiply the number of terms by the number of terms plus 1. Here, though, the first step is to multiply the number of terms plus 1 by itself. So this quantity exceeds the product of the number of terms and the number of terms plus 1 by an amount equal to the number of terms plus 1, since the extra 1 has been multiplied by the number of terms plus 1. Subtract the number of terms plus 1 from this quantity and multiply what is left by the number of terms plus 2. That would give the product of the three numbers beginning with the number of terms and increasing by 1.}{अथवा अत्र यत् सैकपदस्य घनीकरणं तस्मात् स्वमूलविशोधनं च क्रियते\Dn{} तेन गच्छाद्येकोत्तराणां त्रयाणां राशीनां संवर्ग एव प्रकारान्तरेण क्रियते\Dn{} तथाहि~— गच्छाद्येकोत्तरत्रिसंवर्गे कर्तव्ये हि प्रथमं पदस्य सैकपदेन गुणनं कर्तव्यम्\Dn{} अत्र पुनः प्रथमं सैकपदस्य सैकपदेन गुणनं क्रियते\Dn{} तेन पदसैकयोः संवर्गात् सैकपदतुल्या या सङ्ख्यातयाधिकोऽयं राशिर्भवति, सैकपदेन गुणितेनाधिकत्वात्\Dn{} अतोऽस्माद् राशेः सैकपदं विशोध्य शिष्टेद्वियुतेन पदेन निहते गच्छाद्येकोत्तरत्रिसंवर्गः स्यात्\Dn{}}
\Row{Here, though, that subtraction is not made and the multiplier is only the number of terms plus 1. So from the resulting product you would have to subtract the number of terms plus 1 multiplied by itself, since the amount to be subtracted, the number of terms plus 1, has been multiplied by the number of terms plus 1. There is also an additive: the product of the number of terms and the number of terms plus 1. Since the multiplier is 1 smaller, the product is short by one copy of its multiplicand, which is the product of those two numbers. So what you actually subtract here is just the difference between two quantities: the square of the number of terms plus 1, and the product of the number of terms and the number of terms plus 1. That difference equals the number of terms plus 1. So it is right that subtracting the number of terms plus 1 from its cube gives the product of the three numbers beginning with the number of terms and increasing by 1.}{अत्र पुनस्तद्विशोधनं न क्रियते सैकेन पदेनैव च गुण्यते\Dn{} अतस्तद्गुणिताद् राशेः सैकपदेन गुणितं सैकपदं शोध्यं जातं, शोध्यस्य सैकपदस्य सैकपदेन गुणितत्वात्\Dn{} पदसैकपदघातः क्षेपोऽपि जातः, गुणकारस्यैकहीनत्वेनास्य संवर्गस्यैकगुणितेन पदसैकपदघातात्मकेन गुण्यराशिना हीनत्वात्\Dn{} अतः पदसैकपदघातस्य सैकपदवर्गस्य च यो विश्लेषः स एवात्र शोधनीयः\Dn{} स च सैकपदतुल्यः\Dn{} अतः सैकपदघनात् सैकपदे शोधिते गच्छाद्येकोत्तरत्रिसंवर्गो भवतीति युक्तम्\DDn\,२१\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pG22}{22. The piles of squares and of cubes}{Verse 22}{The piles of squares and of cubes}{आर्या २२}{वर्गचितिघनो घनचितिघनश्च}
\Row{Now he tells us how to find the pile of squares and the pile of cubes:}{अथ वर्गचितिघनघनचितिघनयोरानयनमाह~—}
\VerseA{\Lat{saikasagacchapadānāṃ kramāt trisaṃvargitasya ṣaṣṭhoṃ 'śaḥ\\\relax vargacitighanaḥ sa bhavec citivargo ghanacitighanaś ca}Multiply together the number of terms plus 1, this with the number of terms added, and the number of terms. A sixth of the product is the pile of squares. And the square of the pile is the pile of cubes.}{सैकसगच्छपदानां क्रमात् त्रिसंवर्गितस्य षष्ठोंऽशः\Dn{}\\ वर्गचितिघनः स भवेच्चितिवर्गो घनचितिघनश्च\DDn\,२२\DDn{}}
\Row{\Mk{mG22.3}{255}{255}{0}{0}By \emph{saikasagacchapadānām} he means “the number of terms plus 1, this with the number of terms added, and the number of terms.” In \emph{trisaṃvargitasya}, \emph{saṃvargita} means the same as \emph{saṃvarga}, “product.” So the phrase means “of the product” of the three. “The square of the pile” is the square of the sum of the terms. What this says is that a sixth of the product of the number of terms plus 1, this with the number of terms added, and the number of terms is the pile of squares, and that the square of the pile is the pile of cubes.}{इति\Dn{} सैकसगच्छपदानामित्यनेन सैकपदसगच्छसैकपदपदानि विवक्षितानि\Dn{} त्रिसंवर्गितस्य, संवर्ग एव संवर्गितं, त्रिसंवर्गस्येत्यर्थः\Dn{} चितिवर्गः सङ्कलितवर्गः\Dn{} एतदुक्तं भवति~— सैकसगच्छपदानां संवर्गस्य षष्ठोंऽशः स वर्गचितिघनो भवति, चितिवर्गो घनचितिघनश्च भवतीति\Dn{}}
\Row{\PrEn{G147}{143}To the square of the number of terms, add the square of the number of terms after leaving out the last term. To that, add the square of the number of terms after leaving out the last and next-to-last terms. Then add the square of the number of terms after leaving out three terms. Keep leaving out one more term at a time, squaring the number of terms left, and adding the square to the running total. The resulting quantity is what he calls “the pile of squares” here. The same principle applies to the pile of cubes. The only difference is that you start with the cube of the number of terms and add the other cubes to it.}{गच्छवर्गेऽन्त्यपदहीनस्य गच्छस्य वर्गं प्रक्षिपेत्\Dn{} \PrSa{G147}{143}तस्मिन् पुनरन्त्योपान्त्यपदहीनस्य गच्छस्य वर्गं प्रक्षिपेत्\Dn{} तस्मिन् पुनः पदत्रयहीनस्य गच्छस्य वर्गं प्रक्षिपेत्\Dn{} पुनरप्येकैकपदहीनस्य गच्छस्य वर्गं पूर्वस्मिन्नेव राशौ प्रक्षिपेत्\Dn{} एवं जातो यो राशिः सोऽत्र वर्गचितिघन इत्युच्यते\Dn{} घनचितिघनेऽप्येष एव न्यायः\Dn{} तत्र गच्छघनेऽन्येषां घनानां प्रक्षेपः कर्तव्य इत्येतावानेव विशेषः\Dn{}}
\Row{Now for the proof. First comes the proof for the pile of squares. He has said that a sixth of the product of the three quantities starting with the number of terms plus 1 is the pile of squares. This is right only if 6 times the pile of squares equals the product of the three quantities, so let me show that they are equal. The product of the three quantities is a figure whose height is the number of terms, whose width is the number of terms plus 1, and whose length is that width with the number of terms added. This figure can also be made from 6 times the pile of squares.}{अथ वासना\Dn{} तत्र प्रथमं वर्गचितिघनवासना प्रदर्श्यते~— अत्र हि सैकपदादिराशित्रयसंवर्गस्य षष्ठोंऽशो वर्गचितिघनो भवतीत्युक्तम्\Dn{} तच्च षड्गुणितस्य वर्गचितिघनस्य राशित्रयसंवर्गस्य च तुल्यत्व एव युक्तमिति तयोस्तुल्यत्वं प्रदर्श्यते\Dn{} पदतुल्योत्सेधं सैकपदतुल्यविस्तारं सैकसगच्छपदतुल्यायामं क्षेत्रं राशित्रयसंवर्गः\Dn{} एतत् पुनः क्षेत्रं षड्गुणितेन वर्गचितिघनेनापि सम्पादयितुं शक्यम्\Dn{}}
\Row{For, you see, when you multiply the square of the number of terms by 6, you get six figures, each representing the square of the number of terms. Join them two at a time to make three figures. That makes their length twice the number of terms. Their width is the number of terms. Next reduce the number of terms one at a time, square each number, and multiply by 6. Make three figures in the same way from each square multiplied by 6. So the width of each set is 1 less than that of the preceding set, and the length is 2 less. Take every one of these figures to be 1 unit high.}{तथाहि~— गच्छवर्गे षड्गुणिते षड् गच्छवर्गात्मकानि क्षेत्राणि भवन्ति\Dn{} तेषु द्वे द्वे क्षेत्रे संयोज्य त्रीणि क्षेत्राणि सम्पादयेत्\Dn{} अतएव तेषामायामो द्विगुणितेन गच्छेन तुल्यः\Dn{} विस्तारो गच्छतुल्यः\Dn{} पुनरेकैकहीनस्य गच्छस्य वर्गैः षड्गुणितैरेवमेव त्रीणि त्रीणि क्षेत्राणि सम्पादयेत्\Dn{} अतस्तेषां विस्तारः पूर्वेभ्यः पूर्वेभ्य एकैकहीनः, आयामो द्वाभ्यां द्वाभ्यां हीनः\Dn{} सर्वेषामप्येतेषामुत्सेध एकसङ्ख्यो द्रष्टव्यः\Dn{}}
\HeadD{Building the solid from squares}
\Row{Now use these figures to make the solid that represents the product of the three quantities. Here is how. Take the figures made from the square of the number of terms. Lay one north–south and stand the second like a wall to its west, as before. From the third, cut off a piece as long as the number of terms plus 1. One of the two pieces is then as long as the number of terms plus 1 and as wide as the number of terms. The other piece’s original length is the number of terms less 1. Now reckon that as its width. Take its original width as its length, since the shorter dimension is what we ordinarily call the width and the longer one the length. So this piece is as long as the number of terms and as wide as the number of terms less 1. Set the piece whose length is the number of terms plus 1 on the north, running east–west, against the north sides of both figures.}{एतैः पुनः क्षेत्रैस्तद्राशित्रयसंवर्गात्मकं क्षेत्रं सम्पादयेत्\Dn{} तद्यथा~— प्रथमं गच्छवर्गेण कृतानि क्षेत्राण्यादाय तेष्वेकं दक्षिणोत्तरायतं विन्यस्य द्वितीयं तत्पश्चिमतः पूर्ववद् भित्त्याकारेण विन्यस्येत्\Dn{} तृतीयं पुनः सैकगच्छतुल्ये भागे खण्डयेत्\Dn{} तथा सति तयोः खण्डयोरेकं सैकगच्छतुल्यायामं गच्छतुल्यविस्तारम्\Dn{} अन्यस्य पुनः प्राक्तन आयामो व्येकगच्छतुल्यः\Dn{} स पुनरिदानीं विस्तारः परिकल्पनीयः\Dn{} प्राक्तनो विस्तार इदानीमायामश्च परिकल्पनीयः, न्यूनस्य भागस्य विस्तारत्वेनाधिकस्यायामत्वेन च प्रसिद्धत्वात्\Dn{} अतस्तद्गच्छतुल्यायामं व्येकगच्छतुल्यविस्तारम्\Dn{} तयोः सैकगच्छतुल्यायामं खण्डमुत्तरतो द्वयोरप्युत्तरपार्श्वाभ्यां संश्लिष्टं पूर्वापरायतं विन्यस्येत्\Dn{}}
\Row{\PrEn{G148}{144}This gives you the west and north sides of the figure representing the product of the three quantities. The north side is as long as the number of terms plus 1, since that is the length of the piece set there. The west side is as long as the number of terms plus 1 with the number of terms added. For that side consists of the length of the western figure plus the width at the west side of the northern figure. We said that the western figure is twice the number of terms in length; the other measure is 1 fingerbreadth. So that side is as long as the number of terms plus 1 with the number of terms added. Both sides are as high as the number of terms, since that is the width of each of the two figures.}{तथा सति राशित्रयसंवर्गात्मकस्य क्षेत्रस्य पश्चिमोत्तरपार्श्वे स्याताम्\Dn{} तत्रोत्तरं पार्श्वं सैकगच्छतुल्यायामं, तत्र विन्यस्तस्य क्षेत्रस्य तथात्वात्\Dn{} पश्चिमं पार्श्वं सगच्छसैकपदतुल्यायामम्\Dn{} पश्चिमक्षेत्रायामस्योत्तरक्षेत्रपश्चिमपार्श्वविस्तारस्य च योग एव हि तत्पार्श्वम्\Dn{} \PrSa{G148}{144}तत्र पश्चिमक्षेत्रायामो द्विगुणितेन गच्छेन तुल्य इत्युक्तम् अन्यस्त्वेकाङ्गुलपरिमितः\Dn{} अतः सगच्छसैकपदतुल्यस्तत्पार्श्वायामः\Dn{} द्वयोरपि पार्श्वयोरुत्सेधो गच्छतुल्यः, क्षेत्रयोर्विस्तारस्य तथात्वात्\Dn{}}
\Row{Next set the other piece on top of the figure laid down first, at the south, running east–west. Set it so that its south side is directly above the south side of the figure laid down first. Fit its west side against the east side of the western figure. This gives you the south side of the solid. Its length is the number of terms plus 1. How? The piece set on the south is as long as the number of terms, as we said. Add to it the 1 fingerbreadth of the south side of the western figure, and you have the number of terms plus 1. The south side is also as high as the number of terms, because the piece set there, whose width is the number of terms less 1, stands on top of the first figure, which is 1 fingerbreadth high.}{पुनरन्यत् क्षेत्रं प्रथमविन्यस्तस्योपरि दक्षिणतः पूर्वापरायतं विन्यस्येत्\Dn{} तत्र तस्य दक्षिणं पार्श्वं प्रथमविन्यस्तस्य दक्षिणपार्श्वस्य समोपरिष्टाद् यथा भवेत् तथा विन्यासः कर्तव्यः\Dn{} पश्चिमं पार्श्वं पश्चिमस्य पूर्वपार्श्वेन संश्लिष्टं कर्तव्यम्\Dn{} तथा सति क्षेत्रस्य दक्षिणं पार्श्वं स्यात्\Dn{} तच्च सैकगच्छतुल्यायामम्\Dn{} कथम्\Dn{} दक्षिणतो विन्यस्तं क्षेत्रं गच्छतुल्यायाममित्युक्तम्\Dn{} तत् पुनः पश्चिमस्यैकाङ्गुलपरिमितेन दक्षिणपार्श्वेन युक्तं सैकगच्छतुल्यं स्यात्\Dn{} दक्षिणपार्श्वस्याप्युत्सेधो गच्छतुल्यः, तत्र विन्यस्तस्य व्येकगच्छतुल्यविस्तारस्य क्षेत्रस्यैकाङ्गुलोत्सेधस्य प्रथमविन्यस्तस्योपरि विन्यस्तत्वात्\Dn{}}
\HeadD{Fitting the smaller sets}
\Row{Now take the figures made from the square of the number of terms reduced by 1, and cut off a piece from one of them as long as the full number of terms. One of the two pieces is then as long as the number of terms and as wide as that number less 1. On the other piece, if you switch the length and width as before, the length is the number of terms less 1 and the width is the number of terms less 2. How? We said that the second set of three is shorter than the first by 2. And the first set is twice the number of terms in length. So the length of the second set is the sum of the number of terms and that number less 2. Cut off a length equal to the number of terms, and the piece that remains has a length equal to the number of terms less 2. That is the length we are taking as the width here. So this piece has the number of terms less 2 for its width. That gives four pieces in all.}{पुनर्व्येकगच्छवर्गेण सम्पादितेषु क्षेत्रेष्वेकं गच्छतुल्ये भागे खण्डयेत्\Dn{} ततस्तयोः खण्डयोरेकं गच्छतुल्यायामं व्येकगच्छतुल्यविस्तारम्\Dn{} अन्यस्य पूर्ववदायामविस्तारयोर्व्यत्यासे कल्पिते व्येकगच्छतुल्य आयामः, द्वाभ्यां हीनेन गच्छेन तुल्यो विस्तारः\Dn{} कथम्\Dn{} प्रथमात् त्रिकाद् द्वाभ्यां हीनो द्वितीयस्य त्रिकस्यायाम इत्युक्तम्\Dn{} प्रथमत्रिकञ्च द्विगुणितगच्छतुल्यायामम्\Dn{} अतो द्विहीनस्य गच्छस्य च योगेन तुल्यो द्वितीयत्रिकायामः\Dn{} अतस्तस्मिन् गच्छतुल्ये प्रदेशे खण्डिते शिष्टस्य द्विहीनगच्छतुल्य आयामः\Dn{} स एवात्र विस्तारत्वेन कल्पितः\Dn{} अतो द्विहीनगच्छतुल्योऽस्य विस्तारः\Dn{} एवमेतानि चत्वारि क्षेत्राणि भवन्ति\Dn{}}
\Row{Take the first of these, the one as long as the number of terms. Stand it like a wall to the south of the northern figure, running east–west, touching both that figure and the western one. Its top is then level with the top of the first northern figure, since its width is the number of terms less 1. Its east side is flush with that figure’s east side, since this piece is as long as the number of terms. Then set one of the two uncut pieces to the east of the western figure, running north–south and touching both it and the second northern figure. Its height then matches that of the other figure too, just as before.}{तेषु प्रथमं गच्छतुल्यायामं क्षेत्रमुत्तरस्य दक्षिणतस्तेन पश्चिमेन च संश्लिष्टं पूर्वापरायतं भित्त्याकारेण विन्यस्येत्\Dn{} तथा सति तस्योत्सेधः प्रथमस्योत्तरस्योत्सेधेन तुल्यः स्यात् , व्येकगच्छतुल्यविस्तारत्वात्\Dn{} पूर्वपार्श्वं च तेन समं गच्छतुल्यायामत्वात्\Dn{} पुनरखण्डितयोरेकं पश्चिमस्य पूर्वतस्तेन द्वितीयोत्तरेण च संश्लिष्टं दक्षिणोत्तरायतं विन्यस्येत्\Dn{} ततस्तस्यापि पूर्ववदुत्सेधोऽन्येन तुल्यः\Dn{}}
\Row{\PrEn{G149}{145}Its south side, however, lies 1 fingerbreadth north of the south side of the first western figure. How? We said that this piece is 2 fingerbreadths shorter than the first western figure. If their north sides were flush, there would be 2 fingerbreadths between their south sides. But here the north side of the second lies 1 fingerbreadth south of the north side of the first. So the gap between their south sides is 1 fingerbreadth. And the north side of the southern piece lies 1 fingerbreadth north of the south sides of the first western figure and the figure first laid on the ground, because the southern piece is set on top of the figure first laid down. So the south side of the second western figure meets the southern piece.}{दक्षिणपार्श्वं पुनः प्रथमस्य पश्चिमस्य दक्षिणपार्श्वादुत्तरत एकाङ्गुलपरिमिते प्रदेशे स्यात्\Dn{} कथम्\Dn{} प्रथमात् पश्चिमाद् द्व्यङ्गुलहीनोऽस्यायाम इत्युक्तम्\Dn{} तत्र यद्युभयोरप्युत्तरपार्श्वे समे स्यातां तर्हि दक्षिणपार्श्वयोर्द्व्यङ्गुलमन्तरं स्यात्\Dn{} अत्र पुनः प्रथमस्योत्तरपार्श्वाद् दक्षिणत एकाङ्गुलपरिमिते प्रदेशे द्वितीयस्योत्तरं पार्श्वम्\Dn{} \PrSa{G149}{145}अतो दक्षिणपार्श्वयोरेकाङ्गुलपरिमितमन्तरं स्यात्\Dn{} दक्षिणस्योत्तरपार्श्वं च प्रथमस्य पश्चिमस्य, प्रथमं भूमौ विन्यस्तस्य च दक्षिणपार्श्वाभ्यामुत्तरत एकाङ्गुलपरिमिते प्रदेशे भवति, प्रथमं विन्यस्तस्योपरि विन्यस्तत्वात्\Dn{} अतो द्वितीयस्य पश्चिमस्य दक्षिणपार्श्वं दक्षिणेन संश्लिष्टं भवति\Dn{}}
\Row{Lay the other uncut piece north–south on top of the figure laid down first and in line with it. Its north side then touches the second northern piece and its south side touches the southern piece, because it is 2 fingerbreadths shorter than the figure laid down first. Its west side touches the second western piece. That is why its east side is flush with the east side of the figure laid down first: its width is the number of terms less 1. Now set the other piece running east–west, against the north side of the southern piece and the east side of the western piece. Its east side is then flush with the east sides of the southern piece and the two pieces below it, since its length is the number of terms less 1. It also comes up to the same height as the others, since its width is the number of terms less 2 and it is set on top of two pieces.}{पुनरन्यदखण्डितं क्षेत्रं दक्षिणोत्तरायतं प्रथमं विन्यस्तस्योपरि तदनुसारेण विन्यस्येत्\Dn{} तथा सति तस्योत्तरं पार्श्वं द्वितीयेनोत्तरेण, दक्षिणं पार्श्वं दक्षिणेन च संश्लिष्टं स्यात्, प्रथमं विन्यस्ताद् द्व्यङ्गुलहीनायामत्वात्\Dn{} पश्चिमं पार्श्वं द्वितीयेन पश्चिमेन संश्लिष्टं भवति\Dn{} अतएव पूर्वपार्श्वं प्रथमं विन्यस्तस्य पूर्वपार्श्वेन समं स्यात्, व्येकगच्छतुल्यविस्तारत्वात्\Dn{} पुनरन्यत् क्षेत्रं दक्षिणस्योत्तरपार्श्वेन पश्चिमस्य पूर्वपार्श्वेन च संश्लिष्टं पूर्वापरायतं विन्यस्येत्\Dn{} तथा सति तस्य पूर्वपार्श्वं दक्षिणस्य चाधोगतयोश्च पूर्वपार्श्वैः समं स्याद्, व्येकगच्छतुल्यायामत्वात्\Dn{} उत्सेधोऽप्यन्यैस्तुल्यः, द्विहीनगच्छतुल्यविस्तारत्वाद् द्वयोरुपरि विन्यस्तत्वाच्च\Dn{}}
\Row{Set the remaining sets of three in place by the same principle. That fills the solid. Each set of three fills in 1 fingerbreadth of the width and 1 fingerbreadth of the height. Along the length it fills in 2 fingerbreadths. That is because pieces are set at both ends. So when you have placed as many sets of three as the number of terms less 1, that many fingerbreadths of the height and width are filled. Along the length, the part filled in is 2 less than twice the number of terms, because at each end, north and south, the length filled in is the number of terms less 1.}{पुनरन्यानि त्रिकाण्यप्यनेनैव न्यायेन विन्यस्येत्\Dn{} ततस्तत् क्षेत्रं परिपूर्णं स्यात्\Dn{} तत्रैकैकस्मिंस्त्रिके विन्यस्ते क्षेत्रस्य विस्तारोत्सेधयोरेकैकाङ्गुलपरिपूर्तिर्भवति\Dn{} आयामस्य च द्व्यङ्गुलपरिपूर्तिः\Dn{} उभयत्रापि क्षेत्रविन्यासात्\Dn{} अतो व्येकगच्छतुल्यसङ्ख्येषु त्रिकेषु विन्यस्तेषु क्षेत्रस्योत्सेधे विस्तारे च तावान् प्रदेशः परिपूर्णो भवति\Dn{} आयामे तु द्विहीनेन द्विगुणितगच्छेन तुल्यः प्रदेशः परिपूर्णः स्याद्, उत्तरतो दक्षिणतश्च व्येकगच्छतुल्यस्य प्रदेशस्य परिपूर्णत्वात्\Dn{}}
\Row{So the space still unfilled is 1 fingerbreadth high. It is 2 fingerbreadths wide. It is 3 fingerbreadths long. That too is filled when the last set of three is put in. This time do not cut the piece to be set on the north. That is why, in this last case, you do not set a piece on the south either. Once the northern and western pieces are in place, the remaining space is 2 fingerbreadths long, 1 high and 1 wide. It is filled by the piece that is 2 fingerbreadths long, 1 high and 1 wide.}{अतस्तत्रापरिपूर्णस्य प्रदेशस्योत्सेध एकाङ्गुलपरिमितः\Dn{} विस्तारो द्व्यङ्गुलपरिमितः\Dn{} आयामस्त्र्यङ्गुलपरिमितः\Dn{} सोऽपि शिष्टे त्रिके विन्यस्ते परिपूर्णो भवति\Dn{} अत्रोत्तरतो विन्यस्तव्यस्य खण्डनं न कार्यम्\Dn{} अतएव दक्षिणतो विन्यासश्च न कर्तव्य इति विशेषः\Dn{} तत्रोत्तरपश्चिमयोर्विन्यस्तयोर्द्व्यङ्गुलायाम एकाङ्गुलोत्सेधविस्तारः प्रदेशोऽपरिपूर्णो भवति\Dn{} स च द्व्यङ्गुलायामेनैकाङ्गुलोत्सेधविस्तारेण क्षेत्रेण परिपूर्णो भवतीति\Dn{}}
\HeadD{Cutting up the square of the pile}
\Row{\PrEn{G150}{146}Now for the proof for the pile of cubes. He has said that “the square of the pile is the pile of cubes.” This is right only if the square of the pile and the pile of cubes are equal. They are equal if we can make the pile of cubes from the square of the pile. Here is how. First make the figure representing the square of the pile, with its base and upright each equal to the pile and its height 1 fingerbreadth.}{अथ घनचितिघनवासना~— अत्र चितिवर्गो घनचितिघनो भवतीत्युक्तम्\Dn{} तच्च चितिवर्गघनचितिघनयोस्तुल्यत्व एव युक्तम्\Dn{} तयोस्तुल्यत्वं च चितिवर्गेण घनचितिघनस्य सम्पादयितुं शक्यत्वे युक्तम्\Dn{} \PrSa{G150}{146}तत्सम्पादनप्रकारश्चैवम्~— तत्र प्रथमं चितितुल्यभुजाकोटिकमेकाङ्गुलोत्सेधं चितिवर्गात्मकं क्षेत्रं सम्पादयेत्\Dn{}}
\Row{Starting at points as far north and west of its southeast corner as the number of terms, cut it east–west and north–south, respectively. This gives four pieces. The piece in the southeast corner has the number of terms for both its base and its upright, because the cuts were made at that distance from the corner in both directions. The pieces north and west of it are each as wide as the number of terms. Each is as long as the pile less its last term, since it is short by a part equal to the number of terms, and in a pile that begins with 1 and grows by 1 the number of terms equals the last term. The other piece has both its base and its upright equal to the pile less its last term, since it is short by the number of terms on the east and on the south.}{तत्पुनराग्नेयकोणादुत्तरतः पश्चिमतश्च गच्छतुल्यात् प्रदेशादारभ्य पूर्वापरदिशा दक्षिणोत्तरदिशा च खण्डयेत्\Dn{} तथा सति तानि चत्वारि क्षेत्राणि भवन्ति\Dn{} तत्राग्नेयकोणगतं गच्छतुल्यभुजाकोटिकं, कोणादुभयतोऽपि तत्तुल्ये प्रदेशे खण्डितत्वात्\Dn{} तस्योत्तरपश्चिमगते गच्छतुल्यविस्तारे\Dn{} आयामस्तु तयोरन्त्यधनहीनचितितुल्यः, गच्छतुल्येन भागेन हीनत्वाद्, एकोत्तराद्युपचितौ गच्छान्त्यधनयोस्तुल्यत्वाच्च\Dn{} अन्यदन्त्यधनहीनचितितुल्यभुजाकोटिकं, पूर्वतो दक्षिणतश्च गच्छतुल्येन भागेन हीनत्वात्\Dn{}}
\Row{Now cut the two pieces along the sides of the corner piece as follows. Make the strips nearest the corner piece as wide as the number of terms less 1. Make the next ones as wide as the number of terms less 2. Then make the next ones as wide as the number of terms less 3. Cut so that each strip is 1 fingerbreadth narrower than the one before it. Cut this way, each side gives as many strips as the number of terms less 1, each as long as the full number of terms.}{पुनः कोणगतस्योभयपार्श्वगते वक्ष्यमाणप्रकारेण खण्डयेत्\Dn{} तत्र तत्समीपवर्तिनो व्येकगच्छतुल्यविस्तारे कार्ये\Dn{} तदनन्तरे द्विहीनगच्छतुल्यविस्तारे\Dn{} पुनस्त्रिहीनगच्छतुल्यविस्तारे\Dn{} पूर्वस्मात् पूर्वस्मादेकैकाङ्गुलहीनविस्ताराणि तानि यथा स्युस्तथा खण्डनं कार्यम्\Dn{} एवं खण्डित उभयत्रापि व्येकगच्छसङ्ख्यानि गच्छतुल्यायामानि क्षेत्राणि भवन्ति\Dn{}}
\Row{But how do we know there are as many strips as the number of terms less 1? Here is the answer. As we showed earlier, the length of each of the two pieces is the pile less its last term. So the next-to-last term and the terms before it are laid out in those pieces in order. There are as many of those terms as the number of terms less 1. And a cut was made at the end of each term, since the values of the next-to-last term and the ones before it are the number of terms less 1, then less 2, and so on. So there are as many strips as the number of terms less 1.}{कथं पुनस्तेषां व्येकगच्छतुल्यसङ्ख्यत्वम्\Dn{} उच्यते\Dn{} अन्त्यधनहीनचितितुल्यं तयोरायाम इति प्राक् प्रदर्शितम्\Dn{} अत उपान्त्यादीनि पदानि तयोः क्रमेण स्थितानि\Dn{} तानि च व्येकगच्छतुल्यसंख्यानि\Dn{} एकैकस्य पदस्यान्ते च खण्डनं कृतम्, उपान्त्यादिपदधनानां व्येकगच्छादीनां च तुल्यत्वात्\Dn{} अतो व्येकगच्छतुल्या तेषां संख्या\Dn{}}
\HeadD{Pairing and stacking the strips}
\Row{Now join the strips in the lower half to the strips in the upper half. Join the strip 1 fingerbreadth wide to the one as wide as the number of terms less 1. In the same way, join the strips 2 fingerbreadths wide and so on, in order, to the strips as wide as the number of terms less 2 and so on. Do this on both sides. The figures in the upper half will then all have a base and an upright equal to the number of terms. For each strip in the lower half has just the width needed to make up the shortfall of the strip in the upper half.}{तेषु पुनरधोर्धगतान्यूर्ध्वार्धे गतैः संयोजयेत्\Dn{} तत्रैकाङ्गुलविस्तारं व्येकगच्छतुल्यविस्तारेण संयोजयेत्\Dn{} एवं द्व्यङ्गुलविस्तारादीनि च द्विहीनगच्छतुल्यविस्तारादिभिः क्रमेण संयोजयेत्\Dn{} एवमुभयत्रापि कुर्यात्\Dn{} तथा सत्यूर्ध्वार्धगतानि सर्वाण्यपि गच्छतुल्यभुजाकोटिकानि क्षेत्राणि भवन्ति\Dn{} ऊर्ध्वार्धगतानामूनस्य विस्तारस्य तत्तुल्यविस्तारैरधोर्धगतैः पूरितत्वात्\Dn{}}
\Row{\PrEn{G151}{147}If, on the other hand, there is an odd number of strips, one strip in the middle is left over on each side. Its width is exactly half the number of terms. For, you see, here the pieces run in order from the one 1 fingerbreadth wide up to the one as wide as the number of terms. Each is 1 fingerbreadth wider than the last, and there are as many pieces as there are terms. Of these, the last piece in the first half is the middle piece once the piece as wide as the number of terms is left out. For there are then just as many pieces above it as below it. Above it there are as many as 1 less than half the number of terms, because the piece as wide as the number of terms has been left out. There are just as many below it, since the last piece of the first half is taken as the middle piece. So it is the last piece of the first half that is now in the middle. And the width of the last piece of the first half must be half the number of terms.}{यदा पुनरोजसंख्यानि तानि क्षेत्राणि तदोभयत्रापि मध्य एकं क्षेत्रं परिशिष्टं स्यात्\Dn{} तस्य विस्तारो गच्छार्धतुल्य एव\Dn{} तथाहि~— अत्र ह्येकाङ्गुलविस्तारादीनि गच्छतुल्यविस्तारान्तानि पूर्वस्मात्पूर्वस्मादेकैकाङ्गुलाधिकविस्ताराणि गच्छतुल्यसंख्यानि क्षेत्राणि क्रमेण स्थितानि\Dn{} तेषु पूर्वार्धगतानामन्त्यं यत् क्षेत्रं तदेव गच्छतुल्यविस्तारेण हीनानां तेषां मध्यमं भवति, तदा तस्योपर्यधश्च क्षेत्राणां तुल्यसङ्ख्यत्वात्\Dn{} उपरि तावदेकहीनेन गच्छार्धेन तुल्यसंख्यानि क्षेत्राणि, गच्छतुल्यविस्तारेण हीनत्वात्\Dn{} \PrSa{G151}{147}अधोऽपि तावन्त्येव, पूर्वार्धान्त्यस्य मध्यमत्वेन परिकल्पितत्वात्\Dn{} अतः पूर्वार्धान्त्यमेव तदा मध्यमं भवति\Dn{} पूर्वार्धान्त्यस्य च गच्छार्धतुल्य एव विस्तारो युक्तः\Dn{}}
\Row{How? Here the first piece is 1 fingerbreadth wide, the second 2 fingerbreadths, and the third 3 fingerbreadths. So when you count from the first piece, each piece is as many fingerbreadths wide as its place in the count. If you count them from the first, then, the piece at half the number of terms is as wide as half that number. And counted that way, the last piece of the first half is numbered half the number of terms, precisely because it is the last piece of the first half. So its width is half the number of terms. And since there is a piece like this on each side, joining the two gives another figure as wide as the number of terms.}{कथम्\Dn{} अत्र प्रथमं क्षेत्रमेकाङ्गुलविस्तारं, द्वितीयं द्व्यङ्गुलविस्तारं, तृतीयं त्र्यङ्गुलविस्तारम्\Dn{} एवं प्रथमादारभ्य गणिते यावतिथं क्षेत्रं तावांस्तस्य विस्तारोऽपीति हि स्थितिः\Dn{} अतः प्रथमादारभ्य गण्यमानेषु तेषु यद् गच्छार्धसंख्याविशिष्टं स्यात्, तद्गच्छार्धतुल्यविस्तारं भवति\Dn{} पूर्वार्धान्त्यं च तथा गण्यमाने गच्छार्धसंख्याविशिष्टं, पूर्वार्धान्त्यत्वादेव\Dn{} अतस्तस्य गच्छार्धतुल्यो विस्तारः, एवंविधस्य क्षेत्रस्य पुनरुभयत्रापि विद्यमानत्वात्\Dn{} तयोः संयोगे कृते तदपि गच्छतुल्यविस्तारं क्षेत्रं भवति\Dn{}}
\Row{So whether the number of strips is odd or even, putting them together in pairs gives as many figures as the number of terms less 1. As we showed earlier, there are as many strips on each side as the number of terms less 1. And each new figure is made from two strips. So each side accounts for half as many new figures as there are terms after you take 1 away. Add those two counts and you get the number of terms less 1. So that is how many figures there are: the number of terms less 1.}{एवमोजे युग्मे च द्वाभ्यां द्वाभ्यां सम्पादितानि व्येकगच्छतुल्यसंख्यानि क्षेत्राणि भवन्ति\Dn{} उभयत्रापि व्येकगच्छतुल्यसंख्यानि क्षेत्राणीति प्राक् प्रदर्शितम्\Dn{} द्वाभ्यां द्वाभ्यां चैकैकं क्षेत्रं सम्पादितम्\Dn{} अत उभयत्रापि व्येकगच्छार्धतुल्यसंख्यानि क्षेत्राणि स्युः\Dn{} तद्योगश्च व्येकगच्छतुल्यः\Dn{} अतो व्येकगच्छतुल्या तेषां संख्या\Dn{}}
\Row{Now stack them one above the other on the corner piece. This makes a cube whose length, width, and height are all equal to the number of terms, since every piece is as long and as wide as the number of terms. The length and width, to begin with, are both the number of terms. On the corner piece, which is 1 fingerbreadth high, you have stacked as many pieces 1 fingerbreadth high as the number of terms less 1. So the height too is just the number of terms. This makes the solid that represents the cube of the number of terms.}{तानि पुनः कोणगतस्योपर्युपरि विन्यस्येत्\Dn{} तदा तद् गच्छतुल्यायामविस्तारोत्सेधं घनक्षेत्रं स्यात्, सर्वेषामेव गच्छतुल्यायामविस्तारत्वात्\Dn{} आयामविस्तारौ तावद् गच्छतुल्यौ\Dn{} एकाङ्गुलोत्सेधस्य कोणगतस्योपर्येकाङ्गुलोत्सेधानां व्येकगच्छतुल्यसंख्यानां विन्यस्तत्वात्\Dn{} उत्सेधोऽपि गच्छतुल्य एव\Dn{} एवमिदं गच्छघनात्मकं क्षेत्रं जातम्\Dn{}}
\Row{\Mk{mG22.154}{0}{0}{75}{75}Now use the fourth piece, whose base and upright equal the pile less its last term, to make the cubes of the number of terms less 1 and of the numbers below it. First make the cuts at a distance from the corner in both directions equal to the number of terms less 1. Then cut at a distance equal to the number of terms less 2. The difference here is that each time you cut at a distance 1 fingerbreadth less than before. Do the rest just as before, and you get the cubes of the number of terms less 1 and of the numbers below it.}{पुनरन्त्यधनहीनचितितुल्यभुजाकोटिकेन चतुर्थेन क्षेत्रेण व्येकगच्छादीनां घनक्षेत्राणि सम्पादयेत्\Dn{} तत्र प्रथमं कोणादुभयतो व्येकगच्छतुल्ये प्रदेशे खण्डनं कार्यम्\Dn{} पुनर्द्विहीनगच्छतुल्ये प्रदेशे\Dn{} एवं पूर्वस्मात्पूर्वस्माद् एकैकाङ्गुलहीने प्रदेशे खण्डयेदिति विशेषः\Dn{} पूर्ववदेवं कृते तानि व्येकगच्छादीनां घनक्षेत्राणि भवन्ति\DDn\,२२\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pG23}{23. A product from squares}{Verse 23}{A product from squares}{आर्या २३}{संवर्गानयनम्}
\Row{He gives another way to find the product of two quantities, the multiplier and the multiplicand:}{गुणगुण्ययो राश्योः संवर्गे कर्तव्य उपायान्तरमाह~—}
\VerseA{\Lat{samparkasya hi vargād viśodhayed eva vargasamparkam\\\relax yat tasya bhavaty ardhaṃ vidyād guṇakārasaṃvargam}\Mk{mG23.2}{256}{256}{0}{0}From the square of the sum subtract the sum of the squares. Half of what is left is the product of the two factors.}{सम्पर्कस्य हि वर्गाद् विशोधयेदेव वर्गसम्पर्कम्\Dn{}\\ यत् तस्य भवत्यर्धं विद्याद् गुणकारसंवर्गम्\DDn\,२३\DDn{}}
\Row{\PrEn{G152}{148}By “sum” he means the result of addition. From the square of the sum of the two quantities, subtract the sum of the squares of those same two quantities. Half of what is left is called “the product of the two factors” because the multiplier and the multiplicand can each serve as multiplier for the other.}{इति\Dn{} सम्पर्को योगः\Dn{} राश्योर्योगस्य वर्गात्तयोरेव वर्गयोगं विशोधयेत्\Dn{} \PrSa{G152}{148}तत्र शिष्टस्य यदर्धं तद् गुणगुण्ययोः परस्परापेक्षया गुणकारत्वसम्भवाद् गुणकारसंवर्गमित्युक्तम्\Dn{}}
\Row{Here is the proof. The square of the sum of two quantities is exactly the sum of their squares plus twice their product. You see, to square the sum, you have to multiply the sum by itself. It makes no difference if you split up the multiplicand and multiplier before multiplying, so split both into two parts, one equal to the larger quantity and the other to the smaller. You now have two multiplicands, the smaller and the larger quantity, and each must be multiplied by both multipliers, the smaller and the larger quantity.}{इयमत्र वासना~— राश्योर्योगस्य वर्गः तयोरेव वर्गयोगस्य द्विगुणितस्य संवर्गस्य च योग एव\Dn{} तथाहि~— योगस्य वर्गे कर्तव्ये योगो योगेन गुणनीयः\Dn{} तत्र गुण्यगुणकारौ खण्डयित्वा गुणने कृतेऽपि विशेषाभावाद् यथैकं खण्डमधिकराशितुल्यं स्याद् अन्यच्च न्यूनराशितुल्यं तथा द्वावपि खण्डयेत्\Dn{} एवं खण्डिते न्यूनाधिकराश्यात्मकौ गुण्यौ प्रत्येकं द्वाभ्यामपि न्यूनाधिकराश्यात्मकाभ्यां गुणकाराभ्यां गुणनीयौ\Dn{}}
\Row{Multiply the larger multiplicand by the smaller multiplier, and the smaller multiplicand by the larger multiplier, and you get two copies of the product of the two factors. Added together, they make twice the product. Now multiply the larger multiplicand by the larger multiplier and the smaller by the smaller, and you get the squares of the two quantities. Add them and you have the sum of the squares. So the square of the sum is the sum of the squares plus twice the product. That is why subtracting the sum of the squares from the square of the sum leaves twice the product. So it is right that halving what is left gives the product.}{तत्र गुण्येऽधिकराशौ न्यूनेन गुणकारराशिना गुणिते गुणके न्यूनराशावधिकेन गुणकारराशिना गुणिते च गुण्यगुणकारयोः संवर्गद्वयं स्यात्\Dn{} तयोर्योगो द्विगुणसंवर्गो भवति\Dn{} पुनर्गुण्येऽधिकराशावधिकेन गुणकारराशिना न्यूनराशौ न्यूनराशिना च गुणिते तयोर्वर्गौ स्याताम्\Dn{} तयोर्योगो वर्गयोगः\Dn{} अतो वर्गयोगस्य द्विगुणितस्य संवर्गस्य च योगो योगवर्गो भवति\Dn{} अतएव योगवर्गाद् वर्गयोगे विशोधिते शिष्टो द्विगुणितः संवर्गः स्यात्\Dn{} अतस्तस्मिन्नर्धीकृते संवर्गो भवतीति युक्तम्\Dn{}}
\HeadD{Putting the square together}
\Row{You can show the proof with a figure as well. The square of the sum is just the figure whose base and upright are both equal to the sum. The sum of the squares plus twice the product is the very same figure. Here is how. The square of the larger quantity is a figure whose base and upright equal the larger quantity. The square of the smaller quantity is a figure whose base and upright equal the smaller quantity. The product of the two quantities is a figure whose base equals the smaller quantity and whose upright equals the larger. Double it and you have two such figures. You can put these four figures together into a figure whose base and upright both equal the sum.}{अत्र वासना क्षेत्रेऽपि प्रदर्शयितुं शक्या\Dn{} तथाहि~— योगतुल्यभुजाकोटिकं क्षेत्रमेव हि योगवर्गः\Dn{} वर्गयोगस्य द्विगुणितसंवर्गस्य च योगोऽपि तदेव\Dn{} तद्यथा~— अधिकराशेर्वर्गोऽधिकराशितुल्यभुजाकोटिकं क्षेत्रम्\Dn{} न्यूनराशेर्वर्गो न्यूनराशितुल्यभुजाकोटिकं क्षेत्रम्\Dn{} राश्योः संवर्गो न्यूनराशितुल्यभुजकम् अधिकराशितुल्यकोटिकं क्षेत्रम्\Dn{} तस्मिन् पुनर्द्विगुणिते तथाविधं क्षेत्रद्वयं स्यात्\Dn{} एवमेतैश्चतुर्भिः क्षेत्रैर्योगतुल्यभुजाकोटिकं क्षेत्रं सम्पादयितुं शक्यम्\Dn{}}
\Row{\PrEn{G153}{149}Do it like this. First lay the square of the larger quantity on the ground, then lay the square of the smaller quantity with its northwest corner touching the larger square’s southeast corner. Next take one of the two product rectangles and lay it lengthwise from east to west, with its north side against the south side of the larger square and its east side against the west side of the smaller square. Its west side then lines up with the west side of the larger square, because it has the same length. So the two west sides together form the west side of the figure you are making. It equals the sum of the smaller and larger quantities, since the west side of the larger square equals the larger quantity and the west side of the product rectangle equals the smaller. The rectangle’s south side, in turn, lines up with the south side of the smaller square, because it has the same width. So their south sides together form the south side of the figure you are making. That, too, equals the sum of the quantities, since the south side of the product rectangle equals the larger quantity and the south side of the smaller square equals the smaller.}{तच्चैवं~— प्रथमं तेष्वधिकराशिवर्गात्मकं क्षेत्रं भूमौ विन्यस्य तस्याग्नेयकोणेन सम्बद्धवायव्यकोणं न्यूनराशिवर्गात्मकं क्षेत्रं विन्यस्येत्\Dn{} ततो राशिसंवर्गात्मकयोः क्षेत्रयोरेकमादायाधिकराशिवर्गक्षेत्रस्य दक्षिणपार्श्वेन संश्लिष्टोत्तरपार्श्वं न्यूनराशिवर्गक्षेत्रपश्चिमपार्श्वेन संश्लिष्टपूर्वपार्श्वं पूर्वापरायतं निदध्यात्\Dn{} तदा तस्य पश्चिमपार्श्वमधिकक्षेत्रपश्चिमपार्श्वेन समं भवति, तत्तुल्यायामत्वात्\Dn{} अतोऽनयोः क्षेत्रयोः पश्चिमपार्श्वयोर्योग एव हि सम्पद्यमानस्य क्षेत्रस्य पश्चिमभुजा\Dn{} सा च न्यूनाधिकराशियोगतुल्या, अधिकराशिक्षेत्रपश्चिमपार्श्वस्याधिकराशितुल्यत्वाद् राशिसंवर्गक्षेत्रपश्चिमपार्श्वस्य न्यूनराशितुल्यत्वाच्च\Dn{} \PrSa{G153}{149}तस्य दक्षिणपार्श्वं पुनर्न्यूनराशिक्षेत्रदक्षिणपार्श्वेन समं भवति, तत्तुल्यविस्तारत्वात्\Dn{} अतस्तयोर्दक्षिणपार्श्वयोर्योगः सम्पद्यमानस्य क्षेत्रस्य दक्षिणभुजा\Dn{} सापि राशियोगतुल्या, राशिसंवर्गक्षेत्रदक्षिणपार्श्वस्याधिकराशितुल्यत्वाद् न्यूनराशिक्षेत्रदक्षिणपार्श्वस्य न्यूनराशितुल्यत्वाच्च\Dn{}}
\Row{Now lay the second product rectangle lengthwise from south to north, with its south side against the north side of the smaller square and its west side against the east side of the larger square. Its east and north sides then line up, respectively, with the east side of the smaller square and the north side of the larger square. That is because it has the same width as the smaller square and the same length as the larger square. So the east and north sides of the figure you are making also come out equal to the sum of the quantities, just as before. That is how these four figures make the square of the sum of the two quantities.}{पुनर्द्वितीयं राशिसंवर्गक्षेत्रं न्यूनराशिक्षेत्रोत्तरपार्श्वेन संश्लिष्टदक्षिणपार्श्वमधिकराशिक्षेत्रपूर्वपार्श्वेन संश्लिष्टपश्चिमपार्श्वं दक्षिणोत्तरायतं विन्यस्येत्\Dn{} तदा तस्य पूर्वोत्तरे पार्श्वे क्रमेण न्यूनराशिक्षेत्रपूर्वपार्श्वेनाधिकराशिक्षेत्रोत्तरपार्श्वेन च समे भवतः\Dn{} न्यूनराशिक्षेत्रतुल्यविस्तारत्वाद् अधिकराशिक्षेत्रतुल्यायामत्वाच्च तस्य\Dn{} अतः सम्पाद्यमानस्य क्षेत्रस्य पूर्वोत्तरभुजे अपि पूर्ववद्राशियोगतुल्ये जाते\Dn{} एवमेतैश्चतुर्भिः क्षेत्रैः सम्पादितं राशियोगवर्गात्मकं क्षेत्रमेतज्जातम्\Dn{}}
\Row{Now subtract the sum of the squares from it, and you have removed both the smaller and the larger square. So the two product rectangles are left. Halve what is left and one of the two is taken away. What remains, then, is the figure representing the product of the two quantities, just as it should be.}{तस्मात्पुनर्वर्गयोगे विशोधिते न्यूनराशिक्षेत्रमधिकराशिक्षेत्रं च विशोधितं स्यात्\Dn{} अतस्तत्र राशिसंवर्गात्मके क्षेत्रे परिशिष्टे\Dn{} पुनरर्धीकृते तयोरेकमपनीतं स्यात्\Dn{} अतः शिष्टं राशिसंवर्गात्मकं क्षेत्रं भवतीति युक्तम्\DDn\,२३\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pG24}{24. Two factors from their product and their difference}{Verse 24}{Two factors from their product and their difference}{आर्या २४}{गुणकारद्वयानयनम्}
\Row{Now he gives a way to find two unknown quantities when their product and their difference are known:}{अथ राश्योः संवर्गेऽन्तरे च ज्ञातेऽज्ञातयोस्तयोरानयनोपायमाह~—}
\VerseA{\Lat{dvikṛtiguṇāt saṃvargād dvyantaravargeṇa saṃyutān mūlam\\\relax antarayuktaṃ hīnaṃ tad guṇakāradvayaṃ dalitam}Multiply the product by the square of 2, add the square of the difference between the two, and take the root. Add the difference, subtract the difference, and halve: those are the two factors.}{द्विकृतिगुणात् संवर्गाद् द्व्यन्तरवर्गेण संयुतान्मूलम्\Dn{}\\ अन्तरयुक्तं हीनं तद् गुणकारद्वयं दलितम्\DDn\,२४\DDn{}}
\Row{Multiply the product of the two quantities by the square of 2, that is, by 4, add the square of the difference between them, and take the square root. Set that root down twice. Add the difference to one copy, subtract it from the other, and halve both. The results are the two quantities. Half of the one with the difference added is the larger quantity. Half of the one with the difference subtracted is the smaller. That is what it means.}{इति\Dn{} द्वयोः कृत्या चतुर्भिर्गुणिताद् राश्योः संवर्गाद् द्वयो राश्योरन्तरस्य वर्गेण संयुताद् यन्मूलं तद् द्विष्ठम् अन्तरेण युक्तं हीनमर्धीकृतं च राशिद्वयं भवति\Dn{} युक्तस्यार्धमधिको राशिः\Dn{} हीनस्यार्धं न्यूनो राशिरित्यर्थः\Dn{}}
\Row{Now for the proof. If you multiply the product by the square of 2 and add the square of the difference between the quantities, you get the square of their sum. The preceding rule already showed that twice the product plus the sum of the squares gives the square of the sum. Now the sum of the squares is exactly twice the product plus the square of the difference between the quantities.}{अथ वासना~— द्विकृतिगुणे संवर्गे द्व्यन्तरवर्गेण संयुते राशियोगस्य वर्गो भवति\Dn{} तथाहि~— वर्गयोगसहितो द्विगुणितः संवर्गो योगवर्गो भवतीति पूर्वसूत्र एव प्रदर्शितम्\Dn{} वर्गयोगः पुनर्द्विगुणितस्य संवर्गस्य राश्यन्तरवर्गस्य च योग एव\Dn{}}
\Row{\PrEn{G154}{150}Here is why. To get the sum of the squares, you have to work out the two squares separately. So multiply the larger quantity by the larger quantity. And multiply the smaller quantity by the smaller quantity. When multiplying the larger quantity, split the larger quantity that serves as multiplier into two parts, one equal to the smaller quantity and the other to the difference between them. So the larger quantity is now to be multiplied by both the smaller quantity and the difference. Multiplying it by the smaller quantity gives just the product of the two quantities. So a third copy of the product must be added to the two we already have.}{तद्यथा~— वर्गयोगे हि सम्पादनीये राश्योर्वर्गौ पृथक् सम्पादनीयौ\Dn{} अतोऽधिकराशिरधिकराशिना गुणनीयः\Dn{} न्यूनो राशिर्न्यूनराशिना च गुणनीयः\Dn{} तत्राधिकराशौ गुण्यमाने गुणकारभूतस्याधिकराशेः खण्डनं कृत्वैकं खण्डं न्यूनराशितुल्यमन्यद् राश्यन्तरतुल्यं च कुर्यात्\Dn{} अतोऽधिकराशिः न्यूनराशिना राश्यन्तरेण च गुणनीयो जातः\Dn{} तत्र न्यूनराशिना गुणिते राश्योः संवर्ग एव स्यात्\Dn{} \PrSa{G154}{150}अतो द्विगुणिते संवर्गे तृतीयोऽपि संवर्गः क्षेप्यो जातः\Dn{}}
\Row{Now multiply the larger quantity by the difference. Split the larger quantity, this time the multiplicand, just as before. You now have to multiply both the smaller quantity and the difference by the difference. Multiplying the difference by itself gives the square of the difference. So the square of the difference must be added in as well.}{पुनरन्तरेणाधिकराशिर्गुणनीयः\Dn{} तत्र गुण्यमधिकराशिमपि पूर्ववदेव खण्डयेत्\Dn{} तथा सत्यन्तरेण न्यूनराशेरन्तरस्य च गुणनं कर्तव्यम्\Dn{} तत्रान्तरेणान्तरे गुणितेऽन्तरवर्ग एव स्यात्\Dn{} अतोऽन्तरवर्गोऽप्यत्र क्षेप्यो जातः\Dn{}}
\Row{You still have to multiply the smaller quantity by the difference. And to get the square of the smaller quantity, you also have to multiply it by itself. So in both cases the smaller quantity is the multiplicand. But in one case the multiplier is the difference, and in the other it is the smaller quantity. Since the multiplicand is the smaller quantity in both, multiply it by the sum of the two multipliers. Now their sum is exactly the larger quantity. For the smaller quantity plus the difference equals the larger. So the smaller quantity is now to be multiplied by the larger. And that makes a fourth copy of the product to add in.}{पुनरन्तरेण न्यूनराशिर्गुणनीयः\Dn{} न्यूनराशिवर्गसम्पादनार्थं न्यूनराशिना न्यूनराशिश्च गुणनीयः\Dn{} अत उभयत्रापि न्यूनराशिरेव गुण्यः\Dn{} गुणकारः पुनरेकत्रान्तरम्, अन्यत्र न्यूनराशिः\Dn{} अत उभयत्रापि न्यूनराशेरेव गुण्यत्वाद् गुणकारयोर्योगेन न्यूनराशिं गुणयेत्\Dn{} तद्योगश्चाधिकराशितुल्य एव\Dn{} अन्तरेण सहितस्य न्यूनराशेस्तत्तुल्यत्वात्\Dn{} अतोऽधिकराशिना न्यूनराशिर्गुणनीयो जातः\Dn{} एवं चतुर्थोऽपि संवर्गः क्षेप्यो जातः\Dn{}}
\Row{\Mk{mG24.31}{257}{257}{0}{0}So it is right that four copies of the product plus the difference give the square of the sum. Take its square root and you have the sum. Add the difference to the sum and you have twice the larger quantity. Halve that and you have the larger quantity. Subtract the difference from the sum and you have twice the smaller quantity. Halve that and you have the smaller quantity.}{अतः संवर्गचतुष्टयेऽन्तरसहिते योगवर्गो भवतीति युक्तम्\Dn{} तस्मिन् पुनर्मूलीकृते योगो भवति\Dn{} स पुनरन्तरेण युक्तो द्विगुणितोऽधिकराशिः स्यात्\Dn{} अतस्तस्मिन् दलितेऽधिकराशिर्भवति\Dn{} अन्तरेण हीनो द्विगुणितो न्यूनराशिः स्यात्\Dn{} अतस्तस्मिन् दलिते न्यूनराशिर्भवति\Dn{}}
\HeadD{A proof with five pieces}
\Row{You can show the proof with a figure as well. Here is how. When you multiply the product by the square of 2, you get four figures whose bases equal the smaller quantity and whose uprights equal the larger. The square of the difference is a figure whose base and upright equal the difference. Put these five figures together into a square by the principle shown in the proof of the rule beginning “Multiply the sum by 8 and by the common difference.” The result is a figure whose base and upright both equal the sum of the quantities. Its square root is the sum of the quantities. The rest is as before.}{अत्र वासना क्षेत्रेऽपि प्रदर्शयितुं शक्या\Dn{} तद्यथा~— द्विकृतिगुणिते संवर्गे न्यूनराशिभुजकानि अधिकराशिकोटिकानि चत्वारि क्षेत्राणि भवन्ति\Dn{} अन्तरवर्गश्चान्तरतुल्यभुजाकोटिकं क्षेत्रम्\Dn{} एवमेतैः पञ्चभिः क्षेत्रैः ‘गच्छोऽष्टोत्तरगुणितादि’त्यादिसूत्रवासनायां प्रदर्शितेन न्यायेन चतुरश्रं क्षेत्रं सम्पादयेत्\Dn{} अतस्तद् राशियोगतुल्यभुजाकोटिकं क्षेत्रं स्यात्\Dn{} तस्य मूलं राशियोगः\Dn{} शेषं पूर्ववत्\DDn\,२४\DDn{}}
\ifSan\else\par\needspace{260pt}\fi
\HeadC{pG25}{25. Interest on interest}{Verse 25}{Interest on interest}{आर्या २५}{मूलफलानयनम्}
\Row{Now he tells us how to find the interest on the capital:}{अथ मूलफलानयनोपायमाह~—}
\VerseA{\Lat{mūlaphalaṃ saphalaṃ kālamūlaguṇam ardhamūlakṛtiyuktam\\\relax mūlaṃ mūlārdhonaṃ kālahṛtaṃ syāt svamūlaphalam}\Mk{mG25.2}{258}{258}{0}{0}Take the interest on the capital together with the interest on this interest, multiply by the time and by the capital, add the square of half the capital, and take the root. Subtract half the capital and divide by the time: that is the interest on the capital.}{मूलफलं सफलं कालमूलगुणमर्धमूलकृतियुक्तम्\Dn{}\\ मूलं मूलार्धोनं कालहृतं स्यात् स्वमूलफलम्\DDn\,२५\DDn{}}
\Row{\PrEn{G155}{151}\Mk{mG25.3}{259}{259}{0}{0}The money, in paṇas or the like, that a lender gives a borrower is what we call “capital” here. The interest the borrower is to pay the lender on it each year or each month is the “interest on the capital.” Suppose you take the interest received in one year or month and lend it to someone at the same rate. The first interest, with whatever it earns after some years or months added to it, is what he calls the interest “together with the interest on this interest.” “Time” is the number of years or months that have passed. “Half the capital” means the capital divided in half.}{इति\Dn{} उत्तमर्णेनाधमर्णाय यत् पणादिकं द्रव्यं दीयते तदिह मूलमित्युच्यते\Dn{} तस्य संवत्सरे संवत्सरे मासि मासि या या वृद्धिरधमर्णेनोत्तमर्णाय देया सा मूलफलम्\Dn{} एकस्मिन् संवत्सरे मासे वा लब्धं मूलफलं कस्मैचित्तयैव वृद्ध्या दत्त्वा केषुचित्संवत्सरेषु मासेषु वा व्यतीतेषु तस्य यत्फलं लभ्यते तत्सहितं प्रथमफलं सफलमित्युक्तम्\Dn{} \PrSa{G155}{151}व्यतीतानां संवत्सराणां मासानां वा सङ्ख्या कालः\Dn{} अर्धमूलं मूलार्धम्\Dn{}}
\Row{Here is what he means. Multiply the interest on the capital, together with its own interest, by the time and by the capital, add the square of half the capital, and take the square root. Subtract half the capital from that root and divide by the time: that is the interest on the capital itself. In other words, it is just the interest on the capital, without that second interest. Notice what is known here: the capital, the interest on it with the second interest added, and the time. What we are finding is the interest on the capital alone.}{एतदुक्तं भवति—स्वफलेन सहितं मूलफलं कालेन च मूलेन च गुणितं मूलार्धस्य कृत्या युक्तं मूलीकुर्यात्\Dn{} तत्र लब्धं मूलं मूलार्धेनोनं कालेन हृतं स्वमूलफलं स्यात्\Dn{} द्वितीयफलेन रहितं मूलफलं स्वयमेव स्यादित्यर्थः\Dn{} अत्र मूले, द्वितीयफलसहिते मूलफले काले च ज्ञातेऽज्ञातस्य केवलस्य मूलफलस्यानयनं क्रियत इति द्रष्टव्यम्\Dn{}}
\HeadD{Why the square root works}
\Row{Here is the proof. Multiply the interest on the capital with its own interest added by the time and by the capital, then add the square of half the capital. You get the square of this sum: half the capital plus the interest on the capital multiplied by the time. To form the square of the sum of two quantities, one the interest on the capital multiplied by the time and the other half the capital, multiply the sum by itself. Split both the multiplier and the multiplicand into two parts, making one part in each the interest on the capital multiplied by the time and the other half the capital. So take the interest on the capital multiplied by the time and multiply it once by itself and once by half the capital. Half the capital, too, now has to be multiplied by those same two quantities. Add up the products and you get the square of this sum: half the capital plus the interest on the capital multiplied by the time.}{अत्रेयं वासना~— सफलं मूलफलं कालेन मूलेन च निहत्य तस्मिन् मूलार्धवर्गे क्षिप्ते कालगुणितस्य मूलफलस्य मूलार्धस्य च यो योगस्तस्य वर्गो भवति\Dn{} तथाहि~— कालगुणितमूलफलात्मकस्य राशेर्मूलार्धात्मकस्य राशेश्च योगस्य वर्गे सम्पाद्ये राशियोगो राशियोगेन गुणनीयः\Dn{} तत्र गुणकारराशिं गुण्यराशिं च खण्डयित्वोभयत्राप्येकं खण्डं कालगुणितमूलफलमपरं मूलार्धं च कुर्यात्\Dn{} तथा सति कालगुणितमूलफलं कालगुणितमूलफलेन मूलार्धेन च गुणनीयम्\Dn{} मूलार्धं च ताभ्यामेव गुणनीयं जातम्\Dn{} एवं गुणितानां तेषां योगः कालगुणितमूलफलस्य मूलार्धस्य च योगस्य वर्गो भवेत्\Dn{}}
\Row{This is exactly what we do here. How? I showed before that the sum of the four products is the square of the sum of the quantities. One product is the square of the interest on the capital after it has been multiplied by the time. Two are products of half the capital and the interest on the capital multiplied by the time. The other is the product of half the capital with itself. Of these four products, the first three together come from multiplying the interest on the capital together with its own interest by the time and by the capital.}{एतदेवात्रापि क्रियते\Dn{} कथम्\Dn{} चतुर्णां संवर्गाणां योगो राशियोगवर्ग इति प्राक् प्रदर्शितम्\Dn{} तत्र कालगुणितमूलफलवर्ग एकः संवर्गः\Dn{} कालगुणितमूलफलमूलार्धसंवर्गौ द्वौ\Dn{} मूलार्धसंवर्गोऽन्यः\Dn{} एवमेतेषु चतुर्षु संवर्गेष्वाद्यानां त्रयाणां संवर्गाणां योगः सफले मूलफले कालेन मूलेन च गुणिते स्यात्\Dn{}}
\Row{Multiply just the interest on the capital by the time and by the capital, and you get two copies of the product of half the capital and the interest on the capital multiplied by the time. How? Multiplying the interest on the capital by the time gives the interest on the capital multiplied by the time. If you then multiply that by half the capital and by 2, you plainly get the sum of the two copies of the product of half the capital and the interest on the capital multiplied by the time. So multiplying the interest on the capital already multiplied by the time by twice half the capital gives the sum of those two products as well. Twice half the capital is just the capital. That is why multiplying the interest on the capital by the time and then by the capital does indeed give the sum of the two copies of the product of half the capital and the interest on the capital multiplied by the time.}{तत्र मूलफले कालेन मूलेन च गुणिते कालगुणितमूलफलमूलार्धसंवर्गद्वयं स्यात्\Dn{} कथम्\Dn{} कालेन गुणिते मूलफले कालगुणितमूलफलं स्यात्\Dn{} तत्पुनर्यदि मूलार्धेन द्वाभ्यां च गुण्येत तदा कालगुणितमूलफलमूलार्धसंवर्गद्वययोगो भवेदिति स्पष्टम्\Dn{} अतः कालगुणितमूलफले द्वाभ्यां गुणितेन मूलार्धेन गुणितेऽपि तत्संवर्गद्वययोगः स्यात्\Dn{} द्वाभ्यां गुणितं मूलार्धं मूलमेव\Dn{} तस्मात् कालगुणिते मूलफले मूलेन गुणिते कालगुणितमूलफलमूलार्धसंवर्गद्वययोगो भवत्येव\Dn{}}
\HeadD{What the second interest gives}
\Row{\PrEn{G156}{152}If, on the other hand, you multiply the interest earned on the interest on the capital by the time and by the capital, you get the square of the interest on the capital after it has been multiplied by the time. You see, to square the interest on the capital after it has been multiplied by the time, you have to multiply that quantity by itself. Here, though, we take the multiplier and multiply it by the number of parts the capital would have to be divided into for the interest on the capital to be one part. We divide by the time and use the result as the multiplier instead. Now when you take that multiplier, the interest on the capital multiplied by the time, and multiply it by that number of parts, you get the capital multiplied by the time. It works like this: dividing the capital by that number gives the interest on the capital, since that interest is just that part of the capital. So multiplying the interest on the capital by that number gives you back the capital. That is why multiplying the interest on the capital first by the time and then by that number does indeed give the capital multiplied by the time.}{मूलफलस्य फले पुनः कालेन मूलेन च गुणिते कालगुणितमूलफलवर्गो भवति\Dn{} तथाहि~— कालगुणितमूलफलवर्गे हि सम्पादनीये कालगुणितमूलफलं कालगुणितमूलफलेन गुणनीयम्\Dn{} \PrSa{G156}{152}अत्र पुनर्मूलस्य यावतांशेन तुल्यं मूलफलं तया सङ्ख्यया गुणितः कालेन हृतश्च गुणकारराशिर्गुणकारत्वेन परिकल्पितः\Dn{} तस्य मूलस्य यावतांशेन तुल्यं मूलफलं तया सङ्ख्यया कालगुणिते मूलफले गुणिते कालगुणितमूलं स्यात्\Dn{} तच्चैवं~— तया सङ्ख्यया तावन्मूले हृते मूलफलं स्याद्, मूलतदंशत्वान्मूलफलस्य\Dn{} अतस्तया सङ्ख्यया मूलफले गुणिते मूलमपि स्यात्\Dn{} अतएव कालगुणिते मूलफले तया सङ्ख्यया गुणिते कालगुणितमूलं स्यादिति युक्तमेव\Dn{}}
\Row{Divide that by the time and you get the capital. And the capital is what he tells us to use as a multiplier when he says “by the capital.” So as multiplier here we use the multiplier we started with, after multiplying it by the number just mentioned and dividing it by the time. Now because the multiplier has been multiplied by that number and divided by the time, the multiplicand has to be divided by that number and multiplied by the time.}{तस्मिन् पुनः कालेन हृते मूलं भवेत्\Dn{} मूलं चात्र गुणकारत्वेनोक्तं मूलगुणमिति\Dn{} तस्मात् पूर्वोक्तया सङ्ख्यया गुणितः कालेन हृतश्च गुणकारराशिरत्र गुणकारत्वेन परिकल्पितः\Dn{} एवं गुणकारस्य तया सङ्ख्यया गुणितत्वात् कालेन हृतत्वाच्च गुण्यो राशिस्तया सङ्ख्यया हर्तव्यः कालेन गुणनीयश्च संवृत्तः\Dn{}}
\Row{\Mk{mG25.44}{0}{0}{76}{76}First divide the multiplicand, the interest on the capital multiplied by the time, by the number we just spoke of. This gives the interest earned on the interest on the capital. You see, dividing the interest on the capital by that number gives the interest it earns in a single period. That interest is the same fraction of the interest on the capital as the interest on the capital is of the capital. That is why I said that the interest rate is the same in both cases. So divide the interest on the capital, already multiplied by the time, by that number, and you get what it earns in one period multiplied by the time. Here it is the amount multiplied by the time that counts as the interest on the interest on the capital, because it is for several periods. So the interest on the capital multiplied by the time and divided by the number just mentioned is precisely the interest earned on the original interest.}{तत्र कालगुणितमूलफलात्मके गुण्यराशौ पूर्वोक्तया सङ्ख्यया हृते मूलफलस्य फलं स्यात्\Dn{} तथाहि~— मूलफले तावत् तया सङ्ख्यया हृते मूलफलस्यैककालसम्बन्धि फलं स्यात्\Dn{} मूलस्य यावतांशेन तुल्यं मूलफलं मूलफलस्यापि तावतांशेन तुल्यत्वात् तत्फलस्य\Dn{} अतएवोभयत्रापि वृद्धेरैकरूप्यमुक्तम्\Dn{} अतः कालगुणिते मूलफले तया सङ्ख्यया हृते कालगुणितं तत्फलं स्यात्\Dn{} कालगुणितं चात्र मूलफलस्य फलं, तस्य बहुकालसम्बन्धित्वात्\Dn{} अतः पूर्वोक्तया सङ्ख्यया हृतं कालगुणितं मूलफलमेव मूलफलस्य फलम्\Dn{}}
\Row{Multiply that by the time again and you have the multiplicand. Multiply it by the capital as multiplier and you do indeed get the square of the interest on the capital after it has been multiplied by the time. So multiplying the interest on the capital by the time and by the capital gives the sum of the two products of half the capital and the interest on the capital multiplied by the time. Multiplying the interest earned on that interest by the time and by the capital gives the square of the interest on the capital after it has been multiplied by the time. So if you add the interest on the capital and the interest it has earned and multiply by the time and by the capital, you get two copies of the product of half the capital and the interest on the capital multiplied by the time, plus the square of the interest on the capital after it has been multiplied by the time. Add the square of half the capital and you have the sum of the four products I spoke of before. And I showed earlier that this is precisely the square of one sum: half the capital plus the interest on the capital multiplied by the time.}{तस्मिन् पुनः कालेन गुणिते गुण्यो राशिः स्यात्\Dn{} तस्मिन् पुनर्मूलेन गुणकारेण गुणिते कालगुणितमूलफलस्य वर्गो भवतीति युक्तमेव\Dn{} तदेवं मूलफले कालेन मूलेन च गुणिते कालगुणितमूलफलमूलार्धसंवर्गद्वययोगो भवति\Dn{} मूलफलस्य फले कालेन मूलेन च गुणिते कालगुणितमूलफलवर्गो भवति\Dn{} अतो मूलफलतत्फलयोगे कालेन मूलेन च गुणिते कालगुणितमूलफलमूलार्धसंवर्गद्वयस्य कालगुणितमूलफलवर्गस्य च यो योगो भवति\Dn{} तस्मिन् पुनर्मूलार्धवर्गे क्षिप्ते पूर्वोक्तानां चतुर्णां संवर्गाणां योगः स्यात्\Dn{} स च कालगुणितमूलफलमूलार्धयोगवर्ग एवेति प्राक् प्रदर्शितम्\Dn{}}
\Row{\PrEn{G157}{153}So its square root is half the capital plus the interest on the capital multiplied by the time. Take away half the capital and what is left is the interest on the capital multiplied by the time. Divide that, in turn, by the time and you get the interest on the capital. So the calculation is right.}{अतस्तस्य मूलं कालगुणितमूलफलमूलार्धयोगः\Dn{} तस्माद् मूलार्धेऽपनीते शिष्टं कालगुणितमूलफलम्\Dn{} तस्मिन् पुनः कालेन हृते मूलफलं स्यात्\Dn{} \PrSa{G157}{153}इति युक्तमेवेदं गणितम्\Dn{}}
\HeadD{When other amounts are known}
\Row{\Mk{mG25.62}{0}{0}{77}{77}Here we have been given a way to find the interest on the capital when we know the sum of that interest and the interest it earns, as well as the capital and the time. But we can also find the interest on the capital if we know the sum of the capital and its interest, the interest earned by that interest, and the time. Here is how to do it. Multiply the sum of the capital and its interest by the time and by the interest earned on the interest on the capital. Add the square of half that second interest and take the square root. Subtract half the second interest and divide what is left by the time. The result is the interest on the capital.}{अत्र हि मूलफलतत्फलयोर्योगे मूले काले च ज्ञाते मूलफलानयनोपायः कथितः\Dn{} यदा पुनर्मूलमूलफलयोर्योगो मूलफलस्य फलं कालश्च ज्ञायते तदापि मूलफलमानेतुं शक्यत एव\Dn{} तत्रेत्थं प्रक्रिया~— मूलमूलफलयोर्योगं कालेन मूलफलस्य फलेन च निहत्य तस्मिन् मूलफलफलस्यार्धस्य वर्गं प्रक्षिप्य मूलीकुर्यात्\Dn{} तस्मात् मूलफलफलस्यार्धं विशोध्य शिष्टं कालेन हरेत् तन्मूलफलं स्यात्\Dn{}}
\Row{Here, when you multiply the sum of the capital and its interest by the time and by the second interest, and add the square of half the second interest, you get the square of this sum: half the second interest plus the interest on the capital multiplied by the time. Multiplying the sum of the capital and its interest by the time and by the second interest gives two copies of the product of half the second interest and the interest on the capital multiplied by the time, plus the square of the interest on the capital after it has been multiplied by the time. Adding the square of half the second interest gives the sum of all four products. You can see the proof by the same principle as before. So subtract half the second interest from the square root and divide what is left by the time: that gives the interest on the capital. Here is a verse for this:}{अत्र मूलमूलफलयोगं कालेन द्वितीयफलेन च निहत्य तस्मिन् द्वितीयफलार्धस्य वर्गे क्षिप्ते कालगुणितमूलफलद्वितीयफलार्धयोगवर्गो भवति\Dn{} तत्र मूलमूलफलयोगे कालेन द्वितीयफलेन च निहते कालगुणितमूलफलद्वितीयफलार्धसंवर्गद्वयस्य कालगुणितमूलफलवर्गस्य च योगः स्यात्\Dn{} तस्मिन् द्वितीयफलार्धस्य वर्गे क्षिप्ते चतुर्णां संवर्गाणां योगः स्यात्\Dn{} अत्रोपपत्तिः पूर्वोक्तन्यायेन द्रष्टव्या\Dn{} अतस्तन्मूलाद् द्वितीयफलार्धं विशोध्य शिष्टे कालेन हृते मूलफलं स्यात्\Dn{} अत्रायं श्लोकः~—}
\Row{\Mk{mG25.72}{260}{260}{0}{0}Multiply the capital with its interest by the time and by the second interest. Add a quarter of the square of the second interest and take the square root. Subtract half the second interest and divide by the time: that is the interest on the capital.}{“सफलपदं कालगुणं प्रफलघ्नं प्रफलवर्गपादयुतम्\Dn{}\\ मूलं प्रफलार्धोनं कालहृतं भवति मूलफलम्\DDn{}” इति\DDn\,२५\DDn{}}
\ifSan\else\par\needspace{224pt}\fi
\HeadC{pG26}{26. The rule of three}{Verse 26}{The rule of three}{आर्या २६}{त्रैराशिकम्}
\Row{Now he tells us how to find the fruit of the wish by the rule of three:}{अथ त्रैराशिकेनेच्छाफलानयनोपायमाह~—}
\VerseA{\Lat{trairāśikaphalarāśiṃ tam athecchārāśinā hataṃ kṛtvā\\\relax labdhaṃ pramāṇabhajitaṃ tasmād icchāphalam idaṃ syāt}In the rule of three, multiply the fruit by the wish and divide what you get by the measure. That is the fruit of the wish.}{त्रैराशिकफलराशिं तमथेच्छाराशिना हतं कृत्वा\Dn{}\\ लब्धं प्रमाणभजितं तस्मादिच्छाफलमिदं स्यात्\DDn\,२६\DDn{}}
\Row{\Mk{mG26.3}{261}{262}{0}{0}The rule of three is a calculation you do with three quantities: the wish, the fruit, and the measure. In it you multiply the fruit by the wish and divide by the measure. What you get is the fruit of the wish. This calculation is useful when you know how many go with this quantity and you want to know how many go with that one. For example, you know that the Sun makes 576 revolutions in 210,389 days elapsed, and you want to know how many revolutions it makes in a number of days elapsed that you choose. Here the measure is 210,389, the fruit is 576, and the wish is the number of days elapsed you have chosen.}{इति\Dn{} इच्छाफलप्रमाणैस्त्रिभी राशिभिः साध्यं गणितं त्रैराशिकम्\Dn{} तत्र यः फलराशिस्तमिच्छाराशिना हत्वा प्रमाणराशिना विभज्य तस्माद् यल्लब्धमिदमिच्छाफलं स्यात्\Dn{} एतत्सम्बन्धिन एतावन्त इति ज्ञाते एतत्सम्बन्धिनः कियन्त इत्यस्यां जिज्ञासायाम् अस्य गणितस्योपयोगः\Dn{} यथा~— धीजगन्नूपुराहर्गणसम्बन्धिनो रविभगणास्तत्समसंख्या इति ज्ञातेऽभीष्टाहर्गणसम्बन्धिनः कियन्त इत्यादिका जिज्ञासा\Dn{} तत्र धीजगन्नूपुरस्थानीयः प्रमाणराशिः, तत्समस्थानीयः फलराशिः, अभीष्टाहर्गणस्थानीय इच्छाराशिः\Dn{}}
\Row{\PrEn{G158}{154}Here is the proof. We already know that the Sun makes 576 revolutions in 210,389 days elapsed. So we can infer that in a portion of the chosen number of days equal to 210,389 the Sun makes 576 revolutions, since both quantities are of the same kind. Likewise, in every case where the wish is equal to the measure, the fruit of the wish is equal to the fruit. If the wish equals twice the measure, we can also infer that the fruit of the wish equals twice the fruit. By the same principle, whatever number times the measure equals the wish, that same number times the fruit equals the fruit of the wish. You get that number by dividing the wish by the measure. Multiply the fruit by that number and you have the fruit of the wish.}{इयमत्रोपपत्तिः~— धीजगन्नूपुरसंख्येऽहर्गणे तत्समसंख्यो रविभगण इति प्रागेवावगतम्\Dn{} \PrSa{G158}{154}अतोऽभीष्टाहर्गणेऽपि धीजगन्नूपुरतुल्यस्यांशस्य तत्समसंख्यो रविभगण इत्यनुमातुं शक्यते, समानजातीयत्वादुभयोः\Dn{} एवं सर्वत्रापीच्छाराशौ प्रमाणराशितुल्ये फलराशितुल्यमिच्छाफलम्\Dn{} तत्र यदि द्विगुणितेन प्रमाणराशिना तुल्य इच्छाराशिः तदा द्विगुणितेन फलराशिना तुल्यमिच्छाफलमित्यप्यनुमेयम्\Dn{} अनेनैव न्यायेन यया संख्यया गुणितेन प्रमाणराशिना तुल्य इच्छाराशिस्तया संख्यया गुणितेन फलराशिना तुल्यमिच्छाफलमिति स्थितम्\Dn{} सा च संख्या प्रमाणराशिनेच्छाराशौ विभक्ते स्यात्\Dn{} तया पुनः फलराशौ गुणिते इच्छाफलं स्यात्\Dn{}}
\Row{So in every case you can divide the wish by the measure and multiply the fruit by the quotient to get the fruit of the wish. That is exactly what we do here too. The only difference is that the division by the measure, which was to be done first, is done last, since it makes no difference to the result. That is why he tells us to multiply by the wish itself and then divide by the measure.}{अतः सर्वत्रापि प्रमाणेनेच्छां विभज्य तेन फले गुणिते इच्छाफलं स्यात्\Dn{} एतदेवात्रापि क्रियते\Dn{} तत्र यत् प्रथमं प्रमाणेनेच्छाया हरणं कर्तव्यं तदत्र पश्चात्क्रियते, तथा कृतेऽपि फलवैषम्याभावाद्, इत्येतावानेव विशेषः\Dn{} अत एव केवलेनैवेच्छाराशिना गुणनं पश्चात् प्रमाणराशिना हरणं चोक्तम्\Dn{}}
\HeadD{When the wish is smaller}
\Row{If the wish is smaller than the measure, divide the measure by the wish and divide the fruit by the quotient. That gives the fruit of the wish. You see, here too, if the wish equals the measure, the fruit of the wish equals the fruit. If the wish equals half the measure, the fruit of the wish equals half the fruit. If the wish equals a third of the measure, the fruit of the wish equals a third of the fruit. So in every case, whatever fraction of the measure the wish equals, the fruit of the wish equals the same fraction of the fruit. The number of parts that gives you that fraction comes from dividing the measure by the wish. Divide the fruit by that number and you have the fruit of the wish. So it is right that in every case you can divide the measure by the wish and then divide the fruit by that quotient to get the fruit of the wish.}{यत्र पुनः प्रमाणराशेर्न्यून इच्छाराशिः तत्रेच्छाराशिना प्रमाणराशिं विभज्य तेन फलराशौ विभक्ते इच्छाफलं स्यात्\Dn{} तथाहि~— अत्रापि प्रमाणतुल्यायामिच्छायां फलतुल्यमिच्छाफलम्\Dn{} यदा पुनः प्रमाणार्धतुल्येच्छा तदा फलार्धतुल्यमिच्छाफलम्\Dn{} प्रमाणत्र्यंशतुल्यायामिच्छायां फलत्र्यंशतुल्यमिच्छाफलम्\Dn{} एवं सर्वत्रापि प्रमाणस्य यावतांशेन तुल्येच्छा फलस्यापि तावतांशेन तुल्यमिच्छाफलम्\Dn{} सा च संख्येच्छया प्रमाणे विभक्ते स्यात्\Dn{} तया पुनः फले विभक्ते इच्छाफलं स्यात्\Dn{} अतः सर्वत्रापीच्छया प्रमाणं विभज्य तेन फले विभक्ते इच्छाफलं स्यादिति युक्तम्\Dn{}}
\Row{Now suppose you skip dividing the measure by the wish and simply divide the fruit by the measure as it stands. You then have to multiply that result by the wish. How so? If the divisor is larger, the quotient is smaller. Here the divisor is larger by a factor equal to the wish, because we have not divided it by the wish. So the fruit divided by this larger divisor is just the quotient you would otherwise have got, divided by the wish. So you have to multiply it by the wish.}{तत्र यदिच्छया प्रमाणस्य हरणं कर्तव्यं तदकृत्वा केवलेनैव प्रमाणेन फले विभक्ते तत्फलमिच्छया पुनर्गुणनीयं भवति\Dn{} कथम्\Dn{} हारकस्य महत्त्वे फलस्य न्यूनत्वं भवति\Dn{} इच्छया हरणाभावेनेच्छया गुणितत्वमत्र हारकस्य महत्त्वम्\Dn{} अतस्तेन हृतं फलमिच्छया हृतेन फलेन तुल्यमेव भवति\Dn{} अतस्तदिच्छया गुणनीयं जातम्\Dn{}}
\Row{\PrEn{G159}{155}Divide the fruit by the measure and multiply by the wish, then, and you get the fruit of the wish. You can do the division by the measure afterward too. That is why he tells us here to multiply the fruit by the wish and then divide by the measure. So either way, it is right that multiplying the fruit by the wish and dividing by the measure gives the fruit of the wish. There is no rule that the first approach is only for a wish greater than the measure and the other only for one smaller than the measure. Either proof can be used in either case. Or you can divide the fruit by the measure and multiply the wish by the quotient, or divide the measure by the fruit and divide the wish by that quotient: both give the fruit of the wish. You can see the proof here too from the principle already given. However you do it, the product of the wish and the fruit is to be divided by the measure.}{अतः प्रमाणेन फलं विभज्येच्छया गुणिते इच्छाफलं स्यात्\Dn{} तत्र प्रमाणेन हरणं पश्चादपि कर्तुं शक्यम्\Dn{} अत एवेच्छया फलं निहत्य प्रमाणेन हरणमत्रोक्तम्\Dn{} एवमुभयथापीच्छया फले हते प्रमाणेन विभक्ते इच्छाफलं भवतीति युक्तम्\Dn{} अत्र प्रमाणादधिकायामिच्छायां प्रथमोक्तः प्रकारः, न्यूनायामपर इति नियमो नास्ति\Dn{} \PrSa{G159}{155}उभयत्राप्युभयथा वासना द्रष्टव्या\Dn{} अथवा प्रमाणेन पुनः फलं विभज्य तेनेच्छायां गुणितायां फलेन प्रमाणं विभज्य तेनेच्छायां विभक्तायां चेच्छाफलं स्यात्\Dn{} अत्रापि वासना पूर्वोक्तन्यायेन द्रष्टव्या\Dn{} सर्वथापीच्छाफलयोर्घातः प्रमाणेन हर्तव्यो भवति\Dn{}}
\HeadD{The inverse rule of three}
\Row{\Mk{mG26.43}{263}{263}{0}{0}But when the fruit falls as the wish rises, or rises as the wish falls, you have to use the inverse rule of three. As the verse says:}{यत्र पुनरिच्छाया वृद्धौ फलस्य ह्रास इच्छाया ह्रासे वा फलस्य वृद्धिस्तत्र व्यस्तत्रैराशिकं कर्तव्यम्\Dn{} तथाचोक्तम्~—}
\VerseQ{Where a rise in the wish brings a fall in the fruit, and a fall in the wish brings a greater fruit, those who know the subject should use the inverse rule of three.}{“इच्छावृद्धौ फलह्रास इच्छाह्रासेऽधिकं फलम्\Dn{}\\ यत्र तत्र हि कर्तव्यं व्यस्तत्रैराशिकं बुधैः\DDn{}”}
\Row{The method, too, has been given:}{इति\Dn{} तत्प्रकारश्चोक्तः~—}
\VerseQ{\Mk{mG26.48}{0}{0}{78}{78}A person who knows how should multiply the fruit by the measure and divide by the wish. This is what a discerning person should recognize as the inverse rule of three in every such case.}{“प्रमाणेन फलं हत्वा विभजेदिच्छया बुधः\Dn{}\\ व्यस्तत्रैराशिकं ह्येतत् ज्ञेयं सर्वत्र धीमता\DDn{}”}
\Row{Here is the proof. Here too, when the wish equals the measure, the fruit of the wish equals the fruit. If the wish equals half the measure, the fruit of the wish equals twice the fruit, because the fruit rises in proportion as the wish falls. By the same principle, whatever part of the measure the wish equals, the fruit of the wish is the fruit multiplied by that number of parts. You get that number by dividing the measure by the wish. So divide the measure by the wish and multiply the fruit by the quotient to get the fruit of the wish. That is exactly what we do here too. The only difference is that the division by the wish is done last.}{इति\Dn{} अत्रेयं वासना~— अत्रापि प्रमाणतुल्यायामिच्छायां फलतुल्यमेवेच्छाफलम्\Dn{} यदि पुनः प्रमाणार्धतुल्येच्छा तदा द्विगुणितेन फलेन तुल्यमिच्छाफलम् इच्छाह्रासानुसारेण तत्फलस्य वृद्धेः\Dn{} अनेनैव न्यायेन प्रमाणस्य यावतांशेन तुल्येच्छा तद्गुणितेन फलेन तुल्यमिच्छाफलमिति गम्यते\Dn{} सा च संख्येच्छया प्रमाणे विभक्ते स्यात्\Dn{} तस्मादिच्छया प्रमाणं विभज्य तेन फले गुणिते इच्छाफलं स्यात्\Dn{} अत्राप्येतदेव क्रियते\Dn{} इच्छया हरणं पश्चात्क्रियत इत्येव विशेषः\Dn{}}
\Row{If the wish is greater than the measure, divide the wish by the measure and divide the fruit by the quotient. That gives the fruit of the wish. You see, here too, when the wish equals the measure, the fruit of the wish equals the fruit. When the wish equals twice the measure, the fruit of the wish equals half the fruit, because the fruit falls when the wish rises. So whatever number times the measure equals the wish, the fruit of the wish equals the fruit divided by that number. You get that number by dividing the wish by the measure. So it is right to divide the wish by the measure and then divide the fruit by that quotient to get the fruit of the wish.}{यदा पुनः प्रमाणादधिकेच्छा तदा प्रमाणेनेच्छां विभज्य तत्फलेन फलं विभजेत्\Dn{} तदेच्छाफलं स्यात्\Dn{} तथाहि~— अत्रापि प्रमाणतुल्यायामिच्छायां फलतुल्यमिच्छाफलम्\Dn{} यदा पुनर्द्विगुणितेन प्रमाणेन तुल्येच्छा तदा फलार्धतुल्यमिच्छाफलम्, इच्छावृद्धौ फलस्य ह्रासात्\Dn{} एवं यद्गुणितेन प्रमाणेन तुल्येच्छा फलस्य तावतांशेन तुल्यमेवेच्छाफलं भवति\Dn{} सा च संख्या प्रमाणेनेच्छायां विभक्तायां स्यात्\Dn{} अतः प्रमाणेनेच्छां विभज्य तत्फलेन फले विभक्ते इच्छाफलं स्यादिति युक्तम्\Dn{}}
\Row{\Mk{mG26.64}{264}{264}{0}{0}Here too, this is exactly what we do. But if you skip dividing the wish by the measure and divide the fruit by the wish, you must then multiply by the measure. The difference is that the multiplication by the measure is done first and the division by the wish afterward. Here too, there is no fixed rule about which of the two approaches to use. You should see that either proof can be applied in either case.}{अत्राप्येतदेव क्रियते\Dn{} तत्र यत् प्रमाणेनेच्छाया हरणं कर्तव्यं, तदकृत्वेच्छया फले विभक्ते पुनः प्रमाणेन गुणनं कार्यम्\Dn{} तत्र प्रथमं प्रमाणेन गुणनं क्रियते इच्छया हरणं पश्चात्क्रियत इति विशेषः\Dn{} अत्रापि प्रथमद्वितीययोः प्रकारयोर्नियमो न\Dn{} उभयत्राप्युभयथा वासना योजयितुं शक्येति द्रष्टव्यम्\Dn{}}
\Row{\PrEn{G160}{156}\Mk{mG26.69}{265}{266}{0}{0}All this I had a wealthy man of the Kauṣītakis write, when I was still young and he was in his middle years. My younger brother Śaṅkara, who was staying with him and teaching there, explained some of the reasoning to him in turn. As he was wealthy and free to do what he liked, the work was carried through. But now that he has gone to the world of the gods, I have begun this commentary in my old age as best I can, for that very reason: to set out the reasoning I have learned and also to explain how to carry out the rules that Bhāskara and others have interpreted differently.}{\PrSa{G160}{156}इतीदं प्रथमे वयस्येव वर्तमानेन मया द्वितीयवयसि स्थितेन कौषीतकिनाढ्येन कारितम्\Dn{} अत्र केषांचिद्युक्तयः पुनरस्मदनुजेन शङ्कराख्येन तत्समीपेऽध्यापयता वर्तमानेन तस्मै प्रतिपादिताः\Dn{} तस्याढ्यत्वात्स्वातन्त्र्याच्च तत्र व्यापारश्च निर्वृत्तः\Dn{} तस्मिन् स्वर्गते पुनरत एव मयाद्य प्रवयसा ज्ञाता युक्तीः प्रतिपादयितुं भास्करादिभिरन्यथाव्याख्यातानां कर्माण्यपि प्रतिपादयितुं यथाकथंचिदेव व्याख्यानमारब्धम्\DDn\,२६\DDn{}}
\ifSan\else\par\needspace{291pt}\fi
\HeadC{pG27}{27. Fractions}{Verse 27}{Fractions}{आर्या २७}{सवर्णनम्}
\Row{He has now explained the rule of three and the operation of squaring, each for its own kind of problem, shown a special kind of problem that the one and the other solve together, and made clear the principle common to both. He begins the next verse to show what changes when the wish and the other quantities have fractional parts:}{एवं त्रैराशिकं वर्गकर्म च तत्तद्विषयनिष्ठतया प्रतिपाद्य तत्परम्परयावगम्यं विषयविशेषं च प्रदर्श्य तयोः सामान्यन्यायं च प्रकाश्येच्छादीनां सांशत्वे यो विशेषस्तं प्रदर्शयितुमुत्तरसूत्रमारभते~—}
\VerseA{\Lat{chedāḥ parasparahatā bhavanti guṇakārabhāgahārāṇām\\\relax chedaguṇaṃ sacchedaṃ parasparaṃ tat savarṇatvam}The denominators of the multipliers and the divisor multiply crosswise. Numbers multiplied, together with their own denominators, by each other’s denominators are of one kind.}{छेदाः परस्परहता भवन्ति गुणकारभागहाराणाम्\Dn{}\\ छेदगुणं सच्छेदं परस्परं तत्सवर्णत्वम्\DDn\,२७\DDn{}}
\Row{The denominators of the three quantities, the multipliers and the divisor, “multiply crosswise” and drop out then and there. The word \emph{guṇakāra}, “multiplier,” takes in both the fruit and the wish, just as in “the two factors” and the like. That is also why he uses the plural. He means the two multipliers and the divisor. “Multiply crosswise”: the two multipliers’ denominators are multiplied by the divisor, and the divisor’s denominator is multiplied by the multipliers. Once you have done that, drop the denominators, because you have no further use for them. Then carry out the multiplication or division using just the multipliers and the divisor themselves.}{इति\Dn{} गुणकारभागहाराणां त्रयाणां छेदाः परस्परहतास्तत्रैव विलीयन्ते\Dn{} गुणकारशब्देनैव फलराशिरिच्छाराशिश्च गृह्येते ‘गुणकारद्वयमि’त्यादिवत्\Dn{} अत एव बहुत्वं च\Dn{} गुणकारयोर्भागहारस्य चेत्यर्थः\Dn{} परस्परहताः, गुणकारच्छेदौ भागहारहतौ भागहारच्छेदश्च गुणकारहतः\Dn{} एवं कृते ते छेदास्त्याज्या एव, तैः पुनः प्रयोजनाभावात्\Dn{} पुनस्तैर्गुणकारभागहारैरेव गुणनं हरणं वा कार्यम्\Dn{}}
\Row{\Mk{mG27.11}{0}{0}{79}{79}But wouldn’t that give more than three quantities? There would be two copies of the divisor’s denominator, one multiplied by each of these two multipliers, and the two multipliers’ denominators, each multiplied by the divisor. No, you dolt! By “multiply” he means taking a product. The divisor is the product of three things: the two multipliers’ denominators and the divisor you started with. The dividend is the product of the two multipliers and the divisor’s denominator. In other words, the dividend is the product of the multiplier and multiplicand multiplied by the divisor’s denominator. And the divisor is the original divisor multiplied by the product of the denominators of the multiplier and multiplicand. The point is that the divisor and the multipliers’ denominators are allies against a common enemy: they all go on the same side of the division. The dividend and the divisor’s denominator belong together because they are on the same side as each other.}{नन्वेवं त्रिभ्योऽतिरिक्ता राशयः स्युः, गुणकाराभ्यां चाभ्यां हतौ हारकच्छेदौ हारकेण हतौ गुणकारच्छेदौ च\Dn{} मन्द! मैवम्\Dn{} हननशब्देन संवर्गस्यैव विवक्षितत्वात्, गुणकारच्छेदयोर्हारकस्य चेति त्रयाणामाहतिर्हारकः गुणकारयोर्हारकच्छेदस्य च संवर्गो हार्य इति\Dn{} एतदुक्तं भवति~— गुणगुण्ययोर्घातो हारकच्छेदेन हत एव हार्यः\Dn{} हारकश्च गुणगुण्यच्छेदघातहतो हारक इति हारकस्य गुणकारच्छेदयोश्चैकारिमित्रतयैकत्रैवैदम्पर्यात् हार्यस्य हारकच्छेदस्य च एककोटित्वान्मिथः सम्बन्ध इति भावः\Dn{}}
\HeadD{Bringing fractions to one kind}
\Row{But when you need to bring two or more quantities to one kind, multiply each by the others’ denominators. It is not enough to multiply the number alone by the others’ denominators. Multiply its own denominator by them as well. Do the same with the other quantities, multiplying them crosswise, “together with their own denominators.” That is what it is to be “of one kind.” Once you do that, they will all be of one kind.}{यत्र पुनर्बहूनां द्वयोर्वा सवर्णना कार्या तद्वस्तु मिथश्छेदगुणं कार्यम्\Dn{} किन्तु न स्वयमेव छेदगुणं कार्यम्\Dn{} अपितु स्वच्छेदश्च छेदगुणः\Dn{} एवमन्येऽपि राशयः सच्छेदाः परस्परहताः कार्याः\Dn{} तदेतत्सवर्णत्वम्\Dn{} एवं कृते सति सर्वेषां सवर्णत्वं स्यात्\Dn{}}
\Row{\PrEn{G161}{157}\Mk{mG27.22}{267}{267}{0}{0}Here “together with their own denominators” shows that the denominator is subordinate to the numerator. It is the numerators that are primary. That confirms that in the earlier part, too, the words “multipliers” and “divisor” refer only to their numerators. For there too the denominators are not what is primary. Multiply the numerator of the divisor by either of the denominators of the multiplicand and multiplier, and then by the other: that is the divisor you use. Multiply the numerator of either the multiplicand or the multiplier by the divisor’s denominator, and the two numerators then serve as multiplicand and multiplier. That is all the denominators have to change in the numerators here.}{अत्र सच्छेदमिति छेदस्यांशे शेषत्वं द्योत्यते\Dn{} \PrSa{G161}{157}अंशराशीनां शेषित्वं च\Dn{} अत एव सिद्धं पूर्वत्रापि गुणकारहारकाणाम् अंशा एव स्वशब्देनोक्ता इति\Dn{} तत्रापि छेदस्याप्राधान्यात्\Dn{} हारकांशराशिर्गुणगुण्ययोरन्यतरच्छेदाहतः सन्नितरच्छेदेन च हतो हारकः\Dn{} गुण्यांशराशिर्वा गुणकारांशराशिर्वा हारकच्छेदेन हतो गुण्यो गुणकारश्च स्यातामित्येतावानेवांशेषु तत्र छेदैर्विशेष आधेयः\Dn{}}
\Row{\Mk{mG27.28}{268}{268}{0}{0}What, then, does \emph{varṇa}, “kind,” mean here? It is not a kind like that of cows, since particular numbers have no connection with such kinds. Nor does it mean letters of the alphabet. What \emph{varṇa} means here is indeed a kind. But it is a kind that applies to magnitudes. What feature, then, do several magnitudes share that sets them apart from all the others, so that we can recognize those that have it as belonging to a more specific kind?}{किं पुनरत्र वर्णशब्देनोच्यते\Dn{} न तावद् गोत्वादिजातिः, सङ्ख्याविशेषाणां तत्सम्बन्धाभावात्\Dn{} नाप्यक्षराणि च\Dn{} जातिरेवात्र वर्णशब्देनोच्यते\Dn{} सा च परिमाणेषु वर्तमाना\Dn{} परिमाणेषु कः पुनर्बहुष्वनुवृत्त इतरेभ्यो व्यावृत्तश्च गुणः, येन तत्सम्बन्धानाम् अपरसामान्यत्वं प्रतीयेत\Dn{}}
\Row{\Mk{mG27.34}{269}{269}{0}{0}Here is the answer. First of all, being a part is something all parts have in common. Still, parts too are reckoned larger or smaller, according to the size of what is measured out. The distinctions that result are without end. Take the parts you get by dividing any of the things being measured into two, the parts we call halves. All of them are of one kind. Thirds, on the other hand, are a different kind from halves. Being thirds sets them apart from halves, as well as from quarters and the other kinds. And being a third is something all thirds have in common. You can carry on in the same way with fifths and the rest, increasing the denominator by 1 each time, as far as you need to go. Since there is no end to the things you can count or to the numbers, there is no end to these kinds either. In Kerala these very kinds are called \emph{parṇa}, with the \emph{r} left out.}{उच्यते\Dn{} अंशेषु तावदंशत्वं सर्वत्र साधारणम्\Dn{} तथापि परिमेयाल्पत्वमहत्त्वानुरूपं तत्रापि महत्त्वमल्पत्वं चारोप्यते\Dn{} तद्वशाज्जायमाना भेदा अनन्ता एव\Dn{} तद्यथा~— परिमेयानां व्यक्तीनां ये द्व्यंशा अर्धशब्दवाच्याः ते सर्वेऽप्येकजातिकाः\Dn{} ये पुनस्त्र्यंशास्ते तदपेक्षयान्यजातिकाः\Dn{} त्र्यंशत्वेनैभ्यो व्यावृत्ताः चतुरंशादिभ्यश्च\Dn{} त्र्यंशत्वसामान्यं च स्वेषु सर्वेष्वनुवर्तते\Dn{} एवं क्रमेण पञ्चांशादयोऽप्येकोत्तरच्छेदाः यथापेक्षं कल्प्याः\Dn{} सङ्ख्येयानां सङ्ख्यानां चानन्त्यात् तेऽप्यनन्ता एव\Dn{} त एव केरलेषु लुप्तरेफेण पर्णशब्देन प्रयुज्यन्ते\Dn{}}
\HeadD{Settling two debts}
\Row{Suppose someone asks, “I owe him \Fr{2}{3} of a paṇa and he owes me \Fr{3}{5} of a paṇa. Which of us still has to pay the other, and how much?” You can answer only once you have brought the two amounts to one kind. Multiply the two parts counted in thirds by 5 and you have 10 parts. Multiply the three parts counted in fifths by 3 and you have 9 parts. The \Fr{2}{3} is larger because it comes to 10 parts. So subtract 9 from 10, and the person who owes \Fr{2}{3} still owes one part. What fraction of a unit is that part, and how is it that both sets of parts are of one kind? The product of the two denominators, 5 and 3, is the denominator of both. So in both cases the parts are each \Fr{1}{15} of the unit. He says “together with their own denominators” so that you know what kind they are.}{तत्र यदि कश्चित् पृच्छति पणत्र्यंशद्वितयं मयास्मै देयम् अनेन च मह्यं पणपञ्चांशत्रितयं देयं, तत आवयोः केन कस्मै कियदवशिष्टं देयमिति\Dn{} तत्र तौ राशी सवर्णयित्वैव तदुत्तरं देयमिति\Dn{} त्र्यंशद्वये पञ्चभिर्गुणिते दशांशाः स्युः\Dn{} पञ्चांशत्रितये त्रिभिर्गुणिते नवांशाश्च\Dn{} त्र्यंशद्वयमधिकं दशसङ्ख्यत्वात्\Dn{} तेन दशभ्यो नवके विशोधिते येन त्र्यंशद्वितयं देयं तेन देयोंशोऽवशिष्यते\Dn{} स रूपस्य कतिथोंऽशः, कथं वाप्युभयेषामंशानां सावर्ण्यम्\Dn{} तत्र छेदयोः पञ्चत्रिकयोर्घात उभयोश्छेदः\Dn{} तत उभये पञ्चदशांशा इति तेषां जातिज्ञानार्थं सच्छेदमित्युक्तम्\Dn{}}
\Row{But how do they become of one kind when each is multiplied by the other’s denominator? Divide each of the two thirds into five and you get five parts from each. The third part left over, by which that amount falls short of a whole unit, is exactly the same size. That gives five parts too. So in one unit there are 15 parts of that size. That is how you know that each is \Fr{1}{15} of a unit.}{कथं पुनरुभयोः परस्परं छेदगुणितयोः सवर्णत्वम्\Dn{} तत्र यौ त्र्यंशौ तयोः प्रत्येकं पञ्चधा विभक्तयोः पञ्चांशाः स्युः\Dn{} तत्तुल्य एवावशिष्टस्तृतीयो भागः येन तस्य राशे रूपान्न्यूनत्वम्\Dn{} तस्मिन्नपि पञ्चांशाः स्युः\Dn{} ततस्तादृशा अंशा एकस्मिन् रूपे पञ्चदश स्युः\Dn{} अतस्ते रूपस्य पञ्चदशांशा इति निर्णीयते\Dn{}}
\Row{\PrEn{G162}{158}Now take the three fifths in the other amount. Split each of them into three and you have three parts in each. The same goes for the other two fifths. That makes 15 smaller parts in all, from the full five fifths. So here too each part is \Fr{1}{15} of a unit. In the denominator of each, too, the product of the original two denominators gives the size of a part as \Fr{1}{15}. That is how we know their kind: these are parts of size \Fr{1}{15} of the unit. This is why it is right that the numerators are primary and the denominator subordinate. And that is why he says “multiplied, together with their own denominators, by each other’s denominators.”}{\PrSa{G162}{158}ये च पुनरन्यस्मिन् राशौ त्रयः पञ्चांशास्तेषु च प्रत्येकं त्रिधा विभक्तेषु प्रत्येकं त्रयस्त्रयोंऽशाः स्युः\Dn{} एवं शिष्टयोरपि\Dn{} एवं पञ्चांशेषु पञ्चस्वपि प्रभागाः सम्भूय पञ्चदश स्युः\Dn{} एवं तेऽपि रूपस्य पञ्चदशांशाः\Dn{} उभयोः छेदेऽपि पूर्वच्छेदद्वयघातः पञ्चदशांशः\Dn{} तेन हि तज्जातिरवगम्यते एते रूपस्य पञ्चदशांशा इति\Dn{} अत एवांशानां प्राधान्यं छेदस्याप्राधान्यं च युज्यत एव\Dn{} अत उक्तं छेदगुणं सच्छेदं परस्परमिति\DDn\,२७\DDn{}}
\ifSan\else\par\needspace{273pt}\fi
\HeadC{pG28}{28. Working backward}{Verse 28}{Working backward}{आर्या २८}{विपरीतकर्म}
\Row{In the calculation of the planets, Garga and others also give ways to work backward from mean positions and the like. To keep that work short, he shows how working backward differs from working forward. This makes for a shorter exposition: once you can get the reverse operation in each case by this principle, there is no need to give it separately:}{ग्रहगणिते पुनर्मध्यमादीनां विपरीतकर्माप्यभिधीयते गर्गादिभिः\Dn{} अतस्तल्लाघवाय विपरीतकर्मणीतरस्मात् भेदं प्रदर्शयति तेनोक्तिलाघवं स्यादिति तत्र तत्र विपरीतकर्मणोऽनेन न्यायेन सिद्धत्वात् तन्न पृथग् वक्तव्यमिति~—}
\VerseA{\Lat{guṇakārā bhāgaharā bhāgaharā ye bhavanti guṇakārāḥ\\\relax yaḥ kṣepaḥ so 'pacayo 'pacayaḥ kṣepaś ca viparīte}When you work backward, multipliers become divisors and divisors multipliers, what is added is subtracted, and what is subtracted is added.}{गुणकारा भागहरा भागहरा ये भवन्ति गुणकाराः\Dn{}\\ यः क्षेपः सोऽपचयोऽपचयः क्षेपश्च विपरीते\DDn\,२८\DDn{}}
\Row{\Mk{mG28.4}{270}{272}{0}{0}The purpose of working backward has been established in Mīmāṃsā too. In the chapter on the means of knowledge, Kumārila’s Vārttika establishes the authority of the branch of astronomy that deals with calculation. It says that in astronomy you learn the lunar days and asterisms by distinguishing the motions of the Moon, the Sun, and the others through the measure of their revolutions in a cycle, and that this knowledge is rooted in inference by calculation, handed on without a break. The \emph{Ajitā}, a commentary on it, explains the words “handed on without a break” like this:}{इति\Dn{} विपरीतकर्मणां प्रयोजनमपि मीमांसायां सिद्धम्\Dn{} ज्योतिःशास्त्रे युगपरिवृत्तिपरिमाणद्वारेण चन्द्रादित्यादिगतिविभागेन तिथिनक्षत्रज्ञानमविच्छिन्नसम्प्रदायगणितानुमानमूलमिति प्रमाणाध्याये गणितस्कन्धप्रामाण्यप्रतिपादकस्य वार्त्तिकस्य व्याख्यायामजितायाम् अविच्छिन्नसम्प्रदायपदं विवृण्वतैतदुक्तम्\Dn{}}
\Row{You check by perception itself that the Moon or another planet is in the particular place the calculation puts it. Once that connection is established, you pass on to someone else the sign provided by the calculation. That person, in turn, learns the connection from somebody whose word can be relied on, draws the inference, checks it against what they see, and passes it on to someone else. The handing on is never broken off, and that is why it can be relied on as a means of knowledge.}{गणितोन्नीतस्य चन्द्रादेर्देशविशेषान्वयस्य प्रत्यक्षेणैव संवादः\Dn{} ततो निश्चितान्वयस्य परस्मै गणितलिङ्गोपदेशः, ततस्तस्याप्तोपदेशावगतान्वयस्यानुमानं संवादः परस्मै चोपदेश इति संप्रदायाविच्छेदात् प्रामाण्यम्\Dn{}}
\Row{Elsewhere in the very same discussion he shows that working backward is needed to settle the matter: “Both, in turn, are grounded in a calculation: you work backward from the result of a calculation based on them, once that result agrees with another means of knowledge.” What he means is explained in the work called \emph{Vijayā}. The idea is this. First you are taught these two measures, of space and of time. You then calculate on that basis and see whether the result, an eclipse or the like, agrees with what you perceive or know by other means. Then, from that result that agrees with perception or another means of knowledge, you calculate backward to establish the true values of the measures of space and time that you were originally taught. That is what he meant by “work backward.” So it is established there too that you need to know how to work backward from eclipses and the like.}{तन्निर्णये विपरीतकर्मापेक्षान्यत्र तेनैव दर्शिता तस्मिन्नेवाधिकरणे\Dn{} मूलं चैतयोरेतन्मूलगणितफलेन मानान्तरसंवादिना परावृत्य गणितरूपम्\Dn{} विजयाख्ये तदभिप्रायश्चैवं दर्शितः\Dn{} अयमभिप्रायः~— प्रथममुपदेशत एतयोर्देशकालपरिमाणयोर्ज्ञानं, पुनस्तन्मूलं गणनं, ततस्तत्फलस्य ग्रहणादेः प्रत्यक्षादिना संवादः, ततस्तेन प्रत्यक्षादिना संवादिना फलेन पुनरुपदेशावगतदेशकालपरिमाणयोः प्रातिलोम्येन गणनां कृत्वा तत्त्वनिर्णयः\Dn{} तदुक्तं परावृत्येति\Dn{} तस्माद् ग्रहणादीनामपि विपरीतकर्म ज्ञेयमिति तत्रापि प्रसिद्धम्\Dn{}}
\HeadD{Testing the calculations against observation}
\Row{“And the like” is meant to include meetings of planets with one another or with asterisms, and risings, settings, and so on. The Jātaka also says:}{आदिशब्देन ग्रहाणां मिथो योगो ग्रहनक्षत्रयोगश्चोदयास्तमयादिकं च विवक्षितम्\Dn{} तथाच जातकेऽप्युक्तम्~—}
\VerseQ{\PrEn{G163}{159}\Mk{mG28.17}{273}{273}{0}{0}Every day one should calculate the planets three times, using the handbook that agrees with what is seen at meetings of planets, eclipses of the Sun and Moon, and disappearances in the Sun’s glare and retrograde motions of the five planets.}{\PrSa{G163}{159}“योगे ग्रहाणां ग्रहणेऽर्कसोमयो-\\ र्मौढ्ये तथा वक्रगतौ च पञ्चसु\Dn{}\\ दृष्टानुरूपं करणं यदन्वहं\\ तेन ग्रहेन्द्रान् गणयेत् त्रिवारकम्\DDn{}”}
\Row{The \emph{Jātakaraṇa} says the same thing:}{इति\Dn{} जातकरणेऽपि तथैवोक्तं~—}
\VerseQ{People should use the handbook that has been tested over and over on eclipses, meetings of planets, and the like to calculate and find the positions of the Sun and the others.}{“ग्रहणग्रहयोगादौ बहुशो यत् परीक्षितम्\Dn{}\\ करणं तेन सङ्गण्य ज्ञेयाः सूर्यादयो नृभिः\DDn{}”}
\Row{And the \emph{Parāśarahorā} puts it in general terms:}{इति\Dn{} पराशरहोरायां सामान्येनाप्युक्तं~—}
\VerseQ{Whenever any system of astronomy agrees in its calculations with what one sees …}{“यदा यश्चैव सिद्धान्तो गणिते दृक्समो भवेत्\Dn{}”}
\Row{So you have to determine the true positions of the planets by working backward from meetings of planets and the like that you have actually seen. That is why this is of such great use in the calculation of the planets.}{इति\Dn{} तस्मात् प्रत्यक्षोपलब्धग्रहयोगादिना विपरीतगणितेन ग्रहाणां स्फुटनिर्णयः कर्तव्य इत्यस्य ग्रहगणिते महानुपयोगः\DDn\,२८\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pG29}{29. Sums with one part missing}{Verse 29}{Sums with one part missing}{आर्या २९}{गच्छधनानयनम्}
\Row{Suppose someone setting a problem wants to ask about the sum of several quantities. He gives each subtotal separately, leaving out one quantity at a time, and asks what the sum of all of them is, or what the individual quantities are. To find them, he says:}{यदोद्देशकेन बहूनां राशीनां समुदाये प्रष्टव्ये तेष्वेकैकं विना तत्तदितरसमुदायं पृथक् पृथगुद्दिश्य एतेषां समुदायः कियान् पृथग्भूता वा राशयः कियन्त इति पृच्छति तदा तदानयनायाह~—}
\VerseA{\Lat{rāśyūnaṃ rāśyūnaṃ gacchadhanaṃ piṇḍitaṃ pṛthaktvena\\\relax vyekena padena hṛtaṃ sarvadhanaṃ tad bhavaty eva}Add up, one after the other, the sums from which one quantity at a time is missing, and divide by the number of terms less 1. That is the sum of them all.}{राश्यूनं राश्यूनं गच्छधनं पिण्डितं पृथक्त्वेन\Dn{}\\ व्येकेन पदेन हृतं सर्वधनं तद् भवत्येव\DDn\,२९\DDn{}}
\Row{\Mk{mG29.3}{274}{274}{0}{0}Here what is specified is the total divided by the number of terms less 1. This, too, reverses the way the problem is put, which is why it comes just after working backward. “Number of terms” here means the number of times a sum is stated: there are that many individual quantities, one in each term. In each question one quantity is left out, so in turn every quantity is left out exactly once.}{इति\Dn{} सर्वधनस्य व्येकपदहृतस्यात्रोद्दिष्टत्वाद् उद्देशकालापवैपरीत्यमेवास्यापीति विपरीतकर्मानन्तरमस्य सङ्गतिः\Dn{} यावत्कृत्वः समुदाय उद्दिष्टः तत्संख्येह पदशब्देनोच्यते, तावन्तः पृथग्भूता राशयस्तावत्सु पदेषु स्थिता इति\Dn{} तेषु प्रतिप्रश्नमेकैकस्य राशेः परित्यागात् पर्यायेण सर्वे राशयः सकृत्सकृत् परित्यक्ताः स्युः\Dn{}}
\Row{So the sum of the stated subtotals is less than the sum of all the quantities taken that many times, by exactly one copy of the total of all the quantities. So it is the total of all the quantities multiplied by the number of terms less 1 that equals the sum stated in the problem. Divide the sum of the stated subtotals by the number of terms less 1 and you get the total of all the quantities. Take a separate copy of that total for each subtraction and subtract the subtotal with one quantity missing. The remainder in each case is the value of that quantity. So it is established that you have to divide the sum of the stated subtotals by the number of terms less 1, not by the full number of terms. The \emph{eva} in “That is the sum of them all” rules out any shortfall or excess, and so hints at the reasoning itself.}{तेन तद् उद्दिष्टसमुदाययोगः सकलराशिसमुदाययोगात् तावत्कृत्वः कृतादेकगुणितेन सकलसमुदायेन न्यूनम् एव स्यात्\Dn{} तस्माद् व्येकपदगुणित एव सकलसमुदायः, तदुद्दिष्टसमुदायस्य तुल्यत्वात्\Dn{} तदुद्दिष्टसमुदाययोगे व्येकेन पदेन हृते सकलसमुदायः स्यात्\Dn{} तस्मात् पृथक्स्थितादेकैकोनराशिसमुदाये पृथक् पृथक् त्यक्ते शिष्टं तत्तद्राशिसंख्या च स्यादिति तत्समुदाययोगस्य व्येकेन पदेन हरणमेव युक्तं नतु सकलेन गच्छेनेति सिद्धम्\Dn{} एवकारेण न्यूनातिरेकव्यावर्तकेन युक्तिरेव सूचिता\DDn\,२९\DDn{}}
\ifSan\else\par\needspace{307pt}\fi
\HeadC{pG30}{30. Beads and coins}{Verse 30}{Beads and coins}{आर्या ३०}{गुलिकामूल्यम्}
\Row{\PrEn{G164}{160}\Mk{mG30.1}{275}{275}{0}{0}One person’s wealth consists of two quantities, in niṣkas and paṇas, say, and so does the other’s. The one with more of the large pieces has fewer of the small ones, the paṇas or the like. The other has fewer large pieces and more small ones. Yet their wealth is exactly equal. When you are given the quantities of the two kinds for both people and asked how many of the small pieces a single large piece is worth, he gives this way of finding its price:}{\PrSa{G164}{160}यस्य निष्कपणादिषु द्वौ राशी धनम् इतरस्य च तावेव द्वौ राशी\Dn{} यस्य महतां रूपाणाम् आधिक्यं तस्याल्पानां पणादीनां राशेर्न्यूनसंख्यत्वम्\Dn{} इतरस्य महतां समुदायस्याल्पत्वम् अल्पसमुदायसंख्याधिका\Dn{} उभयोरपि तुल्ये एव धने\Dn{} तयोर्द्वयोरपि भिन्नजातीयौ राशी उद्दिश्य तत्र महत्स्वैकैका व्यक्तिरल्पात् कियतोऽर्हतीति पृष्टे महदर्घज्ञानायाह~—}
\VerseA{\Lat{gulikāntareṇa vibhajed dvayoḥ puruṣayos tu rūpakaviśeṣam\\\relax labdhaṃ gulikāmūlyaṃ yady arthakṛtaṃ bhavati tulyam}\Mk{mG30.6}{276}{276}{0}{0}Divide the difference between the coins of two people by the difference between their beads. What comes out is the price of a bead, if what the two own is of equal worth.}{गुलिकान्तरेण विभजेद् द्वयोः पुरुषयोस्तु रूपकविशेषम्\Dn{}\\ लब्धं गुलिकामूल्यं यद्यर्थकृतं भवति तुल्यम्\DDn\,३०\DDn{}}
\Row{In each of the two kinds, the amount the two people have in common is worth exactly the same to both. As for the differences between what they each have, the excess on one side has to have the same value as the excess on the other. Otherwise their wealth would not be equal.}{इति\Dn{} उभयोरपि तत्तद्राश्योस्तुल्यांशस्य धनं सममेव\Dn{} यत् पुनर्द्वयोर्विवरं तयोर्विवरयोरपि द्वयोर्धनसाम्येन भाव्यम्\Dn{} अन्यथा विषमधनत्वापत्तेः\Dn{}}
\Row{Of these two excesses, it is the small pieces that must be more numerous. And there must be fewer of the large ones. So divide the larger number of small pieces by the smaller number of large pieces. The answer is how many small pieces a single large piece is worth. The proof is as simple as that.}{तत्र तयोरुभयोर्विवरयोरल्पस्यैव बहुसंख्यत्वं युक्तम्\Dn{} महतामल्पसंख्यत्वमेव युक्तम्\Dn{} तस्मान्महत्संख्ययाल्पयाल्पानां संख्या महती हर्तव्या\Dn{} तत्र यल्लब्धं तावतोऽल्पानर्हति महत्स्वेकैकमित्येतदुपपत्तिः सुगमैव\DDn\,३०\DDn{}}
\ifSan\else\par\needspace{291pt}\fi
\HeadC{pG31}{31. When two bodies meet}{Verse 31}{When two bodies meet}{आर्या ३१}{ग्रहयोगकालः}
\Row{\Mk{mG31.1}{277}{277}{0}{0}When two planets travel along the very same path, or move in opposite directions, their speed is always the same, but in minutes of arc it differs from one to the other. Given the distance between them and how fast each is moving, he tells us how to find when they met or when they will meet:}{ग्रहयोरेकमार्गेणैव गच्छतोर्भिन्नदिग्गतिकयोर्वा सर्वदैव जवस्तुल्यो लिप्ताभिर्मिथो भिन्नश्च\Dn{} तयोरन्तरालगतं प्रदेशं ज्ञात्वा गतिपरिमाणं च निर्णीय तयोर्योगः कदाभूद् भविष्यति वेत्येतज्ज्ञानोपायमाह~—}
\VerseA{\Lat{bhakte vilomavivare gatiyogenānulomavivarau dvau\\\relax gatyantareṇa bhaktau dviyogakālāv atītaiṣyau}When they go in opposite directions, divide the distance between them by the sum of their motions. When they go in the same direction, divide it by the difference of their motions. That is the time since the two met, or until they meet.}{भक्ते विलोमविवरे गतियोगेनानुलोमविवरौ द्वौ\Dn{}\\ गत्यन्तरेण भक्तौ द्वियोगकालावतीतैष्यौ\DDn\,३१\DDn{}}
\Row{If two planets are going in the same direction and the slower one is ahead, their meeting is still to come. If the faster one is ahead, it has already happened. When they are going in opposite directions, the meeting is still to come if they are heading toward each other. If they are heading away from each other, it has already happened.}{इति\Dn{} तत्र यद्येकदिक्कयोरल्पगतिः पुरस्सरः तदा भविष्यत्येव योगः\Dn{} यदा पुनः शीघ्रगतिः पुरस्सरः तदा गत एव\Dn{} परस्परं विलोमगतिकयोस्त्वाभिमुख्ये भविष्यत्येव योगः\Dn{} परस्परं पृष्ठगतत्वेऽतीत एव\Dn{}}
\Row{\Mk{mG31.9}{278}{278}{0}{0}Divide the distance between them by the sum of their motions if they are going in different directions, and by the difference of their motions if they are going in the same direction. What comes out is the interval, in days and smaller units, between the time you chose and the meeting. That too is easy to see, since the motions meant are those in one day. But the planets’ motions do not stay constant for long, so the interval calculated from the distance is the actual one only for planets whose meeting is close. That is why it says in the \emph{Mānasa}:}{तदन्तरं भिन्नदिक्कयोर्गतियोगेन हार्यम्\Dn{} समानदिक्कगतिकयोस्तु गत्यन्तरेण च\Dn{} तत्र इष्टकालस्य योगकालस्य चान्तरालवर्ती दिनादिकः कालो लभ्यते, दिनकालभवयोर्गत्योर्विवक्षितत्वादित्येतदपि सुगममेव\Dn{} तत्र ग्रहाणां पुनश्चिरं गतिसाम्यं न स्यादित्यासन्नयोगयोरेवान्तरेणानीतं दिनादिकं वास्तवं, स्यात्\Dn{} अत एवाह मानसे~—}
\VerseQ{When two planets are close together and the slower is ahead of the faster, the meeting is still to come; otherwise it has already happened.}{“ग्रहयोरन्तरे स्वल्पेऽनल्पभुक्तेः पुरस्सरः\Dn{}\\ यदाल्पगतिरेष्यः स्यात् तदा योगोऽन्यथा गतः\DDn{}}
\VerseQ{\PrEn{G165}{161}From the distance between the planets, find the days by using the sum of their motions if they go in different directions and the difference if they go in the same direction. With those days, make the two equal by proportion.}{\PrSa{G165}{161}युक्त्या भिन्नदिशोर्गत्योरन्तरेणैकदिक्कयोः\Dn{}\\ ग्रहान्तराद् दिनानि स्युस्तैः समावनुपाततः\DDn{}”}
\Row{You can also find by proportion where the two met or will meet. How? Multiply that time in days and smaller units by each planet’s daily motion. The meeting is at a point that far away. From where? From where the planet is at the time of the reckoning. So for each of them the meeting is that far from the place you start from, its own position.}{इति\Dn{} कस्मिन् देशे तयोः समागमोऽभूद् वा भविष्यति वेत्येतच्चानुपाततो ज्ञेयम्\Dn{} कथम्\Dn{} तं कालं दिनादिकं स्वस्वदिनगत्या हत्वा तावदन्तरे प्रदेशे योगः\Dn{} कुतः\Dn{} यस्मिन्नेतन्निरूपणकाले वर्तते\Dn{} एवमुभयोरपि तत्तदाधारभूतदेशात् तस्य तस्य स्वस्थानात् तावति देशे योगः\Dn{}}
\Row{Or else multiply the distance between the two by each one’s daily motion and divide by the difference or the sum of their motions. They meet that many yojanas, or minutes and smaller units, away. That is how you know how the time and place of equality go together for the two. The first way is shown by “With those days, make the two equal by proportion.” Use those days to make the two equal by proportion.}{यद्वा तदन्तरालदेशपरिमाणं स्वस्वभुक्त्या हत्वा गत्यन्तरेण गतियोगेन वा हरेत्\Dn{} तावद्योजनान्तरे कलाद्यन्तरिते वा देशे योग इति साम्यकालप्रदेशान्वयश्चोभयोर्ज्ञातव्यः\Dn{} तत्र पूर्वोक्तः पक्षः ‘तैः समावनुपातत’ इति प्रदर्शितः\Dn{} तैर्दिनैरनुपाततः समौ कार्यौ\Dn{}}
\Row{Take any point on their path as a reference and ask how far from it the two meet. The two are “equal” simply in that the distance from that point in yojanas is the same for both. This is a step to take only for planets, since for them there is a recognized starting point for reckoning position. On rivers, at sea, on land, and the like, no particular point is recognized as a reference in the same way. He leaves it unmentioned here because he is giving the general principle.}{तयोर्मार्गस्य यं कञ्चित् प्रदेशमवधित्वेनाङ्गीकृत्य ततःप्रभृति कियति दूरे तयोर्योग इति तदन्तरालगतयोजनासाम्यादेव तयोः समत्वं विवक्षितम्\Dn{} तत् पुनर्ग्रहयोरेव कार्यं, तत्र देशादेरवधित्वेन प्रसिद्धत्वात्\Dn{} न तथा नदीसमुद्रभूतलादिषु यः कश्चित् प्रदेशोऽवधित्वेन प्रसिद्ध इति सामान्यन्यायपरत्वादत्र तदनुक्तिः\DDn\,३१\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pG32}{32\9040\02333. The grinding}{Verses 32–33}{The grinding}{आर्याः ३२–३३}{कुट्टाकारः}
\Row{\Mk{mG32.1}{279}{279}{0}{0}Having shown all the kinds of mathematics familiar from everyday life and from the science, he gives two verses on a special calculation called the grinding, which is useful for inferring the motions of the planets:}{एवं लोकशास्त्रयोः प्रसिद्धं गणितजातं सकलं प्रदर्श्य ग्रहगत्यनुमानोपयोगि कुट्टाकाराख्यं गणितविशेषं कारिकाद्वयेनाह~—}
\VerseA{\Lat{adhikāgrabhāgahāraṃ chindyād ūnāgrabhāgahāreṇa\\\relax śeṣaparasparabhaktaṃ matiguṇam agrāntare kṣiptam}Divide the divisor with the greater remainder by the divisor with the smaller remainder. Divide what is left and the other by each other in turn. Multiply by the number thought of, and add this to the difference of the remainders.}{अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेण\Dn{}\\ शेषपरस्परभक्तं मतिगुणमग्रान्तरे क्षिप्तम्\DDn\,३२\DDn{}}
\VerseA{\Lat{adhaupariguṇitam antyayug ūnāgracchedabhājite śeṣam\\\relax adhikāgracchedaguṇaṃ dvicchedāgram adhikāgrayutam}Multiply the one below by the one above it and add the last. Divide by the divisor with the smaller remainder. Multiply what is left by the divisor with the greater remainder and add the greater remainder: that is the number that has the two divisors and the two remainders.}{अधउपरिगुणितमन्त्ययुगूनाग्रच्छेदभाजिते शेषम्\Dn{}\\ अधिकाग्रच्छेदगुणं द्विच्छेदाग्रमधिकाग्रयुतम्\DDn\,३३\DDn{}}
\Row{We will show how this works with an everyday example. When we explain the verse of the treatise that says “The meetings of the Sun and the Earth are civil days,” and so on, we will carry this rule over to the calculation of the planets in detail. Here we will show only the reasoning behind it. Suppose someone tells you what remainders a certain number leaves when divided by this number and by that one, and asks what number was divided. This rule shows how to find it:}{इति\Dn{} तदेतल्लौकिकोदाहरणद्वारास्माभिः प्रदर्श्यते\Dn{} यत् पुनः ‘क्षितिरवियोगाद् दिनकृदि’त्यादिसूत्रं शास्त्रान्तर्गतं तद्व्याख्याने पुनरस्य ग्रहगणितातिदेशो विस्तरेण करिष्यत इत्यत्रैतद्युक्तिमात्रमेव प्रदर्श्यते\Dn{} कस्मिंश्चिद् राशावनेन हृतेऽनेन चापहृतेऽयं चायं च शेषो योऽपहृतः स क इति केनचित् पृष्टे तदानयनोपायप्रदर्शनपरमिदं सूत्रम्\Dn{}}
\VerseQ{\Mk{mG32.8}{280}{281}{0}{0}Two bamboo poles are the same length. One is measured with a measure of 11 cubits and the other with one 8 cubits longer, and each has some left over.}{“द्वौ वंशौ तुल्यमानौ यौ तौ प्रमायावशेषितौ\Dn{}\\ ईशहस्तेन मानेन ततो वस्वधिकेन च\DDn{}}
\VerseQ{\PrEn{G166}{162}The remainders are 5 and 3. Tell me how many cubits long the poles are. Here 5 is the greater remainder and 3 is the smaller.}{\PrSa{G166}{162}पञ्चसंख्यस्त्रिसंख्यश्च कियद्धस्तौ च तौ वद\Dn{}\\ पञ्चकं ह्यधिकाग्रं स्यादिहोनाग्रं त्रिकं तथा\DDn{}”}
\Row{Here 11 is the divisor with the greater remainder, and 19 is the divisor with the smaller remainder. The “divisor with the smaller remainder” is the divisor whose remainder, what is left over, is smaller. The “divisor with the greater remainder” is the one that leaves the greater remainder when you divide by it.}{इति\Dn{} तत्रैकादशसंख्योऽधिकाग्रभागहारः\Dn{} एकोनविंशतिसंख्यश्चोनाग्रभागहारः\Dn{} ऊनमग्रं शेषो यस्य स ऊनाग्रो भागहारः\Dn{} येन हृतशिष्टमधिकं सोऽधिकाग्रभागहारः\Dn{}}
\Row{If the divisor with the greater remainder is greater than the divisor with the smaller remainder, divide the former by the latter. Only what is left is paired with the divisor with the smaller remainder for the reciprocal divisions. Now divide those two by each other in turn. First divide the divisor with the smaller remainder, which is now the larger of the two, by the divisor with the greater remainder that you have made smaller. Set down the quotient somewhere, and use what is left of the divisor with the smaller remainder to divide the other one as well. The number you made smaller is now greater than the remainder from the divisor with the smaller remainder, so you can divide it by that remainder. Set that quotient below the first as well. That is one round of dividing the two by each other. Or you can go on dividing them over and over.}{तत्र यद्यधिकाग्रभागहार ऊनाग्रभागहारादधिकः तदा तमधिकाग्रं भागहारमूनाग्रेण भागहारेण हृत्वा शिष्टमेव परस्परहरणे ऊनाग्रभागहारप्रतियोगि\Dn{} तयोः पुनः परस्परहरणं कार्यम्\Dn{} तेनाल्पीकृतेनाधिकाग्रभागहारेण ततोऽधिकमूनाग्रभागहारं प्रथमं हृत्वा तत्फलं च क्वचिद् विन्यस्य ऊनाग्रभागहारशेषेणान्यमपि हरेत्\Dn{} तस्याल्पीकृतस्य पुनरिदानीमूनाग्रशेषादधिकत्वाद्धरणयोग्यता\Dn{} तत्फलमपि तदधो विन्यस्येत्\Dn{} एवं सकृत् परस्परहरणम्\Dn{} एवं मुहुर्वा ह्रियताम्\Dn{}}
\HeadD{Choosing the number thought of}
\Row{\Mk{mG32.22}{0}{0}{80}{80}Take the divisions two at a time like this, and choose the number thought of only when what is left of the divisor with the greater remainder is the smaller of the two. Choose it when you see what it should be. If the divisor with the greater remainder is already the smaller one and a number happens to occur to someone even before the reciprocal divisions, they can choose it then and there. But what do you do with it once you have chosen it? Multiply what is left of the divisor with the greater remainder. Add that product to “the difference of the remainders,” that is, the difference between the two remainders given in the problem, and divide by the divisor with the smaller remainder as it now stands. The “number thought of” is just the number you multiply by to make that division leave zero.}{एवं द्विर्द्विर्हृत्वाधिकाग्रभागहारशेषेऽल्पे सत्येव मतिकल्पना कार्या\Dn{} तत्र यदा मनसि मतिः प्रतिभाति तदा मतिः कल्प्या\Dn{} यदि कस्यचित् कदाचित् परस्परहरणात् प्रागप्यधिकाग्रभागहारस्याल्पत्वे मतिः स्फुरेत्, तर्हि तत्रैव मतिः कल्प्या\Dn{} किं पुनः कल्पितया तया क्रियते\Dn{} अधिकाग्रभागहारशिष्टस्य गुणनम्\Dn{} यत् पुनर्मतिगुणमधिकाग्रभागहारशिष्टं तदग्रान्तरे अग्रयोरुभयोरन्तरे क्षिप्त्वाप्यूनाग्रभागहारेण हृते यथा शेषस्य शून्यता स्यात् तथा हरणं यया संख्ययाधिकाग्रभागहारशेषे गुणिते भवति सैव संख्या मतिशब्देनोच्यते\Dn{}}
\Row{\Mk{mG32.28}{282}{282}{0}{0}Set the number thought of below the pairs of quotients. Multiply what is left of the divisor with the greater remainder by the number thought of, add the difference of the remainders, and divide by what is left of the divisor with the smaller remainder. Set the resulting quotient below the number thought of. Now multiply the quotient just above the number thought of by that number and add the last quotient, the one below it. Go on multiplying the one below by the one above it, over and over. When you have multiplied the one above by the one below, add to their product whatever number is last at that step. Go on multiplying the one below by the one above it like this, and add the last each time. When working up the creeper leaves only two numbers, the operation is finished: if you multiplied the one below by the one above, there would be no last number besides the multiplier to add.}{तां मतिं फलद्वन्द्वादधो निधाय मत्या हतादधिकाग्रभागहारशेषादग्रान्तरयुतादूनाग्रभागहारशेषेण हृत्वाप्तं फलमपि मतेरधो विन्यस्य न्यस्तेषु फलद्वन्द्वेषु मतेरूर्ध्वस्थं फलं मत्या हत्वा तदधोगतमन्त्यफलं च तस्मिन्\Dn{} क्षिपेत्\Dn{} एवं पुनः पुनरप्यधउपरि गुणनम्\Dn{} अधस्थेनोपरिस्थस्य गुणनं कृत्वा तदपि तदा यदन्त्यं तेन युतं कार्यम् एवं मुहुरधउपरिगुणनम्\Dn{} अन्त्ययोगश्च कार्यः\Dn{} एवं वल्ल्युपसंहारेण यदा पुनर्द्वावेव राशी भवतः तदान्त्याभावादधउपरिगुणिते गुणकारादन्यस्यान्त्यस्य क्षेप्यस्याशक्यत्वात् तत्र परिसमाप्तमेवैतत् कर्म\Dn{}}
\Row{\PrEn{G167}{163}What do you do after that? He says to divide the upper of the two numbers by the divisor with the smaller remainder, multiply what is left by the divisor with the greater remainder, and add the greater remainder itself to that product. What comes out “is the number that has the two divisors and the two remainders.” In \emph{dvicchedāgram}, “the number that has the two divisors and the two remainders,” “two” goes with both “divisors” and “remainders.” It is the number itself that has them. That is what he means: it is the very number the questioner said had been divided by the two divisors when they asked, “When a certain number is divided by this and by that, it leaves this and this. What number was divided?”}{तदनन्तरमपि किं कर्तव्यमित्याह~— तयोरुपरिस्थराशावूनाग्रच्छेदभाजिते शेषमधिकाग्रच्छेदगुणं कृत्वा पुनरप्यधिकमेवाग्रं तत्रैव योजयित्वा यल्लभ्यते तद् द्विच्छेदाग्रम्\Dn{} द्वौ छेदावग्रे च यस्य तद् द्विच्छेदाग्रम्\Dn{} \PrSa{G167}{163}तथाभूतो राशिरेव सः\Dn{} यो राशिः पूर्वं द्वाभ्यां हाराभ्यां हृत उद्देशकेनोद्दिष्टः कस्मिंश्चिद्राशावनेन हृतेऽनेन चापहृतेऽयं चायं च शेषो योऽपहृतः स क इति स एवैष इत्यर्थः\Dn{}}
\Row{In this example the divisor with the greater remainder is itself the smaller one, so first divide 19, the divisor with the smaller remainder, by 11. Set down the quotient, 1, somewhere. Divide 11 by the remainder, 8, and set down the quotient, another 1, below it. Divide 8 by the remainder, 3, and set down the quotient, 2, below that. Divide 3 by the remainder, 2, and the quotient is just 1. Set that quotient of 1 below the others too. The lower remainder is 1. The upper one is 2.}{अस्मिन्नुदाहरणेऽधिकाग्रभागहारस्यैवाल्पत्वात् तेनैकादशसंख्येनैकोनविंशतिसंख्यमूनाग्रभागहारमेव प्रथमं हरेत्\Dn{} तत्र लब्धं फलमेकं क्वचिद् विन्यस्य शिष्टेनाष्टकेन एकादशसंख्यं हृत्वाप्तं चैकं तदधो विन्यस्य शिष्टेन त्रिकेणाष्टकं हृत्वा लब्धं फलं द्विसंख्यं तदधो विन्यस्य शिष्टेन द्विकेन त्रिकं हृत्वा लब्धं फलमेकमेव स्यात्\Dn{} तत्र लब्धं फलमप्येकं तदधो विन्यसेत्\Dn{} तत्राधोगतः शेष एकसंख्यः\Dn{} उपरिगतो द्विसंख्यः\Dn{}}
\Row{\Mk{mG32.43}{283}{283}{0}{0}The lower one is what remains of the divisor with the greater remainder, so use it to choose the number thought of. Take 2 as the number thought of and multiply that lower number by it. Add the product to 2, the difference between the remainders 5 and 3, and divide by 2, the upper remainder. Nothing is left over. The quotient is 2. Multiply the quotient of 1 above the number thought of by that number, 2, and add the last. You get 4. Multiply the 2 above that by 4 and add the last, 2. You get 10. Multiply the 1 above that by 10 and add the last, 4. That makes 14. Multiply the 1 above that by 14 and add the last, 10. The upper number is 24.}{तत्राधोगतस्याधिकाग्रभागहारशेषत्वात् तस्यैव मतिकल्पना कार्या\Dn{} तस्मिन् द्विसंख्यया मत्या हत्वा अग्रयोः पञ्चकत्रिकयोरन्तरे द्विके क्षिप्ते सति द्विकेनोपरिगतेन शेषेण हृते निश्शेषता स्यात्\Dn{} तत्फलं च द्विसंख्यम्\Dn{} तत्र द्विसंख्यया मत्या तदुपरिस्थमेकसंख्यं फलं हत्वा तस्मिन्नन्त्ययुते चतुस्संख्यं स्यात्\Dn{} तेन च तदुपरिस्थे द्विके हते द्विसंख्येनान्त्येन च युते तत्र दशकं स्यात्\Dn{} तेन तदूर्ध्वगत एकसङ्ख्ये हते चतुष्केणान्त्येन च युते तन्मनुसंख्यम्\Dn{} तेन तदुपरिस्थमेकं हत्वा अन्त्येन दशकेन युते चतुर्विंशतिसंख्यो राशिरुपरिस्थः\Dn{}}
\Row{\Mk{mG32.50}{284}{284}{0}{0}When you divide that by 19, the divisor with the smaller remainder, what is left is 5. Multiply it by 11, the divisor with the greater remainder, to get 55. Add the greater remainder, 5, and you get 60, “the number that has the two divisors and the two remainders.” Divide it by 11 and by 19, and the remainders are 5 and 3. This is the operation called grinding with remainders.}{तस्मिन्नूनाग्रभागहारेणैकोनविंशत्या हृते शेषं पञ्चसंख्यम्\Dn{} तदधिकाग्रच्छेदेनैकादशसंख्येन गुणितं पञ्चपञ्चाशत्संख्यम्\Dn{} अधिकमग्रं पञ्चसंख्यं योजयित्वा लब्धो द्विच्छेदाग्रराशिः षष्टिसंख्यः\Dn{} तस्मिन्नेवैकादशसंख्येन एकोनविंशत्या च हृते पञ्चकं त्रिकं शिष्टमित्येतत् साग्रकुट्टाकाराख्यं कर्म\Dn{}}
\HeadD{Grinding without remainders}
\Row{\Mk{mG32.54}{285}{285}{0}{0}In grinding without remainders, divide the upper number, 24, by 19. What is left, 5, is itself the multiplier you were asked for. What is left when the lower number is divided by 11 is the corresponding quotient. In this case you do not carry out the step “multiply what is left by the divisor with the greater remainder and add the greater remainder.” That is the distinction: compared with this, the grinding shown above is grinding with remainders. In grinding without remainders, the question is only about the multiplier. The quotient also comes out by the same operation, which is why you divide the lower number by the other divisor. What is left is that quotient. But once you know the multiplier, you can find the quotient by multiplying the dividend by it, adding or subtracting the remainder, and dividing by the divisor. So the grinding itself concerns only the multiplier. The quotient comes out as a necessary consequence, so we take it too.}{निरग्रकुट्टाकारे पुनरुपरिस्थे चतुर्विंशतिसङ्ख्ये एकोनविंशत्या हृते यच्छिष्टं पञ्चकं स एव पृष्टो गुणकारः\Dn{} अधस्थराशेरेकादशहृतशिष्टं तत्फलं चेत्यधिकाग्रच्छेदगुणमधिकाग्रयुतमित्युक्तं कर्म तत्र न कार्यम्\Dn{} अतस्तदपेक्षया सशेषोऽयं कुट्टाकार इति विशेषः\Dn{} तत्र गुणकारविषय एव प्रश्नः\Dn{} तत्फलमप्यनेनैव कर्मणा सिध्यतीत्यधःस्थो राशिरितरेण राशिना ह्रियते\Dn{} तत्र शिष्टं तत्फलम्\Dn{} तत् पुनरेतद्गुणकारे ज्ञाते तेन भाज्यं हत्वा शेषं क्षिप्त्वा विशोध्य वा हारेण हृत्वा विज्ञेयमिति गुणकारविषय एव कुट्टाकारश्च\Dn{} तत्र नान्तरीयकतया फलं च सिध्येदिति तच्च स्वीक्रियते\Dn{}}
\Row{\PrEn{G168}{164}What does the question look like? Suppose someone asks, “What must I multiply this by so that, when I add or subtract this and divide by this, the division leaves no remainder? Or what is the quotient?” This is how to find the answer. As the commentator says, “It is called ‘without remainders’ because it is not based on another number, or because it does not depend on another.”}{तत्र कथम्भूतः प्रश्नः\Dn{} येन हतेऽस्मिन्ननेन संयुक्ते वियुक्ते वानेनापहृते निश्शेषो भवति भागः स कस्तत्फलं वा किमिति केनचित् पृष्टे तदानयनोपायः\Dn{} \PrSa{G168}{164}‘सङ्ख्यान्तराश्रयत्वाभावाद् अन्यनिरपेक्षत्वाद्वा निरग्र’ इति हि भाष्यकारवचनम्\Dn{}}
\Row{In our example the question without remainders goes like this: What multiplier should you use on the dividend, 11, so that, when you add the difference of the remainders, 2, and divide by the divisor, 19, there is no remainder at all? That is why the quotient comes out whole too. How large is the multiplier, and what quotient do you get? That is the question without remainders. In both cases, find how many times to take each of the two numbers so that the difference between the products is equal to the difference of the remainders. Of the two numbers given by the person setting the problem, the multiplicand is what we call the “dividend.” The question asks for the multiplier that goes with it. It is not enough to give just those two numbers. You must give the remainder you want in the division too; otherwise nothing is fixed. There would be no question to ask about the multiplier.}{अस्मिन्नुदाहरणे एवं निरग्रविषयः प्रश्नः~— एकादशसङ्ख्ये भाज्ये येन गुणकारेण हते अग्रान्तरं द्विकं क्षिप्त्वैकोनविंशतिसङ्ख्येन हारकेण हृत्वा शेष एव न स्यात्\Dn{} अतएव फलं च निरवयवं लभ्यते\Dn{} स गुणकारः कियान् तत्र लब्धं फलं च कियदिति निरग्रविषयः प्रश्नः\Dn{} उभयत्रापि राश्योरावृत्तिस्तदन्तरेऽग्रान्तरतुल्ये ज्ञातव्या\Dn{} उद्देशकेनोद्दिष्टयोस्तयोर्गुण्यः पुनर्भाज्यशब्देनोच्यते\Dn{} तमुद्दिश्य गुणकारः पृच्छ्यते\Dn{} तत्र न केवलं तावेवोद्देश्यौ\Dn{} हरणे यो वाञ्छितः शेषः स चोद्देश्यः, इतरथा व्यवस्थाभावात्\Dn{} गुणकारस्य न प्रष्टव्यत्वम्\Dn{}}
\HeadD{Shortfalls, excesses, and the two products}
\Row{\Mk{mG32.74}{286}{287}{81}{81}There are two kinds of remainder: the remainder still to go, which is a shortfall, and the elapsed remainder, which is an excess. If you want a shortfall, add it to the dividend after multiplying by the multiplier. Division by the stated divisor must then leave no remainder. Otherwise you want the division to leave no remainder when you subtract the remainder from the product. The remainder is precisely the difference between the two products.}{तत्र शेषो द्विविधः\Dn{} गन्तव्यशेषो गतशेषश्च\Dn{} तत्रय दि गन्तव्यशेष इष्टस्तर्हि गुणकारगुणिते भाज्ये तं संयोज्योद्दिष्टेन हारकेण ह्रियमाणे निश्शेषतया भाव्यम्\Dn{} इतरथा घाताच्छेषं विशोध्य ह्रियमाणे निःशेषत्वमिष्यते\Dn{} तत्र शेष एव तयोर्घातयोर्विशेषः\Dn{}}
\Row{But why do you say “the two products” here? There is only one multiplier, so when you multiply the dividend by it, there is only one product. There is no second one to be found. True. There is only that one product. The other product is what you get when you add or subtract the remainder. Which two numbers is that the product of? The divisor and its quotient.}{ननु कथमत्र घातयोरित्युक्तम्\Dn{} अत्र ह्येक एव गुणः ततस्तेन गुणिते भाज्य एक एवात्र घातः, न ततोऽन्यो द्वितीयः कश्चिदुपलभ्यते\Dn{} सत्यम्\Dn{} एक एव स घातः\Dn{} तत्र शेषे क्षिप्ते शुद्धे वा यत् स्यात् सोऽन्यो घातः\Dn{} स कयो राश्योर्घातः\Dn{} हारकस्य तत्फलस्य च\Dn{}}
\Row{In this example, multiply the dividend, 11, by the multiplier, 5, and add 2, the remainder to be added. You get 57. That divides by 19 without remainder. The quotient is 3. The number 57 is just the product of that quotient and the divisor. The other product is 55, and the difference between them is 2. So this is exactly what the question is asking: How many times do you take 11, and how many times do you take 19, for the product with 19 to be greater by 2?}{यथात्रैकादशके भाज्ये गुणकारेण पञ्चकेन हते द्विकेन क्षेप्यशेषेण च युक्ते सप्तपञ्चाशत्सङ्ख्यो राशिः स्यात्\Dn{} स एव ह्येकोनविंशत्या ह्रियमाणो निश्शेषः स्यात्\Dn{} तत्र फलं च त्रिसङ्ख्यम्\Dn{} तस्य फलस्य हारकस्य च घात एव सप्तपञ्चाशत्सङ्ख्यो राशिः\Dn{} इतरो घातः पञ्चपञ्चाशत्सङ्ख्यः\Dn{} तयोरन्तरं च द्विकम्\Dn{} तत एतदेव प्रश्नवाक्यस्य तात्पर्यम्~— एकादशसङ्ख्ये राशौ कियत्कृत्वः कृते एकोनविंशतिसङ्ख्ये च कियत्कृत्वः कृते एकोनविंशतेराहतिर्द्वयेनाधिका स्यात्\Dn{}}
\Row{\PrEn{G169}{165}\Mk{mG32.93}{288}{288}{0}{0}So when the remainder is to be added, the product of the divisor and the quotient is the greater one. When the remainder is to be subtracted, on the other hand, the product of the multiplier and the dividend is greater. That is the only difference. So this is how to put the question: How many times do you take the dividend, and how many times the divisor, for the difference to be 2 and the multiple of the divisor to be the one that is greater by 2? When the remainder is to be subtracted, the question is again just how many times the two are taken, for the multiplier and the quotient: How many times do you take the divisor and the dividend for the multiple of the dividend to be this much less than the multiple of the divisor? It is the stated difference itself that sets the condition on them.}{एवं क्षेप्यशेषे हारकस्य शोध्यशेषे फलस्य चाधिक्यम्\Dn{} शोध्यशेषे पुनर्गुणकारभाज्ययोर्घातस्याधिक्यमित्येव विशेषः\Dn{} तत्र यावत्कृत्वः कृतस्य भाज्यस्य भागहारस्य चान्तरं द्विकं स्याद् आवृत्तस्य हारकस्य द्विकेनाधिक्यं च तौ कावित्येवमेव प्रष्टव्यम्\Dn{} शोध्यशेषेऽपि यावत्कृत्वः कृताद् हारकाद् यावत्कृत्वः कृतो भाज्य एतावता न्यूनः तौ कियन्ताविति तयोरुभयोरावृत्तिसङ्ख्यैव गुणकारत्वेन फलत्वेन च पृच्छ्यते\Dn{} \PrSa{G169}{165}तदन्तरेणैवोद्दिष्टेन तन्नियमश्च सेत्स्यति\Dn{}}
\Row{\Mk{mG32.98}{0}{0}{82}{82}In grinding with remainders as well, the same two numbers are left when you divide the upper number by the divisor with the smaller remainder and the lower number by the divisor with the greater remainder. The upper remainder is the multiplier and the lower number is the quotient. So in grinding with remainders too, what is left is just the number of times you take each of the two. Up to this point there is no difference at all. The question is posed with a slight change just to make the very same thing look different. So there is no change in the operation even if you swap the divisor and the dividend. If the remainder is to be added in one case, it is to be subtracted in the other. Everything else is exactly the same.}{साग्रेऽपि तावेव राशी उपरिस्थ ऊनाग्रभागहारेण हृते अधस्थे चाधिकाग्रभागहारेण हृते शेषौ स्याताम्\Dn{} तत्रोपरिशेषो गुणकारः अधस्थो राशिः फलम् इति तयोरावृत्तिसङ्ख्ये एव साग्रकुट्टाकारे शिष्टे स्याताम् इत्येतावत्पर्यन्तं न कश्चिद् विशेषः\Dn{} तस्यैवान्याकारत्वभ्रमायैव तत्रैवेषद्विशेषमाधाय पृच्छ्यते\Dn{} अतो हारभाज्ययोर्विपर्यस्तयोरपि न क्रियाभेदः\Dn{} एकस्मिन् पक्षे शेषः क्षेप्यश्चेदन्यस्मिन् पक्षे शोध्य एव\Dn{} अन्यत् सर्वं तुल्यमेव\Dn{}}
\HeadD{Reducing the dividend and divisor}
\Row{Now where you can reduce the dividend and divisor, you can also do the grinding with the reduced numbers. That makes it easier to choose the number thought of and to do the rest, so we should show why reduction works too. Bhāskara too makes it a first step of grinding to reduce the dividend and divisor to a pair that cannot be reduced further:}{यत्र पुनर्भाज्यहारयोरपवर्तनं कर्तुं शक्यं तत्रापवर्तिताभ्यामपि कुट्टाकारः कर्तुं शक्यः, तत्र मतिकल्पनादौ लाघवं च स्यादित्यपवर्तनयुक्तिश्चात्र प्रदर्श्या\Dn{} उक्तं च भास्करेण कुट्टाकाराङ्गतया भाज्यहारयोरपवर्तनेन प्रथमं द्रढीकरणं~—}
\VerseQ{Divide the divisor and the dividend by the remainder left after dividing the number of civil days and the chosen revolution count by each other in turn. They are then reduced, and it is with these that one does the grinding. \Src{\emph{Mahābhāskarīya} 1.40}}{“भूदिनेष्टगणान्योन्यभक्तशेषेण भाजितौ\Dn{}\\ हारभाज्यौ दृढौ स्यातां कुट्टाकारं तयोर्विदुः\DDn{}”}
\Row{Dividing the two by what remains after the reciprocal divisions makes them reduced because no one number can then divide both down without remainder. Why is there no such divisor? If you divide the two by different numbers, it is sometimes possible for both divisions to leave no remainder. But a divisor that divides one without remainder will not divide the other without remainder. And a divisor that divides the other without remainder will not divide the first without remainder either. Dividing two or more numbers by one number without remainder is called “reduction.” Once the two are divided down without remainder in this way, they are indeed reduced.}{इति\Dn{} तयोः परस्परभक्तशेषेण हृतयोर्दृढत्वं च पुनरेकेनैव राशिना हरणे उभयोरपि निश्शेषत्वाभावात्\Dn{} कथं पुनस्तदभावः\Dn{} तत्रातुल्याभ्यामुभयोर्हरणे तयोर्निश्शेषत्वं क्वचित् संभवति\Dn{} तयोर्येन हारेणैकस्य निश्शेषत्वं तेनैव ह्रियमाणेऽन्यस्य न निःशेषत्वम्\Dn{} येन हृते पुनस्तस्य निश्शेषत्वं तेनान्यस्यापि निश्शेषत्वं न स्यात्\Dn{} एकेन राशिनोभयोर्बहूनां वा निश्शेषहरणमपवर्तनशब्देनोच्यते\Dn{} एवं निश्शेषं हृतयोर्दार्ढ्यं स्यादेव\Dn{}}
\Row{To begin with, there are many numbers that divide the dividend, the Sun’s revolutions, without remainder. There are many for the civil days too. Some even divide both without remainder. The greatest of these is the one that emerges as the remainder in the reciprocal divisions. Now take this:}{तत्र तावद् भाज्यस्य रविभगणस्य निश्शेषहरणसमर्था बहवो राशयो विद्यन्ते\Dn{} भूदिनस्यापि बहवः स्युः\Dn{} उभयोरपि निश्शेषहरणसमर्था अपि कतिचित् सन्ति\Dn{} तेषु यो महान् स एवात्र परस्परहरणे शेषत्वेनाविष्क्रियते\Dn{} तत्र,}
\VerseQ{For the Sun, 108 multiplied by 40,000. \Src{\emph{Mahābhāskarīya} 7.1}}{“शतमष्टोत्तरं भानोश्चतुर्भिरयुतैर्हतम्\Dn{}”}
\Row{\Mk{mG32.121}{289}{289}{0}{0}That is how the Sun’s revolutions are given. As soon as you hear it, you can see that 40,000 divides the number of the Sun’s revolutions without remainder. A closer look shows that twice 40,000 divides it without remainder too. So do 30,000, and again 40,000, 60,000, 80,000 and 90,000, and the quotients from these divisions. As for the civil days, they are given as:}{इति हि रविभगणा उक्ताः\Dn{} तस्मिन्नुक्तमात्रेऽपि चतुर्भिरयुतैर्हरणे निश्शेषता स्याद् रविभगणस्येत्येतत् प्रतीयत एव\Dn{} पुनरपि निरूप्यमाणे द्वाभ्यां हतैश्चतुर्भिरयुतैर्हृते निःशेषता स्यादिति पुनस्त्रिभिरयुतैः पुनश्चतुर्भिः षड्भिरष्टाभिर्नवभिस्तत्फलभूतैश्च हरणे निःशेषता स्यात्\Dn{} तत्र यानि भूदिनानि}
\VerseQ{\PrEn{G170}{166}\Mk{mG32.125}{290}{290}{0}{0}1,\allowbreak{}577,\allowbreak{}917,\allowbreak{}500. \Src{\emph{Laghubhāskarīya} 1.14}}{\PrSa{G170}{166}“व्योमशून्यशराद्रीन्दुरन्ध्राद्र्यद्रिशरेन्दवः\Dn{}”}
\Row{\Mk{mG32.126}{291}{293}{0}{0}You cannot divide that number of days without remainder by 1,000 or the higher powers of ten, since only its first two places are zero. You can, however, divide it by 61, by 3,449, and by 210,389, the number you get by multiplying 3,449 by 61. Not one of these three divides the dividend without remainder. Many numbers do divide both without remainder: 2, 3, 4, 5, 6, and many others, such as 10, 12, 15, 20, 25 and 30, as well as 300, 500, 1,500 and 2,500. The greatest of all is 7,500. That is the very number left at the end when you divide the two by each other in turn.}{इत्युक्तानि तानि न सहस्रादिभिर्निश्शेषं हर्तुं शक्यानि, यतस्तत्राद्यं स्थानद्वितयमेव शून्यं स्यादिति\Dn{} तानि पुनरेकषष्ट्या नवाब्धिवेदाग्निभिर्नवाष्टाग्निखरूपयमलैश्चैकषष्ट्या गुणितैस्तैश्च हर्तुं शक्यानि\Dn{} तेष्वन्यतमेनापि भाज्यराशिर्न निश्शेषं हर्तुं शक्यः\Dn{} उभयोर्निश्शेषहरणसमर्थाः पुनर्बहवः सन्ति, द्वित्रिचतुष्पञ्चषट्संख्या दशद्वादशपञ्चदशविंशतिपञ्चविंशतित्रिंशदाद्याश्च बहवः शतत्रयपञ्चकपञ्चदशकपञ्चविंशतिसंख्याश्च\Dn{} तेभ्यः सर्वेभ्यो महान् पुनः खव्योमेषुशैलसङ्ख्यः\Dn{} तयोः परस्परहरणे एष एवान्तेऽवशिष्यते\Dn{}}
\HeadD{Why the last remainder works}
\Row{How does the number used for reduction come to be left over in the reciprocal divisions? The greatest of the divisors that the dividend and divisor have in common is contained in both of them. The number of copies in the two may not be the same, but both are made up of it. So in the reciprocal divisions, when you use the two numbers made up of it as divisors, all you take away are some copies of that very number. Each remainder that comes up is therefore also made up of copies of it. Since both numbers are multiples of it, their remainders can only be multiples of it too: the number you divide is a collection of copies of it, and you divide it by a number of those very same copies.}{कथं परस्परहरणेऽपवर्तनं शिष्यते\Dn{} भाज्यभाजकयोरुभयोरप्युभयसाधारणेषु हारकेषु महान् राशिः शेते\Dn{} बह्वावृत्त्या यद्यपि तयोस्तस्यावृत्तिसङ्ख्या न समा तथापि तेनैवारब्धौ तौ\Dn{} अतः परस्परहरणे तदारब्धाभ्यां हारकाभ्यां तदावृत्तय एव काश्चनापास्यन्ते\Dn{} ततस्तत्र तत्र जायमानाः शेषा अपि तदावृत्तयः स्युः\Dn{} यतो राश्योरुभयोरपि तदावृत्तत्वं ततः शेषाणामपि तदावृत्तत्वमेव सम्भवति, यतस्तत्समुदायात् तैरेव कैश्चिद् राशिभिः स राशिर्ह्रियते\Dn{}}
\Row{In division you multiply the divisor by some number or other and take away whole divisors, never halves or quarters of them. So the remainder too contains only whole copies of the common divisor. Then you use the remainder, itself a collection of those copies, to divide the former divisor, which is another such collection. Again you take copies away, so the same reasoning holds for the next remainder. When one of the two becomes zero, what is left in the other place is just one copy of that common divisor, not 2 or more times it, since it is the remainder itself that is meant by the greatest common divisor. Divide the two by it and both divisions leave no remainder. The \emph{Siddhāntadīpikā} gives the reasoning for this in reverse order:}{हरणे हारकं येन केनचिद् गुणयित्वा कृत्स्नश एव हारकास्ततस्त्यज्यन्ते, न पुनरर्धशः पादशो वा\Dn{} तस्माच्छेषेऽपि कृत्स्नश एव ते वर्तन्ते\Dn{} एवं पुनश्शेषेणापि तत्समुदायेन पूर्वं हारकभूतादपि तत्समुदायाद्धरणेन त्यज्यन्ते इति तच्छेषेऽपि समानैवेयं युक्तिः\Dn{} एवमेकस्य शून्यत्वेऽपि अन्यत्र यः शिष्यते तत्र स एक एव शिष्यते न पुनर्द्व्यादिभिर्हतः, यतस्तत्र शिष्ट एव महान् विवक्षितः\Dn{} तेन तयोर्हरणे उभयोरपि निश्शेषता स्यादिति\Dn{} अस्य युक्तिर्व्युत्क्रमेण सिद्धान्तदीपिकायां प्रदर्शिता~—}
\VerseQ{In dividing two numbers by each other, when you divide the larger by the smaller, take a number that divides both the remainder and the smaller number without remainder.}{“राश्योरन्योन्यहरणे महत्यल्पेन संहृते\Dn{}\\ यः शेषः स्वल्पराशिश्च तौ हार्यौ सङ्ख्यया यया\DDn{}}
\VerseQ{The same number will divide the larger one too, since what was taken away from the larger was a multiple of the smaller.}{तयैव सङ्ख्यया हार्यो भवेद् राशिर्महानपि\Dn{}\\ त्यक्ता ये महतस्तेऽङ्काः स्वल्पराशिहता यतः\DDn{}}
\VerseQ{Reason again in the same way about the divisibility of the larger and smaller numbers. The last remainder divides itself, and it has already divided the other number.}{एवं भूयोऽपि संचिन्त्या हार्यताधिकहीनयोः\Dn{}\\ अन्त्यशेषेण शेषो हि हार्योऽन्यो हृत एव हि\DDn{}}
\VerseQ{\PrEn{G171}{167}\Mk{mG32.147}{0}{0}{83}{83}So when the divisor and dividend are divided by the remainder left in their reciprocal divisions, both divisions leave no remainder. That is the reasoning.}{\PrSa{G171}{167}अन्योन्यभक्तशेषेण तस्माद् भाजकभाज्ययोः\Dn{}\\ विभक्तौ तौ तु निश्शेषौ भवतो युक्तिरीदृशी\DDn{}”}
\Row{The number left over can itself be divided without remainder by that very number. The number in the other place, the one it divides, has already been divided by it without remainder. So before the division the number standing there was simply a collection of copies of this remainder. In the preceding division, that very number had been taken out of the other one a certain number of times. The remainder there too is a multiple of the last remainder. So the number that stood in the place of the last remainder before that division was also a collection of copies of it. And we have already said that the number divided by the last remainder is a collection of copies of it.}{इति\Dn{} तत्र यः शिष्टो राशिस्तेनासौ स्वयं निश्शेषं हर्तुं शक्यः\Dn{} अन्यत्रस्थः स्वहार्योऽनेनैव निश्शेषतया हृत एव\Dn{} तस्मात् स राशिरेतत्समुदाय एव हरणात् प्राक् तत्र स्थितः\Dn{} स एव कियत्कृत्वश्चिदावृत्त एवान्यस्मादपि ततः पूर्वं त्यक्तः\Dn{} तत्र शेषश्च तस्यावृत्तिरेव\Dn{} तस्मात् तत्र चरमशेषस्थाने प्राक् स्थितोऽपि तत्समुदाय एव\Dn{} चरमशेषेण हृतश्च तत्समुदाय इति चोक्तम्\Dn{}}
\Row{To recover the number that stood there one step earlier, add the other number, the one that divided it, multiplied by the quotient from that division. So there too both parts are made up of copies of the last remainder. It has already been shown that the number that stood there as its divisor is a multiple of the last remainder. When you multiply that divisor by its quotient and add it there, the number you recover must also be made up of copies of the last remainder. In this way, for each pair, the pair before it too must be made up of copies of the last remainder. So the original two numbers are made up of those copies, and if you divide them by it, both divisions leave no remainder.}{तत्र ततः प्राक् स्थितो राशिर्यः तत्सिद्ध्यर्थं तस्य हारकोऽन्यस्तत्फलगुणितः क्षेप्यः\Dn{} तस्मात् तत्राप्युभयोरंशयोस्तदारब्धत्वमेव स्यात्\Dn{} पूर्वं तद्धारकतया स्थितस्य तदावृत्तत्वं साधितमेव\Dn{} तत्र तस्मिन्नप्येतस्मिन् स्वफलहते क्षिप्ते तस्यापि तदारब्धत्वमेव युज्यते\Dn{} एवं तत्तद्द्वन्द्वात् पूर्वद्वन्द्वस्यापि तदारब्धत्वमेव युक्तमिति पूर्वन्यस्तयोरपि तदारब्धत्वनिर्णयात् तेन हृतयोस्तयोर्निश्शेषता स्यात्\Dn{}}
\Row{No number greater than that can divide both without remainder. It may be possible to divide both without remainder by smaller numbers. But then they are not reduced, since you can make them smaller yet by dividing them by another number. Once you divide them by the greatest one, you cannot make them any smaller. They stay where they are; that is what it is to be reduced. Here too, for example, you can divide the dividend and the divisor by 2 and the like without remainder. Even so, that alone does not make them reduced, since you can also divide by 100 and the like. They can still shift from there to smaller numbers, so they are not reduced. With these two, though, there is nowhere further to go, so they really are reduced. That is the reasoning behind reduction.}{ततो महता केनचिदपि न निःशेषत्वं द्रष्टुं शक्यं तयोः\Dn{} ततोऽल्पैर्हरणे निःशेषहरणं शक्यं स्यात् कर्तुम्\Dn{} तत्र तयोर्दृढतापि न स्यात्, पुनरन्येन हृत्वाप्यल्पीकार्यत्वात्\Dn{} महता हृतयोः पुनस्ततोऽल्पत्वापादनं न शक्यमिति तत्र स्थिरत्वं स्यादिति दृढत्वम्\Dn{} यथात्रापि भाज्यभाजकयोर्द्व्यादिभिश्च हरणे निःशेषता स्यात्\Dn{} तथापि तयोर्न दृढत्वं तेनैव स्यात्, पुनः शताद्यैरपि हर्तुं शक्यत्वात्\Dn{} ततोऽप्यल्पीयस्त्वाय ततश्चलनसम्भवाद् दृढत्वाभावः\Dn{} एतयोः पुनस्ततो गन्तुमवकाशाभावाद् दृढतैवेत्यपवर्तनयुक्तिः\Dn{}}
\HeadD{Which remainders you can specify}
\Row{Here you are to specify the remainder you want as well. But when the two numbers are reduced for grinding, whoever sets the problem must think it through before specifying the remainder. If you just give one without doing that, you only make a fool of yourself. That is why it has been said:}{तत्र यथेष्टं शेषोऽप्युद्देष्टव्यः\Dn{} अपवर्तिताभ्यां कुट्टाकारे पुनरुद्देशकेन निरूप्यैव शेषोद्देशः कार्यः, अन्यथैवोद्दिशन् जाड्यमेव लभत इति\Dn{} अत एवोक्तं~—}
\VerseQ{The remainder when two numbers are divided by each other in turn is the number for reducing them. When you divide the dividend and divisor by that number, they are called reduced.}{“परस्परं भाजितयोर्ययोर्यच्छेषं तयोः स्यादपवर्तनं तत्\Dn{}\\ तेनापवर्तेन विभाजितौ यौ तौ भाज्यहारौ दृढसंज्ञितौ स्तः\DDn{}}
\VerseQ{\Mk{mG32.173}{0}{0}{84}{84}When you do the grinding, first reduce the dividend, the divisor, and the additive by a common divisor, if possible. If the number that divides the dividend and divisor does not divide the additive, the problem as stated is faulty. \Src{\emph{Līlāvatī}}}{भाज्यो हारः क्षेपकश्चापवर्त्यः केनाप्यादौ सम्भवे कुट्टकार्थम्\Dn{}\\ येन च्छिन्नौ भाज्यहारौ न तेन क्षेपश्चैतद् दुष्टमुद्दिष्टमेव\DDn{}”}
\Row{\PrEn{G172}{168}As it says there, a problem posed that way is faulty. So when the numbers have not been reduced, the only remainders you may specify are 1, 2, and so on, each multiplied by the number used for reduction. It has been shown that in the reciprocal divisions of the two unreduced numbers, both numbers and the remainders at every step are always divisible by that number without remainder. So no number below the reducing divisor can be specified as a remainder there; it has to be equal to that divisor. Beyond that, the remainder you specify has to be twice the reducing divisor. No number between the two can be specified. In this way the remainders can only be multiples of the reducing divisor.}{\PrSa{G172}{168}इत्युक्तत्वात् तदुद्देशस्य दुष्टत्वात्\Dn{} तस्मादेकादयोऽपवर्तनगुणिता एव तत्रानपवर्तिते शेषतयोद्देश्याः\Dn{} अनपवर्तितयोः परस्परहरणे तयोस्तत्तत्स्थानगतशेषाणां च सर्वदैवापवर्तनेन हरणे निःशेषता प्रतिपादिता\Dn{} ततस्तत्रापवर्तनात् प्राग्गताः सङ्ख्याविशेषा न शेषतयोद्देष्टुं शक्याः, किन्त्वपवर्तनतुल्या एव\Dn{} ततोऽप्यूर्ध्वमपि द्विघ्नापवर्तनतुल्य एव शेष उद्देश्यः\Dn{} न तयोरन्तरालेषु कश्चन सङ्ख्याविशेषः\Dn{} एवमपवर्तनसमुदाया एव तत्र शिष्टाः स्युः\Dn{}}
\Row{\Mk{mG32.181}{294}{294}{0}{0}But in the reciprocal divisions with the reduced numbers, every number below the reduced divisor can occur as a remainder, each in its turn. So specify whichever you like. Only a number greater than the divisor is not to be specified. When the revolutions and the civil days are the dividend and divisor, the remainders are just what is left over of the revolutions. What you are asking for is the number of days elapsed. It is the wish and serves as the multiplier of the fruit, the revolution count. The revolutions that have elapsed are the fruit of the wish.}{अपवर्तितयोः परस्परहरणे त्वपवर्तितभागहारादधोगताः सङ्ख्याविशेषाः सर्व एव पर्यायेण शेषाः स्युरिति यथेष्टमुद्देश्याः\Dn{} हारकादधिक एव नोद्देश्यः\Dn{} भगणभूदिनयोर्भाज्यहारकत्वे भगणशेषा एव हि शेषाः\Dn{} प्रष्टव्यश्चेच्छाभूतः फलस्य भगणस्य गुणकारभूतोऽहर्गण एव\Dn{} यातभगणाश्चेच्छाफलभूताः\Dn{}}
\Row{\Mk{mG32.186}{295}{296}{0}{0}For the Sun, the reduced divisor is 210,389 and the dividend is 576. In that many years there are exactly as many whole days as the divisor, so that period is called a cycle. So one cycle for grinding in the case of the Sun is 576 years. It has 210,389 days. That is why it says:}{तत्रापवर्तितो भागहारो नवाष्टाग्निखरूपयमलसङ्ख्यो रवेः\Dn{} भाज्यश्च षट्सप्तपञ्चसङ्ख्यः\Dn{} तावत्सु वर्षेषु हारकतुल्या दिवसा निरवयवाः स्युरिति स कालो युगशब्देनोच्यते\Dn{} तत्र रवेः कुट्टाकारे षट्सप्तपञ्चमितवर्षमेकं युगम्\Dn{} दिवसा नवाष्टाग्निखरूपयमलसङ्ख्याः\Dn{} अत उक्तम्~—}
\VerseQ{\Mk{mG32.192}{297}{297}{0}{0}Here a cycle consists of 210,389 days.}{“अहरात्मकमत्र स्याद् धीजगन्नूपुरं युगम्\Dn{}”}
\Row{\Mk{mG32.193}{0}{0}{85}{85}From the beginning of one cycle all the daily remainders through its end differ from one another. In other cycles you get the very same remainders in the same order. So grinding here tells you only the number of days elapsed in the current cycle. It does not tell you how many cycles have gone by. From it you cannot get the number of days elapsed in the cycle shared by all the planets.}{इति\Dn{} तत्रैकस्मिन् युगे युगादितः प्रभृति प्रतिदिनं ये ये शेषा आयुगान्तं परस्परं भिन्नास्त एव युगान्तरेष्वपि क्रमेणैव शेषाः स्युः\Dn{} इति वर्तमानयुगगताहर्गण एव तत्र कुट्टाकारेण ज्ञेयः\Dn{} न पुनरतीतयुगसङ्ख्या ज्ञेया\Dn{} तेन ग्रहसामान्ययुगाहर्गणो न ज्ञेयः\Dn{}}
\Row{\Mk{mG32.198}{0}{0}{86}{86}So when you give the questioner the number of days elapsed, if it does not agree, add the divisor again and again and ask, “Is this the one you were asking for?” Keep adding the divisor until there is agreement. For the revolutions, add the dividend as many times as you had to add the divisor to get agreement. So if you add the divisor more than once, add the dividend more than once too. Go on adding both until there is agreement. It is put this way:}{अतः पृच्छकं प्रत्यहर्गणे प्रदर्शिते स यदि न संवदेत तर्हि पुनः पुनरपि भागहारं क्षिप्त्वा क्षिप्त्वा पृच्छेद् एष वा किं त्वया पृच्छ्यत इति\Dn{} एवं यावत्संवादं भागहारो मुहुर्मुहुः क्षेप्यः\Dn{} यावत्कृत्वः क्षिप्ते तस्य संवादो जायते भगणे भाज्योऽपि तावत्कृत्वः क्षेप्यः\Dn{} तस्माद् भागहारेऽसकृत् क्षिप्ते भाज्योऽप्यसकृत् क्षेप्यः\Dn{} एवं मुहुर्मुहुरुभयं क्षेप्यं यावत्संवादम्\Dn{} तदुक्तं~—}
\VerseQ{\Mk{mG32.204}{298}{298}{0}{0}In grinding, someone who knows what they are doing should keep adding the divisor, and add the quotient to the dividend, just as in laying out a table. \Src{\emph{Mahābhāskarīya} 1.49}}{“प्रक्षिप्य भागहारं कुट्टाकारे पुनः पुनः प्राज्ञः\Dn{}\\ योज्यं च भागलब्धं भाज्ये प्रस्तारयुक्त्यैव\DDn{}”}
\HeadD{How the daily remainders change}
\Row{\PrEn{G173}{169}Now in a single cycle, in what order do the different remainders come up day by day? It is not in the order 1, 2, and so on. If they came up in that order, the number of days elapsed would be exactly the remainder, and it would make no sense to give the remainder and ask for the number of days. But must not every number below the divisor occur as a remainder? A remainder cannot exceed the divisor, and there is a different one each day, so would there not be as many remainders as there are days in the cycle? Here is the answer.}{\PrSa{G173}{169}इति\Dn{} तत्रैकस्मिन् युगेऽपि प्रतिदिनं भिन्नाः शेषाः केन क्रमेणोत्पद्यन्ते\Dn{} न पुनरेकद्व्यादिक्रमेण\Dn{} यद्येकद्व्यादिक्रमेणोत्पद्येरन् तर्हि शेषतुल्य एवाहर्गणोऽपि स्यादिति शेषमुद्दिश्याहर्गणप्रश्नो न युज्यते\Dn{} एवं हारकादधोगतैः सङ्ख्याविशेषैः सर्वैरेव शेषतया भाव्यं च\Dn{} हारकादतिरेकायोगात् प्रतिदिनं भिन्नत्वाच्च युगदिनतुल्याः शेषाः स्युरिति चेत्\Dn{} उच्यते\Dn{}}
\Row{On the first day of any such cycle the remainder is just the dividend. For the revolution count, the fruit, is multiplied by that one day, so on the first day the remainder is the dividend itself. It is a remainder because the number of days in the cycle cannot divide it. Next, in the first year, the remainders are just the reduced revolution count multiplied by 2 and so on in order. So through day 365 the remainders start at the dividend and have the dividend as their common difference. Then in the second year and the years after it, only the first term changes. In every year the common difference is the dividend itself.}{तत्तद्युगे प्रथमदिने भाज्यतुल्य एव शेषः\Dn{} यस्मादेकेन दिनेन फलरूपो भगणो हन्यते तस्मात् प्रथमदिने भाज्य एव शेषः\Dn{} तस्य युगाहैर्हर्तुमशक्यत्वाच्छेषत्वम्\Dn{} पुनरपि द्व्यादिगुणिता दृढभगणा एवाद्येऽब्दे क्रमेण शेषाः स्युः\Dn{} तस्माद् भाज्यादिभाज्यचयाः पञ्चषष्ट्युत्तरशतत्रयान्तं शेषाः\Dn{} पुनर्द्वितीयादिषु वर्षेषु मुखस्यैव भेदः\Dn{} सर्वेष्वपि वर्षेषु भाज्य एव चयः\Dn{}}
\Row{\Mk{mG32.219}{299}{300}{0}{0}In the grinding, put the dividend above and divide the divisor below it by that dividend. In that first division the remainder is 149. That is why you do not get one complete revolution even after that many days. How can the revolution be incomplete if there is a remainder? Is not the revolution remainder precisely what is left when you multiply the number of days elapsed by the revolution count and divide by the divisor? But this remainder is a shortfall, because in the first division here you subtract the revolution count multiplied by 365 from the divisor. When it is just the divisor itself that you first divide by the dividend, what is left is exactly the amount by which the dividend multiplied by the number of days falls short of the whole divisor. A revolution is complete only when the dividend multiplied by the number of days elapsed reaches the divisor. Only when you add a number equal to that remainder and then divide by the divisor will nothing be left over and the quotient reach 1.}{तत्र कुट्टाकारे प्रथमहरणे भाज्यमुपरि न्यस्य तदधःस्थे भागहारे सकृद्धृते यः शेषः स नवमनुसंख्यः\Dn{} तेन तस्मिन्नहर्गणेऽपि नैको भगणः पूर्णो लभ्यते\Dn{} कथं शेषे सत्यपूर्णता\Dn{} न पुनर्भगणगुणितस्याहर्गणस्य भागहारहरणे यः शेषस एव भगणशेषः\Dn{} अयं पुनर्गन्तव्यशेष एव, यतः पञ्चषडग्नितुल्येन गुणकारेण गुणितो भगणो भागहारादिह प्रथमहरणे त्यज्यते\Dn{} यत्र प्रथमं केवलो भागहार एव भाज्येन ह्रियते, तत्र शिष्टस्य कृत्स्नाद् भागहाराद् द्युगणगुणितस्य भाज्यस्य यावद्भिर्न्यूनत्वं त एव शिष्यन्ते\Dn{} अहर्गणगुणितस्य भाज्यस्य भागहारतुल्यत्व एव हि भगणपरिपूर्त्तिः\Dn{} तस्मात् तच्छेषतुल्ये राशौ तत्र क्षिप्त एव भागहारेण हृते निःशेषता स्यादित्येकं फलं पूर्येत\Dn{}}
\Row{\Mk{mG32.227}{301}{301}{0}{0}But that added portion is not really there. Then, as the remainder grows again, it can even exceed the divisor. That excess is equal to the dividend less the remainder of 149. It comes to 427. Use part of the increase from the previous day to the last day to complete the revolution, and take only what is left as the remainder. So the second year starts with a different first term. The common difference, once again, is just 576.}{तत्रापि सोंऽशो न वास्तवः\Dn{} ततः पुनश्चोद्भूते भागहारादाधिक्यमपि स्याच्छेषस्य\Dn{} स च नवमनुतुल्यशेषहीनभाज्यसंख्यः\Dn{} स च भवेदसंख्यः\Dn{} तत्र यः पूर्वस्माद् दिनाच्चरमस्य दिनस्योपचयो जातः तदंशेन भगणपरिपूरणं कृत्वा शिष्टमेव शेषतया ग्राह्यम् इति द्वितीयवर्षादौ भवेदतुल्यमुखम्\Dn{} पुनरपि षट्सप्तपञ्चतुल्य एव चयः\Dn{}}
\Row{\PrEn{G174}{170}\Mk{mG32.233}{302}{305}{0}{0}In the same way, when 730 days have elapsed, the shortfall is twice the previous one, twice 149. So on the next day, from the daily increase, which is equal to the dividend, subtract the previous day’s shortfall of 298. What is left, 278, is precisely the remainder when 731 days have elapsed, at sunrise at the beginning of the third year, so that is the first term for that year. In this way the first term changes from year to year while the common difference stays the same, and the remainders vary. Since all the numbers 1, 2, and so on can occur as remainders, you need not work it out first. Just give whatever remainder happens to come to your lips. The only thing you need to check is that it is smaller than the divisor. It must not be greater.}{एवं त्रिंशत्स्वरतुल्येऽहर्गणे पूर्वस्माद् द्विगुणो गन्तव्यो द्विगुणनवमनुतुल्यः\Dn{} तस्मात् ततः परेऽहनि योऽत्र भाज्यः तत्समाद् प्रतिदिनोपचयात् पूर्वदिनगन्तव्यशेषं नवमनुयुगतुल्यं त्यक्त्वा यः शेषो वसुभसंख्यः स एव रूपाग्निस्वरतुल्येऽहर्गणे तृतीयवर्षाद्युदये शेष इति तत्तुल्यं तस्मिन् वर्षे मुखम्\Dn{} \PrSa{G174}{170}एवं प्रतिवर्षं मुखभेदाच्चयसाम्याच्च नानाभूतः शेषः\Dn{} तत्र सर्वेषामेकद्व्यादीनां शेषत्वसम्भवादनिरूप्यैव यदृच्छया वाच्यायात एव शेषो वाच्यः\Dn{} किन्तु हारकान्न्यूनत्वमेव निरूपणीयं, ततोऽधिकत्वं मा भूदिति\Dn{}}
\Row{\Mk{mG32.238}{0}{0}{87}{87}But when the shortfall of 149 multiplied by the number of years is too large to subtract from the dividend, the difference with the subtraction reversed is still a shortfall even one day later. So at the end of the preceding year, the third, what is left when you divide the dividend by the remainder of 149 is not a shortfall at all but an excess. For the increase produced by adding one day to the number of days elapsed is greater than the accumulated shortfall. So in the second division of the grinding the remainder is an excess. As you go on, then, this is the rule to keep in view: at an odd step the upper remainder is always a shortfall, and at an even step, since the lower one is the smaller, that remainder is always an excess. And so, precisely to keep the remainder always of the same kind, he tells you to make the dividend smaller if it is the larger number before dividing the two by each other in turn: “Divide the divisor with the greater remainder by the divisor with the smaller remainder. Divide what is left and the other by each other in turn.”}{यदा पुनर्नवमनुसङ्ख्यो गन्तव्यशेषो वर्षगुणितो भाज्यात् त्यक्तुं न शक्यः, तदा तद्विपरीतशेष एकाधिकदिनेऽपि गन्तव्य एव\Dn{} ततः पूर्वस्मिन् वर्षे तृतीयान्ते नवमनुतुल्येन शेषेण भाज्ये हृते यः शेषः स न गन्तव्यशेषः, अपितु गतशेष एव\Dn{} यतो गन्तव्यशेषोपचयादहर्गणे प्रक्षिप्यमाणेनैकेन दिनेन जात उपचयोऽधिकः स्यात्\Dn{} तस्मात् कुट्टाकारे द्वितीयहरणे शेषोऽपगतशेष एव\Dn{} एवं पुनः पुनः पदस्यौजत्वे उपरिगतः शेषो गन्तव्यशेष एव, युग्मत्वेऽधोगतस्याल्पत्वात् स शेषो गतशेष एवेति नियमो द्रष्टव्यः\Dn{} अतः सर्वदा शेषस्यैकविधत्वायैव ह्यधिकमपि भाज्यमल्पीकृत्य परस्परहरणमुक्तम्~— ‘अधिकाग्रभागहारं छिन्द्यादूनाग्रभागहारेण शेषपरस्परभक्तमि’ति\Dn{}}
\HeadD{Expressing revolutions in smaller units}
\Row{But isn’t this reduction just for the grinding in everyday arithmetic? In the calculation of the planets, no planet makes more revolutions than there are civil days, so this cannot apply to planetary motion. No. The revolution count is not the only thing that can serve as the dividend. The question may call for degrees, minutes, or other units, so the same thing can happen in the calculation of the planets. If the question specifies a remainder in degrees or minutes, understand that it uses the revolution count converted into degrees or minutes as its dividend. For the stated remainder is what is left when you multiply the converted count by the number of days elapsed and divide by the reduced divisor itself. The dividend there is not just the revolution count.}{ननु लौकिककुट्टाकारविषयमेव तदल्पीकरणम्\Dn{} ग्रहगणिते पुनः कस्यचिदपि भगणस्य भूदिनादधिकत्वाभावान्न ग्रहगतिविषयम्\Dn{} नैवम्\Dn{} न केवलं भगणस्यैवात्र भाज्यत्वं भागकलादीनामपि प्रश्नवाक्यानुसारेण भाज्यत्वसम्भवाद् ग्रहगणितेऽप्येतत् समानम्\Dn{} यत्र भागशेषं कलाशेषं वोद्दिश्य तत्र भागीकृतं कलीकृतं वा भगणं भाज्यत्वेन गृहीत्वा तेन प्रश्नः कृत इति ज्ञेयम्\Dn{} यतस्तत्रांशीकृतं भगणमहर्गणेन हत्वा दृढहारकेणैव हृते यः शेषः स उक्त इति न तत्र केवलभगणो भाज्यः\Dn{}}
\Row{\Mk{mG32.250}{306}{306}{0}{0}For the Moon, Mercury, and Venus, converting the revolutions into degrees is enough to make the dividend greater than the divisor, since each moves more than a degree a day. Once you convert to minutes, the dividends for all the planets are greater than their reduced divisors: not one of them moves only a few seconds a day. Even Saturn, the slowest of them all, moves more than two minutes a day. Here you cannot do the grinding with the revolution counts of the slow apogees and nodes, because those counts have not been given for Mars and the other planets. But the Moon’s node moves more than three minutes a day and its slow apogee more than six. So their revolution counts, converted into minutes, are also greater than their reduced divisors. That is why the rule says:}{तत्र शशिबुधशुक्राणां भागीकृतानामेव हारकादाधिक्यं स्याद् भागाधिकत्वाद् दिनगतेः\Dn{} कलीकृताः पुनः सर्वेषामपि भाज्या दृढभागहारादधिका एव, यतः कस्यचिदपि न विकलामात्रगतित्वम्\Dn{} सर्वेषां मन्दगतेः शनैश्चरस्यापि दिनगतिः कलाद्वयादधिकैव\Dn{} मन्दोच्चभगणैः पातभगणैश्चात्र न कुट्टाकारः कर्तुं शक्यः, कुजादीनां तद्भगणस्यानुपदिष्टत्वात्\Dn{} चन्द्रस्य तु तयोरपि पातमन्दोच्चयोर्गत्योः कलात्रिकषट्काभ्यामाधिक्यादेव कलीकृतानां दृढहारादाधिक्यम्\Dn{} अत उक्तं~—}
\VerseQ{\PrEn{G175}{171}\Mk{mG32.256}{0}{0}{88}{88}If the dividend is greater than the divisor, take out the whole multiples of the divisor and do the same operation. To find the quotient separately, multiply the multiplier by the number of multiples you took out and add the lower entry. \Src{\emph{Mahābhāskarīya} 1.46}}{\PrSa{G175}{171}“भाज्योऽधिको यदि भवेत् खलु हारराशे-\\ स्तत्राधिकं समपनीय तथैव कर्म\Dn{}\\ तेनाधिकेन गुणितो गुणकारराशि-\\ र्युक्तोऽधरेण स भवेत् पृथगत्र लब्धम्\DDn{}”}
\Row{\Mk{mG32.257}{307}{307}{0}{0}In the grinding for a time of day, however, the dividend can be smaller than the divisor even after conversion into minutes, because the question concerns a particular time of day. Depending on whether the question is put in watches, hours, nāḍikās, or other units, the divisor is multiplied by the corresponding denominator. The remainders cannot exceed the divisor expressed in those fractional units. Any remainder below that limit may be specified. All of this applies to the fixed grinding as well. If either the dividend or the divisor, or both, are expressed in fractional units, take the multiplier and the remainder separately in each case.}{इति\Dn{} वेलाकुट्टाकारे पुनः कलीकृतानामपि हारकादल्पत्वं सम्भवत्येव, तत्राभीष्टवेलाविषयत्वात् प्रश्नस्य\Dn{} यामकालहोरानाड्यादिवशादुद्देशकवाक्यानुसारेण तत्तच्छेदगुणितस्यैव भागहारत्वात् तच्छेषाणां पुनरंशीकृताद्धारकादाधिक्यमेव न युज्यते\Dn{} तदधोगताः शेषा यथेष्टमुद्देष्टव्या एव\Dn{} एवमेतत्सर्वं साधारणमेव स्थिरकुट्टाकारेऽपि\Dn{} भाज्यभाजकयोरन्यतरस्य द्वयस्य वांशीकरणे पृथग् पृथग् गुणकारशेषौ ग्राह्यौ\Dn{}}
\HeadD{The fixed grinding and its cycle}
\Row{\Mk{mG32.263}{308}{308}{89}{89}What is the fixed grinding? First find a multiplier for a remainder of just 1. Then you can get the multipliers for whatever remainders the questioner specifies by multiplication alone, without grinding again. Once the grinding has been done, whether by you or by a teacher, that one result is enough to answer every question of the same kind. It is called fixed because the result is set down as a constant. That is why Govindasvāmin gives the pair of numbers, including the quotient, in verses such as this:}{कः पुनः स्थिरकुट्टाकारः\Dn{} यत्र रूपमात्रे शेषे गुणकारमानीय पुनः कुट्टाकारं विनाप्युद्देशकेन यथेष्टमुद्दिष्टानां गुणकारा गुणनमात्रेणैव सिध्यन्ति तत्र सकृत्कृतेनैव कुट्टाकारेण स्वयंकृतेन वा गुर्वादिभिः कृतेन वा तदुपदेशेनैव तज्जातीयेषु विषयेषु सर्वत्रोत्तरं वक्तुं शक्यमिति स्थिरीकृत्य ध्रुववत् पठितत्वात् स्थिरत्वं तस्य\Dn{} तदर्थमेव तद्द्वयं फलं च गोविन्दस्वामिनोक्तं~—}
\VerseQ{\Mk{mG32.266}{309}{310}{0}{0}For the Sun, the multiplier obtained by subtracting 1 is 94,602, and the quotient is 259.}{“रूपापचयसिद्धोऽयं गुणकारो रवेर्भवेत्\Dn{}\\ दस्रखाङ्गाब्धिरन्ध्राख्यो लब्धं रन्ध्रेषुनेत्रकम्\DDn{}”}
\Row{\Mk{mG32.267}{311}{312}{0}{0}The first terms change from year to year. Take the succession of first terms, 149, 129, and so on, at the counts given by the successive quotients. If the last of these first terms is 1, work back up the creeper to get the corresponding number of days elapsed and the revolution count. Those are the two numbers given here, because 1 is smaller than the other remainders and is common to them all. Once you know that doubling, tripling, and so on the number of days doubles, triples, and so on the remainder, you can multiply that number of days by the remainder wanted. The resulting day count has exactly the remainder the questioner specified. Just as multiplying the day count for a remainder of 1 by the desired remainder gives the day count for it, multiplying the revolution count by that same remainder gives its corresponding revolution count. What this establishes is that the day count obtained by multiplying the day count for a remainder of 1 by the desired remainder has just the remainder the questioner specified.}{इत्यादिभिः\Dn{} तत्र प्रतिवत्सरं नानाजायमानानां मुखानां मध्ये तत्तत्फलमितेष्वादिभूतानां नवमनुनवार्कादीनां परम्परायां यदन्त्यमुखं रूपसमं स्यात् तत्र यौ वल्ल्युपसंहारेणानीतौ तदहर्गणभगणौ तावेवेहोपदिष्टौ, तस्येतरशेषेभ्यो न्यूनत्वात्, सर्वशेषसाधारणभूतत्वात्\Dn{} ततो द्वित्रिगुणादिशेषाणां द्वित्र्यादिगुणिते तदहर्गणे सम्भवस्य निर्णयादिष्टशेषगुणनेनानीतो योऽहर्गणः स उद्देशकोद्दिष्टशेष एव स्यात्\Dn{} यथा रूपशेषस्याहर्गणस्याभीष्टशेषगुणनया तच्छेषाहर्गणसिद्धिः, एवं तद्भगणस्याप्यभीष्टशेषगुणनेनैव तत्सम्बन्धित्वं स्यात्\Dn{} तत्र रूपशेषस्याहर्गणस्येष्टशेषगुणनेन लब्धो यो गुणकाररूपोऽहर्गणः तस्मिन्नुद्देशकोद्दिष्ट एव शेष इत्येव निर्णीयते\Dn{}}
\Row{\PrEn{G176}{172}\Mk{mG32.272}{313}{313}{0}{0}But it does not establish that there is no earlier day with that same remainder. In fact, the same remainder may have occurred many times before. How? Multiply 259 by 100. The resulting count of years contains many cycles of 576 years each. In every one of those cycles there was one day with just that remainder. So the remainder has occurred as many times as there are elapsed cycles, and the two counts found that way, of the days and of the revolutions, are not the ones to give the questioner. Discard the elapsed cycles and you get the day count in the current cycle. That is the first day count at which this remainder occurs. It is the first day count that should be given as the answer, since there is no reason to pass over it.}{न पुनस्तस्मादहर्गणात् प्राक् तावच्छेषः क्वचिदपि न स्यादिति न निर्णीतम्\Dn{} सम्भवति च प्रागपि बहुकृत्वस्तावान् शेषः\Dn{} कथम्\Dn{} एतस्मिन् रन्ध्रेषुनेत्रे शतेन गुणिते योऽब्दगणो जायते तत्र षट्सप्तपञ्चवर्षाणि बहूनि युगानि सन्ति\Dn{} \PrSa{G176}{172}तदन्तर्भूतेषु सर्वेषु युगेषु एकस्मिन्नेकस्मिन् दिने एतावाञ्छेषोऽभूत्\Dn{} तस्माद् यावन्ति युगान्यतीतानि एतावाञ्छेषोऽपि तावत्कृत्वोऽभूदिति नैतावुद्देशकाय देयावहर्गणभगणौ\Dn{} ततस्तस्मादतीतयुगेष्वपास्तेषु वर्तमानयुगगतोऽहर्गणः सिध्यति\Dn{} तावत्यहर्गण एव प्रथममेतावाञ्छेषः स्यात्\Dn{} प्रथमभूताहर्गण एव चोत्तरतया देयः, प्रथमातिक्रमे कारणाभावादिति\Dn{}}
\Row{\Mk{mG32.281}{314}{314}{0}{0}Only if the questioner is not satisfied should you add the divisor to that very count, over and over until he is satisfied, and give him the resulting number of days. So here you have to trim off the elapsed cycles. That is why the rule says:}{तत्रापरितुष्यत एव पृच्छकाय तस्मिन्नेवापरितोषं हारकं मुहुर्मुहुः प्रक्षिप्य सोऽहर्गणो वक्तव्यः\Dn{} तस्मादत्रातीतयुगानां तक्षणेन त्यागः कार्यः\Dn{} अतएवोक्तं~—}
\VerseQ{You can also work out the grinding by subtracting just 1. The multiplier and the quotient are the upper and lower numbers, respectively.}{“रूपमेकमपास्यापि कुट्टाकारः प्रसाध्यते\Dn{}\\ गुणकारोऽथ लब्धं च राशी स्यातामुपर्यधः\DDn{}”}
\VerseQ{Multiply the remaining quantities by the number wanted and divide by the two reduced numbers. What is left gives the days and so on, and the revolutions and so on. \Src{\emph{Mahābhāskarīya} 1.44–45}}{“इष्टेन शेषमभिहत्य भजेद् दृढाभ्यां\\ शेषं दिनादि भगणादि च कीर्त्यतेऽत्र\Dn{}”}
\Row{It says “the days and so on” to allow for grinding for a time of day. The other “and so on” is there to allow for remainders in signs and the like. In the fixed grinding, then, you multiply up just one remainder to get the day count and the revolution count, and then trim them down. In the other method you multiply up two remainders.}{इति\Dn{} वेलाकुट्टाकारमपेक्ष्य दिनादीत्युक्तम्\Dn{} राशिशेषाद्यपेक्षयैवेतरत्राप्यादिग्रहणम्\Dn{} एवमेकेनैव वर्धितेनाहर्गणभगणावानीय स्थिरकुट्टाकारे तक्ष्यते\Dn{} अन्यत्र द्वाभ्यां शेषाभ्यां वर्धिताभ्याम्\Dn{}}
\HeadD{Working with the first remainder}
\Row{Multiply the remainder 129 by a number such that, after adding or subtracting the stated remainder, it equals some multiple of the remainder 149. The factor multiplying the smaller number, the dividend, is the number thought of. The factor multiplying the divisor to make it equal to the dividend with the remainder added is the quotient. As the rule says, “The number of times the divisor can be subtracted from the last part of the dividend is the quotient.” Multiply the corresponding day counts by the same factors as their respective remainders and add them. That is just what working back up the creeper does. If you multiply the remainder from the very first division of the divisor by the number thought of, multiply its quotient by that number too. For when the multiplier equals the first quotient, the first remainder itself is the remainder still to go. And if you multiply that remainder by some number, the multiplier for a remainder still to go of that size is the same multiple of the earlier multiplier. That is why both the remainder and the quotient are multiplied by the number thought of.}{तत्र यावद्गुणिते नवार्कमिते शेषे उद्दिष्टशेषे क्षिप्ते त्यक्ते वा यावद्गुणितेन नवमनुमितेन शेषेण यावद्गुणितेन साम्यं स्यात्, तत्राल्पसङ्ख्यो हार्यो यावता गुण्यते सा मतिः, यद्गुणितस्य हारकस्य शेषयुतहार्यतुल्यत्वं तत् फलं, ‘भाज्याद्धरः शुध्यति यद्गुणः स्यादन्त्यात् फलं तदि’त्युक्तत्वात्\Dn{} तत्र यावता च तत्तच्छेषौ गुणितौ तदहर्गणौ च तावता तावता गुणयित्वा योज्यौ\Dn{} तदेव चात्र वल्ल्युपसंहारेण क्रियते\Dn{} यदि सकृद्धृतभाजकशेष एव मत्या हन्यते तदा मत्या तत्फलं हन्तव्यम्\Dn{} प्रथमफलतुल्ये हि गुणकारे तावत् प्रथमहृतशेष एव गन्तव्यशेषः\Dn{} स एव शेषो यदा केनचिद् राशिना हतो यः, तत्तुल्ये गन्तव्यशेषे यो गुणकारः सोऽपि पूर्वगुणकारात् तावद्गुण एवेति तत्सिद्ध्यर्थं स च फलं च मत्यैव हन्यते\Dn{}}
\Row{\PrEn{G177}{173}Divide that remainder, multiplied by the number thought of, by the dividend. The quotient tells you by how many days to increase the multiplier. What is left is the remainder still to go at that point. If instead you first take away the stated remainder and then divide by the dividend, and the division is exact, then just what you took away is the remainder still to go. The division takes away the dividend multiplied by the number of days given by the quotient. Since that amount is an elapsed remainder, the part you set aside is the remainder still to go. If you do not subtract the stated remainder, the quantity multiplied by the number thought of exceeds the other quantity, the elapsed remainder, by just that remainder. So the remainder still to go is greater by that much. If you do subtract the stated remainder, it is the result of the subtraction that divides exactly. The factor by which the dividend was multiplied to take that amount away is the quotient for the number thought of. Adding that many days increases the remainder by the corresponding amount, and it is the elapsed remainder that increases. So the remainder still to go must decrease instead.}{मत्या हतः स शेषो यदा भाज्येन हृतः, तदा तावद्भिर्दिनैस्तद्गुणकारस्याधिक्यं स्यात्\Dn{} तत्र य शिष्यते स एव तदानीं गन्तव्यशेषः\Dn{} तत्र यद्युद्दिष्टशेषं विशोध्य भाज्येन ह्रियते तदापि निश्शेषतायां त्यक्तः शेष एव गन्तव्यशेषः\Dn{} \PrSa{G177}{173}भाज्येन ह्रियमाणे यत् फलं, तद्दिवसहतो यो भाज्यो हरणे ततस्त्यक्तः तस्य गतशेषत्वात् तत्त्यक्तशेष एव गन्तव्यशेषः\Dn{} तत्र यदि शेषो न शोध्यते तदा मतिगुणितस्यान्यस्माद् गतशेषाच्छेषेणाधिक्याद् गन्तव्यशेषस्य तावतातिरिक्तता\Dn{} तत्र यद्युद्दिष्टशेषः शोध्येत, तदा तच्छुद्धशेष एव निःशेषं ह्रियेत\Dn{} तदा यद्गुणितो भाज्यः ततस्त्यक्तः तद्धि मतिफलम्\Dn{} तावता दिनेनाधिक्ये तावता शेषस्याधिक्यं स्यात्, गतशेषस्य चाधिक्यम्\Dn{} तेन गन्तव्यशेषस्य चेन्न्यूनतैव युक्ता\Dn{}}
\Row{\Mk{mG32.306}{315}{315}{90}{90}Suppose you neither subtract nor add the stated remainder, but just multiply the first remainder by the number thought of and divide by the dividend. Then, because of the excess in the remainder still to go, at a day count equal to the old quotient times the number thought of plus the quotient just found, there must be a shortfall equal to the remainder of that division. If the division is exact, the multiplier is the divisor itself, since there can be no exact division otherwise. Now multiply the first remainder by the number thought of or by any other number you like and divide by the dividend. If you take the remainder still to go in that division, that is how much the product falls short of the other quantity. The elapsed remainder is greater by just that amount. And since the multiplied dividend represents an elapsed remainder, there is just that much elapsed remainder on that day. Here too the multiplier is the sum of the earlier quotient multiplied by the number thought of and the quotient for the number thought of. At that multiplier, then, what is left is an elapsed remainder. So if you add some remainder, divide the adjusted remainder from the divisor, and work back up the creeper, the resulting day count has an elapsed remainder equal to what you added. If you take away some remainder and the dividend then divides the result exactly, the remainder still to go is greater by just that much, and that is the remainder you get. Adding and subtracting would thus be the other way around, since the instructions say to subtract an elapsed remainder and add a remainder still to go:}{तत्र यद्युद्दिष्टशेषोऽपि न शोध्यते, नापि योज्यते, तत्र केवलो मतिहत एव प्रथमशेषो भाज्येन ह्रियते च, तदा गन्तव्यशेषस्याधिक्यात् मतिहतपूर्वफलस्य मतिफलस्य च योगतुल्येऽहर्गणे तावता शेषेण न्यूनेन भाव्यम्\Dn{} यदि निःशेषता स्यात् तदा भागहारतुल्य एव स गुणकारः, अन्यत्र निश्शेषत्वासम्भवात्\Dn{} यदा पुनस्तस्य प्रथमशेषस्य मत्यान्येन वाभीष्टेन केनचिद्धनने कृते भाज्येन ह्रियमाणस्य तस्य गन्तव्यशेषो यः तावता तस्येतरस्मान्न्यूनत्वात् तावता गतशेषस्य चाधिक्यात् मतिहतस्य भाज्यस्य च गतशेषत्वाद् गतशेष एव तावांस्तद्दिने\Dn{} तत्रापि हतपूर्वफलस्य मतिफलस्य च योग एव गुणकारत्वेन विवक्ष्यते\Dn{} ततस्तावति गुणकारे गतशेष एवावशिष्यते\Dn{} तस्माद् यंकञ्चिच्छेषं क्षिप्त्वा भाजकशेषे हृते वल्ल्युपसंहारेणानीतेऽहर्गणे क्षेपसमो गतशेषः\Dn{} यंकञ्चित् त्यक्त्वा भाज्येन निश्शेषं ह्रियते चेत् गन्तव्यशेषस्य तावताधिक्याद् गन्तव्यशेष एव स इति तत्र क्षेपणशोधनयोर्वैपरीत्यं स्याद्, यतो गतशेषस्य शोधनं गन्तव्यशेषस्य क्षेपणं चोक्तम्\Dn{}}
\VerseQ{Work out what you can multiply this by so that, after taking away its remainder, it divides exactly. Put the number thought of that you have found in the creeper, and always put the quotient next in order below it. \Src{\emph{Mahābhāskarīya} 1.42}}{“केनाहतोऽयमपनीय यथास्य शेषं\\ भागं ददाति परिशुद्धमिति प्रचिन्त्य\Dn{}\\ आप्तां मतिं तां विनिधाय वल्ल्या\\ नित्यं ह्यधोधः क्रमशश्च लब्धम्\DDn{}”}
\Row{That is what he says first. Then he says:}{इति पूर्वमुक्त्वा}
\VerseQ{If the number wanted is a remainder still to go, do the very same operation with that remainder added. \Src{\emph{Mahābhāskarīya} 1.50}}{“गन्तव्यमिष्टं यदि कस्यचित् स्याद्\\ गन्तव्ययोगादिदमेव कर्म\Dn{}”}
\Row{\PrEn{G178}{174}Since he gives a separate instruction for a remainder still to go, we can tell that his earlier instruction to take away a remainder was about the elapsed remainder. The masters’ view, then, is that you subtract an elapsed remainder and add a remainder still to go.}{\PrSa{G178}{174}इति पुनर्गन्तव्यशेषे विशेषस्योक्तत्वाद् गतशेषस्यैव पूर्वमपनयनमुक्तमिति गम्यते\Dn{} तस्माद् गतशेषस्य शोधनं गन्तव्यशेषस्य च क्षेपणमाचार्याणां मतम्\Dn{}}
\HeadD{Multiplying before the second division}
\Row{\Mk{mG32.318}{0}{0}{91}{91}Suppose that after just one division it is still the original dividend that stands above. Multiply it by some number and divide by the divisor’s remainder. If what is left is an elapsed remainder, find the corresponding day count by adding to the product of the first and second quotients the number you used in place of the number thought of to multiply the dividend. That gives the day count. Put the quotient for the number thought of below the earlier quotient. Put the number that serves as the number thought of below that, since it is to be added to the product of the quotients. If, when applying “Multiply the one below by the one above it and add the last,” you put that quotient at the very bottom and the dividend’s multiplier above it, multiplying the next-to-last entry by the one above it will not give the number you want. The reasoning just given shows that here too it is the dividend’s own multiplier that must be added to the product of the quotients. So set down the number thought of and its quotient in the reverse of the order Bhāskara gives.}{यदि सकृद्धृतेऽप्युपरिस्थो भाज्य एव चेत् येनकेनचिद्धन्येत भाजकशेषेण च ह्रियेत तत्र शिष्टे गतशेषे सति योऽहर्गणः तत्सिद्ध्यर्थं पूर्वद्वितीयफलयोर्घाते येन मतिस्थानीयेन भाज्यो हतः स च प्रक्षेप्यः, तदा तदहर्गणः स्यादिति\Dn{} तत्र तन्मतिफलमेव पूर्वफलस्याधः स्थाप्यम्\Dn{} मतिस्थानीयो राशिश्च तदधः, फलयोर्घाते तस्य क्षेप्यत्वात्\Dn{} अधउपरिगुणितमन्त्ययुगित्यस्यापि घाताद् यदि तत्फलं सर्वाधो न्यस्येत, तदुपरि च भाज्यस्य गुणकारः, तदोपान्त्येन तदूर्ध्वे हतेऽभीष्टो राशिर्न लभ्येत\Dn{} अत्रापि फलयोर्घात एव स्वभाज्यगुणकारः प्रक्षेप्यः इतीदानीं प्रतिपादितया युक्त्यैव सिद्धम्\Dn{} अतो भास्करोक्तव्यत्यासेन तौ मतितत्फलराशी स्थाप्यौ\Dn{}}
\Row{But suppose you divide the dividend by the first remainder, then multiply the dividend’s remainder by some number and divide it by that same first remainder from the divisor. How do you find the day count for an elapsed remainder equal to what is left? That is what we have to work out. To begin with, it is easy to see that if the first remainder is taken as a remainder still to go, the first quotient itself is the multiplier. The divisor exceeds the dividend multiplied by that quotient by the amount left over. That is just how much greater the divisor is, since this is what is left when it is divided by the dividend. Because the divisor is greater, it is now the dividend, and the dividend is now the divisor. Whenever one number is divided by another, the remainder is the difference between the number being divided and the divisor multiplied by the quotient. This difference is just what the original divisor has in excess of the original dividend multiplied by that quotient. So the dividend times that quotient falls short by the remainder. Fill the shortfall by adding the remainder still to go and divide, and the quotient is 1 greater than before. Without that addition, you do not get even one whole quotient here. Put in the remainder and the quotient comes up to a full 1. So when the dividend is multiplied by the first quotient, the remainder still to go is the shortfall from a quotient of exactly 1.}{यदि पुनः प्रथमशेषेण भाज्यं च हृत्वा भाज्यशेषं च येनकेनचिद्धत्वा प्रथमेन भाजकशेषेणैव हरेत्, तदा यः शिष्टः तावति गतशेषे योऽहर्गणः तदानयनं कथमित्यत्र निरूपणीयम्\Dn{} तत्र प्रथमशेषे सति गन्तव्यशेषे प्रथमफलमेव गुणकार इति तावत् सुगममेव\Dn{} तत्फलगुणिताद् भाज्यात् तद्भाजकस्य तत्र शिष्टेनाधिक्यं स्यात्\Dn{} तावताधिक्यं च भाजकस्य, भाज्यहृतस्य ह्येतच्छिष्टं शिष्यते च\Dn{} भाजकस्याधिक्यात् तस्येदानीं भाज्यता भाज्यस्य च भाजकत्वम्\Dn{} येन यद्ध्रियते यच्च तत्र शिष्टं तत्फलगुणितस्य तद्धारकस्य चान्तरमेव तच्छिष्टम्\Dn{} अन्तरं च तद्गुणिताद् भाज्याद् भाजकस्यातिरिक्तभाग एव\Dn{} तस्मात् तत्फलगुणितो भाज्यराशिस्तत्र शिष्टेन न्यून इति गन्तव्यक्षेपणेन पूरयित्वा ह्रियमाणे पूर्वफलादेकाधिकं फलं च लभ्यम्\Dn{} अत्र पुनस्तत्क्षेपाभावे फलमेकमपि न पूर्णम्\Dn{} ततः शेषं प्रक्षिप्याप्तमेकं परिपूर्णं स्यात् इति प्रथमफलेन भाज्ये गुणिते रूपफलस्यैव हृतशेषो गन्तव्य इति\Dn{}}
\Row{\PrEn{G179}{175}The factor by which the first remainder is multiplied gives the corresponding quotient when you multiply 1 by it. And when the dividend is divided by the first remainder, the first remainder is multiplied by the resulting quotient: the quotient is precisely the factor by which you multiply the divisor to subtract it. So the first quotient is taken as many times as the second quotient. At a multiplier equal to the product of the two quotients, the remainder still to go is just the first remainder multiplied by the second quotient. But the multiplier is greater than the product of the quotients by as many days as the number by which you multiply the dividend before dividing it. The remainder is increased by that multiple of the dividend and decreased by the first remainder multiplied by the second quotient. So the difference between those two is the remainder there. That difference is itself part of the dividend multiplied by the number thought of. For when you multiply the dividend by the number thought of and divide by the first remainder, you get a quotient and a remainder, and the remainder is a part of the number being divided. Since the dividend multiplied by the number thought of is greater than the first remainder multiplied by the second quotient, what remains is an elapsed remainder. So you can choose the number thought of at the second division itself. There is no rule that you first have to divide and then multiply only what is left by the number thought of.}{प्रथमशेषो येन हन्यते तेन रूपहनने तत्फलं च स्यात्\Dn{} तत्र भाज्यस्य प्रथमशेषेण हरणेऽपि तत्फलेन प्रथमशेषो हन्यत एव, यतो येन हत्वा हारको विशोध्यते तस्यैव फलत्वम्\Dn{} तस्माद् द्वितीयफलतुल्या प्रथमफलस्यावृत्तिरिति तत्फलद्वयघाततुल्ये गुणकारे द्वितीयफलहतप्रथमशेष एव गन्तव्यशेषः\Dn{} \PrSa{G179}{175}किन्तु भाज्यो येन गुणितो ह्रियते तावद्भिर्दिवसैः फलघाताद् गुणकारस्याधिक्यं स्यात्\Dn{} तदा शेषस्यापि तेन गुणितेन भाज्येनाधिक्याद् द्वितीयफलगुणितेन प्रथमशेषेण न्यूनत्वाच्च तदन्तरतुल्य एव तत्र शेषः\Dn{} तच्चान्तरमपि मतिगुणितस्य भाज्यस्यैकदेश एव, यतो मतिगुणितं भाज्यं प्रथमशेषेण हृत्वा तत्फलं च शेषश्च लभ्येते, तत्र शेषो ह्रियमाणस्यैकदेश एवेति\Dn{} द्वितीयफलगुणितात् प्रथमशेषान्मतिगुणितस्य भाज्यस्यैवाधिक्यात् तच्छेषो गतशेष एव\Dn{} एवं द्वितीयहरण एव मतिकल्पना कार्या\Dn{} न पुनर्हृत्वा शिष्टस्यैव मतिगुणना कार्येति नियमः\Dn{}}
\Row{The dividend itself, then, is the second place to choose the number thought of, and the dividend’s remainder is the third. As you move the choice farther along, you have to consider what changes in the way you work back up the creeper and in the rest of the procedure. We have explained the principle of multiplying the first remainder by the number thought of. Before going on to explain the choice at the remainder left when the first remainder divides the dividend, we must show what changes from the earlier operation if you multiply the dividend itself by the number thought of and divide by the first remainder. So we turn now to the reasoning for that earlier operation. Without adding or subtracting an additive, let us work out just the day count for the remainder as it comes out. Then the multiplier will not really be called a number thought of, since it does not have to be found by deliberation. Start with just this, then: multiply the dividend by any number you like and divide by the first remainder from the divisor. If what is left is the amount of the remainder of the revolution or the like, what is the day count? That alone will make the reasoning for working back up the creeper clear, for you cannot come to know different things all at once. After all, it is a sign of the mind that acts of knowing do not arise simultaneously. So let the question of why we add or subtract a remainder wait.}{इति द्वितीयमतिकल्पनास्थानं भाज्य एव, तृतीयस्थानमेव भाज्यशेष इति मतिकल्पनायाः स्थानोत्कर्षवशाद् वल्ल्युपसंहारादिविशेषश्चिन्त्य इति प्रथमशेषमतिहननन्यायनिरूपणानन्तरं केवलभाज्यस्य मतिहननप्रथमशेषहरणाभ्यां पूर्वस्मात् कर्मणो यो विशेषः तदुपपत्तिं निरूप्यैव प्रथमशेषहृतभाज्यशेषमतिकल्पनायुक्तिः पुनरेव निरूप्येति ततः प्राक्तनकर्मणो युक्तिरिदानीं निरूप्यते\Dn{} तत्र क्षेपस्य शोधनं क्षेपं वा कृत्वैव यथाप्राप्तस्य शेषस्याहर्गण एव निरूप्यताम्\Dn{} तेन तद्गुणकारस्य मत्याख्या नैव स्याद् विमृश्यकार्यत्वाभावात्\Dn{} तस्माद् भाज्यमिष्टेन हत्वा प्रथमेन भाजकशेषेणैव हृते यः शेषः तावति मण्डलादिशेषे सति कियानहर्गण इत्येव प्रथमं निरूप्यताम्\Dn{} तथापि वल्ल्युपसंहारयुक्तिः प्रकाशेत यतो नानाविषयज्ञानं युगपन्न स्यात्\Dn{} युगपज्ज्ञानानुत्पत्तिः खलु मनसो लिङ्गम्\Dn{} तेन शेषक्षेपशोधनयुक्तिजिज्ञासा तिष्ठतु\Dn{}}
\HeadD{How the increases and decreases combine}
\Row{Take our example of the Sun’s revolution, with 149 as the remainder still to go. The quotient from dividing the divisor by the dividend is exactly 365. That many days accumulate for each 149 still to go, up to the amount taken away here from the chosen multiple of the dividend. The increase each year equals the remainder from the divisor. When you multiply that remainder by the second quotient, it is taken just that many times. So over that many years the remainder still to go equals the first remainder multiplied by that quotient. And since it is a remainder still to go, it amounts to a decrease in the remainder. The larger increase is the dividend multiplied by the chosen number, since that is what you subtract this amount from. What is left is an elapsed remainder. That multiple of the dividend is just the increase that arises in as many days as its multiplier. So add the dividend’s multiplier to the product of the two quotients. At the resulting multiplier, the remainder of the division is an elapsed remainder. What comes out as the remainder there is thus an elapsed remainder because, when you take the difference between the increase and the decrease, the increase is greater.}{तत्रोदाहृते रविमण्डलशेषे गन्तव्ये नवमनुमिते भाजकाद् भाज्यहृतं फलं पञ्चषष्ट्युत्तरं शतत्रयमेव नवमनुमिते गन्तव्यशेषे उपचितः स्यात्, यावानिह केनचिद् गुणिताद् भाज्याद् त्यक्तो राशिः\Dn{} यतः प्रत्यब्दं भाजकशेषतुल्य उपचयः, स एव द्वितीयफलगुणितो यः तस्य तावदावृत्तत्वात् तावत्सु वर्षेषु गन्तव्यशेषः फलगुणितप्रथमशेषतुल्यः\Dn{} तस्य च गन्तव्यशेषत्वाच्छेषस्यापचय एवायम्\Dn{} तस्मादितोऽधिक उपचयः केन चिद् गुणितो भाज्यः, यतस्तस्मादेष विशोध्यते\Dn{} तत्र शेषो गत एव\Dn{} ततो येन राशिना भाज्यो गुणितः स तावद्भिर्दिनैर्जायमान उपचय एव\Dn{} तस्मात् फलद्वयघाते भाज्ये गुणकारं क्षिप्त्वा यो गुणकारो लभ्यते तत्र गतशेष एव हृतशेषः\Dn{} तस्मात् तत्र यथाप्राप्तस्य शेषस्य गतशेषत्वम्, उपचयापचययोर्विश्लेष उपचयस्याधिक्यात्\Dn{}}
\Row{\PrEn{G180}{176}To find the multiplier, which is the day count for that elapsed remainder, add together the product of the two quotients and the dividend’s multiplier. It takes just as many days as the dividend’s multiplier to build up an increase equal to that multiple of the dividend, since the day count is multiplied by the dividend. So each day the increase is just the dividend. The decrease you take from that accumulation for each year is the first remainder from the division. That is the remainder still to go for a day count equal to the first quotient. Take that quotient as many times as you take the remainder before subtracting it from the other quantity. At a day count equal to that product, the remainder still to go is just the first remainder times the second quotient. Since it is a remainder still to go, it counts as a decrease, and you subtract it from the dividend multiplied by the chosen number. So you add just those days to the product of the quotients, without multiplying them by anything. Thus the chosen multiplier of the dividend, which serves in place of the number thought of, is simply added to the product of the quotients. For the day count given by the product plus that number has the second remainder itself as its elapsed remainder.}{\PrSa{G180}{176}ततस्तावति गतशेषे गुणकारभूताहर्गणसिद्ध्यर्थं फलद्वयघातो भाज्यगुणकारश्च प्रक्षेप्यः\Dn{} भाज्यगुणकारतुल्यैर्दिनैरेव तद्गुणितभाज्यतुल्य उपचयः स्यात्, यतो दिनगणो भाज्येन हन्यते\Dn{} तस्मात् प्रतिदिनं भाज्यतुल्य एवोपचयः\Dn{} ततस्तत्समुदायात् प्रत्यब्दं योऽपचयः पूर्वहृतशेषः स प्रथमफलतुल्यस्याहर्गणस्यैव गन्तव्यशेषः\Dn{} स यावद्गुणितोऽन्यस्माच्छोध्यत इति तत्फलमपि तावता गुणनीयम्\Dn{} तद्घाततुल्यस्याहर्गणस्य स एव गन्तव्यशेषः, यो द्वितीयफलगुणितः प्रथमशेषः\Dn{} तस्य गन्तव्यशेषत्वाद् अपचयात्मकत्वाद् इष्टगुणिताद् भाज्यात् तद् विशोध्यत इति तावन्ति दिनानि केवलान्येव घाते योज्यानि, न पुनः केनचिद् गुणितानि तानि\Dn{} तस्माद् भाज्यस्य गुणकारः स इष्टराशिः मतिस्थानीयोऽपि फलघाते क्षेप्य एव\Dn{} यतस्तत्संयुक्तफलघाताहर्गणस्य स द्वितीयशेष एव गतशेषः\Dn{}}
\Row{\Mk{mG32.366}{316}{316}{0}{0}So put the dividend’s multiplier at the very bottom: it is to be added to the product of the quotients, not used to multiply another number. It is only “the last” that is said to be added, in “Multiply the one below by the one above it and add the last.” The multiplier has to be added to the product of the first and second quotients, one standing above the other. So put the number that serves as the number thought of below its quotient. Of two remainders, then, when the larger is multiplied by the number thought of and divided by the smaller, put the quotient for the number thought of immediately below the previous quotient. Put the number thought of below that. Once you work back up the creeper as instructed, at the day count equal to the resulting multiplier the remainder still to go is just the remainder from the second division. The rule applies to this too, since all it says is “Divide what is left and the other by each other in turn. Multiply by the number thought of.”}{तस्मात् तत्र भाज्यस्य गुणकारः सर्वाध एव स्थाप्यः, यतस्तस्य फलघाते क्षेपणमेव कार्यं न पुनस्तेनान्यो राशिर्गुणनीय इति\Dn{} अन्त्यस्यैव च योज्यत्वोक्तेः अधउपरिगुणितमन्त्ययुगिति प्रथमफलस्य द्वितीयफलस्य च अधउपरिस्थितयोः स गुणकारो योज्य एव, इति मतिस्थानीयस्तत्फलादध एव तत्र स्थाप्यः\Dn{} तस्माच्छेषयोर्द्वयोर्महति मत्या हतेऽल्पेन च हृतेऽत्र मतिफलं पूर्वफलादनन्तरस्थाधः स्थाप्यम्\Dn{} ततोऽप्यध एव मतिः स्थाप्या\Dn{} तत्र यथोक्तं वल्ल्युपसंहारे कृते यो गुणकारो लभ्यते तावत्यहर्गणे द्वितीयहृतशेष एव गन्तव्यशेषः\Dn{} तत्रापि योजनीयं सूत्रं ‘शेषपरस्परभक्तं मतिगुणमि’त्ये वोक्तत्वात्\Dn{}}
\Row{There is nothing in those words to indicate that you must multiply by the number thought of after the divisions in turn. All they say is that whenever you divide, the two numbers must take turns. They do not rule out including the multiplication by the number thought of in the divisions themselves. That is, they do not say you must not multiply by the number thought of before doing the second division. Besides, if you divide first and then multiply the smaller remainder by the number thought of, you divide that same entry again. That would make the divisions uneven. The entry in the divisor’s place would be divided just once, but the entry in the dividend’s place would be divided twice. They would no longer be taking turns, and it would be the entry in the dividend’s place that lost out. So the wording is more straightforward if you choose the number thought of before the second division.}{न पुनः परस्परहरणानन्तरं मतिगुणनमित्यत्र किञ्चिल्लिङ्गमस्ति\Dn{} यद्धरणं क्रियते तत् परस्परमेव कार्यम् इत्येवात्रोच्यते\Dn{} मतिगुणनस्यापि तत्रान्तर्भावो न निवार्यते\Dn{} द्वितीयहरणं मत्या गुणयित्वा न कार्यमिति\Dn{} अपिच प्रथमं हृत्वाल्पीयसः शेषस्य मतिगुणने पुनरपि तस्यैव हरणमिति हरणवैषम्यमपि स्यात्\Dn{} भाजकस्थानात् सकृदेव हृतं भाज्यस्थानाद् द्विर्हृतम् इति परस्परता हीयेतेति भाज्यस्थानगतस्य पराजय एव\Dn{} इति द्वितीयहरणात् प्रागेव मतिकल्पनायां शब्दत आर्जस्य\Dn{}}
\HeadD{Multiplying the remainder or the whole}
\Row{\PrEn{G181}{177}But it is easier to find the number thought of once that dividend, too, has been divided by the divisor’s remainder. It makes no difference if you multiply by that same number beforehand. All that choosing the number thought of is meant to do is make the division exact after the stated remainder has been subtracted from the remainder multiplied by it. That works even if you multiply the whole dividend by the same number. For the part other than the remainder has already been divided exactly, and any multiple of that part will also divide exactly by the same remainder from the divisor. The only difference is that the quotient for that part is now the earlier quotient times the number thought of. The part divided out of the remainder on the dividend side consists entirely of repetitions of the divisor’s remainder. Only the leftover part is smaller than the divisor’s remainder and does not fit it exactly. The part divided out does fit. Any multiple of that part is just a sum of copies of it. If each copy fits, their sum must fit too. So whether you use the number thought of chosen for the remainder to multiply just that remainder or the entire dividend, the difference consists only of copies of the part divided out before multiplication, and it can always be divided exactly. If adding or subtracting the desired remainder makes the multiplied leftover part divide exactly, then you can divide the whole dividend exactly too, after multiplying it by that same number thought of and making the desired correction.}{तस्मिन् भाज्ये भाजकशेषेणापि हृते मतिकल्पनायां लाघवं स्यात्\Dn{} तया मत्या प्रागेव गुणितेऽपि न कश्चिद् विशेषः, यतस्तच्छेषात् मतिगुणितादुद्दिष्टशेषे विशोधिते निःशेषहरणं स्यादिति निःशेषहरणमेव मतिकल्पनायाः प्रयोजनं, तयैव मत्या कृत्स्ने भाज्ये गुणितेऽपि\Dn{} \PrSa{G181}{177}यतः शेषादितरभागस्य निःशेषहरणं कृतं ततस्तावतो भागस्य येनकेनचिद् गुणितस्यापि तेनैव भाजकशेषेण ह्रियमाणस्य निःशेषत्वमेव स्यात्\Dn{} तत्फलस्यैव पूर्वफलान्मतिगुणत्वाद् विशेषः\Dn{} भाजकशेषस्यावृत्तिरेव भाज्यशेषस्य हृतांशः\Dn{} शेषांशस्यैव भाजकशेषादल्पत्वात् निःशेषहरणसंवादाभावः\Dn{} हृतो भागः संवदत एव\Dn{} ततस्तावतो भागस्य येनकेनचिद् गुणितस्यापि तावद्भागस्य समुदाय एव गुणितोऽपीति समुदायिनः प्रत्येकं संवादे समुदायस्यापि संवादः स्यादेव\Dn{} ततस्तच्छेषे कल्पितया मत्या गुणितेऽपि कृत्स्ने भाज्ये गुणितेऽपि यो विशेषः स मतिगुणनात् प्राक् हृतभागस्य समुदाय एवेति स सर्वथा निःशेषं हर्तुं शक्यः\Dn{} शेषादप्यभीष्टशेषं शोधयित्वा क्षिप्त्वा वा यदि निःशेषहरणं शक्यं स्यात् तर्हि कृत्स्नस्यापि भाज्यस्य तया मत्या गुणितस्येष्टक्षेपसंस्कृतस्य निःशेषहरणं शक्यं स्यात्\Dn{}}
\Row{\Mk{mG32.389}{317}{317}{0}{0}For the part of the dividend equal to the divisor’s remainder times the second quotient divides exactly. The part equal to what was left over also divides exactly once it has been multiplied by the number thought of and corrected by the remainder. There is no third part, and neither part is short of its full amount. So the whole dividend, multiplied by the number thought of and corrected by the desired remainder, leaves a quantity made up of those two parts and divides exactly. Either way you get the multiplier you want. Here put the number thought of itself in the quotient’s place below the two quotients, and put its quotient below it. For here the number thought of multiplies the product of the two quotients, while its quotient multiplies only the first quotient. Multiplying the first quotient by the second quotient times the number thought of gives the same result as multiplying the product of the two quotients by the number thought of. So you can multiply the second quotient above the number thought of by that number, then use the product to multiply the first quotient at the very top. It is the first quotient itself that has to be multiplied by the quotient for the number thought of. Add the quotient for the number thought of to the product of the number thought of and the second quotient, which is the multiplier of the first quotient. When you multiply the first quotient by that sum, you get the earlier product of the quotients times the number thought of, together with the first quotient times the quotient for the number thought of. The sum of these products is the multiplier we are looking for here.}{द्वितीयफलगुणितभाजकशेषतुल्यस्य भाज्यांशस्य निःशेषं हार्यत्वाच्च\Dn{} शेषतुल्यस्य भाज्यांशस्यापि मतिगुणितस्य शेषसंस्कृतस्यापि निःशेषं हर्तुं शक्यत्वात् तदुभयांशव्यतिरिक्तस्य तत्रासम्भवान्न्यूनत्वासम्भवाच्च कृत्स्नभाज्यस्यापि मतिगुणितस्येष्टशेषसंस्कृतस्य शिष्टस्योभयांशात्मकस्यापि निःशेषहरणं स्यादेवेत्युभयथापीष्टगुणकारः सिध्यत्येव\Dn{} तत्र फलस्थाने फलद्वयादधो मतिरेव स्थाप्या, तदधो मतिफलं च\Dn{} यतोऽत्र मत्या फलद्वयघातो गुण्यः तत्फलेन च पूर्वफलमेव\Dn{} तत्र मत्या गुणितेन द्वितीयफलेन प्रथमफले गुणिते यत् फलं स्यात् तदेव फलद्वयघाते मत्या गुणितेऽपि\Dn{} इति मत्या स्वोपरिस्थं द्वितीयफलं हत्वा तद्घातेन पुनः सर्वोपरिस्थं प्रथमफलमपि वा गुण्यतां, मतिफलेन पूर्वफलस्यैव गुण्यत्वात्\Dn{} तत्प्रथमफलगुणकारे मतिद्वितीयफलघाते मतिफलं क्षिप्त्वा तेन प्रथमफले गुणिते मतिगुणितः पूर्वफलघातः मतिहतपूर्वफलं च संयुक्तं स्यात्\Dn{} तत्फलसंयोग एव तत्र जिज्ञास्यो गुणकारः\Dn{}}
\Row{\PrEn{G182}{178}How is that the multiplier there? Here is why. We have already shown that when the remainder to be added equals what was left from dividing the divisor by the dividend, the quotient of that division is itself the multiplier. And we have shown that when you divide the dividend by that remainder, the multiplier for an elapsed remainder equal to the new remainder of the dividend is the product of the two quotients plus 1. Since you divide the dividend alone there, the number thought of is 1. It is that very 1, in the place of the number thought of, that is added after multiplying the lower entry by the upper one. The instruction is to put the quotient above and the number thought of below. So the 1 comes last and is to be added to the product of the two quotients, one above the other. Thus when the remainder to be subtracted equals the second remainder, the multiplier is the product of the quotients plus 1.}{कथं तत्र तस्य गुणकारत्वम्\Dn{} उच्यते\Dn{} यदा भाज्यहृतभाजकशेषतुल्यः क्षेप्यशेषः तदा तत्फलमेव गुणकार इति पूर्वमेव प्रतिपादितः\Dn{} तच्छेषेण च भाज्ये हृते स भाज्यशेषो यावान् तत्तुल्ये गतशेषे फलद्वयघातः सरूप एव गुणकार इत्येतच्च प्रदर्शितम्\Dn{} तत्र केवलभाज्यस्यैव हार्यत्वान्मतेरेकसंख्यत्वादध उपरिगुणिते तद्रूपमेव मतिस्थानीयं क्षेप्यम्\Dn{} \PrSa{G182}{178}तत्र फलस्योर्ध्वस्थापनं मतेरधस्थापनं चोक्तम्\Dn{} अतस्तस्य रूपस्यान्त्यत्वादुपर्यधस्थयोः फलयोर्घाते तस्य योज्यत्वं सिद्धम्\Dn{} ततो द्वितीयशेषतुल्ये शोध्यशेषे फलघातः सरूप एव गुणकारः\Dn{}}
\Row{But the desired remainder may be some other number. There is no rule that the questioner must specify one of the remainders that arise when the dividend and the divisor are divided in turn. So to find the day count belonging to the stated remainder, multiply one of the remainders from the divisions by the number thought of, make the correction for the stated remainder, and divide exactly. Merely changing the value of the remainder does not change the way you work back up the creeper or the reasoning behind it. So you can show the reasoning for working back up the creeper and the rest with any remainder you choose.}{अभीष्टशेषः पुनरन्य एव स्यात्, भाज्यभाजकयोः परस्परं ह्रियमाणयोर्ये शेषाः तेष्वन्यतम एवोद्देशकेनोद्देश्य इति नियमाभावात्\Dn{} इति तच्छेषसम्बन्ध्यहर्गणसिद्ध्यर्थं तच्छेषेष्वन्यतमं मत्या हत्वोद्दिष्टशेषं संस्कृत्य निःशेषं ह्रियते\Dn{} ततः शेषस्य संख्याभेदमात्रेण वल्ल्युपसंहारस्य तद्युक्तेश्च भेदो न स्यात्\Dn{} ततो यंकञ्चिच्छेषं कल्पयित्वापि वल्ल्युपसंहारादियुक्तिर्निरूप्यैव\Dn{}}
\HeadD{A remainder of 109}
\Row{Here too, when the dividend and divisor are divided in turn, the remainder from the dividend is 129. Let us first show the reasoning with 109 as the remainder to be subtracted. The number thought of is 2 and the quotient is 1. We have shown that when the second remainder itself, 129, is the remainder to be subtracted, the multiplier is the product of the quotients plus 1. If you double that remainder, you double the multiplier. So the earlier multiplier times the number thought of is the multiplier for a remainder of twice 129. But the remainder we want is 149 less than that. Find the day count with a remainder still to go of just the amount we need to take away, and add that count to the multiplier already multiplied by the number thought of. That gives what we want. Because that much is still to go, you have to give up that part of the multiplied remainder to make up the quotient. Take it away and the desired remainder is left. Since we want a remainder smaller by that much, subtracting the desired remainder also lets the division come out exactly. Thus, when you subtract the desired remainder from the second remainder multiplied by the number thought of, what is left equals the first remainder, the one in the divisor’s place. Divide by it and the quotient is 1.}{तत्रापि भाज्यभाजकयोः परस्परहृतयोर्यो भाज्यशेषो नवार्कसंख्यः, तत्र नवाधिकं शतं शोध्यशेषं कल्पयित्वात्र युक्तिः प्रथमं प्रदर्श्यते\Dn{} तत्र द्विसंख्या मतिः, लब्धं चैकम्\Dn{} तत्र द्वितीयशेष एव नवार्कसंख्ये शोध्यशेषे फलद्वयघातो रूपयुक्तो गुणकार इत्येतत् प्रतिपादितम्\Dn{} तद्द्विगुणे शेषे तु गुणकारश्च द्विगुणः स्यादिति पूर्वगुणकारे मतिहते द्विघ्ननवार्कतुल्ये शेषे यो गुणकारः स स्यात्\Dn{} ततो नवमनुतुल्योनशेषस्याभीष्टत्वाद् अस्माच्छेषात् तावदूनो गन्तव्यशेषो यावतोऽहर्गणस्य स्यात् तमपि मतिगुणे प्रकृत एव योजयित्वा स च लभ्यते\Dn{} तस्य गन्तव्यत्वात् तत्फलपूरणायास्य मतिगुणितशेषस्य तावानंशो देय इत्यस्मात् तावति शुद्धे अभीष्टशेषः स्यात्\Dn{} अस्मात् तावदूनस्याभीष्टत्वात् तस्मिन् सशेषे शोधिते, हरणे निःशेषत्वमपि स्यात्\Dn{} एवं सति मतिगुणिताद् द्वितीयशेषादभीष्टशेषं त्यक्त्वा प्रथमेन भाजकस्थानस्थेन शेषेण तुल्यत्वात् तेन ह्रियमाणे एकं फलं लभ्यते\Dn{}}
\Row{\Mk{mG32.417}{318}{319}{0}{0}After taking away the remainder there, 129 is left. That is exactly how much the first quotient times the dividend falls short of the divisor. So when you add the first quotient to the multiplier, you have to give up the whole 129 that is left to bring the dividend multiplied by that quotient up to the divisor. The remainder of 109 was taken out as the remainder to be subtracted, so exactly that much is left. That, then, is the day count for the whole amount.}{तत्र शेषं त्यक्ते नवार्कतुल्यं शिष्टम्\Dn{} तावतैव प्रथमफलस्य भाज्यहतस्य भाजकान्न्यूनत्वम्\Dn{} ततस्तत्र प्रथमतुल्ये गुणकारे क्षिप्ते तद्धतस्य भाज्यस्य भाजकतुल्यत्वाय शिष्टं नवार्कसङ्ख्यं कृत्स्नं देयम्\Dn{} तत्र यः शेषो नवांशातुल्यः शोध्यशेषः शोधितः तावानेव शेषः स्यादित्यशेषस्य तस्याहर्गणः सः\Dn{}}
\Row{\PrEn{G183}{179}\Mk{mG32.421}{0}{0}{92}{92}In other cases too, the multiplier is the sum of two quantities: the product of the two quotients plus 1, multiplied by the number thought of, and the first quotient multiplied by the quotient for the number thought of. Now suppose you are to multiply the product of the two earlier quotients with 1 added by the number thought of. If you separate off the 1 and multiply the product alone, you have to add back the number thought of itself. For the separated 1, when multiplied by the number thought of, equals that number, and the other part as multiplied falls short by exactly that much. Adding the number thought of makes up that part. The other part, though, is the first quotient times the quotient for the number thought of. To get it, you have to multiply the first quotient by that quotient. But if you multiply the first quotient at the top by the product of the number thought of and the second quotient with the quotient for the number thought of added, you get both parts. That multiplication is already included, then, and need not be done separately. So multiply the quotient above the number thought of by that number, add the quotient for the number thought of, and use the result to multiply the quotient above. This gives the multiplier you want. That is why the quotient for the number thought of must go below it, so that the quotient comes last. For it is only the last entry that you add to the product of the next-to-last and the entry above it. And here the quotient for the number thought of is to be added to the second quotient times the number thought of. This is always the order of the quotient entries when you multiply the smaller remainder by the number thought of. When you multiply the larger, the order is reversed.}{एवमन्यत्रापि फलद्वयघातस्य सरूपस्य मतिहतस्य, मतिफलहतस्य प्रथमफलस्य च योग एव गुणकारः\Dn{} तत्र पूर्वफलद्वयघाते रूपसहिते मत्या हन्तव्ये रूपं पृथक्कृत्य घात एव मत्या हन्येत तर्हि मतिरेव पुनस्तत्र क्षेप्या\Dn{} पृथक्कृतस्य रूपस्यापि मतिहतस्य मतितुल्यत्वात् तावतैवेतरांशस्य मतिहतस्य न्यूनत्वाच्च मतियुते सोंऽशः पूर्येत\Dn{} \PrSa{G183}{179}यः पुनरन्योंऽशः मतिफलहतपूर्वफलात्मकः तदर्थं पूर्वफलं मतिफलेन हन्तव्यम्\Dn{} तच्च मतिद्वितीयफलघातेन मतिफलसहितेन सर्वोपरिस्थे पूर्वफले हते उभयांशस्यापि लाभात् तदन्तर्भूतमेवेति तस्य न पृथग्घननं कर्तव्यमिति मत्या हतेन तदुपरिफलेन मतिफलसहितेन तदुपरिफले हते तत्राभीष्टगुणकारः स्याद् इति तत्र मतेरध एव तत्फलं स्थाप्यं तस्यान्त्यत्वसिध्यर्थम्\Dn{} अन्त्यमेव ह्युपान्त्यहते स्वोपरिस्थे योज्यम्\Dn{} अत्र मतिहते द्वितीयफले मतिफलस्य च क्षेप्यत्वम्\Dn{} तस्मात् फलपदक्रम एवमेव सर्वत्राल्पशेषस्य मतिहनने\Dn{} अधिकस्य मतिहनने च व्यत्यस्तः क्रमः\Dn{}}
\HeadD{Repeating the divisions and trimming back}
\Row{\Mk{mG32.430}{0}{0}{93}{93}The principle shown for dividing in turn is the same one you apply however often you repeat the divisions. The very same reasoning shows why you reverse addition and subtraction at an odd place. It also shows what changes according to whether the smaller or the larger of the two remainders is multiplied by the number thought of. So the principle used at the first exchange is the one to apply at each exchange thereafter. The instruction to divide in turn covers this whole set of principles. In every case trim the multiplier by the divisor and the quotient by the dividend, both to lighten the calculation and to discard the extra cycles that have been included.}{एवं परस्परहरणे यो न्यायः प्रदर्शितः, स एव मुहुरपि परस्परहरणे योज्यः\Dn{} विषमपदे क्षेपणशोधनयोर्व्यत्यासश्चोक्तन्यायेनैव सिद्धः\Dn{} शेषयोरल्पमहतोर्मतिगुणितयोर्विशेषश्च\Dn{} तस्मात् प्रथमपरस्परहरणे यो न्यायः स एव मुहुर्मुहुरपि परस्परहरणे योज्य इत्येतन्न्यायकलापस्य कृत्स्नस्यापि परिग्रहाय परस्परहरणमुक्तम्\Dn{} अत्र सर्वत्रापि गुणकारस्य भाजकतक्षणं फलस्य भाज्यतक्षणं च ग्राह्यं लाघवाय परिगृहीतानां युगान्तराणां परित्यागाय\Dn{}}
\Row{Thus, by using the number thought of for the pair of remainders as a multiplier, working back up the creeper, and trimming, you obtain the number thought of you would otherwise have had to find for the dividend and divisor as they stood before any division, and its quotient. If that number occurs to you at the start, you do not have to divide or do any of the rest. It is only because it does not come to mind that you divide in turn and go through the rest. Even after you have divided in turn, it is only if the number thought of for the two remainders still does not come to mind that you divide in turn again. The number thought of that would come to mind at the first pair of remainders can itself be obtained by working back up the creeper just as far as that place. Then trim by the dividend and divisor remainders at that place to get the quotient and the number thought of that belong there.}{तथाच परस्परहतशेषयोः गुणकार रूपया मत्या वल्ल्युपसंहारेण तक्षणेन च परस्परहरणात् प्राङ्न्यस्तयोर्भाज्यभाजकयोः हरणात् प्रागपि कल्पनीया मतिस्तत्फलं चैवानीयेते\Dn{} यदि तत्रैव सा मतिः स्फुरेत् तर्हि हरणादिकमपि न कार्यम्\Dn{} तदस्फुरणादेव परस्परहरणादिकं क्रियते\Dn{} एवं परस्परहरणेऽपि यौ शेषौ तत्रापि मत्यस्फुरणादेव पुनरपि परस्परं ह्रियते\Dn{} तत्रापि वल्ल्युपसंहारेण सकृत्परस्परहृतशेषस्थाने या मतिः स्फुरिता सापि तावत्पर्यन्तवल्ल्युपसंहारेणैव\Dn{} तद्गतभाज्यभाजकशेषाभ्यां तक्षणेन च तद्गतं फलं मतिश्च सिध्यतः\Dn{}}
\Row{\Mk{mG32.441}{320}{320}{0}{0}If you do no trimming along the way, the two results are large when you work back up the entire creeper and trim at the end. The principle is the same throughout, so the multiplier in grinding without remainders follows from just this much of the rule: “Divide what is left and the other by each other in turn. Multiply by the number thought of, and add this to the difference of the remainders. Multiply the one below by the one above it and add the last. Divide by the divisor with the smaller remainder,” and take “what is left.” That is all there is to the grinding itself.}{तत्र तक्षाकरणादेव सर्ववल्ल्युपसंहारे तक्षणे फलयोर्महत्त्वं स्यादिति सर्वत्र न्यायसाम्यात् “शेषपरस्परभक्तं मतिगुणमग्रान्तरे क्षिप्तम्\Dn{} अधउपरिगुणितमन्त्ययुगूनाग्रच्छेदभाजिते शेषम्” इत्येतदन्तन्यायेनैव तत्र निरग्रकुट्टाकारे गुणकारः सिध्यति\Dn{} एतावदेव कुट्टाकारशरीरम्\Dn{}}
\VerseQ{The grinding is clear now, lit by the rays of Āryabhaṭa and Bhāskara. At any place you can choose the number thought of and its quotient in many ways, trimming it down again and again.}{कुट्टाकारे स्पष्टे भटभास्करगोभिरुज्ज्वलेऽत्र मतिः\Dn{}\\ फलवत्यखिलेऽपि पदे कार्या बहुधा मुहुर्मुहुस्तष्टा\DDn{}}
\VerseQ{\PrEn{G184}{180}When you see a position in a large unit such as an asterism, or in any of its smaller subdivisions, find its mean position from the number of days elapsed or from the revolutions elapsed.}{\PrSa{G184}{180}ऋक्षादेर्महतोऽल्पानां तदंशादिषु कस्यचित्\Dn{}\\ दर्शने द्युगुणाद् वा तन्मध्यमं भगणाद् गतात्\DDn{}}
\VerseQ{\Mk{mG32.446}{321}{321}{0}{0}From the remainder you get the part in the higher unit and what is left of it. Its denominator then takes the place of the dividend. Those divisors can also be reduced along with the denominators of the parts.}{शेषेणोर्ध्वांशतच्छेषौ तच्छिदो भाज्यता तदा\Dn{}\\ भाजकास्ते सहैवांशच्छेदैर्वाप्यपवर्तिताः\DDn{}}
\Row{\Mk{mG32.447}{322}{330}{0}{0}This concludes the explanation of the 33 āryā verses of the chapter on mathematics in the latter part of the Great Commentary on the system of astronomy composed by the honored teacher Āryabhaṭa. It was made in the course of time for Śaṅkara. It is devoted to setting out the reasoning. It sets aside misunderstandings, clears away the tangle of bad explanations, and lays bare the hidden meaning, for the benefit of people born in every land. It shows the meaning of the chapter in gītikā verses, reveals the secrets of the whole science of the courses of the stars, and brings together the reasoning of masters who know mathematics, Mādhava and the others. It clears away every tangle of disagreement, and so the hearts of all who know the courses of the stars open like spotless lotuses. It is clear and profound, lacking nothing and containing nothing superfluous. It is the work of Nīlakaṇṭha, who pressed soma. He was born in the village of Śrīkuṇḍa, was of the line of Garga, followed Āśvalāyana, was a Bhāṭṭa, and was a householder of the house of Kelallur. Parameśvara, the god of Śvetāraṇya, had compassion on him. He was the son of Jātavedas and the elder brother of Śaṅkara, and his mother’s brother was called Jātavedas too. He learned the science of the courses of the stars from the honored Dāmodara, the son of that Parameśvara who composed the \emph{Dṛggaṇita}, and he learned the science of Vedānta from Ravi. Subrahmaṇya was his close friend. He wrote many different works on mathematics, saw many proofs, and established the truth of the matter.}{इति श्रीकुण्डग्रामजेन गार्ग्यगोत्रेणाश्वलायनेन भाट्टेन केरलसद्ग्रामगृहस्थेन श्रीश्वेतारण्यनाथपरमेश्वरकरुणाधिकरणभूतविग्रहेण जातवेदःपुत्रेण शङ्कराग्रजेन जातवेदोमातुलेन दृग्गणितनिर्मापकपरमेश्वरपुत्रश्रीदामोदरात्तज्योतिषामयनेन रवित आत्तवेदान्तशास्त्रेण सुब्रह्मण्यसहृदयेन नीलकण्ठेन सोमसुता विरचितविविधगणितग्रन्थेन दृष्टबहूपपत्तिना स्थापितपरमार्थेन कालेन शङ्कराद्यनिर्मिते श्रीमदार्यभटाचार्यविरचितसिद्धान्तव्याख्याने महाभाष्ये उत्तरभागे युक्तिप्रतिपादनपरे त्यक्तान्यथाप्रतिपत्तौ निरस्तदुर्व्याख्याप्रपञ्चे समुद्घाटितगूढार्थे सकलजनपदजातमनुजहिते निदर्शितगीतिपादार्थे सर्वज्योतिषामयनरहस्यार्थनिदर्शके समुदाहृतमाधवादिगणितज्ञाचार्यकृतयुक्तिसमुदाये निरस्ताखिलविप्रतिपत्तिप्रपञ्चसमुपजनितसर्वज्योतिषामयनविदमलहृदयसरसिजविकासे निर्मले गम्भीरे अन्यूनानतिरिक्ते गणितपादगतार्यात्रयस्त्रिंशद्वाख्यानं समाप्तम्\DDn{}}
\Row{End of the chapter on mathematics.}{गणितपादः समाप्तः\Dn{}}
\Row{May all be well.}{शुभं भूयात्\Dn{}}

\HeadB{kalakriya}{The Reckoning of Time}{The Reckoning of Time}{The third chapter of the \emph{Āryabhaṭīya}}{कालक्रियापादः}{आर्यभटीयस्य तृतीयः पादः}
\HeadC{pK01}{1\9040\0232. The parts of time and of the circle}{Verses 1–2}{The parts of time and of the circle}{आर्याः १–२}{कालक्षेत्रविभागः}
\Row{\PrEn{K001}{1}Good fortune!}{\PrSa{K001}{1}\DDn{} श्रीः\DDn{}}
\Row{The \emph{Āryabhaṭīya}, composed by the honored teacher Āryabhaṭa}{श्रीमदार्यभटाचार्यविरचितम् आर्यभटीयं}
\Row{With the commentary written by Nīlakaṇṭha of the house of Kelallur, of the line of Garga, who pressed the soma}{गार्ग्यकेरलनीलकण्ठसोमसुत्वविरचितेन भाष्येण समेतम्\Dn{}}
\Row{Now the chapter on the reckoning of time}{अथ कालक्रियापादः\Dn{}}
\VerseQ{I bow to time, which has no beginning or end, to the planets and stars that are its signs, and to the Earth. Here I show throughout how time is inferred.}{अनादिनिधनं कालं तल्लिङ्गग्रहतारकाः\Dn{}\\ नत्वा भुवं च सर्वत्रेहानुमा तस्य दर्श्यते\DDn{}}
\Row{\Mk{mK01.9}{331}{333}{0}{0}He set out all the principles of everyday mathematics in the chapter on mathematics so that they might serve in the study of time. Now begins the chapter on the reckoning of time, to show how that very time can be inferred from the different motions of the lights in the sky. If you look into it, the divisions of time familiar from the mantras, the words of praise, the accounts of what happened, the Purāṇas, and everyday life are also the basis for the divisions of space. So in the two āryā verses beginning “A year,” he carries over the familiar division of time to space:}{यच्छेषतयात्र लौकिकगणितन्यायमशेषं गणितपादेन प्रत्यपीपदत्, तमेव कालं ज्योतिर्गतिविशेषैरनुमापयितुं कालक्रियापाद आरभ्यते\Dn{} तत्र मन्त्रार्थवादेतिहासपुराणेषु लोके च प्रसिद्धः कालविभाग एव क्षेत्रविभागेऽपि मूलं निरूप्यमाणे, इति प्रसिद्धस्तद्विभाग एव क्षेत्रेऽतिदिश्यते वर्षमित्यादिनार्याद्वितयेन~—}
\VerseA{\Lat{varṣaṃ dvādaśamāsās triṃśaddivaso bhavet sa māsas tu\\\relax ṣaṣṭir nāḍyo divasaḥ ṣaṣṭiś ca vināḍikā nāḍī}\Mk{mK01.11}{334}{334}{0}{0}A year has 12 months. A month has 30 days, a day has 60 nāḍikās, and a nāḍikā has 60 vināḍikās.}{वर्षं द्वादश मासास्त्रिंशद्दिवसो भवेत् स मासस्तु\Dn{}\\ षष्टिर्नाड्यो दिवसः षष्टिश्च विनाडिका नाडी\DDn\,१\DDn{}}
\VerseA{\Lat{gurvakṣarāṇi ṣaṣṭir vināḍikārkṣī ṣaḍ eva vā prāṇāḥ\\\relax evaṃ kālavibhāgaḥ kṣetravibhāgas tathā bhagaṇāt}\Mk{mK01.12}{335}{336}{0}{0}A vināḍikā of the stars is 60 heavy syllables, or 6 breaths. So time is divided, and so is space, from the revolution on.}{गुर्वक्षराणि षष्टिर्विनाडिकार्क्षी षडेव वा प्राणाः\Dn{}\\ एवं कालविभागः क्षेत्रविभागस्तथा भगणात्\DDn\,२\DDn{}}
\Row{A year is made up of its own 12 component months. A month, on the other hand, is not made up of that many parts, but of its own 30 component days. So the days that make it up are its thirtieths. The Sanskrit \emph{tu}, “but,” marks the difference between the two ways the parts make up a whole. You have to carry \emph{tu} over to “a day has 60 nāḍikās” as well, since this division too differs from the previous one. Next, in “and a nāḍikā has 60 vināḍikās,” the “and” shows that the division goes on in the same way. These divisions are the same in solar time and in all the other reckonings.}{इति\Dn{} यथा वर्षं स्वावयवभूतैर्द्वादशभिर्मासैरारब्धं स मासः पुनर्न तथा तावतिथैरंशैरारब्धः, स्वावयवभूतैर्दिवसैस्त्रिंशतैवारब्धः\Dn{} अतस्त्रिंशांशा एव स्वावयवा दिवसा इत्युभयत्रावयवावयविसम्बन्धगतो भेदस्तुशब्देन द्योत्यते\Dn{} षष्टिर्नाड्यो दिवस इत्यत्रापि तुशब्दोऽनुवर्तनीयः, अस्यापि पूर्वस्माद् भिन्नत्वात्\Dn{} षष्टिश्च विनाडिका नाडीत्यत्र चशब्देनातःपरविभागसाम्यं द्योत्यते\Dn{} एष विभागः सौरादिषु मानेषु सर्वत्र समानः\Dn{}}
\Row{\PrEn{K002}{2}The “60 heavy syllables,” however, make “a vināḍikā of the stars.” The time it takes to pronounce a heavy syllable at a normal pace is exactly one-sixtieth of a sidereal vināḍikā. And one breath of a creature at rest is one-sixth of that same vināḍikā. This explains the saying, “The sky moves one minute in a breath.” Sixtieths of vināḍikās in other reckonings can be longer or shorter than a heavy syllable. If you keep dividing, you should keep taking sixtieths for the parts. The idea is that the same division is already made three times, and no different kind of division from then on is known. The familiar division of time runs from the year down to the heavy syllable. In exactly the same way, a revolution is divided into its component signs and the units that follow them, down to thirds. That is how the division of time is carried over to space here.}{\PrSa{K002}{2}किन्तु गुर्वक्षराणि षष्टिरार्क्षी विनाडिका, आर्क्ष्या विनाड्याः षष्ट्यंश एव मध्यमवृत्त्या गुर्वक्षरोच्चारणकालः\Dn{} स्वस्थस्य जन्तोर्निःश्वासश्च तस्या एव षडंशः\Dn{} ‘प्राणेनैति कलां भमि’त्यस्य विवरणमेतत्\Dn{} समानान्तरगतानां विनाडीनां षष्ट्यंशा गुर्वक्षरान्महान्तोऽल्पाश्च स्युः\Dn{} एवं मुहुरपि षष्ट्यंशा एव तदवयवा ग्राह्याः\Dn{} एतस्य विभागस्य त्रिरावृत्तत्वात् पुनरन्यादृशस्याप्रसिद्धत्वाच्चेति भावः\Dn{} एवं यः कालविभागः प्रसिद्धः वर्षादिगुर्वक्षरान्तः, भगणात् प्रभृति तदवयवभूतानां राश्यादीनां तत्परान्तानां विभागोऽप्येवमेवेति कालविभागस्य क्षेत्रेऽतिदेशोऽत्र क्रियत इति\DDn{} १, २\DDn{}}
\ifSan\else\par\needspace{273pt}\fi
\HeadC{pK02}{3. Meetings and vyat\81\053p\81\001tas}{Verse 3}{Meetings and vyatīpātas}{आर्या ३}{योगा व्यतीपाताश्च}
\Row{\Mk{mK02.1}{0}{0}{94}{94}You also need to know how many times any two planets meet in a cycle, since you need to know the interval between their meetings. Say you see Jupiter and Saturn, or any pair you like, meet at some time. If you want to know how much later the same two will meet again, and so on, the number of times the meeting repeats tells you the interval. So you need to know that number too. You can get it from the two planets’ revolution counts given in the chapter in gītikā verses. To show this he gives half a verse:}{द्वयोर्द्वयोर्ग्रहयोर्यावन्त एकस्मिन् युगे योगास्तेऽपि विज्ञेया एव, यतस्तयोरन्तरकालो ज्ञातव्यः\Dn{} गुरुशनैश्चराद्ययोरभीष्टयोर्यदाकदाचिद्योगो दृष्टः, ततः कियति काले पुनस्तयोरेव ततो द्वितीयो योगो भविष्यतीत्यादिज्ञाने ताभिर्योगावृत्तिभिः तदन्तरालकालस्य ज्ञेयत्वात्ता अपि ज्ञेयाः\Dn{} ताश्च गीतिकापठितैस्तयोर्भगणैरेव ज्ञेया इति तत्प्रदर्शनार्थम् आर्यार्धमाह~—}
\VerseA{\Lat{bhagaṇā dvayor dvayor ye viśeṣaśeṣā yuge dviyogās te}For any two of them, the difference between their revolutions is the number of times they meet in a cycle.}{भगणा द्वयोर्द्वयोर्ये विशेषशेषा युगे द्वियोगास्ते\Dn{}}
\Row{For each pair, what is left after subtracting one revolution count from the other is just the number of their meetings in a cycle, that is, the number of meetings of their disks. It is not only the meetings of planets with one another that you need to count. You also need the numbers of meetings of planets with their apogees and with their nodes. You need the meetings with the apogee to know the period of the cycle of a planet’s true motion, and the meetings with the node to know the period of its latitude cycle. That is why he simply says “for any two of them” and “the number of times they meet.” Whenever you want to find the meetings of a pair whose revolution counts are given here, just take the difference between their counts. What is left from that subtraction is precisely the number of meetings of that pair in the cycle. That is what it means.}{इति\Dn{} विशेषशेषा ये द्वयोर्द्वयोर्भगणयोस्त एव युगे द्वियोगाः द्वयोर्बिम्बयोगसङ्ख्येति\Dn{} न केवलं ग्रहाणामेव योगसङ्ख्या ज्ञेयाः, उच्चग्रहयोगसङ्ख्याः पातग्रहयोगसङ्ख्याश्च ज्ञेयाः\Dn{} तत्तत्स्फुटगत्यावृत्तिकालज्ञानार्थं च ग्रहोच्चयोगज्ञानं, विक्षेपपर्ययकालज्ञानार्थं ग्रहपातयोगाश्चेति द्वयोर्द्वयोर्योग इत्येवोक्तम्\Dn{} येषामिह भगणाः प्रदर्शितास्तेषु ययोर्योगा जिज्ञास्यन्ते तयोर्भगणविश्लेष एव तदा कर्तव्यः\Dn{} तद्विश्लेषणे यः शेषः स एव तयोर्युगसम्बन्धिनी योगसङ्ख्येत्यर्थः\DDn{}}
\Row{\Mk{mK02.11}{337}{337}{0}{0}In dealing with the cycles of lunar days and the like, which give periods such as months, there is occasion to consider the yogas beginning with Viṣkambha as well. In the latter half of the verse he gives their cycles and those of the vyatīpātas that occur in them:}{एवं तिथ्यादिपर्ययस्य मासादिकालात्मकस्य प्रदर्शने विष्कम्भादियोगस्यापि प्रसङ्गात् तत्पर्ययांस्तद्गतव्यतीपातपर्ययांश्च प्रदर्शयत्यूर्ध्वार्धेन~—}
\VerseA{\Lat{raviśaśinakṣatragaṇāḥ sammiśrāś ca vyatīpātāḥ}\Mk{mK02.12}{338}{338}{0}{0}The revolutions of the Sun and of the Moon among the stars, added together, are the vyatīpātas.}{रविशशिनक्षत्रगणाः सम्मिश्राश्च व्यतीपाताः\DDn\,३\DDn{}}
\Row{\PrEn{K003}{3}\Mk{mK02.13}{339}{339}{0}{0}The revolutions of the Sun and of the Moon among the stars, added together, are the vyatīpātas. If he had spoken of a “meeting” of the revolutions of the Sun and Moon among the stars, you would have understood this to mean just the meetings of their disks explained immediately before. That is why he says “added together,” to rule that out. “Added together,” \emph{saṃmiśra}, means that the two counts are fully combined. In other words, you get the number of vyatīpātas by adding the two revolution counts. So he has given the cycles of the yogas beginning with Viṣkambha. This also gives the count of each kind of vyatīpāta, the same for all three, and their motion. For in one cycle of the Sun–Moon yoga there are three vyatīpātas: the full-circle vyatīpāta, the half-circle vyatīpāta, and the Serpent’s Head.}{इति\Dn{} रविशशिनक्षत्रगणाः सम्मिश्रा व्यतीपाताः\Dn{} रविशशिनक्षत्रगणयोगा इत्युच्यमाने अनन्तरप्रदर्शितबिम्बयोगा एव प्रतीयेरन्\Dn{} अतस्तद्व्युदासार्थं संमिश्रग्रहणम्\Dn{} संमिश्रा रविशशिनक्षत्रगणाः सम्यङ् मिश्रो येषां ते संमिश्राः तयोर्भगणयोः सङ्ख्यासम्मिश्रणे व्यतीपातसङ्ख्या ज्ञेयेत्यर्थः\Dn{} \PrSa{K003}{3}इति विष्कम्भादियोगपर्ययाः प्रदर्शिताः\Dn{} व्यतीपातानां प्रत्येकं तावत्यः सङ्ख्या गतिश्च तेनैव सिद्धाः यत एकस्मिंश्चन्द्रार्कयोगपर्ययेऽत्र त्रयो व्यतीपाताः चक्रव्यतीपातश्चक्रार्धव्यतीपातः सार्पमस्तकश्च\Dn{}}
\Row{Bhāskara also says:}{भास्करश्चाह~—}
\VerseQ{\Mk{mK02.21}{340}{340}{0}{0}When the sum of the Sun and Moon is half a circle, there is Vyatīpāta; at a full circle there is Vaidhṛta; and at the end of Maitra there is the Serpent’s Head. \Src{\emph{Mahābhāskarīya} 4.35}}{“सूर्येन्दुयोगे चक्रार्धे व्यतीपातोऽथ वैधृतः\Dn{}\\ चक्रे च मैत्रपर्यन्ते विज्ञेयः सार्पमस्तकः\DDn{}”}
\Row{The \emph{Sūryasiddhānta} also says there are three vyatīpātas:}{सूर्यसिद्धान्तेऽपि त्रिसङ्ख्यत्वमुक्तं व्यतीपातानां,}
\VerseQ{\Mk{mK02.23}{341}{341}{0}{0}The three dreadful vyatīpātas, and likewise the three gaṇḍāntas. \Src{\emph{Sūryasiddhānta} 11.22}}{“व्यतीपातत्रयं घोरं गण्डान्तत्रितयं तथा\Dn{}”}
\Row{The sum of the positions of the Moon and the Sun, which comes up here in passing, works in just this way. The connection is hinted at by \emph{ca}, “and.”}{इति\Dn{} यः पुनरिह प्रासङ्गिकतया प्राप्तावसरः चन्द्रार्कयोगः स चैवंभूत इति तत्सङ्गतिश्चकारेण सूच्यते\DDn\,३\DDn{}}
\ifSan\else\par\needspace{306pt}\fi
\HeadC{pK03}{4. High and low, and the years of Jupiter}{Verse 4}{High and low, and the years of Jupiter}{आर्या ४}{उच्चनीचपरिवर्ता गुर्वब्दाश्च}
\Row{To find a lunar day, a half lunar day, or a yoga, you first find the true positions of the Moon and Sun and then take their difference or their sum. You do not use the rule of three to find a mean difference or sum from their revolution counts. So the difference and the sum of planetary revolution counts are useful only in the grinding. That grinding is used in testing planetary motion and in casting birth charts, and neither is dealt with at length here. But the difference between the revolution counts of a planet and its apogee is used extensively here in calculating true positions, and the corresponding mean position has to be found at all times. And so he says:}{तत्र तिथिकरणयोर्ज्ञाने योगज्ञाने च चन्द्रार्कौ स्फुटीकृत्यैव तद्विश्लेषो योगो वा कार्य इति, तद्भगणैर्न त्रैराशिकेन मध्यमानयनं कार्यमिति, ग्रहभगणविश्लेषयोगयोः कुट्टाकार एवोपयोगः\Dn{} तत्कुट्टाकारस्य च ग्रहगतिपरीक्षायां जातके चोपयोग इति तयोर्नात्र प्राचुर्येण व्यवहारः\Dn{} ग्रहोच्चभगणान्तरेणेह प्राचुर्येण स्फुटकर्मण्युपयोगात् तन्मध्यमानयनं च सार्वकालीनमेवेत्यत आह~—}
\VerseA{\Lat{svoccabhagaṇāḥ svabhagaṇair viśeṣitāḥ svoccanīcaparivartāḥ}The difference between the revolutions of a planet and those of its own apogee is the number of its turns on its circle of high and low.}{स्वोच्चभगणाः स्वभगणैर्विशेषिताः स्वोच्चनीचपरिवर्ताः\Dn{}}
\Row{\Mk{mK03.5}{342}{342}{0}{0}“The difference between the revolutions of a planet and those of its own apogee”: subtract the revolutions of the slow apogee from those of the planet, and subtract the revolutions of the planet from those of its fast apogee. The respective remainders are “the number of its turns on its circle of high and low.” That is how many turns each planet makes in a cycle on its slow circle of high and low and on its fast one, respectively. The idea is that you should also use those counts to find the mean position, just as you do for a planet.}{इति\Dn{} स्वोच्चभगणाः स्वभगणैर्विशेषिताः स्वभगणेभ्यो मन्दोच्चभगणान् विशोध्य शीघ्रोच्चभगणेभ्यः स्वभगणांश्च विशोध्य ये ये शिष्टा लब्धास्ते ते स्वोच्चनीचपरिवर्ताः\Dn{} स्वस्य स्वस्य प्रतियुगं मन्दोच्चनीचवृत्ते शीघ्रोच्चनीचवृत्ते च तावन्तः परिवर्ताः स्युः\Dn{} ततस्तैर्ग्रहवन्मध्यमानयनमपि कार्यमित्यभिप्रायः\Dn{}}
\Row{He will say later:}{वक्ष्यति च~—}
\VerseQ{On the circumference of the circle the planets go around with their mean motion. \Src{\emph{Āryabhaṭīya} 3.19}}{“वृत्तपरिधौ ग्रहास्ते मध्यमचारं भ्रमन्त्येव\Dn{}”}
\Row{The motion he calls “their mean motion” there is found from these counts and the number of days elapsed, by the rule of three. This already follows from the principle of the meetings of any two bodies, but he states it again so that it can be understood on its own. The purpose is to show the motion on a planet’s own circle of high and low, so this is not redundant.}{इति\Dn{} तत्र यो मध्यमचारत्वेन विवक्षितः स एतैरहर्गणेन च त्रैराशिकेनानेय इति\Dn{} द्वियोगन्यायेन सिद्धेऽपि विविच्य ग्रहणाय पुनरपि तदुक्तिरित्यस्य स्वोच्चनीचवृत्तगतिप्रदर्शनपरत्वात् न पौनरुक्त्यमिति\Dn{}}
\Row{\PrEn{K004}{4}He now uses the revolution counts already given to show the different measures of time. In the Jovian reckoning, even the year is defined by Jupiter’s passage through one sign. The years can be given different names to suit their different characters, which depend on the region Jupiter occupies. This gives a cycle of 12 Jovian years. There is also a cycle of five years, called Saṃvatsara, Parivatsara, Iḍāvatsara, Anuvatsara, and Vatsara. If you ask when both cycles end together, you find that they are both complete when the count reaches 60 years. That is the familiar cycle of 60 years, the first of which is called Prabhava and the last Kṣaya. You can use it to tell how much time has elapsed, and the day count is the means to that knowledge. So he begins by showing what the Jovian year is:}{\PrSa{K004}{4}प्रदर्शितैर्भगणैर्मानविशेषान् प्रदर्शयन् बार्हस्पत्यस्य मानस्य संवत्सरात्मकत्वस्यापि बृहस्पतिराशिचारात्मकत्वात् तदधिष्ठितप्रदेशवशाज्जायमानानां तद्विशेषाणां तत्तदनुरूपसंज्ञाविशेषसम्भवाच्च तद्द्वादशसंवत्सरात्मकतत्पर्ययो यः, यच्च पञ्चसंवत्सरात्मकं युगं संवत्सरपरिवत्सरेडावत्सरानुवत्सरवत्सराख्यं. तयोरुभयोर्यदा युगपत्समाप्तिरिति निरूप्यमाणेऽब्दगणे षष्टिमिते तस्य परिसमाप्तिरवगम्यत इति प्रभवादिक्षयपर्यन्तः स षष्ट्यब्दगणो लोके प्रसिद्धः\Dn{} तद्द्वारा च गतकालविज्ञानम् इत्यहर्गणस्य तद्द्वारत्वात् प्रथमं बार्हस्पत्याब्दं प्रदर्शयति~—}
\VerseA{\Lat{gurubhagaṇā rāśiguṇās tv āśvayujādyā guror abdāḥ}The revolutions of Jupiter, multiplied by the signs, are the years of Jupiter, which begin with Āśvayuja.}{गुरुभगणा राशिगुणास्त्वाश्वयुजाद्या गुरोरब्दाः\DDn\,४\DDn{}}
\Row{\Mk{mK03.17}{343}{343}{0}{0}“The revolutions of Jupiter, multiplied by the signs, are the years of Jupiter.” This gives the number of Jovian years in a cycle. From this, find the current Jovian year by the rule of three. To do so, multiply Jupiter’s completed revolutions by the number of signs and add them to its mean position. From this you can tell which year of the cycle is current. These years “begin with Āśvayuja.”}{इति\Dn{} गुरुभगणा राशिगुणा गुरोरब्दा युगसम्बन्धिनो बार्हस्पत्याब्दाः स्युः\Dn{} ततस्त्रैराशिकाद् वर्तमानबार्हस्पत्याब्दो विज्ञेयः\Dn{} ततस्तदर्थं तन्मध्यमे तदतीतभगणा राशिगुणाः क्षेप्याः\Dn{} ततो वर्तमानसंवत्सरश्च ज्ञेयः\Dn{} ते चाश्वयुजाद्याः\Dn{}}
\Row{The \emph{Sūryasiddhānta} gives the calculation:}{उक्तं च सूर्यसिद्धान्ते तदानयनं~—}
\Row{\Mk{mK03.24}{0}{0}{95}{95}Multiply Jupiter’s completed revolutions by 12 and add the signs it has gone through in its present revolution. Cast out sixties. This gives the years beginning with Vijaya.}{“द्वादशघ्ना गुरोर्याता भगणा वर्तमानकैः\Dn{}\\ राशिभिः सहिताः शुद्धाः षष्ट्या स्युर्विजयादयः\DDn{}” इति\DDn\,४\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pK04}{5. Years, months, and days}{Verse 5}{Years, months, and days}{आर्या ५}{सौरचान्द्रसावननाक्षत्राणि}
\Row{He goes on, still speaking only of human measures of time:}{पुनरपि मानुषाण्येव मानान्याह~—}
\VerseA{\Lat{ravibhagaṇā ravyabdā raviśaśiyogā bhavanti śaśimāsāḥ\\\relax ravibhūyogā divasā bhāvartāś cāpi nākṣatrāḥ}\Mk{mK04.2}{344}{344}{0}{0}The revolutions of the Sun are solar years. The meetings of the Sun and the Moon are lunar months. The meetings of the Sun and the Earth are civil days, and the turns of the stars are sidereal days.}{रविभगणा रव्यब्दा रविशशियोगा भवन्ति शशिमासाः\Dn{}\\ रविभूयोगा दिवसा भावर्ताश्चापि नाक्षत्राः\DDn\,५\DDn{}}
\Row{\Mk{mK04.3}{345}{345}{0}{0}“The revolutions of the Sun are solar years.” A revolution of the Sun is made up of 12 months, from Aries through Pisces. He has already said that the revolutions start at Aries, in the words “from sunrise at Laṅkā on Wednesday, at the beginning of Aries.”}{इति\Dn{} रविभगणा रव्यब्दाः\Dn{} मेषादिमीनान्तैर्द्वादशभिर्मासैरारब्धा रविभगणाः\Dn{} भगणानां मेषादित्वं च ‘बुधाह्न्यजार्कोदयाच्च लङ्कायामि’त्युक्तम्\Dn{}}
\Row{“The meetings of the Sun and the Moon are lunar months.” Not the sum of the revolutions of the Sun and the Moon. A month ends when their disks meet. Their drawing apart and their drawing together are the two half months.}{रविशशियोगाः शशिमासा भवन्ति\Dn{} न पुना रविशशिभगणयोगाः\Dn{} तयोर्बिम्बयोगान्त एको मासः\Dn{} विप्रकर्षसन्निकर्षौ चार्धमासौ\Dn{}}
\Row{“The meetings of the Sun and the Earth are civil days.” Here again he means only meetings of the disks. So the days are the difference between the revolution counts of the Sun and the Earth. The revolutions of the Sun, the Moon, and the Earth have already been given:}{रविभूयोगा दिवसाः\Dn{} अत्रापि बिम्बयोगा एव\Dn{} तस्माद् रविभूभगणानां वियोगा दिवसाः\Dn{} उक्ताश्च रविशशिभुवां भगणाः~—}
\VerseQ{\Mk{mK04.15}{346}{348}{0}{0}In a cycle the Sun makes 4,320,000 revolutions, the Moon 57,753,336, and the Earth 1,\allowbreak{}582,\allowbreak{}237,\allowbreak{}500 eastward. \Src{\emph{Āryabhaṭīya} 1.3}}{“युगरविभगणाः ख्युघृ शशि चयगियिङु शुछ्लृ कु ङिशिबुण्लृख्षृ प्राक्\Dn{}”}
\Row{\PrEn{K005}{5}By a meeting of any pair he means only that the two lie on one line as seen by the observer. The disks of any two planets cannot actually meet, because, as he will explain, their orbits are different. The \emph{Sūryasiddhānta} also says:}{\PrSa{K005}{5}इति\Dn{} द्रष्ट्रपेक्षयै कसूत्रगतत्व एव द्वयोर्द्वयोर्योगश्च विवक्षितः\Dn{} न पुनर्द्वयोर्द्वयोर्ग्रहयोर्बिम्बयोगः सम्भवति, कक्ष्याभेदस्य वक्ष्यमाणत्वात्\Dn{} तदुक्तं सूर्यसिद्धान्तेऽपि~—}
\VerseQ{\Mk{mK04.20}{349}{349}{0}{0}This scheme is set out to tell what will come to be and what will not for people. The planets travel their own paths, lying far from one another. \Src{\emph{Sūryasiddhānta} 7.24}}{“भावाभावाय लोकानां कल्पनेयं प्रदर्शिता\Dn{}\\ स्वमार्गगाः प्रयान्त्येते दूरमन्योन्यमाश्रिताः\DDn{}”}
\Row{\Mk{mK04.21}{350}{350}{96}{96}And so the number of days is exactly the difference between the revolutions of the Sun and those of the Earth. The very word “days” tells us that these are civil days, because the primary meaning of “day” is the civil day alone. It is only by extension that the word is applied to the Sun, the Moon, and the rest.}{इति\Dn{} अतो रविभूभगणान्तरतुल्या एव दिवसाः\Dn{} दिवसशब्देनैषां सावनत्वमपि सिद्धं, यतः सावन एव दिवसशब्दो मुख्यतया वर्तते\Dn{} लक्षणयैवार्कचन्द्रादिषु\Dn{}}
\HeadD{Sidereal days and sidereal months}
\Row{\Mk{mK04.25}{351}{351}{0}{0}“And the turns of the stars are sidereal days.” “Days” carries over from what came before. A sidereal day is one turn of the stars, Aśvinī and the rest, as they go around westward. In other words, the revolutions of the Earth are precisely the sidereal days. Or else “sidereal” can refer to a circuit of the asterisms from Aśvinī through Pūṣan’s asterism. What follows in that case is that it means a month reckoned by the asterisms.}{भावर्ताश्चापि नाक्षत्राः\Dn{} दिवसा इत्यनुवर्तते\Dn{} भानामश्विन्यादीनामावर्तः प्रत्यग्भ्रमणं नाक्षत्रो दिवसः\Dn{} भूभगणा एव नाक्षत्रा दिवसा इति यावत्\Dn{} यद्वा अश्विन्यादीनां पौष्णान्तानां नक्षत्राणां परिवर्तो नाक्षत्रः\Dn{} नक्षत्रसम्बन्धी मास इति चार्थात् सिध्यति\Dn{}}
\Row{It is only by extension that the words “month” and the like are used in other systems of reckoning. The primary meaning of “month” is the lunar month alone:}{लक्षणयैव हि मानान्तरेषु मासादिशब्दा वर्तन्ते\Dn{} तत्र मासशब्दश्चान्द्र एव मुख्यतया वर्तते\Dn{}}
\VerseQ{\Mk{mK04.33}{352}{352}{0}{0}What is called the beginning of the month is when offerings are made to Indra and Agni. Agni and Soma are there at the middle, and the ancestors and Soma at the end.}{“इन्द्राग्नी यत्र हूयेते मासादिः स प्रकीर्तितः\Dn{}\\ अग्नीषोमौ स्थितौ मध्ये समाप्तौ पितृसोमकौ\DDn{}”}
\Row{That is how the learned define a month. Since a revolution of the Moon is close in length to a month, it is the month that it has a connection with, not the day or any such unit, or the year. So the right thing to call a revolution of the Moon is a month. That is also why it is only in this sense that the word “month” can properly be used by extension for it.}{इति हि मासलक्षणं वदन्ति सन्तः\Dn{} तत्र चन्द्रभगणस्य मासासन्नत्वात् मासेनैव च सम्बन्धः, न पुनर्दिवसादिना संवत्सरेण च\Dn{} तस्माच्चन्द्रभगणस्य मासत्वमेव युक्तम्\Dn{} तस्मात् तत्रैव मासशब्दस्य लक्षणाव्यापारोऽपि युज्यते\Dn{}}
\Row{\Mk{mK04.38}{353}{353}{0}{0}In the reckoning by Jupiter, a passage of Jupiter through a sign is likewise a year, since it is close to a year. In just this way, a revolution of the Moon is a month. And a westward turn of the stars is a day, precisely because it is close in length to a westward turn of the Sun.}{बार्हस्पत्यमाने बृहस्पतिचारोऽपि संवत्सर एव, तस्य संवत्सरासन्नत्वात्\Dn{} तथा चन्द्रभगणोऽपि मास एव\Dn{} तथा भानां प्रत्यग्भ्रमणमपि दिनमेव, तस्यापि रविप्रत्यग्भ्रमणासन्नत्वादेव\DDn\,५\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pK05}{6. Intercalary months and omitted days}{Verse 6}{Intercalary months and omitted days}{आर्या ६}{अधिमासा अवमदिनानि च}
\Row{The number of days elapsed is worked out from the solar years, lunar months, and civil days given here, together with the intercalary months and omitted lunar days. So he gives those last two as well:}{अत्रोक्तैः सौरचान्द्रसावनात्मकैर्वर्षमासदिवसैरधिमासावमाभ्यां चाहर्गण आनीयत इति तावप्याह~—}
\VerseA{\Lat{adhimāsakā yuge te ravimāsebhyo 'dhikās tu ye cāndrāḥ\\\relax śaśidivasā vijñeyā bhūdivasonās tithipralayāḥ}The lunar months that a cycle has beyond its solar months are the intercalary months. The lunar days less the civil days are the omitted lunar days.}{अधिमासका युगे ते रविमासेभ्योऽधिकास्तु ये चान्द्राः\Dn{}\\ शशिदिवसा विज्ञेया भूदिवसोनास्तिथिप्रलयाः\DDn\,६\DDn{}}
\Row{\PrEn{K006}{6}\Mk{mK05.3}{354}{354}{97}{97}What this says is that the number of intercalary months in a cycle is exactly the amount by which the Moon’s revolutions in a day of Brahmā exceed 13 times the Sun’s revolutions. For you get the lunar months by subtracting just the Sun’s revolutions from the Moon’s. Subtract 12 times the Sun’s revolutions from that, and you get the intercalary months. For in each year, divide the degrees the Moon travels beyond 13 revolutions by 12, and you get the extra lunar days. So there are 11 extra lunar days and a fraction each year.}{\PrSa{K006}{6}इति\Dn{} त्रयोदशहतरविभगणेभ्यः कल्पचन्द्रभगणानां यावद्भिराधिक्यं तावन्त एव युगेऽधिमासा इत्युक्तं भवति, यतश्चन्द्रभगणात् केवलरविभगणं विशोध्य चान्द्रमासा लभ्यन्ते\Dn{} तेभ्योऽपि पुनर्द्वादशहतान् रविभगणान् विशोध्याधिमासाश्च लभ्यन्ते, यतः प्रत्यब्दं ये त्रयोदशशशिभगणातिरिक्ताश्चन्द्रभुक्तभागाः तेषु द्वादशहृतेषु अधिकतिथयश्च लभ्यन्ते\Dn{} अतः प्रत्यब्दमेकादशाधिकतिथयः सावयवाः स्युः\Dn{}}
\Row{Why does dividing by 12 give that number? Here is why:}{कुतस्तेषां द्वादशहरणात् तत्सिद्धिः\Dn{}}
\VerseQ{What the Moon travels eastward away from the Sun, day after day, is the measure of lunar time. A lunar day is to be reckoned as 12 degrees. \Src{\emph{Sūryasiddhānta} 14.12}}{“अर्काद्विनिस्सृतः प्राचीं यद् यात्यहरहः शशी\Dn{}\\ तच्चान्द्रमानमंशैस्तु ज्ञेया द्वादशभिस्तिथिः\DDn{}”}
\Row{\Mk{mK05.9}{0}{0}{98}{98}As that verse says, divide the degrees the Moon has traveled east of the Sun by 12, and you get the lunar days. The very fact that the lunar months outnumber the solar months shows that they are shorter. For something like grain, measured out with a small measure, comes to a greater number than it does with a large one. In the same way, a cycle measured by the shorter lunar day comes to a greater number than it does when measured by the longer civil day. So the lunar days in a cycle outnumber its civil days. Just as many lunar days as there are beyond the civil days have disappeared into the civil days, so it makes sense to call these extra ones “omitted lunar days.”}{इति वचनादादित्यात् प्राग्गतानां चन्द्रभुक्तभागानां द्वादशभिर्हरणेन तिथिसिद्धेः\Dn{} चान्द्रमासानां सौरमासेभ्यः सङ्ख्ययाधिक्यादेव परिमाणतोऽल्पत्वमपि सिद्धम्\Dn{} यतोऽल्पेन मीयमानं वस्तु धान्यादिकं महता मानेन मीयमानात् सङ्ख्ययातिरिच्यते, एवं महता सावनदिवसेन मीयमानाद् युगात् ततोऽल्पेन चान्द्रदिवसेन मीयमानं युगमतिरिच्यत इति युगसावनाद् युगचान्द्रदिवसानां सङ्ख्ययाधिक्यम्\Dn{} तावतीनां तिथीनां सावनेषु प्रलीनत्वात् सावनेभ्योऽतिरिक्तानां चान्द्रदिनानां तिथिप्रलयोक्तिर्युज्यते\DDn\,६\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pK06}{7\9040\0238. The years of people, of the ancestors, and of the gods}{Verses 7–8}{The years of people, of the ancestors, and of the gods}{आर्याः ७–८}{मनुष्यपितृदिव्यवर्षाणि}
\Row{\Mk{mK06.1}{355}{356}{0}{0}Now that he has set out the six human measures of time, he shows what the measures of the ancestors, the gods, and Prajāpati are:}{एवं मानुषाणि षण्मानानि प्रतिपाद्य पित्र्यदिव्यप्राजापत्यानां मानानां स्वरूपं दर्शयति~—}
\VerseA{\Lat{ravivarṣaṃ mānuṣyaṃ tad api triṃśadguṇaṃ bhavati pitryam\\\relax pitryaṃ dvādaśaguṇitaṃ divyaṃ varṣaṃ samuddiṣṭam}A year of the Sun is a year of human beings. Thirty of these are a year of the ancestors, and 12 years of the ancestors are what is called a year of the gods.}{रविवर्षं मानुष्यं तदपि त्रिंशद्गुणं भवति पित्र्यम्\Dn{}\\ पित्र्यं द्वादशगुणितं दिव्यं वर्षं समुद्दिष्टम्\DDn\,७\DDn{}}
\VerseA{\Lat{divyaṃ varṣasahasraṃ grahasāmānyaṃ yugaṃ dviṣaṭkaguṇam\\\relax aṣṭottaraṃ sahasraṃ brāhmo divaso grahayugānām}\Mk{mK06.3}{357}{357}{0}{0}A thousand years of the gods, times 12, are the cycle that all the planets share. A thousand and eight of these cycles of the planets are a day of Brahmā.}{दिव्यं वर्षसहस्रं ग्रहसामान्यं युगं द्विषट्कगुणम्\Dn{}\\ अष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानाम्\DDn\,८\DDn{}}
\Row{\PrEn{K007}{7}By saying again, “A year of the Sun is a year of human beings,” he shows that the primary meaning of “year” is the solar year alone. Elsewhere the word is used by extension. “Thirty of these are a year of the ancestors.” The ancestors live on the disk of the Moon, and at the new moon the Sun is directly overhead for them. That is their noon. So the Sun rises for them halfway through the dark half of the month, and their day is the latter half of the dark half and the first half of the bright half. Their night is the latter half of the bright half and the first half of the dark half.}{इति\Dn{} रविवर्षं मानुष्यमित्यनुवादेन संवत्सरशब्दस्य रविवर्ष एव मुख्यतया वृत्तिः, अन्यत्र तु लक्षणयेति द्योत्यते\Dn{} तदपि त्रिंशद्गुणं भवति पित्र्यमिति पितॄणां शशिमण्डलगतत्वादमावास्यायां च शशिनः समोपरिष्टात् सूर्यावस्थितेस्तदैव तेषां मध्याह्नः\Dn{} अत एवापरपक्षमध्ये चोदय इत्यपरपक्षोत्तरार्धं पूर्वपक्षाद्यार्धं च तेषां दिवसः\Dn{} \PrSa{K007}{7}पूर्वपक्षान्त्यार्धमपरपक्षाद्यार्धं च रात्रिः\Dn{}}
\Row{So a lunar month is one day and night for them. And there are 12 months in a year. So in 30 years they have 360 days and nights. That makes 30 human years one year of theirs. And 12 years of the ancestors are what is called a year of the gods. So it follows that a year of the gods is 360 human years.}{अतश्चान्द्रमासोऽहोरात्रः\Dn{} मासाश्च प्रत्यब्दं द्वादश\Dn{} अतः संवत्सराणां त्रिंशति षष्ट्युत्तरशतत्रयसङ्ख्यास्तेषाम् अहोरात्राः\Dn{} अतो मानुष्यैस्त्रिंशताब्दैः तेषामेकं वर्षं स्यात्\Dn{} पित्र्यं वर्षं द्वादशगुणितं दिव्यं वर्षं स्यात्\Dn{} एवं सति मानुष्यैः षष्ट्युत्तरशतत्रयसङ्ख्यैः दिव्यं वर्षं स्यादिति सिद्धं भवति\Dn{}}
\Row{But isn’t it a solar month that he has made a day of the ancestors here? The “these” in “Thirty of these” naturally refers back to the solar year he has just mentioned. There is nothing wrong with that. Later, in the verse beginning “The gods see the Sun up for half a solar year,” he makes the lunar month itself the day of the ancestors. So we know that their day and night is the lunar month, not the solar month. The qualification “who live on the Moon” itself gives the reason: because they live on the Moon. So it is lunar months alone, not solar months, that are days of the ancestors.}{ननु सौरमासस्यैव हि पित्र्यदिनत्वमत्रोक्तं, तदपीत्यत्र तच्छब्देन प्रकृतस्य सौरस्यैव परामर्शो युज्यत इति चेत्\Dn{} नैष दोषः\Dn{} ‘रविवर्षार्धं मनुजाः’ इति चान्द्रमासस्यैव पित्र्यदिनत्वेन वक्ष्यमाणत्वात् स एव पितॄणामहोरात्रः, न सौर इति निश्चीयते\Dn{} शशिगा इति विशेषणं च हेतुगर्भं शशिगत्वादित्यर्थः\Dn{} तस्माच्चान्द्राणामेव पित्र्यदिनत्वं न सौराणाम्\Dn{}}
\Row{But then, in “12 years of the ancestors are what is called a year of the gods,” it ought to take 12 actual years of the ancestors to make a year of the gods. Wouldn’t a year of the gods then be 360 lunar years, not 360 solar years? That is not right either. For later he says, “The gods see the Sun up for half a solar year,” and so on. It is to agree with that statement that he says, “Thirty of these are a year of the ancestors.” The implication that a day of the ancestors is solar will be ruled out in the chapter on the sphere. So “Thirty of these are a year of the ancestors” is only an approximation. He gives it as an approximation because what he mainly has to explain is the year of the gods, and he makes the statement fit that. There is nothing wrong with it.}{तर्हि ‘पित्र्यं द्वादशगुणितं दिव्यं वर्षमि’त्यत्रापि पित्र्याब्दानामेव द्वादशगुणितानां दिव्यवर्षत्वं युक्तम्\Dn{} तथा सति चन्द्राब्दैरेव षष्ट्युत्तरशतत्रयसङ्ख्यैरेकं दिव्यं वर्षं स्यात् न सौरैरिति चेत्\Dn{} तच्च न युक्तम्\Dn{} ‘रविवर्षार्धं देवाः पश्यन्त्युदितं रविमि’त्यादिवक्ष्यमाणत्वादिति\Dn{} तदनुगुणतयैव ‘तदपि त्रिंशद्गुणं भवति पित्र्यमि’त्युक्तम्\Dn{} तेन प्राप्तं पित्र्यदिनस्य सौरत्वं गोलपादे निराकरिष्यते च\Dn{} तस्मात् प्रायिकत्वमेव ‘तदपि त्रिंशद्गुणं भवति पित्र्यमि’त्यस्य\Dn{} तस्य प्रायिकतयोक्तिश्च दिव्यवर्षस्य प्राधान्येन प्रतिपाद्यत्वात् तदानुगुण्याच्चैवेति न कश्चिद् दोषः\Dn{}}
\HeadD{The shared cycle and Brahmā’s day}
\Row{\Mk{mK06.28}{0}{0}{99}{99}In “A thousand years of the gods, times 12, are the cycle that all the planets share,” the qualification “that all the planets share” rules out the cycles of two or more particular planets. When two planets complete whole revolutions at the same time, that interval is a cycle for those two alone. So each pair of planets has its own cycle. This is why the \emph{Sūryasiddhānta} too says:}{‘दिव्यं वर्षसहस्रं ग्रहसामान्यं युगं द्विषट्कगुणमि’त्यत्र युगस्य ग्रहसामान्यमित्येतद्विशेषणं द्व्यादिग्रहयुगव्यावृत्त्यर्थम्\Dn{} यत्र द्वयोर्ग्रहयोरपि युगपद् भगणपरिपूर्तिः स्यात् तत् तयोरेव युगम्\Dn{} एवं द्वयोर्द्वयोर्ग्रहयोः पृथक् पृथग् युगं भिद्यते\Dn{} अत एव सूर्यसिद्धान्तेऽपि~—}
\VerseQ{A 24th of a cycle is the cycle of the Sun and the Moon.}{“चतुर्विंशो युगस्यांशः सूर्याचन्द्रमसोर्युगम्\Dn{}”}
\Row{\Mk{mK06.33}{358}{358}{0}{0}So the cycle common to all the planets is 1,000 years of the gods times 12. By expressing “times 12” as “times two sixes,” \emph{dviṣaṭkaguṇam}, he shows that the two halves are different in character.}{इत्युक्तम्\Dn{} तस्मात् सर्वेषां साधारणं युगं यत् तद् द्विषट्कगुणं दिव्यं वर्षसहस्रम्\Dn{} द्विषट्कगुणमित्यनेन तस्यार्धयोर्वैधर्म्यं द्योत्यते\Dn{}}
\Row{\PrEn{K008}{8}\Mk{mK06.36}{359}{359}{0}{0}With “A thousand and eight of these cycles of the planets are a day of Brahmā,” he gives the measure of time for Brahmā. Here “day” means just the day, not the day and night together. So the night is just as long. 360 such days and nights make one year for him too. 100 of those years make up his lifetime. And the same words hint that the time after that, when everything has sunk back, is just as long.}{‘अष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानामि’त्यनेन ब्राह्ममानं प्रदर्श्यते\Dn{} तत्र दिवसशब्देनाहरेवोच्यते नाहोरात्रः\Dn{} तेन तावती रात्रिश्च\Dn{} तैरहोरात्रैः षष्ट्युत्तरैस्त्रिभिः शतैस्तस्याप्येकं वर्षम्\Dn{} \PrSa{K008}{8}तेषां शतं तस्यायुः\Dn{} प्रलयकालश्च तावान् इत्येतच्चात्रैव सूचितम्\Dn{}}
\Row{The years or days already elapsed in his life are of no use in the calculation of the planets. Their motions are inferred only from the time since the beginning of this day of Brahmā. Since there are no planets during his night, the days and so on elapsed in his life are not given. But the time elapsed in the present day of Brahmā has already been given:}{तत्र तस्य गतैर्वर्षैर्दिवसैर्वा न ग्रहगणित उपयोगः, कल्पादिगतकालेनैव ग्रहगतिरनुमीयते\Dn{} तस्य रात्रौ ग्रहाणामभावाद् इति तद्गतदिनादिकं न प्रदर्शितम्\Dn{} वर्तमानकल्पगतं तु पूर्वमेव प्रदर्शितम्\Dn{}}
\VerseQ{\Mk{mK06.45}{360}{365}{0}{0}A day of Brahmā has 14 Manus, and the time of a Manu has 72 cycles. From the beginning of this day of Brahmā, 6 Manus, 27 cycles of a Manu, and 3 quarters of a cycle had gone by before the Bhārata Thursday. \Src{\emph{Āryabhaṭīya} 1.5}}{“काहोमनवो ढ मनुयुग श्ख गतास्ते च मनुयुग छ्ना च\Dn{}\\ कल्पादेर्युगपादा ग च गुरुदिवसाच्च भारतात् पूर्वम्\DDn{}”}
\Row{Here too the words “A day of Brahmā has 14 Manus, and the time of a Manu has 72 cycles” establish that “A thousand and eight of these cycles of the planets are a day of Brahmā.” For with 72 cycles to the time of a Manu and 14 Manus in one day, 72 times 14 comes to 1,008. So it follows that 1,008 of those cycles are a day of Brahmā.}{इति\Dn{} अत्रापि ‘काहोमनवो ढ मनुयुग श्ख इत्यनेनाष्टोत्तरं सहस्रं ब्राह्मो दिवसो ग्रहयुगानामित्येतत् सिद्धं, यतो द्वासप्ततियुगं मन्वन्तरं, मनवश्चैकस्मिन्नहनि चतुर्दश इत्युक्ते चतुर्दशगुणिताया द्वासप्ततेरष्टोत्तरसहस्रत्वं सिद्धम्\Dn{} अतस्तेषामष्टोत्तरं सहस्रं ब्रह्मणो दिनमिति च सिद्धम् इति\Dn{}}
\Row{\Mk{mK06.49}{366}{366}{0}{0}“6 Manus had gone by” means that six of those Manus had gone by. And 27 cycles of a Manu had gone by. In \emph{chnā}, “27,” the long vowel only fills out the meter. From the beginning of this day of Brahmā, 27 cycles of the seventh Manu had gone by. Three quarters of the present cycle of the four ages had also gone by. That is to say, that much time had gone by from the beginning of this day of Brahmā before the Bhārata Thursday, at the end of Dvāpara in the 28th cycle.}{गतास्ते च ते मनवश्च षड् गताः\Dn{} मनुयुगानि छ्ना च गतानि\Dn{} वृत्तपूरणायात्र दीर्घप्रयोगः\Dn{} सप्तमस्य मनोः सप्तविंशतिर्युगानि च कल्पादेः प्रभृति गतानि\Dn{} वर्तमानचतुर्युगस्य पादा अपि त्रयो गताः\Dn{} तदा गुरुदिवसाद् भारतात् पूर्वमष्टाविंशे युगे द्वापरान्ते कल्पादेः प्रभृत्येतावान् कालो गत इत्यर्थः\DDn{} ७,८\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pK07}{9. The rise and the decline of a cycle}{Verse 9}{The rise and the decline of a cycle}{आर्या ९}{उत्सर्पिण्यवसर्पिणी च}
\Row{Now he explains just how the cycle of the four ages is divided in halves:}{चतुर्युगस्यार्धशो यो भेदस्तमेवाह~—}
\VerseA{\Lat{utsarpiṇī yugārdhaṃ paścād apasarpiṇī yugārdhaṃ ca\\\relax madhye yugasya suṣamā''dāv ante duṣṣamendūccāt}\Mk{mK07.2}{367}{367}{0}{0}The first half of a cycle is the rise, the half after it is the decline. In the middle of a cycle things are good, at the beginning and at the end they are bad, up to the Moon’s apogee.}{उत्सर्पिणी युगार्धं पश्चादपसर्पिणी युगार्धं च\Dn{}\\ मध्ये युगस्य सुषमादावन्ते दुष्षमेन्दूच्चात्\DDn\,९\DDn{}}
\Row{\Mk{mK07.3}{368}{368}{0}{0}This describes the condition that time brings about in living beings. The first half of the cycle of the four ages is the time of rising, and the second half is the time of declining. The condition called the “rise” is a growth in the strength of animals and people and in the good that they do. The falling off of both is called the “decline.”}{इति\Dn{} अनेन कालकृता प्राणिनामवस्थोच्यते\Dn{} चतुर्युगस्य पूर्वार्धमुत्सर्पिणीकालः अपरार्धमपसर्पिणीकालः\Dn{} तिरश्चां मनुष्याणां च वीर्योत्कर्षो धर्मोत्कर्षश्च उत्सर्पिण्याख्यावस्था\Dn{} तदपकर्षोऽपसर्पिणी नाम\Dn{}}
\Row{\Mk{mK07.8}{369}{370}{0}{0}This pattern of the ages holds only in Jambudvīpa. In Plakṣa and the other continents, all time is just like the Tretā age. There is nothing there like this changing pattern of the ages. So it is a condition native to this region alone. The \emph{Viṣṇupurāṇa} also describes this pattern of the ages, in the passage beginning with “the rise.”}{जम्बूद्वीप एवैषा युगावस्था\Dn{} प्लक्षादिषु पुनस्त्रेतायुगसम एव कृत्स्नः कालः\Dn{} नत्वेव तु युगावस्था तेषु\Dn{} तस्मादेतद्देशभवैवैषावस्था\Dn{} एषा युगावस्था श्रीविष्णुपुराणेऽप्युक्ता उत्सर्पिणीत्यादिना\Dn{}}
\Row{\PrEn{K009}{9}Or else the verse is concerned only with the motion of the heavenly bodies. Then by “cycle” he means either the cycle all the planets share or a cycle of any two of them. The first possibility will not work. It would conflict with the later verse that begins by establishing the Sun “by the meeting of the Earth and the Sun.” For there he establishes that, at the time he wrote his book, the revolution counts and the other figures given in the gītikā verses agreed with what one saw. But the fourth quarter of the cycle common to all the planets was then in progress. So if he meant that cycle, it would follow that things were bad at the time.}{अथवा ज्योतिर्गतिविषयमेवैतत् सूत्रम्\Dn{} तत्र युगशब्देन ग्रहसामान्ययुगं वा ययोःकयोर्युगं वा विवक्ष्यते\Dn{} तत्राद्यः पक्षो न युज्यते\Dn{} ‘क्षितिरवियोगादि’त्यादिना वक्ष्यमाणेन विरोधात्\Dn{} तत्र हि स्वग्रन्थकरणकाले दृक्साम्यं गीतिकोक्तभगणादीनां साधितम्\Dn{} \PrSa{K009}{9}तदा ग्रहसामान्ये युगे चतुर्थपादस्य वर्तमानत्वाद् ग्रहसामान्ययुगविवक्षायां दुष्षमत्वापत्तेः\Dn{}}
\Row{\Mk{mK07.19}{0}{0}{100}{100}But there are 45 kinds of meetings called cycles, one for each pair of the moving bodies listed in the gītikā verses, when they meet at the end of Pisces. Their meetings in between are to be worked out by the rule of three, from the differences in their revolution counts. The states of rising and declining depend on those meetings. But what is it that goes through those states? The context tells us that it must be something to do with the heavenly bodies. Their motion, after all, is what we are dealing with here. And since he names no particular body, it must be the whole sphere of the stars.}{ये पुनर्गीतिकासु पठितानां गतिमतां द्वयोर्द्वयोर्युगाख्या योगाः मीनान्तभवाः, ते पञ्चचत्वारिंशद्भेदभिन्नाः\Dn{} तैर्भगणवियोगैस्तेषाम् अवान्तरयोगाश्च त्रैराशिकेनानेयाः\Dn{} तद्वशाच्चोत्सर्पिण्यपसर्पिण्या अवस्थे स्तः\Dn{} कस्य पुनः सावस्था\Dn{} सा ज्योतिःसम्बन्धिन्येवेति प्रकरणादवगम्यते\Dn{} ज्योतिषां गतिर्ह्यत्र प्रकृता\Dn{} तत्र चाविशेषेणोक्तत्वात् कृत्स्नस्यैव भगोलस्य\Dn{}}
\Row{\Mk{mK07.26}{371}{371}{0}{0}“Up to the Moon’s apogee” gives one limit for it. What is the other limit, then? The ablative in \emph{indūccāt}, “up to the Moon’s apogee,” includes the endpoint. The rise lasts until the Moon’s apogee is reached, and the decline follows that. But what is it that rises to the Moon’s apogee, and what is it that declines from it? What rises and declines is the sphere of the stars, as it draws nearer and moves farther away.}{तस्येन्दूच्चादित्येकोऽवधिः\Dn{} अवध्यन्तरं पुनः किम्\Dn{} इन्दूच्चादित्यभिविधौ चेयं पञ्चमी\Dn{} इन्दूच्चप्राप्त्यन्तरा उत्सर्पिणी तत्प्राप्त्यनन्तरमपसर्पिणी\Dn{} उत्सर्पिणी कस्य पुनरिन्दूच्चमपसर्पिणी कस्य पुनरिन्दूच्चम्\Dn{} सन्निकर्षविप्रकर्षयोर्भगोलस्योत्सर्पिण्यपसर्पिण्यौ\Dn{}}
\Row{\Mk{mK07.32}{372}{372}{0}{0}When the Sun … there is a rise. … From the time the apogee is reached until the meeting with the perigee, there is a decline. The approach and retreat he means are with respect to the Earth. The Earth’s center is the limit of both down and up. So it makes sense to count upward motion from the Earth’s center itself, since that is where the upward direction begins. And it makes sense that downward motion should follow. This also follows from what Mādhava says.}{सूर्ये ....... त्कर्षः\Dn{} ........ उच्चप्राप्तेः प्रभृति नीचयोगान्तमपकर्षः\Dn{} भुवमपेक्ष्य सन्निकर्षो विप्रकर्षश्च विवक्षितौ\Dn{} यतो भूमध्यमधऊर्ध्वदिशोरवधिः ततो भूमध्यात् प्रभृत्येवोर्ध्वगमनं युक्तम्, ऊर्ध्वदिशस्तत एव प्रवृत्तेः\Dn{} तदनन्तरमधोगमनमपि युक्तम्, इत्येतन्माधवोक्तेश्च सिद्धम्\Dn{}}
\HeadD{The sphere and the winds}
\Row{\Mk{mK07.37}{373}{375}{0}{0}The Earth is always at the center of the layer of the Āvaha wind, which lies inside Pravaha. So in their natural state the layer of wind and the sphere of the stars have one and the same center. It is this that changes in the way described. Or rather, the center of the sphere of the stars changes with respect to the center of the other sphere. As the two draw nearer and move farther apart in this way, all their parts come together and move apart. So one or the other must shift. It can be the sphere of the stars or the sphere of the wind. It makes sense that it is the sphere of the stars alone, since the Earth is said to lie at the center of the shell of Brahmā’s egg, and Āvaha is itself described by reference to the Earth, the bearer of all.}{सदैव प्रवहान्तर्गर्भभूतावहवायुस्कन्धमध्यगतैव भूः\Dn{} तस्माद्वायुस्कन्धस्य भगोलस्य च प्रकृत्यैकत्रैव घनमध्यम्\Dn{} तस्यैवम्भूतो विकारोऽस्ति, अथ वा गोलमध्यापेक्षया भगोलमध्यस्य\Dn{} एवं परस्परसन्निकर्षविप्रकर्षात् सर्वेषामप्यवयवानां संयोगवियोगौ स्तः\Dn{} तस्मात् तयोः कतरस्यचिच्चलनम्\Dn{} एवं भगोलस्य वा वायुगोलस्य वा\Dn{} तच्च भगोलस्यैव युज्यते, धरित्र्या ब्रह्माण्डकटाहमध्यवर्तित्वोक्तेः, आवहस्य च विश्वम्भरया विशेष्यमाणत्वात्\Dn{}}
\Row{“Some call Āvaha the wind of the Earth, the bearer of all.” Looking into what the word \emph{āvaha} means also establishes that the Earth is at the center of this wind. It is called Āvaha because it brings things down. And the Earth, the bearer of all, is itself the limit of the downward direction. So with that wind of its own, the Earth draws everything on every side down toward itself. This is why both names fit: “the Āvaha wind” and “the wind of the Earth, the bearer of all.” Pravaha, which is above it, carries things on every side. It carries everything by turning it around and around, so the things within the layer of Pravaha turn without ever once coming to rest. It is because it carries things without letup that it is called \emph{Pravaha}.}{‘विश्वम्भरापवनमावहमाहुरेके’ आवहशब्दार्थनिरूपणेऽपि तन्मध्यगतत्वं सिद्धं विश्वम्भरायाः\Dn{} अवागावहतीत्यावह उच्यते\Dn{} अवाग्दिशोऽवधिश्च विश्वम्भरैव\Dn{} अतो विश्वम्भरा स्वेनैव वायुना तेन समन्ततो वस्तूनि सर्वाणि अवाङ्मुखमावहति\Dn{} अत आवहवायुः विश्वम्भरावायुरिति च संज्ञाद्वयमुपपद्यते\Dn{} तदूर्ध्वगतः प्रवहस्तु समन्तत एव वस्तूनि वहति\Dn{} सर्वाणि वस्तूनि भ्रामयन्नेव वहति इति प्रवहस्कन्धगतानां वस्तूनां भ्रमः, कदाचिदपि न विश्रान्तिरिति तद्वहनस्य प्रकर्षात् प्रवहशब्दवाच्यत्वम्\Dn{}}
\Row{\PrEn{K010}{10}The seven layers of wind touch one another, so together they fill the whole space within the shell of Brahmā’s egg. Only if there were some gap somewhere between them could either of the two shift. But that will not do, because the ever-moving wind is everywhere. And since there are no more than seven layers of wind, it has also been shown that there is no such gap.}{\PrSa{K010}{10}वायुस्कन्धानां सप्तानामितरेतरसंश्लिष्टत्वात् सप्तभिर्वायुस्कन्धैर्व्याप्त एव ब्रह्माण्डकटाहान्तर्गताकाशः कृत्स्नोऽपि\Dn{} यद्यन्तरान्तरा यत्किञ्चिद् विवरं स्यात् तर्ह्येव तयोः कस्यचिच्चलनं सम्भवति\Dn{} तच्च न युक्तं सदागतेः सर्वत्रैव व्याप्तेः\Dn{} तथा सति तत्स्कन्धानां सप्तानतिरेकात् तदभावश्च दर्शितः\Dn{}}
\Row{\Mk{mK07.55}{376}{376}{0}{0}The words “3,375 for the outermost orbit of the Earth’s wind” give 3,375 for the orbit of the Earth’s wind. But how can the orbit of a wind be assigned a number like the orbit of a planet, if wind is everywhere? “Outermost” removes the doubt whether he means the circumference at the middle of the wind, at its edge, or somewhere in between. This circumference is made up of the parts nearest the Pravaha wind.}{‘गियिङश कुवायुकक्ष्यान्त्ये’ति कुवायुकक्ष्या पञ्चसप्तत्यधिकशतत्रयोत्तरसहस्रत्रयसङ्ख्या\Dn{} कथं वायुकक्ष्याया ग्रहकक्ष्यावत् सङ्ख्योपदेशो युज्यते वायोः सर्वत्र व्याप्तत्वात्\Dn{} तन्मध्यपरिणाहस्य वा तत्पर्यन्तपरिणाहस्य वा अवान्तरप्रदेशस्य कस्यचिद् वेत्येतस्य संशयस्य निराकरणार्थम् अन्त्येत्युक्तम्\Dn{} प्रवहवायुसन्निकृष्टावयववानयं परिणाहः\Dn{}}
\Row{\Mk{mK07.59}{377}{377}{0}{0}Besides, if the center of the sphere of the wind and the center of the Earth moved apart, then even for people at the equator the times when they see the Sun and when they do not could become shorter and longer, respectively. Day and night would differ even without an ascensional difference. If the Earth moved toward the observer, the day would be shorter and the night longer. If it moved down with respect to the observer, it would be the other way around. Nobody anywhere ever sees any such change. So the Earth is always at the center of the layer of wind, and it makes no sense to suppose that either shifts with respect to the other.}{किञ्च वायुगोलमध्यस्य भूमध्यस्य च विप्रकर्षे सति विषुवद्देशगतानामपि तद्वशात् तद्दर्शनादर्शनकालयोः क्रमेण न्यूनातिरेकौ सम्भवत इति चरव्यतिरेकेणापि दिनरात्र्योर्भेदः स्यात्\Dn{} भूमेर्द्रष्ट्रभिमुखचलने दिनस्य न्यूनत्वं रात्रेराधिक्यं च\Dn{} यदा पुनर्द्रष्ट्रपेक्षयाधोगमनं भूमेस्तदा वैपरीत्येन च स्तः\Dn{} एवंभूतो विकारो न कदाचित् क्वापि केनचिदुपलभ्यते\Dn{} ततः सदापि वायुस्कन्धमध्यगतैव भूरिति वायुस्कन्धात् तदपेक्षया भुवश्च न चलनं युक्तम्\Dn{}}
\HeadD{A different shift of the stars}
\Row{There is, however, a different kind of shift of the sphere of the stars with respect to the layer of wind, and it is well known:}{भगोलस्य तु वायुस्कन्धापेक्षयान्यादृशं चलनं प्रसिद्धमप्यस्त्येव\Dn{}}
\VerseQ{\Mk{mK07.65}{378}{380}{0}{0}In a cycle the circle swings eastward 30 times 20 times, by 27 degrees. \Src{\emph{Sūryasiddhānta} 3.9}}{“त्रिंशत्कृत्वो युगे भांशैश्चक्रः प्राक् परिलम्बते\Dn{}”}
\Row{The passage beginning with these words shows how that shift takes place. There are also statements such as these:}{इत्यादिग्रन्थसन्दर्भेण तत्प्रकारस्य प्रदर्शितत्वात्\Dn{}}
\VerseQ{\Mk{mK07.67}{381}{381}{0}{0}In the month of Māgha the Sun goes northward, starting at Dhaniṣṭhā. The Sun and the Moon turn north at the beginning of Śraviṣṭhā.}{“माघमासे धनिष्ठादिरुत्तरेणैति भानुमान्\Dn{}\\ प्रपद्येते श्रविष्ठादौ सूर्याचन्द्रमसावुदक्\DDn{}}
\VerseQ{\Mk{mK07.68}{382}{383}{0}{0}Or else what is called the northward half of the year is the time from the Sun at the beginning of Śraviṣṭhā until it has gone as far as the middle of the Serpent’s asterism. That is the teaching.}{श्रविष्ठाद्यर्कतो वा स्यादुत्तरायणसंज्ञितः\Dn{}\\ कालः सार्पार्धपर्यन्तं याते भानावितीरितम्\DDn{}”}
\Row{\Mk{mK07.69}{384}{384}{0}{0}Such statements by the great seers also establish that shift. And Prabhākara says:}{इत्यादिपरमर्षिवाक्यैरपि तच्चलनं सिद्धम्\Dn{} प्रभाकरश्चाह~—}
\VerseQ{\Mk{mK07.71}{385}{385}{0}{0}The sages placed the solstices at the beginning of the Vasus’ asterism and the middle of the Serpent’s. We see them at the beginning of Capricorn and of Cancer. How could that be without a shift?}{“वसुदेवादिसार्पार्धादयनं मुनयो जगुः\Dn{}\\ मृगकर्क्यादितो दृष्टं कथं तद्धि गतैर्विना\DDn{}”}
\Row{For those who disagree, Varāhamihira too makes the case in his \emph{Bṛhatsaṃhitā}:}{इति\Dn{} तत्र विप्रतिपन्नान् प्रति तत्समर्थनपरं वाक्यं वराहमिहिरोऽपि संहितायामाह~—}
\VerseQ{\PrEn{K011}{11}The Sun must once have started its southward half of the year halfway through Āśleṣā and its northward half at the beginning of Dhaniṣṭhā, since the earlier treatises say so.}{\PrSa{K011}{11}“आश्लेषार्धाद् दक्षिणमुत्तरमयनं रवेर्धनिष्ठाद्यम्\Dn{}\\ नूनं कदाचिदासीद् येनोक्तं पूर्वशास्त्रेषु\DDn{}}
\VerseQ{\Mk{mK07.75}{386}{386}{0}{0}Now one half of the Sun’s year begins at Cancer and the other at Capricorn. The shift has been stated as 27 degrees; direct tests make it plain. \Src{\emph{Bṛhatsaṃhitā} 3.1–2}}{साम्प्रतमयनं सवितुः कर्कटकाद्यं मृगादितश्चान्यत्\Dn{}\\ उक्ता भांशैर्विकृतिः प्रत्यक्षपरीक्षणैर्व्यक्तिः\DDn{}”}
\Row{The text that follows explains how to test and settle the extent of that shift, and what difference it makes to the result:}{इति\Dn{} तच्चलनपरिमाणस्य परीक्ष्य निर्णयस्तद्वशात् फलविशेषश्च उपरितनेन ग्रन्थेन प्रदर्शितः\Dn{}}
\VerseQ{By sighting the thousand-rayed Sun against a distant mark at sunrise or sunset, or by the points where the shadow enters and leaves a large circle. \Src{\emph{Bṛhatsaṃhitā} 3.3}}{“दूरस्थचिह्नवेधादुदयेऽस्तमयेऽपि वा सहस्रांशोः\Dn{}\\ छायाप्रवेशनिर्गमबिन्दोर्वा मण्डले महति\DDn{}”}
\Row{\Mk{mK07.79}{387}{387}{0}{0}By these and the other methods, the shift can be seen for oneself, and its memory is preserved through accounts handed down from such sightings. We will make all that clear later. That shift runs sideways. This one, by contrast, runs up and down. This shift can make a difference to the positions of the planets on the sphere of the observer, but not to where they stand in relation to the parts of the sphere of the stars. So its magnitude is not given, because it has no use in reckoning the motions of the planets for lunar days, asterisms, and the like. Still, people who know the principles of parallax in longitude and the like can determine it by testing. Those principles are made clear in the chapter on the sphere.}{इत्यादिना हि तच्चलनं प्रत्यक्षत उपलभ्यते तन्मूलैतिह्येन स्मृतेश्च\Dn{} तत्सर्वमुपरिष्टात् स्पष्टीकरिष्यामः\Dn{} तच्च तिर्यग्दिगनुसारेण\Dn{} एतत् पुनरूर्ध्वाधोदिगनुसारेण\Dn{} एतच्चलनवशाच्च दृग्गोलगतानां ग्रहाणां भेदः स्यात्, नच भगोलावयवसम्बन्धविशेषस्य\Dn{} इति तिथिनक्षत्रादिग्रहगतौ तस्योपयोगाभावात् तत्परिमाणं न प्रदर्शितम्\Dn{} तच्च लम्बनादि न्यायविदां परीक्ष्य निर्णेतुं शक्यम्\Dn{} तन्न्यायाश्च गोलपादे प्रकाश्यन्ते\Dn{}}
\HeadD{Corrections for the Moon}
\Row{Śrīpati gives its magnitude and the calculation based on it in his chapter on the meeting of planets:}{तत्परिमाणं तन्मूलं गणितकर्म च ग्रहयोगाध्याये श्रीपतिराह~—}
\VerseQ{\Mk{mK07.88}{388}{388}{0}{0}Subtract three signs from the Moon’s apogee, and subtract that from the Sun. Multiply the Sine of the base by 160 and divide by the Sine of three signs. This is called the greatest result. Keep it aside, multiply it by the arrow, and divide by the difference between the Moon’s hypotenuse and the Radius.}{“त्रिभविरहितचन्द्रोच्चोनभास्वद्भुजज्या\\ गगननृपविनिघ्नी भत्रयज्याविभक्ता\Dn{}\\ भवति परफलाख्यं तत् पृथक्स्थं शरघ्नं\\ हृतमुडुपतिकर्णत्रिज्ययोरन्तरेण\DDn{}}
\VerseQ{Add that result to the amount kept aside if the Moon’s hypotenuse is smaller than the Radius, and subtract it if it is larger. Then take the Sine of the base of the Moon minus the true Sun, multiply it by the true greatest result, and divide by the Radius.}{यदिह फलमवाप्तं तद्धनर्णं पृथक्स्थे\\ तुहिनकिरणकर्णे त्रिज्यकोनाधिकेऽथ\Dn{}\\ स्फुटदिनकरहीनादिन्दुतो या भुजज्या\\ स्फुटपरमफलघ्नी भाजिता त्रिज्ययाप्तम्\DDn{}}
\VerseQ{\Mk{mK07.90}{0}{0}{101}{101}The quotient is called the greatest result for the Moon. Subtract it or add it according to which half of the circle the Moon minus the Sun lies in. If the Sun minus the apogee lies in the southern half, those who want the true calculation here to agree with what they see must do the reverse. \Src{\emph{Siddhāntaśekhara}}}{शशिनि परफलाख्यं सूर्यहीनेन्दुगोलात्\\ तदृणमुत धनं स्यादुच्चहीनार्कगोलम्\Dn{}\\ यदि भवति हि याम्यं व्यस्तमेतद्विधेयं\\ स्फुटगणितदृगैक्यं कर्तुमिच्छद्भिरत्र\DDn{}”}
\Row{\PrEn{K012}{12}Muñjāla, a master of short methods, gives the very same operation in brief in his handbook, the \emph{Laghumānasa}:}{\PrSa{K012}{12}इति\Dn{} मुञ्जालकश्च लघुमानसाख्ये करणे तत्कर्मैव संक्षिप्याह लाघविकः—}
\VerseQ{\Mk{mK07.93}{389}{389}{0}{0}Subtract 11 from the degrees of the Moon’s daily motion and multiply by the Cosine of the Sun minus the Moon’s apogee. That is the multiplier for the Sine of the base and for the Cosine of the difference between the Sun and the Moon, the first divided by 1 and the second by 5.}{“इन्दूच्चोनार्ककोटिघ्ना गत्यंशा विभवा विधोः\Dn{}\\ गुणोऽप्यर्केन्दुदोःकोट्यो रूपपञ्चाप्तयोः क्रमात्\DDn{}}
\Row{The two results, for the Moon and for its daily motion, are in minutes and smaller units. When a positive and a negative are multiplied, subtract the result for the Moon and add it for its daily motion. When the signs in the product agree, do the reverse.}{फलेशशाङ्कतद्गत्योर्लिप्ताद्योः स्वर्णयोर्वधे\Dn{}\\ ऋणं चन्द्रे धनं भुक्तौ स्वर्णसाम्यवधेऽन्यथा\DDn{}” इति\DDn\,९\DDn{}}
\ifSan\else\par\needspace{273pt}\fi
\HeadC{pK08}{10. When \81\000ryabha\9036\155a was twenty-three}{Verse 10}{When Āryabhaṭa was twenty-three}{आर्या १०}{आर्यभटस्य जन्मकालः}
\Row{\Mk{mK08.1}{390}{390}{0}{0}In giving the date when he wrote his book and his own age at the time, he also shows by implication why he left out the shift of the solstices, which was zero then, and why his two sets of numbers, for the sunrise and midnight systems, gave the same results then even though their counts of the civil days differed:}{स्वग्रन्थकरणकालं तात्कालिकं स्ववयश्च प्रतिपादयंस्तदानीमयनचलनस्याभावात् तदप्रदर्शनम् औदयिकार्धरात्रिकभेदेन स्वप्रणीतयोः सङ्ख्याभागयोः भूदिनभेदेऽपि तदानीं फलसाम्यस्योपपत्तिं चार्थाद् दर्शयति~—}
\VerseA{\Lat{ṣaṣṭyabdānāṃ ṣaṣṭir yadā vyatītās trayaś ca yugapādāḥ\\\relax tryadhikā viṃśatir abdās tadeha mama janmano 'tītāḥ}When 60 times 60 years had passed, and three quarters of the cycle, 23 years had passed here since my birth.}{षष्ट्यब्दानां षष्टिर्यदा व्यतीतास्त्रयश्च युगपादाः\Dn{}\\ त्र्यधिका विंशतिरब्दास्तदेह मम जन्मनोऽतीताः\DDn\,१०\DDn{}}
\Row{That is to say, when another 60 times 60 years had gone by in the fourth quarter of the 28th cycle of Manu Vaivasvata, 23 years had passed here since my birth. The chapter in gītikā verses already says “and 3 quarters of a cycle.” The words are repeated here to show that the 60 times 60 years came after that. Otherwise one might ask, “From what starting point have 60 times 60 years gone by?” That is precisely why he calls the starting point to mind again here. So what we are to understand is that this much time has now gone by since the Bhārata Thursday.}{इति\Dn{} वैवस्वतमनोरष्टाविंशयुगस्य चतुर्थे पादेऽपि षष्ट्यब्दानां षष्टिर्यदा गता तदेह मम जन्मनस्त्र्यधिका विंशतिरब्दा अतीता इत्यर्थः\Dn{} ‘युगपादा ग चे’ति गीतिकापादोक्तस्येहाप्युक्तिः षष्ट्यब्दानां षष्टेस्तदूर्ध्वभवकालत्वप्रदर्शनाय\Dn{} इतरथा कुतोऽवधेः षष्ट्यब्दानां षष्टिर्गतेत्याकाङ्क्षा स्यादिति तदवधिप्रदर्शनायैवेदानीमपि तत् स्मारितम्\Dn{} तस्माद् भारताद् गुरुदिवसात् प्रभृतीदानीमेतावान् कालो गत इत्यर्थोऽवगन्तव्यः\Dn{}}
\Row{\Mk{mK08.8}{391}{391}{102}{102}If he had just said “of Kali,” one might set the epoch constant for the beginning of Kali using the division of the cycle familiar from the Purāṇas and other mathematical treatises. Or, to put it this way: the planets are calculated from the number of days since the beginning of Kali, and one must not start them wrongly. So he makes the division he intends quite clear with “and three quarters of the cycle.” To get the epoch constant for the beginning of Kali, then, you must multiply the revolution counts for the cycle by 3 and divide by 4. Otherwise you would take as the epoch constant the signs and smaller units you get by multiplying by 9 and dividing by 10. In that case there would be nonzero epoch constants for all but the fast apogees of the three planets beginning with Mars and of Mercury, and the mean positions of the Sun, Mercury, and Venus. If the four ages, Kṛta and the rest, are of equal length, on the other hand, it is only for the Moon’s apogee and node that an epoch constant has to be added, three signs and six signs respectively. It is to remove any doubt on that point that he now says explicitly, “and three quarters of the cycle.”}{कलेरित्येवोच्यमाने पुराणेषु गणितशास्त्रान्तरेषु च प्रसिद्धो यो युगविभागः तद्वशात् कल्यादिध्रुवः कल्प्येत\Dn{} यद्वा कल्याद्यहर्गणेन ग्रहा गण्यन्ते, तन्मा भूदिति स्वाभिमतस्य विभागस्य विस्पष्टत्वाय तदेव विव्रियते त्रयश्च युगपादा इत्यनेन\Dn{} तस्माद् युगभगणांस्त्रिभिः संगुणय्य चतुर्भिर्हृत्वैव कल्यादिर्ध्रुव आनेयः\Dn{} इतरथा नवभिर्गुणयित्वा दशभिर्हृत्वाप्तस्य राश्यादेर्ध्रुवत्वेन ग्राह्यत्वं स्यात्\Dn{} तथा सति कुजादीनां त्रयाणां बुधस्य च शीघ्रोच्चं रविबुधशुक्रमध्यानि च विनान्येषां संभवन्त्येव ध्रुवाः\Dn{} कृतादीनां चतुर्णां युगानां साम्ये पुनश्चन्द्रोच्चपातयोरेव राशित्रिकं राशिषट्कं च ध्रुवत्वेन क्षेप्यं स्यादित्यत्र सन्देहच्छेदनाय त्रयश्च युगपादा इतीदानीं विस्पष्टमुक्तम्\Dn{}}
\Row{\PrEn{K013}{13}\Mk{mK08.14}{392}{392}{0}{0}This also hints at why the years in which the world was brought forth are left out in the treatises of Maya, Garga, and the others. For there too the question is how, of the time since the planets were brought forth, the part that falls in the last cycle can be precisely the same three quarters. So the time it took to bring them forth is given different lengths in the different treatises to make it fit, and also to make the weekday agree with the day count from the beginning of this day of Brahmā. What he is saying is this: “As I write this book, 60 times 60 years have gone by since the beginning of Kali, and I am writing it at the age of 23.”}{तेन मयगर्गादिप्रणीतशास्त्रेषु सृष्ट्यब्दपरित्यागोपपत्तिश्च सूचिता\Dn{} तत्रापि ग्रहसृष्ट्यनन्तरकालस्य चरमयुगगतं पादत्रयमेवैकं कथं स्यादिति तदनुरूपं तत्र तत्र सृष्टिकालो नानापरिमाणोऽङ्गीकृतः, वारसंवादाय च कल्पाद्यहर्गणस्य\Dn{} \PrSa{K013}{13}एतदुक्तं भवति~— मयेदानीमेतस्मिन् ग्रन्थे क्रियमाणे कलेरारभ्य षष्ट्यब्दानां षष्टिर्गता, त्रयोविंशतिवयस्केन मया ग्रन्थः क्रियते च\Dn{}}
\HeadD{Why the shift was zero}
\Row{So the solstices are now in their unshifted positions, since the mean quantity used to find their shift has completed six signs. For after the shift has grown in order up to the first three signs, it decreases in reverse order and comes to zero at the end of the second quadrant. How do we know that those six signs are complete just now? Here is the answer.}{अत इदानीं प्रकृतिस्थमेवायनं, तच्चलनानयनार्थस्य मध्यमस्य राशिषट्कपरिपूर्तेः\Dn{} राशित्रयेण क्रमेणोपचितस्य पुनरुत्क्रमेणापचीयमानस्य द्वितीयपदान्ते शून्यतापत्तेः\Dn{} कुतः पुनरिदानीं तस्य राशिषट्कपरिपूर्तिरवगम्यते\Dn{} उच्यते\Dn{}}
\Row{\Mk{mK08.21}{393}{393}{0}{0}The \emph{Sūryasiddhānta} gives the revolution count for it as 30 times 20. That is 600. And a cycle is 12,000 years of the gods. Divide the years of the gods in a cycle by that count, and the quotient is 20. So a revolution takes 20 years of the gods, and half a revolution takes 10 years of the gods. And 10 years of the gods are 60 times 60 years, since the 60 years beginning with Prabhava are human years.}{यतः सूर्यसिद्धान्ते तद्भगणसंख्या त्रिंशतो विंशतिरुक्ता\Dn{} सा च षट्छती\Dn{} दिव्याब्दानां द्वादशसहस्राणि च युगम्\Dn{} तेषु युगदिव्याब्देषु तया हृतेषु फलं विंशतिसंख्यम्\Dn{} तस्माद् दिव्याब्दानां विंशत्या एको भगणो लभ्यते\Dn{} ततो दिव्याब्ददशकेन भगणार्धं च लभ्यते इति\Dn{} षष्ट्यब्दषष्टिमितं च दिव्याब्ददशकं, षष्ट्यब्दानां प्रभवादीनां मानुषत्वात्\Dn{}}
\Row{\Mk{mK08.28}{394}{394}{103}{103}So 10 cycles of 60 years, each cycle a sixth of a year of the gods, give one sign. A thirtieth of that, or 20 solar years, gives one degree. Multiply the remaining years by 3 to get the minutes. Take the minutes of the base of the arc found this way, multiply by 3, and divide by 10. Those are the minutes of the shift of the solstices. And so he has also taught how to find it down to the minutes and smaller parts.}{तस्माद् दिव्याब्दषडंशानां षष्ट्यब्दानां दशकेन एको राशिश्च लभ्यः\Dn{} तत्त्रिंशांशेन सौराब्दानां विंशत्या भागश्च\Dn{} शिष्टाब्दास्त्रिगुणाः कलाश्च\Dn{} एवंकृतस्य भुजालिप्तास्त्रिघ्ना दशाप्ता अयनचलनकलाश्चस्युरिति तत्कलाद्यानयनमप्युक्तम्\Dn{}}
\Row{Maṇintha’s rule gives the same result. Over five years of the gods it grows to 27 degrees. Then it diminishes in order, coming back to zero in five years of the gods. There the increase and decrease both proceed at a uniform rate. But they said that the increase and decrease should be slow at the end of a quadrant and fast on either side of the junction of the two halves of the circle. So, because the calculation treats the motion of the shift as uniform, it can only be rough, not exact. And the way that motion increases and diminishes can be made out only over a very long time, not in one human lifetime. So it has to be settled by testing.}{मणिन्थोक्तमपि फलतस्तत्तुल्यम्\Dn{} दिव्याब्दपञ्चकेन सप्तविंशतिभागान्तं वर्धते ततः क्रमेण च हीयमानं दिव्याब्दपञ्चकेन शून्यतां च प्राप्नुयात्\Dn{} तत्र एकप्रकारैव वृद्धिर्हानिश्च\Dn{} तैरुक्तं तत्र पदान्ते वृद्धिह्रासयोर्मान्द्येन भाव्यं, गोलसन्धिमभितः शैघ्र्येण चेति तदुक्तस्य गणितस्य तच्चलनगतेः साम्यात् स्थौल्यमेव स्यात्, न सूक्ष्मता\Dn{} तद्गतिवृद्धिह्रासप्रकारश्च महता कालेनैव परिच्छेत्तुं शक्यः, न पुरुषायुषेणेति तन्निर्णयः परीक्षयैव कार्य इति\Dn{}}
\Row{The \emph{Sūryasiddhānta} and other works show how to test it. It has been said:}{तत्परीक्षणप्रकारश्च सूर्यसिद्धान्तादिषु प्रदर्शितः\Dn{} तदुक्तं~—}
\VerseQ{The shift has been stated as 27 degrees; direct tests make it plain. \Src{\emph{Bṛhatsaṃhitā} 3.2}}{“उक्ता भांशैर्विकृतिः प्रत्यक्षपरीक्षणैर्व्यक्तिः\Dn{}”}
\HeadD{What testing can establish}
\Row{\Mk{mK08.40}{395}{395}{0}{0}But if a human lifetime is not enough to test even how the shift of the solstices increases and decreases, how much less can one test all its turns in a whole cycle of the four ages? There is nothing wrong with that. The \emph{Sūryasiddhānta}, composed at the end of the last Kṛta age, says that a cycle was complete at the end of Kṛta. That a cycle was complete at the end of Dvāpara can also be known from the words of Garga, Vyāsa, and others. Besides, those born under configurations that grant immeasurably long lives, and those who live to the end of a cycle, live so long that they can indeed find out and say that the increase and the decrease each take five years of the gods.}{इति\Dn{} अयनचलनवृद्धिक्षयस्वभावमात्रपरीक्षणस्यापि पुरुषायुषेणाशक्यत्वं, किमुत तत्सम्बन्धियुगमण्डलपरीक्षाया इति चेत्\Dn{} नैष दोषः\Dn{} अतीतकृतयुगान्ते कृते सूर्यसिद्धान्ते कृतावसाने तद्भगणपरिपूर्तिरुक्ता\Dn{} द्वापरान्ते तत्परिपूर्तिश्च गर्गव्यासादिवाक्येभ्यश्चावगम्यते\Dn{} अपिच अमितायुर्योगजातानां युगान्तजीविनां च चिरजीवित्वात् तद्वर्धनं क्षयश्च पञ्चभिर्दिव्याब्दैरिति शक्यमेव ज्ञातुं वक्तुं च\Dn{}}
\Row{\PrEn{K014}{14}It is only the rule of its increase and decrease that is so hard to grasp and so difficult to calculate that it cannot be known or stated. Even the Sines on a circle whose radius is the Sine of 27 degrees cannot establish that rule, since there is no settled rule for either the increase or the decrease. Even if you assume that the circumference varies with the quadrant and model the motion by correcting the circumference, the increase and decrease could still take any number of forms. That is why the instruction is to test: it is easier even than that to test the shift of the solstices directly at the time in question. The ways to test it have been given in various places. That is just why, in the \emph{Gargasaṃhitā}, the instruction for determining the star and the rest is to use a meeting of the Moon and an asterism, find their separation with instruments, and check it by looking.}{\PrSa{K014}{14}यः पुनस्तस्य वृद्धिह्रासनियमः तस्यैव दुरवबोधत्वात् तद्गणनस्यापि दुष्करत्वाज्ज्ञातुं वक्तुं चाशक्यत्वम्\Dn{} सप्तविंशतिभागज्याव्यासार्धमण्डलजीवानामपि न तत्साधनत्वं तयोर्नियमाभावात्\Dn{} पदवशात् परिधिभेदं कल्पयित्वा परिधिस्फुटीकारेण तद्गतिकल्पनायामपि वृद्धिह्रासयोरपि नानारूपत्वसम्भवात् ततोऽपि तत्तत्कालगतायनचलनपरीक्षाया एव लाघवात् परीक्षणं क्रियतामित्युक्तिः\Dn{} तत्परीक्षणप्रकारश्च तत्र तत्रोक्तः\Dn{} अत एव गर्गसंहितायां चन्द्रस्य नक्षत्रयोगेन यन्त्रैस्तदन्तरमवगम्य निरीक्ष्य तारादिनिर्णय उक्तः\Dn{}}
\Row{The \emph{Gargasaṃhitā} says elsewhere:}{अन्यत्राप्युक्तं गर्गसंहितायां~—}
\VerseQ{The operations, and the error or correctness of each operation, are within reach of sight. It is through sight alone that the astronomer reaches certainty, because it gives fuller knowledge.}{“क्रियास्तत्तत्क्रियाशुद्धिर्विशुद्धिर्दृष्टिगोचरे\Dn{}\\ तयैव ज्ञानभूयस्त्वाद् दैवज्ञस्यावधारणा\DDn{}”}
\Row{Whether a particular operation of the astronomer’s is wrong or right can be known only from what falls within sight, because that is where the knowledge is fuller. Testing by what one sees can do that because the principles of the sphere have been grasped firsthand. So only the astronomer has the ability to settle by testing either the operation or the relation of the planets to particular positions at a given time. Only by the astronomer’s own seeing can the position of the planets, or the way to calculate it, be settled. It cannot be settled in this way by a method of calculation from an earlier treatise, since the figures or the calculation there may be only approximate. That is why Varāhamihira says in the Kartarī chapter of his handbook, the \emph{Pañcasiddhāntikā}:}{दैवज्ञस्य तत्तत्क्रियाया अशुद्धिर्विशुद्धिश्च दृष्टिगोचरे एव ज्ञानभूयस्त्वात्\Dn{} साक्षात्कृतगोलन्यायत्वात् प्रत्यक्षपरीक्षणस्य सामर्थ्यं स्यात्\Dn{} तस्माद् दैवज्ञस्यैव परीक्षया क्रियाया वा ग्रहाणां तत्कालभवदेशविशेषान्वयस्य च परीक्ष्य निर्णेतुं सामर्थ्यम्\Dn{} दैवज्ञस्य दृष्ट्यैव ग्रहस्थित्यवधारणा गणितप्रकारस्य वा\Dn{} न पुनः पूर्वशास्त्रोक्तगणितप्रकारेण तथा निर्णेतुं शक्यं, तत्र सङ्ख्याया गणनस्य वा प्रायिकत्वसम्भवात्\Dn{} अत एवोक्तं वराहमिहिरेण पञ्चसिद्धान्तिकाख्ये करणे कर्तरिकाध्याये~—}
\VerseQ{If their numbers, observed by those who lived a long time, fail to agree, someone who takes the trouble can establish the numbers of the planets without a treatise, using the instruments I have described, which determine their motions exactly.}{“सङ्ख्या तु तेषां चिरजीविदृष्टा संवादहीना यदि यत्नभाजः\Dn{}\\ यन्त्रैर्मयोक्तैः खगचारसूक्ष्मैस्तन्त्रं विना सिध्यति खेचराणाम्\DDn{}”}
\Row{\Mk{mK08.60}{396}{396}{0}{0}“I have described,” \emph{mayoktaiḥ}, can mean “described by Maya” or “described by me.” “Observed by those who lived a long time” means that long-lived people tested these numbers and set them. That shows that they are only approximate, not the actual values. They may be a little rough. Exactness and roughness vary with the degree of skill and the length of life, and neither comes to a final limit anywhere, since human effort is liable to error. That is why Kumārila says:}{इति\Dn{} मयोक्तैर्मयेनोक्तैः मया उक्तैर्वा\Dn{} चिरजीविदृष्टा चिरजीविभिः परीक्ष्य कल्पिता, इत्यनेन प्रायिकत्वमेव तस्य, न तद्वास्तवम् ईषत्स्थौल्यं स्यात्\Dn{} कौशलेन चिरजीवित्वेन च तरतमभावेन वर्तमानं सौक्ष्म्यं स्थौल्यं वा न क्वचित् पर्यवस्यति पुरुषप्रयत्नस्य सापराधत्वात्\Dn{} अत उक्तं भट्टपादैः~—}
\VerseQ{If an error has already found its way into the making of the effort, what is to stop it from carrying over into the sound that effort brings to expression?}{“यश्च प्रयत्ननिष्पत्तावपराधः कृतास्पदः\Dn{}\\ शब्दे स तदभिव्यङ्ग्ये प्रसजन् केन वार्यते\DDn{}”}
\Row{\PrEn{K015}{15}So in testing, too, nobody can guard altogether against errors arising. Why, then, does he say “direct tests make it plain”? That too is answered by the words “their numbers, observed by those who lived a long time.” The revolution counts and the other figures for the planets were, after all, observed by people who lived a long time. So even those figures are a little rough. And that roughness grows over a long stretch of time. So the roughness of what you test for yourself is nowhere near as great as the roughness those figures have reached by then.}{इति\Dn{} तस्मात् परीक्षणेऽपि प्रसजन्नपराधः न केनचिदपि कार्त्स्न्येन वारयितुं शक्यः\Dn{} \PrSa{K015}{15}कुतस्तर्हि परीक्षणैर्व्यक्तिरित्युक्तम्\Dn{} तदप्यनेन परिहृतं ‘सङ्ख्या तु तेषां चिरजीविदृष्टे’ति\Dn{} चिरजीविदृष्टा खलु खेचराणां भगणादीनां सङ्ख्या\Dn{} ततस्तस्या अपीषत् स्थौल्यम्\Dn{} तच्च कालदैर्घ्यवशाद् वर्धते\Dn{} ततस्तदानीं तस्य यावत् स्थौल्यं, स्वपरीक्षितस्य न तावत् स्थौल्यम्\Dn{}}
\HeadD{How errors grow over time}
\Row{There is also another possible source of roughness. An author of a treatise who keeps testing may, from a planet’s close approach to a star, determine its true position correctly to the minute. A position found by someone who only now and then measures that separation with an instrument may be rougher than that. There may be a fault on the part of the instrument maker, or a fault in one’s own means of observation, hand, eye, and the rest. Take two true positions worked out that way, far apart in time. The pair of mean positions worked out from them is rougher still, as are the multipliers and divisors set by the motion in the interval. And because others cannot know the roughness caused there by leaving out fractional parts, it can produce a difference that grows day by day with the time elapsed and shows up even in degrees and other units. So what you test for yourself can be far more exact than that. This is precisely why the passage beginning “Of the Moon and the others as found by calculation” says that everyone can pass on the teaching to others, to their own pupils, only after testing and deciding for themselves. It can be relied on only because the testing has been handed on without a break.}{किञ्च तत्स्थौल्यस्य कारणान्तरमपि स्यात्\Dn{} शास्त्रकर्ता हि सर्वदा परीक्षमाणः ग्रहनक्षत्रसक्तिवशात् सम्यक् परिच्छिन्द्याद् ग्रहस्फुटं कलान्तम्\Dn{} कदाचिद् यन्त्रेण तदन्तरं परीक्षमाणेन ज्ञातस्य ततोऽपि स्थौल्यं सम्भवति\Dn{} तत्र यन्त्रकर्त्रपराधः स्वहस्तचक्षुरादिकरणापराधश्च स्यादिति\Dn{} एवं कल्पितयोर्ग्रहस्फुटयोः चिरकालान्तरितयोर्यन्मध्यमद्वयं कल्प्यते तस्य ततोऽपि स्थौल्यं तदन्तरालगतिवशात् कल्प्यमानानां गुणकारभागहाराणाम्\Dn{} तत्राप्यवयवोपेक्षाजातस्य स्थौल्यस्यान्यैर्ज्ञातुमशक्यत्वाच्च कालदैर्घ्यानुरूपं प्रतिदिनं वर्धमानं भागादिष्वप्यन्तरं विदधीत\Dn{} तस्मात् स्वपरीक्षितस्य तदपेक्षयातीव सौक्ष्म्यं स्यात्\Dn{} अत एव ‘गणितोन्नीतस्य चन्द्रादेरि’त्यादिना सर्वैरपि स्वयं परीक्ष्य निर्णीयैव परेभ्यः स्वशिष्येभ्य उपदेशः कर्तुं शक्य इति परीक्षासंप्रदायाविच्छेदादेव प्रामाण्यमित्युक्तम्\Dn{}}
\Row{Things whose discrepancies do not grow with time, such as the greatest declinations and latitudes, the circumferences, and the like, can certainly be rough too. But that roughness does not grow, so they are not unfit for use. Even so, if you want to make them extremely exact, you have to test them again, removing even the little roughness that comes from faults in observers or instruments and from leaving out fractional parts. This too is said in the Kartarī chapter:}{येषां पुनः कालवशाद् अन्तरं न वर्धते तेषां परमापक्रमविक्षेपपरिध्यादीनामपि स्थौल्यं सम्भवत्येव, न पुनस्तद् वर्धत इति न व्यवहारायोग्यत्वं तेषाम्\Dn{} तथाप्यतिसौक्ष्म्यमापिपादयिषतां तेषामपि कर्तृकरणादिदोषादवयवोपेक्षादोषाच्च जायमानमीषदपि स्थौल्यं भूयः परीक्षणेन परिहृत्य सौक्ष्म्यमापादनीयम्\Dn{} तदप्युक्तं कर्तरिकाध्याये~—}
\VerseQ{\Mk{mK08.85}{0}{0}{104}{104}Take the difference between the Sun’s positions at the time it turns back from the south and the time it turns back from the north. Half of that is exactly what the ancients call the greatest declination.}{“याम्यतः प्रतिनिवृत्तिकालतः सौम्यतश्च विदितं यदन्तरम्\Dn{}\\ भास्करस्य दलितं तदेव हि क्रान्तिमाहुरधिकां पुरातनाः\DDn{}”}
\Row{\Mk{mK08.86}{397}{397}{0}{0}The greatest latitudes, on the other hand, are given in units of half a degree both in the \emph{Sūryasiddhānta} and in this work. The honored Brahmagupta, Śrīpati, Muñjāla, and others made them more exact than that. Through the succession of masters who test these things, we too can see that their figures are more exact than these in reckoning meetings of planets and the like. On that, Śrīpati and Muñjāla both say:}{इति\Dn{} परमविक्षेपाः पुनर्भागार्धमिताः सूर्यसिद्धान्ते चात्रापि पठिताः\Dn{} तेषां पुनस्ततोऽपि सौक्ष्म्यमापादितं श्रीजैष्णवश्रीपतिमुञ्जालकादिभिः\Dn{} परीक्षकाचार्यपरम्परया तेषामेभ्यः सौक्ष्म्यमस्माभिरप्यवगम्यते ग्रहयोगादिषु\Dn{} तत्र श्रीपतिराह मुञ्जालकश्चाह~—}
\VerseQ{\Mk{mK08.91}{398}{398}{0}{0}Take the bases from the true mean planets less their own nodes, using the fast apogees for Mercury and Venus. Multiply the bases in order by 36, 12, 16, 9, 16, and 16.}{“मन्दस्फुटात् स्वपातोनाद् ग्रहाच्छीघ्राज्ज्ञशुक्रयोः\Dn{}\\ भुजाः षट्कृतिसूर्याष्टिनवाष्ट्यष्टिहताः क्रमात्\DDn{}}
\VerseQ{\PrEn{K016}{16}Beginning with the Moon, these are the minutes of latitude. From Mars on, multiply them by the diameter and divide by the fast divisor. The results are the true latitudes, positive or negative, south or north.}{\PrSa{K016}{16}चन्द्राद् विक्षेपलिप्ताः स्युस्ताः कुजाद् व्यासताडिताः\Dn{}\\ शीघ्रच्छेदहृताः स्पष्टाः स्वर्णाख्या दक्षिणोत्तराः\DDn{}”}
\Row{The Moon’s greatest latitude is greater by 22 minutes. When Venus is retrograde, the difference in its true latitude is greater still. So even those figures are only approximate. In the same way, since the calculation of the shift of the solstices can be rough, only by testing can you settle what the shift is.}{इति\Dn{} तत्र चन्द्रमसः परमविक्षेपस्य द्वाविंशत्या लिप्ताभिराधिक्यं स्यात्\Dn{} शुक्रस्य वक्रसमये ततोऽप्यधिकं स्फुटविक्षेपस्यान्तरम्\Dn{} एवं तेषामपि प्रायिकत्वमेव\Dn{} एवमयनचलनगणितस्य स्थौल्यसम्भवात् परीक्ष्यैव निर्णयः कर्तुं शक्यः\Dn{}}
\HeadD{Evidence from the earlier ages}
\Row{\Mk{mK08.98}{399}{399}{0}{0}But the teachers, one after the other, tested its turns over half a cycle of the four ages, the time between the end of Kṛta and the end of Dvāpara. From what they said, one could therefore conclude that there were exactly 300 of them. The words of the \emph{Sūryasiddhānta} establish that a turn was complete at the close of Kṛta. The words of Garga, Vyāsa, and others establish that a turn was complete at the end of Dvāpara. For it is well known that Viṣṇu comes down as Vyāsa at the end of Dvāpara:}{तन्मण्डलस्य पुनश्चतुर्युगार्धेन कालेन कृतद्वापरान्तान्तरालेनाचार्यपरम्परया परीक्षितत्वात् परिपूर्णैव तेषां त्रिशतीति तद्वाक्यैरवगम्येत\Dn{} कृतयुगावसाने तत्परिपूर्तिः सूर्यसिद्धान्तोक्त्या निर्णीयते\Dn{} द्वापरान्ते तत्परिपूर्तिश्च गर्गव्यासादिवाक्यैर्निर्णीयते\Dn{} द्वापरान्ते हि व्यासावतारः प्रसिद्धः,}
\VerseQ{In every Dvāpara, great sage, Viṣṇu takes the form of Vyāsa and divides the one Veda into many for the good of the worlds. \Src{\emph{Viṣṇupurāṇa} 3.3.5}}{“द्वापरे द्वापरे विष्णुर्व्यासरूपी महामुने!\Dn{}\\ वेदमेकं सुबहुधा कुरुते जगतां हितम्\DDn{}”}
\Row{It is well known that there were two Gargas, Vṛddhagarga and the later Garga. It was the later Garga who appeared at the beginning of Kali:}{इति\Dn{} वृद्धगर्गः पुनर्गर्गश्चेति गर्गद्वयं प्रसिद्धम्\Dn{} तत्र पुनर्गर्गः कल्यादौ प्रादुर्भूतः,}
\VerseQ{\Mk{mK08.106}{400}{400}{0}{0}At the beginning of Kali the honored Garga, the great sage, will appear. Living in Kali, he will teach the whole science of birth charts to the seers.}{“कल्यादौ भगवान् गर्गः प्रादुर्भूय महामुनिः\Dn{}\\ ऋषिभ्यो जातकं कृत्स्नं वक्ष्यत्येव कलिं श्रितः\DDn{}”}
\Row{\Mk{mK08.107}{401}{402}{0}{0}That is what Parāśara says. It is also established in Garga’s own astronomical treatise, the \emph{Gargasaṃhitā}, in the passage beginning “When the god Kṛṣṇa had gone to the world of the gods.” Nanda the cowherd also says this in the tenth book of the \emph{Bhāgavata}:}{इति पराशरोक्तेः\Dn{} स्वप्रणीते गर्गसंहिताख्ये गणितशास्त्रेऽप्येतत् सिद्धं ‘देवे कृष्णे दिवं याते’ इत्यादौ\Dn{} श्रीमद्भागवते दशमस्कन्धे नन्दगोपेनाप्युक्तमेतत्~—}
\VerseQ{You yourself have set down the courses of the lights in the sky, the knowledge that reaches beyond the senses, by which a person knows what came before and what comes after. \Src{\emph{Bhāgavatapurāṇa} 10.8.5}}{“ज्योतिषामयनं साक्षाद् यत्तज्ज्ञानमतीन्द्रियम्\Dn{}\\ प्रणीतं भवता येन पुमान् वेद परापरम्\DDn{}”}
\Row{\PrEn{K017}{17}\Mk{mK08.111}{403}{403}{0}{0}So, since Garga composed the treatise at the junction between Dvāpara and Kali, it follows that the solstices were in their unshifted positions at that time too. From the remembered teachings and from what has been handed down, we can see that just as the counts of years of the gods in the days of Brahmā, the times of the Manus, and the like come out even, so there are exactly 600 turns of the shift of the solstices in a cycle of the four ages. And so Āryabhaṭa could say: “At the time of writing my book, 10 years of the gods after the Bhārata Thursday, the solstices are again in their unshifted positions, since that is where they stood at the junction of Dvāpara and Kali. A whole revolution is completed in 20 years of the gods, so half a circle has been completed in 10 years of the gods. And now there is nothing to say about the shift of the solstices, since it has to be settled by testing. But when there are some degrees of shift, those alive at the time must state them. That is what I do here:”}{तस्माद् द्वापरकलिसन्धौ गर्गेण शास्त्रस्य प्रणीतत्वात् तस्मिन् कालेऽपि प्रकृतिस्थमयनमिति सिद्धम्\Dn{} तस्माद् यथा कल्पमन्वन्तरादिषु दिव्याब्दादीनां परिपूर्णत्वम् एवमयनमण्डलचलनानामपि षट्छती परिपूर्णैव चतुर्युगे इति स्मृत्यैतिह्याभ्यामवगम्यते\Dn{} तस्माद् भारताद् गुरुदिवसाद् दिव्याब्ददशके गते अस्मद्ग्रन्थकरणकालेऽपि प्रकृतिस्थमेवायनं, द्वापरे कलिसन्धौ च प्रकृतिस्थत्वात्\Dn{} दिव्याब्दविंशत्या तद्भगणस्य पूर्णत्वाद् दिव्याब्ददशकेन मण्डलार्धमपि परिपूर्णम्\Dn{} \PrSa{K017}{17}इदानीमयनचलनं प्रति न किञ्चिदपि वक्तव्यं परीक्ष्यैव निर्णेयत्वात्\Dn{} यदा पुनः कतिचिदयनचलनांशाः सन्ति तदा तदानीन्तनैस्तेऽपि वक्तव्या एव\Dn{} यथा मयेदानीं}
\VerseQ{\Mk{mK08.118}{404}{405}{0}{0}The ascending nodes of Mercury, Venus, Mars, Jupiter, and Saturn have advanced 20, 60, 40, 80, and 100 degrees. The slow apogees of the Sun and of those planets have likewise advanced 78, 210, 90, 118, 180, and 236 degrees. \Src{\emph{Āryabhaṭīya} 1.9}}{“बुधभृगुकुजगुरुशनिनवरषहा गत्वांशकान् प्रथमपाताः\Dn{}\\ सवितुरमीषां च तथा द्वा ञखि सा ह्दा ह्ल्य खिच्य मन्दोच्चम्\DDn{}”}
\Row{Although the nodes and slow apogees of Mars and the other planets are in motion, I have not given their revolution counts. I have given only their degrees, found by the kind of testing to be explained, to show that from now on those too are to be settled by testing in a succession of calculators. That is just what Magadha and the others, and Bodhāyana and the others, did. They gave only the shift of the solstices at their own time, to establish the right time for rites after the solstice, but did not give a calculation for the shift. What they too meant was that from then on it should be known only by testing. In this way, too, he hints that there was then no shift of the solstices. And in the chapter on the sphere, in the verse beginning “From the beginning of Aries,” it is precisely because there was no solstitial shift that he describes how the ecliptic turns off with the words “From the beginning of Aries to the end of Virgo half of the ecliptic has turned off to the north.”}{इति भौमादिपातमन्दोच्चानां गतिमत्त्वेऽपि तद्भगणाननुक्त्वा तदंशा एव वक्ष्यमाणप्रकारेण परीक्ष्यावगताः पठिताः, अतः परमपि गणकपरम्परया परीक्ष्यैव ते निर्णेया इति प्रदर्शनार्थम्\Dn{} एवमेव मगधादिभिः बोधायनादिभिश्च स्वकालभवमेवायनचलनं प्रदर्शितम्, अयने पश्चात् क्रियाकालसिद्ध्यर्थं, न पुनस्तद्गणितं प्रदर्शितम्\Dn{} अतः परं परीक्ष्यैव ज्ञेयं तदिति तेषामपि भाव इत्यभिप्रायः\Dn{} एवमनेनापि तदानीमयनचलनाभावः सूचितः\Dn{} गोलपादेऽपि मेषादेरित्यत्रायनचलनाभावादेव हि ‘मेषादेः कन्यान्तं सममुदगि’त्यपमण्डलापयानप्रकार उक्तः\Dn{}}
\HeadD{The sunrise and midnight systems}
\Row{“As for my giving two counts of the civil days, 300 apart, in the midnight and sunrise systems, that too is precisely because the mean positions calculated by the rule of three for 10 years of the gods are the same either way. From then on the two only diverge, day by day. So after that it is only by testing that my pupils are to settle the mean positions of the planets, the degrees of the slow apogees, and the rest.” His intention is to set them to testing. Without hiding that very intention, the honored Brahmagupta says in chapter 11, on testing:}{यत् पुनर्मयार्धरात्रिकौदयिकयोर्भूदिनसङ्ख्ये त्रिशत्यन्तरिते प्रदर्शिते, तदपि दिव्याब्ददशकेन त्रैराशिकेनानीयमानानां मध्यमानामुभयथापि साम्यादेव\Dn{} अतः परं वैषम्यमेव प्रतिदिनं तयोः\Dn{} तस्मादतः परं परीक्ष्यैवास्मच्छिष्यैर्ग्रहादिमध्यमा मन्दोच्चांशादयश्च निर्णेया इति ते परीक्षायां नियोज्यन्त इति चाभिप्रायः\Dn{} एवंभूतमभिप्रायमच्छादयन्नाह श्रीजैष्णव एकादशे परीक्षाध्याये~—}
\VerseQ{The midnight mean is less than the sunrise mean by the daily motion. Which of the two is exact? Neither one, then, can be established as exact. \Src{\emph{Brāhmasphuṭasiddhānta} 11.14}}{“औदयिकाद् दिनभुक्त्यार्धरात्रिकं मध्यमं न्यूनम्\Dn{}\\ कतरत् स्फुटमिति निश्चितमनयोः स्फुटमेकमपि नातः\DDn{}”}
\Row{\PrEn{K018}{18}\Mk{mK08.129}{406}{406}{105}{105}It was only at that time that the mean planets agreed in the sunrise and midnight systems. After that, from one day to the next, the midnight mean of every planet is always less than the sunrise mean because of the difference in daily motion, since the count of civil days in the midnight system exceeds that in the sunrise system by 300. Even when the total minutes of a planet’s motion in a cycle are the same, dividing by the two day counts gives different results. Since the midnight count of the civil days is greater, its daily motion is smaller than the other one. So the midnight mean loses ground day by day, and over a long time it will fall short by even whole signs. Since one and the same person presented the calculation both ways, it is not now settled which is exact and gives the actual position. So even though Brahmagupta says “neither one is exact” as if he were stating a fault, he is only reinforcing the need to test the two. Āryabhaṭa himself would agree with that. This, too, just shows that the numbers we have found by seeing for ourselves, rather than Āryabhaṭa’s numbers, are the ones to accept as exact.}{इति\Dn{} औदयिकास्तमयिकयोस्तदानीमेव ग्रहमध्यमसाम्यम्\Dn{} पुनः प्रतिदि नमौदयिकादार्धरात्रिकं सर्वेषां मध्यमं न्यूनमेव, दिनभुक्त्या भिन्नया औदयिकाद् भूदिनादास्तमयिकस्य दिनस्य त्रिशत्याधिक्यात्\Dn{} तुल्या अपि युगग्रहकला उभाभ्यां ह्रियमाणा भिन्ना एव स्युः\Dn{} तस्यार्धरात्रिकस्य भूदिनस्याधिक्यात् तद्भुक्तिश्चान्यस्या अल्पा इति प्रतिदिनं हीयमानमार्धरात्रिकं मध्यमं राश्यादिभिरपि च महता कालेन न्यूनं भविष्यति इत्येकेनैवोभयथापि प्रदर्शितत्वात् कतरत् स्फुटं वास्तवमिति नेदानीं निश्चितम्\Dn{} \PrSa{K018}{18}तस्मादनयोरेकमपि न स्फुटमिति दोषत्वेनोक्त्यापि तत्परीक्षैव दृढीक्रियते इत्यार्यभटानुमतमेवैतद्वाक्यम्\Dn{} अनेनाप्यार्यभटसंख्याया अस्मद्दृष्टसंख्यैव सूक्ष्मत्वेन ग्राह्या इत्येव प्रदर्शितम्\Dn{}}
\Row{\Mk{mK08.136}{407}{407}{0}{0}He is not criticizing the master Āryabhaṭa by saying this. What he means to do is praise the book he wrote himself. As the author of the Vārttika says, “Criticism is not meant to criticize the thing criticized, but to praise something other than it.” When Āryabhaṭa tells us he was 23 at the time, in the words “23 years had passed here since my birth,” that too is meant only to show the roughness of his numbers. He means: “That was all the time we had to test the revolution counts and the other figures before setting them out.” That is just why they were given both ways, in the sunrise and midnight systems. That is the idea.}{नह्यार्यभटाचार्योऽनेन निन्द्यते\Dn{} स्वप्रणीतग्रन्थस्तुतिपरत्वादस्य\Dn{} यस्मादाह वार्त्तिककारः~— ‘नहि निन्दा निन्द्यं निन्दितुं निन्दितादितरत् प्रशंसयितुमि’ति\Dn{} ‘त्र्यधिका विंशतिरब्दास्तदेह मम जन्मनोऽतीता’ इति तदानीं स्वस्य त्रयोविंशतिवयस्कत्वप्रदर्शनमपि संख्यास्थौल्यप्रदर्शनपरमेव\Dn{} एतावतैव कालेनास्माभिः परीक्ष्यैते भगणादयः पठिताः\Dn{} अत एवोभयथापि प्रदर्शितमौदयिकार्धरात्रिकयोरिति भावः\DDn\,१०\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pK09}{11. The beginning of time}{Verse 11}{The beginning of time}{आर्या ११}{कालप्रवृत्तिः}
\Row{So he says that time is to be inferred using these values for the wish, the fruit, and the measure, once they have been settled by testing in the way he will explain:}{एवमेतैरिच्छाफलप्रमाणैर्वक्ष्यमाणप्रकारेण परीक्ष्य निर्णीतैः कालोऽनुमेय इत्याह~—}
\VerseA{\Lat{yugavarṣamāsadivasāḥ samaṃ pravṛttās tu caitraśuklādeḥ\\\relax kālo 'yam anādyanto grahabhair anumīyate kṣetre}\Mk{mK09.2}{408}{408}{0}{0}The cycle, the year, the month, and the day all began together, with the bright half of Caitra. This time, which has no beginning and no end, is inferred from the planets and the stars in space.}{युगवर्षमासदिवसाः समं प्रवृत्तास्तु चैत्रशुक्लादेः\Dn{}\\ कालोऽयमनाद्यन्तो ग्रहभैरनुमीयते क्षेत्रे\DDn\,११\DDn{}}
\Row{All these divisions of time, cycles, years, months, and days, began together at the beginning of the bright half of Caitra. And so time, with all the many divisions within it, is inferred in its entirety, even though it has no beginning or end, from the planets and stars that serve as signs in space, on the sphere of the stars. Just as calculators today infer the lunar days and the like, so at another time the lunar days and the like of that time can be inferred from the planets and stars that point to them, on the circle of the stars marked out by the asterisms and the signs of the zodiac. The past has no limit, but the calculators of former times inferred it in terms of lunar days and the like. So the whole future, too, can be inferred by the calculators of each time as it comes.}{इति\Dn{} य एते युगवर्षमासदिवसाः कालभेदाः, ते सर्वे चैत्रशुक्लादेः प्रभृति समं युगपदेव प्रवृत्ताः\Dn{} एवमयं कालः स्वान्तर्गतनानाभेदभिन्नोऽनाद्यन्तोऽपि ग्रहभैर्लिङ्गभूतैः क्षेत्रे भगोले कृत्स्नोऽप्यनुमीयते\Dn{} यथाद्य गणकैः तिथ्यादयोऽनुमीयन्ते, एवं कालान्तरेऽपि तत्तत्कालभवास्तिथ्यादयो ग्रहभैर्लिङ्गभूतैर्नक्षत्रराश्युपलक्षिते ज्योतिश्चक्रेऽनुमेयाः\Dn{} यथातीतः कालोऽनन्तोऽपि प्राक्तनैर्गणकैस्तिथ्यादिलक्षणोऽनुमित इति भविष्यतोऽपि कृत्स्नस्य तत्तत्कालभवैर्गणकैरनुमेयता स्यात्\Dn{}}
\Row{When people go about at night with lamps and the like, they can see as much of the ground near them as they need. So too everyone can infer as much as they need of the time near their own. Thus they go on through time, inferring each lunar day and the like correctly as it comes. What he is saying, then, is that by the inference set out here one can always determine when it is the right time to perform a rite.}{यथा निशि पर्यटतां प्रदीपादिभिः स्वसमीपगतः प्रदेशो यावदपेक्षं दृश्यः, एवं सर्वैरपि स्वस्वसमीपभवः कालो यावदपेक्षमनुमेयः\Dn{} एवं तिथ्यादिकं सम्यगनुमीयानुमीय कालं यापयन्ति\Dn{} एवमिहोक्तेनानुमानेन सदैव कर्मानुष्ठानयोग्यः कालोऽनुमेय इत्युक्तं भवति\Dn{}}
\Row{That is why Bhāskara too says:}{अत एव भास्करोऽपि~—}
\VerseQ{\Mk{mK09.12}{409}{409}{0}{0}I bow to that Bhāskara from whose motion this true motion of the heavenly bodies is inferred, even when the methods of calculation differ. \Src{\emph{Laghubhāskarīya} 1.1}}{“भास्कराय नमस्तस्मै स्फुटेयं ज्योतिषां गतिः\Dn{}\\ प्रक्रियान्तरभेदेऽपि यस्य गत्यानुमीयते\DDn{}”}
\Row{\PrEn{K019}{19}So what the honored Āryabhaṭa means to set out is how the motion of the planets is known and the reasoning that supports that knowledge. The numerical part is not his main concern, and he gives it only by way of example. So it is no fault if the numbers he himself gave disagree with one another. An example is none the worse for being presented in more than one way.}{इति\Dn{} तस्माद् भगवत आर्यभटस्य ग्रहगतिप्रमाणतदनुग्राहकतर्कप्रतिपादनपरत्वात् सङ्ख्याभागे तात्पर्याभावाद् उदाहरणत्वेनैव तत्प्रदर्शनम्\Dn{} \PrSa{K019}{19}अतः स्वयमुक्तानां तासां परस्परविरोधो न दोषाय भवति\Dn{} उदाहरणं हि बहुधा प्रदर्श्यमानं न दुष्यति\DDn\,११\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pK10}{12\9040\02315. The orbits and their order}{Verses 12–15}{The orbits and their order}{आर्याः १२–१५}{ग्रहकक्ष्याः}
\Row{We know what is on the sphere of the observer first. To use those very numbers to tell which places on the sphere of the stars the planets correspond to, we also need to know the sizes of their orbits. To show the reasoning for that, he says:}{तत्र दृग्गोलगतानां प्रथममवगतत्वात् तैरेव संख्याविशेषैर्ग्रहाणां भगोलप्रदेशविशेषान्वयज्ञानाय तत्कक्ष्यापरिमाणमपि ज्ञेयमिति तद्युक्तिप्रदर्शनायाह~—}
\VerseA{\Lat{ṣaṣṭyā sūryābdānāṃ prapūrayanti grahā bhapariṇāham\\\relax divyena nabhaḥparidhiṃ samaṃ bhramantaḥ svakakṣyāsu}In 60 solar years the planets go through the circumference of the stars, and in a cycle of the gods through the circumference of the sky, all of them moving equally fast on their own orbits.}{षष्ट्या सूर्याब्दानां प्रपूरयन्ति ग्रहा भपरिणाहम्\Dn{}\\ दिव्येन नभःपरिधिं समं भ्रमन्तः स्वकक्ष्यासु\DDn\,१२\DDn{}}
\VerseA{\Lat{maṇḍalam alpam adhastāt kālenālpena pūrayati candraḥ\\\relax upariṣṭāt sarveṣāṃ mahac ca mahatā śanaiścārī}The Moon, the lowest of them all, goes around its small circle in a short time. Saturn, above them all, goes around its great circle in a long time.}{मण्डलमल्पमधस्तात् कालेनाल्पेन पूरयति चन्द्रः\Dn{}\\ उपरिष्टात् सर्वेषां महच्च महता शनैश्चारी\DDn\,१३\DDn{}}
\VerseA{\Lat{alpe hi maṇḍale 'lpā mahati mahāntaś ca rāśayo jñeyāḥ\\\relax aṃśāḥ kalās tathaivaṃ vibhāgatulyāḥ svakakṣyāsu}On a small circle the signs are small, on a great circle they are great, and so are the degrees and the minutes. On their own orbits the divisions are the same.}{अल्पे हि मण्डलेऽल्पा महति महान्तश्च राशयो ज्ञेयाः\Dn{}\\ अंशाः कलास्तथैवं विभागतुल्याः स्वकक्ष्यासु\DDn\,१४\DDn{}}
\VerseA{\Lat{bhānām adhaḥ śanaiścarasuragurubhaumārkaśukrabudhacandrāḥ\\\relax teṣām adhaś ca bhūmir medhībhūtā khamadhyasthā}\Mk{mK10.5}{410}{410}{0}{0}Below the stars are Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon, and below these is the Earth, in the middle of space, like the stake on a threshing floor.}{भानामधः शनैश्चरसुरगुरुभौमार्कशुक्रबुधचन्द्राः\Dn{}\\ तेषामधश्च भूमिर्मेधीभूता खमध्यस्था\DDn\,१५\DDn{}}
\Row{He put it like this in the chapter in gītikā verses:}{इति\Dn{} अनेनापि गीतिकापादे~—}
\VerseQ{\Mk{mK10.8}{411}{413}{0}{0}The Moon’s revolutions, times 12, give its signs. Multiply these by 30, 60, and 10 in turn to get degrees, minutes, and yojanas. In one breath the circle of the stars moves one minute. The sky’s circumference divided by the cycle gives a planet’s speed. The Sun goes around at a 60th of the circumference of the stars. \Src{\emph{Āryabhaṭīya} 1.6}}{“शशिराशयष्ठ चक्रं तेंऽशकलायोजनानि यवञगुणाः\Dn{}\\ प्राणेनैति कलां भं खयुगांशे ग्रहजवो भवांशेऽर्कः\DDn{}”}
\Row{Here he is just spelling out what he said in that one verse. In “The Moon’s revolutions, times 12, give its signs,” \emph{cakram} means the Moon’s revolutions. Taken 12 times, they give the number of signs the Moon travels through in a cycle. Multiply those in turn by 30, 60, and 10 to get degrees, minutes, and yojanas. These too are what the Moon travels through. Space is divided up the same way for the other planets.}{इत्येकयार्ययोक्तमेव विवृणोति\Dn{} शशिराशयष्ठ चक्रं शशिनश्चक्रं भगणाः ठ द्वादशकृत्वः कृता एव युगे शशिभुक्ता राशयः स्युः\Dn{} ते यवञगुणाः क्रमादंशकलायोजनानि स्युः\Dn{} तानि च शशिभुक्तानि\Dn{} एवमन्येषामपि क्षेत्रविभागः\Dn{}}
\Row{From the revolution down through the signs and the rest, the subdivisions are the same everywhere. Only the numbers of yojanas differ, because yojanas alone have a fixed length. Signs and the rest, on the other hand, vary in size from orbit to orbit. It is the divisions that are the same everywhere, not the number of yojanas they contain. On the Moon’s orbit a minute consists of just 10 yojanas; on Saturn’s it measures about 4,000.}{भगणात् प्रभृति राश्यादिविभाग एकधैव सर्वत्र, योजनानामेव केवलं भेदः, तेषामेव नियतपरिमाणत्वात्\Dn{} राश्यादयः पुनः कक्ष्यासु नानापरिमाणा एव\Dn{} विभागस्य तुल्यत्वात् सर्वत्र योजनानां न तथा विभागसाम्यम्\Dn{} चन्द्रकक्ष्यायामेवैका कला दशभिर्योजनैरारब्धा, शनैश्चरकक्ष्यायां प्रायशः सहस्रचतुष्टयमिता\Dn{}}
\Row{\Mk{mK10.18}{414}{415}{0}{0}“In one breath the circle of the stars moves one minute.” The circle of the stars goes through one minute in the time it takes to breathe out. It travels the whole length of a stretch equal to one minute. The accusative marks the whole stretch traversed. The instrumental marks the time in which the motion is completed.}{भं ज्योतिश्चक्रं प्राणेन कलामेति\Dn{} ज्योतिश्चक्रं निःश्वासपरिच्छिन्नेन कालेन एकां कलां परिभ्रमति\Dn{} एककलातुल्यं प्रदेशं कार्स्न्येन याति\Dn{} अत्यन्तसंयोगे द्वितीया\Dn{} अपवर्गे तृतीया च\Dn{}}
\Row{\PrEn{K020}{20}\Mk{mK10.23}{416}{416}{0}{0}“The sky’s circumference divided by the cycle gives a planet’s speed.” By \emph{kha}, “sky,” he means the orbit of the sky. It equals the distance the planets travel in a cycle, measured in yojanas. Divide it by the cycle, that is, by the length of a cycle in whatever unit you use for the wish, and you get each planet’s speed per unit. “The Sun goes around at a 60th of the circumference of the stars.” The \emph{va} in \emph{bhavāṃśe} means 60: inside the circle on which the stars go around, the Sun goes around on its own orbit, a 60th as large.}{खयुगांशे ग्रहजवः\Dn{} खशब्देनाकाशकक्ष्या विवक्षिता\Dn{} सा च युगग्रहयोजनगतितुल्या\Dn{} \PrSa{K020}{20}तस्या युगांशे ग्रहजवः युगेन भागे हृते इच्छाव्यक्तिषु प्रत्येकं ग्रहजवो भवति\Dn{} भवांशेऽर्कः\Dn{} भानां वांशे षष्ट्यंशेऽर्को भ्रमति, यत्र भानि भ्रमन्ति तत्षष्ट्यंशतुल्यायां स्वकक्ष्यायां तदन्तरर्को भ्रमति\Dn{}}
\Row{\Mk{mK10.29}{417}{417}{0}{0}“In 60 solar years the planets go through the circumference of the stars” spells that out. That also establishes that the planets have the same speed in yojanas. “And in a cycle of the gods through the circumference of the sky” explains what “sky” means. The circumference of the sky is just as many yojanas as the planets travel in a cycle of the gods. Take a string long enough to go around a planet’s path as many times as the planet goes around it in one cycle. A string that long will go once around the circle of the sky where it touches the shell of Brahmā’s egg. That is what he means. “All of them moving equally fast” gives the reason. Their motions are equal when measured in yojanas.}{‘षष्ट्या सूर्याब्दानां प्रपूरयन्ति ग्रहा भपरिणाहमि’ति अस्य विवरणम्\Dn{} अनेनैव ग्रहाणां योजनगतिसाम्यमपि सिद्धम्\Dn{} ‘दिव्येन नभःपरिधिमि’ति खशब्दविवरणम्\Dn{} दिव्येन युगेन यावन्तं योजनात्मकं प्रदेशं ग्रहा गच्छन्ति, तावानेव नभःपरिधिरपि\Dn{} स्वकक्ष्यास्वेकस्मिन् युगे ग्रहो यावत्कृत्वो भ्रमति यावता दीर्घेण सूत्रेण स्वभ्रमणप्रदेशं, तावत्कृत्वः परिधेयं तावद्दैर्घ्यं सूत्रं नभोमण्डलं ब्रह्माण्डकटाहसंस्पृष्टं प्रदेशं सकृत् परिधातुमलमित्यर्थः\Dn{} ‘समं भ्रमन्त’ इति अत्र हेतुः\Dn{} योजनैर्मीयमानस्य भ्रमणस्य साम्यात्\Dn{}}
\HeadD{Equal speeds on unequal circles}
\Row{Yet their speeds will differ when measured in minutes and the like. He explains why:}{तथापि कलादिभिर्मीयमानाया गतेरन्योन्यं वैषम्यं स्यादिति तत्कारणमाह~—}
\VerseQ{The Moon, the lowest of them all, goes around its small circle in a short time. Saturn, above them all, goes around its great circle in a long time.}{“मण्डलमल्पमधस्तात् कालेनाल्पेन पूरयति चन्द्रः\Dn{}\\ उपरिष्टात् सर्वेषां महच्च महता शनैश्चारी\DDn{}}
\VerseQ{On a small circle the signs are small, on a great circle they are great, and so are the degrees and the minutes. On their own orbits the divisions are the same. \Src{\emph{Āryabhaṭīya} 3.13–14}}{अल्पे हि मण्डलेऽल्पा महति महान्तश्च राशयो ज्ञेयाः\Dn{}\\ अंशाः कलास्तथैवं विभागतुल्याः स्वकक्ष्यासु\DDn{}”}
\Row{\Mk{mK10.39}{418}{418}{0}{0}The Moon goes around its own circle below the others. Its circle is smaller than theirs, and it takes less time to go around it than any of the others take to go around theirs. So its circle lies inside all the rest. Saturn’s circle, on the other hand, lies above all the others and is bigger than theirs, and Saturn takes a long time to go around it. The Moon goes around its circle in just 27 days. Saturn takes about 30 years. That is why Saturn is called \emph{Śanaiścara}, “the slow mover.”}{इति\Dn{} चन्द्रस्तावदधस्ताद् वर्तमानं स्वभ्रमणमण्डलमन्येभ्योऽल्पमन्येषां भ्रमणकालादल्पेनैव कालेन पूरयतीत्यन्येषां सर्वेषामन्तर्गतमेव तन्मण्डलम्\Dn{} सर्वेषामुपरिष्टात् पुनः शनैश्चरमण्डलमन्येभ्यो मण्डलेभ्यो महच्च शनैश्चारी महता कालेनैव पूरयतीति\Dn{} सप्तविंशत्या दिनैरेव चन्द्रः स्वमण्डलं पूरयति\Dn{} शनैश्चरः पुनः प्रायशस्त्रिंशता वर्षैरेव\Dn{} अतस्तस्य शनैश्चरत्वम्\Dn{}}
\Row{All the same, their speeds are equal. In everyday life, yojanas, cubits, and the like have a fixed length. Otherwise we could not use them as measures. We measure stretches of land, halls, and the like with them. Minutes and the like are not like that. It is only in the number of minutes and other units used to measure them that whole circles are alike. So the minutes and the rest are large in proportion to the size of a large circle and small when the circle is small. That is why he says, “On a small circle the signs are small.” The reason is: “On their own orbits the divisions are the same.”}{गतिः समानैव सर्वेषाम्\Dn{} यथा योजनहस्तादीनां लोके परिमाणं नियतम्, इतरथा व्यवहारासम्भवात्\Dn{} तैर्हि भूप्रदेशाः शालादयश्च मीयन्ते\Dn{} नैवम्भूताः कलादयः\Dn{} कलादीनां मापकानां पुनः कृत्स्नमण्डलेषु सङ्ख्ययैव साम्यम्\Dn{} अत एव मण्डलमहत्त्वानुरूपं कलादीनामपि महत्त्वं स्यात्, तदल्पत्ववशादल्पत्वं चेत्याह~— ‘अल्पे हि मण्डलेऽल्पा’ इति\Dn{} तत्र हेतु‘र्विभागतुल्याः स्वकक्ष्यास्वि’ति\Dn{}}
\Row{\PrEn{K021}{21}Divide each circle into 12, and one of those parts is a sign. A 30th of the sign is a degree, and the minute, second, third, and so on are each a 60th of the preceding unit. So when the circle is large, its parts, the signs and the rest, are large too. That is why, measured in minutes, Saturn’s daily motion comes to 2 and the Moon’s to 790. That is all the difference there is. You can work out their motion in yojanas too. The same kind of fixed relationship holds for it. Bhāskara gives a way to find the planetary orbits and to use them to find the mean planets:}{स्वस्वमण्डलस्य द्वादशधा विभक्तस्य एकोंऽश एको राशिः, तस्यैव त्रिंशांशो भागः, ततः षष्ट्यंशा एव पुनः कलाविकलातत्परादयश्चेति मण्डलमहत्त्वे तदवयवानां राश्यादीनामपि महत्त्वं स्यात्\Dn{} \PrSa{K021}{21}अत एव शनैश्चरस्य दिनभुक्तिः कलात्मकेन मापकेन मीयमानत्वाद् द्विसङ्ख्या, चन्द्रस्य दशोनाष्टशती इत्येतावान् भेदः\Dn{} योजनात्मिका गतिरप्यानेतुं शक्या\Dn{} तस्या अप्येवं नियमसद्भावादिति\Dn{} ग्रहकक्ष्यानयनं ताभिर्मध्यमानयनं चाह भास्करः\Dn{}}
\VerseQ{\Mk{mK10.57}{419}{419}{106}{106}Multiply the Moon’s revolutions by 216,000. That gives the number for the circumference of the sky. Then divide the circumference of the sky by the revolutions of the planet you want. What you get is the full circumference of its orbit. \Src{\emph{Mahābhāskarīya} 7.20}}{“इन्दोर्गणाः खखवियद्रसवृन्दनिघ्ना\\ व्योम्नो भवेयुरिह वृत्तसमानसङ्ख्याः\Dn{}\\ इष्टग्रहस्य भगणैर्गगनस्य वृत्तं\\ भङ्क्त्वाथ तस्य परिधिं लभते समन्तात्\DDn{}”}
\Row{He shows how to find the orbits in the seventh chapter. In the first chapter he also shows how to find the mean planets from those orbits and the yojanas traveled in a day:}{इति\Dn{} सप्तमाध्याये कक्ष्यानयनं प्रदर्शितम्\Dn{} प्रथमाध्याये पुनस्ताभिर्दिनयोजनैश्च मध्यमानयनमप्युक्तम्~—}
\VerseQ{\Mk{mK10.61}{0}{0}{107}{107}Divide the great circumference of the sky by the civil days, and you get the yojanas in a day. Multiply the elapsed days by that and divide by the planet’s own orbit. That gives the numbers of revolutions. \Src{\emph{Mahābhāskarīya} 1.19}}{“अम्बरोरुपरिधिर्विभाजितो भूदिनैर्दिवसयोजनानि तैः\Dn{}\\ सङ्गुणय्य दिवसानथाहरेत् कक्ष्यया भगणराशयः स्वया\DDn{}”}
\Row{Here “sky” means just as much of space as the Sun’s rays light up. Otherwise it would make no sense to assign a measure to space, which has no limit. When that circumference is divided by the civil days, you get the yojanas in a day. Multiply the elapsed days by those daily yojanas and divide by the planet’s own orbit. That gives the “numbers of revolutions.”}{इति\Dn{} यावन्तमाकाशप्रदेशं रवेर्मयूखा अभिद्योतयन्ति, तावानिह प्रदेशोऽम्बरशब्देनाभिधीयते\Dn{} अन्यथा ह्ययुक्तमपरिमितत्वादाकाशस्य प्रमाणाभिधानम्\Dn{} स यदा भूदिनैर्विभज्यते, तदा दिवसयोजनान्यवाप्यन्ते\Dn{} तैर्यातदिवसान् सङ्गुणय्य स्वया कक्ष्यया हरेत्\Dn{} तदा भगणराशयः स्युः\Dn{}}
\Row{It is only after the divisions for each planet’s revolutions that there are several numbers. Before those divisions there is only one, since the daily travel in yojanas and the elapsed days are the same for them all. There is just one quantity common to them all. Or else \emph{bhagaṇarāśayaḥ} means “revolutions and signs.” In that case “signs” stands for degrees and the rest as well. This is how it works. Divide by the orbit to get the revolutions. Divide the remainder by a 12th of the orbit to get signs, and the remainder from that by a 30th of that part to get degrees. In the same way, divide each successive remainder by the corresponding 60th to get minutes and the rest. Only on the Moon’s orbit do minutes come out in whole yojanas, because we take exactly a tenth of a minute there as one yojana.}{तत्तद्भगणहरणानन्तरमेव राशीनां बहुत्वं, ततः प्रागेक एव राशिः, दिनयोजनभुक्तेरतीतदिवसानां च सर्वेषां साम्यात्\Dn{} सर्वेषां साधारण एक एव राशिः\Dn{} यद्वा भगणराशयः भगणाश्च राशयश्च\Dn{} तत्र राशिशब्दो भागादीनामप्युपलक्षणार्थः\Dn{} अयमर्थः~— कक्ष्यया भगणा लभ्यन्ते\Dn{} तच्छेषात् कक्ष्याद्वादशांशेन राशयः, तच्छेषात् तत्त्रिंशांशेन भागः\Dn{} एवं तत्तच्छेषात् तत्तत्षष्ट्यंशेन कलादयश्च लभ्यन्ते\Dn{} तत्र चन्द्रकक्ष्यायामेव लिप्तायोजनानां निरवयवत्वं, तल्लिप्तादशांशस्यैव योजनत्वाङ्गीकारात्\Dn{}}
\HeadD{When the yojana changes}
\Row{\Mk{mK10.76}{420}{420}{0}{0}The \emph{Sūryasiddhānta}, on the other hand, takes exactly a 15th of a minute on the Moon’s orbit as a yojana. That is why it says, “Divide by 15 to get the diameter in minutes.” It says to divide the yojanas on the Moon’s orbit by 15 to get the corresponding minutes. So one yojana here is equal to 1\,\Fr{1}{2} yojanas as given there. The units differ, so there is no contradiction in the numbers. That also accounts for the following:}{सूर्यसिद्धान्ते पुनश्चन्द्रलिप्तापञ्चदशांशस्यैव योजनत्वाङ्गीकारः\Dn{} अत एवोक्तं ‘तिथ्याप्ता मानलिप्तिका’ इति\Dn{} चन्द्रकक्ष्यागतानां योजनानां पञ्चदशहरणेन तत्कलालाभ उक्तः\Dn{} एवं तत्रोक्ताध्यर्धयोजनसममत्रैकं योजनमिति मानभेदात् संख्याभेदो न विरुध्यते\Dn{} अत एव~—}
\VerseQ{\PrEn{K022}{22}The Earth’s diameter is twice 800 yojanas. \Src{\emph{Sūryasiddhānta} 1.59}}{\PrSa{K022}{22}“योजनानि शतान्यष्टौ भूकर्णो द्विगुणानि तु\Dn{}”,}
\Row{\Mk{mK10.82}{421}{424}{0}{0}And here: “The Earth’s diameter is 1,050.” So far apart are the two books on the diameter of the Earth. This diameter ought therefore to be a third less than the one given by the \emph{Sūryasiddhānta}. It falls short of that by 16 yojanas, and that is the whole discrepancy between the two: 25 in the other text’s yojanas. So the difference in parallax in longitude would be only a minute less a ninth. For parallax in latitude it is smaller still in the land of Bhārata.}{‘ञिला भूव्यास’ इत्युभयत्रापि भूव्यासस्यैतावान् भेदः\Dn{} ततः सूर्यसिद्धान्तोक्तव्यासात् त्र्यंशोनेन भाव्यमेतद्भूव्यासेन\Dn{} ततो यदल्पत्वं षोडशयोजनैस्तावतैव वैषम्यं स्यादुभयोः, तद्योजनैः पञ्चविंशत्या च\Dn{} तेन लम्बनलिप्तासु नवांशेन कलामात्रमेवान्तरं स्यात्\Dn{} नतिलिप्तासु ततोऽप्यल्पमेव भारते वर्षे\Dn{}}
\VerseQ{The diameter of the Sun’s disk is 6,500 yojanas, and the Moon’s is 480. \Src{\emph{Sūryasiddhānta} 4.1}}{“सार्धानि षट्सहस्राणि योजनानि विवस्वतः\Dn{}\\ विष्कम्भो मण्डलस्येन्दोः साशीतिस्तु चतुश्शती\DDn{}”}
\Row{\Mk{mK10.88}{425}{426}{0}{0}Compare “The Sun’s and Moon’s diameters are 4,410 and 315.” Here too there is no great discrepancy. The Sun’s diameter differs by just 115 yojanas, and that makes a difference in its angular diameter of only a little over half a minute. Again, where the other text gives 480, Āryabhaṭa’s angular diameter for the Moon is half a minute smaller, while his diameter for the Sun’s disk is half a minute larger. So their sum is the same, and the distance between the centers at contact is the same in both systems. That makes no difference to half the duration and the like.}{‘अर्केन्द्वोर्घ्रिञा गिण’ इत्यत्रापि नातीव वैषम्यं स्यात्\Dn{} पञ्चदशाधिकं योजनशतमेव सूर्यव्यासेऽन्तरं, तेनापि कलामानमीषदधिकं कलार्धमेव\Dn{} साशीतिस्तु चतुःशतीत्यत्रापि कलार्धेन न्यूनमार्यभटोक्तलिप्तामानं, सूर्यबिम्बस्य कलार्धेनाधिक्यं च\Dn{} अतस्तत्संयोगस्य तुल्यत्वादुभयत्रापि तुल्यमेव सम्पर्कार्धम्\Dn{} तेन स्थित्यर्धादौ न विशेषः\Dn{}}
\Row{\Mk{mK10.93}{427}{427}{0}{0}But you can see a great difference in total and annular eclipses, because the difference between the disk sizes differs by more than a minute. Even when only a hundredth of the Sun’s disk is showing, it still gives off a great spread of rays, let alone when a 30th is showing. So even where that system gives a total eclipse, this one shows the Sun as a ring, and where that system gives an annular eclipse, this one leaves a large part of the Sun’s rim visible. Anyone can see that quite plainly. From what Bhāskara says, we know that Āryabhaṭa himself, in the midnight system, gives the Sun a disk even smaller than the \emph{Sūryasiddhānta} does:}{समस्तग्रहणे मध्यतमस्के च महानेव भेदो दृश्यः, बिम्बमानविश्लेषयोः कलाधिक्याद् भेदस्य\Dn{} तत्र सूर्यबिम्बस्य शतांशेऽपि दृश्ये महानेव रश्मिप्रसरः, किमुत त्रिंशांशस्य दृश्यत्वे\Dn{} ततस्तन्मते समस्तग्रासेऽपि एतन्मते मध्यतमस्को रविर्दृश्यः, तन्मते मध्यतमस्कत्वे तु एतन्मते महान् परिधिभागो दृश्यः\Dn{} स च सर्वैः प्रत्यक्षेण विस्पष्टमुपलब्धुं शक्यः\Dn{} आर्यभटोऽप्यार्धरात्रिके सूर्यसिद्धान्तोक्तादप्यल्पमानं सूर्यबिम्बमाहेति भास्करवचनादवगम्यते~—}
\VerseQ{\Mk{mK10.98}{428}{430}{0}{0}The Earth’s diameter in yojanas is 16 times 100, the Sun’s is 6,480, and the Moon’s is 480. \Src{\emph{Mahābhāskarīya} 7.23}}{“अष्टिश्शतगुणा व्यासो योजनानां भुवो रवेः\Dn{}\\ खाष्टाब्ध्यङ्गानि शीतांशोः शून्यवस्वब्धयस्तथा\DDn{}”}
\Row{There the figures for the Earth and the Moon agree with the \emph{Sūryasiddhānta}. But the Sun’s diameter is 20 yojanas less than the one given by the \emph{Sūryasiddhānta}. So the Sun’s disk is smaller than in the sunrise system by 135 yojanas of the midnight system. The Moon’s diameter, on the other hand, is 7\,\Fr{1}{2} yojanas greater. The sizes of both disks thus differ from what Āryabhaṭa gives in the sunrise system, and the resulting difference in eclipses is greater still than the one I just described.}{इति\Dn{} तत्र भूचन्द्रौ सूर्यसिद्धान्तसमौ\Dn{} रविविष्कम्भस्तु सूर्यसिद्धान्तोक्तादपि न्यूनो विंशत्या योजनैः\Dn{} तस्मादौदयिकादार्धरात्रिकयोजनानां पञ्चत्रिंशदुत्तरशतेन न्यूनो भानुबिम्बः\Dn{} चन्द्रव्यासस्तु सार्धसप्तयोजनाधिकः\Dn{} अतो भटोक्ततस्तयोरुभयोर्बिम्बमानभेदाज्जायमानो ग्रहणविशेषः पूर्वोक्तादपि महान्\Dn{}}
\Row{\PrEn{K023}{23}\Mk{mK10.105}{431}{432}{0}{0}A total or annular eclipse happens only now and then, and only a small part of the Earth sees it. That is just why there is room for disagreement and doubt. So which of the two is exact and which is rough is something someone might get to find out somewhere, sometime. We ourselves saw the Sun swallowed whole on day 1,668,478. And on day 1,681,472 there was an annular eclipse at Anantakṣetra. That was when we found how rough the figures of the midnight system were.}{तस्य समस्तग्रहणस्य मध्यतमस्कस्य च कादाचित्कत्वाद् भूतलेऽल्पप्रदेशसम्बन्धित्वाच्चैव विप्रतिपत्तिः संशयश्च युज्यते\Dn{} तत् कतरस्य सौक्ष्म्यं कतरस्य वा स्थौल्यमिति क्वचित् कदाचित् केनचित् शक्यं स्याद् ज्ञातुम्\Dn{} \PrSa{K023}{23}दृष्टश्चास्माभिः समस्तग्रासः सूर्यस्य ‘हंसो विहतंताप’ इति द्युगणे\Dn{} ‘ग्रासवृद्ध्यर्दितोऽर्क इति’ द्युगणे मध्यतमस्कं चाभूद् अनन्तक्षेत्रे\Dn{} तत्रार्धरात्रिकोक्तानां स्थौल्यं चावगतम्\Dn{}}
\HeadD{Comparing the other planetary constants}
\Row{The Moon’s revolution count is the same in the two systems, so its orbit does not differ between them. The midnight system too uses the very same yojana as the \emph{Sūryasiddhānta}:}{चन्द्रभगणयोरुभयत्रापि साम्याच्चन्द्रकक्ष्याया अनयोः सिद्धान्तयोर्न भेदः\Dn{} आर्धरात्रिकेऽपि सूर्यसिद्धान्तोक्तयोजनमानमेवाङ्गीकृतम्\Dn{}}
\VerseQ{\Mk{mK10.112}{433}{433}{0}{0}Multiply the Moon’s revolutions by 324 and by 10,000, then take away one zero. Divide that by the respective revolution counts of the planets. The results are their orbits measured in yojanas. \Src{\emph{Mahābhāskarīya} 7.35}}{“वेदाश्विरामगुणितान्ययुताहतानि\\ चन्द्रस्य शून्यरहितान्यथ मण्डलानि\Dn{}\\ स्वैः स्वैर्हृतानि भगणैः क्रमशो ग्रहाणां\\ कक्ष्या भवन्ति खलु योजनमानदृष्ट्या\DDn{}”}
\Row{In Bhāskara’s words, “take away one zero” means drop one zero place. What you then have is the orbit of the sky. In the \emph{Siddhāntaśekhara}, on the other hand, the Moon has 36 fewer revolutions, so the resulting difference in the orbits is considerable. The civil-day count is also lower by the number of days in three years, so even there the daily motion in yojanas is about the same.}{इति भास्करोक्तौ शून्यरहितानि एकशून्यस्थानवर्जितानि आकाशकक्ष्या\Dn{} सिद्धान्तशेखरे पुनश्चन्द्रभगणस्य षट्त्रिंशतोनत्वात् तद्वशाज्जायमानकक्ष्याभेदो महानेव, भूदिनस्य वर्षत्रयदिनोनत्वात्\Dn{} तत्रापि दिनयोजनगतिः प्रायेण समानैव\Dn{}}
\Row{\Mk{mK10.116}{434}{441}{0}{0}Saturn’s count is 146,564; elsewhere the figure for Saturn ends in 568. The 4 and the 8 differ by just 4. Jupiter’s count is 364,224, as against a figure ending in 220. Here too the 20 and the 24 differ by just 4. Mars’s count is 2,296,824. Where the figure ends in 832, the difference between the 32 and the 24 is 8 revolutions. The Moon’s apogee has 488,219 revolutions, as against a figure ending in 211. Here too the 19 and the 11 differ by 8 revolutions.}{शनिढुङ्विघ्व, शनेर्भुजगषट्पञ्चेत्यन्यत्रापि\Dn{} घभुजगयोश्चतुर्भिरेव भेदः\Dn{} ख्रिच्युभ बृहस्पतेः, खदस्राश्वीत्यत्र खदस्रभभेदश्चतुर्भिरेव\Dn{} कुजभद्लिझ्नुखृ, दस्र त्र्यष्ट इति दस्रत्रिभयोर्भगणाष्टकमन्तरम्\Dn{} चन्द्रोच्चज्रुष्खिध, शशाङ्कोच्चस्य रुद्राश्वीत्यत्रापि धरुद्रयोर्भगणाष्टकेन भेदः\Dn{}}
\Row{\Mk{mK10.121}{442}{447}{0}{0}Mercury’s fast apogee has 17,937,020 revolutions, as against a figure ending in 60. Here too the difference, between 20 and 60, amounts to 40 revolutions. Venus’s fast apogee has 7,022,388 revolutions. Where the figure ends in 76, the difference between the 76 and the 88 is 12 revolutions. The node has 232,226 revolutions backward, as against a backward count ending in 34. The 34 and the 26 differ by just 8. But Āryabhaṭa and the \emph{Sūryasiddhānta} give the same greatest declination and latitudes:}{बुधसुगुशिथृन, बुधशीघ्रस्य शून्यर्तु इत्यत्रापि नशून्यर्तुभेदश्चत्वारिंशता भगणैः स्यात्\Dn{} भृगुजषबिखुछृ, सितशीघ्रस्य षट्सप्त इत्यत्र षट्सप्तजषभेदो द्वादशभगणात्मकः\Dn{} बुफिनच पातविलोमाः वामं पातस्यार्णवाग्नि इत्यत्र अर्णवाग्नि न चसङ्ख्ययोर्भेदोऽष्टाभिरेव\Dn{} परमापक्रमविक्षेपास्त्वार्यभटसूर्यसिद्धान्तयोः समा एव पठिताः~—}
\VerseQ{\Mk{mK10.125}{448}{451}{0}{0}The greatest declination of the planets is 24 degrees. The Moon’s greatest latitude from the ecliptic is 4\,\Fr{1}{2} degrees. The greatest latitudes of Saturn, Jupiter, and Mars are 2, 1, and 1\,\Fr{1}{2} degrees, and those of Venus and Mercury are both 2 degrees. A man is 96 fingerbreadths high, or four cubits. \Src{\emph{Āryabhaṭīya} 1.8}}{“भापक्रमो ग्रहांशाः शशिविक्षेपोऽपमण्डलाज्झार्धम्\Dn{}\\ शनिगुरुकुजखकगार्धं भृगुबुधखस्चाङ्गुलो घहस्तो ना\DDn{}”}
\VerseQ{\Mk{mK10.126}{452}{452}{0}{0}The corresponding latitudes are 27, 9, 12, 6, 12, and 12, each multiplied by 10. \Src{\emph{Sūryasiddhānta} 1.70}}{“एवं त्रिघनरन्ध्रार्करसार्कार्का दशाहताः\Dn{}”}
\Row{\PrEn{K024}{24}The arc of greatest declination is 24 degrees, the same everywhere. I have already shown how the latitudes differ in the \emph{Siddhāntaśekhara} and the other works. The longitudes of the nodes too are mostly the same. They can all be divided by 20 without remainder. Muñjāla and others give them the same way. So these figures too may be rough.}{इति\Dn{} परमापक्रमचापं चतुर्विंशतिभागात्मकं सर्वत्र समानमेव\Dn{} सिद्धान्तशेखरादौ तु विक्षेपस्य भेदः पूर्वमेव दर्शितः\Dn{} पातांशानां च प्रायशः साम्यमेव स्यात्\Dn{} ते सर्वे विंशत्या निःशेषं हर्तुं शक्याः\Dn{} एवमेव मुञ्जालकादिभिरप्युक्ताः\Dn{} \PrSa{K024}{24}अतस्तेषामपि स्थौल्यं सम्भवत्येव\Dn{}}
\Row{\Mk{mK10.134}{453}{453}{0}{0}The longitudes of the slow apogees, on the other hand, are given differently in the midnight and sunrise systems. For Mars the difference is 12 degrees, and it is the midnight figure that is smaller than the sunrise one. Muñjāla and others give a figure 9 degrees higher than the sunrise one. The \emph{Sūryasiddhānta} goes a further 3 degrees higher. For the other planets Muñjāla gives just the longitudes of the slow apogees given by Āryabhaṭa in the midnight system. The \emph{Siddhāntaśekhara} puts Saturn’s slow apogee 4 degrees above the figure given in Āryabhaṭa’s sunrise system. For when you calculate it from the revolutions in a day of Brahmā, it comes to eight signs.}{मन्दोच्चांशाः पुनरार्धरात्रिकौदयिकयोर्भिन्ना एव पठिताः\Dn{} तत्र कुजस्यार्केन भेदः औदयिकादार्धरात्रिकस्यैव च न्यूनत्वम्\Dn{} औदयिकान्नवांशाधिकतया मुञ्जालकादिभिरपि पठिताः\Dn{} सूर्यसिद्धान्ते ततोऽप्यंशत्रयाधिक्यं स्यात्\Dn{} मुञ्जालकेनार्धरात्रिकार्यभटीयोक्ता एवान्येषां मन्दोच्चांशाः पठिताः\Dn{} मन्दमन्दोच्चांशा औदयिकार्यभटसिद्धान्ते ये पठिताः ततोंऽशकचतुष्काधिक्यं स्यात् सिद्धान्तशेखरे, कल्पभगणेनानीयमानस्य राश्यष्टकत्वात् तस्य\Dn{}}
\HeadD{The circles of high and low}
\Row{All the circumferences in degrees given here are multiples of 4\,\Fr{1}{2}. So these too may be rough. The figures for the Sun and Moon are not too rough, though, so we have to be content with them. The point is that these suffice to determine the lunar days and asterisms:}{परिध्यंशाः सर्वेऽप्यर्धपञ्चमापवर्तिता एवात्र पठिताः\Dn{} ततस्तेषामपि स्थौल्यं सम्भवति\Dn{} तत्र सूर्याचन्द्रमसोर्नातीव स्थौल्यमिति तेनैव सन्तोष्टव्यम्\Dn{} तिथिनक्षत्रयोस्तत्सिद्धत्वादिति भावः\Dn{}}
\VerseQ{\Mk{mK10.144}{454}{455}{0}{0}The slow circumferences are in units of 4\,\Fr{1}{2} degrees: 7 for the Moon, then 3, 7, 4, 14, 7, and 9 in the order already given. In the same units, the circumferences from the fast apogees of Saturn, Jupiter, Mars, Venus, and Mercury are 9, 16, 53, 59, and 31.}{“झार्धानि मन्दवृत्तं शशिनश्छ ग-छ-घ-ढ-छ-झ-यथोक्तेभ्यः\Dn{}\\ झ-ग्ड-ग्ल-झ्ल-द्ड-तथा शनिगुरुकुजभृगुबुधोच्चशीघ्रेभ्यः\DDn{}}
\VerseQ{\Mk{mK10.145}{456}{457}{0}{0}For the planets that go retrograde, in the second and fourth quadrants the factors from the slow apogee are 5, 2, 18, 8, and 13, and those from the fast apogee are 8, 15, 51, 57, and 29. \Src{\emph{Āryabhaṭīya} 1.10–11}}{मन्दात् ङ- ख- द- ज- डा- वक्रिणां द्वितीये पदे चतुर्थे च\Dn{}\\ जा-ण-क्ल-छ्ल-झ्नोच्चाच्छीघ्रात्\DDn{}”}
\Row{The circumferences given in the \emph{Sūryasiddhānta} are not divisible by 4\,\Fr{1}{2}. Even those of the Sun and Moon vary with the quadrant:}{इति\Dn{} सूर्यसिद्धान्तोक्ताः परिधयः नार्धपञ्चमैरपवर्तयितुं शक्याः, सूर्येन्द्वोरपि पदवशाद् भिन्नाः\Dn{}}
\VerseQ{\Mk{mK10.148}{458}{458}{0}{0}At the ends of the even quadrants, the Sun’s slow circumference is 14 degrees and the Moon’s is 32. At the ends of the odd quadrants both are 20 minutes smaller.}{“रवेर्मन्दपरिध्यंशा मनवः शीतगो रदाः\Dn{}\\ युग्मान्ते विषमान्ते तु नखलिप्तोनितास्तयोः\DDn{}}
\VerseQ{\Mk{mK10.149}{459}{460}{0}{0}At the ends of the even quadrants the slow circumferences of the other planets are 75, 30, 33, 12, and 49 degrees. At the odd ends they are 72, 28, 32, 11, and 48.}{युग्मान्तेऽर्थाद्रयः खाग्निसुराः सूर्या नवार्णवाः\Dn{}\\ ओजे द्व्यगा वसुयमा रदा रुद्रा गजाब्धयः\DDn{}}
\VerseQ{\Mk{mK10.150}{461}{461}{0}{0}Next, for Mars and the planets that follow it, the fast circumferences at the ends of the even quadrants are 235, 133, 70, 262, and 39 degrees.}{कुजादीनां ततः शीघ्रा युग्मान्तेऽर्थाग्निदस्रकाः\Dn{}\\ गुणाग्निचन्द्राः खागाश्च द्विरसाक्षीणि गोग्नयः\DDn{}}
\VerseQ{\Mk{mK10.151}{462}{462}{0}{0}At the ends of the odd quadrants the figures given for the fast correction are 232, 132, 72, 260, and 40 degrees.}{ओजान्ते द्वित्रिकयमा द्विविश्वे यमपर्वताः\Dn{}\\ खर्तुदस्रा वियद्वेदाः शीघ्रकर्मणि कीर्तिताः\DDn{}}
\VerseQ{\Mk{mK10.152}{0}{0}{108}{108}Multiply the Sine of the base by the difference between the odd and even circumferences and divide by the Radius. Add the result to the even circumference if it is smaller than the odd one, and subtract it if it is larger. That gives the true circumference. \Src{\emph{Sūryasiddhānta} 2.34–38}}{ओजयुग्मान्तरगुणा भुजज्या त्रिज्ययोद्धृता\Dn{}\\ युग्मवृत्ते धनर्णं स्यादोजादूनाधिके स्फुटम्\DDn{}”}
\Row{\PrEn{K025}{25}So for Mars at the end of an even quadrant, the two systems differ by 12 degrees: one gives 75, the other 14 times 4\,\Fr{1}{2}. For 14 times 4\,\Fr{1}{2} is 63, and the other figure is 75. At the end of an odd quadrant, the difference between 72 and 18 times 4\,\Fr{1}{2} is 9 degrees. So the odd and even circumferences given by the \emph{Sūryasiddhānta} differ by only 3 degrees. The two given by Āryabhaṭa differ by 18. You can also see that the quadrants are the other way around. In the \emph{Sūryasiddhānta}, the value at the odd end is smaller; here it is larger.}{\PrSa{K025}{25}इत्युभयेषां मध्ये कुजस्य युग्मान्तेऽर्थाद्रय इत्युक्तस्य ढझार्धस्य च द्वादशभिरंशैर्भेदः स्याद् यतो झार्धानि चतुर्दशकृत्वः कृतानि त्रिषष्टिः, अर्थाद्रयश्च पञ्चसप्ततिः\Dn{} ओजे द्व्यगा इत्युक्तस्य दझार्धस्य च नवभिरंशैर्भेदः\Dn{} एवं सूर्यसिद्धान्तोक्तयोः ओजयुग्मपरिध्योरंशत्रयेणैव भेदः\Dn{} आर्यभटोक्तयोरष्टादशभिरंशैः\Dn{} पदयोर्वैपरीत्यं च दृश्यते\Dn{} सूर्यसिद्धान्ते ओजान्तजस्य न्यूनत्वम्, अत्र त्वाधिक्यम्\Dn{}}
\Row{When the minutes of the circles of high and low differ like this, the yojanas differ too. With the numerical part unsettled throughout, it has to be tested. Only people who know the reasoning of the sphere can do that testing. So the point of this science is to show the reasoning of mathematics and of the sphere. That is just why the numerical part is treated separately. The motion of the planets can be settled only by the principles of mathematics, the reckoning of time, and the sphere given in the three chapters. The son of Jiṣṇu says the same thing:}{एवमुच्चनीचवृत्तानां लिप्ताभेदाद् योजनभेदश्च स्याद् इति सङ्ख्याभागस्य सर्वत्र व्याकुलतया परीक्ष्यत्वं स्यात्\Dn{} तत्परीक्षणं च गोलयुक्तिविद्भिरेव कार्यम् इति गणितगोलयुक्तिप्रदर्शनपरमेवेदं शास्त्रम्\Dn{} अत एव सङ्ख्याभागस्य पृथक्करणमिति पादत्रयोक्तगणितकालक्रियागोलन्यायैरेव ग्रहगतिर्निर्णेतुं शक्या\Dn{} जिष्णुनन्दनश्चैवमाह.~—}
\VerseQ{Whoever knows mathematics knows the sphere, and whoever knows the sphere understands the motion of the planets. How can anyone outside mathematics and the sphere know the motion of the planets? \Src{\emph{Brāhmasphuṭasiddhānta} 22.3}}{“गणितज्ञो गोलज्ञो गोलज्ञो ग्रहगतिं विजानाति\Dn{}\\ यो गणितगोलबाह्यो जानाति ग्रहगतिं स कथम्\DDn{}”}
\Row{The sphere is a particular figure, and that is precisely why we can know it by mathematics. As Śrīpati says:}{इति\Dn{} गोलस्य च क्षेत्रविशेषत्वादेव गणितगम्यत्वम्\Dn{} तथाच श्रीपतिः~—}
\VerseQ{The means of seeing how the planets, the stars, and the Earth are arranged is called the sphere. It is a particular figure that can be known by mathematics.}{“ग्रहनक्षत्रधरित्रीसंस्थानस्येह दर्शनोपायः\Dn{}\\ गोल इति कथ्यतेऽसौ क्षेत्रविशेषो गणितगम्यः\DDn{}”}
\HeadD{How the sphere is arranged}
\Row{So here we need to show what the slow circle, the fast circle, the orbit, and the eccentric circle are, and how they relate to one another. We need to show the order of the planetary orbits and the rest, how the sphere of the stars shifts relative to the orbit of the wind, how latitude comes about and what limits it, whether it belongs to one, two, or more of the four circles, and so on. We also need to show how to construct the figures each of these questions calls for, and the reasons for them. He begins:}{इति\Dn{} तस्मान्मन्दशीघ्रवृत्तकक्ष्याप्रतिमण्डलानां स्वरूपं परस्परसम्बन्धश्च ग्रहकक्ष्यादीनां क्रमश्च वायुकक्ष्यापेक्षया भगोलापयानप्रकारस्य विक्षेपप्रकारस्य तदवधेश्च कस्य च कयोः केषां वा चतुर्षु वृत्तेषु विक्षेप इत्यादिकं सर्वं तत्तदपेक्षितक्षेत्रकल्पना च तद्युक्तयश्चैवेह प्रदर्श्या इति तत्प्रदर्शनमारभते~—}
\VerseQ{Below the stars are Saturn, Jupiter, Mars, the Sun, Venus, Mercury, and the Moon, and below these is the Earth, in the middle of space, like the stake on a threshing floor. \Src{\emph{Āryabhaṭīya} 3.15}}{भानामधः शनैश्चरसुरगुरुभौमार्कशुक्रबुधचन्द्राः\Dn{}\\ तेषामधश्च भूमिर्मेधीभूता खमध्यस्था\DDn{}}
\Row{This just about completes the account of what the sphere is. By giving the order of the Earth and the eight orbits, he has set the whole arrangement before the listener’s mind in its proper order. This is the wall, as it were. Everything else is the painting on it. The Earth lies in the middle of the eight orbits and so is below them relative to where they are. Because it supports them, it is like the stake on a threshing floor.}{इति\Dn{} गोलस्वरूपं प्रायेणात्रैव परिसमाप्तम्\Dn{} भुवः कक्ष्याष्टकस्य च क्रमप्रदर्शनेन क्रमविशिष्टस्य तत्समुदायस्य श्रोतृबुद्धौ सन्निवेशितत्वाद् भित्तिस्थानीयमेवैतत्\Dn{} अतोऽन्यत् सर्वं चित्रस्थानीयमेव\Dn{} कक्ष्याष्टकमध्यगतत्वात् भूमेस्तदपेक्षयाधोगतत्वम् इति तदवष्टम्भकत्वात् मेधीस्थानीयाभूः\Dn{}}
\Row{\PrEn{K026}{26}But doesn’t the \emph{Bhāgavata Purāṇa} say it is the pole star itself that is like the stake? There is nothing wrong with that. The Earth is threaded onto the middle of the sphere’s axis, and the two pole stars are threaded onto its ends. So the two poles and the Earth alike are in the position of the stake. Throughout astronomy it is shown that there are two poles. For example, in the \emph{Siddhāntaśekhara}:}{\PrSa{K026}{26}ननु श्रीमद्भागवते ध्रुवस्यैव मेधीस्थानीयत्वमुक्तम्\Dn{} नैष दोषः\Dn{} यतो गोलाक्षमध्यप्रोता भूः, तदग्रप्रोते च ध्रुवतारे इति ध्रुवयोर्भुवश्च मेधीस्थानीयत्वमस्त्येवेति भावः\Dn{} ध्रुवद्वयसम्भवश्च ज्योतिश्शास्त्रे सर्वत्रैव प्रदर्शितः\Dn{} यथा सिद्धान्तशेखरे~—}
\VerseQ{\Mk{mK10.181}{463}{464}{0}{0}Brahmā brought forth the circle of the stars that lie between the two poles, turning forever like a waterwheel, together with the planets, which stood one above another between Pūṣan’s star and that of the Aśvins. \Src{\emph{Siddhāntaśekhara}}}{“ध्रुवद्वयीमध्यगतारकाश्रितं चलद् भचक्रं जलयन्त्रवत् सदा\Dn{}\\ विधिः ससर्जानलपौष्णमध्यगैर्ग्रहैः सहोपर्युपरि व्यवस्थितैः\DDn{}”}
\Row{The authors of astronomy disagree about the numbers of revolutions and the like, and about how long the times of the Manus and the cycles are. They do not disagree in that way about the order of the orbits and the rest, or about the shapes and natures of the Earth and the other bodies. It is in the Purāṇas alone that there is disagreement on those points. Śrīpati has that in mind when he says:}{इति\Dn{} यथा भगणादिसंख्यासु मन्वन्तरयुगपरिमाणे च विप्रतिपत्तिः, न तथा कक्ष्याक्रमादौ भूम्याद्याकारस्वभावयोश्च ज्योतिश्शास्त्रकर्तॄणां विप्रतिपत्तिः\Dn{} पुराणेष्वेव हि तत्र परस्परं विप्रतिपत्तिरित्यभिप्रेत्याह श्रीपतिः~—}
\VerseQ{Some say that the honored Earth, the bearer of all, is like the face of a mirror. Some say she is like a tortoise’s back, some that she is shaped like a lotus. We take her to be like the flower head of a kadamba tree, for all around she is covered with living things, those that live in the water and those that live on land.}{“आदर्शोदरसन्निभा भगवती विश्वम्भरा कीर्तिता\\ कैश्चित् कैश्चन कूर्मपृष्ठसदृशी कैश्चित् सरोजाकृतिः\Dn{}\\ अस्माकं तु कदम्बवृक्षकुसुमग्रन्थेः समा सम्मता\\ सर्वत्रासुमतां च येन निचिता तोयस्थलस्थायिनाम्\DDn{}”}
\Row{\Mk{mK10.186}{465}{465}{0}{0}What astronomy teaches about the Earth’s size and shape and the rest rests on means of knowledge such as perception, inference, and what the facts compel us to suppose. When the Purāṇas describe these things, their words are meant for something else. They are words of praise, and it is not their purpose to teach these things. So this view is the sounder one. It is what Śrīpati has in mind when he says:}{इति\Dn{} ज्योतिःशास्त्रप्रतिपाद्यभूपरिमाणाकारादेः प्रत्यक्षानुमानार्थापत्त्यादिप्रमाणमूलत्वात् पुराणानां तत्प्रदर्शनस्यान्यपरत्वादर्थवादत्वात् तत्र तात्पर्याभावाच्चायं पक्ष एव साधीयानित्यभिप्रेत्याह स एव~—}
\VerseQ{Lunar and solar eclipses, the risings and settings of the planets, their meetings, the elevation of the Moon’s horn, and the pattern made by the shadow: these five checks rule out both an Earth with a circumference greater than the one we have given and an Earth without end.}{“चन्द्रादित्यग्रहणमुदयास्तौ युतिश्च ग्रहाणां\\ शृङ्गोन्नामस्तुहिनमहसश्चित्रकर्म प्रभायाः\Dn{}\\ एतैरस्मादुदितपरिधेः पञ्चभिः प्रत्ययैश्च\\ प्रत्याख्याता बहुपरिधितानन्तता चेयमुर्व्याः\DDn{}}
\VerseQ{If what holds up the Earth were itself a body, why, there would have to be another to hold it up, and another beyond that, and still another. That would be a regress without end. So we must suppose that the Earth itself has the power to stay where it is.}{धर्ता धरित्र्या यदि हन्त मूर्त-\\ स्तस्यापरस्तस्य परस्ततोऽन्यः\Dn{}\\ एवं हि तेषामनवस्थितिः स्यात्\\ ततो हि कल्प्या भुव एव शक्तिः\DDn{}}
\VerseQ{Think of an iron ball held in space among great lodestones. Just like that, the Earth’s globe stands firm without a support, even as it supports everything.}{नभस्ययस्कान्तमहामणीनां\\ मध्ये स्थितो लोहगुडो यथास्ते\Dn{}\\ आधारशून्योऽपि तथैव सर्वा-\\ धारो धरित्र्या ध्रुव एव गोलः\DDn{}}
\VerseQ{\PrEn{K027}{27}Heat in the Sun and fire, cold in the Moon, hardness in stone, restlessness in the wind, fluidity in water: these are all in their nature. Just so, the Earth stays in space without any cause.}{\PrSa{K027}{27}उष्णत्वमर्कशिखिनोः शिशिरत्वमिन्दौ\\ काठिन्यमश्मनि नभस्वति चञ्चलत्वम्\Dn{}\\ नैसर्गिकी च पयसि द्रवता तथैव\\ निर्हेतुरेवमवनेः स्थितिरन्तरिक्षे\DDn{}”}
\Row{The systems all show the same order of the orbits:}{इति\Dn{} कक्ष्याक्रमश्च सिद्धान्तेष्वेकधैव प्रदर्श्यते~—}
\Row{The globe of the Earth lies inside the orbit of the stars, wrapped in the orbits of the Moon, Mercury, Venus, the Sun, Mars, Jupiter, and Saturn. The good and bad deeds of living beings have brought it into being.}{“शशिबुधसितार्ककुजगुरुशनिकक्ष्यावेष्टितो भकक्ष्यान्तः\Dn{}\\ भूगोलः सत्त्वानां शुभाशुभैः कर्मभिरुपात्तः\DDn{}” इति\DDn{} १२-१५\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pK11}{16. The rulers of the hours and of the days}{Verse 16}{The rulers of the hours and of the days}{आर्या १६}{होरेशा दिनपाश्च}
\Row{\Mk{mK11.1}{466}{467}{0}{0}The order of the orbits is also the order in which the planets rule the planetary hours and the rest. So the order makes a difference in the part of the science that deals with predictions, not just in the calculations. That is why he says:}{एतत्कक्ष्याक्रमानुसारेणैव हि कालहोराद्याधिपत्यं च ग्रहाणामिति फलभागेऽपि क्रमभेदः फलति न केवलं गणितभाग एवास्योपयोग इत्याह~—}
\VerseA{\Lat{saptaite horeśāḥ śanaiścarādyā yathākramaṃ śīghrāḥ\\\relax śīghrakramāc caturthā bhavanti sūryodayād dinapāḥ}These seven, beginning with Saturn and each faster than the one before, are the rulers of the hours. In the order of speed, every fourth of them is the ruler of a day, beginning at sunrise.}{सप्तैते होरेशाः शनैश्चराद्या यथाक्रमं शीघ्राः\Dn{}\\ शीघ्रक्रमाच्चतुर्था भवन्ति सूर्योदयाद् दिनपाः\DDn\,१६\DDn{}}
\Row{“In the order of speed” is the order for the planetary hours too. It is “every fourth” in that order that is ruler of a day. The ruler of the day is determined by the planetary hours. There are 24 planetary hours in a day and a night. Divide that by 7 and just 3 are left. So the hour after the 24th, the first hour of the following day, rightly belongs to the fourth planet in the order of speed. It is the ruler of the first planetary hour that rules the day, so the fourth planet is the ruler the next day. The same goes for the month: the ruler of the first planetary hour of the current civil month is the ruler of that month. So too for the year.}{इति\Dn{} शीघ्रक्रमः कालहोरायामपि क्रमः\Dn{} शीघ्रक्रमाच्चतुर्था एव दिनपाः\Dn{} तच्च कालहोरानुसारेणैव दिनाधिपत्यं, यतोऽहोरात्रे चतुर्विंशतिः कालहोराः, तासु सप्तभिः क्षपितासु तिस्र एवावशिष्यन्ते, ततश्चतुर्विंश्याः परायाः परेद्युरादिभूताया आधिपत्यं शीघ्रक्रमाच्चतुर्थस्यैव हि युज्यत इति आदिकालहोराधिपतेरेव दिनाधिपत्याच्चतुर्थ एव दिनाधिपतिः परेद्युः\Dn{} एवं मासाधिपत्यमपि वर्तमानसावनमासे य आद्यः कालहोराधिपः तस्यैव\Dn{} एवमब्दाधिपतिश्च\Dn{}}
\Row{That is why the \emph{Sūryasiddhānta} says:}{अत एवाह सूर्यसिद्धान्ते~—}
\VerseQ{Subtract the quotient, the omitted lunar days. You have the number of civil days elapsed at midnight in Laṅkā. From that, counting from the Sun, find the rulers of the day, the month, and the year.}{“लब्धोनरात्ररहिता लङ्कायामार्धरात्रिकः\Dn{}\\ सावनो द्युगणः सूर्याद् दिनमासाब्दपास्ततः\DDn{}}
\VerseQ{\Mk{mK11.11}{0}{0}{109}{109}Divide by 7. The remainder gives the ruler of the day, counting from the Sun. Divide by the number of days in a month and by the number in a year; multiply the respective quotients by 2 and 3, and add 1 to each.}{सप्तभिः क्षपितः शेषः सूर्याद्यो वासरेश्वरः\Dn{}\\ मासाब्ददिनसंख्याप्तौ द्वित्रिघ्नौ रूपसंयुतौ\DDn{}}
\VerseQ{Divide those by 7. The respective remainders give the rulers of the month and the year. \Src{\emph{Sūryasiddhānta} 1.51–52}}{सप्तोद्धृतावशेषौ तु विज्ञेयौ मासवर्षपौ\Dn{}”}
\Row{\PrEn{K028}{28}So he has shown how to find the number of days elapsed, how to find the mean planets, and how to find the rulers of the planetary hours and the rest. But how, one may ask, has he shown it here? No calculation is to be found here.}{इति\Dn{} एवमहर्गणानयनं ग्रहमध्यमानयनमपि कालहोराद्याधिपत्यमपि प्रदर्शितम्\Dn{} \PrSa{K028}{28}कथं तदानयनमिह प्रदर्शितम्\Dn{} अत्र न किञ्चिद् गणितकर्मोच्यमानमुपलभ्यते\Dn{}}
\Row{There is nothing wrong with that. He has given the wish, the fruit, and the measure. The mathematics to be carried over here is just what he showed in the chapter on mathematics. Everything up to this point follows from the rule of three alone. It is only when we start finding the true planets that we have to construct triangles, quadrilaterals, and other figures. So how to find the number of days elapsed and the rest has been given right here.}{नैष दोषः\Dn{} इच्छाफलप्रमाणानां प्रदर्शितत्वात्\Dn{} गणितं सर्वं पुनर्गणितपादप्रदर्शितमेवात्रातिदेश्यम्\Dn{} अत्र पुनरितः पूर्वं सर्वं त्रैराशिकमात्रेणैव सिद्धम्\Dn{} स्फुटकर्मारभ्यैव त्र्यश्रचतुरश्रादिक्षेत्रकल्पना स्यात्\Dn{} तस्मादिहोक्तमेवाहर्गणाद्यानयनम्\Dn{}}
\HeadD{Counting the days elapsed}
\Row{\Mk{mK11.23}{468}{469}{0}{0}Elapsed time comes in three kinds. The calculation of the number of days elapsed is just to bring all three together in civil time and count the civil days that have gone by. Here is how. Multiply the 72 cycles of a Manu by 6 for the six Manus, then add the 27 cycles of Manu Vaivasvata that have passed. Multiply the resulting 459 by the 12,000 years of the gods in a cycle, and add the 9,000 years of the gods of the three quarters of the 28th cycle of the four ages that have passed. Multiply by 360, and you have the number of solar years elapsed at the end of Dvāpara. Add Āryabhaṭa’s 60 times 60 years to the years counted from his epoch, and add the resulting count of Kali years to that total. You then have the solar years elapsed since the start of this day of Brahmā.}{अतीतकालस्य त्रैविध्यात् त्रिविधं कृत्स्नं सावनेनैकीकृत्यातीतसावनदिनसङ्ख्यागणनमेवाहर्गणसम्बन्धि गणितकर्म\Dn{} तच्चैवं~— षण्मनूनां द्वासप्ततियुगानि षड्भिर्गुणयित्वा तत्रैव वैवस्वतस्य मनोर्यातानि सप्तविंशतियुगानि च क्षिप्त्वा लब्धं नवेष्वब्धिमितं युगदिव्याब्दैर्द्वादशसहस्रैरभ्यस्याष्टाविंशचतुर्युगे यातपादत्रयसम्बन्धिदिव्याब्दसहस्रनवकं च संयोज्य षष्टिशतत्रयगुणनेन लब्धे द्वापरान्तयातसौराब्दगणे पुनर्भटाब्दषष्ट्यब्दषष्टिं प्रक्षिप्य लब्धं कल्यब्दगणं तत्रैव योजयेत्\Dn{} तदा कल्पादेः प्रभृति यातसौराब्दाः स्युः\Dn{}}
\Row{You cannot tell when a solar year ends, but you can tell when Phālguna ends. That is why in everyday life the elapsed months of the current year are known as Caitra and the months after it, and why some of the elapsed time is known only in lunar reckoning. In the current month, too, only civil days are known in ordinary use, so you have to find out their number. You cannot yet tell when the lunar days begin and end. You first have to find the number of days elapsed and use it to get the mean positions of the Sun, Moon, and apogee. The operations for finding their true positions and the steps that follow will give you the beginnings and ends of the lunar days.}{तत्र सौराब्दावसानस्यानवगम्यत्वात् फाल्गुनान्तस्य चावगम्यत्वात् चैत्रादय एव वर्तमाने वर्षे गता मासाश्च लोके प्रसिद्धा इत्यतीतकालस्य कियांश्चिद् भागश्चान्द्रतयैव ज्ञातः\Dn{} वर्तमानमासेऽपि सावनस्यैव प्रसिद्धत्वात् तत्सङ्ख्यैव ज्ञातव्या\Dn{} तिथीनां प्रतिपत्तिच्छेदौ नेदानीं ज्ञातुं शक्यौ, अहर्गणमानीय तेनार्कचन्द्रोच्चमध्यमानि चानीय स्फुटीकरणादिकर्मक्रमेणैव तयोः करिष्यमाणत्वात्\Dn{}}
\Row{\Mk{mK11.29}{470}{470}{110}{110}So with elapsed time in three kinds, solar, lunar, and civil, first turn its solar part into lunar time, then turn the lunar time into civil time. Multiply the elapsed years by 12 to turn them into solar months. Set down two copies of the result. Multiply one by the intercalary months in a cycle and divide by the solar months in a cycle. Add the intercalary months you get to the other copy. You then have the lunar months up to the end of Phālguna. Only by adding the part of a lunar month that has passed when the mean Sun completes its revolution, as given by the intercalary-month remainder, would you have the fruit for the whole wish. But that is no use either, because we do not know when the Sun completes its revolution. Instead of adding that fraction, we have to enter the lunar days starting from Caitra.}{तस्मात् सौरचान्द्रसावनात्मकतया त्रिविधस्यातीतकालस्य यः सौरांशस्तस्य चान्द्रीकरणं प्रथमं कार्यं, पुनश्चान्द्रस्य सावनीकरणं चेति तदर्थं यातवर्षगणं द्वादशभिर्हत्वा मासीकृतं सौरमासगणं पृथग् विन्यस्य युगाधिमासैर्गुणयित्वा युगसौरमासैर्विभज्य लब्धानधिमासान् पृथक्स्थे प्रक्षिपेत्\Dn{} तदा फाल्गुनमासावधिकाश्चान्द्रमासाः स्युः\Dn{} भानुमध्यममण्डलपरिसमाप्तिसमये यातस्य चान्द्रमासस्याधिमासशेषादानेयस्य तत्र प्रक्षेपेणैवाखिलाया इच्छायाः फलं स्यात्\Dn{} तेनापि न प्रयोजनं, यतः कदा पुनर्भानुमण्डलसमाप्तिरिति न ज्ञायत इति तत्संयोगाभावे चैत्रादितः प्रभृति तिथिविनियोगः कार्यः स्यात्\Dn{}}
\Row{\PrEn{K029}{29}Once Vaiśākha has begun, though, put down the count of solar months up to the Sun’s reaching the end of Aries. So when Caitra has passed, add 1 to the months from the elapsed years. Even then, entering the whole intercalary months gives you only the count up to the end of a new moon that has passed before that point. But there may be a doubt about which was the last new moon to end before the mean Sun crossed into the next sign. Was it the one near the crossing or the one before that? If the intercalary-month remainder is large, it is the earlier one. Count the days from there. If the remainder is small, the lunar-month count you have ends with the new moon near the crossing. In that case add only the days after that. That settles the doubt. From then on, for the new moons of the current year, add one month fewer: one month is already included in the intercalary months you found by the rule of three, so you have added it in adding those.}{यदा पुनर्वैशाखमास आरब्धः तदा भानोर्मेषान्तप्राप्तिपर्यन्तः सौरमासगणः स्थापनीय इति चैत्रे मासे गते याताब्दमासेष्वेको योज्यः\Dn{} \PrSa{K029}{29}तत्रापि ततः प्राग्यातामावास्यान्तावधिका एव पूर्णाधिमासविनियोगे लभ्यन्ते\Dn{} तत्र यदा पुनः सन्देहः स्यात् तद्भानुमध्यमसंक्रमात् प्राग् यातेष्वमावास्यान्तेषु चरमः कः तत्समीपवर्ती वा ततः प्राक्तनो वेति, तत्र यदाधिमासशेषस्य महत्त्व तदा प्राक्तन एवेति ततःप्रभृति दिनविनियोगः कार्यः\Dn{} यदा पुनरधिमासशेषोऽल्प एव स्यात् तदा तत्समीपवर्त्यमावास्यान्तावधिकचान्द्रमासगणो लब्ध इति तदुपरितनदिनान्येव योज्यानीति सन्देहच्छेदः\Dn{} ततः प्रभृत्यैषमस्त्यामावास्यास्वेकहीना एव मासा योज्याः, एकस्य त्रैराशिकानीताधिमासेष्वन्तर्भावात् तद्योजनेनैव तस्यापि युक्तत्वात्\Dn{}}
\Row{\Mk{mK11.38}{0}{0}{111}{111}Once you have added the intercalary months this way, turn the months into days, add the days elapsed in the current month, and set the result down in two places. Multiply one copy by the omitted lunar days in a cycle and divide by the lunar days in a cycle. Subtract the omitted lunar days you get from the other copy. What remains is the number of days elapsed. If on a given day the remainder from finding the omitted lunar days is very small, put in one more elapsed day. For on that day the count of omitted lunar days is one higher than on the previous day. Otherwise, after the subtraction, the number of days elapsed would be the same on both days. That cannot be right: the number of days elapsed has to go up by one every day. To prevent that, put in one more day. That way the month count goes up by one each month and the day count by one each day. Two successive counts neither stay the same nor differ by two.}{एवमधिमासयुक्त्यां दिनीकृत्य वर्तमानमासगतयातदिनानि योजयित्वा पृथग् विन्यस्य युगावमैर्हत्वा युगचान्द्रवासरैर्विभज्य लब्धानवमान् पृथक्स्थेभ्यः शोधयेत्\Dn{} तत्र शेषोऽहर्गणः\Dn{} तत्रापि यस्मिन्नहन्यवमशेषस्याल्पीयस्त्वं तदा यातदिनान्येकाधिकानि योज्यानि, यातावमानां तद्दिन एकाधिक्यात् पूर्वदिनावमात्\Dn{} इतरथा तत्त्यागे उभयोर्दिनयोस्तुल्य एवाहर्गणः स्यात्\Dn{} तन्न युक्तं, प्रतिदिनमेकाधिकेन भाव्यत्वादहर्गणेन\Dn{} तस्मात् तत्त्यागाय एकाधिकानि दिनानि योज्यानि\Dn{} एवं सति प्रतिमासं मासगणस्य प्रतिदिनं दिनगणस्य च एकाधिक्यमेव स्यात्, न पुनर्निरन्तरयोस्तुल्यत्वं द्व्यधिकत्वं वा स्यात्\Dn{}}
\Row{That is what you have to watch for when finding the number of days elapsed. It could also be that the lunar-day and omitted-day counts for a cycle are rough. In any case, as long as the number of days elapsed goes up by one every day, there is nothing wrong.}{एतदेवाहर्गणानयने निरूप्यम्\Dn{} युगचान्द्रावमदिनानां स्थूलत्वं वा स्यात्\Dn{} सर्वथाप्यहर्गणस्य प्रतिदिनमेकाधिक्ये न कश्चिद् दोषः\Dn{}}
\HeadD{Which weekday comes first}
\Row{With the day count found this way, count the weekdays from Thursday. But doesn’t he also say, “At Laṅkā, from the rising of the Sun in Aries on a Wednesday”? That start on a Wednesday cannot be for the Kali day count, you might say. The words “the Bhārata Thursday” put the end of Dvāpara on a Thursday, so the Kali day count has to begin on a Friday. What is said there to start on a Wednesday is the day count of the present cycle of the four ages. Only on that reading does the last day of Dvāpara come out as a Thursday as well.}{एवमानीतेऽहर्गणे गुर्वादिरेव वारो ज्ञेयः\Dn{} ननु ‘बुधाह्न्यजार्कोदयाच्च लङ्कायामि’ति बुधवारादित्वमप्युक्तम्\Dn{} तच्च बुधवारादित्वं न कल्यहर्गणस्य, भारताद् गुरुदिवसादिति द्वापरान्तस्य गुरुदिवसस्योक्तेः कल्यहर्गणस्य शुक्रवारादित्वमेव युज्यत इति चेत्\Dn{} बुधवारादित्वं वर्तमानचतुर्युगाहर्गणस्यैव तत्रोक्तम्\Dn{} एवं सत्येव द्वापरचरमदिनस्य गुरुवारत्वमपि युज्यते\Dn{}}
\Row{\PrEn{K030}{30}\Mk{mK11.53}{471}{474}{0}{0}Here is how. Take Haradatta’s method, “Multiply the length of the cycle by \emph{bha}.” For the period that fits 7,500 times into the cycle’s civil days, divide its day count by 7. The remainder is 4 days. The 750,000 Sun–Earth periods that make up a quarter of the cycle leave 6 when divided by 7. Take that 6 four times and you get 24. Divide that by 7 and you have 3 left for one quarter of the cycle. To get three quarters, multiply it by 3, giving 9. That leaves 2 on division by 7. Only if you count from Wednesday does that make the end of Dvāpara a Thursday. So it is the very first day of Kṛta that was Mercury’s day, a Wednesday. By the same reasoning, the days in the 459 cycles since the beginning of this day of Brahmā, together with the three quarters, leave 1 on division by 7. So it is by counting from Jupiter’s day, Thursday, that Jupiter comes to rule the last day of Dvāpara. The day count from the beginning of this day of Brahmā rightly begins on a Thursday.}{तद्यथा~— ‘युगमाने हते भेने’ति हरदत्तोक्तनीत्या युगभूदिनखद्वयेषुशैलांकयुगाहस्य सप्तहृतावशिष्टं दिनचतुष्टयम्\Dn{} तथा तत्पादभवानां रविभूयुगानां पञ्चशैलायुतसङ्ख्यानां सप्तावशेषस्य षट्कस्य चतुर्गुणने या चतुर्विंशतिस्तत्सप्तकशेषस्य त्रिकस्य युगाङ्घ्रिसम्बन्धिनः पादत्रयभवत्वाय त्रिगुणेन नव लब्धाः, तत्सप्तकशिष्टं द्वयं, तस्य द्वापरान्ते गुरुवारत्वं बुधप्रभृति गणनयैव स्यात्\Dn{} \PrSa{K030}{30}तस्मात् कृतादिदिन एव बुधस्य वारः\Dn{} अनेनैव न्यायेन कल्पादेरतीतयुगगणस्य पादत्रयसहितस्य नवेष्वब्धिमितस्य सप्तावशिष्टस्यैकत्वाद् गुर्वादिगणनयैव द्वापरान्तिमदिने गुरोराधिपत्यं सम्भवतीति गुरुवारादित्वमेव कल्पाद्यहर्गणस्य युज्यते\Dn{}}
\Row{This operation for finding the number of days elapsed, all the way through finding the ruler of the year, is shown plainly in the \emph{Sūryasiddhānta}:}{एतदहर्गणानयनं कर्माब्दाधिपावगमनान्तं सूर्यसिद्धान्ते विस्पष्टं प्रदर्शितं~—}
\VerseQ{\Mk{mK11.58}{475}{475}{0}{0}Put together the time of the six Manus, their junctions, and the junction at the start of this day of Brahmā. Add the elapsed time of Manu Vaivasvata as well.}{“षण्मनूनां च संपिण्ड्य कालं तत्सन्धिभिः सह\Dn{}\\ कल्पादिसन्धिना सार्धं वैवस्वतमनोस्तथा\DDn{}}
\VerseQ{\Mk{mK11.59}{476}{476}{0}{0}In his time, 27 cycles have passed, and so has the present Kṛta age. Subtract from that total the time it took to bring the world forth, given earlier in years of the gods.}{युगानां त्रिघनं यातं तथा कृतयुगं त्विदम्\Dn{}\\ प्रोज्झ्य सृष्टेस्ततः कालं पूर्वोक्तं दिव्यसङ्ख्यया\DDn{}}
\VerseQ{\Mk{mK11.60}{477}{477}{0}{0}In solar years, the time elapsed at the end of Kṛta is 1,\allowbreak{}953,\allowbreak{}720,\allowbreak{}000.}{सूर्याब्दसङ्ख्यया ज्ञेयाः कृतस्यान्ते गता अमी\Dn{}\\ खचतुष्कयमाद्र्यग्निशरनन्दनिशाकराः\DDn{}}
\VerseQ{\Mk{mK11.61}{478}{478}{0}{0}Add the number of years elapsed since then. Turn them into months and add the months elapsed since the bright half of Caitra.}{अत ऊर्ध्वममी युक्ता गतकालाब्दसङ्ख्यया\Dn{}\\ मासीकृता युता मासैर्मधुशुक्लादिभिर्गतैः\DDn{}}
\VerseQ{Set the result down twice. Multiply one copy by the intercalary months and divide by the solar months. Add the resulting intercalary months to the other copy, turn those months into days, and add the elapsed days.}{पृथक्स्थास्तेऽधिमासघ्नाः सूर्यमासविभाजिताः\Dn{}\\ लब्धाधिमासकैर्युक्ता दिनीकृत्य दिनान्विताः\DDn{}}
\VerseQ{Set the result down twice. Multiply one copy by the omitted lunar days and divide by the lunar days. Subtract the omitted lunar days you get from the other copy. The result is for midnight at Laṅkā.}{द्विष्ठास्तिथिक्षयाभ्यस्ताश्चान्द्रवासरभाजिताः\Dn{}\\ लब्धोनरात्ररहिता लङ्कायामार्धरात्रिकः\DDn{}}
\VerseQ{This is the number of civil days elapsed. From that, counting from the Sun, find the rulers of the day, the month, and the year. Divide by 7. The remainder gives the ruler of the day, counting from the Sun.}{सावनो द्युगणः सूर्याद् दिनमासाब्दपास्ततः\Dn{}\\ सप्तभिः क्षपितः शेषः सूर्याद्यो वासरेश्वरः\DDn{}}
\VerseQ{Divide by the number of days in a month and by the number in a year. Multiply the respective quotients by 2 and 3, add 1 to each, and divide each by 7. The remainders give the rulers of the month and the year. \Src{\emph{Sūryasiddhānta} 1.45–52}}{मासाब्ददिनसङ्ख्याप्तौ द्वित्रिघ्नौ रूपसंयुतौ\Dn{}\\ सप्तोद्धृतावशेषौ तु विज्ञेयौ मासवर्षपौ\DDn{}”}
\HeadD{Different starts, the same sky}
\Row{Here too the number of days elapsed is reckoned at midnight. To show that there is no fixed point at which the weekday has to begin, Varāhamihira says:}{इति\Dn{} अत्र पक्षेऽप्यार्धरात्रिक एवाहर्गणः\Dn{} अत उक्तं वराहमिहिरेण वारप्रवृत्तेर्निश्चयाभावं प्रतिपिपादयिषता~—}
\VerseQ{Āryabhaṭa said the day begins at midnight at Laṅkā. Then the same man said it begins at sunrise at Laṅkā. \Src{\emph{Pañcasiddhāntikā} 15.20}}{“लङ्कार्धरात्रसमयाद् दिनप्रवृत्तिं जगाद चार्यभटः\Dn{}\\ भूयः स एव चार्कोदयात् प्रभृत्याह लङ्कायाम्\DDn{}”}
\Row{In his own country of Avanti, the custom at the time was to begin the weekday at sunset. But there is neither testimony from someone whose word can be relied on nor any reasoning to support that practice either:}{इति\Dn{} या पुनस्तदा स्वकीयेऽवन्तिविषयेऽस्तमयात् प्रभृति प्रसिद्धा वारप्रवृत्तिः, तत्रापि नाप्तवाक्यं न च युक्तिः काचिदप्यस्ति\Dn{}}
\VerseQ{\PrEn{K031}{31}The masters say this is right when it agrees with the true ends of the lunar days.}{\PrSa{K031}{31}“स्फुटतिथिविच्छेदसमं युक्तमिदं प्राहुराचार्याः\DDn{}”}
\Row{The point of this half verse is that the different systems do not lose their authority just because they give different starts to the weekday, different revolution counts, and so on. Vyāsa too has in mind that the great can contradict one another without being at fault:}{इति तत्तत्सिद्धान्तेषु वारप्रवृत्तेः भगणादीनां च नानाप्रतिपादनेन नाप्रामाण्यं तेषामित्यस्यार्धस्याभिप्रायः\Dn{} महतां परस्परविरुद्धस्याभिधानं न दुष्टमित्यभिप्रेत्याह व्यासोऽपि—}
\VerseQ{All of it is sound, because there is a reason for it. What could be amiss in what people who know say? \Src{\emph{Bhāgavatapurāṇa} 11.22.25}}{“सर्वं न्याय्यं युक्तिमत्त्वाद् विदुषां किमशोभनम्\Dn{}”}
\Row{So here too, as long as there is agreement about the beginnings and ends of the lunar days and the like, there is nothing wrong. Agreement means that the results are the same even when the ways of calculating differ. So when you devise particular numbers by your own judgment, what you have to look for is agreement among them. Only what you are trying to get is fixed, not the ways of getting it:}{इति\Dn{} एवमत्रापि तिथ्यादिप्रतिपत्तिच्छेदसंवादे सति न दोषः\Dn{} संवादश्च गणनस्य प्रकारभेदेऽपि फलसाम्यं स्यादिति स्वमनीषया कल्प्यमानानां सङ्ख्याविशेषाणां मिथः संवाद एवान्वेषणीयः\Dn{} उपेयस्यैव नियमः नोपायानाम्\Dn{}}
\VerseQ{What you take up and must afterwards let go is what people call a means. No fixed rule about the means has to hold. \Src{\emph{Vākyapadīya} 2.38}}{“उपादेया न ये हेयास्तानुपायान् प्रचक्षते\Dn{}\\ उपायानां च नियमो नावश्यमवतिष्ठते\DDn{}”}
\Row{The \emph{Prakīrṇaka} too says that the means are not fixed. So what Varāhamihira means is that differences in when the weekday begins are no fault, as long as eclipses, meetings of planets, and the like agree with what you see. Varāhamihira takes a number of āryā verses to give the various starts to the weekday that different people proposed. Śrīpati gets it into a single mandākrāntā verse:}{इत्युपायानामनियमः प्रकीर्णकेऽप्युक्तः\Dn{} तस्माद् वारप्रवृत्तिभेदेऽपि ग्रहणग्रहयोगादिषु दृक्संवादे सति न दोष इति वराहमिहिरस्याभिप्रायः\Dn{} बहूनां नानावारप्रवृत्त्यभिधानं वराहमिहिरेण बह्वीभिरार्याभिरुक्तम्, एकयैव मन्दाक्रान्तया श्रीपतिनाभाणि~—}
\VerseQ{\Mk{mK11.84}{479}{481}{0}{0}Some start the weekday at sunrise, others at midday, and still others when the Sun is half set. The Yavana king starts it 10 muhūrtas into the night, while Lāṭadeva in his own treatise puts the start at midnight. \Src{\emph{Siddhāntaśekhara}}}{“केचिद् वारं सवितुरुदयादाहुरन्ये दिनार्धाद्\\ भानोरर्धास्तमयसमयादूचिरे केचिदेवम्\Dn{}\\ वारस्यादिं यवननृपतिर्दिङ्मुहूर्तान्निशायां\\ लाटाचार्यः कथयति पुनश्चार्धरात्रे स्वतन्त्रे\DDn{}”}
\Row{Finding the mean planets follows from the rule of three in just the same way. There is no intricate reasoning to bring in, so there is no need to spell it out. You can do it from the number of days elapsed, the number of risings of the planet you want, the revolutions it has made, any one of the lunar, solar, or other measures, or the corresponding nāḍikās or minutes. They are all connected by fixed relations, so you can take whichever one you know first as a sign and infer the others from it.}{इति\Dn{} मध्यमानयनमपि त्रैराशिकसूत्रेणैवं सिद्धम्\Dn{} दुरवगाहतर्कानुग्राह्यत्वाभावाद् न वक्तव्यम्\Dn{} तत्राहर्गणेन वा इष्टग्रहोदयैर्वा तत्तद्यातभगणेन वा चान्द्रसौरादिष्वन्यतमेन मानेन वा तत्तन्नाडिकाभिर्वा कलाभिर्वा कर्तुं शक्यं, सर्वेषां मिथो नियमसद्भावात्, प्रथमतो ज्ञातेन केनचिदपि लिङ्गभूतेनेतरेषामनुमेयत्वात्\DDn\,१६\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pK12}{17\9040\02321. Eccentric circles and circles of high and low}{Verses 17–21}{Eccentric circles and circles of high and low}{आर्याः १७–२१}{प्रतिमण्डलोच्चनीचवृत्तानि}
\Row{Let us leave that there. It is time now to explain the five āryā verses that set out the reasoning for finding the true positions:}{अतस्ततो विरम्यावसरप्राप्तं स्फुटयुक्तिप्रदर्शनपरमार्यापञ्चकं व्याख्यायते~—}
\VerseA{\Lat{kakṣyāpratimaṇḍalagā bhramanti sarve grahāḥ svacāreṇa\\\relax mandoccād anulomaṃ pratilomaṃ caiva śīghroccāt}All the planets go around on the eccentric circles of their orbits, each at its own pace, forward from the slow apogee and backward from the fast apogee.}{कक्ष्याप्रतिमण्डलगा भ्रमन्ति सर्वे ग्रहाः स्वचारेण\Dn{}\\ मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चात्\DDn\,१७\DDn{}}
\VerseA{\Lat{kakṣyāmaṇḍalatulyaṃ svaṃ svaṃ pratimaṇḍalaṃ bhavaty eṣām\\\relax pratimaṇḍalasya madhyaṃ ghanabhūmadhyād atikrāntam}\PrEn{K032}{32}Each of them has its own eccentric circle, as large as the orbit circle. The center of the eccentric circle lies away from the center of the solid Earth.}{\PrSa{K032}{32}कक्ष्यामण्डलतुल्यं स्वं स्वं प्रतिमण्डलं भवत्येषाम्\Dn{}\\ प्रतिमण्डलस्य मध्यं घनभूमध्यादतिक्रान्तम्\DDn\,१८\DDn{}}
\VerseA{\Lat{pratimaṇḍalabhūvivaraṃ vyāsārdhaṃ svoccanīcavṛttasya\\\relax vṛttaparidhau grahās te madhyamacāraṃ bhramanty eva}The distance between the eccentric circle and the Earth is the radius of the planet’s own circle of high and low. On the circumference of the circle the planets go around with their mean motion.}{प्रतिमण्डलभूविवरं व्यासार्धं स्वोच्चनीचवृत्तस्य\Dn{}\\ वृत्तपरिधौ ग्रहास्ते मध्यमचारं भ्रमन्त्येव\DDn\,१९\DDn{}}
\VerseA{\Lat{yaḥ śīghragatiḥ svoccāt pratilomagatiḥ svavṛttakakṣyāyām\\\relax anulomagatir vṛtte mandagatir yo graho bhramati}A planet that is faster than its own apogee goes backward on its own circle in the orbit. A planet that is slower goes around forward on the circle.}{यः शीघ्रगतिः स्वोच्चात् प्रतिलोमगतिः स्ववृत्तकक्ष्यायाम्\Dn{}\\ अनुलोमगतिर्वृत्ते मन्दगतिर्यो ग्रहो भ्रमति\DDn\,२०\DDn{}}
\VerseA{\Lat{anulomagāni mandāc chīghrāt pratilomagāni vṛttāni\\\relax kakṣyāmaṇḍalalagnasvavṛttamadhye graho madhyaḥ}From the slow apogee the circles go forward, from the fast apogee they go backward. The mean planet is in the middle of its own circle, which is fixed to the orbit circle.}{अनुलोमगानि मन्दाच्छीघ्रात् प्रतिलोमगानि वृत्तानि\Dn{}\\ कक्ष्यामण्डललग्नस्ववृत्तमध्ये ग्रहो मध्यः\DDn\,२१\DDn{}}
\Row{In five half-verses he gives the proof of the procedure we already have for finding the true position. In the other five he shows a different geometrical construction. It is meant to avoid the roughness that comes in when you turn a Sine into its arc and in similar operations, and to make the calculation easier.}{इति\Dn{} तत्र पञ्चभिरार्यार्धैर्यथाप्राप्तस्य स्फुटकर्मण उपपत्तिं दर्शयति\Dn{} इतरैः पञ्चभिः क्षेत्रकल्पनान्तरं प्रदर्श्यते\Dn{} चापीकरणादिना जायमानस्य स्थौल्यस्य परिहरणार्थं क्रियालाघवाय च तत्कल्पना\Dn{}}
\Row{The \emph{kakṣyāpratimaṇḍala} is the eccentric circle belonging to an orbit. The planets follow that path, hence \emph{kakṣyāpratimaṇḍalagāḥ}, “on the eccentric circles of their orbits.” “Go around” means that they follow a circular path; they do not go eastward with the Earth for their stake. It is only for the westward rotation that the Earth serves as the stake, not for the motion through the signs. “Each at its own pace” means at its own mean motion, which differs from planet to planet, is in proportion to the size of its eccentric circle, and is found by the rule of three.}{कक्ष्यायाः प्रतिमण्डलं कक्ष्याप्रतिमण्डलं तेन मार्गेण गच्छन्तीति कक्ष्याप्रतिमण्डलगाः\Dn{} भ्रमन्ति वृत्ताकारेण पर्यटन्ति, नपुनर्भुवं मेधीकृत्य प्राङ्मुखा गच्छन्ति\Dn{} प्रत्यग्भ्रमणापेक्षयैव मेधीभूतत्वं भुवः, नपुना राश्यभिमुखचलनापेक्षया\Dn{} स्वचारेण प्रतिमण्डलपरिमाणानुरूपं नानाभूतया त्रैराशिकानीतया स्वस्वमध्यगत्येति यावत्\Dn{}}
\Row{\Mk{mK12.15}{482}{482}{0}{0}What is this thing called the apogee, then, and how is it used to find the true position? And so he says, “forward from the slow apogee and backward from the fast apogee.” Of all the points on a planet’s own eccentric circle, the one farthest from the Earth is its apogee. That point is not fixed either; it is always moving. The mean planet and the mean apogee meet when their signs, degrees, and so on are the same. After the planet meets its slow apogee, it draws away to the east. Though both move east, the planet is faster, so the distance grows little by little in proportion to the corresponding Sine. That is the base Sine, the distance between the line of high and low and the planet.}{किं पुनरुच्चसंज्ञं वस्तु, कथं वा तस्य स्फुटीकरण उपयोग इत्यत आह~— मन्दोच्चादनुलोमं प्रतिलोमं चैव शीघ्रोच्चाद् इति\Dn{} स्वस्वप्रतिमण्डलावयवेषु यस्यांशस्य भुवोऽतिविप्रकृष्टत्वं स एव हि तस्योच्चप्रदेशः\Dn{} तस्यापि न स्थिरत्वं सदा गच्छत्येवेति\Dn{} यदा ग्रहमध्यमस्योच्चमध्यमस्य च राश्यादिसाम्यं तदा हि तयोर्योगः\Dn{} तत्र मन्दोच्चग्रहयोर्योगात् प्रभृति प्राग्दिश्येव ग्रहस्य विप्रकर्षः स्यात्\Dn{} उभयोः प्राग्गतित्वेऽपि ग्रहस्य वेगाधिक्यात् क्रमेण विप्रकर्षः स्यात् तज्जीवानुरूपम्\Dn{} उच्चनीचरेखाया ग्रहस्य च सा हि भुजाज्या\Dn{}}
\Row{\PrEn{K033}{33}The distance from the planet to the line of high and low is greatest when it is three signs from apogee or perigee. In the second quadrant it gradually comes closer again, its distance diminishing in step with the Versed Sine. At the end of the second quadrant, when it meets the perigee, the distance goes to zero. From there it draws away little by little on the other side of the perigee line until the end of the third quadrant, after which the distance goes down again in reverse order. At the end of the fourth quadrant it climbs back to its own apogee. The planet will already have completed a revolution before then, because the slow apogee itself moves, and moves east.}{ग्रहोच्चनीचरेखयोः परमो विप्रकर्षश्चोच्चनीचाच्च राशित्रयान्तरिते ग्रहे स्याद्, इति द्वितीये पदे क्रमेण सन्निकर्षः, विप्रकर्षस्य पुनरुत्क्रमज्यानुसारेण क्रमेण ह्रासात्\Dn{} स च विप्रकर्षो द्वितीयपदान्तेनीचयोगे शून्यतां च प्राप्नुयात्\Dn{} ततः प्रभृति क्रमेण नीचरेखाया अन्यपार्श्वे विप्रकर्षः, यावत्तृतीयपदान्तं पुनरुत्क्रमेण ह्रासात्\Dn{} \PrSa{K033}{33}चतुर्थपदान्ते स्वोच्चमधिरोहति\Dn{} ततः प्रागेव ग्रहस्य भगणपूर्तिः स्यात्, मन्दोच्चस्यापि गतिमत्त्वात् प्राग्गतित्वाच्च\Dn{}}
\Row{With the fast apogee it is the other way around. Once the planet reaches apogee, it falls behind the apogee, not ahead of it. That is, though the planet goes forward relative to the signs beginning with Aries, if you keep your eye on the apogee, it looks as though the planet goes around backward.}{शीघ्रोच्चात् पुनर्व्यत्ययेन\Dn{} उच्चप्राप्त्यनन्तरम् उच्चस्य पृष्ठ एव ग्रहः, न पुनरग्रतः\Dn{} यद्यपि मेषादिराश्यपेक्षया अनुलोममेव ग्रहो गच्छति, तथाप्युच्चाहितदृष्टेः प्रतिलोमं भ्रमतीति प्रतिभातीत्यर्थः\Dn{}}
\HeadD{The two circles and their centers}
\Row{Both circles are the same size, the orbit circle and the eccentric circle. Where are they situated, then? And so he says, “The center of the eccentric circle lies away from the center of the solid Earth.” That tells you that the center of the orbit circle is at the very center of the solid Earth. How far apart are the center of the orbit circle and the center of the eccentric circle? And so he says, “The distance between the eccentric circle and the Earth is the radius of the planet’s own circle of high and low.” That is one way to set it up: the distance between the two centers is just the radius of the planet’s own circle of high and low.}{उभयमपि तुल्यं मण्डलं कक्ष्यामण्डलं प्रतिमण्डलं च\Dn{} क्व पुनस्तयोरवस्थानमित्यत आह~— ‘प्रतिमण्डलस्य मध्यं घनभूमध्यादतिक्रान्तम्’ इति\Dn{} अत एव कक्ष्यामण्डलस्य मध्यं घनभूमध्य एवेत्युक्तं भवति\Dn{} कियत् पुनः कक्ष्यामण्डलमध्यस्य प्रतिमण्डलमध्यस्य च विवरमित्याकाङ्क्षायामाह—‘प्रतिमण्डलभूविवरं व्यासार्धं स्वोच्चनीचवृत्तस्य’\Dn{} स्वोच्चनीचवृत्तव्यासार्धमेव तयोर्विवरमित्येका विधा\Dn{}}
\Row{How then does this construction show how to find the true position? It is the center of the orbit circle that lies at the center of the sphere of the stars, not the center of the eccentric circle. And it is on the eccentric circle that the planet goes around. It is that very motion that you work out from the revolution counts by the rule of three. That the center of the eccentric circle lies on the circumference of the planet’s own circle of high and low follows from what he said: it is one such radius away from the center of the Earth. The apogee moves, but the offset is always that radius, so we can take the circle of high and low to have the same center as the sphere of the stars. That the apogee moves follows from this:}{कथं पुनरनया कल्पनया स्फुटकर्म स्फुरति\Dn{} कक्ष्यामण्डलमध्यमेव भगोलमध्यस्थं न पुनः प्रतिमण्डलमध्यम्\Dn{} प्रतिमण्डल एव ग्रहश्च भ्रमति\Dn{} तद्भ्रमणमेव च भगणैस्त्रैराशिकेनानीयते\Dn{} स्वोच्चनीचवृत्तपरिधौ प्रतिमण्डलस्य मध्यं वर्तत इत्येतच्च भूमध्यात् तद्व्यासार्धान्तरितत्वोक्तेरेव सिद्धम्\Dn{} उच्चस्य गतिमत्त्वात् सर्वदैव तद्व्यासार्धान्तरितत्वाच्च भगोलमध्यसमाननाभिकमुच्चनीचवृत्तं कल्पयितुं शक्यम्\Dn{} गतिमत्त्वं च~—}
\VerseQ{\Mk{mK12.42}{483}{488}{0}{0}The ascending nodes have advanced so many degrees. The slow apogees of the Sun and of those planets have likewise advanced 78, 210, 90, 118, 180, and 236 degrees. \Src{\emph{Āryabhaṭīya} 1.9}}{“गत्वांशकान् प्रथमपाताः\Dn{}\\ सवितुरमीषां च तथा द्वा ञखि सा ह्दा ह्ल्य खिच्य मन्दोच्चम्\DDn{}”}
\Row{The very word “likewise” here establishes that the slow apogees of the Sun and the star-planets move too. Their motion is well known from other treatises as well, which give their revolution counts and use them to calculate their positions. So once you know, whether by calculation or by testing, in which sign, which degree, or which minute the slow apogee lies, you know that its position is just the sign, degree, and so on that it has reached on the sphere of the stars. The apogee point of the eccentric circle lies in that direction, and the center of that circle is on the same line.}{इत्यत्र तथाग्रहणादेव सवितृताराग्रहाणां मन्दोच्चस्यापि सिद्धम्\Dn{} शास्त्रान्तरे च भगणपाठात् तैरानीयमानत्वाच्च तेषां गतिः प्रसिद्धैव\Dn{} तस्माद् गणितानीतं वा परीक्ष्य प्रदर्शितं वा तन्मन्दोच्चं कस्मिन् राशौ कतिथे त्रिंशांशे कलायां वा इति ज्ञाते सति तद्दिशि प्रतिमण्डलस्योच्चप्रदेशावस्थितेस्तन्मध्यस्यापि तत्सूत्रगतत्वात् तेन भुक्तं भगोलराश्यादिकमेव तदुच्चमित्यवगम्यते\Dn{}}
\Row{So when the planet is at the apogee point of the eccentric circle, the mean position found by the rule of three is itself the true position. The same goes for the mean planet at perigee. But when it is three signs away from either, there is a large difference between mean and true. What we call the true position is the sign, degree, and so on corresponding to the minute in which the planet stands on the sphere of the stars, counting from Aries.}{तस्मात् प्रतिमण्डलवृत्तोच्चप्रदेशस्थे ग्रहे त्रैराशिकानीतो मध्यम एव स्फुटः\Dn{} एवं मध्यमस्य नीचसाम्येऽपि\Dn{} ताभ्यां त्रिराश्यन्तरितत्वे पुनर्मध्यमस्फुटयोर्महान् भेदः स्यात्\Dn{} भगोले यस्यां कलायां स वर्तते सा मेषादेः प्रभृति यावतिथी तत्कलासम्बन्धि राश्यादिकं हि स्फुटमुच्यते\Dn{}}
\Row{\PrEn{K034}{34}At that point the planet lies above the side of the sphere of the stars, in the direction of the apogee, by the radius of the circle of high and low. So the true position falls short of three full signs from the apogee line. The planet is that radius away from the side of the sphere, and only at the side itself are three full signs from the apogee point complete. The mean position, though, is a full three signs from apogee, since it is halfway between the apogee and perigee of the eccentric circle. The point occupied by the planet is a full three signs along the eccentric circle from its apogee point. Add those three signs to the apogee, and that is what counts as the mean position at the time. So the true position is smaller then. Since the point occupied by the planet is less than three signs from the apogee line on the sphere of the stars, add only that much to the apogee to get the true position, not three signs. On the other side, too, the true position is closer to the apogee than the mean position is.}{\PrSa{K034}{34}तदानीं ग्रहस्योच्चापेक्षया भगोलपार्श्वादुच्चनीचवृत्तव्यासार्धेनोर्ध्वगतत्वात् स्फुटस्योच्चरेखायाः प्रभृति राशित्रयं न पूर्णम्\Dn{} ग्रहस्य ततस्तद्व्यासार्धान्तरितत्वाद् उच्चप्रदेशात् पार्श्व एव हि राशित्रयं पूर्यते\Dn{} मध्यमस्य पूर्णं च राशित्रयम्, उच्चदेशात् प्रतिमण्डलोच्चनीचयोर्मध्यगतत्वात्तस्य\Dn{} प्रतिमण्डलोच्चप्रदेशात् प्रभृति ग्रहाधिष्ठितप्रदेशस्य यत् पूर्णं राशित्रयं तस्य राशित्रयस्योच्चस्य च योगस्तदानीं मध्यमः सङ्ख्यातः\Dn{} ततोऽल्पमेव हि तदानीं स्फुटम्\Dn{} भगोलगतोच्चरेखामार्गाद् ग्रहाधिष्ठितप्रदेशस्य राशित्रयान्न्यूनत्वादुच्चे तावदेव क्षेप्यं स्फुटसिद्ध्यर्थं न राशित्रयम्\Dn{} एवमन्यपार्श्वेऽपि मध्यमादुच्चासन्नत्वमेव स्फुटस्य\Dn{}}
\Row{\Mk{mK12.57}{489}{489}{0}{0}Now it is the mean position that the rule of three gives you, and that is on the eccentric circle. For that is where the planet goes: however many of the circle’s 21,600 parts the planet has covered, it has covered exactly that many mean minutes. Even there, the mean position must be measured in the eccentric circle’s own equal minutes, not in minutes of the circle of the stars marked off on it. Those are not the same size as one another, so the rule of three cannot give the position in them. The only motion of the planet you can find by the rule of three, then, is the motion measured by the equal spaces between spokes radiating from the center of the eccentric circle. So that is exactly how the mean position found by the rule of three is measured, since the planets always go around their own eccentric circles at equal speeds in yojanas. And since that alone can be found by the rule of three, it does not tell you how many minutes the planet has covered on the circle of the stars. To find that out you have to do something else. That is what we call the eccentric-circle procedure for finding the true position.}{मध्यममेव च त्रैराशिकेनानीतं, तच्च प्रतिमण्डलगतम्\Dn{} यतस्तत्रैव ग्रहो गच्छति, ततस्तस्य खखषड्घनांशा यावन्तो ग्रहेण भुक्तास्तावत्य एव मध्यमकलाः\Dn{} तत्रापि तुल्यपरिमाणाभिरेव तत्कलाभिर्मध्यमं मेयं प्रतिमण्डलगतज्योतिश्चक्रकलाभिः, तासां परिमाणसाम्याभावात् त्रैराशिकेनानेतुमशक्यत्वात्\Dn{} तस्मात् प्रतिमण्डलमध्यात् प्रभृति प्रवृत्तानामराणां विवरैस्तुल्यैरेव मीयमानग्रहगतिर्या सैव त्रैराशिकेनानेतुं शक्या\Dn{} तस्मात् त्रैराशिकेनानीतं मध्यमं तैरेव प्रमितं, यतः स्वस्वप्रतिमण्डले तुल्ययोजनगतयः सदैव भ्रमन्ति\Dn{} तस्मात् तस्यैव त्रैराशिकेनानेयत्वाद् ग्रहभुक्तज्योतिश्चक्रकलानामवज्ञेयत्वम्\Dn{} तज्ज्ञानाय यत्नान्तरं कर्तव्यम्\Dn{} तदेव प्रतिमण्डलस्फुटकर्मेत्युच्यते\Dn{}}
\HeadD{Finding the true position}
\Row{\PrEn{K035}{35}The distance from the planet on the eccentric circle to the center of the sphere of the stars is the hypotenuse. It differs from moment to moment. It is large when the planet reaches apogee and small when it reaches perigee, because the center of the eccentric circle lies on the line of high and low from the center of the sphere of the stars. The point on the circumference of the eccentric circle along that line toward apogee is farther from the center of the sphere of the stars than any other point on the eccentric circle, for its distance exceeds the radius of the eccentric circle by the radius of the circle of high and low. So at apogee, to find the hypotenuse, just add the radius of the circle of high and low to the Radius. The distance from the planet at perigee to the center of the sphere of the stars is less than the radius of the eccentric circle by the radius of high and low, because the center of the sphere of the stars is on the perigee side of the eccentric center, at a distance of one radius of the circle of high and low. The planet is on that very line from the center of the sphere of the stars, and it is one eccentric radius from the center of the eccentric circle. So in that case the hypotenuse falls short of the eccentric radius by the radius corresponding to the circumference of the circle of high and low. To find the hypotenuse then, subtract that radius from the Radius.}{तत्र प्रतिमण्डलस्थग्रहस्य भगोलमध्यस्य च यद्विवरं स कर्णः\Dn{} विवरं च प्रतिक्षणं भिन्नम्\Dn{} ग्रहस्योच्चप्राप्तौ महत् नीचप्राप्तौ चाल्पं, भगोलमध्यादुच्चनीचप्रदेशगतत्वात् तन्मध्यस्य\Dn{} तत्सूत्रगो हि प्रतिमण्डलपरिधिभागः प्रतिमण्डलेतरावयवेभ्यो भगोलमध्याद्विप्रकृष्टः, प्रतिमण्डलव्यासार्धादुच्चनीचव्यासार्धाधिकत्वात् तस्य\Dn{} तस्मात् तदानीं त्रिज्यायामुच्चनीचवृत्तव्यासार्धं क्षिप्त्वैव कर्णो ज्ञेयः\Dn{} नीचस्थग्रहस्य भगोलमध्यस्य च विवरं प्रतिमण्डलव्यासार्धाद् उच्चनीचव्यासार्धेनाल्पं, यतः प्रतिमण्डलमध्यात् नीचभागे उच्चनीचवृत्तव्यासार्धान्तरे\Dn{} भगोलमध्यात् तत्सूत्र एव हि प्रतिमण्डलव्यासार्धे च ग्रह इति तदानीं प्रतिमण्डलव्यासार्धात् परिधिव्यासार्धेनाल्प कर्णः\Dn{} \PrSa{K035}{35}तेन त्रिज्यायास्तद्विशोधनेन तदानीं कर्ण आनेयः\Dn{}}
\Row{In between, to find the hypotenuse you need to find its base and upright separately. To show them, stretch a string from the center of the planet’s body on the circumference of the eccentric circle, and fasten it to the same circle on the other side of apogee, just as far from it. Half that string is the planet’s distance from the line of high and low. That Sine is the base. The upright is the distance from the center of the sphere of the stars, along the radius that meets apogee or perigee, to where that line meets the base Sine. The square root of the sum of their squares is the hypotenuse, the distance between the planet and the center of the sphere of the stars. A circle with that hypotenuse as its radius is the true orbit at that moment.}{तदन्तराले पुनः कर्णानयने तत्कर्णस्य भुजाकोट्यौ पृथग्ज्ञेये\Dn{} तत्प्रदर्शनाय प्रतिमण्डलपरिधिस्थग्रहबिम्बघनमध्यात् सूत्रं प्रसार्योच्चादितरभागेऽपि तस्मिन्नेव तावत्यन्तरे बध्नीयात्\Dn{} तदर्धमुच्चनीचरेखाग्रहविप्रकर्षः\Dn{} सैवार्धज्या भुजा\Dn{} भगोलमध्याद् उच्चनीचस्पृग्व्यासार्धे यावत्यन्तरे तत्सूत्रबाहुज्ययोर्योगस्तावती कोटिः\Dn{} तयोर्वर्गयोगमूलं ग्रहभगोलमध्यान्तरं कर्णः\Dn{} तत्कर्णतुल्यव्यासार्धवृत्तं तदानीं स्फुटकक्ष्या\Dn{}}
\Row{\Mk{mK12.80}{0}{0}{112}{112}Use the rule of three to find how large the base is in that circle’s minutes. Then turn this base, now measured in minutes of the circle of the hypotenuse, into an arc. That gives you the arc, in minutes of the circle of the stars, between the planet on the circle of the hypotenuse and the crossing of that circle with the line of high and low. Add that arc to the apogee in the first quadrant, and subtract it from the apogee in the last, to get the true position. In the second and third quadrants, subtract the arc of the base Sine from the perigee and add it to the perigee, respectively. How does that rule of three work? On the radius of the circle of the hypotenuse, the minutes of the eccentric circle number as many as the hypotenuse you found by taking the square root. That length gives you as many of the hypotenuse circle’s own minutes as there are in the Radius. So how many minutes of the hypotenuse circle will the base Sine, the distance from the line of high and low, give you from its length in minutes of the eccentric circle? This gives the base Sine in minutes of the circle of the stars. Turn that Sine into its arc and you have the intervening arc in minutes of the circle of the stars as well. So the proof by the eccentric circle is the same for the slow and the fast correction.}{तत्कलाभिर्मीयमाना तद्भुजा कियतीति त्रैराशिकेन ज्ञात्वा तस्यां कर्णकलामिताया भुजायाश्चापीकरणेन कर्णमण्डलपरिधिस्थस्य कर्णमण्डलपरिध्युच्चनीचरेखायोगस्य चान्तरालगतं ज्योतिश्चक्रकलामितं चापं ज्ञात्वा उच्चे तच्चापयोगवियोगाभ्यामाद्यान्त्यपदयोः स्फुटं ज्ञेयम्\Dn{} द्वितीयतृतीयपदयोर्नीचे तद्भुजाचापवियोगयोगाभ्याम्\Dn{} कथं पुनस्तत् त्रैराशिकम्\Dn{} कर्णवृत्तव्यासार्धगताभिः प्रतिमण्डलकलाभिर्वर्गमूलकर्मणानीतकर्णकलातुल्याभिः कर्णवृत्तव्यासार्ध एव स्ववृत्तकलास्त्रिज्यामिता लभ्यन्ते, तदा उच्चनीचविवरभुजाज्यागताभिः प्रतिमण्डलकलाभिः कर्णकलाभिर्मीयमाना सैव भुजा कियती स्याद् इति\Dn{} सा भुजाज्या ज्योतिश्चक्रकलामिता लभ्यते\Dn{} तस्याश्चापीकरणेन तदन्तरालचापमपि ज्योतिश्चक्रकलामितं ज्ञेयम् इति मन्दकर्मणि शीघ्रकर्मणि च समाना प्रतिमण्डलस्फुटोपपत्तिः\Dn{}}
\HeadD{Repeating the slow correction}
\Row{\PrEn{K036}{36}\Mk{mK12.86}{490}{490}{113}{113}There is a slight difference for the slow correction, though. In the half-verse beginning “The swing of the planet that there is on the orbit,” he will say that the circle of high and low grows and shrinks in proportion to the growth and shrinkage of the slow hypotenuse. So you have to repeat the calculation of the slow hypotenuse until nothing changes. You cannot know the radius of the circle of high and low until you know the hypotenuse, and you cannot know the hypotenuse until you know that radius. To get out of that mutual dependence, you repeat the calculation until nothing changes. First take the true circumference as the wish and the radius as the fruit. Multiply them and divide by the degrees in a revolution. That gives the radius of the circle of high and low. Use it to correct the Cosine of the difference between the mean planet and the apogee. Add the square of the corresponding base Sine to the square of the corrected Cosine and take the square root. Multiply that same radius of the circle of high and low by the hypotenuse you have just found, and divide by the Radius. The quotient is the new radius of the circle of high and low. Use it to correct the same Cosine as before and find the hypotenuse. With that hypotenuse, too, multiply the original radius you got from the true circumference and divide by the Radius. Use this latest radius of the circle of high and low to find the hypotenuse in the same way, and keep going until nothing changes. Multiply the base Sine by the radius, divide by the hypotenuse that no longer changes, turn the quotient into an arc, and apply it as a correction to the apogee or perigee. The apogee or perigee so corrected gives the true position. So the only thing different in finding the true position by the slow correction is that you repeat the calculation of the hypotenuse until nothing changes. For the fast correction you calculate the hypotenuse in one step.}{तत्र मन्दकर्मणि कियांश्चिद्विशेषः स्यात्, यतः ‘कक्ष्यायां ग्रहवेग’ इत्यादिनार्यार्धेन मन्दकर्णवृद्धिह्रासानुरूपमुच्चनीचवृत्तस्यापि महत्त्वमल्पत्वं च वक्ष्यते, ततो मन्दकर्णस्याविशेषः कार्यः\Dn{} कर्णे ज्ञात एव उच्चनीचवृत्तव्यासार्धं ज्ञेयं, तस्मिंश्च ज्ञात एव कर्णो ज्ञेय इतीतरेतराश्रयपरिहारायाविशेषणं क्रियते\Dn{} प्रथमं स्फुटपरिधिनेच्छाभूतेन व्यासार्धं फलं हत्वा चक्रांशैर्विभजेत्, तत्रोच्चनीचवृत्तव्यासार्धं लभ्यते\Dn{} तद् ग्रहमध्योच्चान्तरकोटिज्यायां संस्कृत्य तद्भुजाज्यावर्गयोगं मूलीकृत्य ज्ञातेन कर्णेन पुनस्तदुच्चनीचव्यासार्धं हत्वा त्रिज्ययैव विभजेत्\Dn{} तत्र लब्धं तदुच्चनीचवृत्तव्यासार्धं तस्यामेव कोटिज्यायां पूर्ववत् संस्कृत्य कर्णमानीय तेनापि स्फुटपरिधिना पूर्वमानीतमेव तद्व्यासार्धं हत्वा त्रिज्ययैव विभज्य लब्धेनोच्चनीचव्यासार्धेनाप्येवमेव कर्णमानयेद् यावदविशेषम्\Dn{} \PrSa{K036}{36}भुजाज्यां व्यासार्धेन निहत्याविशिष्टकर्णेन हृत्वाप्तं चापीकृत्योच्चे नीचे वा संस्कुर्यात्\Dn{} तत्संस्कृतमुच्चं नीचं वा स्फुटं स्यादिति कर्णाविशेष एव मन्दस्फुटकर्मणि विशेषः\Dn{} शीघ्रस्फुटकर्मणि सकृदेव कर्णः कार्यः\Dn{}}
\Row{\Mk{mK12.94}{491}{491}{0}{0}So when is the greatest result added to the Cosine, and when is it subtracted? In the half beginning with Capricorn, the upright is the sum of the radius of the circle of high and low and the Cosine of the difference between the mean planet and the apogee. In the half beginning with Cancer, it is their difference. That is the upright for the hypotenuse. In both cases the base Sine is just the Sine of the anomaly. Only when you subtract the radius of the circle of high and low from the Cosine do you apply the true arc as a correction to the perigee. Only then does the true position lie in the half beginning with Cancer. Otherwise, whether you take a difference or a sum, the correction is to the apogee itself.}{कदा पुनरन्त्यफलं कोटिज्यायां धनं कदा वा चर्णम्\Dn{} मकरादावुच्चनीचवृत्तव्यासार्धस्य मध्यमोच्चान्तरकोट्याश्च योगः कोटिः, कर्क्यादौ च वियोगः\Dn{} एषा तत्कर्णस्य कोटिः\Dn{} केन्द्रभुजाज्यैव भुजज्येत्येतदुभयत्रापि समानम्\Dn{} तत्र यदा कोटिज्याया उच्चनीचवृत्तव्यासार्धं त्यज्यते तदैव स्फुटचापं नीचे संस्कार्यं, स्फुटस्य तदानीमेव कर्क्यादिगतत्वमिति\Dn{} अन्यथा वियोगे योगे चोच्च एव संस्कार्यम्\Dn{}}
\HeadD{Drawing the eccentric circle}
\Row{Here is how to draw it. On level ground, draw a circle with the compasses opened to the radius, and draw its east–west line and its south–north line. Put the apogee at 9 signs, then make a point due south of the center at a distance equal to the radius of the circle of high and low. Set the compasses there, open again to the radius, and draw another circle. This is the eccentric circle. The other is the orbit circle. Draw an east–west line in the eccentric circle too, and a south–north line that reaches its circumference on the south. The latter is the line of high and low here. With the apogee at the end of Sagittarius, this is the drawing for finding the true position by the slow correction for any of the planets. The only difference is that for each one you take the radius of the circle of high and low from its own circumference at the time. Everything else is the same for them all.}{तत्परिलेखनमप्येवं~—समायामवनौ व्यासार्धतुल्येन कर्कटकेन वृत्तमालिख्य पूर्वापररेखां दक्षिणोत्तररेखां चालिख्य उच्चं राशिनवकमितं कल्पयित्वा तत्केन्द्रादेव दक्षिणत उच्चनीचवृत्तव्यासार्धान्तरे बिन्दुं कृत्वा तत्स्थेन व्यासार्धतुल्यविवरेण कर्कटेनापि वृत्तमालिखेत्\Dn{} तत् प्रतिमण्डलम्\Dn{} अन्यत् कक्ष्यामण्डलम्\Dn{} प्रतिमण्डलेऽपि पूर्वापररेखां तद्दक्षिणपरिध्यन्तां दक्षिणोत्तररेखां च कुर्यात्\Dn{} सैवात्रोच्चनीचरेखा\Dn{} उच्चे चापान्तावस्थित एवं सर्वेषां मन्दस्फुटकर्मणि परिलेखनम्\Dn{} तस्य तस्य तात्कालिकपरिधिना नीतमेवात्रोच्चनीचवृत्तव्यासार्धं ग्राह्यमित्येव विशेषः\Dn{} अन्यत् सर्वं सर्वसाधारणम्\Dn{}}
\Row{The base Sine on the eccentric circle was shown already. Its distance from the center of the eccentric circle is the upright. In the half beginning with Capricorn, the base Sine is above the center of the eccentric circle. So the upright that ends there also runs upwards. The distance between the center of the orbit circle and the planet is the hypotenuse. So the upright for that hypotenuse must be the distance from the center of the orbit circle to the base Sine of the anomaly. But the Cosine of the anomaly starts at the center of the eccentric circle. So add the distance between the two centers to the Cosine of the anomaly. That is how you find the upright for the hypotenuse in the half beginning with Capricorn.}{तत्र प्रतिमण्डलगता भुजाज्या पूर्वमेव प्रदर्शिता\Dn{} प्रतिमण्डलकेन्द्रात् तद्विप्रकर्षः कोटिः\Dn{} मकरादौ प्रतिमण्डलकेन्द्राद् ऊर्ध्वगतैव भुजाज्या\Dn{} ततस्तदग्रा कोटिरप्यूर्ध्वगैव\Dn{} कक्ष्यामण्डलकेन्द्रस्य ग्रहस्य चान्तरं कर्णः\Dn{} ततः कक्ष्यामण्डलकेन्द्रादेवं केन्द्रभुजाया विप्रकर्ष एव कोटित्वेन ग्राह्यः\Dn{} केन्द्रकोटिज्या च प्रतिमण्डलकेन्द्रादेव प्रवृत्ता\Dn{} तत उभयोः केन्द्रयोरन्तरालं केन्द्रकोटिज्यायां संयोज्यम्\Dn{} एवं मकरादौ कर्णकोटिरानेया\Dn{}}
\Row{\PrEn{K037}{37}But when the anomaly is in the half beginning with Cancer, its base Sine lies below the center of the eccentric circle, so its Cosine starts from that same center and runs down to it. Here too the distance between the two centers is equal to the greatest result. Subtract the Cosine from the greatest result and what is left is the distance up from the center of the orbit circle to the base Sine on the eccentric circle. So that is what you take as the upright at that point. But if the Cosine in the half beginning with Cancer is greater than the greatest result, take the radius of the circle of high and low away from the Cosine. What remains is the distance down from the center of the orbit circle to the base Sine. That is the upright then. Only then does the true position fall in the half beginning with Cancer, so only then do you apply the arc of the base Sine to the perigee. When repeating the calculation of the radius of the circle of high and low until nothing changes, multiply that radius by the successive hypotenuses and divide by the Radius. Erase the old eccentric circle each time and draw it with its center offset by the new radius of the circle of high and low. In the end, draw the eccentric circle for good at the distance from the center of the orbit circle given by the settled radius of the circle of high and low. You have to repeat until nothing changes in the drawing as well. That is the drawing for the eccentric-circle procedure for finding the true position.}{केन्द्रे कर्क्यादिके पुनः केन्द्रभुजाज्यायाः प्रतिमण्डलकेन्द्रादधोगतत्वात् केन्द्रकोटिज्या तत्प्रतिमण्डलकेन्द्रादेव प्रवृत्ता तदग्रावाङ्मुखी\Dn{} तदापि केन्द्रयोरन्तरमन्त्यफलतुल्यमेवेत्यन्त्यफलात् कोटिज्यां विशोध्य कक्ष्यामण्डलकेन्द्रात् प्रतिमण्डलगताया भुजाया ऊर्ध्वतो विप्रकर्षः शिष्यते\Dn{} \PrSa{K037}{37}ततः स एव तदानीं कोटित्वेन ग्राह्यः\Dn{} यदा पुनः कर्क्यादिगां कोटिज्यान्त्यफलाधिका तदा तस्याः कोटिज्याया उच्चनीचव्यासार्धं त्यक्त्वा शिष्टं कक्ष्यामण्डलकेन्द्रात् तदधोगतभुजाया विप्रकर्षः\Dn{} सैव तदानीं कोटिः\Dn{} तदैव स्फुटस्य कर्क्यादित्वमिति तदैव भुजाचापं नीचेऽत्र संस्कार्यम्\Dn{} तत्रोच्चनीचवृत्तव्यासार्धाविशेषकर्मणि तत्तत्कर्णाहतात् तस्मात् त्रिज्याप्तं यत्तत् पूर्वप्रतिमण्डलं मार्जयित्वा तदानीं लब्धोच्चनीचवृत्तव्यासार्धान्तरे प्रतिमण्डलवृत्तमालिखेदिति प्रतिमण्डलवृत्तमप्यन्तेऽविशिष्टोच्चनीचवृत्तव्यासार्धान्तरे कक्ष्यामण्डलकेन्द्रादालिख्य स्थिरीकार्यम्\Dn{} एवं छेद्यकेऽप्यविशेषणं कार्यम्\Dn{} एवं प्रतिमण्डलस्फुटकर्मणि परिलेखनम्\Dn{}}
\Row{Now suppose you use the eccentric-circle procedure when the true base Sine is close to the Radius and falls between divisions of the arc. If you turn that Sine into its arc by the method the author of the treatise gives, the roughness can amount to more than a degree. The true position can then be off by 60 or 70 minutes. To avoid that and to make the calculation easier, he uses the five half-verses beginning “On the circumference of the circle” to explain the procedure for finding the true position given in the earlier treatise.}{प्रतिमण्डलस्फुटकर्मणि क्रियमाणे सा यदा स्फुटभुजज्या त्रिज्यासन्ना चापभागमध्यगता च तदा तन्त्रकारोक्तप्रकारेण चापीकरणे जायमानं स्थौल्यं भागादधिकं स्यात्\Dn{} ततस्तत्र स्फुटस्य कलानां षष्ट्या सप्तत्या वान्तरं स्यादिति तत्परिहाराय क्रियालाघवाय च पूर्वशास्त्रोक्तं यत् स्फुटकर्म तत्प्रतिपादनं वृत्तपरिधावित्यादिभिः पञ्चभिरार्यार्धैः क्रियते\Dn{}}
\HeadD{The circle of high and low}
\Row{The planets that go around on the eccentric circle go around on the very circumference of their own circle of high and low, with the mean motion found by the rule of three from the number of turns on their own circle of high and low given earlier. Where then is the center of that circle of high and low? And so he says, “The mean planet is in the middle of its own circle, which is fixed to the orbit circle.” Here is what that means. Note which minute the planet is at on the eccentric circle, counting the minutes that radiate from its center. Count to that same minute from Aries on the orbit circle, and use that point as center to draw the circle of high and low. The planet on the eccentric circle then lies on its circumference.}{ये प्रतिमण्डले भ्रमन्तो ग्रहाः ते स्वोच्चनीचवृत्तपरिधावेव पूर्वप्रदर्शितस्वोच्चनीचपरिवर्तैस्त्रैराशिकानीतमध्यमचारवशाद् भ्रमन्ति\Dn{} तदा तस्योच्चनीचवृत्तस्य क्व मध्यमित्यपेक्षायामाह—‘कक्ष्यामण्डललग्नः स्ववृत्तमध्ये ग्रहो मध्य इति’\Dn{} एतदुक्तं भवति\Dn{} प्रतिमण्डले तत्केन्द्रप्रवृत्तासु कलासु यावतिथ्यां ग्रहो वर्तते कक्ष्यामण्डलेऽपि मेषादितस्तावतिथ्यां कलायां केन्द्रं कृत्वोच्चनीचवृत्तमालिखेत्\Dn{} तदा प्रतिमण्डलस्थो ग्रहस्तत्परिधिस्थो भवति\Dn{}}
\Row{\Mk{mK12.133}{0}{0}{114}{114}But why does the true planet always lie where the circumference of the circle centered on the mean planet’s position on the orbit circle crosses the circumference of the eccentric circle? Because the two positions are separated by exactly the radius of the circle of high and low. The centers of the orbit circle and the eccentric circle are separated by the radius of the circle of high and low, with one lying toward apogee and the other toward perigee. Just so, the corresponding points on the two circles, counted from Aries onward, are always that far apart and lie in those same directions relative to each other. Otherwise the circle would simply go slack. If the distances between the corresponding parts arranged in circles were not all equal, the circle would cease to be evenly round, or there would be a gap.}{कुतः पुनः कक्ष्यामण्डलस्थग्रहमध्यप्रदेशकेन्द्रकस्य प्रतिमण्डलवृत्तस्य च परिधिसंयोग एव स्फुटग्रहः सदैवावतिष्ठते\Dn{} उच्चनीचवृत्तव्यासार्धविप्रकृष्टत्वादेवोभयोः\Dn{} यथा कक्ष्याप्रतिमण्डलमध्ययोरुच्चनीचवृत्तव्यासार्धविप्रकृष्टत्वमन्योन्यमुच्चनीचदिग्गतत्वं च, एवमेवोभयोरपि मेषादितः प्रभृति तत्तदवयवानां तावद्विप्रकृष्टत्वं परस्परमुच्चनीचदिगभिमुखत्वं च नियतमेव\Dn{} अन्यथा वृत्तस्य शैथिल्यमेव जायेत\Dn{} वृत्ताकारतया सन्निविष्टानामवयवानामन्तरसाम्याभावे समवृत्तत्वहानिर्वा विवरं वा जायेत\Dn{}}
\Row{\PrEn{K038}{38}What this says is that when two circles, equal or unequal in size, extend into each other, their circumferences meet in two places. That is what gives the figure its fish shape. If the circles are the same size, the chords, arrows, and arcs of the parts lying inside one another are equal. If the circles are unequal, only the chord is equal, because it is one and the same chord. The arrows and arcs in the two circles are different lengths. This is shown quite clearly in the rule beginning “Subtract the bite.” Now of the two crossings, the planet is always at the one that lies in the direction of the apogee from the center of the circle of high and low. Show this clearly in the figure. Or you can work it out in your head by the reasoning just given. On the circle of high and low, the planet’s distance from the part that lies outside the orbit circle follows the base of the anomaly.}{एतदुक्तं भवति— द्वयोर्वृत्तयोस्तुल्यपरिमाणयोरतुल्यपरिमाणयोर्वा परस्परमन्तःप्रवृत्तयोरुभयत्र परिधियोगः स्यात्\Dn{} \PrSa{K038}{38}अत एव मत्स्याकारत्वं तस्य क्षेत्रस्य सिद्धम्\Dn{} तत्रोभयोरपि तुल्यपरिमाणयोरन्योन्यावगाढभागस्य ज्याशरधनुषां साम्यमेव स्यात्\Dn{} अतुल्ययोस्तु जीवाया एवैकत्वात् साम्यं, शरधनुषोरुभयत्र भिन्नपरिमाणत्वमेव स्यात्\Dn{} तदेतद् ‘ग्रासोन’ इत्येतस्मिन् सूत्रे विस्पष्टं प्रदर्शितम्\Dn{} एवं यौ द्वौ परिधिसंयोगौ तयोर्य उच्चनीचवृत्तकेन्द्रादुच्चदिग्गतस्तत्रैव सदा ग्रहो वर्तत इत्येतदस्मिन् क्षेत्रे विस्पष्टं प्रदर्श्यम्\Dn{} मनसैव वा प्रोक्तया युक्त्या निर्णेयम्\Dn{} तत्रोच्चनीचवृत्तस्य कक्ष्यामण्डलाद् बहिर्गतो यो भागस्ततस्तद्गतविप्रकर्षः केन्द्रभुजानुसार्येव\Dn{}}
\HeadD{Motion relative to the apogee}
\Row{The half-verse beginning “A planet that is faster” tells you how the planet goes around with respect to that part. A planet that is faster than its own apogee “goes backward on its own circle in the orbit.” It is only in the slow correction, though, that the planet moves faster than its apogee. So the planet goes around to the left on the slow circle of high and low. Its motion is backward relative to eastward motion, so there it goes west. The numbers of turns the planets make in a cycle as they go westward on their slow circles of high and low are just what was given earlier: “The difference between the revolutions of a planet and those of its own apogee is the number of its turns on its circle of high and low.” “A planet that is slower goes around forward on the circle” is about the fast correction. I will show the reasoning for the fast correction right after the reasoning for the slow one, so I will explain that half-verse when we get to it.}{तत्प्रदेशापेक्षया ग्रहभ्रमणप्रकारमाह~— यः शीघ्रगतिरित्यर्धेन\Dn{} यो ग्रहः स्वोच्चाच्छीघ्रगतिः सः स्ववृत्तकक्ष्यायां प्रतिलोमगतिः\Dn{} ग्रहस्योच्चात् शीघ्रगतित्वं पुनर्मन्दस्फुटकर्मण्येव\Dn{} तस्मान्मन्दोच्चनीचवृत्ते ग्रहस्य भ्रमणं वामं, यतः प्राग्भ्रमणापेक्षया प्रातिलोम्यं गतेरतस्तत्र प्रत्यगेव भ्रमति\Dn{} एवं मन्दोच्चनीचवृत्ते प्रत्यग्भ्रमतां ग्रहाणां युगकालेन यावन्तः परिवर्ताः स्युस्त एव ‘स्वोच्चभगणाः स्वभगणर्विशेषिताः स्वोच्चनीचपरिवर्ताः’ इति पूर्वं प्रदर्शिताः\Dn{} ‘अनुलोमगतिर्वृत्ते मन्दगतिर्यो ग्रहो भ्रमति’ इत्येतच्छीघ्रस्फुटकर्मविषयम्\Dn{} मन्दयुक्त्यनन्तरमेव शीघ्रस्फुटयुक्तिं प्रदर्शयिष्याम इत्येतदर्धं तदवसर एव व्याख्यास्यते\Dn{}}
\Row{The half-verse “From the slow apogee the circles go forward, from the fast apogee they go backward” tells you how the circles of high and low go around relative to the apogee. \emph{Mandāt}, “from the slow,” means “From the slow apogee.” “The circles” are the planets’ own circles of high and low, and “go forward” means they travel in the forward direction. When the center of the slow circle of high and low is on the apogee line, in the next moment it will be a little east of the slow apogee, since the planet moves faster than the slow apogee. Moment by moment it draws farther away to the east. The distance between them is the anomaly, since both go around forward. In this model the motion of the circle of high and low is just the motion of the planet, since it is the mean planet that we put at the center of that circle. “From the fast apogee they go backward”: here the circles are the planets’ own fast circles of high and low, and the planet moves more slowly than its fast apogee. Here too the distance between them is the anomaly, for both still go around eastward.}{‘अनुलोमगानि मन्दाच्छीघ्रात् प्रतिलोमगानि वृत्तानि’ इत्यनेनार्धेनोच्चापेक्षयोच्चनीचवृत्तभ्रमणप्रकार उच्यते\Dn{} मन्दान्मन्दोच्चाद् वृत्तानि उच्चनीचवृत्तानि स्वोच्चनीचवृत्तानि अनुलोमगानि आनुलोम्येन गच्छन्ति\Dn{} यदोच्चसूत्र एव मन्दोच्चनीचवृत्तकेन्द्रमवतिष्ठते तत उत्तरक्षणे मन्दोच्चादीषत् प्राक् तत्केन्द्रं, मन्दोच्चाच्छीघ्रगतित्वाद् ग्रहस्य\Dn{} एवमुत्तरक्षणेषु प्राक् प्राक् क्रमेण विप्रकृष्यते\Dn{} तद्विप्रकर्ष एव केन्द्रमुभयोरप्यानुलोम्येन भ्रमणात्\Dn{} अस्मिन् पक्षे ग्रहगतिरेव ह्युच्चनीचवृत्तगतिः, यतस्तत्केन्द्रे मध्यमग्रहः कल्प्यते\Dn{} शीघ्रोच्चात् पुनः शीघ्रोच्चनीचवृत्तानि प्रतिलोमगानि स्वोच्चनीचवृत्तानि, शीघ्रोच्चापेक्षया ग्रहस्य मन्दगतित्वात्\Dn{} तत्रापि तद्विप्रकर्ष एव केन्द्रं, यत उभयोरपि प्रागेव भ्रमणम्\Dn{}}
\HeadD{Drawing the second construction}
\Row{\PrEn{K039}{39}Here is the drawing for this other model and the reasoning behind it. You can draw the eccentric circle here or leave it out. We draw it here only to show that the two models give the same result. Once you have shown that, you need draw only two circles, the orbit circle and the planet’s own circle of high and low.}{एवं यत् पक्षान्तरं तत्परिलेखनं तद्युक्तयश्च प्रदर्श्यन्ते\Dn{} अत्र प्रतिमण्डलं लिख्यतां वा मा वा\Dn{} उभयोः पक्षयोः फलभेदाभावं प्रदर्शयितुमेवात्र प्रतिमण्डललेखनम्\Dn{} \PrSa{K039}{39}फलसाम्ये प्रदर्शिते पुनः कक्ष्यामण्डलं स्वोच्चनीचमण्डलं चेति द्वयमेव लेख्यम्\Dn{}}
\Row{As before, draw the orbit circle and the eccentric circle, the line of high and low, and the diameter at right angles to it in each circle. Then go as far from Aries on the orbit circle as the mean position, set your compasses there with the radius of the planet’s own circle of high and low, and draw that circle. Next stretch a string from the center of the orbit circle through the center of the circle of high and low, as far as the latter circle’s far circumference, and draw the line. That is the mean planet line. Start again from the center of the orbit circle, stretch a string to the center of the planet’s body on the circumference of the eccentric circle, and draw the line. That is the true planet line.}{तत्र पूर्ववत् कक्ष्यामण्डलं प्रतिमण्डलं चोच्चनीचरेखां च तत्प्रतियोगिव्यासरेखे चोभयत्र विलिख्य यावत् पुनर्ग्रहमध्यमं कक्ष्यामण्डले मेषादितः प्रभृति तावति प्रदेशे स्वोच्चनीचवृत्तव्यासार्धतुल्येन कर्कटकेन स्वोच्चनीचवृत्तमालिखेत्\Dn{} पुनः कक्ष्यामण्डलकेन्द्रात् प्रभृति तदुच्चनीचवृत्तकेन्द्रप्रापि उच्चनीचवृत्तापरपरिध्यन्तं सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} सा मध्यमग्रहरेखा\Dn{} कक्ष्यामण्डलकेन्द्रादेव प्रभृति प्रतिमण्डलपरिधिस्थग्रहबिम्बघनमध्यान्तं सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} सा स्फुटग्रहरेखा\Dn{}}
\Row{\Mk{mK12.170}{492}{492}{0}{0}Here you use the rule of three to find the interval between those lines, then apply it as a correction to the mean planet to get the true planet. To show the interval, start at the point where the tip of the mean line touches the circumference of the circle of high and low. Mark a point on the other side of that circumference, as far from the tip of the mean line as the planet is. Stretch a string from the center of the planet’s body to that point, and draw the line. Half of it is the base-result Sine. The upright is the distance from the center of the circle of high and low to where that Sine meets the mean line. In the half beginning with Capricorn, the base Sine is outside the orbit circle, so the upright runs outside the orbit circle too. Add that upright to the radius of the orbit circle. To find the hypotenuse now that you have its upright, take the base result itself as its base. The square root of the sum of their squares is the hypotenuse, the distance between the planet and the center of the orbit circle.}{तदन्तरालमत्र त्रैराशिकेनानीय मध्यमग्रहे संस्कृत्य स्फुटग्रहो ज्ञेय इति तदन्तरालप्रदर्शनाय मध्यमग्रहरेखाग्रस्पृष्टोच्चनीचवृत्तपरिधिप्रदेशात् स्वोच्चनीचवृत्ते यावत्यन्तरे ग्रहस्तत्परिध्यपरभागेऽपि तावति प्रदेशे बिन्दुं कृत्वा ग्रहघनमध्यतद्बिन्द्वन्तरालप्रापि सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} तदर्धं भुजाफलज्या\Dn{} सा यत्र मध्यमरेखां स्पृशति उच्चनीचकेन्द्रस्य तत्प्रदेशस्य चान्तरं कोटिः\Dn{} मकरादौ कक्ष्यामण्डलाद् बहिरेव सा भुजज्येति कक्ष्यामण्डलाद् बहिर्गतैव सा कोटिरिति कक्ष्यामण्डलव्यासार्धे सा कोटिः क्षेप्या\Dn{} तत्कर्णकोट्यवगमाय भुजाफलमेव तद्भुजा\Dn{} तद्वर्गयोगमूलं ग्रहकक्ष्यामण्डलकेन्द्रान्तरालात्मकः कर्णः\Dn{}}
\Row{\Mk{mK12.176}{0}{0}{115}{115}But in the half beginning with Cancer, the base Sine on the circle of high and low meets the mean line below the tip of the radius of the orbit circle. Here too the upright on the circle of high and low is the distance from its center, on the circumference of the orbit circle, to the base of the planet on the circumference of the circle of high and low. In this case too, the distance along the mean line from the center of the orbit circle to where the planet’s base on the circle of high and low meets it is the upright for the hypotenuse from the orbit center to the planet. The base is just the base result on the circle of high and low, since the planet lies at its tip. Here again you have to repeat the calculation of the hypotenuse until nothing changes. Multiply the base result, the upright result, and the greatest result, which equals the radius of the circle of high and low, by that hypotenuse and divide by the Radius. Use the three values you get.}{कर्क्यादौ पुनरुच्चनीचमण्डलगता भुजाज्या कक्ष्यामण्डलव्यासार्धाग्रादध एव मध्यमरेखां स्पृशति\Dn{} तत्रापि कक्ष्यामण्डलपरिधिस्थोच्चनीचवृत्तकेन्द्रस्योच्चनीचवृत्तपरिधिस्थग्रहभुजायाश्च विवरमुच्चनीचवृत्तगता कोटिः\Dn{} तदापि मध्यमरेखायामुच्चनीचवृत्तस्थग्रहभुजास्पृष्टग्रहस्य कक्ष्यामण्डलकेन्द्राद् यो विप्रकर्षः सैव कक्ष्यामध्यग्रहान्तरालकर्णस्य कोटिः\Dn{} उच्चनीचवृत्तस्थभुजाफलमेव भुजा, तदग्रस्थत्वाद् ग्रहस्य\Dn{} स पुनरविशेष्यः\Dn{} तत्कर्णेन भुजाफलं कोटिफलमुच्चनीचव्यासार्धतुल्यमन्त्यफलं च हत्वा त्रिज्यया हृत्वा लब्धमेव तत् त्रयं ग्राह्यम्\Dn{}}
\Row{\PrEn{K040}{40}Then erase the old circle of high and low and the old eccentric circle. Set the center on the line of high and low, at the distance from the center of the orbit circle given by that greatest result, and draw the eccentric circle. Extend the line of high and low to the apogee on its circumference. Then use the same point as before where the mean line crosses the orbit circle as center, and draw the circle of high and low with the compasses opened to that greatest result. The planet still lies where their circumferences cross. Stretch a string from there to the center of the circle of high and low, and draw the line. That is the hypotenuse of the base and upright results. The distance between that hypotenuse and the line of high and low is the same all along them.}{ततः पूर्वलिखितमुच्चनीचवृत्तं प्रतिमण्डलं च मार्जयित्वा कक्ष्यामण्डलकेन्द्रात् तदन्त्यफलान्तराले मध्यं कृत्वोच्चनीचरेखायामेव प्रतिमण्डलमालिखेत्\Dn{} उच्चनीचरेखा तत्परिध्युच्चप्रापिणी कार्या\Dn{} पुनः कक्ष्यामण्डलमध्यरेखायोगे पूर्वबिन्दावेव मध्यं कृत्वा तदन्त्यफलतुल्येन कर्कटकेनोच्चनीचवृत्तमालिखेत्\Dn{} \PrSa{K040}{40}तदापि तत्परिधिसंयोग एव ग्रहस्तिष्ठति\Dn{} ततः प्रभृति उच्चनीचवृत्तकेन्द्रान्तं सूत्रं प्रसार्य रेखां कुर्यात्\Dn{} सा भुजाकोटिफलयोः कर्णः\Dn{} तत्कर्णस्योच्चनीचरेखायाश्च विप्रकर्षस्तत्र सर्वत्र समान एव\Dn{}}
\HeadD{The three lines in motion}
\Row{So that radius runs in the direction of high and low, the mean line points towards the mean position, and the true line points towards the true position. The three lines run in different directions. When the planet and the apogee coincide, though, all three fall on one line. You see, the apogee line runs from the center of the orbit circle to the apogee point of the eccentric circle. The perigee line runs from that same center in the opposite direction, toward perigee, as far as the circumference on the far side of the orbit circle. Put those two together and you have what we call the line of high and low, like a south–north or an east–west line. When the true planet goes around on the eccentric circle and climbs to its apogee point, the mean planet too comes to the point on the orbit circle where the apogee line cuts it. Take that point as center and use the radius of the circle of high and low to draw the circle. Its radius that reaches the planet falls right on the apogee line. From the center of the orbit circle, one and the same line reaches the mean planet and the true planet. So all three lines, the mean line, the true line, and the radius of the circle of high and low, run along the line of high and low.}{अतस्तत्रोच्चनीचदिगभिमुखत्वं मध्यरेखाया मध्यदिगाभिमुख्यं स्फुटरेखायाश्च स्फुटदिगाभिमुख्यम् इत्येतासां तिसृणां भिन्ना एव मार्गाः\Dn{} यदा पुनर्ग्रहोच्चयोः साम्यं तदा तिस्रोऽप्येकीभूता एव\Dn{} तथाहि—कक्ष्यामण्डलकेन्द्रात् प्रभृति प्रतिमण्डलोच्चप्रदेशप्रापिणी रेखोच्चरेखा, कक्ष्याकेन्द्रादेव प्रभृति तदितरभागे नीचदिगनुसारिणी कक्ष्यामण्डलापरपरिध्यन्ता रेखा नीचरेखा, तद्द्वयमेकीकृतमुच्चनीचरेखोच्यते दक्षिणोत्तरा पूर्वापरेत्यादिवत्\Dn{} यदा पुनः प्रतिमण्डले परिभ्रमन् स्फुटग्रहस्तदुच्चप्रदेशमारोहति तदा मध्यमग्रहोऽपि कक्ष्यामण्डले उच्चरेखाप्रदेशच्छिन्नं प्रदेशं गच्छति\Dn{} तदा तत्र केन्द्रं कृत्वा उच्चनीचवृत्तव्यासार्धेन वृत्तमालिखेत्\Dn{} तद्गतं ग्रहप्रापि व्यासार्धमुच्चरेखायामेव निमज्जति\Dn{} कक्ष्यामण्डलान्मध्यमग्रहप्रापिणी स्फुटग्रहप्रापिणी चैकैव रेखा\Dn{} तस्मादुच्चनीचरेखादिगनुसारिण्य एव मध्यमस्फुटोच्चनीचवृत्तव्यासार्धरेखास्तिस्रोऽपि\Dn{}}
\Row{From then on a gap opens little by little between the mean and true lines, and it grows. Both now point in directions different from the line of high and low. But the radius of the circle of high and low that reaches the planet always runs in the direction of the line of high and low. To show the motion of the slow circle of high and low that he describes in “From the slow apogee the circles go forward,” make a rod as long as the Radius plus the greatest result. Have a ring made of bamboo, cane, or the like, evenly round, with its radius equal to the greatest result. Attach the ring to the tip of the rod, put the other end of the rod at the center of the orbit circle, and turn it. Then you can show the whole figure of the base, upright, and hypotenuse as it changes from moment to moment.}{ततः प्रभृति क्रमेणोत्पद्यमानं विवरं मध्यमस्फुटसूत्रयोर्वर्धते\Dn{} उच्चनीचरे खाया दिशोऽन्ये एव तयोर्दिशौ\Dn{} सदाप्युच्चनीचरेखादिङ्मार्गमेव उच्चनीचवृत्ते ग्रहप्रापि व्यासार्धसूत्रम्\Dn{} तत्र यदुक्तमनुलोमगानि मन्दादिति मन्दोच्चनीचवृत्तभ्रमणं तत्प्रदर्शनार्थं त्रिज्यान्त्यफलयोगतुल्यां शलाकां कृत्वान्त्यफलतुल्यव्यासार्धवलयं च वेणुवेत्रादिना समवृत्तं निर्मापयेत्\Dn{} तद्वलयं तच्छलाकाग्रेण संश्लेष्य तदितरदग्रं कक्ष्यामण्डलकेन्द्रस्थं कृत्वा भ्रामयेत्\Dn{} तदा भुजाकोटिकर्णक्षेत्रं प्रतिक्षणं विक्रियमाणं कार्त्स्न्येन दर्श्यम्\Dn{}}
\Row{\PrEn{K041}{41}When the planet stands at apogee there is no base result, because there is no distance between the apogee and the planet. The upright result is at its full length, because the radius of the circle of high and low itself is then the upright. The hypotenuse is then just the sum of the radius and the greatest result. Here too, by repeating the calculation of the greatest result until nothing changes, you do the same for the hypotenuse. Multiply the original greatest result by the successive hypotenuses, divide by the radius, and add the quotient to the radius. Always use the latest hypotenuse to multiply the greatest result you first found, divide by the radius, and add the new greatest result to the radius, again and again. Each sum is the next hypotenuse. Since there is no base result, you do not have to square or take a square root.}{तत्रोच्चस्थे ग्रहे भुजाफलं न स्यात्, उच्चग्रहविप्रकर्षाभावात्\Dn{} कोटिफलं च परिपूर्णम्, उच्चनीचवृत्तव्यासार्धमेव तदा तत्कोटिरिति\Dn{} तदा व्यासार्धान्त्यफलयोग एव कर्णश्च\Dn{} तदाप्यन्त्यफलाविशेषणेन कर्णोऽप्यविशेष्यः\Dn{} प्रथमानीतमन्त्यफलं तत्तत्कर्णेन हत्वा व्यासार्धेन हृत्वाप्तं व्यासार्धे योजयित्वा प्रथममानीतमन्त्यफलं सदाप्यभिनवेन कर्णफलेन हत्वा व्यासार्धेन हृत्वानीतमभिनवमन्त्यफलं पुनः पुनर्व्यासार्धे संयोजयेत्\Dn{} तत्संयोग एव पुनः कर्णः\Dn{} \PrSa{K041}{41}भुजाफलाभावाद् वर्गमूले च न कार्ये\Dn{}}
\HeadD{Measuring the changing hypotenuse}
\Row{The hypotenuse in minutes, once it no longer changes, is measured in mean minutes alone, because the true minutes vary in size just as the length of the hypotenuse does. In those true minutes the hypotenuse would always measure the same as the Radius, so you could not tell when it grew or shrank. That very circle of the hypotenuse is then the Sun’s ecliptic, called its true orbit. Any whole circle, measured in its own minutes, has a circumference of 21,600 and a radius equal to the Radius. Measured in a minute of another circle, it comes to fewer or more. Only if you always measure with the same unit can you tell when something grows or shrinks and by how much. So you measure the hypotenuse in minutes of the mean orbit circle alone, or in minutes of the eccentric circle. The two circles are equal in size, so their minutes are equal in size too.}{एवमविशिष्टः कलाकर्णो मध्यकलाप्रमित एव, स्फुटकलानां कर्णपरिमाणवन्नानात्वात्\Dn{} ताभिर्मीयमानः कर्णः सदापि त्रिज्यातुल्य एव स्यादिति कर्णस्य वृद्धिह्रासौ न परिच्छेद्यौ\Dn{} तत् कर्णमण्डलमेव तदानीं रवेः स्फुटकक्ष्याख्यम् अपक्रममण्डलम्\Dn{} अखिलमपि वृत्तं स्वकलाप्रमितं खखषड्घनतुल्यपरिधिकं त्रिज्यातुल्यव्यासार्धं च\Dn{} अन्यवृत्तगतया कलया मीयमानं न्यूनसङ्ख्यमधिकसङ्ख्यं च भवति\Dn{} सदापि तुल्येनैव मापकेन मीयमानस्यैव वृद्धिह्रासादिकं ज्ञेयमिति कर्णो मध्यकक्ष्यामण्डलगताभिः कलाभिरेव मीयते, प्रतिमण्डलकलाभिर्वा\Dn{} वृत्तयोरुभयोस्तुल्यपरिमाणत्वात् तत्कला अप्युभय्यस्तुल्यपरिमाणा एव\Dn{}}
\Row{But the minutes of each circle radiate from its own center, so the minutes radiating from the center of the orbit circle cut off different lengths at different points on the eccentric circle. Near the center of the orbit circle, at the perigee of the eccentric circle, they are small, and at apogee they are large. Those true minutes are all the same size on the orbit circle. They are also equal to one another on the circle of the hypotenuse. Their size on that circle increases when the hypotenuse is larger and decreases when it is smaller. But they are not different in size from one another; they are always the same size as one another. On the eccentric circle, the minutes of the circle of the stars are always the same size as one another. Starting at the crossings of the orbit circle and the eccentric circle, the minutes on the part of the eccentric circle inside the orbit circle get successively smaller, and on the part outside they get successively larger. At perigee the minute is smaller than all the others, and at apogee larger than all the others. That is the rule from point to point. As the minutes differ, so do the circles: that is the difference between the eccentric circle and the circle of the hypotenuse. Make sure of all this for yourself, by your own independent thinking, and work out the reasoning for finding the true position.}{स्वस्वकेन्द्रप्रसृतत्वात् तासां कक्ष्यामण्डलमध्योद्गतानां प्रतिमण्डले प्रत्यवयवं भेदः स्यात्\Dn{} कक्ष्याकेन्द्रासन्नप्रदेशे प्रतिमण्डलनीचे अल्पा एव, उच्चप्रदेशे च महत्यः\Dn{} ताः स्फुटकलाः कक्ष्यामण्डले तुल्यपरिमाणा एव\Dn{} कर्णमण्डलेऽपीतरेतरं तुल्या एव स्फुटकलाः\Dn{} तासां पुनः कर्णमहत्त्वानुरूपं महत्त्वम्, अल्पत्वानुरूपमल्पत्वं च स्याताम्\Dn{} न पुनरितरेतरं भिन्नपरिमाणत्वं, सदापि मिथस्तुल्यपरिमाणा एव\Dn{} प्रतिमण्डलगतानां ज्योतिश्चक्रकलानां सदापीतरेतरमतुल्यपरिमाणत्वमेव\Dn{} कक्ष्याप्रतिमण्डलपरिधिसंयोगात् कक्ष्यामण्डलान्तर्भागस्य बहिर्भागस्य चाल्पपरिमाणत्वं महापरिमाणत्वं च क्रमेणैव स्यात्\Dn{} नीचे पुनरितराभ्योऽल्पीयसी, उच्चेऽपीतराभ्यो महीयसी इति प्रतिदेशं नियमः स्यात्\Dn{} कलाभेदेन भेद इति प्रतिमण्डलस्य कर्णमण्डलस्य च भेदः\Dn{} एतत् सर्वं स्वबुद्ध्या स्वातन्त्र्येणैवावधार्येयं स्फुटयुक्तिर्निरूप्या\Dn{}}
\HeadD{Three signs from the apogee}
\Row{As the circle of high and low is turned like this, it lies entirely inside the eccentric circle when the planet is at apogee, and entirely outside it when the planet is at perigee. In between it lies partly inside and partly outside. When the mean planet is three signs from both apogee and perigee, the distance between the mean and true planets is equal to the radius of the circle of high and low. That distance has the form of a Sine. And the Sine is on the circle of the hypotenuse. So it is the arc of that Sine that you must apply to the mean planet, since on the circle of the hypotenuse the interval between the mean and true lines is an arc. Then what is the circle of the hypotenuse at that point, and what figure do its hypotenuse, base, and upright make?}{एवं भ्राम्यमाणमुच्चनीचवृत्तम् उच्चसमे ग्रहे प्रतिमण्डलान्तर्गतमेव कृत्स्नशः, नीचसमे बहिर्गतमेव, अन्तराले तु भागश एवान्तर्बहिश्च वर्तते\Dn{} उच्चान्नीचाच्च राशित्रयान्तरिते मध्यमे मध्यमस्फुटान्तरमुच्चनीचवृत्तव्यासार्धतुल्यं स्यात्\Dn{} तच्च ज्यारूपम्\Dn{} सा च ज्या कर्णवृत्तगता\Dn{} अतस्तच्चापमेव मध्यमग्रहे संस्कार्यं, यतः कर्णमण्डले मध्यमस्फुटसूत्रयोरन्तरालं चापात्मकम्\Dn{} कथं पुनस्तदानीं तत् कर्णवृत्तं, तत्कर्णभुजाकोटिक्षेत्रं च\Dn{}}
\Row{\PrEn{K042}{42}With the apogee at the end of Sagittarius and the planet three signs away from it, the planet lies at one end of the east–west diameter of the eccentric circle: at the east end at the beginning of Aries, and at the west end at the beginning of Libra. The mean planet then lies at the corresponding end of the east–west diameter of the orbit circle. So take that end of the east–west diameter of the orbit circle as center, and draw a circle with the radius of the circle of high and low. In it draw an east–west line along the east–west line of the orbit circle and a south–north line in the direction of the line of high and low. The planet’s disk is at the south end of that line, because the eccentric circle is offset due south from the orbit circle. So with the apogee at the end of Sagittarius, the true planet always lies at the south end of the south–north diameter of the circle of high and low as well. The base of the hypotenuse that runs from the center of the orbit circle to the planet on the eccentric circle is then just the radius of the circle of high and low, at whose tip the planet lies. The upright is just the east–west radius of the orbit circle. So the hypotenuse is slightly longer than the Radius.}{उच्चे चापान्तःस्थे ग्रहे च ततो राशित्रयान्तरे प्रतिमण्डले पूर्वापरव्यासाग्रयोर्मेषादौ पूर्वाग्रे ग्रहस्तिष्ठति, तुलादौ च पश्चिमाग्रे\Dn{} \PrSa{K042}{42}तदा मध्यमग्रहः कक्ष्यामण्डलपूर्वापरव्यासाग्रयोरपि तथैव तिष्ठति\Dn{} ततस्तदानीं कक्ष्यामण्डलपूर्वापरव्यासाग्रं केन्द्रं कृत्वा उच्चनीचवृत्तव्यासार्धेनैव वृत्तमालिखेत्\Dn{} तस्मिन् कक्ष्यामण्डलपूर्वापरसूत्रानुसारिणी च पूर्वापररेखा, उच्चनीचरेखानुसारिणी च दक्षिणोत्तररेखा\Dn{} तद्दक्षिणाग्रे ग्रहबिम्बं च वर्तते, कक्ष्यामण्डलाद् दक्षिणत एव प्रतिमण्डलस्य विप्रकृष्टत्वात्\Dn{} तस्माच्चापान्तस्थ उच्चे उच्चनीचवृत्तेऽपि याम्योत्तरव्यासदक्षिणाग्र एव सर्वदा स्फुटग्रहः स्यात्\Dn{} तदा कक्ष्यामण्डलात् प्रतिमण्डलस्थग्रहप्रापिणः कर्णस्य तदुच्चनीचव्यासार्धमेव भुजा, यस्याग्रे ग्रहः\Dn{} कक्ष्यामण्डलपूर्वापरव्यासार्धमेव कोटिः\Dn{} तदा त्रिज्याया मनागधिकः स कर्णः\Dn{}}
\Row{With the center of the orbit circle as center again, draw a circle with that hypotenuse as its radius. Draw an east–west line and a south–north line on it too. The two ends of the diameter of the circle of high and low that passes through the planet touch the circle of the hypotenuse, one to the south and one to the north, equally far from the east end of its diameter. So the diameter of the circle of high and low is the full chord of that arc. Half of it is the Sine. So the radius of the circle of high and low is now just the Sine of the arc between the true and mean positions.}{तत्कर्णतुल्येन व्यासार्धेनापि कक्ष्यामण्डलमध्यमेव मध्यं कृत्वा कर्णवृत्तमालिखेत्\Dn{} तत्रापि पूर्वापररेखां दक्षिणोत्तररेखां च लिखेत्\Dn{} तत्र पूर्वव्यासाग्राद् दक्षिणतश्चोत्तरतश्च तुल्यान्तराले उच्चनीचवृत्तग्रहप्रोतव्यासाग्रं तदितराग्रं च स्पृशतः\Dn{} तत उच्चनीचवृत्तव्यासस्तत्समस्तज्या\Dn{} तदर्धमर्धज्या\Dn{} तस्मात् स्फुटमध्यान्तरचापस्यार्धज्यैव तदानीमुच्चनीचव्यासार्धम्\Dn{}}
\HeadD{Repeating and rescaling the result}
\Row{Since you have to repeat the calculation of the hypotenuse until nothing changes, draw the circle of high and low only with its final radius. And draw the circle of the hypotenuse with the final hypotenuse. This time use the radius of the circle of high and low as a base in repeating the calculation, since its upright is zero. When the planet reaches apogee, there is no base, and I said to repeat the calculation with that radius used just as an upright. In the same way, here multiply the greatest result, which now equals the base, by the hypotenuse and divide by the Radius. Square the base result you get, add it to the square of the orbit radius, which is the upright, and take the square root. That is the hypotenuse. Multiply the greatest result, again taken as the base, by that hypotenuse and divide by the radius. Square the quotient, add it to the square of the radius, and take the square root: that is the next hypotenuse. Use that one too to multiply the original greatest result, divide by the Radius, and use the new greatest result to find the hypotenuse again. Only when the radius of the circle of high and low stays the same and two successive hypotenuses agree do you have the true values of both quantities.}{तत्र कर्णस्याविशेष्यत्वाद् अविशिष्टेनैवोच्चनीचव्यासार्धेनोच्चनीचवृत्तमालेख्यम्\Dn{} अविशिष्टेन च कर्णेन कर्णवृत्तम्\Dn{} अविशेषश्च भुजात्मकेन व्यासार्धेन तदानीं कार्यः, कोट्याः शून्यत्वात्\Dn{} यथोच्चप्राप्तौ भुजाया अभावात् कोट्यात्मकेनैव व्यासार्धेन तदविशेषणमुक्तम्, एवमिदानीमपि भुजातुल्यमप्यन्त्यफलं कर्णेन हत्वा त्रिज्याप्तं भुजाफलं वर्गीकृत्य कक्ष्याव्यासार्धस्य कोट्यात्मकस्य वर्गे युक्त्वा मूलीकुर्यात्\Dn{} स कर्णः\Dn{} तेन पुनर्भुजात्मकमेवान्त्यफलं हत्वा व्यासार्धेन हृत्वाप्तं वर्गीकृत्य व्यासार्धवर्गे युक्त्वा पदीकृतः कर्णः\Dn{} तेनापि प्रथममेवान्त्यफलं हत्वा त्रिज्याप्तान्त्यफलेन मुहुरपि कर्णमानयेत्\Dn{} यदा पुनरुच्चनीचव्यासार्धं कर्णद्वयमप्यविशिष्टं स्यात्, तदैव स्फुटं तद् द्वयम्\Dn{}}
\Row{\PrEn{K043}{43}The circle of the hypotenuse has now been drawn with a radius equal to that final hypotenuse. On it, the Sine of the arc between the mean and true planets is just the final radius of the circle of high and low. The Sine of that interval between mean and true is then measured in minutes of the orbit circle. In minutes of the circle of the hypotenuse, though, that same Sine equals the radius of the circle of high and low that you found at the start. How? Here is the rule of three: if a number of orbit-circle minutes equal to the hypotenuse gives a number of hypotenuse-circle minutes equal to the radius, how many will you get from a number of orbit-circle minutes equal to the final radius of the circle of high and low? Multiply the final greatest result by the radius and divide by the hypotenuse.}{एवमविशिष्टेन कर्णेन तुल्येन व्यासार्धेन कर्णवृत्तं लिखितम्\Dn{} तत्र मध्यमस्फुटग्रहान्तरचापस्यार्धज्या अविशिष्टोच्चनीचवृत्तव्यासार्धतुल्यैव\Dn{} तदानीं कक्ष्यामण्डललिप्ताभिः प्रमितैव सा मध्यमस्फुटान्तरज्या\Dn{} सैव पुनः कर्णकलाप्रमिता प्रथमानीतोच्चनीचव्यासार्धतुल्यैव\Dn{} \PrSa{K043}{43}कथम्\Dn{} एवं हि तत्र त्रैराशिकं~— कक्ष्यामण्डलकलाभिः कर्णतुल्याभिः कर्णवृत्तकला व्यासार्धतुल्या लभ्यन्ते, तदाविशिष्टोच्चनीचवृत्तव्यासार्धतुल्याभिः कलाभिः कियत्य इति\Dn{} तदविशिष्टमन्त्यफलं व्यासार्धेन हत्वा कर्णेन हर्तव्यम्\Dn{}}
\Row{\Mk{mK12.264}{0}{0}{116}{116}But to get that final greatest result, you had simply multiplied the unadjusted greatest result by the final hypotenuse and divided by the radius. Multiply that in turn by the radius and divide by the hypotenuse, and you are back where you started, since the two applications of the rule of three undo each other. That is what the commentary on the \emph{Mahābhāskarīya} says: “Even if you do it, it still comes to just the same.” So for the slow correction the base result does not have to be worked out from the hypotenuse. Apply it on its own to the mean position. But for the fast correction the circle of high and low does not grow or shrink with the hypotenuse, so you calculate the hypotenuse in one step. And before turning the base result into its arc, you do have to multiply it by the radius and divide it by the hypotenuse.}{पूर्वं तु केवलमन्त्यफलमविशिष्टेन कर्णेन हत्वा व्यासार्धहृतमेवाविशिष्टमन्त्यफलम्\Dn{} तदेव पुनर्व्यासार्धेन हत्वा कर्णेन हृतं पूर्वतुल्यमेव स्याद्, यत उभयोस्त्रैराशिककर्मणोर्मिथो वैपरीत्यं स्यात्\Dn{} एतदुक्तं महाभास्करीयभाष्ये~— ‘कृतेऽपि पुनस्तावदेवे’ति\Dn{} तस्मान्मन्दकर्मणि भुजाफलं न कर्णसाध्यम् केवलमेव मध्यमे संस्कार्यम्\Dn{} शीघ्रे तु कर्णवशाद् उच्चनीचवृत्तस्य वृद्धिह्रासाभावात् सकृदेव कर्णः कार्यः\Dn{} भुजाफलमपि व्यासार्धेन हत्वा कर्णेन हृतमेव चापीकार्यम्\Dn{}}
\HeadD{An anomaly of one sign}
\Row{Now when the mean position is one sign beyond the apogee, the anomaly is exactly one sign. On the eccentric circle the planet’s disk is then one sign east of the tip of the apogee line. On the orbit circle too, take the point one sign to the east as center and draw a circle with the radius of the planet’s own circle of high and low. Then draw a line from the center of the orbit circle to the planet on the eccentric circle. That is the true line. It marks the same minute of the circle of the stars all along its length, since it starts at the center of the orbit circle itself. For the center of the orbit circle is the center of the sphere of the stars. Likewise, the line that starts at the center of the orbit circle, passes through the center of the circle of high and low, and reaches its far circumference is the mean line. All along it too there is just one and the same minute of the circle of the stars, since it starts at the center of the sphere of the stars.}{यदा पुनरुच्चादेकराश्यधिकं मध्यमं तदैक एव राशिः केन्द्रम्\Dn{} तदा प्रतिमण्डल उच्चरेखाग्रात् प्रागेकराश्यन्तरे ग्रहबिम्बम्\Dn{} कक्ष्यामण्डलेऽपि प्रागेकराश्यन्तरिते मध्यं कृत्वा स्वोच्चनीचवृत्तव्यासार्धेन वृत्तमालिखेत्\Dn{} कक्ष्यामण्डलकेन्द्रात् पुनः प्रतिमण्डलस्थग्रहप्रापिणीं रेखां कुर्यात्\Dn{} सा स्फुटरेखा\Dn{} तस्यां सर्वत्रैकैव ज्योतिश्चक्रकला, कक्ष्यामण्डलकेन्द्रादेव प्रवृत्तत्वात् तस्याः\Dn{} भगोलमध्यमेव हि कक्ष्यामण्डलमध्यम्\Dn{} एवं कक्ष्यामण्डलकेन्द्रादेव प्रवृत्ता तदुच्चनीचकेन्द्रानुसारिणी उच्चनीचवृत्तापरपरिध्यन्ता या रेखा सा मध्यरेखा\Dn{} तत्रापि सर्वत्रैकैव ज्योतिश्चक्रकला, भगोलमध्यप्रवृत्तत्वादेव\Dn{}}
\Row{Draw the base Sine of the anomaly in the orbit circle too. Draw a line with its ends at the points one sign to either side of the apogee point. Half that line is the eighth Sine. That is the base Sine of the anomaly at this point. It is measured in minutes equal to those of the eccentric circle, not in minutes of the sphere of the stars. On the orbit circle too, draw the full chord of two signs centered on the apogee point. It is equal to the radius. Half of it is the base on that circle too. So the two bases are equal in length. And this one is measured in minutes of the circle of the stars, because the orbit circle has its center at the center of the sphere of the stars. In both cases the distance from the base to the center is the upright. Both of these, too, are equal to the Cosine of the anomaly.}{तत्र कक्ष्यामण्डले केन्द्रभुजाज्या च लेख्या\Dn{} उच्चप्रदेशादुभयत एकराश्यन्तरितप्रदेशोभयाग्रां रेखां लिखेत्\Dn{} तदर्धमष्टमी ज्या\Dn{} सैव तदानीं केन्द्रभुजज्या\Dn{} सा च प्रतिमण्डलकलाभिस्तुल्यकलाभिः प्रमितैव, नैव भगोलकलाप्रमिता\Dn{} कक्ष्यामण्डलेऽप्युच्चप्रदेशमभितो राशिद्वयसमस्तज्या व्यासार्धतुल्या लेख्या\Dn{} तदर्धमेव तद्गतापि भुजा\Dn{} एवमेते उभे अपि तुल्यपरिमाणे\Dn{} सा ज्योतिश्चक्रकलाप्रमिता च, कक्ष्यामण्डलभगोलनाभिगतत्वात्\Dn{} उभयत्रापि भुजाकेन्द्रान्तरालं कोटिः\Dn{} ते अपि केन्द्रकोटिज्यातुल्ये\Dn{}}
\Row{\PrEn{K044}{44}Likewise, divide the circle of high and low into 12 parts, mark a point a twelfth of its circumference to either side of the tip of the mean line, and draw a line through the two points. Half of it is the base result. Here too the upright result is the radius less the arrow of that chord. The upright result is just the distance that the base-result Sine lies above or below the circumference of the orbit circle. Find those two results by the rule of three from the radius of the circle of high and low, using the other base and upright of the anomaly and the radius. Or use the circumference of the circle of high and low and the circumference of 360 degrees.}{एवमुच्चनीचवृत्तेऽपि द्वादशधा विभक्ते मध्यरेखाग्रत उभयभागेऽपि तद्द्वादशांशतुल्यान्तरे बिन्दुद्वयं कृत्वा तद्द्वयप्रापिणीं रेखां कुर्यात्\Dn{} तदर्धं भुजाफलम्\Dn{} \PrSa{K044}{44}तत्रापि तच्छरोनं व्यासार्धं कोटिफलम्\Dn{} तच्च कक्ष्यापरिधेरुपर्यधो वा यावदन्तरे भुजाफलज्या तावदेव कोटिफलमपि\Dn{} ते पुनरन्याभ्यां केन्द्रभुजाकोटिभ्यां व्यासार्धेन च उच्चनीचवृत्तव्यासार्धात् त्रैराशिकेनानीयेते\Dn{} यद्वोच्चनीचवृत्तपरिधिना षष्टिशतत्रयभागपरिधिना च\Dn{}}
\Row{\Mk{mK12.296}{0}{0}{117}{117}The rule of three works because this triangle on the circle of high and low has the same shape as the two larger triangles on the orbit circle and the eccentric circle. They have the same shape because the base arcs occupy equal fractions of the circles, and so do the upright arcs. In all three circles the arc of the base is a twelfth of its own circumference and the arc of the upright is twice that, which is why all three triangles have the same shape. How do we know here that the arc from the point where the tip of the mean line cuts the upper part of the circle of high and low to the center of the planet’s body, and the arcs on the other two circles from their apogee points to the mean and true planets, are equal fractions of their respective circles?}{उच्चनीचवृत्तगतस्यैतस्य त्र्यश्रस्य कक्ष्याप्रतिमण्डलगतयोर्महतोश्चाकारसाम्यात् त्रैराशिकयोग्यत्वम्\Dn{} आकारसाम्यं च भुजाकोटिचापयोर्वृत्तांशसाम्यादेव सिद्धम्\Dn{} अत्र हि त्रिष्वपि वृत्तेषु स्वपरिधिद्वादशांश एव भुजाचापं, तद्द्विगुणं कोटिचापमित्याकारसाम्यं त्रयाणाम्\Dn{} कथमिहोच्चनीचवृत्तोपरिभागात् मध्यरेखाग्रच्छिन्नात् प्रभृति ग्रहघनमध्यान्तस्य परिधिभागस्येतरयोश्चोच्चप्रदेशात् प्रभृति मध्यमस्फुटग्रहावधिकस्य स्वस्ववृत्तापेक्षया समांशत्वम्\Dn{}}
\HeadD{The three matching triangles}
\Row{First you need to understand this principle about circles. The arc between the tips of the two radii, the one that forms the hypotenuse and the one that follows the arrow, is the arc of that half-chord. Even if you swap those two radii, exchanging the midpoint and the end of the arc, the base and upright stay the same. How do you swap them? Make the point where the tip of the old Sine touches the circumference the midpoint of the arc, and put the tip of the new Sine where the old arrow touches. Then the radius that used to follow the arrow becomes the hypotenuse, and the old hypotenuse now follows the arrow. The part of the radius left after subtracting the arrow is the upright. So the triangle has exactly the same shape in both constructions.}{तत्रायं वृत्तगतो न्यायः प्रथममवगन्तव्यः\Dn{} कर्णात्मकस्य व्यासार्धसूत्रस्य शरानुसारिणश्चाग्रद्वयान्तरालं हि तदर्धज्याचापम्\Dn{} तत्र तयोर्व्यासार्धयोश्चापमध्याग्रयोश्च व्यत्ययेऽपि तुल्ये एव भुजाकोट्यौ\Dn{} कथं तयोर्व्यत्यासः\Dn{} पूर्वं यत्र ज्याग्रं परिधौ स्पृशति तत्र चापमध्यं कल्पयित्वा यत्र च पूर्वशरः स्पृशति तत्र जीवाया अग्रं च यदा स्यात्, तदा पूर्वं यच्छरानुसारिव्यासार्धं तदेवेदानीं कर्णत्वमापन्नं, यत् पूर्वं कर्णात्मकं तदिदानीं शरानुसारि च\Dn{} तत्र शरावशिष्टभाग एव कोटिः\Dn{} एवमुभयोरपि कल्पनयोस्तुल्याकारमेव तत् त्र्यश्रम्\Dn{}}
\Row{Here too, on the orbit circle, the Sine measured from where the mean line meets the circle to where the apogee line meets it is still the base Sine of the anomaly. Its upright now lies on the mean planet’s line. The hypotenuse lies on the line of high and low. The very same figure works in the same way on the eccentric circle. Likewise, on the circle of high and low, the radius with the planet at its tip follows the line of high and low. If you take it as the hypotenuse, it too runs in the same direction as the other two hypotenuses, which follow the line of high and low.}{एवमत्रापि कक्ष्यामण्डले यत्र मध्यरेखासंयोगस्तत्प्रभृत्युच्चरेखायोगाग्रा या जीवा सापि केन्द्रभुजाज्यैव\Dn{} तत्कोटिस्तदानीं मध्यमग्रहरेखागता\Dn{} कर्णश्चोच्चनीचरेखागतः\Dn{} एवं तदेव क्षेत्रं प्रतिमण्डलेऽपि तादृशमेव\Dn{} एवमुच्चनीचवृत्तेऽपि यस्य व्यासार्धस्याग्रे ग्रहस्तद्व्यासार्धमुच्चनीचरेखानुसार्येव\Dn{} तस्य कर्णत्वेऽन्यत्राप्युच्चनीचरेखानुसारिणौ यौ कर्णौ ताभ्यां समदिक्कत्वमस्यापि स्यात्\Dn{}}
\Row{\PrEn{K045}{45}Now the mean planet’s line runs from the center of the orbit circle through the center of the circle of high and low. The distance along that line from the center of the circle of high and low to the base result is the upright result. That is the upright in that circle. The upright in the orbit circle lies on the same line. Likewise, take the hypotenuse that runs from the center to the apogee: its base is just the Sine measured from the mean planet on the orbit circle to the apogee. The base in the circle of high and low runs in the same direction as that Sine. That base is called the base result.}{या पुनः कक्ष्यामण्डलकेन्द्रात् प्रवृत्ता उच्चनीचवृत्तमध्यगामिनी मध्यमग्रहरेखा तस्यामुच्चनीचवृत्तकेन्द्रस्य तद्गतभुजाफलस्य च यद्विवरं तत् कोटिफलम्\Dn{} सा च तद्वृत्ते कोटिः\Dn{} कक्ष्यामण्डलेऽपि तद्गता कोटिः\Dn{} एवं केन्द्रोच्चान्तरालकर्णस्य या पुनस्तद्भुजा कक्ष्यामण्डलस्थमध्यग्रहात् प्रभृति तदुच्चाग्रान्ता जीवैव सा\Dn{} \PrSa{K045}{45}तया समानदिक्कैवोच्चनीचवृत्तगता भुजापि\Dn{} यस्या भुजाफलसंज्ञा\Dn{}}
\Row{The greater and smaller uprights lie on one and the same mean planet’s line, just on different stretches of it. Take the radius from the center of the orbit circle to the mean planet. The lower segment left after subtracting its arrow is the greater upright. The other upright lies on the stretch of that line outside the orbit circle. It is the north–south apogee radius with the planet at its tip, less the arrow of the base result in the circle of high and low. So the uprights in the orbit circle and the circle of high and low are simply two segments of one straight line. Plainly, then, they run in the same direction. The hypotenuse also runs north–south in both circles. We showed this figure of a base, an upright, and a hypotenuse with the apogee at the end of Sagittarius and the planet one sign east of it. Whenever the apogee is placed at the end of Sagittarius, all three hypotenuses likewise run north–south, and their uprights follow the direction of the mean line.}{तत्रैकस्यां ग्रहमध्यमरेखायामेव प्रदेशभेद एव महती कोटिश्चाल्पा च\Dn{} कक्ष्यामण्डलकेन्द्रात् प्रभृति यद् व्यासार्धं मध्यमग्रहान्तं स्मिन् तच्छररहितो योऽधःखण्डः स एव महती कोटिः\Dn{} तस्यां रेखायां यः कक्ष्यामण्डलाद् वहिर्गतो भागस्तस्मिन्नुच्चनीचवृत्तभुजाफलशरोनो दक्षिणोत्तरायतस्योच्चव्यासार्धस्य ग्रहस्पृष्टाग्रस्य कोटिः\Dn{} तस्माद् ऋज्व्यामेकस्यामेव रेखायां द्वावेव खण्डौ कक्ष्यामण्डले उच्चनीचवृत्ते च कोट्याः\Dn{} तस्मात् तयोरेकदिङ्मार्गगतत्वं विस्पष्टमेव\Dn{} कर्णोऽप्युभयत्र दक्षिणोत्तरायत एव\Dn{} उच्चस्य चापान्तस्थितिकल्पनायां ततः प्रागेकराश्यन्तरे ग्रहे च यदेतद् भुजाकोटिकर्णक्षेत्रं प्रदर्शितम्, एवमेव सर्वदाप्युच्चे चापान्तस्थे कर्णत्रयस्य दक्षिणोत्तरायतत्वं, तत्कोटीनां मध्यमरेखादिगनुसारित्वं च\Dn{}}
\Row{Two of the uprights lie on the mean line itself. The other is part of the radius from the center of the eccentric circle to the point on its circumference occupied by the planet. There too, the upright is just the radius less the arrow of the Sine measured from the planet to the apogee. It too runs in the direction of the mean line. This works precisely because the radius from the center of the eccentric circle to the planet’s disk is not the true line. The true line runs from the center of the orbit circle itself and passes through the planet. The line from the center of the eccentric circle through the true planet and the mean line from the center of the orbit circle stay the same distance apart throughout. So they run in the same direction, and the true line, which meets both at their tips, is the hypotenuse.}{तासु द्वे मध्यमरेखायामेवावस्थिते\Dn{} इतरा च प्रतिमण्डलकेन्द्रात् प्रभृति ग्रहाक्रान्तपरिध्यन्तं यद् व्यासार्धं तस्यैकदेश एव\Dn{} तत्रापि कोटिर्ग्रहात् प्रभृत्युच्चाग्रजीवायाः शरेणोनव्यासार्धमेव\Dn{} सा च मध्यरेखादिगनुसारिण्येव\Dn{} प्रतिमण्डलकेन्द्रात् प्रभृति ग्रहबिम्बान्तस्य व्यासार्धस्य स्फुटरेखात्वाभावादेवैतद् युज्यते\Dn{} स्फुटरेखा हि कक्ष्यामण्डलकेन्द्रादेव प्रवृत्ता ग्रहावगाहिनी\Dn{} प्रतिमण्डलकेन्द्रात् प्रवृत्तायाः स्फुटग्रहावगाहिन्याः कक्ष्यामण्डलकेन्द्रात् प्रवृत्ताया मध्यमरेखायाश्चान्तरालं सर्वत्र तुल्यमेवेत्युभयोरेकदिङ्मार्गगतत्वं, स्फुटरेखायास्तदुभयाग्रस्पृष्टत्वात् तत्कर्णत्वं च युज्यत एव\Dn{}}
\HeadD{Finding the slow correction}
\Row{\Mk{mK12.333}{0}{0}{118}{118}So here is the rule of three for finding the base and upright results from the base and upright of the anomaly. If the base on a circumference of 360 degrees is the base Sine of the anomaly, what is the base on the Sun’s circle of high and low, which measures 13\,\Fr{1}{2} degrees? That gives the Sine that is the base result in its own circle of high and low. This very Sine is also the Sine of the difference between the mean and true positions in the circle of the hypotenuse. Use the same rule of three for the upright result: if the upright is this much for 360 degrees, how much is it for 13\,\Fr{1}{2} degrees? That gives the result. As before, the base result too need not be found by means of the hypotenuse, because the circle shrinks to match the hypotenuse.}{ततः केन्द्रभुजाकोटिभ्यां कोटिभुजाफलानयन एवं त्रैराशिकं~— यदि षष्ट्यधिकशतत्रयभागपरिधौ केन्द्रभुजाज्यैव भुजा, तदा सार्धत्रयोदशभागमिते रवेरुच्चनीचवृत्ते कियती भुजेति स्वोच्चनीचवृत्तगतभुजाफलज्या लभ्यते\Dn{} सैव कर्णवृत्तेऽपि मध्यमस्फुटान्तरज्या\Dn{} कोटिफलस्याप्येवमेव त्रैराशिकं~— यदि षष्टिशतत्रयभाग इयती कोटिस्तदा सार्धत्रयोदशभागे कियती कोटिः इति फलं लभ्यते\Dn{} प्राग्वदेव भुजाफलस्यापि कर्णसाध्यत्वाभावः कर्णानुरूपवृत्तह्रासनिमित्तः\Dn{}}
\Row{\PrEn{K046}{46}But how can the base result in the circle of high and low also be the Sine of a stretch of the circumference of the circle of the hypotenuse? Look at it in the circle of the hypotenuse. The minutes between the points where the mean line and the true line touch that circle give exactly the difference between the true and mean positions. The line of the hypotenuse there is as long as the radius of that circle. The mean line extends beyond the circle of the hypotenuse to reach the upper part of the circle of high and low. So the two circles have arrows of different lengths and arcs of different lengths, but their Sine does not differ. The two portions have one and the same Sine. And that base Sine is measured in minutes of the circle of the hypotenuse itself. As it is said:}{कथं पुनरुच्चनीचवृत्तगतं भुजाफलं कर्णमण्डलपरिध्येकदेशज्या च स्यात्\Dn{} तच्च तत्कर्णवृत्ते द्रष्टव्यम्\Dn{} कर्णवृत्तेऽपि मध्यरेखा स्फुटरेखा च यत्र स्पृशति तदन्तरालगा लिप्ता एव स्फुटमध्यमान्तरम्\Dn{} \PrSa{K046}{46}तत्र कर्णरेखा तद्व्यासार्धतुल्यैव\Dn{} मध्यमरेखा कर्णवृत्ताद् बहिर्गतोच्चनीचवृत्तोर्ध्वप्रदेशप्राप्त्यर्थम् इति तयोरुभयोरपि वृत्तयोः शरयोः परिमाणभेदः स्यात्, तच्चापयोश्च, न पुनर्जीवायाः\Dn{} एकैव हि तयोस्तद्भागस्य जीवा\Dn{} सा च भुजाज्या कर्णवृत्तकलामितैव\Dn{} तदुक्तं~—}
\VerseQ{The swing of the planet that there is on the orbit is the one on the slow circle of low and high. \Src{\emph{Āryabhaṭīya} 3.25}}{“कक्ष्यायां ग्रहवेगो यो भवति स मन्दनीचोच्चे”}
\Row{So it is the arc of that Sine that you must now subtract from the mean planet. Because the true planet is nearer the apogee, the base result is negative in the half beginning with Aries and positive in the half beginning with Libra. That is the reasoning behind finding the true planet from the base result. Āryabhaṭa does not intend us to repeat until nothing changes here: that would lead to a regress without end. Repeating until nothing changes is unwarranted, and a shorter way is possible, so that procedure is simply unsound. For what he himself brings up from the sea of true and false knowledge is only the finest true knowledge. He will say at the end of the treatise:}{इति\Dn{} तस्मात् तस्याश्चापमेव तदा मध्यमग्रहात् त्याज्यम्\Dn{} उच्चासन्नत्वात् स्फुटग्रहस्य भुजाफलं मेषादावृणं, तुलादौ धनं च इति भुजाफलस्फुटयुक्तिः\Dn{} अत्राविशेषणमार्यभटस्य नाभिप्रेतम्, अनवस्थयानन्त्यात्\Dn{} अयुक्तत्वादविशेषणस्य सम्भवल्लघूपायत्वाच्चासदेव तत्\Dn{} यतः सदसज्ज्ञानसमुद्रात् सज्ज्ञानोत्तममेव स्वयमुद्ध्रियते\Dn{} वक्ष्यति शास्त्रान्ते~—}
\VerseQ{From the sea of true and false knowledge I have brought up, by the kindness of the deity, in the boat of my own understanding, the finest jewel of true knowledge, which had sunk in it. \Src{\emph{Āryabhaṭīya} 4.49}}{“सदसज्ज्ञानसमुद्रात् समुद्धृतं देवताप्रसादेन\Dn{}\\ सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn{}”}
\HeadD{The slow hypotenuse in one step}
\Row{You can find the slow hypotenuse in just one step, without repeating until nothing changes. I hinted at that in my \emph{Darpaṇa}:}{इति\Dn{} अविशेषणं विना सकृत्कर्मणा वापि मन्दकर्णः साध्यः\Dn{} तच्च मया दर्पणे सूचितं~—}
\VerseQ{For the slow correction, find the orbit itself from the base and the rest in divisions of the circle of the hypotenuse. \Src{\emph{Siddhāntadarpaṇa}}}{“कर्णवृत्तांशबाह्वाद्यैर्मान्दे कक्ष्यैव नीयताम्\Dn{}”}
\Row{\Mk{mK12.358}{493}{495}{0}{0}Here, work backward from the true orbit radius to find just the mean orbit radius. That avoids making each depend on the other, saves work, and gives an exact result. How does it avoid making each depend on the other? That is why I say, “from the base and the rest in divisions of the circle of the hypotenuse.” Use the base and upright results and the hypotenuse, or the true base, the greatest result, and so on, measured in units each equal to 1/21,600 of the circle of the hypotenuse at that moment. Once you know those quantities in units of the true orbit, find the mean orbit radius in minutes of the true orbit itself. Or use that radius in a rule of three to get the final hypotenuse. How? If the mean orbit radius found by working backward contains the Radius in minutes of its own circle, how many minutes of the mean orbit do you get for the Radius in minutes of the true orbit, which is what the true orbit radius contains? That gives the hypotenuse in minutes of the mean orbit.}{स्फुटकक्ष्याव्यासार्धेन कर्णविपरीतकर्मणा मध्यकक्ष्याव्यासार्धमेवात्रानीयताम् इतरेतराश्रयपरिहारार्थं लाघवाय सूक्ष्मत्वाय च\Dn{} कथं पुनरिहेतरेतराश्रयदोषो न स्यादित्यत आह~— कर्णवृत्तांशबाह्वाद्यैरिति\Dn{} तात्कालिककर्णवृत्तखखषड्घनांशेन मापकेन मात्वा ज्ञातैर्बाह्वाद्यैः बाहुकोटिफलकर्णैः स्फुटबाह्वन्त्यफलादिभिर्वा\Dn{} तेषां स्फुटकक्ष्यामितानां ज्ञातत्वात् स्फुटकक्ष्याकलामितमेवात्र मध्यकक्ष्याव्यासार्धं साध्यम्\Dn{} तेन त्रैराशिके वाविशेषकर्णस्स सेत्स्यति\Dn{} कथम्\Dn{} यद्यस्मिन् विपरीतकर्मणानीते मध्यकक्ष्याव्यासार्धे स्वकलास्त्रिज्यातुल्याः सन्ति, तदा स्फुटकक्ष्याव्यासार्धगताभिस्त्रिज्यातुल्याभिस्तत्कलाभिर्मध्यकक्ष्याकलाः कियत्यो लभ्यन्त इति मध्यकक्ष्याकलाप्रमितः कर्णो लभ्यते\Dn{}}
\Row{\PrEn{K047}{47}\Mk{mK12.365}{0}{0}{119}{119}The same goes for the radius of the eccentric circle found from the greatest result and the rest. The square of the Radius divided by that radius gives the final hypotenuse, because the orbit circle and the eccentric circle are equal. Or, wherever a calculation calls for the Radius and the hypotenuse, use instead the orbit radius found by working backward and the true orbit radius, which is equal to the Radius. My teacher put it this way:}{अन्त्यफलादिभिरानीतेन प्रतिमण्डलव्यासार्धेनाप्येवमेव त्रिज्यावर्गात् तेन हृतोऽविशेषकर्णः स्यात्, तुल्यत्वात् कक्ष्याप्रतिमण्डलयोः\Dn{} यद्वा यत्र यत्र त्रिज्यया कर्णेन च कर्म कार्यं स्यात् तत्र तत्र विपरीतकर्मणानीतेन कक्ष्याव्यासार्धेन त्रिज्यातुल्येन स्फुटकक्ष्याव्यासार्धेन च कर्म कार्यम्\Dn{} \PrSa{K047}{47}तच्चोक्तमस्मदाचार्यैः~—}
\VerseQ{Wherever the hypotenuse occurs, use half the diameter; where the radius occurs, use the inverse hypotenuse. \Src{\emph{Tantrasaṅgraha}}}{“सर्वत्र विष्कम्भदलं श्रुतौ वा व्यासार्धके स्याद् विपरीतकर्णः\Dn{}”}
\Row{The only requirement is that you do the calculation with the mean and true orbit radii measured in the same unit. The unit itself need not always be the same. The word “itself” shows how much work this saves. We have worked out or heard of four ways of finding the hypotenuse in one step. For three of them there are also verses by Mādhava:}{एतेनैव मापकेन मिताभ्यां मध्यस्फुटकक्ष्याव्यासार्धाभ्यां कर्म कार्यम् इत्येव नियमः, न पुनर्मापकेन सदैव तुल्येन भाव्यमिति च\Dn{} एवं सत्यतिलाघवं स्यादित्येवकारेण द्योत्यते\Dn{} सकृत्कर्णानयने चत्वारः प्रकारा अस्माभिरवगताः श्रुताश्च\Dn{} पुनस्त्रयाणां माधवोक्ताः श्लोकाः~—}
\VerseQ{\Mk{mK12.373}{0}{0}{120}{120}Take the square root of the difference between the squares of half the diameter and the base result. Subtract the upright result when the anomaly is in the half beginning with Capricorn, and add it in the half beginning with Cancer. That is the hypotenuse for working backward.}{“विस्तृतिदलदोःफलकृतिवियुतिपदं कोटिफलविहीनयुतम्\Dn{}\\ केन्द्रे मृगकर्किगते स खलु विपर्ययकृतो भवेत् कर्णः\DDn{}}
\VerseQ{Divide the square of the Radius by that. You have the hypotenuse without the trouble of repeating until nothing changes. \Src{\emph{Tantrasaṅgraha}}}{तेन हृता त्रिज्याकृतिरयत्नविहितोऽविशेषकर्णः स्यात्\Dn{}”}
\Row{\Mk{mK12.375}{496}{496}{0}{0}That is one way. The wealthy Kauṣītaki heard me set out another procedure and put it into an anuṣṭubh verse:}{इत्येकः प्रकारः\Dn{} अन्यदपि कर्मास्माभिरुपन्यस्यमानं श्रुत्वाढ्येन कौषीतकिनानुष्टुभा निबद्धम्\Dn{}}
\VerseQ{\Mk{mK12.377}{0}{0}{121}{121}Multiply the Radius by the base Sine of the mean Sun less its own apogee, and divide by the base Sine of the true Sun less its own apogee. That gives the hypotenuse. \Src{\emph{Siddhāntadarpaṇa}}}{“स्वोच्चोनमध्यमार्कस्य भुजाज्याघ्ना त्रिजीवका\Dn{}\\ स्वोच्चहीनस्फुटार्कस्य दोर्ज्याभक्ता श्रुतिर्भवेत्\DDn{}”}
\Row{On my travels I heard another anuṣṭubh verse of Mādhava’s on the same subject, from an astronomer from the Mūṣika country:}{इति\Dn{} तद्विषयमप्यनुष्टुबन्तरं माधवोक्तं मूषिकदेशजाद् दैवज्ञात् पर्यटता श्रुतं मया~—}
\VerseQ{Subtract the apogee from the mean and from the true position, and take both bases. Multiply the Radius by the first base Sine and divide by the second. That gives the hypotenuse.}{“मध्यतः स्फुटतश्चोच्चमुज्झित्वा तद्भुजे उभे\Dn{}\\ गृहीत्वा दोर्ज्यया त्रिज्या हतान्त्याप्ता श्रुतिर्भवेत्\DDn{}”}
\HeadD{What happens at zero}
\Row{Someone there objected, “Then the hypotenuse for the Sun and Moon would have to equal the Radius at apogee and perigee.” That told me he did not know how to work with zero. How then does working with zero answer the objection? Bhāskara showed how:}{इति\Dn{} तस्य दूषणं चोवाच कश्चित् तत्रत्यः~— एवं सति रवीन्द्वोरुच्चनीचसमयोः कर्णस्त्रिज्यातुल्यत्वमापेति\Dn{} तेन शून्यपरिकर्मानभिज्ञोऽयमित्यस्माभिरवगतम्\Dn{} कथं पुनः शून्यपरिकर्मणैतद् दूषणं परिह्रियते\Dn{} तच्च भास्करेण प्रदर्शितं~—}
\VerseQ{Keep the zero multiplier in mind for the rest of the calculation.}{“खगुणश्चिन्त्यश्च शेषविधौ\DDn{}}
\VerseQ{When the multiplier has been zero and zero then becomes the divisor, understand that the quantity itself is unchanged. \Src{\emph{Līlāvatī}}}{शून्ये गुणके जाते खं हारश्चेत् पुनस्तदा राशिः\Dn{}\\ अविकृत एव ज्ञेयः”}
\Row{\PrEn{K048}{48}\Mk{mK12.388}{0}{0}{122}{122}When the planet is at its apogee, the base Sines of the mean and true positions are both zero. Even so, when they serve as multipliers, this principle lets us distinguish them. For even when the Moon is at its apogee, you get the zero that is the true base Sine by multiplying the zero mean Sine by 73 and dividing by 80. So if the true multiplier is represented by 73, the mean multiplier is represented by 80. Multiply the Radius by 80 for the mean base Sine and divide by 73 for the true base Sine. That gives the hypotenuse. At perigee, multiply the Radius by 80 as before, but divide by 87. The quotient is the hypotenuse. Working with zero in this way is very useful in calculating the planets.}{इति\Dn{} यद्यपि ग्रहस्योच्चसाम्ये मध्यमस्फुटभुजे उभे अपि शून्ये, तथापि तयोर्गुणकारभूतयोरनया युक्त्या विशेषः स्यात्\Dn{} यतश्चन्द्रतुङ्गयोः साम्येऽपि मध्यमगुणाच्छून्यभूतात् त्रिसप्तत्या हतादशीत्या लब्धः स्फुटभुजागुणः शून्यात्मकः\Dn{} \PrSa{K048}{48}ततस्तयोः स्फुटस्य त्रिसप्ततिसङ्ख्यत्वे मध्यमगुणस्याशीतिसंख्यत्वं स्यात्\Dn{} तेनाशीतिसङ्ख्यया मध्यमभुजज्यया त्रिज्यां हत्वा स्फुटभुजज्यया त्रिसप्तत्या हृत्वा हि कर्णः\Dn{} नीचसाम्ये तु अशीत्यैव त्रिज्यां हत्वा सप्ताशीत्या हृत्वा लब्धं कर्णः\Dn{} एवंविधं शून्यपरिकर्म ग्रहगणितेषु बहूपयोगि\Dn{}}
\Row{That is why it is said that this mathematics is of great use in the calculation of the planets.}{अत उक्तम्~— अस्य गणितस्य ग्रहगणिते महानुपयोग इति,}
\VerseQ{\Mk{mK12.396}{497}{498}{123}{123}Multiply half the desired ascensional difference by 5 and divide by the equinoctial shadow. Correct the first Sine of the ascensional difference by that result, then divide by the length of the day less 10. That gives the midday shadow.}{“पञ्चघ्नेष्टचरार्धेन पलभाप्तेन संस्कृतात्\Dn{}\\ आद्याच्चरगुणादह्ना दिगूनेन दिनार्धभा\DDn{}”}
\Row{That rule is Muñjāla’s. Someone who does not know how to work with zero would likewise claim that the rule fails at the equator. Enough of this digression. Let us get back to the matter at hand.}{इति वदतो मुञ्जालकस्यापि\Dn{} एतादृश्यव्याप्तिर्निरक्षदेशगोद्भाव्या शून्यपरिकर्मानभिज्ञैः\Dn{} अलमतिविस्तरेण. प्रकृतमनुसरामः\Dn{}}
\HeadD{Recovering the mean Sun and Moon}
\Row{\Mk{mK12.400}{499}{499}{0}{0}While I was still a boy living in my teacher’s household, I proved Mādhava’s procedure for finding the base and upright results in the calculation of the hypotenuse. I also showed how, in Āryabhaṭa’s system, to find the mean Sun and Moon from their true positions without repeating until nothing changes. That included another one-step method for finding the hypotenuse. My teacher put it into five upajāti verses then and there:}{मया गुरुकुले वसता बाल्य एव माधवोक्तं दोःकोटिफलसाधनं कर्णविषयं तत् कर्मोपपाद्य रवीन्द्वोः स्फुटेन मध्यमानयनमप्यार्यभटपक्षेऽविशेषं विनोपपादितं . तत्रान्तर्भूतं कर्णानयनसकृत्कर्मान्तरमपि\Dn{} निबद्धं च तत् तदैवास्मद्गुरुभिः पञ्चभिरुपजातिभिः~—}
\VerseQ{Here is how to find the mean Sun from the true Sun. Subtract the Sun’s apogee and take the base Sine and the Cosine. In the half beginning with Capricorn, take the two quantities, the one called the greatest result and the upright,}{“अर्कस्फुटेनानयनं प्रकुर्यात् स्वमध्यमस्यात्र वितुङ्गभानोः\Dn{}\\ भुजागुणं कोटिगुणं च कृत्वा मृगादिकेन्द्रेऽन्त्यफलाख्यकोट्योः\DDn{}}
\VerseQ{\Mk{mK12.403}{0}{0}{124}{124}and find their difference. In the half beginning with Cancer, take their sum instead. Square the result, add the square of the base, and take the square root. That is the inverse hypotenuse. The square of the Radius divided by it is the hypotenuse.}{भेदः कुलीरादिगते तु योगस्तद्वर्गयुक्ताद् भुजवर्गतो यत्\Dn{}\\ पदं विपर्यासकृतः स कर्णस्त्रिज्याकृतेस्तद्विहृतस्तु कर्णः\DDn{}}
\VerseQ{Multiply the Sine of the Sun less its apogee by that hypotenuse and divide by half the diameter. In the first quadrant, add the arc of the quotient to the Sun’s own apogee. In the second, subtract the arc from half a revolution and add that to the apogee.}{तेनाहतामुच्चविहीनभानोर्जीवां भजेद्व्यासदलेन लब्धम्\Dn{}\\ स्वोच्चे क्षिपेच्चापि तमाद्यपादे चक्रार्धतः शुद्धमपि द्वितीये\DDn{}}
\VerseQ{In the third quadrant, add the arc to half a revolution, and in the fourth subtract it from a full revolution. This gives the more exact mean position. Use the first quadrant as long as there is an excess here}{चक्रार्धयुक्तं तु तृतीयपादे संशोधितं मण्डलतश्चतुर्थे\Dn{}\\ एवं कृतः सूक्ष्मतरस्तु मध्यः पूर्वं पदं यावदिहाधिकं स्यात्\DDn{}}
\VerseQ{of the Cosine over the greatest result. Start the fourth quadrant, too, only when the upright is greater here. Wherever the hypotenuse occurs, use half the diameter; where the radius occurs, use the inverse hypotenuse. \Src{\emph{Tantrasaṅgraha}}}{अन्त्यात् फलात् कोटिगुणश्चतुर्थे त्वारभ्यते यद्यधिकात्र कोटिः\Dn{}\\ सर्वत्र विष्कम्भदलं श्रुतौ वा व्यासार्धके स्याद् विपरीतकर्णः\DDn{}”}
\Row{Here it is the radius of the eccentric circle that you find by working backward. The proof is just the one for the eccentric circle procedure, because this reverses that procedure. I also heard a different one-step method of Mādhava’s for finding the mean planet from the true planet:}{अत्र प्रतिमण्डलगतं व्यासार्धं विपरीतकर्मणानीयते\Dn{} प्रतिमण्डलकर्मोक्तैवास्यापि युक्तिः, तद्वैपरीत्यादस्य\Dn{} स्फुटेन मध्यमानयने सकृत्कर्मान्यादृशं माधवोक्तमपि श्रुतम्~—}
\VerseQ{\PrEn{K049}{49}\Mk{mK12.410}{0}{0}{125}{125}For the Sun and Moon, subtract the slow apogee from the true position and find the resulting base and upright results. Reverse the corrections in the halves beginning with Cancer and Capricorn, and find the hypotenuse in one step. Multiply the Radius by the base result, divide by the hypotenuse, and turn the quotient into its arc. To get the mean planet, add this to the true planet when the anomaly is in the half beginning with Aries, and subtract it in the half beginning with Libra. \Src{\emph{Tantrasaṅgraha}}}{\PrSa{K049}{49}“अर्केन्द्वोः स्फुटतो मृदूच्चरहिताद् दोःकोटिजाते फले\\ नीत्वा कर्किमृगादितो विनिमयेनानीय कर्णं सकृत्\Dn{}\\ त्रिज्यादोःफलघाततः श्रुतिहृतं चापीकृतं तत् स्फुटे\\ केन्द्रे मेषतुलादिके धनमृणं तन्मध्यसंसिद्धये\DDn{}”}
\Row{Here too, what you find is the eccentric circle’s radius in minutes of the circle of the hypotenuse. Reverse the correction to the radius by the upright result in the halves beginning with Capricorn and Cancer. Then take the square root of the sum of the squares of that corrected radius and the true base result, just as for a hypotenuse. For the base is the base result from the true position less the apogee. It makes sense to take the true orbit radius corrected by that upright result as the upright, and the eccentric circle’s radius as the hypotenuse.}{इति\Dn{} अत्रापि प्रतिमण्डलव्यासार्धमेव कर्णवृत्तकलाप्रमितं मृगकर्क्यादितो विनिमयेन कोटिफलं व्यासार्धे संस्कृत्य तस्य स्फुटभुजाफलस्य च वर्गयोगं मूलीकृत्य कर्णवदेवानीयते\Dn{} उच्चोनस्फुटदोःफलस्य भुजात्वात्\Dn{} तत्कोटिफलसंस्कृतस्फुटकक्ष्याव्यासार्धस्य कोटित्वं च प्रतिमण्डलव्यासार्धस्य कर्णत्वं च युज्यत एव कल्पयितुम्\Dn{}}
\Row{How? The true orbit radius runs from the center of the orbit circle to the center of the planet’s disk on the eccentric circle. The true base Sine is the Sine of the arc between the true line and the line of high and low on the circle of the hypotenuse. Here we take that Sine as measured from the true planet, with its tip on the line of high and low. So the true line itself is the radius at the beginning of the quadrant for this Sine. A segment of the line of high and low itself is the hypotenuse.}{कथम्\Dn{} कक्ष्यामण्डलकेन्द्रात् प्रभृति प्रतिमण्डलस्थग्रहविम्वमध्यान्तं हि स्फुटकक्ष्याव्यासार्धम्\Dn{} कर्णमण्डलगतस्फुटसूत्रोच्चनीचरेखान्तरालज्या च स्फुटभुजाज्या\Dn{} सा चात्रोच्चनीचरेखाग्रा स्फुटग्रहात् प्रवृत्ता कल्प्यते\Dn{} ततः स्फुटसूत्रमेवास्य पदादिगतं व्यासार्धम्\Dn{} उच्चनीचरेखाभाग एव कर्णः\Dn{}}
\Row{In the circle of high and low centered at the center of the orbit circle, the base result likewise touches the tip of the line of high and low. The upright result is the distance between that base result and the center of the circle, along the true line. In the half beginning with Capricorn, the radius less that upright result is the upright. The base result is the base. So the square root of the sum of their squares is the hypotenuse. Its end that touches the base lies at the crossing of the apogee line and the slow circumference, so it is at the center of the eccentric circle. Its other end is at the planet, which shows that it reaches the circumference of the eccentric circle. This, and the fact that it is not equal to the Radius, makes sense precisely because it is measured in units of the circle of the hypotenuse. In the half beginning with Capricorn those minutes are larger, so this radius takes a smaller number of them. In the half beginning with Cancer they are smaller, so its number is greater than the Radius.}{कक्ष्यामण्डलमध्यस्थोच्चनीचवृत्तेऽपि भुजाफलम् उच्चनीचरेखाग्रस्पृष्टम्\Dn{} कोटिफलं च तत्केन्द्रान्तरालं स्फुटसूत्रगतम्\Dn{} मकरादौ तदूनं व्यासार्धं कोटिः\Dn{} भुजाफलं च भुजा\Dn{} ततस्तद्वर्गयोगमूलं कर्णः\Dn{} तस्य भुजास्पृष्टाग्रस्य उच्चरेखामन्दपरिधिस्थयोगगतत्वादेव प्रतिमण्डलनाभिगतत्वम्, इतराग्रस्य ग्रहावधिकत्वादेव प्रतिमण्डलपरिध्यन्तत्वं च सिद्धम्\Dn{} तच्च त्रिज्यासाम्याभावश्च कर्णमण्डलप्रमितत्वादेव युज्यते\Dn{} मकरादौ कर्णकलानां महत्त्वाद् अस्याल्पसङ्ख्यत्वं. कर्क्यादौ तासामल्पत्वाद् अस्य त्रिज्यातोऽधिकसङ्ख्यत्वं च स्यात्\Dn{}}
\Row{The upright result is then to be added, because it lies in the half of the diameter along the true line that does not contain the planet. In the half beginning with Cancer, the base and upright results lie on the side above the planet so that the hypotenuse ends at the center of the eccentric circle. For the center of the eccentric circle is always at the high point of the circle of high and low. So in the half beginning with Capricorn the upright is the radius that touches the planet, less the upright result, since the base result is in that segment. In the half beginning with Cancer, add the upright result because it lies outside the radius that touches the planet. The hypotenuse found this way is the divisor here, because it is the mean orbit radius. The radius is the multiplier, because it stands in for the hypotenuse. That is why the verse says, “Multiply the Radius by the base result, divide by the hypotenuse, and turn the quotient into its arc.”}{तदानीं कोटिफलस्य स्फुटसूत्रव्यासे ग्रहराहितार्धगतत्वात् क्षेप्यता\Dn{} भुजाकोटिफलयोः कर्क्यादौ ग्रहोपरिभागगतत्वं च प्रतिमण्डलकेन्द्रावधिकत्वाय कर्णस्य\Dn{} उच्चनीचवृत्तोच्चभाग एव हि सदा प्रतिमण्डलकेन्द्रम्\Dn{} अतो मकरादौ ग्रहस्पृष्टव्यासार्धं कोटिफलोनमेव कोटिः, तद्भागगतत्वात् भुजाफलस्य\Dn{} कर्क्यादौ ग्रहस्पृष्टव्यासार्धाद् बहिर्गतत्वात् कोटिफलं योज्यम्\Dn{} एवमानीतस्य कर्णस्यात्र हारकत्वं मध्यकक्ष्याव्यासार्धत्वात्, गुणकारत्वं च व्यासार्धस्य कर्णस्थानीयत्वात् तस्य\Dn{} तदुक्तं~— ‘त्रिज्यादोःफलघाततः श्रुतिहृतं चापीकृतम्’ इति\Dn{}}
\HeadD{Reversing the slow and fast corrections}
\Row{\PrEn{K050}{50}What is the proof here? We are just working backward from the slow correction. For when you find the true planet, you first set down the mean planet and subtract the slow apogee. Take the base Sine, multiply it by 3 for the Sun or 7 for the Moon, and divide by 80. Subtract the result from the mean planet if the anomaly is in the half beginning with Aries, and add it in the half beginning with Libra. That gives the true planet. Here it is the mean planet that you want, and you already know the true planet, the apogee, and the slow circle. First subtract the slow apogee from the true planet and take the base Sine. Multiply by the radius, which stands in for the hypotenuse, and divide by the inverse hypotenuse, which stands in for the Radius. The quotient is the base Sine of the difference between the mean planet and the apogee. As before, multiply it by the planet’s own circumference and divide by 80. When the true planet less the apogee is in the half beginning with Aries, add the result to the true planet itself; when it is in the half beginning with Libra, subtract it. That gives the mean planet.}{कीदृशीहोपपत्तिः\Dn{} \PrSa{K050}{50}मन्दस्फुटीकरणविपरीतकर्मैवात्र क्रियते\Dn{} तथाहि~— स्फुटीकरणे प्रथमं मध्यमं विन्यस्य मृदूच्चं विशोध्य भुजागुणं गृहीत्वार्केन्द्वोस्त्रिकेण सप्तकेन च हत्वाशीत्या लब्धं केन्द्रे मेषादिके मध्यमऋणं, तुलादिके धनं च कृत्वा स्फुटमवगम्यते\Dn{} अत्र तु मध्यमस्य साध्यत्वात् स्फुटोच्चयोर्मन्दवृत्तस्य च ज्ञातत्वात् प्रथमं स्फुटान्मन्दोच्चं विशोध्यानीतं भुजागुणं कर्णस्थानीयेन व्यासार्धेन हत्वा त्रिज्यास्थानीयेन विपरीतकर्णेन हृत्वाप्तं मध्यमोच्चान्तरदोर्गुणं प्राग्वदेव स्वपरिधिना हत्वाशीत्या लब्धमुच्चोनस्फुटे मेषादिके केवले स्फुटे धनं, तुलादिके ऋणं च कृत्वा मध्यमं साध्यत इति\Dn{}}
\Row{But the verse does not say how to get the Sine of the mean anomaly from the Sine of the true anomaly. There is nothing wrong with that. It may not tell you to turn the true base into the mean base. But when it says, “Multiply the Radius by the base result, divide by the hypotenuse,” it tells you to turn the true base result into the mean base result. Either way the result is the same. The chapter on mathematics proved in detail that when you have several multipliers and divisors for the same quantity, changing the order of multiplication and division makes no difference to the final result.}{नन्वत्र स्फुटकेन्द्रज्यया मध्यकेन्द्रज्यानयनं नोक्तम्\Dn{} नैष दोषः\Dn{} यद्यत्र न स्फुटभुजाया मध्यमभुजात्वापादनमुक्तं तथापि स्फुटभुजाफले ‘त्रिज्यादोःफलघाततः श्रुतिहृतमि’ति मध्यमभुजाफलत्वापादनमुक्तम्, उभयथापि फलसाम्यात्\Dn{} एकस्यैव बहुषु गुणहारेषु प्राप्तेषु गुणनहरणक्रमभेदात् न चरमफलस्य भेद इत्येतद्गणितपादे विस्तरेणोपपादितम्\Dn{}}
\Row{\Mk{mK12.444}{0}{0}{126}{126}That is why, when finding the true mean planet from the planet corrected for the fast apogee, you take the base Sine of the difference between that corrected planet and its apogee, multiply it by its own circumference, and divide by the degrees in a full circle, or by 80. You just turn the resulting base result into its arc and apply it to the planet corrected for the fast apogee, with the signs reversed. That gives the true mean planet. In this backward calculation, the true base Sine and the ratio of the circumference to the full circle give the very result you get by multiplying the mean base result by the Radius and dividing by the hypotenuse. So there is no work for the Radius and the hypotenuse to do here, since the mean base Sine multiplied by the Radius and divided by the hypotenuse is itself the true base Sine. That is also why you can find the planet corrected for the fast apogee by repeating until nothing changes, without using the hypotenuse at all. That is why he says, “subtract the slow apogee.” It also hints that you need only turn the base result from the fast apogee into its arc and apply it to the planet corrected for the fast apogee to get the true mean planet.}{अत एव शीघ्रस्फुटेन स्फुटमध्यमानयने शीघ्रस्फुटतदुच्चविवरभुजां स्वपरिधिहतां चक्रांशैरशीत्या वा हृत्वा लब्धं दोःफलं केवलमेव चापीकृत्य शीघ्रस्फुटे व्यत्ययेन संस्कुर्यात्\Dn{} तदा स्फुटमध्यमं स्यात्\Dn{} मध्यमभुजाफलं यत् त्रिज्यागुणितं कर्णहृतं तदेवात्र विपरीतकर्मणि स्फुटभुजायाः परिधिचक्रांशाभ्यां लब्धमिति न त्रिज्याकर्णाभ्यां तत्र किञ्चित् कृत्यमस्ति, यतो मध्यमभुजाज्यैव त्रिज्यागुणिता कर्णहृता स्फुटभुजाज्या\Dn{} अत एव कर्णं विनाविशेषणेनैव शीघ्रस्फुटं सेत्स्यति\Dn{} अत उक्तं~— ‘मृदूच्चरहितादि’ति\Dn{} तेन शीघ्रोच्चादानीतं भुजाफलं केवलमेव चापीकृत्य शीघ्रस्फुटे कृत्वा स्फुटमध्यममवगन्तव्यमिति च सूचितम्\Dn{}}
\Row{He names the Sun and Moon to exclude Mars and the rest. For those planets the circumference changes with the base Sine, so the circumference corrected with the mean Sine differs from the one corrected with the true Sine. To know the true base and upright results, you must therefore already know the corrected circumference found from the mean Sine. Only once those two results are known can you find the inverse hypotenuse. Yet only when you have that can you get the mean Sine from the true Sine. You are going around in a circle. What he means, then, is that you cannot find the mean positions of Mars and the other planets from their true positions in one step. Even for the Sun and Moon the one-step procedure works only because Āryabhaṭa does not give different circumferences for different quadrants. The \emph{Sūryasiddhānta}, on the other hand, says:}{अर्केन्दुग्रहणं भौमादिव्यावृत्त्यर्थम्\Dn{} तेषां दोर्ज्यावशात् परिधिभेदात् मध्यमज्यया स्फुटीकृतस्य स्फुटज्यया स्फुटीकृतस्य च परिध्योर्भेदात् मध्यमज्यासिद्धस्फुटपरिधौ ज्ञात एव स्फुटदोःकोटिफले अपि वेद्ये\Dn{} तयोर्विदितयोरेव विपरीतकर्णोऽवगम्यः\Dn{} तस्मिन्नवगत एव स्फुटज्यया मध्यमज्यानेया इति चक्रकदोषग्रस्तत्वात् भौमादीनां स्फुटेन मध्यमानयनं सकृत्कर्मणा न शक्यं कर्तुमित्यभिप्रायः\Dn{} सूर्येन्द्वोरप्यार्यभटेन पदवशात् परिधिभेदानुक्तेरेव सकृत् कर्म प्रवर्तते\Dn{} सूर्यसिद्धान्ते पुनः~—}
\VerseQ{\PrEn{K051}{51}\Mk{mK12.456}{500}{502}{0}{0}At the ends of the even quadrants, the Sun’s slow circumference is 14 degrees and the Moon’s is 32. At the ends of the odd quadrants both are 20 minutes smaller. \Src{\emph{Sūryasiddhānta} 2.34}}{\PrSa{K051}{51}“रवेर्मन्दपरिध्यंशा मनवः शीतगो रदाः\Dn{}\\ युग्मान्ते विषमान्ते तु नखलिप्तोनितास्तयोः\DDn{}”}
\Row{Even with that variation, the circumferences found from the mean and true bases differ so little that the two base results differ on that account by only 2 seconds. Even so, the treatise calls for repeating until nothing changes when finding the mean Sun from the true Sun:}{इत्युक्तेऽपि परिधिभेदे मध्यस्फुटभुजासिद्धयोः परिध्योरन्तरस्याल्पत्वात् तन्निमित्तं भुजाफलद्वयान्तरं विकलाद्वयमेव स्यात्\Dn{} तथाप्यविशेषकर्मणैव तत्र सूर्यस्फुटेन तन्मध्यमानयनमुक्तं~—}
\VerseQ{Apply that slow result over and over with the sign reversed. That gives the mean Sun. \Src{\emph{Sūryasiddhānta} 3.20}}{“तन्मान्दमसकृद् वामं फलं मध्यो दिवाकरः\Dn{}”}
\Row{This, and the fact that the slow result is not said to be found by means of the hypotenuse, shows that the circle is understood to vary in the same way as the slow hypotenuse. That is the reasoning behind the slow correction. The reasoning for the correction from the fast apogee is just the same:}{इति\Dn{} अतो मान्दफलस्य कर्णसाध्यत्वानुक्तेश्च मन्दकर्णवत् तद्वृत्तस्यापि विकारोऽभिमतः\Dn{} इति मन्दस्फुटयुक्तिः\Dn{} एवमेव शीघ्रोच्चस्फुटयुक्तिरपि\Dn{}}
\VerseQ{A planet that is slower goes around forward on the circle. From the slow apogee the circles go forward, from the fast apogee they go backward. \Src{\emph{Āryabhaṭīya} 3.21}}{“अनुलोमगतिर्वृत्ते मन्दगतिर्यो ग्रहो भ्रमति\Dn{}\\ अनुलोमगानि मन्दात् शीघ्रात् प्रतिलोमगानि वृत्तानि\DDn{}”}
\Row{It is precisely because the circle goes backward from the fast apogee that the planet goes forward on its circumference in this case too. The fast circumference does not grow and shrink as its hypotenuse grows and shrinks, and that is precisely why you do not have to find the hypotenuse by repeating until nothing changes. That is also why you have to use the hypotenuse to find the base result. The reasoning for that has already been shown. That is the only difference in the fast correction.}{इति\Dn{} शीघ्रोच्चाद् वृत्तस्य प्रतिलोमगतित्वमेव तत्परिधौ ग्रहस्यानुलोमगतित्वेऽपि हेतुः\Dn{} शीघ्रपरिधेस्तत्कर्णवृद्धिह्रासानुविधायिवृद्धिह्रासाभावादेव कर्णस्याविशेष्यत्वाभावः\Dn{} अत एव च भुजाफलस्य कर्णसाध्यत्वम्\Dn{} तद्युक्तिश्च पूर्वमेव प्रदर्शिता\Dn{} एतावानेव शीघ्रस्फुटकर्मणि विशेषः\Dn{}}
\HeadD{Why posit the moving circles}
\Row{Are the eccentric circles for the slow and fast corrections different, or the same? If they are different, how can the true planet be on both? If there is just one, what need is there for two true positions? Even if you put the planet on a circle of high and low, is the orbit circle different for the two calculations, or the same? If the orbit circles are different, how can you put the mean planet on both, and how can the very same planet be on both circles of high and low that have their centers on them? And even if the orbit circle is the same, the two circles of high and low are different sizes. How can the same planet be on both circumferences?}{मन्दशीघ्रयोः प्रतिमण्डलं भिन्नमभिन्नं वा\Dn{} भेदे कथमुभयत्र स्फुटग्रहो वर्तते\Dn{} एकमेव चेत् किं स्फुटद्वयेन\Dn{} उच्चनीचवृत्तगतत्वेऽपि द्वयोः कर्मणोः कक्ष्यामण्डलं भिन्नमभिन्नं वा\Dn{} कथं पुनः कक्ष्यामण्डले भिन्ने उभयत्र मध्यमग्रहकल्पना, तन्मध्योच्चनीचवृत्तयोरपि एक एव ग्रह उभयोर्वर्तते\Dn{} अभिन्नेऽपि तयोर्वृत्तयोः परिमाणभेदात् तत्परिध्योः कथमेक एव ग्रहो वर्तत इति\Dn{}}
\Row{\Mk{mK12.477}{503}{503}{0}{0}Here is the answer. We posit those circles because something we see requires us to, or because something we have been taught requires us to. We posit them because otherwise the procedures for finding the true planet given in earlier treatises could not be accounted for. So we must construct the orbit circle, the eccentric circle, and the rest in just the way that accounts for the correction taught in those treatises. It is this very fact that the procedure cannot be accounted for otherwise that lies behind these five āryā verses. The statement “The distance between the eccentric circle and the Earth is the radius of the planet’s own circle of high and low” itself requires us to put a circle of high and low with its center at the center of the orbit circle as well, because the center of the eccentric circle moves.}{अत्रोच्यते\Dn{} दृष्टार्थापत्तिर्हि तेषां मण्डलानां कल्पने मूलं, श्रुतार्थापत्तिर्वा\Dn{} पूर्वशास्त्रोक्तस्फुटक्रियान्यथानुपपत्त्या कल्प्यत्वात्\Dn{} तेषु श्रूयमाणस्य स्फुटकर्मणो यथैवोपपत्तिः स्यात् तथैव कक्ष्याप्रतिमण्डलादिकं कल्पनीयमिति\Dn{} सैवान्यथानुपपत्तिरस्यार्यापञ्चकस्य मूलम्\Dn{} “प्रतिमण्डलभूविवरं व्यासार्धं स्वोच्चनीचवृत्तस्ये”त्यनेनैव कक्ष्यामण्डलकेन्द्रगमपि स्वोच्चनीचवृत्तमध्यं कल्पनीयं, गतिमत्त्वात् प्रतिमण्डलकेन्द्रस्य\Dn{}}
\Row{\PrEn{K052}{52}Now the turning of the eccentric circle differs from the turning of the planet’s own circle of high and low on the circumference of the orbit. We have shown how the circle of high and low turns by turning a rod. The same part of it always lies inside the orbit circle, and the same part lies outside. None of its parts ever enters or leaves the orbit circle. Besides, its parts move at different speeds. The upper part moves faster and the lower part slower. That is not how the eccentric circle turns. As it turns, all its parts always move at the same speed. In one revolution of its center, every part goes inside the orbit circle and comes out again.}{तत्र प्रतिमण्डलभ्रमणस्य कक्ष्यापरिधौ स्वोच्चनीचभ्रमणस्य च वैलक्षण्यं स्यात्\Dn{} तच्च शलाकाभ्रामणेनोच्चनीचवृत्तभ्रमणं प्रदर्शितम्\Dn{} \PrSa{K052}{52}तस्य सदैव कक्ष्यामण्डलान्तर्गतो भागो बहिर्गतश्चैक एवेति न कस्यचिदपि मण्डलावयवस्य कक्ष्यामण्डलान्तःप्रवेशो निर्गमो वा स्यात्\Dn{} किञ्चावयवानां गतिभेदोऽपि स्यात्\Dn{} उपरिभागस्य शैघ्र्यमधोभागस्य मान्द्यं च\Dn{} नत्वेवं प्रतिमण्डलभ्रमणम्\Dn{} तस्य भ्रमतः सर्वावयवानां सर्वदा गतिसाम्यं स्यात्\Dn{} एकस्मिन् केन्द्रपर्यये सर्वेषामवयवानां कक्ष्यामण्डलान्तःप्रवेशो निर्गमश्च स्यात्\Dn{}}
\HeadD{Showing the circles in motion}
\Row{How can we show that motion too, so you can see it? Make a rod longer than the sum of the greatest result and the radius. Attach to it an eccentric circle made of rods or the like. Place the center of the eccentric circle on the circumference of the circle of high and low centered at the center of the orbit circle, and set the rod along the line of high and low. Draw a circle on the ground farther up, with the radius of the circle of high and low, so that its circumference touches the tip of the rod. At the lower end, draw another circle of the same radius, with a point of its circumference touching that tip. Set it so that the circle lies beyond the tip of the rod.}{कथं तर्हि तद्भ्रमणमपि प्रत्यक्षेण प्रदर्श्यम्\Dn{} तदर्थमप्यन्त्यफलव्यासार्धयोगादधिकदीर्घां कृत्वा शलाकादिनिर्मितं प्रतिमण्डलमपि तस्यां घटयित्वा कक्ष्यामण्डलमध्यस्थोच्चनीचपरिधौ तत्केन्द्रं कृत्वा उच्चनीचरेखानुसारेण शलाकां विन्यस्य तस्योच्चनीचशलाकाग्रस्पृष्टपरिधिकं तदूर्ध्वभूतं भूमावुच्चनीचव्यासार्धेन वृत्तमालिख्य नीचभागाग्रेऽपि तदग्रस्पृष्टपरिध्येकदेशमुच्चनीचव्यासार्धेनैव वृत्तमालिखेत्, यथा तच्छलाकाग्रात् बहिरेव स्यात्\Dn{}}
\Row{\Mk{mK12.493}{504}{504}{0}{0}Sit behind the figure, facing east. Hold the two ends of the rod in your two hands and guide them along the circles. Make this turn counterclockwise too, so the motion is eastward. When you turn it like this, every part of the eccentric circle goes around a circle of exactly that size. And they all move at the same speed. That is just how it turns. Otherwise the planet going around on it would not have the same speed in yojanas as the others, as found by the rule of three.}{क्षेत्रस्य पश्चात् प्राङ्मुख उपविश्योभाभ्यां हस्ताभ्यां शलाकाग्रे गृहीत्वा तद्वृत्तानुसारेण तदग्रे हस्ताभ्यां भ्रामयेत्\Dn{} तद् भ्रामणमप्यपसव्यं कार्यं, तस्य प्राग्गतित्वाय\Dn{} एवं भ्राम्यमाणस्य सर्वेऽप्यवयवास्तावति वृत्त एव भ्रमेयुः\Dn{} गतिसाम्यं च स्यात्\Dn{} एवमेव तस्य भ्रमणम्\Dn{} इतरथा तस्य भ्रमतो ग्रहस्य त्रैराशिकानीतयोजनगतिसाम्यं न स्यात्\Dn{}}
\Row{You can also picture the circle of high and low turning this way. Then the motion of the planet’s disk on that circle would be just the motion of its own apogee. Even then, as the circle of high and low goes around the circumference of the orbit circle, its motion is just the mean motion found from the planet’s own revolutions. So the high point of the circle of high and low also has exactly the mean motion. That interchanges the motions of the planet and the apogee in this construction. Even so, there is no difference in its base result or its upright result.}{उच्चनीचवृत्तमप्येवं भ्रमत् कल्पनीयम्\Dn{} तदा तत्स्थस्य ग्रहबिम्बस्य स्वोच्चगतिरेव तत्र गतिः स्यात्\Dn{} तदाप्युच्चनीचवृत्तस्य कक्ष्यामण्डलपरिधौ भ्रमतः स्वभगणानीता मध्यमगतिरेव गतिः\Dn{} ततस्तस्योच्चनीचवृत्तस्योच्चप्रदेशस्यापि मध्यमगतिरेव गतिः\Dn{} तस्माद् ग्रहोच्चयोस्तत्र गतिव्यत्यासः स्यात्\Dn{} तथापि तद्भुजाफलस्य कोटिफलस्य च न विशेषः\Dn{}}
\Row{\PrEn{K053}{53}\Mk{mK12.505}{505}{505}{0}{0}With the words “The difference between the revolutions of a planet and those of its own apogee,” the master accepted that this turning differs from the turning of the eccentric circle. Otherwise the motions of the apogee and the planet would be interchanged. People listening would think this went against the treatise and would not be satisfied. He put it that way precisely so that would not happen. Either way you set it up, there is no difference in the correction. Since there are several ways to construct it, he gave the eccentric circle first: it is the simpler construction and agrees with the earlier treatises. If the circle of high and low were taken to go around, we would not have the equality of motion in yojanas taught in the treatise. So, after first showing the sounder construction, he also described how to draw the circle of high and low on the orbit circle, to make the reasoning for the stated correction clear. On that basis he also posited the planet’s motion around it. That is what \emph{eva}, “indeed,” hints at.}{‘स्वोच्चभगणाः स्वभगणैर्विशेषिता’ इत्यनेन प्रतिमण्डलभ्रमणविलक्षणतद्भ्रमणमाचार्येणाङ्गीकृतम्\Dn{} इतरथोच्चग्रहयोर्व्यत्यस्तगतित्वप्रसङ्गात् श्रोतृजनमनसि शास्त्रविरुद्धत्वप्रतीतेर्न परितोषः स्यात्\Dn{} तन्मा भूदित्येव तथैवोक्तम्\Dn{} उभयथा कल्प्यमानेऽपि न स्फुटकर्मणि भेदः\Dn{} एवं बहुधा कल्पनीयेति कल्पनालाघवं यस्य स्यात्, पूर्वशास्त्रसंवादश्चेति प्रथमं प्रतिमण्डलकल्पनमुक्तम्\Dn{} उच्चनीचवृत्तपरिभ्रमणपक्षे शास्त्रोक्तयोजनगतिसाम्यं न स्यादिति प्रथमं न्याय्यं तत्कल्पनं प्रदर्श्य पुनः शास्त्रोक्तस्फुटयुक्तिवैशद्याय कक्ष्यामण्डलेऽप्युच्चनीचपरिलेखना प्रोक्ता\Dn{} \PrSa{K053}{53}तस्माद् ग्रहभ्रमणं च कल्पितम्\Dn{} तच्चैवकारेण सूचितम्\Dn{}}
\HeadD{The distance to a star-planet}
\Row{For the star-planets, on the other hand, he has shown two apogees and two circumferences. Which circumference is centered at the center of the orbit circle, and where is the other one placed? You can settle that from the calculation of latitude and the order of the corrections. And that very thing is shown here in the words, “The distance between the Earth and a star-planet is the product of its own hypotenuses, divided by half the diameter.” The idea is this: the fast circumference also has its center at the center of the orbit circle, and the center of the slow circumference is on the fast circumference at the point occupied by the fast apogee. Likewise, the center of the eccentric circle is on the slow circumference at the slow apogee.}{तत्र ताराग्रहाणां पुनरुच्चद्वयं परिधिद्वयं च प्रदर्शितम्\Dn{} तत्र कः परिधिः कक्ष्यामण्डलकेन्द्रगः, कस्मिन् प्रदेशे पुनरितरस्य स्थितिः, इत्येतद् विक्षेपानयनकर्मणा स्फुटक्रमवशाच्च निर्णेतुं शक्यम्\Dn{} तच्चात्रैव दर्शितं~— ‘भूताराग्रहविवरं व्यासार्धहृतः स्वकर्णसंवर्गः’ इत्यनेन\Dn{} तत्रायमभिसन्धिः~— कक्ष्यामण्डलकेन्द्र एव शीघ्रपरिधेरपि केन्द्रं, तत्परिधौ शीघ्रोच्चाक्रान्तप्रदेशे मन्दपरिधिकेन्द्रं च\Dn{} एवं परिधौ पुनर्मन्दोच्चप्रदेशे प्रतिमण्डलकेन्द्रं च\Dn{}}
\Row{That eccentric circle measures as many yojanas as you get by dividing the orbit of the sky by the planet’s own revolutions. It is on this very circle that the planet’s disk goes around at the same speed in yojanas as the other planets. Draw an orbit circle of the very same size, with its center on the fast circumference at the apogee. There too, draw the circle of the hypotenuse after settling its value by the principle for the slow hypotenuse. On that circle you find, by the principle of the slow correction, how many signs and smaller divisions the planet has gone through. That very circle of the hypotenuse is the eccentric circle for the fast correction. Set the compasses to the slow hypotenuse and draw a circle centered on the center of the fast circle of high and low. That is the orbit circle for the fast correction. So in the fast correction both circles have a radius equal to the slow hypotenuse.}{तच्च प्रतिमण्डलमाकाशकक्ष्यायाः स्वभगणावाप्तैर्योजनैस्तुल्यम्\Dn{} तस्मिन्नेव ग्रहबिम्बमितरैः समयोजनगतिर्भ्रमति\Dn{} तत्तुल्यमेव तत् कक्ष्यामण्डलं शीघ्रपरिधावुच्चप्रदेशे केन्द्रं कृत्वा परिलेखनीयम्\Dn{} तत्रापि कर्णमण्डलं मन्दकर्णन्यायेनाविशेष्य परिलेखनीयम्\Dn{} तस्मिन् मण्डले ग्रहभुक्तराश्यादिकं मन्दस्फुटीकरणन्यायेन ज्ञायते\Dn{} तत् कर्णमण्डलमेव शीघ्रस्फुटकर्मणि प्रतिमण्डलं, शीघ्रोच्चनीचवृत्तकेन्द्रमेव केन्द्रं कृत्वा मन्दकर्णतुल्येन कर्कटेन वृत्तमालिखेत्\Dn{} तच्छीघ्रकर्मणि कक्ष्यामण्डलम्\Dn{} तस्माच्छीघ्रकर्मणिते उभे मन्दकर्णतुल्ये एव\Dn{}}
\Row{\Mk{mK12.526}{0}{0}{127}{127}Now find the base and upright results from the fast anomaly as before. Correct the slow hypotenuse by the upright result according to whether the anomaly is in the half beginning with Capricorn or the one beginning with Cancer. Multiply the base result by the radius, then divide it by the distance between the Earth and the star-planet, which is the square root of the sum of the squares. Turn the quotient into its arc and apply it to the planet already corrected for the slow apogee: add it in the half beginning with Aries, and subtract it in the half beginning with Libra. That is the true planet. So by giving the distance between the Earth and a star-planet, he has hinted at this procedure for finding the true planet.}{पुनः शीघ्रकेन्द्रात् प्राग्वदेव भुजाकोटिफले नीत्वा तत् कोटिफलं मन्दकर्णे मृगकर्क्यादिवशात् संस्कृत्य भुजाफलं व्यासार्धेन हत्वा तद् भुजाफलं वर्गयोगमूलेन भूताराग्रहविवरेण हृत्वाप्तं फलं चापीकृत्य मन्दस्फुटेऽपि मेषादौ धनं तुलादावृणं च कुर्यात्\Dn{} स स्फुटो ग्रहः\Dn{} इत्येवं स्फुटकर्म भूताराग्रहविवरप्रदर्शनेन सूचितम्\Dn{}}
\Row{\PrEn{K054}{54}But how does this fast hypotenuse equal the distance between the Earth and a star-planet given by the master? This is how it equals that distance. The earlier authors took the radius given by the slow hypotenuse to be equal to the Radius when measured in minutes of its own circle. They corrected it by the fast upright result and called the square root of the sum of its square and the square of the fast base result the fast hypotenuse. Now it is this hypotenuse measured in minutes of the mean orbit that you need to find parallax in longitude, the size of the disk in minutes, and so on. So it is that value you take as the distance between the Earth and a star-planet. Here is the rule of three he shows: if the radius in minutes of the circle of the slow hypotenuse gives the number of minutes of the mean orbit in the slow hypotenuse, how many minutes of the mean orbit do you get for the fast hypotenuse in minutes of the circle of the hypotenuse? Here the slow hypotenuse is the fruit. The fast hypotenuse is the wish. The radius is the measure.}{कथं पुनरेष शीघ्रकर्णः आचार्योक्तभूताराग्रहविवरतुल्यः\Dn{} एवं ह्यस्य भूतारग्रहविवरतुल्यत्वम्\Dn{} मन्दकर्णव्यासार्धस्य स्ववृत्तकलाभिः प्रमितं व्यासार्धं त्रिज्यातुल्यमेव कल्पयित्वा तत्र शीघ्रकोटिफलं संस्कृत्य तद्भुजाफलवर्गयोगमूलमेव शीघ्रकर्णत्वेन पूर्वैरुक्तम्\Dn{} ततस्तस्य मध्यकलाप्रमितस्यैव लम्बनबिम्बकलाद्यानयन उपयोग इति स एव भूताराग्रहविवरतया ग्राह्य इति त्रैराशिकमिह प्रदर्शितं~— यदि व्यासार्धतुल्याभिः मन्दकर्णवृत्तकलाभिर्मध्यमकक्ष्याकलाप्रमिताः कला मन्दकर्णतुल्या लभ्यन्ते तदा शीघ्रकर्णतुल्याभिः कर्णवृत्तकलाभिः कियत्यो मध्यकक्ष्याकला लभ्यन्त इति\Dn{} \PrSa{K054}{54}तत्र मन्दकर्णः फलम्\Dn{} शीघ्रकर्णश्चेच्छा\Dn{} व्यासार्धं प्रमाणम्\Dn{}}
\Row{That is why he says, “The distance between the Earth and a star-planet is the product of its own hypotenuses, divided by half the diameter.” The two hypotenuses are the wish and the fruit. Divide their product by the radius, the measure, and you get the fruit of the wish, which is the distance between the Earth and a star-planet. This also shows the proof of the fast correction.}{अत उक्तं ‘भूताराग्रहविवरं व्यासार्धहृतः स्वकर्णसंवर्गः’ इति\Dn{} स्वकर्णयोरिच्छाफलभूतयोः संवर्गः प्रमाणेन व्यासार्धेन हृतो भूताराग्रहविवरात्मकमिच्छाफलं स्यादिति\Dn{} एवं शीघ्रकर्मोपपत्तिश्च दर्शिता\DDn{} १७-२१\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pK13}{22\9040\02325. From the mean planet to the true one}{Verses 22–25}{From the mean planet to the true one}{आर्याः २२–२५}{स्फुटीकरणम्}
\Row{He gives the proof for when the base result is added and when it is subtracted:}{भुजाफलधनर्णोपपत्तिमाह~—}
\VerseA{\Lat{ṛṇadhanadhanakṣayāḥ syur mandoccād vyatyayena śīghroccāt\\\relax śanigurukujeṣu mandād ardham ṛṇadhanaṃ bhavati pūrve}From the slow apogee on it is subtracted, added, added, subtracted; from the fast apogee on it is the other way around. For Saturn, Jupiter, and Mars, half of what comes from the slow apogee is subtracted or added first.}{ऋणधनधनक्षयाः स्युर्मन्दोच्चाद् व्यत्ययेन शीघ्रोच्चात्\Dn{}\\ शनिगुरुकुजेषु मन्दादर्धमृणधनं भवति पूर्वे\DDn\,२२\DDn{}}
\VerseA{\Lat{mandoccāc chīghroccād ardham ṛṇadhanaṃ graheṣu mandeṣu\\\relax mandoccāt sphuṭamadhyāś śīghroccāc ca sphuṭā jñeyāḥ}For the slow planets, half of what comes from the slow and from the fast apogee is subtracted or added. By the slow apogee they are to be known as true mean planets, and by the fast apogee as true planets.}{मन्दोच्चाच्छीघ्रोच्चादर्धमृणधनं ग्रहेषु मन्देषु\Dn{}\\ मन्दोच्चात् स्फुटमध्याश्शीघ्रोच्चाच्च स्फुटा ज्ञेयाः\DDn\,२३\DDn{}}
\VerseA{\Lat{śīghroccād ardhonaṃ kartavyam ṛṇaṃ dhanaṃ svamandocce\\\relax sphuṭamadhyau tu bhṛgubudhau siddhān mandāt sphuṭau bhavataḥ}Half of what comes from the fast apogee is to be subtracted or added at the planet’s own slow apogee. By the slow apogee so established Venus and Mercury become true mean planets, and then true.}{शीघ्रोच्चादर्धोनं कर्तव्यमृणं धनं स्वमन्दोच्चे\Dn{}\\ स्फुटमध्यौ तु भृगुबुधौ सिद्धान्मन्दात् स्फुटौ भवतः\DDn{}}
\VerseA{\Lat{bhūtārāgrahavivaraṃ vyāsārdhahṛtaḥ svakarṇasaṃvargaḥ\\\relax kakṣyāyāṃ grahavego yo bhavati sa mandanīcocce}The distance between the Earth and a star-planet is the product of its own hypotenuses, divided by half the diameter. The swing of the planet that there is on the orbit is the one on the slow circle of low and high.}{भूताराग्रहविवरं व्यासार्धहृतः स्वकर्णसंवर्गः\Dn{}\\ कक्ष्यायां ग्रहवेगो यो भवति स मन्दनीचोच्चे\DDn\,२५\DDn{}}
\Row{The fast eccentric circle moves faster than the planet, and the apogee point on the eccentric circle moves just as fast as the circle does. The planet’s own advance is smaller than that of its fast apogee, so on the eccentric circle it goes around backward relative to the apogee. After conjunction, then, the planet is behind the apogee, and the gap, measured in minutes of the circle of the stars, is small. The true planet lies closer to the apogee than the mean planet does, so its longitude in minutes is greater and its motion in the first quadrant must be greater. In the slow operation, the planet is ahead of the apogee in the first quadrant. An example has already shown that the result in that case is negative. That is why the fast result is positive and negative in the reverse order from the slow result.}{शीघ्रप्रतिमण्डलस्य ग्रहाद् वेगाधिक्यात् प्रतिमण्डलोच्चप्रदेशस्यापि तावद्वेगात् ग्रहभोगस्य तच्छीघ्रभोगादल्पत्वाच्चोच्चापेक्षया प्रतिलोममेव प्रतिमण्डले तु ग्रहो भ्रमति\Dn{} तत उच्चयोगानन्तरं ग्रहस्योच्चात् पृष्ठतो गतत्वात् तद्विवरस्य च ज्योतिश्चक्रकलाभिः प्रमीयमाणस्याल्पत्वात् मध्यमग्रहात् स्फुटग्रहस्योच्चसक्तेर्मध्यमापेक्षया स्फुटकलासङ्ख्याया आधिक्यात् प्रथमपदे गतेराधिक्यं स्यात्\Dn{} मन्दकर्मणि ग्रहस्य प्रथमपद उच्चात् प्राग्गतत्वात् तत्फलस्य ऋणत्वमुदाहरणद्वारा पूर्वमेव प्रदर्शितम्\Dn{} अतः शीघ्रफलस्य मन्दाद् व्यत्ययेन धनर्णत्वम्\Dn{}}
\Row{In the second quadrant, though, the difference between the mean and true positions shrinks day by day, and it is positive. So the true daily motion is smaller than the mean. In the third quadrant the difference is growing and is negative, so the daily motion is again smaller. In the fourth it is shrinking and is negative, so the true daily motion is greater. That is why “subtracted, added, added, subtracted” is reversed in the fast operation. Now, where the true daily motion increases above or falls below the mean, are we to mark off the signs beginning at Capricorn and Cancer by the mean anomaly, by the true anomaly, or by an anomaly halfway between the two? What gives rise to the doubt is this:}{द्वितीये पदे पुनर्मध्यमस्फुटान्तरस्य प्रतिदिनं ह्रासात् तस्य धनात्मकत्वाच्च मध्यमभोगात् स्फुटभोगो न्यूनः\Dn{} तृतीये पदे तस्य वर्धमानत्वादृणत्वाच्च दिनभोगस्याल्पत्वं, चतुर्थे पदे क्षीयमाणत्वात् ऋणत्वाच्च स्फुटभोगस्याधिक्यं च युज्यते\Dn{} तत ऋणधनधनक्षयाणां व्यत्यासः शीघ्रकर्मणीति धनर्णयुक्तिः\Dn{} मध्यमभोगात् स्फुटभोगस्य वृद्धिह्रासयोर्मध्यमकेन्द्रवशात् स्फुटकेन्द्रवशाद् वा मध्यमस्फुटयोगार्धकेन्द्रवशाद् वा मृगकर्क्यादिविभागो ज्ञेयः\Dn{} कुतस्संशयः~—}
\VerseQ{\PrEn{K055}{55}\Mk{mK13.15}{0}{0}{128}{128}Multiply the mean daily motion by half the diameter and divide by the hypotenuse to get the Sun’s true daily motion. The same rule applies to the Moon. \Src{\emph{Laghubhāskarīya} 2.8}}{\PrSa{K055}{55}“व्यासार्धसङ्गुणा भुक्तिर्मध्या कर्णेन लभ्यते\Dn{}\\ स्फुटभुक्तिस्सहस्रांशोः शीतांशोरप्ययं विधिः\DDn{}”}
\Row{\Mk{mK13.16}{506}{506}{129}{129}The reasoning behind Bhāskara’s rule for finding the daily motion from the hypotenuse would have us use quadrants reckoned by the half-sum of the mean and true anomalies. For when a quadrant reckoned by the half-sum is complete, the planet is at a crossing of the orbit circle and the eccentric circle, and the hypotenuse equals the Radius. Since multiplier and divisor are equal, the true daily motion would then be just the mean daily motion. That is the reasoning for the half-sum. And since the motion in yojanas is always the same, it stands to reason that the motion should increase inside the orbit circle and decrease outside it. That is what the same author had in mind when he said:}{इति भास्करोक्तकर्णभुक्त्यानयनयुक्त्या मध्यमस्फुटयोगार्धपदस्य ग्राह्यत्वं स्यात्\Dn{} यतो योगार्धपदपरिपूर्त्तौ कक्ष्याप्रतिमण्डलसम्पातस्थे ग्रहे कर्णस्य त्रिज्यातुल्यत्वं, ततो गुणहारयोः साम्यान्मध्यभोग एव स्फुटभोगः स्यादिति योगार्धपक्षे युक्तिः\Dn{} योजनगतेः सदा तुल्यत्वाच्च कक्ष्यामण्डलान्तर्बहिर्भागयोर्गतिवृद्धिह्रासौ युज्येते, इत्यभिप्रेत्य तेनैवेदमुक्तं~—}
\VerseQ{The true daily motion is the motion from the hypotenuse, or the difference between two true positions a day apart. \Src{\emph{Laghubhāskarīya} 2.15}}{“कर्णभुक्तिस्फुटाह्नो वा विश्लेषः स्फुटयोर्द्वयोः\Dn{}”}
\HeadD{The end of the fast quadrant}
\Row{\Mk{mK13.20}{507}{507}{0}{0}In the slow correction, the increase and decrease depend only on the mean quadrants. We have just shown why. The daily motion from the Sine is like that too. The same author gives it as well:}{इति\Dn{} मन्दस्फुटकर्मणि मध्यमपदाधीनावेव वृद्धिह्रासौ\Dn{} तद्युक्तिश्चेदानीमेव प्रदर्शिता\Dn{} जीवाभुक्तिश्च तादृशी\Dn{} सा च तेनैवोक्ता\Dn{}}
\VerseQ{\Mk{mK13.25}{0}{0}{130}{130}Multiply the mean daily motion by the last Sine difference and divide by its arc interval. Multiply the quotient by the circumference of the planet’s own circle and divide by 80. Subtract the result}{“अन्त्यमौर्वीहतां भुक्तिं मध्यमां धनुषा हरेत्\Dn{}\\ लब्धं स्ववृत्तसंक्षुण्णं छित्त्वाशीत्या विशोधयेत्\DDn{}}
\VerseQ{when the anomaly is in the signs beginning at Capricorn, or add it when the anomaly is in the signs beginning at Cancer. Apply it to the mean daily motion. That gives the Sun’s true daily motion. \Src{\emph{Laghubhāskarīya} 2.9–10}}{मकरादिस्थिते केन्द्रे कर्कटादौ तु योजयेत्\Dn{}\\ मध्यभुक्तौ सहस्रांशोः स्फुटभुक्तिरुदाहृता\DDn{}”}
\Row{But then he says of that rule:}{तां पुनः~—}
\VerseQ{For someone reckoning by portions of the arc, the daily motion stays the same, since for the Sun and Moon a decrease or the like in the Sines cannot occur in that reckoning.}{“अभिन्नरूपताभुक्तेश्चापभागविचारिणः\Dn{}\\ रवेरिन्दोश्च जीवानामूनभावाद्यसम्भवात्\DDn{}}
\VerseQ{Look at it this way and the daily motion from the Sine falls apart. \Src{\emph{Laghubhāskarīya} 2.14–15}}{एवमालोच्यमानेयं जीवाभुक्तिर्विशीर्यते\Dn{}”}
\Row{Having dismissed it that way, he said that the daily motion from the hypotenuse is the true daily motion. But even that does not establish that the daily motion from the hypotenuse is true, since it conflicts with the slow correction. In that correction, when a mean quadrant is complete, the mean and true daily motions must be equal. Yet even then the motion obtained from the hypotenuse would be smaller. That is the conflict. In the fast correction, on the other hand, the mean and true motions are equal only when a true quadrant is complete, because only then does the base result reach its maximum.}{इति निराकृत्य कर्णभुक्तेः स्फुटत्वमुक्तम्\Dn{} तेनापि कर्णभुक्तेः स्फुटत्वनिश्चयो न स्यात्, मन्दस्फुटकर्मविरोधात्\Dn{} तत्र मध्यमपदपरिपूर्तौ हि मध्यमस्फुटभुक्त्योः साम्यं स्यात्\Dn{} तदापि कर्णानीताया अल्पत्वमेव स्यादिति विरोधः\Dn{} शीघ्रस्फुटकर्मणि पुनः स्फुटपदपारिपूर्तावेव मध्यस्फुटगत्योः साम्यं स्यात्, यतस्तदैव भुजाफलपरिपूर्तिः\Dn{}}
\Row{\PrEn{K056}{56}The fast base result by itself does reach its maximum at the end of the mean quadrant. But once it has been multiplied by the Radius and divided by the hypotenuse, it is still increasing at the start of the second mean quadrant. For a little while at the turn between the halves, the upright result changes rapidly: its positive magnitude dwindles at the end of the quadrant, and its negative magnitude grows at the start of the second. So the hypotenuse shrinks rapidly. And at the start of the second quadrant the base result by itself decreases only a little. The Radius stays the same as multiplier, so the increase from the shrinking divisor more than offsets the decrease of the unscaled base result. It makes the true base result, the one divided by the hypotenuse, grow.}{यद्यपि शीघ्रबाहुफलस्य केवलस्य मध्यमपदान्त एव परिपूर्तिः, तथापि तस्यैव त्रिज्याहतस्य कर्णहृतस्य मध्यमद्वितीयपदादौ च वृद्धिरेव स्यात्\Dn{} कियन्तं च कालमयनसन्धौ कोटिफलस्य वेगाधिक्यात् पदान्ते धनात्मकस्य तस्य ह्रासात् द्वितीयपदादावृणात्मकस्य तस्य वृद्धेश्च कर्णस्य वेगेन ह्रासः स्यात्\Dn{} \PrSa{K056}{56}द्वितीयपदादौ भुजाफलस्य ह्रासश्चाल्प एव\Dn{} सदैव त्रिज्याया गुणकारत्वाच्च हारकभूतकर्णह्रासनिमित्ता वृद्धिः केवलभुजाफलस्य ह्रासं जित्वा कर्णहृतं स्फुटभुजाफलं वर्धयति\Dn{}}
\Row{\Mk{mK13.39}{508}{511}{131}{131}That is why the base results for the half beginning with Cancer, those beginning with 434 in the Parahita and other handbooks, begin to decrease even before the mean quadrant is complete. In the series beginning 2,404, 6,398, the base result grows in the odd quadrant beginning at Capricorn and does not start to decrease, even in the second quadrant, until the Cosine equals the greatest result. The shrinking hypotenuse is the divisor, and at exactly that point the base result divided by the hypotenuse equals the greatest result, because the Sine itself is then the hypotenuse. In the eccentric-circle operation the equality is plain: subtract the greatest result from the Cosine and nothing is left. Even there, the base result obtained either by multiplying the Sine by the circumference and dividing by the degrees in a circle, or by multiplying the Sine by the greatest result and dividing by the Radius, is still smaller than the greatest result. But multiply that same result by the Radius and divide it by the hypotenuse at that instant, which equals the Sine, and it plainly comes out equal to the greatest result. The very numbers by which the greatest result was multiplied and divided are now the divisor and multiplier, respectively.}{अत एव परहितादिकरणपठितानां कर्क्यादिभुजाफलानां विलोभनादीनां मध्यमपदपरिपूर्तेः प्रागेव ह्रास आरभते\Dn{} विनीश्वरो दुग्धगतिरित्यादौ मकरादावोजपदे वर्धमानस्य भुजाफलस्य द्वितीयपदेऽपि अन्त्यफलतुल्यायां कोटिज्यायामेव ह्रासत्वमारभते\Dn{} क्षीयमाणस्य कर्णस्य हारत्वात् तत्रैव चान्त्यफलतुल्यत्वं कर्णहृतस्य भुजाफलस्य, तदानीं दोर्ज्याया एव कर्णत्वात्\Dn{} तत्तुल्यत्वं च प्रतिमण्डलकर्मणि कोटिज्याया अन्त्यफलशोधनेन शून्यत्वाद् विस्पष्टम्\Dn{} तदापि दोर्ज्यापरिधिघाताच्चक्रांशहृतस्य वा दोर्ज्यान्त्यफलघातात् त्रिज्याहृतस्य वा भुजाफलस्य यद्यप्यन्त्यफलादल्पत्वमेव स्यात्, तथापि पुनस्तस्यैव त्रिज्याहतस्य दोर्ज्यातुल्येन तात्कालिककर्णेन हृतस्यान्त्यफलतुल्यत्वं च विस्पष्टं, यतोऽन्त्यफलस्य गुणहारयोरेव तत्फलस्य हारत्वं गुणकारत्वं च स्यात्\Dn{}}
\Row{\Mk{mK13.44}{0}{0}{132}{132}Even in the fast operation that dispenses with the hypotenuse, the base result obtained by repeating until nothing changes stops increasing only at the end of a true quadrant. For there you subtract the apogee from each successive true position, take the Sine, multiply it by the circumference, and divide by the degrees in a circle. You turn that result as it stands into an arc and apply it to the true mean position again and again. So in the fast operation it is by the true quadrants alone that the motion is increased, decreased, decreased, increased.}{कर्णनिरपेक्षेऽपि शैघ्रकर्मण्यविशिष्टस्य भुजाफलस्य स्फुटपदान्त एव वृद्धिर्निवर्तते\Dn{} यतस्तत्र तत्तत्स्फुटादुच्चं विशोध्य नीतां दोर्ज्यां परिधिहतां चक्रांशहृतामेव चापीकृत्य स्फुटमध्यमे पुनःपुनः संस्क्रियते\Dn{} तस्माच्छैघ्रे कर्मणि स्फुटपदवशादेव धनक्षयक्षयधनानि स्युरिति निश्चीयते\Dn{}}
\HeadD{What the planet’s swing measures}
\Row{So the only doubt left is about the increase and decrease in the slow motion stated in “it is subtracted, added, added, subtracted”: the master gives no qualification there, and Bhāskara says something different. There is nothing wrong with that. The words “The swing of the planet that there is on the orbit” and what follows give a specific rule for the slow operation, and that settles the doubt. The swing of the planet on the slow circle of high and low, the distance in the form of a Sine between mean and true, is obtained by the rule of three. It is on the orbit itself: it is the distance between the mean and true lines taken on the orbit circle. So that is the very quantity to apply as a correction to the mean position.}{तस्माद् ‘ऋणधनधनक्षयाः स्युरि’त्युक्तमन्दगतिवृद्धिह्रासयोरेव संशयः, तत्र विशेषानभिधानात् भास्करेणान्यथोक्तत्वाच्चेति\Dn{} नैष दोषः\Dn{} यतः ‘कक्ष्यायां ग्रहवेग’ इत्यादिना मान्दे विशेषविधानात् संशयच्छेदः स्यात्\Dn{} मन्दनीचोच्चवृत्ते यो ग्रहवेगः ज्यारूपो मध्यमस्फुटविप्रकर्षस्त्रैराशिकेनानीयते स कक्ष्यायामेव कक्ष्यामण्डलगत एव मध्यमस्फुटसूत्रयोर्विप्रकर्षः\Dn{} ततः स एव मध्यमे संस्कार्य इति\Dn{}}
\Row{\PrEn{K057}{57}What this says is that we were told, “On the circumference of the circle the planets go around with their mean motion.” The distance of the planet’s line from the mean line that results from that motion is what he calls the “swing” here. By “swing” he means speed, or motion. It too is one component of the motion. It is found by the rule of three, with the stated circumference of the slow circle as the wish. And it is not the distance between the planet’s line and the mean line on the slow circle, but the distance on the orbit circle itself. That is, it is the Sine of the gap on the orbit circle between the point where the hypotenuse line meets it and the point where the center of the slow circle stands.}{एतदुक्तं भवति~— ‘वृत्तपरिधौ ग्रहास्ते मध्यमचारं भ्रमन्त्येवे’ति यदुक्तं, तद्वशात् यो मध्यमसूत्रात् ग्रहसूत्रविप्रकर्षः स एवात्र वेगशब्देनोक्तः\Dn{} वेगो जवः गतिरिति यावत्\Dn{} सोऽपि गतेरेकोंऽशः\Dn{} स च पठितमन्दपरिधेरिच्छाभूतात् त्रैराशिकेनानीतः\Dn{} सोऽपि न मन्दवृत्तगतो ग्रहमध्यसूत्रविप्रकर्षः कक्ष्यामण्डलगत एव\Dn{} \PrSa{K057}{57}कक्ष्यामण्डले यत्र कर्णसूत्रं स्पृशति यत्र च मन्दवृत्तमध्यमवतिष्ठते तदन्तरालज्येत्यर्थः\Dn{}}
\Row{\Mk{mK13.58}{0}{0}{133}{133}There is also a Sine on the planet’s own circle of high and low, spanning the gap to the point occupied by the planet on the part outside the orbit circle. Measured in minutes of the orbit circle, it is called the base result, and the corresponding upright is called the upright result. These two, which are used to find the hypotenuse, are in turn to be obtained here by the rule of three. If the distance on the orbit circle is so much, what is the distance on the circle of the hypotenuse, still measured in minutes of the orbit circle? That gives the base result on the slow circle. This is why the circumference of the slow circle has to vary with the hypotenuse: if the circle did not change, its Sines would not change either. So the same rule of three gives the upright result on that circle as well. Take the greatest result in the same way, multiplied by the hypotenuse and divided by the Radius. That is why the slow circle too grows and shrinks with the hypotenuse. That is also why there is something different about the way we find the slow hypotenuse.}{या पुनर्वृत्तबहिर्भागस्य ग्रहाक्रान्तप्रदेशस्यान्तरालगता ज्या स्वोच्चनीचवृत्तस्था कक्ष्यामण्डलकलाप्रमिता भुजाफलाख्या च तद्गता कोटिस्तादृशी कोटिफलस्याख्या\Dn{} ते कर्णसाधनभूते पुनरत्र त्रैराशिकेनानेये\Dn{} यदि कक्ष्यामण्डल इयान् विप्रकर्षः तदा कर्णवृत्तेऽपि कक्ष्यामण्डलकलाप्रमितः कियानिति मन्दवृत्तगतं भुजाफलं लभ्यते\Dn{} अत एव मन्दपरिधेः कर्णानुरूपो विकारः सिद्धः, वृत्तस्याविकारे तज्जीवानामप्यविकारात्\Dn{} ततस्तद्वृत्तगतकोटिफलानयनेऽपीदमेव त्रैराशिकम्\Dn{} तद्वदेवान्त्यफलं च कर्णगुणितं त्रिज्याहृतं ग्राह्यम्\Dn{} अत एव मन्दवृत्तस्यापि कर्णवशाद् वृद्धिह्रासौ\Dn{} अत एव मन्दकर्णानयनेऽ विशेषः सिद्धः\Dn{}}
\Row{The greatest result, the base result, and the upright result, all found from the true circumference at that instant, are measured in minutes of the true orbit. The radius of that orbit, measured in its own minutes, is equal to the Radius. You can therefore work backward here to find the radius of the orbit circle measured in those same minutes. Then everything that is to be done with the hypotenuse and the Radius can be done, in that order, with the Radius and the radius of the orbit circle found by working backward. Or find the hypotenuse in minutes of the orbit circle like this: if the hypotenuse has the number of the Radius when the radius of the orbit circle has the value found by working backward, what is the hypotenuse when the radius of the orbit circle equals the Radius? This is the very slow hypotenuse meant in finding “the distance between the Earth and a star-planet.” Compare:}{तत्र तत्कालस्फुटपरिध्यानीतानामन्त्यफलदोःकोटिफलानां त्रयाणामपि स्फुटकक्ष्याकलाप्रमितत्वात् तद्व्यासार्धस्यापि स्वकलाप्रमितस्य त्रिज्यातुल्यत्वाद् विपरीतकर्मणा तत्सदृशकलाप्रमितं कक्ष्यामण्डलव्यासार्धमिहानेतुं शक्यम्\Dn{} ततः कर्णत्रिज्याभ्यां कार्यं कर्म सकलं यथाक्रमं त्रिज्यया विपरीतकर्मसिद्धकक्ष्याव्यासार्धेन च कार्यम्\Dn{} कक्ष्यामण्डलकलाप्रमितः कर्णो वैवमानीयताम्~— यदि विपरीतकर्मानीतस्य कक्ष्याव्यासार्धत्वे त्रिज्यासङ्ख्यः कर्णस्तदा त्रिज्यातुल्ये कक्ष्याव्यासार्धे कियान् कर्ण इति\Dn{} भूताराग्रहविवरानयने अयमेव मन्दकर्णो विवक्षितः\Dn{}}
\VerseQ{\Mk{mK13.70}{0}{0}{134}{134}Divide the square of the Radius by that. You have the hypotenuse without the trouble of repeating until nothing changes. \Src{\emph{Tantrasaṅgraha}}}{“तेन हृता त्रिज्याकृतिरयत्नविहितोऽविशेषकर्णः स्यात्\Dn{}”}
\Row{So he accepts this operation too. Then do the calculation with the Radius and the hypotenuse just as prescribed. After all, it makes sense to give an operation that repeats until nothing changes only when there is no other way, or when you want to bring out a different line of reasoning. So it is only the mean Sine of the anomaly that produces the slow result, and only as that Sine grows and shrinks does the result grow and shrink. By the principle given before, then, the mean daily motion equals the true daily motion only when the base result is neither growing nor shrinking. So in the slow operation the boundary between addition and subtraction comes exactly at the end of a quadrant measured by the difference between the planet’s own apogee and its mean position.}{इतीदमपि कर्म तस्याभिमतमेव\Dn{} ततो यथाविहितमेव त्रिज्याकर्णाभ्यां कर्म कार्यं स्यात्\Dn{} गत्यन्तराभाव एव ह्यविशेषक्रिया वक्तुं युक्ता युक्त्यन्तरं प्रकाशयितुं वा\Dn{} अतो मान्दफलं प्रति मध्यभुजाज्याया एव कारणत्वात् तद्वृद्धिह्रासयोरेव वृद्धिह्रासौ\Dn{} अतः पूर्वोक्तन्यायेन दोःफलवृद्धिह्रासयोरसतोरेव मध्यमभोगस्य स्फुटभोगसाम्यं स्यात्\Dn{} अतो मान्दे स्वोच्चमध्यमान्तरे च पदान्त एव धनर्णसीमा\Dn{}}
\HeadD{Two directions of motion}
\Row{\PrEn{K058}{58}By the reasoning behind the daily motion from the hypotenuse, it might seem that the boundary between addition and subtraction is right at the crossing of the orbit circle and the eccentric circle. But the fact that the slow circle of high and low varies with the hypotenuse rules that out. How? Here is what you have to understand. Remember what we said before: the motion in minutes of every part of the circle of high and low is just the mean motion. And it is precisely the turning of the planet on the circle of high and low that we spoke of that makes the true daily motion differ from the mean.}{यत् पुनः कर्णभुक्तिन्यायेन कक्ष्याप्रतिमण्डलयोः सम्पात एव धनर्णसीमेति प्रतिभाति, तच्च मन्दोच्चवृत्तस्य कर्णानुविधायित्वादेव बाधितम्\Dn{} कथम्\Dn{} तत्रेदमवगन्तव्यम्\Dn{} \PrSa{K058}{58}उच्चनीचवृत्तावयवानां सर्वेषां मध्यगतितुल्यैव कलागतिरिति प्रागुक्तमिहानुसन्धेयम्\Dn{} किञ्च उच्चनीचवृत्ते यद् ग्रहस्य परिवर्तनमुक्तम्, तदेव मध्यमभोगात् स्फुटभोगस्य भेदकारणम्\Dn{}}
\Row{In the slow operation the planet goes backward around its own circle. That is because it moves faster than its apogee. For it is while on the eccentric circle itself that the planet goes around its own circle with the motion of the anomaly. Since it moves faster than the apogee, just after conjunction with it the planet must be at the crossing of the circle of high and low with the eccentric circle that lies near the apogee line. The mean and true planets, on the orbit circle and the eccentric circle respectively, move equally fast in yojanas. The planet there is outside the rim of the orbit circle, so its motion in minutes on the sphere of the stars is smaller, and the motion on the circle of high and low is backward relative to the revolution around the orbit circle. Since the two motions are opposed, their difference gives the planet’s eastward motion. That is how you find its eastward motion when it is in the upper half of the circle of high and low. In the lower half, it is only with respect to its own circle that the planet goes around backward. With respect to the sphere of the stars, that motion is forward. So there it is the sum that gives the eastward motion.}{भ्रमणं च मान्दे स्ववृत्तकक्ष्यायां प्रातिलोम्येनैव ग्रहस्य\Dn{} तत्र हेतुर्ग्रहस्य स्वोच्चाच्छीघ्रगतित्वम्\Dn{} यतः प्रतिमण्डलगत एव ग्रहः स्ववृत्तकक्ष्यायां केन्द्रचारं भ्रमति, तत उच्चाच्छीघ्रगतेरुच्चनीचवृत्तस्योच्चयोगानन्तरं ग्रहेण तत्प्रतिमण्डलसम्पातयोरुच्चरेखासन्न एव भाव्यम्\Dn{} कक्ष्याप्रतिमण्डलगयोर्मध्यमस्फुटग्रहयोर्योजनगतिसाम्यात् तत्स्थस्य ग्रहस्य कक्ष्याञ्चलाद् बहिर्गतत्वाद् भगोलकलागतेरल्पीयस्त्वात् प्रातिलोम्यं चोच्चनीचवृत्तस्य कक्ष्यामण्डलभ्रमणापेक्षया\Dn{} उभयोः प्रातिलोम्यात् तद्वियोग एव ग्रहस्य प्राग्गमनम्\Dn{} एवमुच्चनीचवृत्तस्योर्ध्वार्धे चरतो ग्रहस्य प्राग्गत्यानयनम्\Dn{} अधोर्धे स्ववृत्तापेक्षयैव प्रातिलोम्यं भ्रमणस्य\Dn{} तथापि भगोलापेक्षयानुलोमगतिरेव\Dn{} ततस्तत्संयोग एव प्राग्गमनम्\Dn{}}
\Row{Why is its motion then eastward with respect to the sphere of the stars? Take the diameter of the circle of high and low that is at right angles to the mean line. At the end of the first quadrant the planet is at its western tip. In the second quadrant it is already east of that tip, at a distance given by the upright’s Versed Sine result. So it goes on until the end of the third quadrant: the true line at each instant moves farther and farther east of the true line at the end of the first quadrant. Up to the end of the second quadrant the distance follows the Versed Sine. In the third it follows the Sine of the base. In the fourth the true line at each instant moves west of the line at the end of the third quadrant, in step with the upright’s Versed Sine. And back in the first quadrant it moves west again, in step with the Sine of the base.}{कुतस्तदा भगोलापेक्षया प्राग्गतिः\Dn{} उच्चनीचवृत्ते यन्मध्यसूत्रविपरीतदिक्कं व्याससूत्रं तस्य प्रत्यगग्रे हि प्रथमपदान्ते ग्रहः\Dn{} द्वितीयपदे ततः प्रागेव कोट्युत्क्रमज्याफलान्तरे\Dn{} एवं तृतीयपदान्तं यावत् प्रथमपदान्तस्फुटसूत्रात् तात्कालिकं स्फुटसूत्रं प्राक् प्राग्विप्रकृष्यते\Dn{} तत्रापि द्वितीयपदान्तं यावदुत्क्रमज्यानुसारी विप्रकर्षः\Dn{} तृतीये तद्भुजाज्यानुसारी\Dn{} चतुर्थे पुनः तृतीयपदान्तसूत्रात् प्रत्यगेव तात्कालिकं स्फुटसूत्रं विप्रकृष्यते कोट्युत्क्रमज्यानुसारेण\Dn{} पुनराद्यपदेऽपि भुजाज्यानुसारेण प्रत्यगेव विप्रकर्षः\Dn{}}
\Row{In the two middle quadrants, then, the planet on the circumference also moves east. So the planet’s daily motion on the sphere of the stars is the sum of the motion of the circle of high and low and that of the planet on it. That is why he says, “From the slow apogee on it is subtracted, added, added, subtracted.” It is quite plain, too, that the quantity being increased or decreased is the mean daily motion. But if you are correcting the mean planet, it is the distance between the mean and true planets that you have to apply in order to get the true planet. In that case, subtract the base result from the mean position when the planet is in the western half of the circle and add it when the planet is in the eastern half. That is the rule.}{ततो मध्यमपदयोस्तत्परिधिस्थग्रहस्यापि प्राग्गमनादुच्चनीचवृत्तस्य तत्स्थग्रहस्य च गतियोग एव भगोलगतग्रहभोगः\Dn{} अत उक्तं~— ‘ऋणधनधनक्षयाः स्युर्मन्दोच्चादि’ति\Dn{} मध्यमभोग एव धनमृणं वा क्रियत इत्येतच्च विस्पष्टम्\Dn{} मध्यमग्रहे चेन्मध्यस्फुटग्रहयोर्विप्रकर्ष एव स्फुटग्रहसिद्ध्यै संस्कार्यः\Dn{} तत्पक्षे वृत्तप्रत्यगर्धगे ग्रहे तत्तद्भुजाफलमृणं, मध्यमे प्रागर्धगे धनं च कुर्यादिति व्यवस्था\Dn{}}
\HeadD{Two ways to apply the correction}
\Row{So under the rule “subtracted, added, added, subtracted,” the dividing line between addition and subtraction is precisely the transverse diameter of the slow circle. When you apply the base result as a correction, it is the mean line itself. On the eccentric circle, it is the line from apogee to perigee that divides where the base result is subtracted from where it is added. For the method using the Sine and the Versed Sine it is the line at right angles to that one. Following the master’s intention, Bhāskara says:}{तस्मादृणधनधनक्षयपक्षे मन्दवृत्तगततिरश्चीनव्याससूत्रमेव धनर्णसीमा\Dn{} भुजाफलसंस्कारपक्षे मध्यसूत्रमेव\Dn{} प्रतिमण्डले तूच्चनीचरेखैव भुजाफलधनर्णसीमा\Dn{} क्रमोत्क्रमपक्षे तत्तिरश्चीनैव, इत्याचार्याभिप्रायमनुसरन्नाह भास्करः~—}
\VerseQ{\PrEn{K059}{59}Take the Sine in forward or reverse order, according to the quadrant of the anomaly. Here is how to obtain those Sines in detail. \Src{\emph{Mahābhāskarīya} 4.2}}{\PrSa{K059}{59}“जीवा क्रमोत्क्रमाभ्यां तु ग्राह्या केन्द्रपदक्रमात्\Dn{}\\ जीवानां ग्रहणोपायः कथ्यते विस्तरेण सः\DDn{}}
\VerseQ{\Mk{mK13.109}{512}{512}{135}{135}Express the arc in minutes and divide by 225 to get the quotient for the Sine. Then multiply the remainder by the current Sine difference and divide again by 225.}{लिप्तीकृत्य हरेन्मख्या जीवालब्धं ततः पुनः\Dn{}\\ वर्तमानहतं शेषं मख्या चैव विभाजयेत्\DDn{}}
\VerseQ{Add that to the sum already made, in forward or reverse order. Multiply the resulting Sine by the circumference and divide by 80. That is the result to be subtracted or added.}{पूर्वसङ्कलिते युक्ते या क्रमेणोत्क्रमेण वा\Dn{}\\ सा परिध्याहताशीत्या भक्ता क्षयधनं फलम्\DDn{}}
\VerseQ{In the successive quadrants of the anomaly, subtract, add, add, subtract. Always make that correction to the mean Sun after correcting it for the difference in terrestrial longitude.}{केन्द्रात् पदविभागेन क्षयो धनधनक्षयाः\Dn{}\\ देशान्तरीकृते सूर्ये कुर्यात् तन्मध्यमे सदा\DDn{}}
\VerseQ{Or else, if you want the true position, always subtract the base result in the signs beginning at Aries and add it in the signs beginning at Libra. \Src{\emph{Mahābhāskarīya} 4.3–6}}{केन्द्रे क्रियादिके वाथ फलं बाहोर्विशोध्यते\Dn{}\\ तुलादिके च तन्नित्यं देयं स्फुटदिदृक्षुभिः\DDn{}”}
\Row{\Mk{mK13.113}{513}{513}{0}{0}This detail about obtaining the Sines, too, is just what the master intended. For he gave 225, 224, and the rest, not the tabulated Sines and Versed Sines. Those numbers themselves have to be added up in forward or reverse order. That is why Bhāskara says “the sum already made.” Or to put it another way: when the result of dividing by 225 has been added to the sum of the preceding Sine differences, in forward order or in reverse, you get the Sine or the Versed Sine, respectively. Likewise, “last Sine difference” means precisely the last among the Sine differences needed in each case. It is the Sine difference by which you multiply the remainder divided by the arc interval.}{इति\Dn{} ज्याग्रहणेऽप्याचार्याभिप्रेत एवायं विशेषः\Dn{} यतस्तेन मखिभख्यादय एव पठिताः, न क्रमोत्क्रमज्यापिण्डाविति ता एव क्रमेणोत्क्रमेण वा सङ्कलयितव्याः\Dn{} अत उक्तं पूर्वसङ्कलित इति\Dn{} वा समतीतानां जीवानां क्रमेणोत्क्रमेण वा सङ्कलिते संयोगे युक्ते युक्ते सति मख्याप्तफले क्रमज्या चोत्क्रमज्या च स्यात्\Dn{} अन्त्यमौर्वीशब्देनापि तत्र तत्रापेक्षितासु खण्डज्यास्वन्त्यैवाभिधीयते\Dn{} यया धनुर्भागहृतं शिष्टं गुण्यते सान्त्यज्येत्यर्थः\Dn{}}
\Row{He gave the correction using the Sine and Versed Sine only to make the reasoning clear. He also gave the base-result correction because that is the one actually used in calculation. The words “if you want the true position” show that it is the working rule. And here is why the base result works as the correction. Even in the method using the Sine and Versed Sine, it is the base result itself that is applied in the first quadrant.}{युक्तिवैशद्यायैव क्रमोत्क्रमफलसंस्कार उक्तः\Dn{} भुजाफलसंस्कारस्यैव व्यावहारिकत्वात् तदुक्तिः\Dn{} स्फुटदिदृक्षुभिरित्यनेन तस्य व्यावहारिकत्वं सूचितम्\Dn{} भुजाफलसंस्कारयुक्तिश्चैवम्\Dn{} क्रमोत्क्रमपक्षेऽप्याद्ये फले भुजाफलमेव संस्क्रियते\Dn{}}
\Row{In the second quadrant, though, you first subtract the greatest result, the one the result has grown to over three signs, and then add the upright’s Versed Sine result. Only the difference between what is subtracted and what is added is to be applied as the remainder. So if you take the Versed Sine result from the greatest result, what is left equals the base result for that instant. And it is to be subtracted, since it is part of the negative greatest result. So it is to be subtracted throughout the first half of the anomaly. In just the same way, in the second half, in both the odd and the even quadrants, it is the base result itself that is to be added. So “subtracted, added, added, subtracted” follows the sequence of the anomaly quadrants. And the name “anomaly” belongs to the difference between the apogee and the mean position, and to that alone.}{द्वितीये तु राशित्रयेण विवृद्धमन्त्यफलं विशोध्य कोट्युत्क्रमफलं क्षेप्यम्\Dn{} शोध्यक्षेप्ययोरन्तरमेव शिष्टवत् संस्कार्यम्, इत्यन्त्यफलादुत्क्रमफले त्यक्ते शिष्टं तात्कालिकबाहुफलतुल्यम्\Dn{} तच्च शोध्यम्, ऋणात्मकान्त्यफलैकदेशत्वात्\Dn{} अतः केन्द्रपूर्वार्धे कृत्स्नेऽपि तच्छोध्यम्\Dn{} एव मुत्तरार्धेऽपि ओजयुग्मपदयोर्बाहुफलमेव क्षेप्यम् इति\Dn{} अतः केन्द्रपदक्रमादेव ऋणधनधनक्षयाः\Dn{} केन्द्राख्याप्युच्चमध्यमान्तरस्यैव\Dn{}}
\Row{\PrEn{K060}{60}Therefore the mean and true daily motions are equal only at the ends of the odd quadrants on the eccentric circle. So the daily motion from the hypotenuse is only rough: it comes out too small at those points. It is the daily motion from the Sine that gives the actual motion.}{तस्मात् प्रतिमण्डलौजपदान्तयोरेव मध्यमस्फुटभुक्त्योः साम्यम्\Dn{} ततः स्थूलैव कर्णभुक्तिः, तदानीमल्पत्वात् तस्याः\Dn{} \PrSa{K060}{60}तस्मात् जीवाभुक्तिरेव वास्तवी\Dn{}}
\HeadD{Why the hypotenuse gives a rough motion}
\Row{Granted that the daily motion from the hypotenuse is rough when you apply the base result as a correction. But how can it be rough in the eccentric-circle correction? The planet on the eccentric circle always moves equally fast in yojanas. Surely the true daily motion must be the mean daily motion in minutes, multiplied by the Radius and divided by the hypotenuse. Think of the minutes of the planet’s disk on the mean orbit. Multiply them by the Radius and divide by the hypotenuse, and you have the minutes that measure its disk on the true orbit. In the same way, surely the true motion must increase as the hypotenuse decreases and decrease as it increases. No. Even there, when the hypotenuse equals the Radius, the true daily motion can perfectly well exceed the mean. Why?}{अस्तु तर्ह्येवं भुजाफलसंस्कारपक्षे कर्णभुक्तेः स्थूलत्वं, प्रतिमण्डलस्फुटकर्मणि कथं तस्याः स्थूलत्वमुपपद्यते\Dn{} प्रतिमण्डलगतस्य ग्रहस्य योजनगतेः सदैव साम्यात् मध्यमकलाभुक्तया त्रिज्याहतया कर्णहृतयैव स्फुटभुक्त्या भाव्यम्\Dn{} यथा बिम्बकला मध्यकक्ष्यागतास्त्रिज्याघ्नाः कर्णहृताः स्फुटकक्ष्यागतास्तस्य ग्रहस्य मानकलाः स्युः\Dn{} एवं स्फुटगतेरपि कर्णवृद्धिह्रासवैपरीत्येनैव वृद्धिह्रासावुपपद्येते इति\Dn{} मैवम्\Dn{} तत्रापि त्रिज्यातुल्ये कर्णे युज्यत एव मध्यमभोगादाधिक्यं स्फुटभोगस्य\Dn{} कुतः\Dn{}}
\Row{The hypotenuse is shrinking rapidly, so the circle of high and low is also shrinking rapidly just then. The center of the orbit’s eccentric circle lies on the circumference of the circle of high and low and is being drawn toward the center of the sphere of the stars. So the planet at the crossing of the rims of the eccentric circle and the circle of high and low is itself drawn toward the mean planet on the orbit circle. This makes the true line attached to it turn. The speed of that turn is an extra component of the motion in yojanas, and that is why the true daily motion can exceed the mean there. So the daily motion from the hypotenuse is exact only when the planet is right at apogee or perigee. From there the roughness gradually increases until the end of an odd quadrant. It then decreases in reverse order and goes to zero at the end of the even quadrant. It is the daily motion from the Sine, then, that gives the actual motion. As for the objection beginning “For someone reckoning by portions of the arc, the daily motion stays the same, since for the Sun and Moon,” it does not touch a way of finding the daily motion from the Sine that follows the reasoning.}{कर्णस्य वेगेन ह्रासात् तदानीमुच्चनीचवृत्तस्यापि ह्रासाधिक्यात् तत्परिधिस्थस्य कक्ष्याप्रतिमण्डलकेन्द्रस्य भगोलमध्याभिमुखमाकृष्यमाणत्वात् प्रतिमण्डलोच्चनीचवृत्तनेमिसम्पातस्थो ग्रहोऽपि कक्ष्यामण्डलस्थमध्यग्रहाभिमुखमाकृष्यत इति तद्बद्धस्य स्फुटसूत्रस्य तन्निमित्तो यो भ्रमणवेगस्तेनांशेनाधिक्याद् योजनगतेर्युज्यत एव मध्यमभोगात् स्फुटभोगस्याधिक्यं तत्र\Dn{} तस्मादुच्चनीचसम एव ग्रहे कर्णभुक्तेः सूक्ष्मता स्यात्\Dn{} ततः क्रमेण वर्धमानं स्थौल्यम् ओजपदान्तं यावद्वर्धते\Dn{} तदुत्क्रमेण क्षीयमाणं स्थौल्यं युग्मपदान्ते शून्यत्वं चाप्नुयात्\Dn{} तस्माज्जीवाभुक्तिरेव वास्तवी\Dn{} यत्तूक्तं दूषणम् ‘अभिन्नरूपता भुक्तेश्चापभागविचारिणः रवेरि’त्यादिना तन्न युक्त्यनुसारिणि जीवाभुक्त्यानयने स्पृशेत्\Dn{}}
\Row{How then do you find it by following the reasoning? There are two components to the eastward motion of the Sun or Moon. One is found from the revolution counts by the rule of three. For any one planet it is always the same; it is always the mean motion. The other component is the rate of change of the arc of the base result. That is different at every instant. Apply that rate as a correction to the mean daily motion and you have the true motion. So that is the one to find for the instant in question. Since the mean motion is constant, calculators have already determined it for each planet. Here it is the reasoning for the other motion that needs to be explained.}{कथं तर्हि युक्त्यनुसारितदानयनम्\Dn{} रवीन्द्वोः प्राग्गतेर्हि द्वावंशौ स्तः\Dn{} तत्रैकोंऽशो भगणत्रैराशिकेनानीयते\Dn{} स चैकस्य ग्रहस्य सदैव तुल्यः सदैव मध्यगतिः\Dn{} इतरोंऽशो भुजाफलचापवेगः\Dn{} स च प्रतिक्षणं भिन्नः\Dn{} तमेव मध्यभुक्तौ संस्कृत्य स्फुटगतिरवगम्यते\Dn{} ततः स एव तात्कालिके आनेयः\Dn{} स्थिरत्वान्मध्यगतिः प्रतिग्रहमवधारितैव गणकैरितीतरां गतैव युक्तिरत्र प्रतिपाद्या\Dn{}}
\Row{\PrEn{K061}{61}Finding the anomaly is easy too, and its daily motion can be determined. Whichever quadrant or minute from the apogee the planet is in, the Sine and Cosine are at the end of that arc. The first thing to know is how fast the base of the two is increasing or decreasing at that instant. Next get the rate of change of its result. Correct the mean rate by that and you have the true rate. That is the order of operations for finding it here. As the anomaly goes around, the Sine changes at exactly the same rate as the arc at the start of an odd quadrant and at the end of an even one. From there, as the Cosine declines, the rate of change of the Sine falls below the steady rate of the arc in the same proportion. So the increment of the Sine gradually dwindles to zero in the space of one quadrant, up to the end of the odd quadrant, for it is the Sine difference that gives the change in the Sine. In the odd quadrant for the Sine and in the even quadrant for the Cosine, respectively, the Sine difference decreases in proportion to the decrease of the other Sine. All this was explained in detail in the chapter on mathematics.}{केन्द्रानयनमपि सुगमम्\Dn{} तद्भुक्तिश्चावधार्या\Dn{} उच्चात् प्रभृति यावतिथे पदे कलायां वा ग्रहो वर्तते तदग्रे दोःकोटिज्ये वर्तेते\Dn{} तयोर्भुजाया वृद्धेर्ह्रासस्य वा यावांस्तात्कालिको वेग इतीह प्रथमं ज्ञेयः\Dn{} ततस्तत्फलवेगः, तत्संस्कृतो मध्यवेगः स्फुटवेग.\Dn{} एवमिह तदर्थकर्मक्रमः\Dn{} केन्द्रपर्यय ओजपदादौ युग्मपदान्ते च चापगतिसमानैव दोर्ज्यागतिरपि\Dn{} ततः कोटिज्याह्रासानुरूपं नियतगतेश्चापस्य वेगादल्प एव दोर्ज्यागतिः\Dn{} \PrSa{K061}{61}एवमोजपदान्तं यावद्दोर्ज्यावृद्धिः क्रमेण हीयमाना पदेनैकेन शून्यत्वं प्राप्नोति, यतः खण्डज्यैव ज्यागतिः\Dn{} तस्याः पुनर्भुजाकोट्योरोजयुग्मपदयोः क्रमेणेतरज्याह्रासानुरूपह्रासः स्यात्\Dn{} एतत्सर्वं गणितपादे विस्तरेण प्रतिपादितम्\Dn{}}
\HeadD{Motion at an instant or over a day}
\Row{\Mk{mK13.167}{0}{0}{136}{136}Here is the rule of three. Take the hypotenuse line running in the direction of the arc at the point occupied by the planet. If the upright for a length equal to the Radius on that line is equal to the Cosine of the anomaly, what upright corresponds to a length on it equal to the motion of the anomaly? That is precisely the instantaneous rate of change of the Sine of the anomaly. But the hypotenuse line must be straight, whereas the anomaly moves along a curve. So by the principle given in the chapter on mathematics, surely it is the full chord corresponding to the motion of the anomaly that we must take as the wish here. No. There it was in finding the Sine and Cosine differences for an interval of 225 minutes, an eighth of a sign, that the full chord was made the wish. Here we want the instantaneous motion, so the wish is not the daily motion of the anomaly.}{अत्रेदं त्रैराशिकं~— यदि ग्रहाक्रान्तचापदिगनुसारिणी कर्णसूत्रे त्रिज्यातुल्यप्रदेशस्य कोटिः केन्द्रकोटिज्यातुल्या, तदा केन्द्रगतितुल्यस्य तत्सूत्रांशस्य कियती कोटिरिति\Dn{} सैव केन्द्रदोर्ज्यागतिस्तात्कालिकी\Dn{} नन्वृजुनैव कर्णसूत्रेण भाव्यम्, वक्रैव हि केन्द्रगतिः\Dn{} तस्माद् गणितपादोक्तन्यायेन केन्द्रगतिसम्बन्धिनी समस्तज्यैवेहेच्छात्वेन ग्राह्या इति\Dn{} मैवम्\Dn{} तत्र राश्यष्टमभागस्य तुल्यस्य मखिसङ्ख्यस्य भुजाकोटिखण्डानयने समस्तज्याया इच्छात्वमुक्तम्\Dn{} इह तु तात्कालिकगतेर्जिज्ञास्यत्वात् न दिनकेन्द्रगतेरिच्छात्वम्\Dn{}}
\Row{\Mk{mK13.174}{514}{514}{137}{137}Which motion is it, then? Only the motion for a single instant. It is so small that we cannot calculate with it. So the wish here is that very motion multiplied by the number of instants in a day, which makes it equal to the daily motion of the anomaly. For the true motion we are finding here is likewise the motion at that instant multiplied by the number of instants in a day. What this says is that we imagine the true motion at the instant we want to be the same at every instant of a civil day of 60 nāḍikās. The daily motion on that assumption is what is called the instantaneous motion. Some also call it the motion of the moment. The motion over the 60 nāḍikās centered on the chosen instant is generally about the same.}{कस्याः तर्हि\Dn{} क्षणमात्रसम्बन्धिन्या एव\Dn{} तस्या अल्पत्वादणुपारिमाणया तया न शक्यं व्यवहर्तुमिति सैव दिनक्षणगुणिता दिनकेन्द्रगतिसाम्यमापादितैवेहेच्छा, यतः स्फुटगतिरपि तत्क्षणजा दिनकालक्षणगुणिता ह्यत्रानीयते\Dn{} एतदुक्तं भवति~— अभीष्टक्षणे यावती स्फुटगतिस्तावत्येव षष्टिनाड्यात्मके सावनदिने सर्वेष्वपि क्षणेष्विति कल्प्यमाना दिनगतिरेव तात्कालिकी गतिरित्युच्यते\Dn{} सैव कैश्चिद् वेलाभुक्तिरिति चोच्यते\Dn{} या पुनरिष्टक्षणमभितः षष्टिनाडिकागतिः सा च प्रायेणैतत्समा\Dn{}}
\Row{\Mk{mK13.180}{515}{516}{0}{0}But when the planet is at apogee, its motion over the day centered there will be greater than its instantaneous motion, because the motion grows as you go out on either side of the apogee. At perigee its motion over the day centered there will be smaller than its instantaneous motion, because the daily motion is smaller away from perigee. When the upright is zero, though, the motion over the day centered there is exactly equal to the instantaneous motion. It is not only the true motion over the day centered there that equals the mean motion for that day: the same principle extends to fortnights, months, and the like. You can see all this in the mnemonic sentences for the true Moon. So the true motion at sunset equals the true motion over that day and night only when the Moon meets its apogee at sunset. The sunset motion is smaller in the signs beginning at Capricorn and greater in those beginning at Cancer. Away from the turn between the halves of the anomaly, then, the motion over that day and night is the motion at an instant close to sunset.}{उच्चस्थे ग्रहे तु तन्मध्यदिनगतिः तत्कालगतेरधिकैव स्यात्, उच्चमभितः क्रमेण महत्त्वाद् गतेः\Dn{} नीचप्राप्तौ तु तत्कालगतेरल्पैव तन्मध्यदिनगतिः, नीचविप्रकर्षवशादल्पत्वाद् दिनगतेः\Dn{} कोट्याः शून्यत्वे तु तत्कालगतिसमैव तन्मध्यदिनगतिः\Dn{} न केवलं तन्मध्यदिनस्फुटगतिरेव तद्दिनमध्यगतिसमा, अपितु पक्षमासादिष्वप्ययमेव न्यायः प्रसरति\Dn{} एतत् सर्वं चन्द्रस्फुटवाक्येषु द्रष्टव्यम्\Dn{} तस्मादस्तमये चन्द्रोच्चयोश्च योग एव तदहोरात्रस्फुटगतिसमास्तमयिकी स्फुटगतिः, मकरादावल्पा कर्क्यादावधिका च\Dn{} ततोऽयनान्तादन्यत्रास्तमयासन्नकालगतिरेव तदहोरात्रगतिः\Dn{}}
\Row{\PrEn{K062}{62}When, then, is it the motion in the early evening? You can work that out too by the reasoning given in the rule for finding Sine differences. How? We said there that from the start of the quadrant the Sine difference declines as the other Sine declines, while the gap between successive Sine differences grows as its own Sine grows. So the change in motion is greater on the side where the base result is greater, and the motion for the day and night is the instantaneous motion on that side. In an odd quadrant, then, it is the early-evening motion, and in an even quadrant it is the late-afternoon motion. But enough detail. Let us get back to what we were doing. So when you find the motion of the moment, take the motion of the anomaly itself as its full chord, with nothing at all taken off. But in finding the motion over a day, the anomaly’s motion is for a whole day, so it is its full chord that you must take as the wish. That is the distinction.}{कदा तर्हि सा प्रदोषगतिः स्याद् इत्येतदपि खण्डज्यानयनसूत्रोक्तयुक्त्या सेत्स्यति\Dn{} कथम्\Dn{} \PrSa{K062}{62}तत्र पदादितःप्रभृति खण्डज्याह्रास इतरज्याह्रासवत्, खण्डज्यान्तरवृद्धिस्तु निजज्यावृद्धिवदिति यदुक्तं तेन भुजाफलाधिकभागे गत्यन्तरस्याधिक्याद् अहोरात्रगतिस्तद्भागजा तात्कालिकी गतिः स्यात्\Dn{} तेनौजपदे प्रदोषगतिर्युग्मे सायाह्नजा\Dn{} अलमतिविस्तरेण प्रकृतमनुसरामः\Dn{} तस्माद् वेलाभुक्त्यानयने केन्द्रगतिरेव तत्समस्तज्या ग्राह्या, न मनागपि न्यूना\Dn{} दिनभोगानयने तु तस्या दिनकेन्द्रगतित्वात् तत्समस्तज्यैवेच्छेति विशेषः\Dn{}}
\HeadD{From a Sine to its arc}
\Row{So take the instantaneous rate of the Sine found by the rule of three, multiply by the circumference of the circle, and divide by the degrees in a revolution. This gives the instantaneous rate of the base result. Multiply it in turn by half the diameter and divide by the square root of the difference between the square of the Radius and the square of the base result. What you get is the instantaneous rate of the arc of the base result. Subtract it from the mean daily motion in the signs beginning at Capricorn, and add it in the signs beginning at Cancer. That is the true motion at that instant. Here are two verses on it:}{तस्मात्रैराशिकेनानीतां तात्कालिकीं दोर्ज्यागतिं वृत्तहतां चक्रांशविभक्तां तात्कालिकीं भुजाफलगतिं पुनर्व्यासार्धेन हत्वा त्रिज्यादोःफलकृतिवियुतिपदेन हरेत्\Dn{} तत्र लब्धां तात्कालिकीं भुजाफलचापगतिं मध्यमभुक्तौ मकरादावृणं कुर्यात्, कर्क्यादौ धनम्\Dn{} सा तत्क्षणस्फुटगतिः\Dn{} तत्रेमौ श्लोकौ~—}
\VerseQ{\Mk{mK13.198}{0}{0}{138}{138}Take the square root of the square of the Radius after subtracting the square of the Moon’s base result. Multiply the daily motion of its anomaly by its upright result in minutes and divide by that square root.}{“चन्द्रबाहुफलवर्गशोधित-\\ त्रिज्यकाकृतिपदेन संहरेत्\Dn{}\\ तस्य कोटिफललिप्तिकाहतां\\ केन्द्रभुक्तिमिह यत्समाप्यते\DDn{}}
\VerseQ{Subtract what you get from the motion in the signs beginning at Capricorn, and add it in the signs beginning at Cancer. That will be the Moon’s more exact motion, if it is the motion at that instant you want. \Src{\emph{Tantrasaṅgraha}}}{तद्विशोधय मृगादिके गतौ\\ क्षिप्यतामथ तु कर्कटादिके\Dn{}\\ तद् भवेत्स्फुटतरा गतिर्विधो-\\ रस्य तत्समयजां यदीच्छसि\DDn{}”}
\Row{But before you said to multiply the motion of the anomaly by the Cosine; here you say to multiply it by the upright result. And if you look at what the rest of the verse says, the divisor given before was half the diameter, whereas here it is the upright corresponding to the base result. Nor do you say anything about multiplying the result by the circumference and so on. So how do the two give the same result? To go from the rate of the Sine to the rate of its result, you use a rule of three. Apply that rule instead to the Cosine itself, which gives rise to the rate of the Sine, and you see why the verse tells you to multiply the motion of the anomaly by the upright result. We have already shown that the two rules of three give the same result even if their order is changed. Then there is the other difference: there the motion multiplied by the Cosine is divided by the Radius, while here the daily motion of the anomaly multiplied by the upright result is divided by the upright corresponding to the base result. That is how you get the rate of the base result turned into its arc.}{ननु कोटिज्यया पूर्वं केन्द्रगतिगुणनमुक्तम् इह तु कोटिफलेनेति श्लोकशेषस्यार्थं निरूप्य तत्र हरणमपि व्यासार्धेनोक्तम् इहतु दोःफलकोट्या\Dn{} फलस्य परिधिगुणनादिकमपि नोक्तम्, अतः फलसाम्यं कुतः\Dn{} दोर्ज्यागतेस्तत्फलगत्यानयने यत् त्रैराशिकं तन्निमित्तभूतायां कोटिज्यायामेव कृत्वेह कोटिफलेन केन्द्रगतिगुणनमुक्तं, त्रैराशिकयोः क्रमभेदेऽपि फलसाम्यस्योक्तत्वात्\Dn{} पुनरपि यो विशेषः तत्र कोटिज्यागुणितस्य त्रिज्यया हरणमुक्तम्, इह कोटिफलगुणितस्य केन्द्रभोगस्य दोःफलकोट्या हरणमुक्तम् इति\Dn{} तेन तत्फलं चापीकृतं भुजाफलगतिः स्यात्\Dn{}}
\Row{\PrEn{K063}{63}How? We gave a rule of three for getting the rate of a Sine from the motion of its arc. To get the motion of the arc from the rate of the Sine, you have to work that rule backward. So take the rate of the base result, found before by two rules of three, multiply it by half the diameter, and divide it by the upright corresponding to the base result. That gives the rate of its arc. Here is the rule of three: if the upright corresponding to the base result has a hypotenuse equal to the Radius, how long is the hypotenuse corresponding to the rate of the base result? That rate is a Sine difference of the base result and is close to its difference over a day; the hypotenuse is the arc belonging to it. Before, half the diameter was the divisor when you found the rate of the Sine from the motion of the anomaly. Here it is the multiplier. So you would multiply and divide by it. It makes no difference whether you do both or neither. So all you need to say here, to get the motion of the arc of the base result, is to multiply the motion of the anomaly by the upright result and divide by the upright corresponding to the base result.}{\PrSa{K063}{63}कथम्\Dn{} चापगतिसम्बन्धिज्यागत्यानयने यत्त्रैराशिकमुक्तं ज्यागत्या चापगत्यानयने तद्विपरीतं कर्म कार्यम्\Dn{} तत्र पूर्वोक्ते कर्मणि त्रैराशिकद्वयेन या दोःफलगतिरानीता तां व्यासार्धेन हत्वा दोःफलकोट्या हृत्वा तच्चापगतिर्लभ्या\Dn{} तत्रेदं त्रैराशिकं~— यदि दोःफलकोट्यास्त्रिज्यातुल्यः कर्णः, तदा दोःफलखण्डज्याभूतायाः तद्गतेर्दिनदोःफलखण्डासन्नायास्तच्चापभूतः कर्णः कियानिति\Dn{} पूर्वत्र केन्द्रगतेर्ज्यागत्यानयने व्यासार्धं हारः, इह तु गुणकारः\Dn{} ततस्तेन गुणनं हरणं च कार्यम्\Dn{} उभयस्मिन् कृतेऽप्यकृतेऽपि विशेषाभावात्\Dn{} अतोऽत्र केन्द्रगतेः कोटिफलगुणनं दोःफलकोट्या हरणं चैव वाच्यं दोःफलचापगतेः सिद्ध्यर्थम्\Dn{}}
\Row{\Mk{mK13.213}{517}{517}{0}{0}When the anomaly is in the signs beginning at Cancer, that correction must be added to the mean daily motion. The center of the circle of high and low, which lies on the circumference of the orbit circle, and the planet on the circumference of the circle of high and low are moving in the same direction. In the signs beginning at Capricorn their motions are in opposite directions, so you subtract one from the other. The Moon is named here to rule out the fast operation. It is also only for the Moon that the mean motion and the motion of the anomaly differ in the slow operation, which is why the verse specifies the daily motion of the anomaly as the quantity to be multiplied by the upright result.}{केन्द्रे कर्क्यादिगते दिनमध्यमगतौ क्षेप्यैव सा, कक्ष्यामण्डलपरिधिस्थोच्चनीचवृत्तनाभेस्तत्परिधौ ग्रहस्य च गत्योरेकदिक्कत्वात्\Dn{} तयोर्विपरीतदिग्गतित्वात् मकरादौ वियोगः कार्यः\Dn{} शैघ्र्यव्यावृत्त्यर्थमिह चन्द्रग्रहणम्\Dn{} तस्यैव च मान्दे मध्यमकेन्द्रयोगयोर्भेदात् केन्द्रभोगस्य कोटिफलगुण्यत्वोक्तेश्च\Dn{}}
\HeadD{Parameśvara’s rule and its uses}
\VerseQ{In Parameśvara’s commentary on “The true daily motion is the motion from the hypotenuse,” divide the square of the upright by half the diameter. The quotient is subtracted in the signs beginning at Cancer and added in the signs beginning at Capricorn.}{“कर्णभुक्तिः स्फुटेत्यत्र व्याख्याने पारमेश्वरे\Dn{}\\ व्यासार्धाप्तं कोटिवर्गात् कर्क्येणादावृणं धनम्\DDn{}}
\VerseQ{\Mk{mK13.218}{0}{0}{139}{139}Apply it to the upright. Half the diameter decreased or increased by that upright is the hypotenuse in the rule for motion. That is how he gives another way of finding an exact daily motion.}{कोट्यां तदूनयुग् व्यासदलं गतिविधौ श्रुतिः\Dn{}\\ प्रकारान्तरमाहैवं सूक्ष्मभुक्तिप्रसिद्धये\DDn{}}
\VerseQ{Because even this rule of my teachers’ father is rough, a spiteful man said, “Parameśvara and his pupils do not know the motion of the moment at all.”}{गुरूणां मे पितात्रापि स्थौल्यान्मत्सरिणोदिते\Dn{}\\ परमेश्वरतच्छिष्या नैव वेलागतिं विदुः\DDn{}}
\VerseQ{\Mk{mK13.220}{518}{518}{0}{0}The lord Netranārāyaṇa, a Kauṣītaki, heard this and told me. This is what I explained to him then: \Src{\emph{Siddhāntadarpaṇa}}}{इति कौषीतकी श्रुत्वा नेत्रनारायणः प्रभुः\Dn{}\\ मह्यं न्यवेदयत् तस्मै तदैवं प्रत्यपादयम्\DDn{}}
\VerseQ{\Mk{mK13.221}{519}{519}{0}{0}I went to my teachers for the whole procedure for the motion of the moment, down to the last step. It was my teachers, the sons of Parameśvara, who, addressing that twice-born man,}{कर्म वेलागतौ सर्वमभिगम्यापदं गुरून्\Dn{}\\ परमेश्वरपुत्रा मे गुरवस्तं द्विजं प्रति\DDn{}}
\VerseQ{spoke these words. Or perhaps that is the connection the wording suggests here.}{प्राहुर्वाक्यमितीहास्य सम्बन्धः सूच्यतेऽपि वा\Dn{}”}
\Row{\PrEn{K064}{64}This motion is different at every instant. With this motion the method does not “fall apart,” because it is on firm ground. Besides, that same failing would arise even in computing a true position if you used the current Sine difference to get the Sine difference for part of an arc interval. The point is that you must take care to avoid the failing there too. That is why Govindasvāmin gives a correction in the passage beginning “You are to divide it.” Parameśvara’s commentary gives a slightly different correction in the passage beginning “arc.” But the problem with the reasoning remains the same there: the fruit is the difference between Sine differences, the wish is a portion of the arc interval, and the measure is the whole arc interval. So that too is no more than a working rule. The procedure in the two verses on “the square of the Moon’s base result” is the one that has the reasoning on its side, because it follows from the reasoning of the rule for finding Sine differences.}{एषा गतिः प्रतिक्षणं भिन्नैव\Dn{} तस्यां न विशीर्यते दृढत्वादस्याः\Dn{} किं च स्फुटेऽप्येतद्दोषः प्रसज्येत, यदि वर्तमानखण्डज्यया चापखण्डस्य ज्याखण्ड आनीयते\Dn{} \PrSa{K064}{64}तस्मात् तत्रापि एतद्दोषपरिहाराय यत्नः कार्य इत्याशयः\Dn{} अत एव गोविन्दस्वामिना ‘छेद्या ते’ इत्यादिना तत्संस्कार उक्तः\Dn{} तत ईषद्भिन्नः पारमेश्वरेऽपि भाष्ये चापेत्यादिनोक्तः\Dn{} तत्रापि युक्तिदूषणं तदवस्थमेव, यतस्तत्र खण्डज्यान्तरस्यैव फलत्वं, चापांशस्येच्छात्वं, चापभागस्य कृत्स्नस्य प्रमाणत्वम्\Dn{} तस्मात् तस्यापि व्यावहारिकत्वमेव\Dn{} खण्डज्यानयनसूत्रयुक्तिसिद्धत्वाच्च चन्द्रबाह्वादिश्लोकद्वयोक्तस्यैव युक्तियुक्तत्वम्\Dn{}}
\Row{Still, “The true daily motion is the motion from the hypotenuse” is to be used in certain cases:}{यत्पुनरुक्तं कर्णभुक्तिः स्फुटेति तच्च क्वचिद् ग्राह्यम्\Dn{}}
\VerseQ{\Mk{mK13.233}{520}{521}{140}{140}Take \Fr{5}{9} of the Sun’s daily motion and \Fr{1}{25} of the Moon’s. Add to the first and subtract from the second, in seconds, \Fr{1}{4} of its number of minutes. Those are the two true disk sizes. \Src{\emph{Mahābhāskarīya} 5.6}}{“नवांशाः पञ्चभोगस्य भूतवर्गांशवेधस्य\Dn{}\\ तुरीयविलिप्ताभिः युतहीने तनू स्फुटे\DDn{}”}
\Row{For the shortcut given there for finding disk sizes in minutes, use the daily motion from the hypotenuse, not the actual motion. The same goes for other calculations, such as finding parallax in latitude in minutes. Wherever you take the pair of true and mean daily motions as stand-ins for the Radius and the hypotenuse, it is always the daily motion from the hypotenuse that stands for the Radius and the mean daily motion that stands for the hypotenuse. For calculations at a particular instant it is the actual motion that is to be used. The \emph{Sūryasiddhānta} too gives many operations worked with the daily motion from the hypotenuse. In every one of those, use the daily motion from the hypotenuse given by Bhāskara, since that alone stands for the Radius. The daily motion from the hypotenuse given by Parameśvara comes close to the daily motion from the Sine, so its use is restricted to things like finding the half duration of an eclipse. That is the distinction.}{इति यदुक्तं बिम्बकलानयने लघुकर्म तत्र कर्णभुक्तिरेव ग्राह्या न वास्तवी\Dn{} एवमन्यत्रापि नतिकलाद्यानयने\Dn{} यत्र त्रिज्याकर्णद्वन्द्वप्रतिनिधित्वेन स्फुटमध्यमभोगद्वन्द्वं परिगृह्यते तत्र सर्वत्र कर्णभुक्तिरेव त्रिज्यास्थानीया, कर्णस्था नीया च मध्यमभुक्तिः\Dn{} तात्कालिकीकरणेषु वास्तवी भुक्तिरेव ग्राह्या\Dn{} सूर्यसिद्धान्तेऽपि कर्णभुक्तिसाधनानि बहूनि कर्माण्युच्यन्ते\Dn{} तत्र सर्वत्र भास्करोक्तकर्णभुक्तिरेव ग्राह्या, तस्या एव त्रिज्याप्रतिनिधित्वात्\Dn{} पारमेश्वरोक्तकर्णभुक्तेः जीवाभुक्तयासन्नत्वात् स्थित्यर्धादिविषयैव सेति विभागः\DDn{}}
\Row{End of the chapter on the reckoning of time.}{कालक्रियापादः समाप्तः\Dn{}}
\Row{May there be good fortune.}{शुभं भूयात्\Dn{}}

\HeadB{gola}{The Sphere}{The Sphere}{The fourth chapter of the \emph{Āryabhaṭīya}}{गोलपादः}{आर्यभटीयस्य चतुर्थः पादः}
\HeadC{pL01}{1. The ecliptic}{Verse 1}{The ecliptic}{आर्या १}{अपमण्डलम्}
\Row{\PrEn{L001}{1}Good fortune!}{\PrSa{L001}{1}\DDn{} श्रीः\DDn{}}
\Row{The \emph{Āryabhaṭīya}, composed by the honored teacher Āryabhaṭa, with the commentary written by Nīlakaṇṭha of the house of Kelallur, of the line of Garga, who pressed the soma}{श्रीमदार्यभटाचार्यविरचितम् आर्यभटीयं गार्ग्यकेरलनीलकण्ठसोमसुत्वविरचितेन भाष्येण समेतम्\Dn{}}
\Row{The chapter on the sphere}{गोलपादः\Dn{}}
\VerseQ{I bow to the Sun, whose light rises in his own place among the stars, and who lights up the globe of the Earth and the sphere of the stars with his own rays.}{स्वर्क्षदेशोदितज्योतिर्गोभिर्योऽर्कः स्वरश्मिभिः\Dn{}\\ प्रकाशयति भूगोलं भगोलं च नमामि तम्\DDn{}}
\VerseQ{\Mk{mL01.9}{522}{523}{0}{0}I bow to the honored Bhaṭa, who says, “My pupils are to understand the truth about the two spheres as I tell it.”}{शिष्यैस्तत्त्वं मया ज्ञेयमुच्यमानं भगोलयोः\Dn{}\\ इति ब्रवीति यस्तस्मै भटाय श्रीमते नमः\DDn{}}
\Row{Whether you start from the beginning of this day of Brahmā, the beginning of the cycle in question, or the time your own treatise was composed, this is all that the mean and true calculations here tell you: when so much time has passed, the planets have reached such and such true positions in signs and the smaller divisions. They do not tell you how those positions relate to true civil time. And when you use the rule of three to find a mean position from the number of days elapsed and then correct it, the true position you get is still known only in relation to sidereal measure. “When so much sidereal time has passed, this is the true position.” Even that does not tell you how it relates to true civil time.}{कल्पादेर्वा तत्तद्युगादेर्वा स्वग्रन्थकरणकालात् प्रभृति वा एतावति काले गते ग्रहाणां राश्यादिकं स्फुटमेतावदित्येतावदेवेह मध्यमस्फुटकर्मभ्यां ज्ञायते\Dn{} न पुनस्तस्य स्फुटसावनेन सह सम्बन्धः\Dn{} यदा पुनरहर्गणात् त्रैराशिकेन मध्यममानीय स्फुटीक्रियते तदापि तस्य स्फुटस्यार्क्षमानेनैव सह सम्बन्धो ज्ञायते\Dn{} एतावत्यार्क्षमाने याते एतावच्च स्फुटमिति\Dn{} तेनापि न स्फुटसावनेन सह सम्बन्धो ज्ञातः\Dn{}}
\Row{\PrEn{L002}{2}\Mk{mL01.15}{524}{524}{0}{0}The time we learn from instruments such as the gnomon and the bowl instrument is time in true civil measure. Only once you know how the two are related can you say, “A prince has just been born; these are the true positions at that moment.” With eclipses too, only when you know the relation to civil time can you tell whether there will be an eclipse or not, when the touch and the release will occur, and so on. The chapter on the sphere begins in order to show the principles for doing that. The difference between the turning of the planets and the turning of the wind Pravaha is the basis of nearly all the calculation of the planets beyond their mean positions. So the first thing he shows is that difference:}{स्फुटसावनमानगत एव कालः शङ्कुकपालयन्त्रादिभिर्ज्ञायते\Dn{} ततस्तेन सहास्य सम्बन्धे ज्ञात एवेदानीं राजकुमारे जाते एतावत् स्फुटमिति वक्तुं शक्यम्\Dn{} ग्रहणादावपि सावनेन सह सम्बन्धे ज्ञात एव तत्सदसद्भावस्पर्शमोक्षादिकं ज्ञातुं शक्यमिति तन्न्यायप्रदर्शनपरो गोलपाद आरभ्यते\Dn{} \PrSa{L002}{2}तत्र ग्रहभ्रमणस्य प्रवहवायुभ्रमणवैलक्षण्यमेव मध्यमादन्यस्य प्रायेण कृत्स्नस्य ग्रहगणितकर्मणो मूलमिति तद्वैलक्षण्यं प्रथमं दर्शयति—}
\VerseA{\Lat{meṣādeḥ kanyāntaṃ samam udag apamaṇḍalārdham apayātam\\\relax taulyāder mīnāntaṃ śeṣārdhaṃ dakṣiṇenaiva}From the beginning of Aries to the end of Virgo half of the ecliptic has turned off to the north, and from the beginning of Libra to the end of Pisces the other half has turned off just as far to the south.}{मेषादेः कन्यान्तं सममुदगपमण्डलार्धमपयातम्\Dn{}\\ तौल्यादेर्मीनान्तं शेषार्धं दक्षिणेनैव\DDn\,१\DDn{}}
\Row{The first half of the circle of the planets has turned off due north; the other half has turned off due south. Turned off to the north and south from what? The words “to the north” tell you that it is from due east and west, since north and south are the directions set against east and west. If it had turned off toward two opposite intermediate directions, the reference would run in a corresponding intermediate direction. That sort of thing follows from principles we know from ordinary life.}{इति\Dn{} ग्रहचक्रस्य प्रागर्धं सममुदगेवापयातम् ; इतरदर्धं समं दक्षिणतश्च\Dn{} कुत उदग्दक्षिणतश्चापयातम्\Dn{} समपूर्वापरत इत्येतच्च सममुदगित्यनेनैव सिद्धं, दक्षिणोत्तरप्रतियोगित्वात् पूर्वापरयोः\Dn{} यद्येकान्तरयोः विदिशोरपयातं तर्हीदृशविदिङ्मार्गोऽवधिरित्यादिकं लोके न्यायसिद्धमेव\Dn{}}
\Row{Since this path is a circle, the reference from which it slants must be circular too. If one and the same circle lies on both sides of that reference, it must slant with respect to it. It is not that a circle is cut in two and the halves are moved to the north and south sides, running east and west. Only in that case would it run straight east and west. The word “other” in “the other half” shows that that is not what is happening here. So it is indeed inclined to the circle that serves as its reference. And that circle runs straight down and up. Only if it runs that way can the two halves of the other circle lie to either side of it. If the reference circle were itself slanted, the two halves would lie above and below it instead. So the reference circle runs due east and west.}{अस्य मण्डलाकारत्वात्तदवधिभूतः प्रदेशोऽपि मण्डलाकार एव, यदपेक्षयास्य तिर्यक्त्वम्\Dn{} एकस्यैवोभयपार्श्वगतत्वे तदपेक्षयास्य तिर्यक्त्वमेव युज्यते ; न पुनरेकं मण्डलमर्धशः छित्त्वा तस्योदग्दक्षिणपार्श्वयोः पूर्वापरतया क्षिप्यते तदैवास्य ऋजुतया भाव्यम्\Dn{} अत्र तु न तथेति शेषार्धमित्यत्र शेषशब्देन द्योत्यते\Dn{} तस्मात्तदवधिभूतमण्डलापेक्षयास्य तिर्यत्तवमेव युज्यते\Dn{} तच्चाध ऊर्ध्वमेव\Dn{} तस्य तथात्व एवास्य तदभितोऽर्धशोगतत्वं युज्यते\Dn{} तस्य तिर्यक्त्वे तु तदपेक्षया तस्यार्धयोरुपर्यधोगतत्वमेव युज्यते\Dn{} तस्मात् तन्मण्डलं पूर्वापरमेव\Dn{}}
\HeadD{The equator and the ecliptic}
\Row{But where does that circle run east and west and down and up as well? It can run down and up only in a particular place. For the Earth is round, living things dwell all over it, and what counts as up and down changes with the observer, as he will tell us. His words “from the Sun’s rising in Aries at Laṅkā” show that the treatise is framed with Laṅkā as its reference. So it is there that the circle runs down and up. That very circle is the middle of the sphere of the wind. Its name in common use is the equator.}{कुत्र पुनस्तन्मण्डलं पूर्वापरमध ऊर्ध्वं च\Dn{} क्वचिदेव तस्याध ऊर्ध्वत्वं संभवति\Dn{} भूमेर्गोलाकारत्वस्य सर्वत्र प्राणिनिवाससद्भावस्य च ऊर्ध्वाधोदिशोर्द्रष्ट्रपेक्षया भेदस्य च वक्ष्यमाणत्वात्\Dn{} ‘अजार्कोदयाच्च लङ्कायाम्’ इति लङ्कामधिकृत्य शास्त्रप्रणयनात् तत्रैव तस्याध ऊर्ध्वत्वम्\Dn{} तदेव वायुगोलमध्यम्\Dn{} घटिकामण्डलमिति तस्याख्या च लोके प्रसिद्धा\Dn{}}
\Row{But how can that be a name in common use when the circle has no use outside the calculation of the planets? There is nothing wrong with that. The people you deal with are your world for that purpose, as those who know the principles say:}{कथमस्य लोकप्रसिद्धिः, ग्रहगणितादन्यत्रोपयोगाभावादितिचेत् नैष दोषः\Dn{} यश्च यैर्व्यवहरति स तत्र लोक इति हि न्यायविदो वदन्ति\Dn{}}
\VerseQ{\PrEn{L003}{3}\Mk{mL01.41}{525}{525}{0}{0}Where a word and its meaning are seen in use, that is what we call a world.}{\PrSa{L003}{3}“लोक्येते यत्र शब्दार्थौ लोकस्तेन स उच्यते”}
\Row{\Mk{mL01.42}{526}{526}{0}{0}So this circle that turns off from the equator in this way is called the ecliptic. It is called \emph{apakrama}, “turning off,” precisely because it has turned off from the equator. The same circle is also called \emph{apamaṇḍala}, the ecliptic. From the beginning of Aries to the end of Virgo, each successive point of that half lies off to the north of the circle called the equator. So the greatest displacement is at the midpoint, where Gemini meets Cancer. That is what he gives as 24, the syllable \emph{bha}, in “The declination is 24; the degrees of the planets.”}{इति च\Dn{} तस्माद्घटिकामण्डलादेवमपयातमपक्रमाख्यमिदं मण्डलम्\Dn{} तदपेक्षयापक्रान्तत्वादेवापक्रमशब्देनोच्यत इति ; तदेवापमण्डलमिति चोच्यते\Dn{} तस्य यदर्धं मेषादेः प्रभृति कन्यान्तं तद्घटिकाख्यात् क्रमेणोदग्दिश्येवापयातम्\Dn{} ततस्तन्मध्यस्य मिथुनकर्कटसन्धेः परममपयानं च सिद्धम्\Dn{} तदेव ‘भापक्रमो ग्रहांशा’ इत्यत्र भेति पठितम्\Dn{}}
\Row{That is, the gap between the two circles there is 24 degrees. And that is \Fr{1}{15} of the circle of the stars. In the same way, on the other half, from the beginning of Libra to the end of Pisces, the midpoint is displaced by just as great an arc. Is that greatest displacement a Sine or an arc? The word “degrees” rules out the doubt. Writers of treatises use “degrees” only for parts of a circumference and speak of Sines only in minutes. So to measure the gap we must imagine another circle, running down and up and also north and south. The gap measured on that circle is 24 degrees.}{तत्र चतुर्विंशतिभागात्मकं तयोर्विवरमित्यर्थः\Dn{} ज्योतिश्चक्रपञ्चदशभागतुल्यं च तत्\Dn{} एवं तुलादिमीनान्तापरार्धस्य च तन्मध्यधनुरन्तरमपि तावदपयातम्\Dn{} तद् ज्याकारं वा चापाकारं वा परममपयानमित्येष संशयोंऽशशब्देन व्युदस्यते\Dn{} परिधिभाग एव ह्यंशशब्देन व्यवहारस्तन्त्रकाराणां, कलाभिरेव ज्याव्यवहार इति नियमात्\Dn{} तस्मात्तत्परिच्छेदाय अध ऊर्ध्वं दक्षिणोत्तरमपि किञ्चिन्मण्डलं कल्पनीयं, यद्गतं तद्विवरं चतुर्विंशतिभागात्मकम्\DDn\,१\DDn{}}
\ifSan\else\par\needspace{273pt}\fi
\HeadC{pL02}{2. What moves on the ecliptic}{Verse 2}{What moves on the ecliptic}{आर्या २}{अपमण्डलचारिणः}
\Row{\Mk{mL02.1}{0}{0}{141}{141}That is how the ecliptic and the equator are situated relative to one another. Take the line out along either circle as the hypotenuse and the base is equal to the Sine of 24 degrees. The direct distance between their tips, on the other hand, is just the full chord of 24 degrees. Why set this up in the first place? He tells us:}{एवमयमपक्रममण्डलस्य घटिकामण्डलस्य च प्रदेशतः सम्बन्धः\Dn{} तयोरन्यतरस्य कर्णत्वे चतुर्विंशतिभागार्धज्यातुल्या भुजा\Dn{} तदग्रयोरन्तरं केवलं चतुर्विंशतिभागसमस्तज्यातुल्यं च\Dn{} किमर्थं पुनरिदं कल्प्यत इत्याह~—}
\VerseA{\Lat{tārāgrahendupātā bhramanty ajasram apamaṇḍale 'rkaś ca\\\relax arkāc ca maṇḍalārdhe bhramati hi tasmin kṣiticchāyā}The nodes of the star-planets and of the Moon move without end on the ecliptic, and so does the Sun. And half a circle from the Sun the shadow of the Earth moves on it.}{ताराग्रहेन्दुपाता भ्रमन्त्यजस्रमपमण्डलेऽर्कश्च\Dn{}\\ अर्काच्च मण्डलार्धे भ्रमति हि तस्मिन् क्षितिच्छाया\DDn\,२\DDn{}}
\Row{The Sun moves all the time on the ecliptic itself. It never strays north or south of it. That is its path and no other. Nor is the path the Sun’s alone: the nodes of the star-planets and of the Moon move on it too.}{इति\Dn{} अर्कोऽजस्रमपमण्डल एव भ्रमति\Dn{} न कदाचिदपि तत उत्तरतो दक्षिणतो वा भ्रश्यति, इत्येष एव तस्य पन्थाः\Dn{} न केवलं तस्यैवायं पन्थाः ; ताराग्रहेन्दूनां पाताश्च तत्रैव भ्रमन्ति\Dn{}}
\Row{\PrEn{L004}{4}Where the Earth’s disk hides the Sun, its rays cannot reach. The region of space thus bounded is what we call “the shadow of the Earth” here. It comes to a needle point, because the Sun’s disk is larger than the Earth’s. It always goes around with its middle on the ecliptic itself, since the Earth’s disk lies half on either side of the path of the ecliptic. How far along is the shadow in its course? It goes around half a circle from the Sun. So add 6 signs to the true position of the Sun to get the shadow’s true position. That is why Muñjāla says, “The shadow-planet is the Sun with 6 signs added.”}{क्षितिबिम्बेन तिरोहितत्वाद् भास्वतस्तद्रश्मयो यत्र न प्रसरन्ति, तत्परिच्छिन्नो य आकाशप्रदेशः स इह भूच्छायाशब्देनाभिधीयते\Dn{} सा च सूच्यग्रा ; क्षितिमण्डलान्महत्त्वादर्कमण्डलस्य\Dn{} सा चापक्रममण्डल एव मध्यं कृत्वा सदा भ्रमति ; अपमण्डलमार्गमभितोऽर्धशो विभक्तत्वात् क्षितिमण्डलस्य\Dn{} \PrSa{L004}{4}भ्रमन्त्यास्तस्याः कियती गतिः, अर्कान्मण्डलार्धे हि सा भ्रमति ; तस्मादर्कस्फुटे राशिषट्कं प्रक्षिप्य तत्स्फुटं ज्ञेयम्\Dn{} अत एवाह मुञ्जालः~— “छायाग्रहः सषड्भोऽर्क” इति\DDn\,२\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL03}{3. The latitudes of the Moon and the planets}{Verse 3}{The latitudes of the Moon and the planets}{आर्या ३}{विक्षेपः}
\Row{So this is the path those eight follow. But what path do the other six planets, the Moon and the rest, follow? And so he says:}{एवमेतेषामष्टानामयमेव मार्गः\Dn{} इतरेषां चन्द्रादीनां षण्णां ग्रहाणां पुनः को मार्ग इत्यत आह~—}
\VerseA{\Lat{apamaṇḍalasya candraḥ pātād yāty uttareṇa dakṣiṇataḥ\\\relax kujagurukoṇāś caivaṃ śīghroccenāpi budhaśukrau}From its node on the Moon goes to the north of the ecliptic, and to the south. So do Mars, Jupiter, and Saturn, and so do Mercury and Venus, by their fast apogees as well.}{अपमण्डलस्य चन्द्रः पाताद्यात्युत्तरेण दक्षिणतः\Dn{}\\ कुजगुरुकोणाश्चैवं शीघ्रोच्चेनापि बुधशुक्रौ\DDn\,३\DDn{}}
\Row{They follow this same path too. Only they do not go around on it all the time. Something in each case takes them off it, to the north and to the south. When do they meet it again, then, and where do they start to move off to the north and to the south?}{इति\Dn{} तेषामप्ययमेव मार्गः\Dn{} किन्तु ते अजस्रं न तत्रैव भ्रमन्ति\Dn{} कुतश्चित् कारणविशेषात् तत उत्तरतो दक्षिणतश्च विक्षिप्यमाणत्वात्\Dn{} तेषां पुनः कदा वा तत्प्राप्तिः, कुतः प्रभृति वोत्तरतो दक्षिणतश्च विक्षिप्यन्ते\Dn{}}
\Row{\Mk{mL03.9}{527}{528}{0}{0}Take the Moon first. “From its node on” it goes “to the north of the ecliptic, and to the south,” so the point where it meets the ecliptic changes from one revolution to the next. For the Moon’s two nodes are in motion, and they go backward. From the order in which the Moon travels, it follows that it goes north from the first node, Svarbhānu, and south from the second, Ketu. So if it meets the ecliptic at a certain point on one round, on the next round it meets it behind that point. In 19 years the node meets every part of the ecliptic, so the Moon can meet it anywhere along its circumference. That is why this is the Moon’s path too. It is from this very path that the Moon moves equally far off on either side.}{चन्द्रस्तावत् स्वपातात् प्रभृत्यपमण्डलादुत्तरतो दक्षिणतश्च याति इति प्रतिभगणं तस्यापक्रममण्डलयोगप्रदेशो भिद्यते\Dn{} पातयोर्गतिमत्त्वाद् विलोमगौ च तौ चन्द्रपातौ\Dn{} तत्र प्रथमपातात् स्वर्भानोरुत्तरतः, द्वितीयपातात् केतोः दक्षिणत इत्येतत् क्रमवशात् सिद्धम्\Dn{} ततः कस्मिंश्चित्पर्ययेऽपमण्डलस्य येन प्रदेशेन संयोगः ततो द्वितीये पर्यये ततः पृष्ठत एव संयोगः\Dn{} तत एकोनविंशत्या संवत्सरैः सर्वेषामप्यपमण्डलपरिधिभागानां पातेन संयोगात् कृत्स्नस्याप्यपमण्डलपरिधेश्चन्द्रयोगयोग्यता स्यादेव ; इत्ययमेवास्यापि मार्गः\Dn{} यतस्तत एवोभयतः साम्येन विक्षिप्यते\Dn{}}
\Row{\PrEn{L005}{5}On every round, the Moon meets the ecliptic when it lines up with either node. When both nodes are three signs from the point the Moon has reached, its latitude from the ecliptic is greatest. When the true Moon is three signs ahead of the first node, that greatest latitude is north; when it is three signs ahead of the second node, the greatest latitude is south. So after the first node it draws farther and farther north of the ecliptic. After the second node it draws farther and farther south. The latitude thus grows over three signs, then falls steadily in the even quadrants, reaching zero at the two nodes.}{प्रतिपर्ययं पातद्वयसाम्ये अपमण्डलसंयोगः\Dn{} यदा पुनरुभौ पातौ चन्द्राक्रान्तप्रदेशाद् राशित्रयान्तरितौ तदापक्रममण्डलात् परमो विक्षेपः\Dn{} तत्र यदा प्रथमपाताद् राशित्रयाधिक्यं चन्द्रस्फुटस्य तदा स परमविक्षेप उत्तरः, द्वितीयपाताद्राशित्रयाधिक्ये परमविक्षेपो दक्षिणः\Dn{} \PrSa{L005}{5}एवं प्रथमपातात् क्रमेणापमण्डलमार्गादुदगुदग् विप्रकृष्यते\Dn{} द्वितीयपातात्प्रभृति क्रमेण दक्षिणतश्च\Dn{} एवं राशित्रयेण विवृद्धो विक्षेपः पुनः युग्मे पदे क्रमाद्धीयमानः पातद्वये शून्यतामेतीति\Dn{}}
\Row{\Mk{mL03.21}{529}{530}{0}{0}“So do Mars, Jupiter, and Saturn”: each goes north from its own first node and south from its second, and its latitude also depends on its true mean longitude. What the true mean longitude does for the Moon’s latitude it does for these three as well. What this says is that for them too it is the slow hypotenuse itself that has latitude. That, then, is the latitude for an observer at the center of the slow orbit circle. This is what the rule of three gives you from the base Sine of the true mean longitude less the node, but for an observer at the center of the sphere of the stars it comes out differently. That different value is the latitude in minutes of the sphere of the stars.}{कुजगुरुकोणाश्चैवं स्वस्वप्रथमपातादुत्तरतः द्वितीयपाताद्दक्षिणतश्च विक्षिप्यन्ते, अपि च मन्दस्फुटवशाच्च\Dn{} यथा चन्द्रस्य मन्दस्फुटवशाद्विक्षेपः तथैवैषां त्रयाणामपि\Dn{} एतदुक्तं भवति\Dn{} तेषामपि मन्दकर्णस्यैव विक्षेपः, ततो मन्दकक्ष्यामण्डलमध्यस्थद्रष्ट्रपेक्षया एष एव विक्षेपः\Dn{} पातोनमन्दस्फुटभुजाज्यातो यस्त्रैराशिकानीतः स एव भगोलनाभिगतस्य द्रष्टुरितो भिद्यते\Dn{} यो भिन्नः स एव च भगोलकलाप्रमितो विक्षेपः\Dn{}}
\HeadD{The two measures of latitude}
\Row{Why should they differ? Here is why. The fast circle is centered at the center of the sphere of the stars and lies wholly in the plane of the ecliptic. The point on its circumference corresponding to the fast apogee is the center of the orbit circle for the slow correction, as I said in the chapter on the reckoning of time. It is also the center of the slow circle of high and low and of the circle of the hypotenuse. All three circles, then, are inclined, with half to the north of the ecliptic and half to the south. You must also provide an uninclined circle of the slow hypotenuse on which the first and second nodes of each planet can go around, since those nodes mark the limits of its latitude. It is on this very circle that the two nodes go around without a break, backward and at an even pace.}{कुतः पुनरनयोर्भेदः, उच्यते\Dn{} भगोलमध्यनाभिकस्य कार्त्स्न्येनापमण्डलमार्गगस्य शीघ्रवृत्तस्य परिधौ यः शीघ्रोच्चसमः प्रदेशः तद्धि मन्दकर्मणि कक्ष्यामण्डलकेन्द्रमिति कालक्रियापाद एवोक्तम्\Dn{} तदेव मन्दोच्चनीचवृत्तस्य कर्णमण्डलस्य च केन्द्रम्\Dn{} एवमेतानि त्रीणि मण्डलानि अपमण्डलमार्गमभितोऽर्धश उत्तरतो दक्षिणतश्च विक्षिप्तानि\Dn{} तद्विक्षेपावधिभूतयोस्तत्तत्प्रथमद्वितीयपातयोः भ्रमणाधारत्वेन मन्दकर्णमण्डलमविक्षिप्तमपि कल्पनीयम्\Dn{} तत्रैव तावजस्रं वामं समानं च भ्रमतः\Dn{}}
\Row{But none of the circles shown in the drawing in the chapter on the reckoning of time was inclined. How can you now say that some of them are? There is nothing wrong with that. There are two parts to the reasoning behind the true position. Only one can be shown in the drawing. The other can only be shown on the sphere. So it is only on the sphere that the whole reasoning can be shown. This is why the chapter on the sphere comes immediately after the chapter on the reckoning of time. For the star-planets, latitude too can make some difference to the true longitude. It is only because the difference is small that the writers of treatises have left it out.}{ननु पूर्वं कालक्रियापादे छेद्यके प्रदर्शितस्य कस्यचिदपि मण्डलस्य न विक्षेपः, तत् कथमत्र केषांचिद्विक्षिप्तत्वमुच्यते\Dn{} नैष दोषः\Dn{} द्वयी हि स्फुटयुक्तिः\Dn{} तयोरेकैव छेद्यके प्रदर्श्या\Dn{} इतरांशो गोल एव प्रदर्श्यः\Dn{} अतो गोल एव कार्त्स्न्येन प्रदर्श्या\Dn{} एवं हि कालक्रियापादानन्तर्यं गोलपादस्य स्यात्\Dn{} ताराग्रहाणां तु विक्षेपवशादपि स्फुटस्य कियांश्चिद् भेदो युज्यत एव\Dn{} स चाल्पत्वादेवोपेक्षितः शास्त्रकारैः\Dn{}}
\Row{\PrEn{L006}{6}Think of the path of the ecliptic as extending from the center of the sphere of the stars all the way out to the orbit of the stars. So the center of the solid sphere set up to explain the true mean longitude is also in the plane of the ecliptic, even though it lies above the center of the sphere of the stars by the radius of the fast circle of high and low. There, when the true mean longitude equals the node’s, the orbit circle and the other circles lie wholly in the plane of the ecliptic, not off it. It is from that point that latitude begins. So it is on the ecliptic in the sphere of the true mean planet that the node goes around. Subtract the node, then, from the true mean longitude itself, multiply the base Sine by the greatest latitude, and divide by the Radius. This gives the latitude in that sphere. It is measured in minutes of the slow hypotenuse. To find how much that same latitude is in minutes of the sphere of the stars, use another rule of three. Why do the two kinds of minutes differ in size? The minutes of the sphere of the stars run out from its own center, while the minutes of the slow hypotenuse run out from the center of the solid sphere of the true mean planet.}{अपक्रममण्डलमार्गश्च भगोलनाभितः प्रभृति नक्षत्रकक्ष्यान्तं यावत्कल्पनीयः\Dn{} अतो भगोलमध्यादूर्ध्वमपि शीघ्रोच्चनीचवृत्तस्य व्यासार्धतुल्येऽपक्रममार्ग एव मन्दस्फुटयुक्त्यर्थं कल्प्यमानस्य गोलस्य घनमध्यम्\Dn{} \PrSa{L006}{6}तत्र कक्ष्यामण्डलादिकं मन्दस्फुटे पाततुल्ये कार्त्स्न्येनापक्रममण्डलमार्गस्थमेव, न विक्षिप्तम्\Dn{} ततः प्रभृत्येव विक्षेप इति मन्दस्फुटगोल एवापक्रममण्डले पातस्य भ्रमणम्\Dn{} तेन मन्दस्फुटादेव पातं विशोध्य तद्भुजाज्यां परमविक्षेपहतां त्रिज्यया हृत्वा तद्गोलविक्षेपो लभ्यते\Dn{} स च मन्दकर्णकलाप्रमित एव विक्षेपः\Dn{} स एव पुनर्भगोलकलाप्रमितः कियानिति त्रैराशिकान्तरेण ज्ञेयम्\Dn{} कुतः पुनरुभयीनां कलानां परिमाणभेदः ? भगोलनाभित एव प्रवृत्ता भगोलकला मन्दस्फुटगोलघनमध्यत एव प्रवृत्ता मन्दकर्णकला इति\Dn{}}
\Row{\Mk{mL03.50}{531}{531}{0}{0}When the fast anomaly is in the half beginning with Capricorn, the minutes of the sphere of the stars are larger than the others; in the half beginning with Cancer they are smaller. Why should they be smaller or larger depending on which half the fast anomaly is in? The fast hypotenuse itself is the radius of the sphere of the stars for the planet, and it is larger than the slow hypotenuse in the half beginning with Capricorn and smaller in the half beginning with Cancer. That is because you apply the fast upright result to the slow hypotenuse itself and use that to find the fast hypotenuse.}{शीघ्रकेन्द्रे मकरादिगे भगोलकला अन्याभ्यो महत्य एव कर्क्यादावल्पीयस्यश्च\Dn{} कुतः पुनः शीघ्रकेन्द्रायनवशात् तासामन्याभ्योऽल्पत्वं महत्त्वं च ; यतः शीघ्रकर्ण एव ग्रहाधिकस्य भगोलस्य व्यासार्धं ; स च शीघ्रकेन्द्रे मकरादौ मन्दकर्णान्महान्, कर्क्यादौ मन्दकर्णादल्पश्च\Dn{} यतो मन्दकर्ण एव शीघ्रकोटिफलं संस्कृत्य तत् कर्ण आनीयते\Dn{}}
\HeadD{What latitude changes in the calculation}
\Row{\Mk{mL03.53}{532}{532}{142}{142}When there is latitude, the distance between the Earth and a star-planet also differs from the one shown earlier. How? When there is latitude, subtract its square, in minutes of the planet’s mean orbit, from the square of the slow hypotenuse and take the square root. That is the latitude upright. Apply the fast upright result to this upright and find the fast hypotenuse as before. You no longer apply the upright result to the slow hypotenuse. So the fast hypotenuse changes. And so does the fast base result. The true longitude depends on that result, so it changes too.}{विक्षेपे सति भूताराग्रहविवरमपि पूर्वप्रदर्शिताद् भिन्नम्\Dn{} कथम् ? विक्षेपे सति मन्दकर्णवर्गात् तद्ग्रहमध्यकक्ष्याप्रमितविक्षेपवर्गं त्यक्त्वा मूलीकृत्य यल्लब्धं सा तत्र विक्षेपकोटिः\Dn{} तस्यामेव शीघ्रकोटिफलं संस्कृत्य प्राग्वच्छीघ्रकर्ण आनेयः\Dn{} तदा न मन्दकर्णे कोटिफलं संस्कार्यमिति\Dn{} तद्वशाच्छीघ्रकर्णश्च भिद्यते\Dn{} अत एव शीघ्रभुजाफलं च\Dn{} तन्निमित्तत्वात् स्फुटस्यापि भेदः\Dn{}}
\Row{\PrEn{L007}{7}How then do you get the latitude in minutes of the mean orbit? Use the rule of three like this: if a radius as long as the slow hypotenuse spans as many orbit minutes as we found in computing that hypotenuse, how many mean-orbit minutes span the latitude given in minutes of the slow hypotenuse? For the latitude found from the base of the true mean longitude less the node, the multiplier is the final slow hypotenuse in minutes. The radius itself is the divisor. The result is the planet’s distance from the ecliptic, in minutes of the mean orbit. That is the base of the slow hypotenuse. Apply the fast correction to its upright alone, the square root of the difference between the squares of the hypotenuse and the base. That is exactly how far the planet reaches from the center of the solid slow sphere along the plane of the ecliptic.}{कथं पुनर्मध्यकक्ष्याकलाप्रमितविक्षेप आनीयते\Dn{} तत्रैवं त्रैराशिकम्~— यदि मन्दकर्णव्यासार्धे कक्ष्याकला आनीतमन्दकर्णकलातुल्याः, तदा मन्दकर्णकलाप्रमिते विक्षेपे कियत्यो मध्यकक्ष्याकलाः स्युरिति\Dn{} तत्र पातोनमन्दस्फुटभुजानीतस्य विक्षेपस्याविशिष्टमन्दकलाकर्णो गुणकारः\Dn{} व्यासार्धमेव भागहारः\Dn{} \PrSa{L007}{7}फलं ग्रहापक्रममण्डलान्तरं मध्यकक्ष्याकलाप्रमितम्\Dn{} सा मन्दकर्णस्य भुजा\Dn{} तत्कोट्यामेव तत्कर्णवर्गविश्लेषमूलतुल्यायां शीघ्रफलं संस्कार्यं, तावत्येव मन्दगोलघनमध्याद् ग्रहस्यापमण्डलमार्गेणोच्छ्रितिरिति\Dn{}}
\Row{That upright result in the slow sphere lies wholly off to one side of the ecliptic. So the radius there is smaller than the radius of the circle of the hypotenuse. It is just the length of the latitude upright. Lay out the fast circle of high and low along that same path now. Then it too is offset as a whole from the ecliptic by the latitude in minutes of the mean orbit. The entire drawing for the true-position calculation is now on one side of the ecliptic. Nor does that in itself change the true longitude. The only difference comes from the change in the base result due to the length of the fast hypotenuse, not from the latitude itself, since the latitude is at right angles to the ecliptic. So the planet is in the very same minute of longitude whether or not it has latitude. Latitude itself makes no difference to the true longitude.}{तत् कोटिफलं मन्दगोलगतमपमण्डलस्यैकभाग एव कार्त्स्न्येन विक्षिप्तम्\Dn{} अत एव कर्णमण्डलात् तद्व्यासार्धमल्पम्\Dn{} तद्विक्षेपकोटितुल्यमेव स्यात् ; तन्मार्ग एव तदा शीघ्रोच्चनीचवृत्तमपि कल्प्यताम्\Dn{} तदा तच्च कार्त्स्न्येन मध्यकलाप्रमितविक्षेपान्तरितमेवापक्रममार्गादिति\Dn{} तदानीं स्फुटकर्मणि कल्प्यमानं छेद्यकं कृत्स्नमपक्रममण्डलस्यैकपार्श्वगतम्\Dn{} तेनापि न स्फुटस्य विशेषः\Dn{} तच्छीघ्रकर्णपरिमाणवशादेव केवलं भुजाफलभेदाद् भेदः ; न पुनर्विक्षेपवशाद् भेदः ; यतोऽपक्रममण्डलवैपरीत्येनैव विक्षेपः\Dn{} तेनैकस्यामेव कलायां विक्षेपे सत्यसति च ग्रहो वर्तत इति विक्षेपवशात् स्फुटस्य भेदाभावः\Dn{}}
\Row{There is not so much as a sesame seed’s worth of the sphere of the stars that belongs to no sign. The 12 signs cover the whole sphere bounded by the orbit of the stars. To show how the signs are divided, then, set out six circles at right angles to the ecliptic, passing through the 12 boundaries between signs on the ecliptic. The spaces between them are the 12 signs, beginning with Aries. That is how the sphere of the stars comes to have 12 spokes. So latitude does not change the true longitude. When you find the fast hypotenuse by applying the fast upright result to the latitude upright of the slow hypotenuse, use that very hypotenuse to divide the fast base result after multiplying it by the radius. Apply the arc of the quotient to the true mean longitude to get the true planet. So when there is latitude, only the change in the hypotenuse accounts for the change in true longitude.}{यतो भगोले तिलमात्रमपि न राशिरहितः प्रदेशः, द्वादशराशिभिर्व्याप्त एव नक्षत्रकक्ष्यावच्छिन्नो भगोलः कृत्स्नोऽपि, तस्माद्राशिविभागप्रदर्शनार्थमपक्रममण्डलवैपरीत्येनापक्रममण्डलगतद्वादशराशिसन्धिस्पृङ्मण्डलषट्कं परिकल्पनीयम्\Dn{} तदन्तरालगा मेषादयो द्वादशराशयः\Dn{} एवमयं द्वादशारो भगोलः\Dn{} तस्माद्विक्षेपेण न स्फुटभेदः\Dn{} तदा मन्दकर्णविक्षेपकोट्यां शीघ्रकोटिफलं संस्कृत्यानीत एव शीघ्रकर्णः, तदा तेनैव व्यासार्धहतं शीघ्रभुजाफलमपि हार्यम्\Dn{} तद्धनुरेव मन्दस्फुटे स्फुटग्रहसिद्ध्यर्थं संस्कार्यमिति कर्णभेदनिमित्त एव विक्षेपे सति स्फुटभेदः\Dn{}}
\Row{\PrEn{L008}{8}\Mk{mL03.81}{533}{533}{143}{143}How, then, do we get what we set out to find, the latitude in minutes of the sphere of the stars? That is what all this was for. Here is how. Take the base Sine of the true mean longitude less the node, multiply it by the greatest latitude, and divide by the Radius. This is the latitude in minutes of the slow hypotenuse. Multiply it by the final slow hypotenuse and divide by the Radius to get the latitude in minutes of the mean orbit. Multiply that by the radius and divide by the distance between the Earth and the star-planet. To get that distance, add the square of the latitude in minutes of the mean orbit to the square of the fast hypotenuse found from the latitude upright, and take the square root. The quotient is the true latitude. Here the radius was first a multiplier and then a divisor. Since the two are equal, they cancel. So for the latitude in minutes of the slow hypotenuse, which you got by multiplying the base Sine of the true mean longitude less the node by the greatest latitude and dividing by the Radius, the multiplier is the final slow hypotenuse. The divisor is the distance from the Earth to the star-planet: the square root of the sum of the squares of the latitude and the fast hypotenuse found by way of the latitude upright. The result is the true latitude in minutes of the circle of the stars. That is the reasoning for finding the latitudes of Mars, Jupiter, and Saturn that he gives us in the words “So do Mars, Jupiter, and Saturn.”}{कथं पुनः प्रकृतं भगोलकलाप्रमितविक्षेपानयनं ; यदर्थमेतत्सर्वं प्रदर्शितम्\Dn{} उच्यते\Dn{} य इह पातोनमन्दस्फुटभुजां परमविक्षेपेण हत्वा त्रिज्याप्तं मन्दकर्णकलाप्रमितं विक्षेपमेवाविशिष्टमन्दकर्णेन हत्वा त्रिज्यया हृत्वा लब्धो मध्यकक्ष्याकलाप्रमितो विक्षेपः ; तमेव व्यासार्धेन हत्वा विक्षेपकोट्यानीतशीघ्रकर्णवर्गे मध्यकलाप्रमितविक्षेपवर्गं संयोज्य पदीकृतेन भूताराग्रहविवरेण हरेत्\Dn{} \PrSa{L008}{8}तत्र लब्धः स्फुटविक्षेपः\Dn{} तत्र पूर्वं व्यासार्धं गुणकारः, स एव पुनर्भागहारश्च\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोः परमविक्षेपहतपातोनमन्दस्फुटभुजायाः त्रिज्याहृतस्य मन्दकर्णकलाप्रमितस्य विक्षेपस्याविशिष्टो मन्दकर्णो गुणकारः\Dn{} विक्षेपकोटिद्वारानीतशीघ्रकर्णविक्षेपवर्गयोगमूलात्मकं भूताराग्रहविवरं भागहारः\Dn{} फलं ज्योतिश्चक्रकलाप्रमितस्फुटविक्षेप इति\Dn{} एवं कुजगुरुकोणानां विक्षेपानयनयुक्तिः प्रदर्शिता कुजगुरुकोणाश्चैवमित्यनेन\Dn{}}
\HeadD{The circuits of Mercury and Venus}
\Row{Now he shows how Mercury and Venus go around and what is different about where they go around: “Mercury and Venus, by their fast apogees as well.” Mercury and Venus too go north and south of the ecliptic from their respective nodes. “By their fast apogees as well” means that their latitude depends on the fast apogee as well as on the true mean longitude. To find their latitude, subtract the node from the fast apogee after applying the slow result to it.}{अथ बुधशुक्रयोः भ्रमणप्रकारं तद्देशविशेषं च दर्शयति~— शीघ्रोच्चेनापि बुधशुक्राविति\Dn{} बुधशुक्रावपि स्वस्वपातात् प्रभृत्यपमण्डलादुत्तरतो दक्षिणतश्च यातः, शीघ्रोच्चेन शीघ्रोच्चवशादपि मन्दस्फुटवशाच्च मन्दफलसंस्कृताच्छीघ्रोच्चात् पातं विशोध्य तयोर्विक्षेप आनीयत इत्यर्थः\Dn{}}
\Row{But then it would take Mercury just 22 days and nights to stop gaining latitude, and after just as many days of losing it the latitude would be zero again. So it would travel on one side of the ecliptic for just 44 days, and on the other side for as many. A whole cycle of latitude would be over in just 88 days, since the fast apogee completes a revolution in just 88 days. And you said the latitude depends on the fast apogee. How does that make sense? Surely the latitude of the disk ought to come from its own motion. Not from the motion of something else.}{नन्वेवं बुधस्य द्वाविंशत्यैवाहोरात्रैर्वर्धमानस्य विक्षेपस्य महत्त्वनिवृत्तिः स्यात् ; पुनर्ह्रासवशात् तावद्भिरेव दिनैः शून्यतापि स्यात्\Dn{} एवमपक्रममण्डलादेकपार्श्व एव गमनं चतुश्चत्वारिंशद्दिनान्येव ; पुनरितरपार्श्वे तावन्त्येव दिनानि गच्छति\Dn{} एवमष्टाशीत्यैव दिनैर्विक्षेपस्यैकः पर्यायः परिसमाप्तः स्यात् ; यतोऽष्टाशीत्यैव दिनैः शीघ्रभगणपरिपूर्तिः\Dn{} शीघ्रवशाच्च विक्षेप उक्तः\Dn{} कथमेतद्युज्यते\Dn{} ननु स्वबिम्बस्य विक्षेपः स्वभ्रमणवशादेव भवितुमर्हति\Dn{} न पुनरन्यभ्रमणवशादिति\Dn{}}
\Row{\Mk{mL03.99}{534}{535}{0}{0}True. You cannot account for the latitude of one body by the motion of another. So Mercury does complete its own circle of revolution in just 88 days. In that case the length of its own circle of revolution in yojanas is the circumference of the sky divided by 17,937,020, not by 4,320,000.}{सत्यम्\Dn{} न पुनरन्यस्य भ्रमणवशादन्यस्य विक्षेप उपपद्यते\Dn{} तस्माद्बुधोऽष्टाशीत्यैव दिनैः स्वभ्रमणवृत्तं पूरयति\Dn{} तस्मात् स्वभ्रमणवृत्तपरिमाणं योजनात्मकमाकाशकक्ष्यायाः सुगुशिथृनलब्धं न ख्युघृलब्धम्\Dn{}}
\Row{\PrEn{L009}{9}But that will not do. We see it go around in a single year, not in 88 days. True, Mercury too goes around the sphere of the stars in just one year. But it makes four circuits in a single year on the circle where it travels on its own at the same speed in yojanas as the other planets. Venus, too, completes its own circle of revolution in 225 days. Each planet’s node lies on its circle of the hypotenuse or on its orbit circle.}{एतच्च नोपपद्यते ; यत एकेनैव संवत्सरेण तत्परिभ्रमणमुपलभ्यते, नैवाष्टाशीत्या दिनैः\Dn{} सत्यं ; भगोलपरिभ्रमणं तस्याप्येकेनैवाब्देन\Dn{} यस्मिन्वृत्ते स्वयमन्यैर्ग्रहैः समानयोजनं भ्रमति तत्परिपूरणमेकस्मिन्नब्दे चतुः करोति\Dn{} \PrSa{L009}{9}शुक्रोऽपि दिनानां पञ्चविंशत्यधिकशतद्वयेन स्वभ्रमणवृत्तं पूरयति\Dn{} तयोः पातश्च तत्कर्णमण्डले कक्ष्यामण्डले वा वर्तते\Dn{}}
\Row{What this says is that neither planet’s circle of revolution encloses the Earth. The Earth is always outside it. Since the whole circle lies on one side of the sphere of the stars, going around it will not take the planet through all 12 signs. In fact, the fast apogee for both planets is the mean Sun itself. The revolutions listed for their fast apogees are the planets’ own revolutions. Even so, it is only by the Sun’s motion that they travel through all 12 signs. That is because the fast circle is larger than their own orbits. Their own circle of revolution lies in just one part of the fast circle of high and low. Just as the fast apogee of Mars and the others pulls along their slow orbit circle and the other circles, so it does for these two.}{एतदुक्तं भवति~— तयोर्भ्रमणवृत्तेन न भूः कबलीक्रियते\Dn{} ततो बहिरेव सदा भूः\Dn{} भगोलैकपार्श्व एव तद्वृत्तस्य परिसमाप्तत्वात् तद्भगणेन न द्वादशराशिषु चारः स्यात्\Dn{} तयोरपि वस्तुत आदित्यमध्यम एव शीघ्रोच्चम्\Dn{} शीघ्रोच्चभगणत्वेन पठिता एव स्वभगणाः\Dn{} तथाप्यादित्यभ्रमणवशादेव द्वादशराशिषु चारः स्यात्\Dn{} शीघ्रवृत्तस्य स्वकक्ष्यायाः महत्त्वात्\Dn{} शीघ्रोच्चनीचवृत्तस्याप्येकभागगमेव स्वभ्रमणवृत्तम्\Dn{} यथा कुजादीनामपि शीघ्रोच्चं स्वमन्दकक्ष्यामण्डलादिकमाकर्षति, एवमेवैतयोरपि\Dn{}}
\HeadD{Finding their true positions}
\Row{\Mk{mL03.117}{0}{0}{144}{144}The difference with these two is that this pull alone carries them through all 12 signs. So we set up the two circles with their roles reversed. We measure their own orbit circle in 360ths of the fast circle of high and low and make the orbit circle itself serve as the fast circle of high and low. The slow circle of high and low is also measured and tabulated in those same units. So the right way to find the true positions of these two planets is this. Take what passes for the planet’s fast apogee but is really its own mean longitude, and subtract its own slow apogee. Find the base Sine and the Cosine, multiply both by the actual circumference of the circle of high and low, and divide by 360. Turn the base result into an arc and apply it to the very mean longitude from which you subtracted the slow apogee. Since this is a slow correction, subtract it in the half beginning with Aries and add it in the half beginning with Libra.}{अनयोः पुनस्तदाकर्षणवशादेव द्वादशराशिषु चार इति यो विशेषः तेनोभे अपि वृत्ते व्यत्यस्य कल्प्येते ; तयोः शीघ्रोच्चनीचवृत्तस्य षष्टिशतत्रयांशेनैव परिमाय स्वकक्ष्यावृत्तमेव शीघ्रोच्चनीचवृत्तत्वेन कल्प्यते\Dn{} मन्दोच्चनीचवृत्तं च तदंशेनैव परिमाय पठितम्\Dn{} तत एवं तयोर्न्याय्यं स्फुटकर्म, स्वशीघ्रोच्चत्वेनाभिमताद् वस्तुतः स्वमध्यमात् स्वमन्दोच्चं विशोध्य भुजाकोटिज्ये गृहीत्वा वास्तवेनैवोच्चनीचपरिधिनोभे अपि हत्वा षष्टयुत्तरशतत्रयेण हृत्वा लब्धयोः फलयोर्भुजाफलं चापीकृत्य तस्मिन्नेव मध्यमे संस्कुर्याद् यस्मान्मन्दोच्चं विशोधितम्\Dn{} अस्य मान्दत्वान्मेषादावृणं तुलादौ धनं च कार्यम्\Dn{}}
\Row{\PrEn{L010}{10}Use the same upright and base results and the radius to find the hypotenuse by repeating until nothing changes, and set it aside. Subtract the true mean longitude just found from the mean Sun, find the base Sine and the Cosine in the same way, and correct the circumference. Multiply the radius by 360, divide by the fast circumference, and express the quotient in units of the radius itself. Multiply the Cosine found by the fast procedure by the slow hypotenuse and divide by the Radius. Apply it as before, adding it in the half beginning with Capricorn and subtracting it in the half beginning with Cancer. Then multiply the base Sine by the slow hypotenuse and divide by the Radius. Square the two quantities and find the hypotenuse in one step. Multiply the base Sine as adjusted by the slow hypotenuse by the radius, divide by the fast hypotenuse, turn the quotient into its arc, and apply it to the mean Sun itself. Then you have the true Mercury and Venus. So for them it is the mean Sun, corrected by a single fast result, that gives the true planet. That is how to find the true position when the true mean longitude and the node coincide.}{पुनस्ताभ्यामेव कोटिभुजाभ्यां व्यासार्धेन चाविशेषकर्णमानीय क्वचित् संरक्ष्य रविमध्यमात् तन्मन्दस्फुटं विशोध्य दोःकोटिज्ये एवमानीय परिधिं स्फुटीकुर्यात्\Dn{} व्यासार्धं षष्टिशतत्रयेण हत्वा शीघ्रपरिधिना हृत्वाप्ते फले व्यासार्धेनांशीकृते एव\Dn{} शीघ्रन्यायेनागतां कोटिज्यां मन्दकर्णेन हत्वा त्रिज्याप्तां मृगकर्क्याद्योः प्राग्वत् संस्कृत्य पुनर्भुजाज्यां मन्दकर्णेन हत्वा त्रिज्यया हृत्वा तदुभयं वर्गीकृत्य सकृत् कर्णमानीय मन्दकर्णसिद्धां भुजाज्यां व्यासार्धेन हत्वा शीघ्रकर्णेन हृत्वाप्तं चापीकृत्य रविमध्यम एव संस्कुर्यात्\Dn{} \PrSa{L010}{10}तदा बुधशुक्रौ स्फुटौ भवतः\Dn{} एवमेकेनैव शीघ्रफलेन संस्कृतमादित्यमध्यमं तयोः स्फुटं स्यात्\Dn{} एवं मन्दस्फुटपातयोः साम्ये स्फुटीकरणम्\Dn{}}
\Row{\Mk{mL03.127}{0}{0}{145}{145}When they differ, subtract the planet’s own node from the true mean longitude and take the base Sine. Multiply it by the actual greatest latitude in minutes of the planet’s own orbit, multiply again by the slow hypotenuse, and divide by the square of the Radius. Square the latitude you get, subtract it from the square of the slow hypotenuse, and take the square root. That is the latitude upright of the slow hypotenuse. Now subtract the true mean longitude from the fast apogee and find the base Sine and the Cosine. Multiply the base Sine by 9 and divide by the Radius. Subtract the quotient from 139\,\Fr{1}{2}, which is 31 times 4\,\Fr{1}{2}. Multiply the radius by 360, divide by this corrected circumference, and use the quotient as the radius for the calculation. Multiply the fast base Sine and Cosine by the latitude upright, divide them by the Radius, and take them as the base and upright results. With those two and that radius, find the fast hypotenuse in one step. Multiply the base result by the radius, divide by that same hypotenuse, turn the quotient into an arc, and apply it to the mean Sun alone. That gives the true Mercury and Venus. This is what changes when there is latitude.}{भेदे तु मन्दस्फुटात् स्वपातं विशोध्य भुजाज्यां गृहीत्वा स्वकक्ष्याकलाप्रमितेन वास्तवेन परमविक्षेपेण हत्वा पुनर्मन्दकर्णेन च हत्वा त्रिज्याकृत्याप्तं विक्षेपं वर्गीकृत्य मन्दकर्णवर्गाद् विशोध्य मूलीकुर्यात् ; सा मन्दकर्णविक्षेपकोटिः\Dn{} पुनः शीघ्रोच्चात् मन्दस्फुटं विशोध्य भुजाकोटिज्ये नीत्वा भुजाज्यां नवभिर्हत्वा त्रिज्ययाप्तं फलम् अर्धोनचत्वारिंशदधिकशतादेकत्रिंशज्झार्धाद्विशोध्य व्यासार्धं षष्ट्युत्तरशतत्रयेण हत्वानेन स्फुटपरिधिना हृत्वाप्तं फलं व्यासार्धत्वेनांशीकृत्य शीघ्रदोःकोटिज्ये विक्षेपकोटिघ्ने त्रिज्याहृते दोःकोटिफलत्वेनांशीकृत्य ताभ्यां तद्व्यासार्धेन च शीघ्रकर्णं सकृदानीय भुजाफलत्वेनांशीकृतं व्यासार्धेन हत्वा तेनैव कर्णेन हृत्वाप्तं चापीकृत्य केवले रविमध्यमे संस्कुर्यात्\Dn{} तदा बुधशुक्रौ स्फुटौ भवत इति, विक्षेपे सति विशेषः\Dn{}}
\Row{\Mk{mL03.130}{0}{0}{146}{146}Add the square of the latitude to the square of the fast hypotenuse just found and take the square root. This is the planet’s distance from the Earth. Multiply it by the yojanas of the planet’s mean orbit and divide by the radius. The quotient is the true hypotenuse in yojanas. For all three of the other star-planets too, multiply the planet’s distance from the Earth by its mean hypotenuse in yojanas and divide by the Radius. That is the true orbit hypotenuse in yojanas. The reasoning for this is to be shown on the sphere itself. For the Sun, the drawing shown earlier is enough to explain the true position, since the Sun has no latitude. For planets with latitude, it is on the sphere itself that this is to be shown. When they are at a node, the same principle shown in the drawing will do for them too. So it is only when there is latitude that we show it on the sphere.}{एवमानीतशीघ्रकर्णवर्गे विक्षेपवर्गं युक्त्वा मूलीकृतं स्वभूताराग्रहविवरं तन्मध्यकक्ष्यायोजनैर्हत्वा व्यासार्धेन हरेत्\Dn{} लब्धं स्फुटयोजनकर्णं त्रयाणामपि स्वभूविवरं मध्यमयोजनकर्णेन हत्वा त्रिज्यया हरेत्\Dn{} स स्फुटकक्ष्यायोजनकर्णः\Dn{} एतद्युक्तिर्गोल एव प्रदर्श्या\Dn{} सूर्यस्य पूर्वप्रदर्शितछेद्यकेनैव स्फुटयुक्तिः सिध्यति, विक्षेपाभावात्\Dn{} विक्षेपवतां गोल एव प्रदर्श्या\Dn{} पातसाम्ये तेषामपि छेद्यकप्रदर्शितेनैव न्यायेन निरूप्या इति, विक्षेपे सत्येव गोले प्रदर्श्यते\Dn{}}
\HeadD{Building the Moon’s inclined circles}
\Row{\PrEn{L011}{11}\Mk{mL03.137}{536}{536}{0}{0}Let us show it for the Moon first. Fasten one end of a string to the ecliptic at the point corresponding to the Moon’s apogee, and the other end half a circle away. That is the string of high and low. Make a mark on its high side at a distance equal to the greatest result, and make another just as far along on the low side. Fasten a slow circle of high and low in the plane of the ecliptic, with a radius equal to the greatest result and with its circumference touching both marks. Divide it as you do the ecliptic: a twelfth of it is a sign, and so on.}{तत्र प्रथमं चन्द्रस्य प्रदर्श्यते~— अपक्रममण्डले चन्द्रोच्चसमप्रदेशे सूत्रस्यैकमग्रं बद्ध्वा ततश्चक्रार्धान्तरेऽन्यदग्रं बध्नीयात्\Dn{} तदुच्चनीचसूत्रम्\Dn{} तस्मिन्नुच्चभागेऽन्त्यफलतुल्ये लाञ्छयित्वा नीचसूत्रेऽपि तावत्यन्तरे लाञ्छनं कुर्यात्\Dn{} तदुभयस्पृष्टपरिधिकमपक्रममण्डलानुसार्येवान्त्यफलतुल्यव्यासार्धं मन्दोच्चनीचवृत्तं बध्नीयात्\Dn{} \PrSa{L011}{11}तत्रापि तद्द्वादशांशो राशिरित्यादि क्षेत्रविभागोऽपमण्डल इव कल्प्यः\Dn{}}
\Row{Fasten another circle of the same size to it on a slant, at the point corresponding to the Moon’s node and at the point half a circle away. Set it so that three signs from the node the gap between the circles measures 4\,\Fr{1}{2} of its own degrees. Then, three signs from the node, fasten another circle of the same size across it, running straight north and south. On the inclined circle of high and low that lies off the ecliptic, take the point corresponding to the Moon’s apogee as the center and fasten an eccentric circle with the Radius as its radius. Fasten it in the plane of the inclined circle of high and low, so that the radii of both lie on the same line. Fasten the orbit circle to the ecliptic at the two nodes, inclined in exactly the same way. The orbit circle too encloses the inclined circle of high and low, and the eccentric circle follows the same plane. The string of high and low should run out as far as the eccentric circle. On the eccentric circle too, mark off equal divisions in degrees and so on.}{तस्मिंश्चन्द्रपाततुल्ये प्रदेशे चक्रार्धान्तरिते च तावत्प्रमाणमन्यन्मण्डलं तिर्यग्बध्नीयात्\Dn{} यथा ततो राशित्रयान्तरिते स्वांशैरर्धोनपञ्चमभागमितं तदन्तरालम्\Dn{} ततः पाताद्राशित्रयान्तरिते ततस्तिर्यगन्यन्मण्डलं तत्तुल्यं समदक्षिणोत्तरं बध्नीयात्\Dn{} तस्मिन् तिर्यग्बद्धे अपक्रममण्डलाद्विक्षिप्तोच्चनीचवृत्ते चन्द्रोच्चतुल्ये प्रदेशे केन्द्रं कृत्वा त्रिज्यातुल्यव्यासार्धं प्रतिमण्डलं बध्नीयात्\Dn{} तदपि विक्षिप्तोच्चनीचवृत्तानुसार्येव बध्नीयात्, यथोभयोरेकमेव व्यासार्धं स्यात्\Dn{} कक्ष्यामण्डलमप्यपक्रममण्डले पातद्वये तत्तुल्यमेव तिर्यग्बध्नीयात्\Dn{} कक्ष्यामण्डलमपि विक्षिप्तोच्चनीचवृत्तगर्भं, तद्दिगनुसार्येव प्रतिमण्डलं च\Dn{} तत्रोच्चनीचसूत्रं प्रतिमण्डलान्तं कार्यम्\Dn{} तस्मिन् प्रतिमण्डलेऽपि समविभागा भागादयः कल्प्याः\Dn{}}
\Row{At the point in those divisions that corresponds to the mean Moon, show the Moon’s disk with a piece of crystal or the like. Fasten a string for the true position from the orbit circle to the Moon’s disk. Fasten diameter strings from east to west in all three circles as well. Below that is the half beginning with Aries; above it is the half beginning with Libra. Then fasten another string from the center of the orbit circle through the point on its circumference corresponding to the mean Moon, out to the far circumference of the circle of high and low fastened there. Set this circle of high and low so that it too is in contact with the orbit circle and the eccentric circle. Here you can show the reasoning for both the latitude and the true position.}{तेषु चन्द्रमध्यमप्रदेशे स्फटिकादिना चन्द्रबिम्बं च दर्शयितव्यम्\Dn{} तत्र कक्ष्यामण्डलात्प्रभृति चन्द्रबिम्बान्तं स्फुटसूत्रं बध्नीयात्\Dn{} व्याससूत्राण्यपि त्रिषु पूर्वापरायतानि बध्नीयात्\Dn{} तदधोर्धं मेषादिकम् ; उत्तरार्धं तुलादिकम्\Dn{} पुनरपि कक्ष्यामण्डलकेन्द्रात् तन्मध्यतुल्यतत्परिधिप्रदेशप्रापि तद्बद्धोच्चनीचवृत्तापरपरिध्यन्तं सूत्रं बध्नीयात्\Dn{} तद्बद्धोच्चनीचवृत्तमपि कक्ष्याप्रतिमण्डलसंश्लिष्टं कुर्यात्\Dn{} अत्र विक्षेपयुक्तिः स्फुटयुक्तिश्च प्रदर्श्या\Dn{}}
\Row{\PrEn{L012}{12}\Mk{mL03.158}{537}{537}{147}{147}Now when the apogee too is equally far from the two nodes, the high point on the eccentric circle itself stands off by 270 minutes of its hypotenuse. The point where the apogee string touches the orbit circle stands off by 270 minutes too, but in the smaller minutes of its own circle. That gap measures 270 minutes of the circle of the stars all the way from the center of the sphere of the stars to the tip of the slow hypotenuse. It is the size of the minutes themselves that grows from the center out to the tip of the hypotenuse. It diminishes from there back to the center. Their number stays the same all the way. Understand, then, that to get the latitude you multiply the base Sine after subtracting the node by the greatest latitude and divide by the Radius itself, not by the hypotenuse. So when the node and the slow apogee are three signs apart, both ends of the line of high and low are displaced as far as they can be. When the node and the apogee coincide, the circle of high and low is not inclined in the slightest. So the displacement of the string of high and low follows the base of the apogee less the node.}{तत्र यदोच्चमपि पातद्वयात् तुल्यान्तरालं तदा प्रतिमण्डलोच्चदेश एव तत्कर्णकलाभिः खत्रिघनतुल्याभिः विक्षिप्तः\Dn{} उच्चसूत्रस्पृक्कक्ष्यामण्डलपरिधिश्च ततोऽल्पीयसीभिरपि खत्रिघनसंख्याभिरेव स्ववृत्तकलाभिर्विक्षिप्तः\Dn{} भगोलकेन्द्रात् प्रभृत्यामन्दकर्णाग्रं तदन्तरालं खत्रिघनसंख्याभिरेव ज्योतिश्चक्रकलाभिः प्रमितम्\Dn{} तासां परिमाणस्यैव केन्द्रात् प्रभृति महत्त्वमा कर्णाग्रात्\Dn{} ततः प्रभृत्यल्पत्वं चा केन्द्रात्\Dn{} सर्वत्र साम्यमेव संख्यया तासामिति\Dn{} पातोनभुजाज्यां परमविक्षेपेण हत्वा त्रिज्ययैवाप्तं फलं विक्षेपः, न पुनः कर्णेन हृत्वाप्तं फलमित्यवगन्तव्यम्\Dn{} \PrSa{L012}{12}एवं पातमन्दोच्चान्तरे भत्रये उच्चनीचरेखाग्रद्वयं परमविक्षिप्तम्\Dn{} यदा पुनः पातोच्चयोस्तुल्यत्वं तदोच्चनीचवृत्तस्य न मनागपि विक्षेपः\Dn{} एवं पातोनोच्चभुजानुसारी उच्चनीचसूत्रविक्षेपः\Dn{}}
\HeadD{Testing the rule for lunar latitude}
\Row{\Mk{mL03.168}{0}{0}{148}{148}If you were to find the latitude by dividing by the hypotenuse, it would be enough to incline the eccentric circle alone. The circle of high and low would have to stay in the plane of the ecliptic. If only the eccentric circle on its circumference were inclined, then, since the minutes of the eccentric circle are the same size as the mean minutes, the latitude would be measured in mean minutes. To express it in minutes of the circle of the stars, you would need another rule of three. Like this: if as many mean minutes as the final hypotenuse contains give as many minutes of the sphere of the stars as there are in the radius, how many minutes of the circle of the stars do the mean minutes of latitude give? The radius is the multiplier and the slow hypotenuse the divisor. For the base after subtracting the node, the greatest latitude is the multiplier and the radius the divisor. Since the radius is a multiplier in one place and a divisor in the other, there is no need to multiply or divide by it. The multiplier for the base Sine after subtracting the node is the greatest latitude, and the divisor is the slow hypotenuse. You would then have to subtract the node from the mean longitude itself, since the orbit circle would not be inclined.}{यदि कर्णेन लभ्यत्वं स्याद् विक्षेपस्य तर्हि प्रतिमण्डलेनैव विक्षिप्तेन भूयेत ; उच्चनीचवृत्तेनापक्रममण्डलानुसारिणैव भाव्यम्\Dn{} तत्परिधिस्थप्रतिमण्डलमात्रस्यैव विक्षेपे प्रतिमण्डलस्यापि मध्यकलातुल्यत्वान्मध्यकलाभिः प्रमित एव विक्षेपः स्यादिति तस्य ज्योतिश्चक्रकलाप्रमितत्वाय त्रैराशिकान्तरं कार्यम्\Dn{} तद्यथा-यद्यविशिष्टकर्णकलाभिः मध्यकलाभिर्व्यासार्धतुल्या भगोलकला लभ्यन्ते तदा मध्यविक्षेपकलाभिः कियत्यो ज्योतिश्चक्रकला इति\Dn{} व्यासार्धं गुणकारः, मन्दकर्णो हारकः, पातोनभुजायाश्च परमविक्षेपो गुणकारः, व्यासार्धं भागहार इति\Dn{} व्यासार्धस्यैवैकत्र गुणकारत्वाद् अन्यत्र भागहारत्वाच्च तेन गुणनं भागहरणं च न कार्यमिति\Dn{} पातोनभुजायाः परमविक्षेपो गुणकारः मन्दकर्णो भागहारः\Dn{} तर्हि मध्यमादेव पातो विशोध्यः, कक्ष्यामण्डलस्य विक्षेपाभावात्\Dn{}}
\Row{In that case, you would have to fasten another, uninclined eccentric circle just in the plane of the ecliptic, as the reference for the inclined eccentric circle. Where the two circles meet would then be the node. When the Moon reached the node on its eccentric circle, its mean longitude would then equal the node’s. So there would be no latitude when the mean longitude equaled the node’s. Even if the node and the apogee coincide, when the Moon is elsewhere its mean and true positions differ. So the mean longitude less the node and the true longitude less the node would give different values. When the apogee is three signs from the node and the Moon is near the node, the difference between the mean and true longitudes is equal to the greatest result. Then the difference between the bases after subtracting the node is just as large. The resulting difference in latitude is 24 minutes. So the two accounts give latitudes that differ by 24 minutes. That would make a great difference in eclipses and the like.}{तत्र प्रतिमण्डलस्य विक्षिप्तस्यावधित्वेनाविक्षिप्तमपमण्डलानुसार्येवान्यत् प्रतिमण्डलं बन्धनीयम्\Dn{} तयोर्योगस्यैव तदा पातत्वम्\Dn{} तदा चन्द्रस्य प्रतिमण्डलस्थपातयोगे तन्मध्यममेव पाततुल्यं स्यादिति मध्यमे पाततुल्य एव तर्हि विक्षेपाभावः\Dn{} तत्र पातस्योच्चस्य च तुल्यत्वेऽपि ततोऽन्यप्रदेशगे चन्द्रे चन्द्रमध्यमस्फुटयोर्भेदात् पातोनमध्यमस्य पातोनस्फुटस्य च भेदः स्यात्\Dn{} यदा पातात् त्रिराश्यन्तरितमुच्चं तदा पातासन्ने चन्द्रे मध्यमस्फुटान्तरमन्त्यफलतुल्यम्\Dn{} तदा पातोनभुजाभेदश्च तावान्\Dn{} तदा तदन्तरस्य विक्षेपस्य कलाश्चतुर्विंशतिः\Dn{} एवं पक्षद्वयेऽपि विक्षेपस्य चतुर्विंशत्या लिप्ताभिरन्तरं स्यात्, तदा ग्रहणादिषु महान् भेदः\Dn{}}
\Row{\PrEn{L013}{13}In eclipses and the like, it is the latitude found from the distance between the node and the true Moon that agrees with what we see. So we conclude that you should not subtract the node from the mean Moon. That is also why the divisor for finding the latitude is the radius itself, not the hypotenuse.}{तत्र पातचन्द्रस्फुटान्तरानीतविक्षेपस्य ग्रहणादिषु संवादान्न मध्यमात् पातविशोधनं कार्यमिति निर्णीयते\Dn{} \PrSa{L013}{13}अत एव विक्षेपे व्यासार्धमेव भागहारः ; न कर्णः\Dn{}}
\Row{And so the \emph{Sūryasiddhānta} says: “Multiply by the greatest latitude and divide by the last hypotenuse to get the latitude. For the Moon, the latitude is found with the Radius.”}{तथा च सूर्यसिद्धान्तवचनं~— ‘विक्षेपघ्नान्त्यकर्णाप्ता विक्षेपस्त्रिज्यया विधोः’ इति\Dn{}}
\Row{My teacher’s teacher made this point too in the \emph{Siddhāntadīpikā}:}{अस्मत्परमगुरुणापि सिद्धान्तदीपिकायामेतत्प्रतिपादितं~—}
\VerseQ{“Just as the base result for the cool-rayed Moon does not depend on the hypotenuse, neither does the Moon’s latitude result.”}{‘दोःफलस्य यथा कर्णसाध्यत्वं नास्ति शीतगोः\Dn{}\\ तथा क्षेपफलस्यापि नेन्दोः स्यात् कर्णसाध्यता\DDn{}’}
\Row{The \emph{Sūryasiddhānta} also says, “For the Moon, the latitude is found with the Radius,” and, “So this is the account to accept, since it agrees with what one sees.” The point is that Bhāskara was not right when he said, “Divide by the hypotenuse, and what comes out is the latitude, north or south.”}{उक्तं च सूर्यसिद्धान्ते~— ‘विक्षेपस्त्रिज्यया विधोः’ इति, ‘तस्मादयं पक्षो ग्राह्यो दृष्टिसमो ह्ययम्’ इति\Dn{} अतो यदुक्तं भास्करेण~— ‘कर्णेन ह्रियते लब्धो विक्षेपः सौम्यदक्षिणः’ इति तन्न साध्वित्यभिप्रायः\Dn{}}
\HeadD{The circles of the star-planets}
\Row{For the star-planets, on the other hand, the fast circle of high and low is not inclined. For each of the five, look where the Sun’s string touches the circumference of its own circle of high and low in the plane of the ecliptic. Right there is the center of both its slow circle of high and low and its circle of the hypotenuse. Those two are inclined with half on either side of the ecliptic, and so is the orbit circle. But the slow eccentric circle does not lie half on each side, since its center is on the circumference of the inclined slow circle. Here too, when the slow apogee and the node coincide, the eccentric circle does lie half on each side, because the line of high and low lies in the plane of the ecliptic.}{ताराग्रहाणां पुनः शीघ्रोच्चनीचवृत्तं न विक्षिप्तम्\Dn{} अपमण्डलानुसारिणि तत्परिधौ यत्रादित्यसूत्रं स्पृशति तत्रैव पञ्चानां स्वस्वोच्चनीचवृत्तपरिधौ मन्दोच्चनीचवृत्तकर्णमण्डलयोर्मध्यम्\Dn{} तद्द्वयं विक्षिप्तं चार्धशोऽपमण्डलमभितः ; तत् कक्ष्यामण्डलं च तथैव विक्षिप्तम्\Dn{} मन्दप्रतिमण्डलं पुनरर्धशो न विक्षिप्तं ; तत्केन्द्रस्य विक्षिप्तमन्दपरिधिगत्वात्\Dn{} तत्रापि यदा मन्दोच्चपातयोः साम्यं तदा प्रतिमण्डलमप्यर्धश एव विक्षिप्तम् ; उच्चनीचरेखाया अपक्रममण्डलगतत्वात्\Dn{}}
\Row{When the two are three signs apart, though, more than half of the eccentric circle is displaced on the apogee side, and less than half of it on the perigee side. The difference is that the radius that tilts out on the apogee side is longer by the greatest result, and on the perigee side it is shorter by that amount. In general, the excess and the shortfall are each equal to the base result for the difference between the node and the apogee. So the two displaced parts differ from each other by twice that amount, since the one falls short of the radius by as much as the other exceeds it. Thus for them it is the circle of the slow hypotenuse, not the eccentric circle, that is inclined half to each side.}{यदा पुनस्तद्द्वयं राशित्रयान्तरितं तदा प्रतिमण्डलस्योच्चभागस्य मण्डलार्धाधिक्यं, नीचभागस्य विक्षिप्तस्य तदूनत्वं च\Dn{} तद् व्यासार्धमन्त्यफलाधिकमुच्चभागे विक्षिप्तं नीचभागे च तदूनमिति विशेषः\Dn{} एवं पातोच्चान्तरभुजाफलतुल्यम् आधिक्यं न्यूनत्वं च\Dn{} ततस्तद्द्विगुणतुल्यं तयोर्विक्षिप्तभागयोः परस्परमन्तरं यतो व्यासार्धत एव परस्परं न्यूनत्वमाधिक्यं च\Dn{} एवं तेषां मन्दकर्णमण्डलमेवार्धशो विक्षिप्तं ; न प्रतिमण्डलम्\Dn{}}
\Row{\PrEn{L014}{14}\Mk{mL03.200}{0}{0}{149}{149}That is why you subtract the node from the true mean longitude, and why you divide by the fast hypotenuse itself rather than by the distance from the Earth to the star-planet. That is why it says “divide by the last hypotenuse.” The meaning is that for the five planets you divide by the fourth hypotenuse itself when finding the latitude. In the \emph{Sūryasiddhānta} and other treatises, you apply the fast upright result to the radius, square the corrected radius, add the square of the base, and take the square root. That is what they call the fast hypotenuse, and it is the one to use in finding the latitude. For the five planets there are four steps in calculating their true positions, since only the circle of the slow hypotenuse is inclined. And since that circle serves as the eccentric circle for the fast correction, it makes sense there to subtract the node from the true mean planet and divide by the fast hypotenuse. Here there is just one line of reasoning for the true positions of all five. For Mercury and Venus, because the fast circle of high and low is larger than their own orbit, the mean position and the apogee trade places, as do the orbit circle and the circle of high and low. That is the only difference. There is none in the drawing, in the construction on the sphere, or in the reasoning.}{अत एव मन्दस्फुटात् पातविशोधनं शीघ्रकर्णेनैव हरणं च ; न पुनर्भूताराग्रहविवरेण तद्धरणं युक्तम्\Dn{} अत उक्तं ‘अन्त्यकर्णाप्ते’ति\Dn{} पञ्चानां चतुर्थकर्णेनैव विक्षेपानयने हरणं कार्यमित्यर्थः\Dn{} सूर्यसिद्धान्तादिषु व्यासार्धे शीघ्रकोटिफलं संस्कृत्य तद्भुजावर्गयोगः पदीकृत एव शीघ्रकर्णत्वेनोक्तः ; स एव च विक्षेपानयने ग्राह्यः\Dn{} तत्र पञ्चानां स्फुटकर्माणि हि चत्वारि सन्ति, मन्दकर्णमण्डलस्यैव विक्षिप्तत्वात्\Dn{} \PrSa{L014}{14}तस्य च शीघ्रकर्मणि प्रतिमण्डलत्वात्, तत्र स्फुटमध्यमात् पातविशोधनं शीघ्रकर्णेन हरणं च युज्यते\Dn{} अत्र पञ्चानां स्फुटयुक्तिरेकधैव\Dn{} बुधशुक्रयोः शीघ्रनीचोच्चवृत्तस्य स्वकक्ष्यातो महत्त्वात् मध्यमोच्चयोर्व्यत्यासः कक्ष्योच्चनीचवृत्तयोरपि, इत्येतावानेव भेदः ; न पुनश्छेद्यके वा गोलबन्धे वा तद्युक्तौ वा विशेषः\Dn{}}
\HeadD{What must be tested again}
\Row{But the circumferences, the greatest latitudes, and the rest can only be known by testing. That is not a burden for Āryabhaṭa’s students, since the \emph{Āryabhaṭīya} is concerned with the reasoning. When working out the reasoning, what you need to know is things like the order of the planetary orbits, the order of their fast and slow circles of high and low, and which of them are larger and which smaller. Their sizes, on the other hand, can only be known by testing. The way to test them will be given at “The Sun was established by the meeting of the Earth and the Sun” and what follows. That is where we will show how to do the tests and give the reasoning they require.}{परिधिपरमविक्षेपादिकं पुनः परीक्ष्यैव ज्ञातव्यम्\Dn{} न पुनरार्यभटशिष्याणां स भारः, युक्तिपरत्वादार्यभटीयस्य\Dn{} ग्रहाणां कक्ष्याक्रमः शीघ्रमन्दनीचोच्चवृत्तिक्रमश्च तेषामाधिक्यन्यूनत्वे च इत्येतादृशमेव युक्तिनिरूपणदशायां ज्ञेयम्\Dn{} तेषां परिमाणं पुनः परीक्ष्यैव ज्ञेयम्\Dn{} तत्परीक्षाप्रकारश्च वक्ष्यते ‘क्षितिरवियोगादि’त्यादिना\Dn{} परीक्षणप्रकारांस्तदपेक्षिता युक्तीश्च तत्रैव प्रदर्शयिष्यामः\Dn{}}
\Row{\Mk{mL03.214}{538}{538}{0}{0}In any case, whether particular numbers agree with what one sees at a given time can only be settled by testing them at that time. So the writers of treatises should concentrate on the testing, not on particular numerical values. It is those who know the science and live at the time who can settle that. That is why Varāhamihira, in describing the expert in the treatises, says, “Even when the systems disagree, skilled in establishing the turning point at the solstice and the degrees risen when the Sun meets the line of the prime vertical, by showing that the calculations agree with what a shadow instrument shows; familiar with the causes of the planets’ motions, fast and slow, low and high, south and north; knowing the place and time of the touch and the release in eclipses of the Sun and the Moon; able to predict future battles and meetings of planets,” and so on. All of these descriptions go with the words that complete the sentence, “is an expert in the treatises.”}{सर्वथापि तत्तत्कालभवो दृष्टिसंवादः संख्याविशेषाणां तदा तदा परीक्ष्यैव निर्णेतुं शक्य इति तत्परीक्षण एव शास्त्रकारैः अभिनिवेशः कर्तव्यः ; न परिमाणविशेषे\Dn{} स पुनः शास्त्रज्ञैः तत्तत्कालभवैर्निर्णेतुं शक्यः\Dn{} अत एव तन्त्रज्ञलक्षणे वराहमिहिरेणोक्तं~— ‘सिद्धान्तभेदेऽप्ययननिवृत्तौ सममण्डललेखासंप्रयोगाभ्युदितांशकानां च छायायन्त्रदृग्गणितसाम्येन प्रतिपादनकुशलः, ग्रहाणां शीघ्रमन्दनीचोच्चयाम्योत्तरगतिकारणाभिज्ञः सूर्याचन्द्रमसोश्च ग्रहणे प्रग्रहविमोक्षदेशकालविद् अनागतानां च ग्रहयुद्धसमागमादीनाम् आदेष्टे’त्यादि\Dn{} तन्त्रज्ञो भवती’त्यन्तेन वाक्यशेषेण सर्वेषां सम्बन्धः\Dn{}}
\Row{\PrEn{L015}{15}\Mk{mL03.218}{539}{539}{0}{0}The commentary on the \emph{Mānasa} too has something to say after showing how to find the true positions. In answer to the question beginning “But if the Paitāmaha and the others disagree,” it says that each of the five systems is indeed a means of knowledge at some time. And one should look for a system that does not disagree with what one sees. Whether it agrees with what one sees is for those making the tests at the time to find out, in eclipses and the like. And so on. So the very purpose of writing a treatise is to give the time by calculating it with values settled by testing. At the testing stage, though, the point is to distinguish how rough or exact the measures are, and so on. So the writers of treatises should give the reasoning the tests require. They should not say, “This is what it measures.”}{मानसव्याख्यानेऽपि स्फुटप्रदर्शनानन्तरमुक्तम्\Dn{} ननु पैतामहादिभेदेनेत्यादिप्रश्नस्योत्तरत्वेन पञ्चसिद्धान्तास्तावत् क्वचित्काले प्रमाणमेवेत्यवगन्तव्यम्\Dn{} अपि च यः सिद्धान्तो दर्शनाविसंवादी भवति सोऽन्वेषणीयः\Dn{} दर्शनसंवादश्च तदानीन्तनैः परीक्षकैः ग्रहणादौ विज्ञातव्य इत्यादि\Dn{} तस्मात् परीक्ष्य निर्णीतैरेव गणयित्वा कालो वक्तव्य इत्यत्रैव ग्रन्थकरणे तात्पर्यम्\Dn{} परीक्षावस्थायां पुनः परिमाणस्थौल्यसौक्ष्म्यादितारतम्यपरत्त्वमिति परीक्षणापेक्षिता युक्तयश्च तन्त्रकारैर्वक्तव्याः\Dn{} \PrSa{L015}{15}न पुनरस्यैतावत् परिमाणमिति वक्तव्यम्\Dn{}}
\Row{If they gave that too, students would take it as all they needed. To keep that from happening, even when values are given, different ones are given. The only point is to raise a doubt and make the students want to find out. So it is the reasoning alone that is to be given. The reasoning needed for calculating the true positions is given in full in the verses beginning “Each of them has its own eccentric circle, as large as the orbit circle,” and in this verse beginning “From its node on the Moon goes to the north of the ecliptic, and to the south.” The idea is that what has been given carries over wherever the principle is the same.}{यदि तदप्युच्येत तर्हि शिष्याणां तेनैव कृतार्थता स्यात्\Dn{} तन्मा भूदिति तत्प्रदर्शनेऽपि नाना प्रदर्श्यते\Dn{} तेषां तत्र संशयद्वारा जिज्ञासोत्थापनायैव तत्\Dn{} अतो युक्तय एव वक्तव्याः\Dn{} ताश्च ‘कक्ष्यामण्डले’त्यादिभि‘रपमण्डलस्ये’त्याद्यार्यया च स्फुटकर्मापेक्षिताः कार्त्स्न्येन प्रदर्शिताः\Dn{} न्यायसाम्यादतिदेश्यत्वादेवोक्तानामिति भावः\DDn\,३\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL04}{4. When a planet can be seen}{Verse 4}{When a planet can be seen}{आर्या ४}{दृश्यांशाः}
\Row{How far from the Sun must the Moon and the other planets be for observers in the shadow of the Earth to see them? He says:}{चन्द्रादयो दिवाकरात् कियत्यन्तरे दृश्याः स्युर्भूच्छायास्थैर्द्रष्टृभिरित्याह~—}
\VerseA{\Lat{candroṃ 'śair dvādaśabhir avikṣipto 'rkāntarasthitair dṛśyaḥ\\\relax navabhir bhṛgur bhṛgos tair dvyadhikair dvyadhikair yathā ślakṣṇāḥ}The Moon, when it has no latitude, can be seen when it stands 12 degrees from the Sun, Venus at 9 degrees, and from Venus on the others at 2 degrees more each, the finer they are.}{चन्द्रोंऽशैर्द्वादशभिरविक्षिप्तोऽर्कान्तरस्थितैर्दृश्यः\Dn{}\\ नवभिर्भृगुर्भृगोस्तैर्द्व्यधिकैर्द्व्यधिकैर्यथा श्लक्ष्णाः\DDn\,४\DDn{}}
\Row{\Mk{mL04.3}{540}{540}{0}{0}The Moon can be seen when it stands “12 degrees from the Sun.” Those are degrees on the equator. When half the Sun has set, note the degree of the equator that is setting. If the Moon has not set by the time 12 degrees from that point have set, it is visible, on the first lunar day or the second. Likewise, at the end of the other half of the month, at new moon or on the fourteenth lunar day, take the point on the equator that rises at sunrise. If the point 12 degrees west of it is below the horizon and the Moon is then in the visible half of the sky, the Moon can be seen. Otherwise it sets with the Sun. On the first lunar day and at new moon it usually cannot be seen. That is why that time is called “the lost Moon.”}{इति\Dn{} अर्कान्तरस्थितैर्द्वादशभिरंशैश्चन्द्रो दृश्यः\Dn{} अंशाश्च घटिकामण्डलगाः\Dn{} अर्कार्धास्तमये घटिकामण्डलस्य योंऽशोऽस्तमेति ततः प्रभृत्यंशद्वादशकेऽस्तंगते यदि चन्द्रो नास्तंगतः तर्हि दृश्यः, प्रतिपदि वा द्वितीयायां वा\Dn{} एवमपरपक्षान्तेऽमावास्यायां वा चतुर्दश्यां वा घटिकामण्डले रव्युदय उद्यतः प्रदेशात् प्रत्यगंशद्वादशकं क्षितिजादधोगतं चेत् चन्द्रोऽपि तदानीं दृश्यार्धगतश्चेद् दृश्यः\Dn{} अन्यदा सूर्येण सहास्तंगतः\Dn{} प्रतिपत्पर्वणोः प्रायेण न दृश्यः\Dn{} अत एव नष्टचन्द्रः स काल उच्यते\Dn{}}
\Row{Venus can be seen “at 9 degrees”; “from the Sun” still applies. From Venus on, the others too can be seen “at 2 degrees more each.” It is Venus’s 9 degrees that you add 2 to at each step for the others to be seen, “the finer they are.” Their order, “the finer they are,” was given in the chapter in gītikā verses:}{भृगुर्नवभिर्दृश्यः ; अर्कान्तरस्थितैरंशैरित्यनुवर्तते\Dn{} भृगोस्तैर्द्व्यधिकैर्द्व्यधिकैरन्येऽपि दृश्याः\Dn{} भृगुसम्बन्धिभिर्नवभिरंशैरेव द्व्यधिकैर्द्व्यधिकैर्यथा श्लक्ष्णा दृश्याः\Dn{} श्लक्ष्णक्रमश्च गीतिकापाद उक्तः\Dn{}}
\Row{\Mk{mL04.15}{541}{545}{0}{0}“The disks of Venus, Jupiter, Mercury, Saturn, and Mars are \Fr{1}{5}, \Fr{1}{10}, \Fr{1}{15}, \Fr{1}{20}, and \Fr{1}{25} of the Moon’s, respectively.”}{‘भृगुगुरुबुधशनिभौमाः शशिङञणनमांशकाः’ इति\Dn{}}
\Row{In other words, the smaller the disk, the more degrees it takes. This also hints that Mercury and Venus need different separations from the Sun in degrees at rising and setting in forward and retrograde motion, since their sizes in minutes differ between the two kinds of motion. But if the number of degrees goes up the finer the disk, why does the Moon need more degrees than Venus? Because the Moon’s measured size is large.}{मण्डलाल्पत्वानुरूपं भागाधिक्यमपेक्षन्त इत्यर्थः\Dn{} तेन बुधशुक्रयोः क्रमचारे वक्रचारे च लिप्तामानभेदाद् उदयास्तमययोः स्वार्कान्तरभागभेदश्च सूचितः\Dn{} कथं, श्लक्ष्णत्वानुरूपं भागमहत्त्वे चन्द्रस्य भृगोः भागाधिक्यं, महत्त्वात्तन्मानस्य\DDn\,४\DDn{}}
\ifSan\else\par\needspace{291pt}\fi
\HeadC{pL05}{5. Light and shadow on the globes}{Verse 5}{Light and shadow on the globes}{आर्या ५}{स्वच्छाया}
\Row{\PrEn{L016}{16}It is not simply that a disk larger in minutes of arc needs fewer degrees of separation, and a smaller one correspondingly more. What fixes the limit is the light it gives. Bodies that give more light can be seen at fewer degrees, and those that give less light only at more. But why does the Moon give less light than Venus at that point? He says:}{न केवलं बिम्बस्य लिप्तामानाधिक्यवशाद् भागानामल्पत्वं मानाल्पत्वानुरूपं भागानामाधिक्यं च, रश्मिवशादेव तन्नियमः\Dn{} अधिकरश्मयोऽल्पैर्भागैर्दृश्याः, न्यूनरश्मयोऽधिकैरेव\Dn{} \PrSa{L016}{16}कथं पुनश्चन्द्रस्य तदा शुक्रान्न्यूनरश्मित्वमित्याह~—}
\VerseA{\Lat{bhūgrahabhānāṃ golārdhāni svacchāyayā vivarṇāni\\\relax ardhāni yathāsāraṃ sūryābhimukhāni dīpyante}\Mk{mL05.4}{546}{546}{0}{0}Of the globes of the Earth, the planets, and the stars, one half is dark with its own shadow. The other half, the one that faces the Sun, shines, each according to what it is made of.}{भूग्रहभानां गोलार्धानि स्वच्छायया विवर्णानि\Dn{}\\ अर्धानि यथासारं सूर्याभिमुखानि दीप्यन्ते\DDn\,५\DDn{}}
\Row{In the case of the Earth, the six planets, and the remaining stars, one half of each spherical body is dark with its own shadow. The other half, the one that faces the Sun, is always lit. So in every case one half is lit by the Sun’s rays, and the other is dark because the body itself hides the Sun from that part of it. They shine only because the Sun’s rays reach them, not by themselves; and even the half that is lit shines only according to what it is made of.}{इति\Dn{} भुवः षण्णां ग्रहाणां च शेषाणां भानां च गोलार्धानि~— गोलाकाराणां बिम्बानामेकमेकमर्धं स्वच्छायया विवर्णम्\Dn{} यत्पुनरितरदर्धं सूर्याभिमुखं, तत् सदा दीप्यते च\Dn{} एवं सर्वेषामर्धानि सूर्यरश्मिभिर्दीप्यन्ते ; अर्धानि विवर्णानि ; स्वबिम्बेनैव तिरोहितत्वात् ; तद्भागापेक्षया रवेः\Dn{} आदित्यरश्मिसम्पर्कादेवैषां ज्योतिष्ट्वं, न स्वतः दीप्यमानस्याप्यर्धस्यापि यथासारमेव दीप्तिः\Dn{}}
\Row{Rays that pass into something very white are themselves very white, and those that pass into something red are red. Look at crystal and coral: the rays that pass into them take on their respective colors, and how far they spread and how brightly they shine depend on how hard or soft the material is. The Moon contains a hard part, and because that part does not shine, the Moon looks as if it had a blemish. A verse of the Veda establishes this too:}{अतिधवले सिते संक्रान्तरश्मयोऽपि अतिधवलाः ; रक्ते संक्रान्ताश्च रक्ताः\Dn{} यथा स्फटिके प्रवाले च संक्रान्तानां तत्तत्सावर्ण्यं काठिन्यमार्दवानुरूपं च तत्प्रसरणं शोभा च\Dn{} चन्द्रस्य तावत् कठिनांशसहितत्वात् तत्प्रदेशस्य शोभाभावात् सकलङ्क इवासौ दृश्यते\Dn{} मन्त्रार्थवशाच्चैतत् सिद्धम्\Dn{}}
\Row{“What is black up there on the Moon is here too.”}{‘यददश्चन्द्रमसि कृष्णं तदपीह’ इति\Dn{}}
\Row{So for someone looking from far away, the only half that can be seen is the one facing the Sun, not the other. The order of the orbits was shown earlier in the verse beginning “Below the stars.” The Moon is the lowest of all the heavenly bodies. So at new moon it is the outer half alone that faces the Sun. We are inside the Moon’s orbit, so it is always the inner half that we can see. That is why we cannot see the sunlit half then, and the Moon seems to have disappeared. At full moon, though, the Moon is half a circle from the Sun, so the very half that faces the Earth faces the Sun. And since we are on Earth, that is the half we see, and we see it lit up all over.}{एवं यदर्धमादित्याभिमुखं तदेव दूरस्थैर्दृश्यं, नेतरत्\Dn{} कक्ष्याक्रमश्च ‘भानामध’ इत्यादिना पूर्वमेव प्रदर्शितः\Dn{} तत्र सर्वेषां ज्योतिषामध एव चन्द्रमाः\Dn{} तस्मादमावास्यायां बहिरर्धमेवादित्याभिमुखम्\Dn{} अस्माकं चन्द्रकक्ष्यान्तर्गतत्वात् सदैवान्तर्गतमेवार्धं दृश्यम्\Dn{} अतोऽस्माभिरादित्याभिमुखं तदर्धं दीप्यमानं न दृश्यमिति नष्टतया प्रतीयते\Dn{} पौर्णमास्यां तु सूर्याच्चक्रार्धान्तरितत्वाच्चन्द्रस्य भूम्यभिमुखमेवार्धम् आदित्याभिमुखम्\Dn{} अस्माभिरपि भूगतत्वात्तदर्धमेव दृश्यमिति तदर्धं कार्त्स्न्येन दीप्यमानं दृश्यते\Dn{}}
\HeadD{Why the Moon is round}
\Row{\PrEn{L017}{17}\Mk{mL05.23}{547}{547}{0}{0}Though the Moon is a sphere, we take it for a flat disk like a mirror because we are so far away. We infer that it is a sphere because there is no other way to account for how the light spreads over the half we see. If it were a flat disk like a mirror, then with the Sun on one side the whole face on that side would be visible, since there is nothing in between to block the light. With the Sun on the other side, the face on that side would be visible; with the Sun on the line of a radius, the half of the rim facing the Sun would be visible, and the other half would not. If the Sun’s diameter were greater than that of the rim, both faces would be visible; if it were smaller, neither would be visible. But that is not how the light spreads over the Moon’s disk.}{तन्मण्डलं पुनर्गोलाकारमपि दर्पणाकारमिवाभिमन्यामहे ; अतिदूरगतत्वादस्माकं द्रष्टॄणाम्\Dn{} गोलाकारत्वमपि दृश्यमानार्धरश्मिप्रसरप्रकारान्यथानुपपत्त्या कल्प्यते\Dn{} दर्पणवृत्ताकारत्वे तस्यैकपार्श्वगतेऽर्के तत्तलं सकलं दृश्येत, मध्ये तिरोधायकाभावात्\Dn{} इतरपार्श्वगते तत्तलं तद्व्यासार्धसूत्रगते नेम्यर्धमादित्याभिमुखं दृश्यम् ; इतरदर्धं न दृश्यम्\Dn{} \PrSa{L017}{17}तन्नेमिव्यासाद् आदित्यव्यासस्य महत्त्वे तत्तलद्वयमपि दृश्यम्; अल्पत्वे द्वयमपि न दृश्यम्\Dn{} नैवं चन्द्रबिम्बे रश्मिप्रसरः\Dn{}}
\Row{The bright part grows little by little. Halfway through the fortnight it fills the western half of the part we see. At the end of the fortnight the whole disk looks lit. In the next fortnight it wanes just as gradually. That is how we establish that the Moon is a sphere. In the first quadrant of the Moon’s longitude minus the Sun’s, the bright part grows with the Versed Sine; in the second quadrant it grows with the Sine. In the other fortnight, too, it shrinks with the Versed Sine in the odd quadrant and with the Sine in the even one. And that is just what should happen if the Moon is a sphere.}{क्रमेण वर्धमानं सितं पक्षार्धेन दृश्यमानार्धस्य प्रत्यगर्धं पूर्णम्\Dn{} पक्षान्ते पुनः कृत्स्नमपि दीप्तं दृश्यते\Dn{} अपरपक्षे ह्रासश्च क्रमेणैव\Dn{} तस्माद्गोलाकारत्वं निर्णीयते\Dn{} तत् पुनरर्कोनचन्द्रस्य प्रथमे पदे उत्क्रमज्यानुसारेण वर्धते ; द्वितीये पदे तु क्रमज्यानुसारेण\Dn{} अपरपक्षेऽप्योजे पदे उत्क्रमज्यानुसारेणैव ह्रासः ; युग्मे च क्रमज्यानुसारेण\Dn{} गोलाकारत्वे चैवमेव युज्यते\Dn{}}
\Row{So at the end of the first lunar day of the bright fortnight, the bright part along the Moon’s diameter is not even a minute wide: its width is only \Fr{1}{3} of a minute. And it gets narrower toward the two tips, since they taper to sharp horns. It is smaller than Venus’s disk then, and that is why the Moon can be seen only once it is 12 degrees from the Sun.}{तस्मात् सितप्रतिपदन्ते तल्लिप्ताव्यासे सितमानं न कलामात्रमपि, कलात्र्यंशमित एव सितमानस्यापि विस्तारः\Dn{} अग्रयोः पुनस्तीक्ष्णविषाणत्वात् क्रमेणाल्पत्वमेव स्यादिति तदानीं शुक्रबिम्बान्न्यूनत्वाद् द्वादशभिरेवार्कान्तरस्थितैरंशैर्दृश्यः\Dn{}}
\Row{Why does he say “when it has no latitude”? A body is visible because enough time remains before the Sun is halfway up, or enough time has passed since it was halfway down. Not even 15 degrees would make it visible just as the Sun is halfway down. Distance in space is not the only thing that makes it visible; distance in time matters too. Farther away than these limits, the Moon, Venus, and Jupiter might even be seen before sunset. And likewise after sunrise.}{किमर्थमविक्षिप्तग्रहणम्\Dn{} अर्धोदयास्तमयाभ्यां गम्यगतकालाधिक्यवशादेव दृश्यत्वं, न पुनः पञ्चदशभिरप्यंशैरर्धास्तमय एव दृश्यत्वम्\Dn{} न केवलं देशविप्रकर्ष एव दृश्यत्वे कारणं, कालविप्रकर्षश्च कारणम्\Dn{} पुनरेभ्योऽपि विप्रकृष्टाश्चन्द्रशुक्रगुरवोऽस्तमयात् प्रागेव वा दृश्येरन्\Dn{} एवमुदयादूर्ध्वमपि\Dn{}}
\Row{Not the others. They can be seen only at night. Stars finer than even the disk of Mars can be seen only at more than 17 degrees. Twilight lasts until even a very faint star can be seen. That is why Varāhamihira defines twilight like this:}{न तथान्ये\Dn{} ते रात्रावेव दृश्याः\Dn{} कुजबिम्बादपि सूक्ष्मास्ताराः पुनः सप्तदशभ्योऽप्यधिकैरेवांशैर्दृश्याः\Dn{} यदा पुनरतिसूक्ष्ममपि नक्षत्रं दृश्यते, तावदन्ता हि सन्ध्या\Dn{} यस्मात् सन्ध्यालक्षणमेवमाह वराहमिहिरः~—}
\VerseQ{Twilight lasts from the time the Sun is halfway down for as long as no star has come clearly into view, and from the time the stars begin to lose their light until the Sun is halfway up. \Src{\emph{Bṛhatsaṃhitā} 46.21}}{“अर्धास्तमयात् सन्ध्या व्यक्तीभूता न तारका यावत्\Dn{}\\ तेजःपरिहाणिमुखाद् भानोरर्धोदयं यावत्\DDn{}”}
\Row{So it is the time that determines whether a body can be seen. “When it has no latitude” is there to point that out. For he will go on to show that latitude, too, makes a difference to rising and setting.}{इति\Dn{} तस्मात् कालवशादेव दृश्यत्वं, तत्सूचनार्थमविक्षिप्तग्रहणम्\Dn{} विक्षेपवशादप्युदयास्तमययोर्भेदस्य वक्ष्यमाणत्वात्\Dn{}}
\HeadD{Eclipses and the quarter Moon}
\Row{\PrEn{L018}{18}But is one half of everything really lit at all times? That cannot be right. Any one of the Earth, the planets, or the stars might sometimes block the light from another. So at the end of the full-moon day, if the Moon has no latitude, not even one half of it is lit. The Earth then intercepts the Sun’s rays on their way to the Moon. So the Moon can be seen at that time only if it has latitude. There is nothing wrong with that. He will tell us about its not being visible then. For he says later:}{ननु सर्वदैवाप्येकमर्धं सर्वेषां दीप्तम्\Dn{} तदनुपपन्नम्\Dn{} भूग्रहभानां कतमेनचित् कस्यचित् कदाचित्तिरोधानसम्भवात्\Dn{} तस्मात् पौर्णमास्यन्ते अविक्षिप्तस्य चन्द्रस्यैकमर्धमपि न दीप्तम्\Dn{} \PrSa{L018}{18}यतस्तदानीं सूर्यरश्मयो भूम्या प्रतिबध्यन्ते चन्द्राभिमुखं गच्छन्तः\Dn{} तस्माद् विक्षिप्त एव तदानीं दृश्यः ; नैष दोषः\Dn{} तदानीमदृश्यत्वस्य वक्ष्यमाणत्वात्\Dn{} वक्ष्यति हि—}
\VerseQ{When the Moon, close to a node, enters the Sun at the true end of a lunar month, or the shadow of the Earth at the end of the half month, the middle of the eclipse comes later or earlier. \Src{\emph{Āryabhaṭīya} 4.38}}{‘स्फुटशशिमासान्तेऽर्कं पातासन्नो यदा प्रविशतीन्दुः\Dn{}\\ भूच्छायां पक्षान्ते तदाधिकोनं ग्रहणमध्यम्\DDn{}’}
\Row{\Mk{mL05.61}{548}{548}{0}{0}But in the middle of the eighth lunar day of the bright fortnight, surely it cannot be just the western half of the Moon’s disk that is lit. Some of the eastern half must be lit too. Why? Because the Sun is then below the Moon’s side, not level with it. So a line drawn from the center of the solid Moon toward the Sun runs below the Moon’s rim circle. The point where that line meets the Moon is the very center of its lit half.}{इति\Dn{} ननु शुक्लाष्टम्यर्धे चन्द्रमण्डलस्य न केवलं प्रत्यगर्धमेव दीप्तं, प्रागर्धेऽपि कियतश्चिद्भागस्य दीप्त्या भाव्यम्\Dn{} कुतः ? यतस्तदानीं चन्द्रबिम्बपार्श्वादधोगत एवादित्यः, न समपार्श्वगतः\Dn{} तस्माच्चन्द्रबिम्बघनमध्याद् आदित्याभिमुखं प्रसरत् सूत्रं चन्द्रपार्श्ववलयादधोगतमेव\Dn{} तत्सूत्रस्पृष्टप्रदेश एव हि चन्द्रस्य दीप्तार्धमध्यम्\DDn{}}
\Row{From the point where the line meets the Moon below the rim circle, the lit half extends all around, as far as the arc on the Moon’s circumference that bounds it. That lit half extends into the eastern half too. East of the meridian on the Moon’s globe, it is lit just as far as the center of the lit half lies from the rim circle. So halfway through the eighth lunar day of the bright fortnight we can see some of the eastern half too.}{तच्च चन्द्रपार्श्ववलयादधो यावति प्रदेशे स्पृशति ततस्समन्तात् चन्द्रबिम्बपरिधिभागावधिकमर्धं दीप्तम्\Dn{} तद्दीप्तार्धं प्रागर्धेऽपि प्रसरति\Dn{} चन्द्रगोलगदक्षिणोत्तरमण्डलात् प्राक् तावत्पर्यन्तं दीप्तमेव, पार्श्ववलयाद्यावति दीप्तार्धमध्यम्\Dn{} तस्मात् शुक्लाष्टम्यर्धे प्रागर्धेऽपि कियांश्चित् प्रदेशोऽस्माभिर्दृश्य इति\Dn{}}
\Row{Quite true. But who said that exactly half is visible then? But didn’t you just say that in the first quadrant the bright part grows with the Versed Sine? Bhāskara and others also give a rule for finding the width of the bright part. Their rule too makes it just half the diameter in minutes in the middle of the eighth lunar day. What I mean is that the bright part grows with the Versed Sine right up to a quarter of the Moon’s circumference, and after that with the Sine. And by the true position of the Sun I mean its position as seen from the Moon’s sphere itself.}{सत्यमेवैतत् ; केन पुनरर्धमेव तदा दृश्यमित्युक्तम्\Dn{} नन्विदानीमेवोक्तं, प्रथमे पदे उत्क्रमज्यावशात् सितवृद्धिरिति\Dn{} भास्करादिभिरप्युक्तं सितमानानयनम्\Dn{} तत्राप्यष्टम्यर्धे लिप्ताव्यासार्धतुल्यमेव सितमानम्\Dn{} चन्द्रबिम्बपरिधिपादान्तमुत्क्रमवशादेव वर्धते ; पुनः क्रमज्यानुसारेण चेत्येवमस्माकमभिप्रायः\Dn{} आदित्यस्फुटमपि चन्द्रगोलगमेव विवक्षितम्\Dn{}}
\HeadD{Finding the Sun from the Moon}
\Row{\Mk{mL05.76}{549}{549}{0}{0}How do we find that, then? By the principle of the fast correction. Any difference in what is seen that comes from a change in the observer’s position can be understood by that principle. That is why I showed in my \emph{Siddhāntadarpaṇa} how the principle for finding the true position carries over in general:}{कथं पुनस्तदानयनम्\Dn{} शीघ्रस्फुटन्यायेनेति ब्रूमः\Dn{} सर्वत्रापि द्रष्टृदेशवशाद् दर्शनभेदः शीघ्रस्फुटन्यायेनावगन्तव्यः\Dn{} अत एव मया सिद्धान्तदर्पणे सर्वत्र स्फुटन्यायातिदेशः प्रदर्शितः सामान्येन-}
\VerseQ{In every case take the circle on which the planet’s longitude is known as the eccentric circle. Take an equal circle centered at the place from which you want to know its longitude as the orbit circle. \Src{\emph{Tantrasaṅgraha}}}{‘ज्ञातभोगग्रहं वृत्तं सर्वत्र प्रतिमण्डलम्\Dn{}\\ कक्ष्यावृत्तं च तत्तुल्यं ज्ञेयं भोगप्रदेशगम्\DDn{}}
\VerseQ{But if each of the two lies outside the other, those same two are the circles of high and low. Draw the other two with the distance between the old centers as their radius and the old radius as the distance between the new centers.}{त एवाप्युच्चनीचाख्ये बहिश्चेदितरेतरम्\Dn{}\\ तद्व्यासार्धान्तरे चान्ये तन्मध्यान्तरनिर्मिते\DDn{}}
\VerseQ{\PrEn{L019}{19}Here, too, interchange the longitudes assigned to the planet and the apogee. \Src{\emph{Siddhāntadarpaṇa}}}{\PrSa{L019}{19}ग्रहोच्चयोर्विपर्यस्तौ भोगावप्यत्र कल्पयेद्\Dn{}’}
\Row{And so on. The true position is given on the sphere of the stars, so that is just where an observer at the center of that sphere sees the planet. An observer on the Earth’s surface sees it differently. And there, too, what one sees varies from place to place. It is the same for observers in space: what they see varies from place to place. Now we know the Sun’s longitude as seen from the center of the sphere of the stars.}{इत्यादिना\Dn{} स्फुटस्य भगोलगतत्वाद् भगोलमध्यगतस्य द्रष्टुस्तादृगेव ग्रहदर्शनम्\Dn{} भूपृष्ठगतस्य पुनरन्यादृशम्\Dn{} तत्रापि प्रतिदेशं भिद्यते\Dn{} एवम् अन्तरिक्षस्थानामपि प्रतिदेशं भिद्यते\Dn{} तत्र भगोलमध्यापेक्षया रविभोगो ज्ञातः\Dn{}}
\Row{So we have a circle in the plane of the ecliptic with the Sun’s true hypotenuse in yojanas as its radius. This is our circle on which the planet’s longitude is known. We know how many signs and so on there are from the start of Aries to the place the Sun has reached on it. It is because we know how far the planet has traveled on that circle that we call it the circle of known planetary longitude. Here the place from which we want to know the longitude is the very center of the solid Moon, since that is the point from which we want to know the motion all the way around. So here the orbit circle has its center at the Moon’s center. Its radius is equal to that same true hypotenuse in yojanas.}{तस्मादपक्रममार्गे रविस्फुटयोजनकर्णवृत्तम्\Dn{} तदिह ज्ञातभोगग्रहम्\Dn{} तत्र मेषादितः प्रभृति सूर्याक्रान्तावधिको राश्यादिको ज्ञात इति\Dn{} तत्र ग्रहभुक्तभागस्य ज्ञातत्वात् ज्ञातभोगग्रहं तद्वृत्तम्\Dn{} ज्ञेयभोगप्रदेश इह चन्द्रबिम्बघनमध्यमेव ; यतस्तदपेक्षया समन्ततो गतिरिह ज्ञेया\Dn{} तस्मात् तन्मध्यगकेन्द्रमिह कक्ष्यामण्डलम्\Dn{} तच्च स्फुटयोजनकर्णतुल्यम्\Dn{}}
\Row{First I will show this on the assumption that the Moon has no latitude. I will show separately what difference latitude makes, because otherwise it is hard to follow. So the orbit circle, which has the body of the Moon at its center, follows the plane of the ecliptic too. Here too the distance between the two centers is the radius of the circle of high and low. It is equal to the Moon’s true hypotenuse in yojanas. The center of the ecliptic circle is halfway along the line from the Moon’s place on it to the point half a circle away. So for the apogee here take the Moon’s true longitude plus half a circle. For the perigee take the Moon’s true longitude itself. And take the Sun’s true longitude as the mean.}{तत्र चन्द्रस्य विक्षेपाभावमङ्गीकृत्यैव प्रथमं प्रदर्श्यते\Dn{} विक्षेपवशाद् यो भेदः स पुनरेव प्रदर्श्यः, इतरथा दुर्विज्ञेयत्वात्\Dn{} तस्मादपक्रममण्डलानुसार्येव स्वनाभिस्थचन्द्रबिम्बं कक्ष्यामण्डलमपि\Dn{} उभयोः केन्द्रविवरमेवात्राप्युच्चनीचवृत्तव्यासार्धम्\Dn{} तच्च चन्द्रस्फुटयोजनकर्णतुल्यम्\Dn{} अपक्रममण्डलमध्यस्य चन्द्राक्रान्तापमण्डलप्रदेशात् चक्रार्धान्तरप्रापिसूत्रमध्यगतत्वात् चक्रार्धसहितं चन्द्रस्फुटमेव तत्रोच्चं कल्पनीयम्\Dn{} चन्द्रस्फुटं च नीचम्\Dn{} आदित्यस्फुटं मध्यमत्वेन च कल्प्यम्\Dn{}}
\Row{\Mk{mL05.104}{550}{550}{150}{150}Subtract the Moon with six signs added from the true Sun, take the Sine and Cosine, multiply both by the Moon’s true hypotenuse in yojanas, and divide by the Sun’s true hypotenuse in yojanas. The two quotients are the corresponding results. Use the upright result to correct the Radius, with the sign appropriate to the half beginning with Capricorn or the half beginning with Cancer, and find the hypotenuse in one step by the principle of the fast correction. Multiply the base result by the Radius, divide by that hypotenuse, and turn the result into its arc. Add it to the true Sun if the anomaly is in the half beginning with Aries, and subtract it if the anomaly is in the half beginning with Libra.}{तत्र आदित्यस्फुटात् सषड्भं चन्द्रं विशोध्य भुजाकोटिज्ये गृहीत्वा ते उभे चन्द्रस्फुटयोजनकर्णेन हत्वा रविस्फुटयोजनकर्णेन हरेत्\Dn{} तत्र लब्धे तत्फले भवतः\Dn{} तयोः कोटिफलं मृगकर्क्यादिवशाद् व्यासार्धे संस्कृत्य शीघ्रन्यायेनैव सकृत् कर्णमानीय तद्भुजाफलं त्रिज्यया हत्वा तेन कर्णेन हृत्वाप्तं फलं चापीकृत्य तत्केन्द्रे मेषादिगे रविस्फुटे धनं तुलादिगे ऋणमपि कुर्यात्\Dn{}}
\Row{\PrEn{L020}{20}\Mk{mL05.107}{551}{551}{151}{151}Subtract that Sun from the true Moon. In an odd quadrant take the Versed Sine of the base arc, multiply it by the Moon’s radius in minutes, and divide by the Radius. The quotient is the width of the bright part. In an even quadrant, the same calculation, still with the Versed Sine, gives the width of the dark part. In the other fortnight it is the width of the dark part in an odd quadrant and of the bright part in an even one. Or else, in an even quadrant of either fortnight, take the Sine of the upright arc, add it to the Radius, multiply by the diameter in minutes, and divide by the diameter of the circle of the stars. The quotient is the width of the bright part.}{तं रविं चन्द्रस्फुटाद् विशोध्य ओजे पदे भुजाया उत्क्रमज्यामानीय चन्द्रलिप्ताव्यासार्धेन हत्वा त्रिज्ययैव हरेत्\Dn{} तत्र लब्धं सितमानम्\Dn{} युग्मे पदे तूत्क्रमज्ययैव तथानीतमसितमानम्\Dn{} अपरपक्षे त्वोजे पदे असितमानं, सितमानं च युग्मे\Dn{} यद्वा उभयत्रापि युग्मपदे कोटिचापस्य क्रमज्यां गृहीत्वा तां त्रिज्यया योजयित्वा लिप्ताव्यासेन हत्वा ज्योतिश्चक्रव्यासेनैव हरेत्\Dn{} \PrSa{L020}{20}तत्र लब्धं सितमानम्\Dn{}}
\HeadD{When the spheres are off center}
\Row{But even a width found this way is not always the more exact one. It would be more exact only if the center of the Earth’s globe were right at the center of the solid sphere of the stars. It would not be when the sphere of the stars shifts out or back relative to the sphere of the wind. Even then the true positions of the Sun and Moon are given on the sphere of the stars. But the Earth on which the observer stands is away from the center of that sphere, and the observer sees the half of the Moon’s disk that lies inside the circumference of the observer’s own sphere. So the division between the halves that can and cannot be seen changes, and with it the width of the bright part. What we found before was the width of the bright part in the half of the Moon’s disk inside the circle of the ecliptic. The difference now is that we want its width in the half inside the sphere of the observer.}{नन्वेवमानीतमपि सितमानं सदा न स्फुटतरम्\Dn{} भगोलघनमध्यग एव भूगोलमध्ये स्फुटतरं स्यात्\Dn{} न पुनर्वायुगोलापेक्षया भगोलस्योत्सर्पणेऽपसर्पणे च\Dn{} तदापि सूर्याचन्द्रमसोः स्फुटयोर्भगोलगतत्वाद् द्रष्ट्राधारस्य भुवो भगोलमध्यतो विप्रकृष्टत्वाद् द्रष्टुः स्वदृग्गोलपरिध्यन्तर्भागगतस्य चन्द्रमण्डलार्धस्य दृश्यत्वाद् द्रष्टृदृश्यादृश्यार्धयोर्विभागभेदात् तद्गतसितमानमपि भिद्यते\Dn{} अपक्रममण्डलान्तर्गते चन्द्रमण्डलार्धे यावत् सितमानं तदेव पूर्वमानीतम्\Dn{} इदानीं दृग्गोलान्तर्गतार्धसितमानमिति विशेषः\Dn{}}
\Row{\Mk{mL05.119}{552}{552}{0}{0}True. But that makes no great difference to the width of the bright part. It can make a great difference to the Moon’s shadow and the like. Bhāskara and the others do not mention that correction. Śrīpati, Muñjāla, and others do. It is what Āryabhaṭa himself intended, too, as he hints by saying “from the Moon’s apogee.”}{सत्यम्\Dn{} किन्तु तेन सितमानेन नातीव भेदः ; चन्द्रच्छायादौ तु महान् भेदः स्यात्\Dn{} तद्भास्करादिभिरेव नोक्तम्\Dn{} उक्तं च श्रीपतिमुञ्जालादिभिः\Dn{} तच्चार्यभटाभिमतमेव, इन्दूच्चादिति सूचितत्वात्\Dn{}}
\Row{\Mk{mL05.124}{553}{553}{152}{152}Śrīpati gives 160 as its greatest result. That, too, reaches that value only when the Cosine of the Sun’s longitude minus the Moon’s apogee equals the Radius. When that Cosine is zero, the greatest result is zero as well. So multiply that Cosine by 160 and divide by the Radius. This gives the radius of the circle of high and low at the time in question. If the Sun minus the Moon’s apogee is in the half beginning with Capricorn, take the true Sun itself as the apogee for this circle; if it is in the half beginning with Cancer, take the true position of the shadow of the Earth. From there, do the calculation by the same principle of the fast correction. So when the Moon’s apogee is three signs from the Sun and from the shadow of the Earth, the greatest result is zero, and there is no calculation to do.}{तदन्त्यफलं गगननृपतुल्यं श्रीपतिना प्रदर्शितम्\Dn{} तदपीन्दूच्चोनार्ककोट्यां त्रिज्यामितायामेव तावत् स्यात्\Dn{} तत्कोट्याः शून्यत्वेऽन्त्यफलमपि शून्यम्\Dn{} अतस्तां कोटिज्यां गगननृपैर्हत्वा त्रिज्यया विभक्तं तात्कालिकमुच्चनीचवृत्तव्यासार्धम्\Dn{} तत्रेन्दूच्चोनार्कस्य मकरादित्वेऽर्कस्फुटमेव तदुच्चम् ; कर्क्यादित्वे भूच्छायास्फुटम्\Dn{} शीघ्रस्फुटन्यायेनैवेतःपरं कर्म, तस्मादिन्दूच्चस्य रविभूच्छायाभ्यां राशित्रयान्तरितत्वेऽस्यान्त्यफलस्य शून्यत्वादिदं कर्मैव न कार्यम्\Dn{}}
\Row{Thus when the Moon’s apogee is off to the side of the Sun on the ecliptic, the motion on the sphere of the stars is even on the globe of the Earth as well. When the Moon’s apogee coincides with the shadow of the Earth or with the Sun, it is uneven. As the apogee rises or falls relative to the Sun, the motion is uneven only at the beginning and end of each interval. In the middle it is even.}{अतोऽपक्रममण्डलस्य सूर्यापेक्षया पार्श्वस्थे चन्द्रतुङ्गे भगोलगतिर्भूगोलेऽपि सुषमैव\Dn{} चन्द्रतुङ्गस्य भूच्छायातुल्यत्वेऽर्कतुल्यत्वे च दुष्षमा\Dn{} सूर्यापेक्षयारोहणेऽवरोहणे च तदाद्यन्तसमय एव दुष्षमत्वम्\Dn{} तन्मध्ये तु सुषमत्वमेव इति\Dn{}}
\Row{\Mk{mL05.134}{554}{554}{0}{0}The whole half verse applies here too: “In the middle of a cycle the motion is even, at the beginning and at the end it is uneven, on account of the Moon’s apogee.”}{अत्रापि ‘मध्ये युगस्य सुषमादावन्ते दुष्षमेन्दूच्चात्’ इत्येतदर्धं कृत्स्नमपि योजनीयम्\Dn{}}
\Row{\PrEn{L021}{21}Here “cycle” can also refer to the Moon’s apogee meeting one or the other of the Sun and the shadow of the Earth. So from conjunction with the shadow of the Earth to conjunction with the Sun is one cycle. From then until conjunction with the shadow of the Earth is the other. Halfway through each, when the apogee lies off to one side or the other, the motion is even. The half that starts there is the rise. The whole of the half after that is the decline. Or else take a cycle to be the interval between two times when the motion is even. That is the distinction here.}{तत्र युगशब्देन चन्द्रतुङ्गस्यार्कभूच्छाययोरन्यतरयोगोऽपि वक्ष्यते\Dn{} तस्माद् भूच्छायायोगात् प्रभृति सूर्ययोगान्तमेकं युगम्\Dn{} ततो भूच्छायायोगान्तमितरद्युगम्\Dn{} तयोर्मध्य उभयपार्श्वस्थे तुङ्गे सुषमावस्था\Dn{} \PrSa{L021}{21}तत्प्रभृति यदर्धं तदोत्सर्पिणी\Dn{} ततः पश्चादर्धं यत्तत्कालं कृत्स्नमपसर्पिणी\Dn{} सुषमाद्वयान्तरं वा युगमित्यत्र विशेषः\DDn\,५\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL06}{6. The globe of the Earth}{Verse 6}{The globe of the Earth}{आर्या ६}{भूगोलः}
\Row{He has shown that the Moon’s body must be shaped like the globe of the Earth, because there is no other way to account for what we see. Now he describes the shape and other features of the Earth itself in three verses, beginning:}{एवं चन्द्रबिम्बस्य भूगोलाकारत्वमन्यथानुपपत्त्योपपाद्य भूबिम्बस्याप्याकारादिकं त्रिभिः पद्यैर्दर्शयति वृत्तेत्यादिभिः—}
\VerseA{\Lat{vṛttabhapañjaramadhye kakṣyāpariveṣṭitaḥ khamadhyagataḥ\\\relax mṛjjalaśikhivāyumayo bhūgolaḥ sarvato vṛttaḥ}In the middle of the round cage of the stars, surrounded by the orbits, in the middle of space, is the globe of the Earth, made of earth, water, fire, and air, round on every side.}{वृत्तभपञ्जरमध्ये कक्ष्यापरिवेष्टितः खमध्यगतः\Dn{}\\ मृज्जलशिखिवायुमयो भूगोलः सर्वतोवृत्तः\DDn\,६\DDn{}}
\Row{The globe of the Earth is in the middle of the spherical cage of the stars, in the plane of the ecliptic, in the middle of space. “In the middle of space” means that it needs no support. “Surrounded by the orbits”: the seven orbits, from the Moon’s to Saturn’s, lie all around it. Those orbits are themselves in the middle of the cage of the stars, so they can surround the Earth. That is also why the shadow of the Earth lies on the ecliptic. Neither the Sun nor the globe of the Earth has latitude, so the Earth’s shadow has none either: it lies on the line that passes through the bodies of the Earth and the Sun.}{इति\Dn{} गोलाकारस्य भपञ्जरस्य मध्ये अपक्रममण्डलमार्गे खमध्यगतो भूगोलः\Dn{} खमध्यगत इत्यनेनाधारनैरपेक्ष्यमुक्तम्\Dn{} कक्ष्यापरिवेष्टितः, चन्द्रादिशन्यन्तानां कक्ष्याभिः सप्तभिः परिवेष्टितः\Dn{} तासामपि भपञ्जरमध्यगतत्वात् तत्परिवेष्टनमुपपद्यते\Dn{} अत एव भूच्छायाया अपक्रममण्डलगतत्वमप्युपपद्यते\Dn{} आदित्यस्य भूगोलस्य च विक्षेपाभावाद् भूच्छायाया अपि न विक्षेपः, भूम्यादित्यबिम्बप्रोतसूत्रगतत्वाद् भूच्छायायाः\Dn{}}
\Row{\Mk{mL06.10}{555}{555}{0}{0}“Made of earth, water, fire, and air” means made of the five elements. He says “in the middle of space,” and space gives things room, so every material thing necessarily has a connection with space. Varāhamihira too says that the globe of the Earth is made of the five elements and has no support:}{मृज्जलशिखिवायुमयः, पाञ्चभौतिक इत्यर्थः\Dn{} खमध्यगतत्वोक्तेः अवकाशप्रदानात् सर्वस्यापि मूर्तस्य वस्तुनो विद्यत एवाकाशसम्बन्धः\Dn{} वराहमिहिरेणापि भूगोलस्य पाञ्चभौतिकत्वं निराधारत्वं च प्रतिपादितम्—}
\VerseQ{Made of the five great elements, the globe of the Earth hangs round in space within the cage of the stars, like a piece of iron inside a lodestone. \Src{\emph{Pañcasiddhāntikā} 13.1}}{“पञ्चमहाभूतमयस्तारागणपञ्जरे महीगोलः\Dn{}\\ खेऽयस्कान्तान्तःस्थो लोह इवावस्थितो वृत्तः\DDn{}”}
\Row{“Round on every side” means it is not round like a flat mirror. It is round across, upward, and downward. Its circumferences crosswise and up and down are all equal. It is not elongated like a wax gourd. And there are many circumferences, depending on which part you take.}{इति\Dn{} सर्वतोवृत्तः, न पुनर्दर्पणवृत्ताकारः ; तिर्यगूर्ध्वमधश्च वृत्ताकार एव\Dn{} तिर्यक्परिणाहश्चोर्ध्वाधःपरिणाहश्च सर्वे समाना एव\Dn{} न च कूश्माण्डादिवद्दीर्घवृत्तः\Dn{} तत्तदवयवापेक्षया च परिणाहानां बहुत्वम्\Dn{}}
\Row{\PrEn{L022}{22}Here is how to show it. Set a hoop equal to the Earth’s circle so that it runs above and below the observer, hold it at the top and bottom with two pins, and turn it. As it turns through all the diagonal directions and the directions in between, it matches the Earth’s circumference throughout and never catches. There will be no gap between the hoop and the Earth’s surface. Likewise, mount a hoop crosswise on pivot stakes at either side and turn it to show that the Earth is round on every side. This has been shown for the heavenly bodies as well as for the Earth. The Veda does say that all of them are spherical, but that comes from words of praise. It is only when there is no other way to account for the facts that we should take it as settled.}{तद्यथा--भूवृत्ततुल्यं वलयं द्रष्टुरूर्ध्वमधस्ताद्विन्यस्य ऊर्ध्वमधश्च कीलकद्वयेन तदवयवमवष्टभ्य भ्रामयेत्\Dn{} तथा भ्राम्यमाणं सर्वासु विदिक्षु चावान्तरदिक्षु च भूमिपरिणाहसाम्य एव भ्राम्यमाणं न प्रतिबध्यते\Dn{} तद्वलयस्य भूपृष्ठस्य च विवरं न स्यात्\Dn{} एवं तिरश्चीनमपि वलयं पार्श्वद्वयगतमेथ्योराहितं भ्रामयित्वा सर्वतोवृत्तत्वं प्रदर्शनीयम्\Dn{} \PrSa{L022}{22}प्रदर्शितं च ज्योतिषां भूमेश्च\Dn{} श्रूयते हि सर्वेषां परिमण्डलत्वं, तच्चार्थवादसिद्धम् ; अन्यथानुपपत्त्यैव निर्णेयम्\DDn\,६\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL07}{7. Living things all around}{Verse 7}{Living things all around}{आर्या ७}{भूगोलप्राणिनः}
\Row{He shows that the Earth, too, must be evenly round because there is no other way to account for what we see:}{भूमेरपि समवृत्तत्वमन्यथानुपपत्त्या साधयति—}
\VerseA{\Lat{yadvat kadambapuṣpagranthiḥ pracitaḥ samantataḥ kusumaiḥ\\\relax tadvad dhi sarvasattvair jalajaiḥ sthalajaiś ca bhūgolaḥ}As the head of a kadamba flower is covered with blossoms all around, so the globe of the Earth is covered with all living things, those of the water and those of the land.}{यद्वत्कदम्बपुष्पग्रन्थिः प्रचितः समन्ततः कुसुमैः\Dn{}\\ तद्वद्धि सर्वसत्त्वैर्जलजैः स्थलजैश्च भूगोलः\DDn\,७\DDn{}}
\Row{The word \emph{hi} gives the reason: it is because the globe of the Earth is covered with living things all around that it must have no support and be a sphere. “Those of the water and those of the land” is there because nowhere on the Earth’s surface do we find a place without creatures living there. It is the globe of the Earth that supports even water creatures, by way of the water, and the same goes for creatures that live in burrows. A support is needed to stop something from falling. But from every side things fall to the Earth itself. That is why the Earth needs no support at all.}{इति\Dn{} हिः हेतौ ; यतो भूगोलस्य सर्वसत्त्वैः समन्ततः प्रचितत्वं तत एव निराधारत्वं गोलाकारत्वं च सिद्धम्\Dn{} भूपृष्ठे न कश्चित्प्रदेशः प्राणिनिवासरहितो दृश्यते इति जलजैः स्थलजैरित्युक्तम्\Dn{} यादसामपि जलद्वारा भूगोल एवाधारः ; एवं बिलवर्तिनामपि\Dn{} पतननिवारणार्थं ह्याधारोऽपेक्ष्यते\Dn{} ततः समन्ततो वस्तूनां भूमावेव पतनं, अत एव भुव आधारापेक्षा नैव स्यात्\Dn{}}
\Row{\Mk{mL07.9}{556}{558}{0}{0}The Earth’s parts lie all around the center of the shell of Brahmā’s egg, half a circle apart on opposite sides. As they tend to fall, they press against one another, so the globe they are packed into must be firm. That is also why it is equally heavy on every side. And why it is a sphere. So when the Veda says that the bodies of the Earth and Moon are spherical, it only restates what must be so because there is no other explanation. When it says that the other bodies are spherical, those words of praise state a fact, since no other means of knowledge contradicts them.}{ब्रह्माण्डकटाहघनमध्यात् समन्ततस्तदवयवानां मण्डलार्धान्तरितानां पिपतिषयान्योन्यसंघर्षात् पिण्डीक्रियमाणस्य भूगोलस्य दार्ढ्यमेव स्यात्\Dn{} अत एव समन्ततो गौरवसाम्यमपि सिद्धम्\Dn{} अत एव गोलाकारत्वं च\Dn{} तस्मादनुवाद एवान्यथानुपपत्तिसिद्धस्य गोलाकारत्वस्य श्रुतौ भूचन्द्रबिम्बयोः\Dn{} इतरेषां परिमण्डलत्वस्य श्रूयमाणस्य प्रमाणान्तरविरोधाभावात् भूतार्थवादत्वम्\Dn{}}
\Row{\Mk{mL07.14}{559}{560}{0}{0}But what about the great size of the Earth’s circle, the seven island continents and oceans and the rest, its other shapes, and the great size of Meru? Whether we find these things in the remembered teachings or in the Veda, they are only figures of speech. They are words of praise that belong to instructions, and what they literally say is not the point. It is precisely because another means of knowledge contradicts them that we know they are figures of speech. This is also the view of those who follow the Upaniṣads. For they recognize three kinds of words of praise:}{यत्पुनर्भूमण्डलस्य महापरिमाणत्वं सप्तद्वीपसमुद्रादिमत्त्वमाकारान्तराणि च मेरोरपि महापरिमाणत्वमिति\Dn{} एतेषां स्मर्यमाणानां श्रूयमाणानां वा गुणवादत्वमेव\Dn{} अर्थवादात्मकत्वात्तेषां विधिविशेषत्वात् स्वार्थे तात्पर्याभावात्\Dn{} तेषामपि प्रमाणान्तरविरोधादेव गुणवादत्वं निर्णीयते, इत्येतदौपनिषदानामपि मतमेव\Dn{} यतस्तैरर्थवादस्य त्रैविध्यमङ्गीक्रियते—}
\Row{Where another means of knowledge contradicts them, they are figures of speech. Where the matter is already established, they are a restatement. Where neither is the case, they state a fact. These are the three kinds of words of praise.}{‘विरोधे गुणवादः स्यादनुवादोऽवधारिते\Dn{}\\ भूतार्थवादस्तद्धानादर्थवादस्त्रिधा मतः\DDn{}’ इति\DDn\,७\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL08}{8. How the Earth grows and shrinks}{Verse 8}{How the Earth grows and shrinks}{आर्या ८}{भूमेर्वृद्धिरपचयश्च}
\Row{But how can you say the globe of the Earth is evenly round when it has mountains, rivers, oceans, and the rest? That is why he says:}{ननु कथं शैलसरित्समुद्रादिमतो भूगोलस्य समवृत्तत्वमुच्यत इत्यत आह—}
\VerseA{\Lat{brāhmadivasena bhūmer upariṣṭād yojanaṃ bhavati vṛddhiḥ\\\relax dinatulyayaiva rātryā mṛdupacitāyās tad iha hāniḥ}\PrEn{L023}{23}In a day of Brahmā the Earth grows by 1 yojana on top. In a night just as long the Earth, heaped up with soil, loses that again.}{\PrSa{L023}{23}ब्राह्मदिवसेन भूमेरुपरिष्टाद्योजनं भवति वृद्धिः\Dn{}\\ दिनतुल्ययैव रात्र्या मृदुपचितायास्तदिह हानिः\DDn\,८\DDn{}}
\Row{In a day of Brahmā, a span of 1,000 cycles of the four ages, the Earth grows at the surface. By how much? By 1 yojana. The full extent of the Earth’s growth in a day of Brahmā is 1 yojana. The accusative in \emph{yojanam} gives that full extent. Why does it grow? Because it is “heaped up with soil”: soil has piled up on it.}{इति\Dn{} ब्राह्मदिवसेन चतुर्युगसहस्रात्मकेन कालेन भूमेरुपरिष्टाद्वृद्धिः स्यात् ; तच्च कियद्वर्धते ; योजनम्\Dn{} भूमेः परिमाणं ब्राह्मदिवसेनैकं योजनं कृत्स्नं वर्धते\Dn{} अत्यन्तसंयोगे द्वितीया\Dn{} कुतः, मृदुपचितायाः, मृद्भिरुपचितत्वात्\Dn{}}
\Row{Soil piles up on the Earth in one place after another. In rocky places where farmers do not work, no one clears away the fallen leaves and the carcasses of animals, so the ground can build up there. Over a long time even some of the soil can harden into rock. In villages, too, people put down brush, cow dung, and the like to nourish jackfruit trees and other trees, rice and other grain. That is how the Earth grows on every side even now. Other evidence shows that the ground can get lower too. That is why we see high and low places.}{तत्र तत्र मृद्भिरुपचीयते हि भूः\Dn{} क्वचित्प्रदेशे शिलादिप्राचुर्यात् कर्षकप्रवृत्त्यभावात्तत्र पततां शीर्णपर्णादीनां मृगशरीराणां च निरसनाभावात् तत्प्रदेशस्योपरिष्टाद् वृद्धिः स्यात्\Dn{} महता कालेन काठिन्यान्मृदंशोऽपि शिलात्वेन परिणमेत्\Dn{} ग्रामादिष्वपि पनसादिवृक्षाणां व्रीह्यादिधान्यानां चोपबृंहणाय गुल्मगोमयादिकं प्रक्षिपन्ति, एवं समन्ततो वर्धते हीदानीमपि भूः\Dn{} इतरप्रमाणवशान्निम्नतापि स्यात्\Dn{} अत एव निम्नोन्नताकारतया दृश्यते\Dn{}}
\Row{By nature the Earth is round. It undergoes changes, but the differences they make do not take away its roundness. The idea is that the heights and hollows are very small compared with the size of the Earth.}{प्रकृत्या वृत्ताकारैव भूः\Dn{} तस्या विक्रियमाणत्वाद् यो विशेषस्तेनापि न वृत्ताकारताया हानिः स्यात्\Dn{} भूपरिमाणापेक्षया निम्नोन्नततापरिमाणस्यात्यल्पत्वादिति भावः\Dn{}}
\Row{But if it can go on growing like this and time has no end, won’t it grow all the way to the shell of Brahmā’s egg? He answers that with “in a night just as long.” The Earth loses as much in a night just as long as the day. That is 1 yojana. The loss is just as large, and the growth is not due to an increase in the amount of material. What is it due to, then? Material from inside comes out as trees and the like. Even when they turn back into soil right there, the particles are no longer as closely packed. That is what “heaped up with soil” points to. Over a night of Brahmā of that same length the increase dwindles away again, so the Earth can return to its natural state. That is why, even in another day of Brahmā, the Earth is just this size.}{तर्ह्येवं क्रमेण वृद्धिसम्भवात् कालस्यानन्त्याद् आब्रह्माण्डकटाहं वर्धेतेति चेत् तत्राह—दिनतुल्ययैव रात्र्येति\Dn{} दिनतुल्ययैव रात्र्या हानिश्च स्यात्\Dn{} तद्योजनम्\Dn{} हानेरपि तावदेव परिमाणं, वर्धनमपि नावयवाधिक्यात्\Dn{} कुतस्तर्हि अन्तर्गतावयवस्य वृक्षाद्यात्मना बहिरुद्गमनात् पुनस्तेषां तत्रैव मृदेकीभावेऽपि न तावन्निबिडत्वं स्यादवयवानामित्येतत् मृदुपचिताया इत्यनेन द्योतितम्\Dn{} तस्य पुनस्तावता कालेन ब्रह्मणो रात्रौ तस्मिन्नेवोपक्षीणत्वात् प्रकृतित्वेनावस्थानमपि स्याद्भुव इति कल्पान्तरेऽप्येतावत्येवं भूरित्यर्थः\DDn\,८\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pL09}{9. The boat}{Verse 9}{The boat}{आर्या ९}{नौदृष्टान्तः}
\Row{\Mk{mL09.1}{561}{561}{0}{0}The number given for the Earth’s turns in “1,\allowbreak{}582,\allowbreak{}237,\allowbreak{}500 eastward” is really the number of turns of the stars. It is called the number of turns of the Earth because of how the stars appear to move. Here he shows why it looks that way:}{कुङिशिबुण्लृष्खृ प्रागिति या भूभ्रमणसङ्ख्योक्ता सा भभ्रमणसङ्ख्यैव भानां प्रतीत्यनुसारेण भूभ्रमणावृत्तित्वेनोक्ता इति तत्प्रतीत्युपपत्त्या प्रदर्श्यते—}
\VerseA{\Lat{anulomagatir nausthaḥ paśyaty acalaṃ vilomagaṃ yadvat\\\relax acalāni bhāni tadvat samapaścimagāni laṅkāyām}\PrEn{L024}{24}\Mk{mL09.2}{562}{562}{0}{0}Somebody in a boat that goes forward sees what does not move going backward. In the same way the stars, going due west at Laṅkā, see what does not move.}{\PrSa{L024}{24}अनुलोमगतिर्नौस्थः पश्यत्यचलं विलोमगं यद्वत्\Dn{}\\ अचलानि भानि तद्वत् समपश्चिमगानि लङ्कायाम्\DDn\,९\DDn{}}
\Row{But doesn’t this say after all that the Earth turns? Take a man on a boat being carried down a river. Standing right where he is in the boat, he goes forward and sees fixed things on the bank, a mountain and the like, going backward and coming toward him in the opposite direction to his own motion. In just the same way, someone on Earth can stand still in one place on its surface and be carried around by the turning Earth. Then at Laṅkā he sees the fixed stars on the sphere of the stars as if they were moving due west. That will not do. It contradicts the next verse.}{इति\Dn{} नन्वनेनापि भूभ्रमणमेवोच्यते\Dn{} यथा नद्यादिषु नावोह्यमानः पुरुषः स्वयं नाव्येव तिष्ठन्ननुलोमगतिः सन् तत्तीरगं पर्वतादिकमचलं विलोमगं स्वगतिवैपरीत्येन स्वाभिमुखमागच्छत् पश्यति, भूस्थोऽपि स्वयं भूतले क्वचिदेव तिष्ठन् भ्रमता भूबिम्बेन भ्राम्यमाणो भगोलस्थान्यचलानि भानि लङ्कायां समपश्चिमगानीव पश्यति इति\Dn{} नैवं युज्यते उत्तरसूत्रविरोधात्\Dn{}}
\Row{\Mk{mL09.7}{563}{563}{0}{0}What does it mean, then? Like the man in the boat, the stars are carried around, in their case by the wind Pravaha. It is at Laṅkā that they go due west, and they see fixed things on the Earth as if they were turning east. How does this agree with the next verse? The cage of the stars, planets and all, is driven by the wind Pravaha. It goes due west at Laṅkā, always turning at a steady rate, with different speeds on the different orbits. All its parts turn in such a way that in every case a revolution is completed in exactly 60 nāḍikās.}{कथं पुनरस्यार्थः, नौस्थ इव भान्यपि प्रवहवायुना भ्राम्यमाणानि लङ्कायामेव समपश्चिमगानि भूमिगतान्यचलानि वस्तूनि प्राङ्मुखं भ्रमन्तीव पश्यन्ति इति\Dn{} कथं पुनरस्योत्तरसूत्रेण संवादः\Dn{} भपञ्जरः सग्रहः प्रवहेण वायुना क्षिप्तः लङ्कासमपश्चिमगो नित्यं सर्वदा समजवं भ्रमति, तत्तत्कक्ष्यासु नानाजवं यथा तत्र तत्र षष्ट्या घटिकाभिरेव तदावृत्तिः पूर्येत तथैव सर्वेऽवयवा भ्रमन्तीति\DDn\,९\DDn{}}
\ifSan\else\par\needspace{224pt}\fi
\HeadC{pL10}{10. The wind that turns the stars}{Verse 10}{The wind that turns the stars}{आर्या १०}{प्रवहवायुः}
\Row{What makes the wind Pravaha turn in this way, or what is the turning for? He tells us:}{कुतः किमर्थं वा प्रवहस्य वायोरेवं भ्रमणमित्यत आह—}
\VerseA{\Lat{udayāstamayanimittaṃ nityaṃ pravaheṇa vāyunā kṣiptaḥ\\\relax laṅkāsamapaścimago bhapañjaraḥ sagraho bhramati}To make things rise and set, the cage of the stars with the planets, driven on all the time by the wind Pravaha, turns, due west at Laṅkā.}{उदयास्तमयनिमित्तं नित्यं प्रवहेण वायुना क्षिप्तः\Dn{}\\ लङ्कासमपश्चिमगो भपञ्जरः सग्रहो भ्रमति\DDn\,१०\DDn{}}
\Row{\Mk{mL10.3}{564}{564}{0}{0}Or to put it another way, things must be arranged so that all have their risings and settings, their days and nights. The idea is that it turns this way through the power of what living beings have done, so that all have day and night and the other divisions of time. And so it has been said:}{इति\Dn{} यथा वा सर्वेषामुदयास्तमयौ स्यातां दिननिशे च तथाकार्यमिति\Dn{} अयमभिप्रायः—सर्वेषां दिनरात्र्यादिविभागार्थं प्राणिनां कर्मशक्त्या एवं भ्रमति\Dn{} तथाचोक्तम्—}
\VerseQ{The cage of the stars and planets turns day and night, driven by the deeds of the world, bringing to light all the good and bad that come of deeds done before.}{‘नक्षत्रग्रहपञ्जरमहर्निशं लोककर्मविक्षिप्तम्\Dn{}\\ भ्रमति शुभाशुभमखिलं प्रकाशयत् पूर्वकर्मकृतम्\DDn{}’}
\Row{\PrEn{L025}{25}\Mk{mL10.8}{565}{565}{0}{0}We also hear in the Veda that the wind blows only because the highest ruler urges it on, that even the Sun rises for fear of the highest ruler, and other things of this kind. In the fifth book of the \emph{Bhāgavata}, too, we are told that the motions of the planets are made by deeds: “The wind is their charioteer, their courses are made by deeds, and they do not fall to Earth.” So it is the circle of the stars that turns, not the Earth.}{इति\Dn{} परमेश्वरप्रेरणयैव वायुर्वाति ; परमेश्वराद्भीतः सन्नादित्योऽप्युदेतीत्यादिकं श्रूयते च\Dn{} श्रीमद्भागवतेऽपि पञ्चमस्कन्धे— ‘वायुसारथयः कर्मनिर्मितगतयो भुवि न पतन्ति’ इति ग्रहाणां कर्मनिर्मितगतित्वं प्रदर्शितम्\Dn{} \PrSa{L025}{25}तस्माज्ज्योतिश्चक्रस्यैव भ्रमणं, न भुवः\Dn{}}
\Row{“Going due west at Laṅkā” shows that the way they turn looks different depending on where the observer is. The son of Jiṣṇu also says that for observers on Earth the way the planets and stars turn differs from one place to another:}{तत्र लङ्कायां समपश्चिमगानीत्यनेन द्रष्ट्रपेक्षया भ्रमणप्रकारभेदः प्रदर्शितः\Dn{} जिष्णुनन्दनश्च भूमावपि प्रतिदेशं ग्रहनक्षत्रभ्रमणप्रकारभेदमाह—}
\VerseQ{For people on Earth, the circling of the planets and stars is not the same everywhere. Because you understand this from the sphere, I will explain the sphere. \Src{\emph{Brāhmasphuṭasiddhānta} 21.1}}{‘ग्रहनक्षत्रभ्रमणं न समं सर्वत्र भवति भूस्थानाम्\Dn{}\\ तद्विज्ञानं गोलाद् यतस्ततो गोलमभिधास्ये\DDn{}’}
\Row{It is this very difference in the way they turn that makes day and night shrink and grow. So he hints here at the correction for the ascensional difference as well.}{इति\Dn{} तद्भ्रमणप्रकारभेद एव हि दिननिशोः क्षयवृद्धिकारणम्\Dn{} तेन चरसंस्कारोऽप्यत्रैव सूचितः\DDn\,१०\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL11}{11. Meru}{Verse 11}{Meru}{आर्या ११}{मेरुः}
\Row{Besides, to rule out an immense Meru and an Earth shaped like a flat round mirror, we need only show that what we see would be impossible if that were so. He says:}{किञ्चान्यथानुपपत्त्यैव मेरोर्महापरिमाणत्वं भूमेर्दर्पणवृत्ताकारत्वं च निराकर्तव्यमित्याह—}
\VerseA{\Lat{merur yojanamātraḥ prabhākaro himavatā parikṣiptaḥ\\\relax nandanavanasya madhye ratnamayaḥ sarvato vṛttaḥ}\Mk{mL11.2}{566}{568}{0}{0}Meru measures only 1 yojana. It gives light, the Himavat lies around it, it stands in the middle of the Nandana grove, it is made of jewels, and it is round on every side.}{मेरुर्योजनमात्रः प्रभाकरो हिमवता परिक्षिप्तः\Dn{}\\ नन्दनवनस्य मध्ये रत्नमयः सर्वतोवृत्तः\DDn\,११\DDn{}}
\Row{\Mk{mL11.3}{569}{569}{0}{0}If Meru stood 84,000 yojanas high, it would hide some of the heavenly bodies from us, here in Bhārata already, even if the Earth were a sphere, let alone if it were a flat disk like a mirror. Bhāskara brings out this same impossibility when he says:}{इति\Dn{} मेरोश्चतुरशीतिसहस्रयोजनोच्छ्रायत्वे भूमेर्गोलाकारत्वेऽपि भारतवर्षात् प्रभृत्येव कानिचिज्ज्योतींष्यस्मदपेक्षया मेरुस्तिरोदध्यात ; किमुत दर्पणवृत्ताकारत्वे\Dn{} अत्राप्यन्यथानुपपत्तिम् एतद् विवृण्वन्नेव भास्कर आह—}
\VerseQ{Tell me, friend, the geographical latitude of the place on this ocean-girdled Earth where the Sun, like glowing gold as it stands at the end of Gemini, does not set.}{‘यत्र तोयनिधिमेखलातले नास्तमेति मिथुनान्तसंस्थितः\Dn{}\\ तप्तहाटकनिभो दिवाकरस्तत्र भोऽक्षपरिमाणमुच्यताम्\DDn{}’}
\Row{\Mk{mL11.7}{570}{570}{0}{0}So the immense height of the chief mountain ranges and the like are just figures of speech. We should not insist on them. And the \emph{Brahmasiddhānta} says:}{इति\Dn{} तस्मात् कुलपर्वतानां महोत्सेधत्वादिकं गुणवाद एवेति न तत्राभिनिवेशः कार्योऽस्माभिः\Dn{} तथाच ब्रह्मसिद्धान्तेऽपि—}
\VerseQ{The Earth is pictured as 500,000,000 yojanas across for no other reason than to dishearten people who are blind with pride in their little kingdoms, so that they lose their taste for them.}{‘पञ्चाशत्कोटिविस्तीर्णा केवलं कल्पिता मही\Dn{}\\ स्वल्पराज्यमदान्धानां विषादाय विरक्तये\DDn{}’}
\Row{The point of that statement lies quite elsewhere. Besides, as Śrīpati shows, the people who teach the Purāṇas contradict one another, so we can tell from that too that this is not what they are really concerned with:}{इति\Dn{} अन्यत्रैव तस्य तात्पर्यम्\Dn{} किञ्च पौराणिकानां परस्परविरोधादप्यत्र तात्पर्याभावो निर्णेय इति श्रीपतिनापि प्रदर्शितम्—}
\VerseQ{\PrEn{L026}{26}\Mk{mL11.14}{571}{572}{0}{0}Some say that the honored Earth, the bearer of all, is the twin of a mirror’s face. Some say she is like a tortoise’s back, some that she is shaped like a lotus. We take her to be like the flower head of a kadamba, thick with blossoms, for all around she is thick with living things, those that live in the water and those that live on land.}{\PrSa{L026}{26}‘आदर्शोदरसोदरा भगवती विश्वंभरा कीर्तिता\\ कैश्चित् कैश्चन कूर्मपृष्ठसदृशी कैश्चित् सरोजाकृतिः\Dn{}\\ अस्माकं तु कदम्बपुष्पनिचयग्रन्थे समा सम्मता\\ सर्वत्रासुमतां चयेन निचिता तोयस्थलस्थायिनाम्\DDn{}’}
\Row{It is he, too, who shows that the facts about the Earth cannot be accounted for otherwise:}{इति\Dn{} भूविषयान्यथानुपपत्तिरपि तेनैव प्रदर्शिता—}
\VerseQ{The eclipses of the Moon and Sun, rising and setting, the meetings of the planets, the elevation of the horns of the cool-rayed Moon, and the drawing of the shadow: these five checks of the stated circumference rule out both a greater circumference for the Earth and one without end.}{‘चन्द्रादित्यग्रहणमुदयास्तौ युतिश्च ग्रहाणां\\ शृङ्गोन्नामस्तुहिनमहसश्चित्रकर्म प्रभायाः\Dn{}\\ एतैरस्या उदितपरिधेः प्रत्ययैः पञ्चभिश्च\\ प्रत्याख्याता बहुपरिधितानन्तता चेयमुर्व्याः\DDn{}’}
\Row{And he also says that if we suppose the Earth has another support, we are in for a regress without end:}{इति\Dn{} भुव आधारान्तरकल्पनायामनवस्थाप्रसङ्गश्च स्यादिति च स एवाह—}
\VerseQ{Suppose the bearer of the Earth has a body. It needs another bearer, and that one another, and after that still another. There would be no end to them. It is right, then, to give that power to the Earth herself.}{‘धर्ता धरित्र्या यदि हन्त मूर्तस्तस्यापरस्तस्य परस्ततोऽन्यः\Dn{}\\ एवं हि तेषामनवस्थितिः स्यात् ततो हि युक्ता भुव एव शक्तिः\DDn{}’}
\Row{\Mk{mL11.21}{573}{573}{0}{0}Besides, if the Earth depended on another support, it would no longer be the bearer of all. When people speak of the bearer of all, they mean the Earth herself, not Ananta or the elephants of the quarters or anything of the kind.}{इति\Dn{} अपि च आधारान्तरापेक्षायां विश्वंभरात्वमपि हीयेत\Dn{} लोके हि विश्वंभरैव विश्वंभरा, नानन्तदिग्गजादिः\Dn{}}
\Row{\Mk{mL11.24}{574}{575}{0}{0}We can see stars below the pole as they turn toward the east, but that is not the only reason to rule out a towering Meru. He says that it “gives light” to show that we can also know this from the absence of something that ought to be there to be seen. It is a source of light just by being made of gold, gems, and the like. The rays it reflects would make it so exceptionally bright that even we, so far away, could see it. So the fact that we do not see what we ought to be able to see also rules out a Meru 84,000 yojanas high.}{न केवलं ध्रुवादधो नक्षत्राणां प्राचा भ्रमतां दृश्यमानत्वादेव मेरोर्महोच्छ्रितिर्निरस्या\Dn{} प्रत्यक्षप्रतियोग्यभावप्रमाणेन चेति प्रदर्शयितुं प्रभाकरत्वोक्तिः\Dn{} स्वर्णरत्नादिमयत्वादेव प्रभाणामाकर इति दूरादपि रश्मिप्रतिफलनादप्यतिशयेन भास्वरत्वाद् दूरगतैरप्यस्माभिर्दृश्येतेति योग्यत्वानुपलब्ध्या च चतुरशीतिसाहस्रयोजनत्वं मेरोर्निरस्तम्\Dn{}}
\Row{\Mk{mL11.27}{576}{577}{0}{0}There is abundant snow there, and a mountain could run all the way around Meru. That is why he says “the Himavat lies around it.” That rules out Hemakūṭa and the others. For as we travel across the Earth’s surface, we see an eighth of its circumference, and Meru is only that far again beyond it. So there is no room between Himavat and Meru for Hemakūṭa and Niṣadha and the regions between them: the stretch between Himavat and Meru is too short. So it is Himavat itself that surrounds Meru, like a wall around the Nandana grove. “It stands in the middle of the Nandana grove” tells us that we are not rejecting the idea that the top of Meru is the world of the gods or that the Nandana grove lies around it.}{तत्र हिमप्राचुर्यात् समन्ततः पर्वतस्य च संभवाद् हिमवता परिक्षिप्त इत्युक्तम्\Dn{} तेन हेमकूटादीनां निरासः क्रियते\Dn{} यस्माद् भूपरिध्यष्टांशोऽस्माभिः तत्पृष्ठे परिभ्रमद्भिर्दृश्यते, ततोऽपि च तावत्येव च मेरुः\Dn{} तस्माद्धिमवन्मेर्वोरन्तराले हेमकूटनिषधयोस्तदन्तरालखण्डयोश्च न सम्भवः, अल्पविस्तारत्वाद् हिमवन्मेर्वन्तरालस्य\Dn{} ततो नन्दनवनस्य प्राकारायमाणेन हिमवतैव परिक्षिप्तोऽयम्\Dn{} मेरुपृष्ठस्य स्वर्गत्वं तत्परितो नन्दनवनं च नास्माभिः निरस्यते इत्येवमर्थमाह—नन्दनवनस्य मध्य इति\Dn{}}
\HeadD{Where the Purāṇas have authority}
\Row{\PrEn{L027}{27}\Mk{mL11.33}{578}{578}{0}{0}As for the round shape given in the remembered teachings, no other means of knowledge contradicts it. It is only what other means of knowledge contradict that we reject as figurative, not what they leave uncontradicted. Kumārila Bhaṭṭa and Prabhākara take it that since words of praise are meant for something else, they are not authoritative in what they literally say. We do not take that view. Everyone has to agree that when a statement conflicts with another means of knowledge, it is figurative. And the Purāṇas give the orbits in different orders. So when the Purāṇas say something contradicted by another means of knowledge, it forms one sentence with an instruction and is not meant to say anything about the thing itself. There is no conflict between the Purāṇas and the science of the stars.}{\PrSa{L027}{27}वृत्ताकारस्य स्मर्यमाणस्य प्रमाणान्तरविरोधाभावात्\Dn{} यद्यत् प्रमाणान्तरविरुद्धं तत्तदेवास्माभिर्गुणवादतया निरस्यते, न पुनरविरुद्धमपि\Dn{} भट्टकुमारेण प्रभाकरेण चार्थवादानामन्यपरत्वाद् यथाश्रुतार्थे प्रामाण्याभाव एवाङ्गीक्रियते, नैवमस्माभिः\Dn{} प्रमाणान्तरविरुद्धे गुणवादत्वं सर्वैरप्यङ्गीकार्यम्\Dn{} कक्ष्याक्रमश्च पुराणेषु नाना प्रदर्श्यते\Dn{} तस्मात् पुराणेषु प्रमाणान्तरविरुद्धस्य विधिनैकवाक्यत्वादत्र तात्पर्याभावात् पुराणस्य ज्योतिःशास्त्रस्य च न विरोधः\Dn{}}
\Row{\Mk{mL11.39}{579}{580}{0}{0}There is a conflict only if one displaces the other in its own field. They do not take our subject away from us, the shape and size of the Earth and the like, because that is not what they are about. And the contemplation and the like that they teach we do not take away from them either. That is why our master says in the \emph{Goladīpikā}:}{विषयापहार एव हि विरोधः\Dn{} नाप्यस्मद्विषयो भूम्याकारपरिमाणादिस्तैरपह्रियते, अतद्विषयत्वात्तस्य\Dn{} तैरुच्यमान उपासनादिः अस्माभिरपि नापह्रियत इति\Dn{} अत एवोक्तमस्मदाचार्येण गोलदीपिकायाम्—}
\Row{Whatever learned people say without giving a reason may be meant for contemplation.}{‘उपपत्त्या हीनोक्तिर्विदुषां सर्वाप्युपासनार्था स्यात्\Dn{}’ इति\DDn\,११\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL12}{12. The two poles}{Verse 12}{The two poles}{आर्या १२}{मेरुवडवामुखे}
\Row{Now he gives the reasoning for the longitude correction in three verses, beginning “The world of the gods and Meru”:}{अथ देशान्तरयुक्तिं प्रदर्शयति त्रिभिः पद्यैः स्वर्मेरू स्थलमध्य इत्यादिभिः—}
\VerseA{\Lat{svarmerū sthalamadhye narako baḍavāmukhaṃ ca jalamadhye\\\relax amaramarā manyante parasparam adhaḥsthitā niyatam}\Mk{mL12.2}{581}{583}{0}{0}The world of the gods and Meru are in the middle of the land, the world below and the Mare’s Mouth are in the middle of the water. Those who do not die and those who do each think, always, that the others are below them.}{स्वर्मेरू स्थलमध्ये नरको बडवामुखं च जलमध्ये\Dn{}\\ अमरमरा मन्यन्ते परस्परमधःस्थिता नियतम्\DDn\,१२\DDn{}}
\Row{First, there is no longitude correction to make for the world of the gods or the world below, because sunrise and sunset occur there only at the end and the midpoint of the year. So there the count of solar years serves also as the count of days elapsed, since the two places are half a circle apart.}{इति\Dn{} तत्र तावत् स्वर्नरकयोर्न देशान्तरकर्म कर्तव्यं, यतस्तत्र संवत्सरान्तमध्ययोरेवोदयास्तमयौ\Dn{} ततः सौराब्दगण एव तत्राहर्गणश्च, तयोः परस्परं मण्डलार्धान्तरितत्वात्\Dn{}}
\Row{\Mk{mL12.6}{584}{584}{0}{0}The gods in their world and the asuras in the world below really are below each other, because the upward direction starts at the very center of the solid Earth. Although both are just as much above, it is quite right for each, from where they stand, to see the others as below and themselves as above. In fact, though, both are on the same level, precisely because the direction across the Earth runs in a circle. That is why, as we travel over the Earth’s surface, our path seems to run straight across even though it curves in a circle.}{स्वःस्थाः सुरा नरकस्था असुराश्च परस्परमध एव स्थिताः, घनभूमध्यादेवोर्ध्वदिशः प्रवृत्तेः\Dn{} यद्यपि तयोरूर्ध्वत्वं सममेव तथापि परस्परप्रतीत्यनुसारेण परस्परमधःस्थितत्वं स्वयमूर्ध्वस्थितत्वं च युज्यत एव\Dn{} वस्तुतस्तु समतिर्यग्गतत्वमेवोभयेषां वृत्ताकारत्वादेव तिर्यग्दिशश्च\Dn{} अत एव भूपृष्ठे परिभ्रमतां च वृत्ताकारत्वे ऽपि पथः समतिरश्चीनतैव प्रतिभाति\DDn\,१२\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL13}{13. Sunrise in four cities}{Verse 13}{Sunrise in four cities}{आर्या १३}{उदयास्तमयमध्याह्नार्धरात्राणि}
\Row{\PrEn{L028}{28}In just the same way, anyone half a circle apart will see the people on the other side as below them. Day and night will also be reversed at the two places. He says:}{\PrSa{L028}{28}एवमेवान्येषामपि मण्डलार्धान्तरितानां मिथोऽधोगतत्वप्रतीतिः स्यात्\Dn{} तत्रोभयत्रापि दिननिशोर्व्यत्यासश्च स्यादित्याह—}
\VerseA{\Lat{udayo yo laṅkāyāṃ so 'stamayaḥ savitur eva siddhapure\\\relax madhyāhno yavakoṭyāṃ romakaviṣaye 'rdharātraḥ syāt}\Mk{mL13.3}{585}{586}{0}{0}When the Sun rises at Laṅkā, it sets at Siddhapura. It is noon then at Yavakoṭi, and midnight in the land of Romaka.}{उदयो यो लङ्कायां सोऽस्तमयः सवितुरेव सिद्धपुरे\Dn{}\\ मध्याह्नो यवकोट्यां रोमकविषयेऽर्धरात्रः स्यात्\DDn\,१३\DDn{}}
\Row{The time of sunrise at Laṅkā is the time of sunset at Siddhapura. So it also follows that noon at Laṅkā is midnight at Siddhapura. Thus day and night are completely interchanged at the two places, just as they are for the gods and the asuras. When the Sun rises at Laṅkā or sets at Siddhapura, it is noon at Yavakoṭi and midnight in the land of Romaka.}{इति\Dn{} यो लङ्कायामुदयकालः स एव सिद्धपुरे सवितुरस्तमयकालः, अत एव लङ्कायां मध्याह्नः सिद्धपुरेऽर्धरात्र इति च सिद्धम्\Dn{} एवमुभयेषां दिनस्य निशायाश्च कार्त्स्न्येन व्यत्यासः स्यात् , यथा देवानामसुराणां च\Dn{} यो लङ्कायामुदयः सिद्धपुरेऽस्तमयो वा स एव यवकोट्यां मध्याह्नः, रोमकविषयेऽर्धरात्रश्च स्यात्\Dn{}}
\Row{\Mk{mL13.8}{587}{587}{0}{0}So he has shown six places on the Earth’s surface separated by quarters of the Earth’s circumference. Of the four places he has shown on the equator, take the one nearest your own place. From the yojanas between it and your own place, you can work out the difference of longitude wherever you are. This also explains why the system that starts at sunrise is based at Laṅkā, the one that starts at sunset at Siddhapura, and so on.}{एवमेते भूपृष्ठगताः षट् प्रदेशाः भूपरिधिपादान्तरिताः प्रदर्शिताः\Dn{} तत्र ये निरक्षदेशगताश्चत्वारः प्रदर्शिताः, तेषु यः स्वदेशसमीपगतस्तस्य स्वदेशस्य चान्तरालगतैर्योजनैस्तत्र तत्र देशान्तरं ज्ञेयम्\Dn{} तत्र लङ्कायामौदयिकः सिद्धान्तः, सिद्धपुरे आस्तमयिकः सिद्धान्त इत्यादिकमप्यनेनैव सिद्धम्\DDn\,१३\DDn{}}
\ifSan\else\par\needspace{239pt}\fi
\HeadC{pL14}{14. La\9036\105k\81\001 and Ujjayin\81\053}{Verse 14}{Laṅkā and Ujjayinī}{आर्या १४}{लङ्कोज्जयिन्यौ}
\Row{We, though, need to show the difference of longitude for observers in the various parts of Bhārata alone, because it is only there that human beings live. The science is meant for human beings. So it gives the line between Laṅkā and Meru itself as the reference for the longitude difference:}{अस्माभिः पुनः भारतवर्ष एव तत्र तत्र द्रष्ट्रनुरूपं देशान्तरं प्रदर्शनीयं, यतस्तत्रैव मनुष्याः सन्ति\Dn{} मनुष्याधिकारं च शास्त्रमिति लङ्कामेर्वन्तरालगतैव रेखा देशान्तरावधित्वेन प्रदर्श्यते—}
\VerseA{\Lat{sthalajalamadhyāl laṅkā bhūkakṣyāyā bhavec caturbhāge}Laṅkā lies a quarter of the Earth’s circumference away from the middle of the land and from the middle of the water.}{स्थलजलमध्याल्लङ्का भूकक्ष्याया भवेच्चतुर्भागे\Dn{}}
\Row{He is saying that Laṅkā lies a quarter of the Earth’s circumference from the middle of the land and from the middle of the water. That follows from the reasoning just given, so he is simply restating it. But we cannot get to Laṅkā, so he has to give some place on that line in Bhārata itself. In the second half of the verse he gives the well-known city of Ujjayinī:}{इति\Dn{} अनेन स्थलमध्याज्जलमध्याच्च भूकक्ष्यायाश्चतुर्भागे हि लङ्का इति\Dn{} एतदुक्तन्यायेनैव सिद्धमिति, तदनूद्य लङ्काया अस्माभिः प्राप्तुमशक्यत्वात् तद्रेखागतो भारत एव वर्षे यः कश्चित्प्रदेशः प्रदर्श्य इति, प्रसिद्धं तद्गतमुज्जयिन्याख्यं नगरमुत्तरार्धेन प्रदर्श्यते—}
\VerseA{\Lat{ujjayinī laṅkāyāḥ pañcadaśāṃśe samottarataḥ}\Mk{mL14.7}{588}{588}{0}{0}Ujjayinī lies due north of Laṅkā, at a fifteenth.}{उज्जयिनी लङ्कायाः पञ्चदशांशे समोत्तरतः\DDn\,१४\DDn{}}
\Row{\PrEn{L029}{29}\Mk{mL14.8}{589}{589}{153}{153}The city called Ujjayinī lies due north of Laṅkā. But how far is it from Laṅkā? “At a fifteenth,” he says. “Of the Earth’s circumference” is understood here as well. The city lies on the very line between Laṅkā and Meru, a fifteenth of the Earth’s circumference from Laṅkā. Since it lies on the reference meridian, sunrise for people east or west of it comes earlier or later in proportion to how far away they live. To get the position at their own sunrise, use the rule of three with that time difference. Subtract the result in the east and add it in the west to the mean or true position calculated from the number of days elapsed. That is the idea.}{इति\Dn{} उज्जयिनी नाम नगरी लङ्कायाः समोत्तरत एव वर्तते\Dn{} सा च लङ्कातः कियद्दूर इत्याकाङ्क्षायामाह—पञ्चदशांश इति\Dn{} भूकक्ष्याया इत्यत्राप्यनुवर्तनीयम्\Dn{} \PrSa{L029}{29}लङ्कामेर्वन्तरालरेखायामेव लङ्कातः प्रभृति भूकक्ष्यापञ्चदशांशे सा नगरी\Dn{} ततस्तस्याः समरेखागतत्वात् तत्पूर्वापरदेशवर्तिनां ततः स्वदेशविप्रकर्षानुरूपं प्राक् पश्चाच्चोदयस्यापि विप्रकर्षात् स्वस्वोदयकालभवत्वायाहर्गणानीतमध्यमे स्फुटे वा तदन्तरालकालेन त्रैराशिकानीतं फलम् , ऋणं, धनं च कार्यमित्यभिप्रायः\Dn{}}
\Row{\Mk{mL14.14}{590}{590}{0}{0}Some read “at a quarter of that.” On that reading, “that” refers to a quarter of the Earth’s circumference. A quarter of a quarter is a sixteenth, so the two readings do give different meanings. And the facts cannot have it both ways. So only one reading can be the better one. To decide which is right, you have to use the equinoctial shadow at Ujjayinī itself. Other treatises too give the region called Avanti as a fifteenth of the Earth’s circumference from Laṅkā. For the honored son of Jiṣṇu says:}{तच्चतुरंश इति केचित् पठन्ति\Dn{} तत्पक्षे तच्छब्देन भूकक्ष्याचतुर्भागः परामृश्यते\Dn{} चतुर्भागस्य च चतुर्भागः पुनः षोडशांश एव, इत्युभयोरर्थविशेषः स्यादेव\Dn{} न वस्तुनि विकल्पश्च युज्यते\Dn{} तस्मादेक एव साधीयान् पाठः, तत्र कतरस्य साधुत्वमित्येतदुज्जयिनीगतया विषुवच्छाययैव निर्णेयम्\Dn{} अवन्त्याख्यजनपदस्य लङ्कातो भूकक्ष्यापञ्चदशांशान्तरितत्वं शास्त्रान्तरेष्वपि प्रसिद्धम्\Dn{} यतः श्रीजैष्णव एवमाह—}
\VerseQ{Avanti is north of Laṅkā by a fifteenth of the Earth’s circumference. \Src{\emph{Brāhmasphuṭasiddhānta} 21.9}}{‘लङ्कोत्तरतोऽवन्ती भूपरिधेः पञ्चदशभागे\DDn{}’}
\Row{Varāhamihira, who was from Avanti, says the same:}{इति\Dn{} आवन्तिको वराहमिहिरश्च तथैवाह—}
\VerseQ{At the end of Gemini the Sun goes around high above the Earth’s circle for the gods, 24 degrees clear of it. In Avanti it is then directly overhead. \Src{\emph{Pañcasiddhāntikā} 13.10}}{‘मिथुनान्ते च कुवृत्तादंशचतुर्विंशतिं विहायोच्चैः\Dn{}\\ भ्रमति हि रविरमराणां समोपरिष्टात् तदावन्त्याम्\DDn{}’}
\Row{So he gives 24 degrees as the geographical latitude there. And it is a fifteenth of a circle that comes to 24 degrees, not a sixteenth, since the whole circle has 360 degrees. 24 degrees is exactly a fifteenth of 360. So “at a fifteenth” is the better reading.}{इति\Dn{} इति तद्गताक्षस्य चतुर्विंशतिभागत्वप्रदर्शनात्\Dn{} वृत्तपञ्चदशांश एव हि चतुर्विंशतिभागात्मकः न षोडशांशः ; यतः कृत्स्नेऽपि मण्डले षष्ट्युत्तरशतत्रयसङ्ख्याभागाः\Dn{} चतुर्विंशतिभागश्च षष्ट्युत्तरशतत्रयस्य पञ्चदशांश एव\Dn{} तस्मात् पञ्चदशांश इत्ययमेव पाठः साधीयान्\Dn{}}
\HeadD{Which latitude fits Ujjayinī?}
\Row{Or consider this: the region is extensive and the latitude varies from place to place, so it could very well be 24 degrees somewhere in it. Only people there can decide whether it is that at Ujjayinī itself. Varāhamihira gave 24 degrees with reference to his own village. The son of Jiṣṇu followed him in this, and Ujjayinī lies to the south of that village. So it is quite possible that the latitude there is only 22\,\Fr{1}{2} degrees. In that case the other reading is better, because what is given here is the latitude of Ujjayinī itself.}{यद्वा जनपदस्य विस्तीर्णत्वादक्षस्य च प्रतिदेशं भेदादक्षचापस्य चतुर्विंशतिसङ्ख्यात्वमपि क्वचित् सम्भवत्येव\Dn{} तच्चोज्जयिन्यां वा नवेति तत्रस्थैरेव निर्णेतुं शक्यम्\Dn{} तत्र वराहमिहिरेण स्वग्रामापेक्षयैव चतुर्विंशतिभागत्वं प्रदर्शितम्\Dn{} तदनुसारेणैव जिष्णुनन्दनेनापि ततो दक्षिणत एव चोज्जयिनी\Dn{} तत्र च सार्धद्वाविंशतिरेवाक्षभागा इति च सम्भाव्यम्\Dn{} तर्हि स एव पाठः साधीयान् यतोऽत्रोज्जयिन्यामेवाक्षः प्रदर्श्यते\Dn{}}
\Row{\PrEn{L030}{30}\Mk{mL14.36}{591}{591}{0}{0}The reference meridian is a very fine line. Just naming the region it passes through would leave the question open. Where in the region does the reference meridian run? That is why he names a city on it instead. So in “the east-west distance from the true north-south line of Avanti” and the like, it is Ujjayinī that is meant as lying on the reference meridian. That is why one reads in the \emph{Vijayā}, the commentary on the \emph{Ajitā}, where it explains what Kumārila’s Vārttika says to establish the authority of the Purāṇas: “All the calculations give the expected results only at Ujjayinī,” and so on. There too it does not say “give the expected results only at Laṅkā.” The point is to name a particular place that we can actually get to.}{समरेखापि सूक्ष्मैव इति तद्गतस्य जनपदमात्रस्यैव प्रदर्शने संशय एव स्यात्\Dn{} तत्रापि क्वगता समरेखेति\Dn{} \PrSa{L030}{30}तन्मा भूदिति तद्गता नगर्येव प्रदर्शिता\Dn{} तस्मादवन्तिसमयाम्योत्तररेखा पूर्वापराध्वनेत्यादावप्युज्जयिन्येव समरेखागतत्वेन विवक्षिता\Dn{} अत एवाहाजिताव्याख्यायां विजयाख्यायां पुराणप्रामाण्यप्रदर्शनपरवार्तिकव्याख्याने—‘गणितं सर्वं यथासिद्धम् उज्जयिन्यामेवे’त्यादि\Dn{} तत्रापि यथासिद्धं लङ्कायामेवेति नोच्यते\Dn{} तच्चास्माभिः प्राप्य एव यः कश्चिद्देशविशेषो वक्तव्य इति\Dn{}}
\Row{\Mk{mL14.43}{592}{592}{0}{0}Bhāskara, Śrīpati, and others, though, give many cities that lie on the reference meridian. Of the cities and other places on that line, take the one nearest you and find its latitude and your own. Find the times when the Moon darkens and reappears there, and when it darkens and so on at your own place. From that you can work out the time difference due to longitude. I will show how to find it when I explain the verse on testing. For the difference of longitude has to be found by testing, and the reasoning for finding it is part of the reasoning for that test.}{भास्करश्रीपत्यादिभिः पुनर्बहूनि समरेखागतानि नगराणि प्रदर्शितानि\Dn{} तेषु समरेखानगरादिषु मध्ये यत् स्वदेशसमीपगं तद्देशाक्षं स्वदेशाक्षं च ज्ञात्वा तद्देशगं चन्द्रनिमीलनोन्मीलनकालं स्वदेशभवचन्द्रनिमीलनादिकालं च ज्ञात्वा देशान्तरकालोऽवगन्तव्यः\Dn{} तदवगमनप्रकारं च परीक्षासूत्रव्याख्यान एव प्रदर्शयिष्यामः\Dn{} देशान्तरस्य परीक्ष्यैवावगन्तव्यत्वात् , परीक्षायुक्त्यन्तर्भूतत्वात् तद्युक्तेश्च\DDn\,१४\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL15}{15. How much of the sky is seen}{Verse 15}{How much of the sky is seen}{आर्या १५}{भगोलदृश्यार्धम्}
\Row{Even on the reference meridian, the observer stands on the Earth’s surface, and parallax in longitude makes a difference to the rising and setting of the Sun and the other planets. That calls for a correction of its own. To show it, he says:}{समरेखायामपि भूपृष्ठगतत्वाद् द्रष्टुः सूर्यादीनामुदयस्यास्तमयस्य च लम्बनवशाद् भेदात् तन्निमित्तोऽपि यः कश्चित् संस्कारः कार्य एवेति तत्प्रदर्शनायाह—}
\VerseA{\Lat{bhūvyāsārdhenonaṃ dṛśyaṃ deśāt samād bhagolārdham\\\relax ardhaṃ bhūmicchannaṃ bhūvyāsārdhādhikaṃ caiva}From level ground, half of the sphere of the stars is seen, less the radius of the Earth. The other half is hidden by the Earth, and it is larger by the radius of the Earth.}{भूव्यासार्धेनोनं दृश्यं देशात् समाद् भगोलार्धम्\Dn{}\\ अर्धं भूमिच्छन्नं भूव्यासार्धाधिकं चैव\DDn\,१५\DDn{}}
\Row{Even an observer looking from a level place on the Earth’s surface cannot see the whole half of the sphere of the stars above them. How much, then, can be seen? Only that half less the Earth’s radius. What is hidden by the Earth is the lower half increased by the Earth’s radius. So for any given observer a body becomes visible only when it has climbed from the level of the Earth’s side by a distance equal to the Earth’s radius. The Earth’s radius in yojanas is the same for all the orbits. But the time it takes to turn through that distance differs.}{इति\Dn{} समीकृतं भूपृष्ठप्रदेशमधिष्ठाय प्रेक्षमाणेनापि द्रष्ट्रा स्वोर्ध्वगं भगोलार्धं कार्त्स्न्येन न दृश्यम्\Dn{} तर्हि कियद्दृश्यम्\Dn{} भूव्यासार्धेनोनमेव दृश्यम्\Dn{} अधोऽर्धं भूव्यासार्धेनाधिकं भूमिच्छन्नमेव\Dn{} अतस्तस्य तस्य द्रष्टुः भूपार्श्वप्रदेशादुपरि भूव्यासार्धतुल्यं प्रदेशं गत्वैव तद् दृश्यत्वं प्राप्नोति\Dn{} भूव्यासार्धयोजनस्य सर्वकक्ष्यासु साम्यात्\Dn{} तद्भ्रमणकालो भिन्नपरिमाणः\Dn{}}
\Row{\PrEn{L031}{31}\Mk{mL15.11}{0}{0}{154}{154}To find that time, first find the Sine of the altitude at half-rising or half-setting on the sphere of the observer, taking the altitude above the side of the sphere of the stars. Multiply the Earth’s radius by the Radius and divide by the true radius in yojanas. Then to find the time in breaths, work backward through the procedure for finding the Sine of the altitude that I will give later. Add the motion in that time at rising. Subtract it at setting. For the Sun it comes to just 4 breaths. So for planets calculated at sunrise, take the true or mean motion for those 4 breaths, add it at rising, and subtract it at setting. That is the amount of motion that goes into when the Sun rises or sets. For retrograde motion it is the other way around.}{तदानयनाय दृग्गोलार्धोदयार्धास्तमयकालजो भगोलपार्श्वाद् उन्नामात्मकः शङ्कुः प्रथममानेयः\Dn{} स च भूव्यासार्धात् त्रिज्याघ्नात् स्फुटयोजनव्यासार्धाप्त एव\Dn{} \PrSa{L031}{31}ततो वक्ष्यमाणशङ्क्वानयनविपरीतकर्मणा तदसवश्च साध्याः\Dn{} तद्गतिरुदये योज्या\Dn{} अस्तमये शोध्या च\Dn{} तत्र सूर्यस्य चत्वार एवासवः स्युः\Dn{} ततः सूर्योदये गण्यमानानां ग्रहाणां प्राणचतुष्कसम्बन्धिनी स्फुटगतिर्मध्यमगतिर्वा उदये धनं कार्यं, ऋणं चास्तमये, तावद् भुक्त्वोदेति, तावद् भुक्त्वास्तमेतीति\Dn{} व्यस्तं च वक्रगतौ\Dn{}}
\Row{If you calculate the planets for moonrise and the Moon is at perigee, you may get as much as 10 vināḍikās, because its orbit is very small and the number of breaths in its own day and night is large. The Moon’s own motion in that time comes to more than 2 minutes of arc. So the difference it makes to the Moon’s true position at moonrise is only 2 minutes, and it is left out simply because it is so small. Even so, anyone who wants to be exact should make this correction. That is the idea.}{यदि चन्द्रोदयकाले ग्रहा गण्यन्ते तदा चन्द्रस्य नीचगतत्वे कक्ष्याया अत्यल्पत्वात् स्वाहोरात्रासुपिण्डस्य महत्त्वाच्च दश विनाडिका अपि लभ्येरन्\Dn{} तत्कालसम्बन्धिनी स्वगतिर्लिप्ताद्वयादप्यधिका\Dn{} एवं चन्द्रोदयकालजस्य चन्द्रस्फुटस्यानयने लिप्ताद्वयमेवान्तरम् इत्यल्पत्वादेवोपेक्ष्यते\Dn{} तथापि सूक्ष्मदर्शिभिः कार्य एवायं संस्कार इत्यभिप्रायः\DDn\,१५\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL16}{16. The sky at the poles}{Verse 16}{The sky at the poles}{आर्या १६}{मेरुवडवामुखयोर्भगोलभ्रमणम्}
\Row{In two āryā verses, beginning “The gods,” he shows how even the visible half of the sphere of the stars differs from place to place:}{दृश्यस्यापि भगोलार्धस्य देशवशाद् भेदमाह देवाः पश्यन्तीत्यार्याद्वयेन—}
\VerseA{\Lat{devāḥ paśyanti bhagolārdham udaṅmerusaṃsthitāḥ savyam\\\relax apasavyagaṃ tathārdhaṃ dakṣiṇabaḍavāmukhe pretāḥ}\Mk{mL16.2}{593}{593}{0}{0}The gods, who live on Meru, see the northern half of the sphere of the stars going around from left to right. The departed, at the southern Mare’s Mouth, see the other half going around from right to left.}{देवाः पश्यन्ति भगोलार्धमुदङ्मेरुसंस्थिताः सव्यम्\Dn{}\\ अपसव्यगं तथार्धं दक्षिणबडवामुखे प्रेताः\DDn\,१६\DDn{}}
\Row{The gods see the northern half of the sphere of the stars turning from left to right because they are on Meru and the pole is directly overhead. “The departed, at the southern Mare’s Mouth”: the departed see the southern half turning from right to left.}{इति\Dn{} देवाः उदग्गतं भगोलार्धं सव्यं भ्रमत् पश्यन्ति ; तेषां मेरुस्थत्वाद् ध्रुवस्य च समोपरिगतत्वाद्\Dn{} दक्षिणबडवामुखे प्रेताः, प्रेतास्तु दक्षिणमर्धं अपसव्यगं भ्रमच्च पश्यन्ति\Dn{}}
\Row{The gods always see the heavenly bodies in the northern half going around. Those bodies never set there. They never see the bodies in the southern half. Those bodies never rise there. The departed, for their part, always see the bodies in the southern half going around. They do not see the ones in the northern half. Even so, both places still have their division into day and night.}{उदगर्धगतानि ज्योतींषि च देवाः सर्वदैव भ्रमन्ति पश्यन्ति\Dn{} न कदाचिदपि तत्र तेषामस्तमयः\Dn{} दक्षिणार्धगतानि कदाचिदपि न पश्यन्ति ; न कदाचिदपि तत्र तेषामुदयः\Dn{} प्रेताश्च दक्षिणार्धगतानि सदैव भ्रमन्ति पश्यन्ति\Dn{} नोदगर्धगतानि\Dn{} तथापि तयोरपि दिनरात्रिविभागः स्यादेव\DDn\,१६\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL17}{17. Day and night at the poles and on the Moon}{Verse 17}{Day and night at the poles and on the Moon}{आर्या १७}{देवासुरपितृनराणां दिनानि}
\Row{Since the ecliptic is tilted, the Sun goes into each half in turn as it goes around on it. He says:}{यतोऽपक्रममण्डलस्य तिर्यक्त्वात् तत्र भ्रमन्नर्कः पर्यायेणोभयार्धं गच्छतीत्याह—}
\VerseA{\Lat{ravivarṣārdhaṃ devāḥ paśyanty uditaṃ raviṃ tathā pretāḥ\\\relax śaśimāsārdhaṃ pitaraḥ śaśigāḥ, kudinārdham iha manujāḥ}\Mk{mL17.2}{594}{594}{0}{0}The gods see the Sun up for half a solar year, and so do the departed. The ancestors, who live on the Moon, see it for half a lunar month, and people here for half a civil day.}{रविवर्षार्धं देवाः पश्यन्त्युदितं रविं तथा प्रेताः\Dn{}\\ शशिमासार्धं पितरः शशिगाः, कुदिनार्धमिह मनुजाः\DDn\,१७\DDn{}}
\Row{\PrEn{L032}{32}At the equinox neither group can see the center of the Sun’s disk, because only the upper half less the Earth’s radius is visible at either place. In the same way, the ancestors see the Sun up for half a lunar month. That is because they live on the Moon’s sphere. Just so, people here on Earth see the Sun up for half a civil day of the Earth.}{\PrSa{L032}{32}इति\Dn{} तत्रोभयत्रापि विषुवति रविबिम्बमध्यप्रदेश उभयैरपि न दृश्यः ; भूव्यासार्धोनस्यैवोर्ध्वार्धस्य दृश्यत्वात्\Dn{} एवं पितरश्च शशिमासार्धमुदितं रविं पश्यन्ति\Dn{} तेषां शशिमण्डलगतत्वात्\Dn{} एवमेवेहापि भूमिसावनदिनार्धं मनुजा उदितं रविं पश्यन्ति\Dn{}}
\Row{So it is one and the same Sun that divides day from night everywhere in the world. In every case the Sun, though shining, cannot be seen when the body they live on hides it from them. So on any of these bodies there is always a place where it is sunrise, sunset, noon, midnight, or any other such time. On each of them it is always twilight where the half that faces the Sun meets the other half; it is day in the lit half and night in the other half. As the Sun goes around, the two halves go around and the boundary between them turns with them, giving sunrise and sunset from moment to moment at different places. That is why the longitude correction, too, differs from place to place.}{इत्येकेनैवादित्येन जगति सर्वत्रापि दिनरात्रिविभागः\Dn{} तेषां सर्वेषां स्वाधारेण तिरोधानादेव भास्वतोऽप्यदृश्यत्वम्\Dn{} एवं तत्तदाधारे उदयास्तमयमध्यन्दिनार्धरात्रादयः कालविशेषाः सदा स्युस्तत्तत्प्रदेशापेक्षया\Dn{} तस्मात् सर्वत्र तत्तदाधारे सूर्याभिमुखस्यार्धस्येतरार्धस्य च सन्धौ सर्वदा सन्ध्यैव, प्रकाशमानेऽर्धे दिवा इतरदर्धे नक्तं चेति\Dn{} तयोरर्धयोरपि रविभ्रमणवशाद् भ्रमतोस्तत्सन्धिभागस्यापि तदनुरूपं भ्रमणवशात् प्रतिक्षणं प्रदेशान्तरेषूदयास्तमयौ करोतीति तद्वशाद्देशान्तरसंस्कारोऽपि प्रतिदेशं भिन्नः\DDn\,१७\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pL18}{18. The circles of the observer}{Verse 18}{The circles of the observer}{आर्या १८}{पूर्वापरदक्षिणोत्तरक्षितिजानि}
\Row{Now that he has shown why we make the correction for longitude, he shows how to put the sphere together, in five āryā verses, to prove the correction for the ascensional difference:}{एवं देशान्तरसंस्कारहेतुं प्रदर्श्य चरसंस्कारोपपत्तिप्रदर्शनाय गोलबन्धं प्रदर्शयति पञ्चभिरार्याभिः—}
\VerseA{\Lat{pūrvāparam adhaūrdhvaṃ maṇḍalam atha dakṣiṇottaraṃ caiva\\\relax kṣitijaṃ samapārśvasthaṃ bhānāṃ yatrodayāstamayau}One circle runs east and west, down and up, and one runs south and north. The horizon lies level at the sides, where the stars rise and set.}{पूर्वापरमध ऊर्ध्वं मण्डलमथ दक्षिणोत्तरं चैव\Dn{}\\ क्षितिजं समपार्श्वस्थं भानां यत्रोदयास्तमयौ\DDn\,१८\DDn{}}
\Row{\Mk{mL18.3}{595}{595}{0}{0}The circle that runs east and west, down and up, is called the prime vertical. The circle that runs south and north is simply called the meridian. It, too, is meant to run down and up. It divides the eastern and western halves and gives us the reckoning of descent and elevation. The horizon “lies level at the sides”: it is the circle that lies level at the sides of the Earth. It, too, is different for each observer, since the side of the Earth itself differs with the observer. Where “the stars rise and set,” they rise in the eastern half of the horizon and set in the western half.}{इति\Dn{} तत्र पूर्वापरमध ऊर्ध्वं यन्मण्डलं तत्सममण्डलमित्याख्यायते\Dn{} दक्षिणोत्तरमण्डलस्य दक्षिणोत्तरमित्येवाख्या\Dn{} तस्याप्यध ऊर्ध्वत्वं विवक्षितम्\Dn{} तद्वशात् पूर्वापरकपालविभागः ; नतोन्नतविभागश्च\Dn{} क्षितिजं समपार्श्वस्थं क्षितेः समपार्श्वगतं मण्डलं तदपि प्रतिद्रष्टृ भिन्नम्\Dn{} भूपार्श्वस्यापि द्रष्टृवशाद् भेदात्\Dn{} यत्र भानामुदयास्तमयौ स्तः तत्रापि क्षितिजप्रागर्धे उदयः, प्रत्यगर्धेऽस्तमयश्च\Dn{}}
\Row{But he said that what we can see falls short by the radius of the Earth. How, then, can the stars rise right at its side? Surely they too must rise and set at a distance of one Earth radius above the horizon. There is nothing wrong with that. For someone standing on the ground, the orbit of the stars is visible right down to the horizon.}{ननूक्तं भूव्यासार्धेनोनं दृश्यमिति, तत्कथं भानां पार्श्व एवोदयः\Dn{} क्षितिजादूर्ध्वं भूव्यासार्धान्तरित एव हि तेषामप्युदयास्तमयाभ्यां भाव्यम्\Dn{} नैष दोषः\Dn{} भूतले तिष्ठतः पुरुषस्य भकक्ष्यायां क्षितिजान्तं दृश्यत्वात्\Dn{}}
\HeadD{How far the eye can see}
\Row{\PrEn{L033}{33}How can the whole upper half of the orbit of the stars be visible? Stretch a string from the eye of a man standing on level ground so that it just touches the Earth’s circumference. It does not touch the tip of the radius at the side, since the string does not run straight across from the observer. Where, then, does it touch the Earth’s circumference? Swing a radius a man’s height longer than the radius of the Earth. The circle it traces is larger than the Earth’s circle, since its circumference passes through the observer’s eye. Its Sine is the stretch from the point where the string touches the Earth’s circumference to the observer’s eye. The arrow is a man’s height less two or three fingerbreadths, since it leaves out the part above his eyes.}{कथं नक्षत्रकक्ष्यायामूर्ध्वार्धस्य कृत्स्नस्यापि दृश्यत्वम्\Dn{} \PrSa{L033}{33}समीकृते भूतले तिष्ठतः पुरुषस्य चक्षुर्गोलकात् प्रभृति भूपरिधिस्पृष्टं प्रसार्यमाणं सूत्रं तत्पार्श्वगतं व्यासार्धाग्रं न स्पृशति तस्य द्रष्ट्रपेक्षया समतिरश्चीनत्वाभावात्\Dn{} क्व तर्हि तत्सूत्रं भूपरिधिं स्पृशति\Dn{} भूव्यासार्धात् पुरुषमात्राधिकेन व्यासार्धेन भ्राम्यमाणे यद्वृत्तमुत्पद्यते तद् भूवृत्तादधिकं, द्रष्टृचक्षुर्गतपरिधिगत्वात्\Dn{} तद्गतार्धज्या हि तत्सूत्रभूपरिधिसंयोगाद् द्रष्टृदृगन्तःप्रदेशः\Dn{} तच्छरश्च द्वित्राङ्गुलोनं पुरुषप्रमाणं दृष्ट्यूर्ध्वांशेनोनत्वात्\Dn{}}
\Row{\Mk{mL18.21}{596}{596}{0}{0}In this circle too, find the Sine by the rule that “the product of the arrows of the two arcs is the square of the half-chord.” We are told that “a yojana is 8,000 man-heights.” So multiply the yojanas by 8,000 to express them in man-heights. Multiplying those parts by the arrow makes the number only slightly smaller, because the part of the man’s height below the eyes is only slightly less than his full height. The square root of that product is the Sine. In the triangle with that stretch of string for its hypotenuse, the base, too, is just short of twice a man’s height.}{तत्रापि वृत्ते ‘शरसंवर्गोऽर्धज्यावर्ग’ इत्यनेन तदर्धज्यानेया\Dn{} ‘नृषि योजन’मित्युक्तत्वात्\Dn{} योजनानामष्टसहस्रगुणनेनांशीकृतानां पुरुषप्रमाणत्वात् शरगुणितानां तेषाम् ईषन्न्यूनत्वमेव स्यात्\Dn{} पुरुषप्रमाणादीषन्न्यूनत्वाद् दृष्ट्यधोगतभागस्य\Dn{} तन्मूलतुल्या हि तदर्धज्या\Dn{} कर्णाकारे तत्सूत्रे तावतोंऽशस्य भुजापि द्विगुणपुरुषप्रमाणाद् ईषन्न्यूनैव\Dn{}}
\Row{\Mk{mL18.27}{597}{597}{155}{155}Now there is also a chord on the globe of the Earth, from the spot where the observer stands to the point on the circumference touched by the line of sight. That chord, too, goes that far down from the ground. So the drop from the eye to the point where the string touches the Earth’s circumference is the sum of the two arrows. With the Sine on the Earth as the upright, then, we get a drop just short of twice a man’s height as the base for the slanting string. What drop, then, do we get for the number of man-heights in the radius of the stars’ orbit? It comes out roughly equal to the radius of the Earth, not less than that but a little more. That is why the stars rise and set right at the horizon.}{ज्या च पुनः भूगोले द्रष्ट्रधिष्ठितात् प्रदेशात् प्रभृति दृक्सूत्रस्पृक्परिध्यन्ता ज्या\Dn{} भूतलादपि तावदधोगता हि सा ज्या\Dn{} तस्मात् तच्छरद्वययोगतुल्यं हि दृग्गोलात् भूपरिधिस्पृष्टस्याधोगमनम्\Dn{} तस्मात् भूगतार्धज्यात्मिकया कोट्या ईषन्न्यूनं द्विगुणितपुरुषप्रमाणं कर्णसूत्रस्य भुजात्मकमधोगमनं लभ्यते\Dn{} तदा भकक्ष्याव्यासार्धगतपुरुषप्रमाणैः कियदिति ? लब्धं तदधोगमनं प्रायशो भूव्यासार्धतुल्यं ; न तु ततो न्यूनं ; ईषदधिकमेव स्यात्\Dn{} तस्माद् भानां तत्रैवोदयास्तमयौ\Dn{}}
\Row{\Mk{mL18.33}{598}{598}{0}{0}Likewise, the ascendant equals the true position of the Sun just when the Sun reaches the horizon, not when it actually rises. At moonrise, on the other hand, the ascendant is considerably ahead of the Moon’s true position, and at moonset the descendant is behind by just as much. Because the Moon is so close to the Earth, the time we can see it is shorter and the time we cannot see it is longer. The ascendant, too, must be worked out from the horizon, using just the breaths that have elapsed in the day. So “the stars” hints that both the signs from Aries onward and the stars rise at the horizon itself.}{एवं लग्नमपि भानुस्फुटतुल्यं भानोः क्षितिजप्राप्तिसमय एव, न पुनस्तदुदये\Dn{} चन्द्रोदये पुनश्चन्द्रस्फुटाल्लग्नस्याधिक्यं महदेव अस्तमयेऽस्तलग्नस्य न्यूनत्वमपि तावत् स्याद् इति भूम्यासक्तिवशाद् दृश्यकालस्याल्पत्वम् अदृश्यकालस्य महत्त्वं च स्याद् इति\Dn{} क्षितिजात्प्रभृति द्युगतासुवशादेव लग्नानयनमपि कार्यम्\Dn{} तस्मान्मेषादिराशीनां ताराणां च क्षितिज एवोदय इत्येतद् भानामित्यनेन सूचितम्\DDn\,१८\DDn{}}
\ifSan\else\par\needspace{216pt}\fi
\HeadC{pL19}{19. The six o'clock circle}{Verse 19}{The six o'clock circle}{आर्या १९}{उन्मण्डलम्}
\VerseA{\Lat{pūrvāparadiglagnaṃ kṣitijād akṣāgrayoś ca lagnaṃ yat\\\relax unmaṇḍalaṃ bhavet tat kṣayavṛddhī yatra divasaniśoḥ}\PrEn{L034}{34}\Mk{mL19.1}{599}{600}{0}{0}The circle that is fixed to the horizon in the east and in the west, and fixed at the two tips of the latitude, is the six o’clock circle, by which day and night shrink and grow.}{\PrSa{L034}{34}पूर्वापरदिग्लग्नं क्षितिजादक्षाग्रयोश्च लग्नं यत्\Dn{}\\ उन्मण्डलं भवेत् तत् क्षयवृद्धी यत्र दिवसनिशोः\DDn\,१९\DDn{}}
\Row{At the east and west points it is fixed to the horizon itself. It meets the meridian at points a latitude arc away from the south and north points of the horizon. It is above the northern horizon and below the southern. “At the two tips of the latitude” already tells you that, since the north half of the axle of the sphere is raised.}{इति\Dn{} पूर्वापरदिशोः क्षितिज एव लग्नम्\Dn{} दक्षिणोत्तरक्षितिजप्रदेशाभ्यामक्षचापान्तरिते च दक्षिणोत्तरमण्डले लग्नम्\Dn{} तत्रोत्तरक्षितिजादूर्ध्वं दक्षिणक्षितिजादधश्चेत्येतच्चाक्षाग्रयोरित्यनेनैव सिद्धं, गोलाक्षदण्डस्य उदगर्धस्य उन्नतत्वात्\Dn{}}
\Row{But isn’t “from the horizon” unnecessary? Surely “fixed in the east and in the west” and “fixed at the two tips of the latitude” already settle it. No. The gap between the horizon and the six o’clock circle gets steadily wider as you go away from the east and west points. Use the rule of three to find that gap at a point in between, and you can find in breaths half the loss or gain for all the planets and stars that go around there. That is what “from the horizon” is there to tell you. When the Sine on the six o’clock circle equals the Sine of the colatitude, the gap equals the Sine of the latitude. Then how much do you get for the Sine of the declination you want? At the point three signs from the crossing of the circles, the measure and the fruit are the upright and the base, equal to the Sines of the colatitude and latitude, respectively. The hypotenuse is just the radius of the horizon. The point here is that this radius is then itself the Sine of the amplitude there.}{तर्हि क्षितिजादित्येतदनर्थकं, पूर्वापरदिग्लग्नमक्षाग्रयोश्च लग्नमित्येतावतैव सिद्धत्वादिति चेत् , न\Dn{} क्षितिजोन्मण्डलयोर्विवरस्य पूर्वापरदिग्भ्यां क्रमेण वर्धमानत्वात् , तदन्तराले क्षितिजोन्मण्डलविवरं त्रैराशिकेनानीय तत्र भ्रमतां सर्वेषां ग्रहभानां क्षयवृद्ध्यर्धासवो ज्ञायन्त इति तत्सूचनार्थं क्षितिजग्रहणम्\Dn{} उन्मण्डलज्यायां लम्बकतुल्यायामक्षज्यातुल्यं तद्विवरम्\Dn{} तदेष्टापक्रमज्यया कियदिति ? अत्र प्रमाणफले तद्योगाद्राशित्रयान्तरिते प्रदेशे लम्बज्याक्षज्याभ्यां तुल्ये कोटिभुजे ; कर्णस्तु क्षितिजव्यासार्धमेव\Dn{} सैव तदा तत्राग्रज्या इतीह तात्पर्यम्\Dn{}}
\Row{\Mk{mL19.11}{601}{601}{0}{0}The name \emph{unmaṇḍala}, “raised circle,” fits precisely because the circle rises above the horizon. But only one half rises above the horizon. The other dips below it, so shouldn’t it also be called \emph{apamaṇḍala}, “lowered circle”? No, because we cannot see that half. It is right to name it for the half we can see, so “raised circle” is just the name for the circle “by which day and night shrink and grow.” It is the time spent turning through the gap between the horizon and the six o’clock circle that makes day and night shrink and grow. When the day grows, the night shrinks, and when the day shrinks, the night grows.}{क्षितिजादुद्गतत्वादेवोन्मण्डलसंज्ञापि युज्यते\Dn{} ननु एकमर्धमेव क्षितिजादुद्गतम् ; अन्यदवनतं, तस्माद् अपमण्डलसंज्ञयापि भवितव्यम्\Dn{} नैतदस्ति, तदर्धस्यादृश्यत्वात्\Dn{} दृश्यार्धवशाद्धि व्यपदेशो युज्यते, इत्युन्मण्डलसंज्ञैव युज्यते यत्र दिवसनिशोः क्षयवृद्धी ज्ञायेते\Dn{} क्षितिजोन्मण्डलान्तरालभ्रमणकालेन हि दिवसनिशोः क्षयो वृद्धिश्च स्यातामिति\Dn{} तत्र दिनवृद्धौ क्षपायाः क्षयः, दिनस्य क्षये क्षपाया वृद्धिः\Dn{}}
\Row{\PrEn{L035}{35}\Mk{mL19.17}{602}{602}{0}{0}The two together, the day and night, do not add up to 60 nāḍikās. In the northward half of the year, the daily change in the ascensional difference makes the day and night together less than 60 nāḍikās. For as you go north along the horizon, it lies progressively lower. In the southward half of the year, the change in the daily ascensional difference makes the total greater, since as you go south along the horizon, it lies progressively higher than the six o’clock circle. That is how it goes for the interval between two risings. For the interval between two settings it is the other way around.}{तयार्योगस्य अहोरात्रस्य न षष्टिघटिकाः\Dn{} किन्तु उत्तरायणे दिनचरगत्या न्यूनत्वं षष्टिघटिकाभ्योऽहोरात्रस्य स्यात्\Dn{} क्षितिजोत्तरभागस्य क्रमेणाधोगतत्वात्\Dn{} दक्षिणायने दिनचरभेदेनाधिक्यं च\Dn{} उन्मण्डलापेक्षया क्षितिजदक्षिणभागस्य क्रमेणोन्नतत्वात्\Dn{} एवं उदयद्वयान्तरालम्\Dn{} \PrSa{L035}{35}व्यस्तमस्तद्वयान्तरालम्\Dn{}}
\Row{The sides of every day circle lie on the six o’clock circle, so the stars take equal times to go around below and above. For the planets, though, variations in motion also make day and night differ, so even at the equator they can differ. The motion changes from one instant to the next, so even a day and the night right next to it differ. Besides, differences in motion, space, and time make for differences too, since even at the equator the signs take unequal times to rise. So even at the equator, day and night are equal only for the stars.}{यतः सर्वेषां स्वाहोरात्राणां पार्श्वभाग उन्मण्डलस्थः ततस्ताराणां भ्रमणमध ऊर्ध्वं च तुल्यकालम्\Dn{} ग्रहाणां पुनर्गतिभेदादपि दिननिशोर्भेदात् निरक्षदेशेऽपि दिननिशोर्भेदः स्यात्\Dn{} गतेः प्रतिक्षणं भिद्यमानत्वात् निरन्तरदिननिशोरपि भेदात्\Dn{} किञ्च गतिक्षेत्रकालभेदादपि भिद्यते ; निरक्षदेशेऽपि राशीनां परस्परमतुल्यकालोदयत्वात्\Dn{} तस्मात् ताराणामेव निरक्षदेशेऽपि दिननिशोः साम्यं स्यादिति\DDn\,१९\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL20}{20. Where the observer stands}{Verse 20}{Where the observer stands}{आर्या २०}{द्रष्टृमध्यम्}
\Row{These circles depend on how the directions are laid out, so he shows what the three directions are:}{एषां मण्डलानां दिग्विभागसापेक्षत्वात् तिसृणां दिशां स्वरूपं दर्शयति—}
\VerseA{\Lat{pūrvāparadigrekhādhaś cordhvā dakṣiṇottarasthā ca\\\relax etāsāṃ sampāto draṣṭā yasmin bhaved deśe}One line runs from east to west, one from below to above, and one from south to north. They cross at the place where the observer stands.}{पूर्वापरदिग्रेखाधश्चोर्ध्वा दक्षिणोत्तरस्था च\Dn{}\\ एतासां सम्पातो द्रष्टा यस्मिन् भवेद् देशे\DDn\,२०\DDn{}}
\Row{The word \emph{sthitaḥ}, “stands,” is understood. That is where the lines cross. And what are the three lines? One runs from east to west, one “from below to above,” and one from south to north.}{इति\Dn{} यस्मिन् देशे द्रष्टा स्थित इति शेषः\Dn{} तत्र एतासां रेखाणां सम्पातो भवेत्\Dn{} का पुनः तास्तिस्रो रेखाः\Dn{} तासामेका पूर्वापरदिग्रेखा, अध ऊर्ध्वा च, दक्षिणोत्तरस्था च\Dn{}}
\Row{But in \emph{adhaś cordhvā}, “from below to above,” he uses separate words. Why not take them as two lines, one down and one up? And if it is one line, how do the words go together? In “from east to west” and “from south to north,” he names opposite directions, yet the grammatical ending alone makes it clear that each is a single line. The reasoning says the same. The two ends of one and the same line must lie in opposite directions from one another, so it makes sense for a single line to run both east and west. And it is not only the ends that are east and west of each other. Take ants or the like going from one end toward the other, and others facing the opposite way and going from that end back to this one. The very same line is the path both ways. So every part of that unbroken line must lie east or west in relation to the others. That is why the up-and-down line too is just one line.}{अधश्चोर्ध्वेति व्यस्योक्तत्वाद् अधोरेखा च ऊर्ध्वरेखा चेति द्वे इति कस्मान्न व्याख्यायते\Dn{} एकत्वे कथं वा तद्योजना ? पूर्वापरदिग्रेखा दक्षिणोत्तरस्था इत्यत्र यथान्योन्यं प्रतियोगिन्योर्दिशोर्ग्रहणेऽपि रेखाया विभक्त्यैव एकत्वं प्रतीयते, युक्तिश्च तथैव\Dn{} एकस्या एव रेखाया अग्रयोः परस्परापेक्षया प्रतियोगिदिग्गतत्वेन भाव्यमेवेति पौर्वापर्यमेकस्या एव युज्यते\Dn{} न केवलमग्रयोरेव पौर्वापर्यम्\Dn{} एकस्मादग्रादितराग्राभिमुखं गच्छतां पिपीलिकादीनां तद्दिगभिमुखानाम् अन्यस्मादग्रात् प्रभृति एतदग्रान्तं गच्छतामपि एकैव सा रेखा पन्थाः\Dn{} तस्मात् तन्निरन्तरावयवानां सर्वेषामपि परस्परापेक्षया पौर्वापर्यं स्यादेव\Dn{} तस्मादध ऊर्ध्वरेखाप्येकैव\Dn{}}
\Row{\PrEn{L036}{36}Then he ought to use a compound, \emph{adha-ūrdhva-rekhā}, “up-and-down line,” not separate words. There is nothing wrong with that. Since \emph{adhas} is indeclinable, it has the force here of an ablative. It means a single line running up from below. That is, the third line starts below, at the center of the solid Earth, runs through the observer, and goes as far as the orbit of the stars. The lines cross just where the observer stands.}{तर्हि अध ऊर्ध्वरेखेति समस्यैव प्रयोक्तव्यं, न व्यस्य\Dn{} नैष दोषः\Dn{} अधःशब्दस्याव्यय त्वात् पञ्चम्यन्तः सः\Dn{} अधोदिशःप्रभृत्यूर्ध्वैका रेखेत्यर्थः\Dn{} एतदुक्तं भवति—अधोदिश आदेर्घनभूमध्यात्प्रभृति द्रष्टृप्रापिणी नक्षत्रकक्ष्यान्ता या रेखा सा तृतीया\Dn{} \PrSa{L036}{36}द्रष्टृदिग्देश एवैतासां सम्पातः\Dn{}}
\Row{But why describe the lines halfway through building the sphere? If the construction depends on them, shouldn’t they come first? No. If he had put them first, then in “the horizon lies level at the sides,” the horizon too would be level at the sides of the observer. But the horizon is meant to lie level at the sides of the Earth. The prime vertical and the meridian, too, are centered on the center of the solid Earth, not on the spot where the observer stands on its surface. What counts as east and west or south and north is relative to the observer. At the center of the solid Earth there is no distinction between east and west, south and north, and the like.}{कुतः पुनः गोलबन्धस्य मध्ये रेखाप्रदर्शनस्य सङ्गतिः तदपेक्षितत्वे ततः प्रागेव वक्तव्यम्\Dn{} न, यदि प्रागेवोच्येत तर्हि ‘क्षितिजं समपार्श्वस्थम्’ इत्यत्रापि द्रष्टृसमपार्श्वस्थता क्षितिजस्यापि स्यात्\Dn{} इष्यते च क्षितिजस्य भूम्यपेक्षया समपार्श्वस्थितिः\Dn{} पूर्वापरदक्षिणोत्तरमण्डलयोरपि घनभूमध्यमेव मध्यम्\Dn{} न पुनर्द्रष्ट्रधिष्ठितभूपृष्ठम्\Dn{} पूर्वापरत्वं दक्षिणोत्तरत्वं च द्रष्ट्रपेक्षम्\Dn{} घनभूमध्ये पूर्वापरदक्षिणोत्तरादिविशेषाभावात्\Dn{}}
\Row{Besides, two of those lines are actually circles. The east–west line is the circle on the Earth’s surface that follows the prime vertical, and the south–north line is the one that follows the meridian. So this is just where the verse belongs.}{किञ्च तासु द्वे वृत्ताकारे एव\Dn{} सममण्डलानुसारि भूपृष्ठगतं वृत्तमेव पूर्वापररेखा, दक्षिणोत्तरमण्डलानुसारि दक्षिणोत्तरा\Dn{} तस्मादत्रैवास्य सूत्रस्य सङ्गतिः\DDn\,२०\DDn{}}
\ifSan\else\par\needspace{224pt}\fi
\HeadC{pL21}{21. The circles through the zenith}{Verse 21}{The circles through the zenith}{आर्या २१}{दृङ्मण्डलं दृक्क्षेपमण्डलं च}
\Row{Now we come to the vertical circle, and he shows what it is:}{अथ अवसरप्राप्तं दृङ्मण्डलस्वरूपमाह—}
\VerseA{\Lat{ūrdhvam adhastād draṣṭur jñeyaṃ dṛṅmaṇḍalaṃ grahābhimukham\\\relax dṛkkṣepamaṇḍalam api prāglagnaṃ syāt trirāśyūnam}\Mk{mL21.2}{603}{603}{0}{0}The vertical circle runs above and below the observer and faces the planet. So does the ecliptic zenith circle; its place is the eastern ascendant less three signs.}{ऊर्ध्वमधस्ताद् द्रष्टुर्ज्ञेयं दृङ्मण्डलं ग्रहाभिमुखम्\Dn{}\\ दृक्क्षेपमण्डलमपि प्राग्लग्नं स्यात् त्रिराश्यूनम्\DDn\,२१\DDn{}}
\Row{The vertical circle is the circle that runs “above and below the observer” and “faces the planet.” That is the vertical circle on the sphere of the observer. We are also to understand the form of the ecliptic zenith circle. How? “The eastern ascendant less three signs.” That is, where the ecliptic zenith circle meets the ecliptic, the signs, degrees, and so on are given by the eastern ascendant less three signs. The midpoint between the ascendant and the descendant is the eastern ascendant less three signs. It is also the descendant plus three signs, since the two are half a revolution apart.}{इति\Dn{} द्रष्टुरूर्ध्वमधस्तात् स्थितं ग्रहाभिमुखं दृङ्मण्डलं ज्ञेयम्\Dn{} एवं दृग्गोलगतमिदं दृङ्मण्डलं दृक्क्षेपमण्डलस्वरूपमपि ज्ञेयम्\Dn{} कथं ? त्रिराश्यूनं प्राग्लग्नं स्यात्\Dn{} त्रिराश्यूनं प्राग्लग्नमेव दृक्क्षेपमण्डलभुक्तं राश्यादिकमित्यर्थः\Dn{} उदयास्तलग्नयोर्मध्यं हि त्रिराश्यूनं प्राग्लग्नम्\Dn{} अस्तलग्नात् त्रिराश्यधिकं च\Dn{} उदयास्तलग्नयोश्चक्रार्धान्तरितत्वात्\Dn{}}
\Row{The ecliptic zenith circle reaches that point and runs at right angles to the ecliptic. Otherwise, only its midpoint would be at the eastern ascendant less three signs, not its southern and northern halves. When it runs straight across the ecliptic, the whole circle lies along the longitude of the eastern ascendant less three signs. For the signs from Aries on, and the degrees in them, extend at right angles to the ecliptic. That is why the \emph{Sūryasiddhānta} too says:}{तत्प्रदेशप्रापि दृक्क्षेपमण्डलमपमण्डलविपरीतदिक्कं च\Dn{} इतरथा तन्मध्यमेव त्रिराश्यूनप्राग्लग्नतुल्यम्\Dn{} न दक्षिणोत्तरार्धे\Dn{} अपक्रममण्डलापेक्षया तिर्यक्त्वे तन्मण्डलं कृत्स्नमपि त्रिराश्यूनप्राग्लग्नावगाढं स्यात्\Dn{} अपक्रममण्डलवैपरीत्येनायता हि मेषादिराशयः तदंशाश्च\Dn{} अत एवोक्तं सूर्यसिद्धान्तेऽपि—}
\VerseQ{Lay out the figures for Aries and the other signs crosswise in this way. \Src{\emph{Sūryasiddhānta} 13.11}}{‘क्षेत्राण्येवमजादीनां तिर्यक्त्वेन प्रकल्पयेत्’}
\Row{\PrEn{L037}{37}The ecliptic zenith circle, then, runs at right angles to the ecliptic and reaches the midpoint of its visible half and the midpoint of its invisible half. Its center, too, is the very center of the ecliptic. This too follows from “the eastern ascendant less three signs.” Its intersection with the ecliptic is called the highest point of the ecliptic. It is always exactly the midpoint of the visible half. The point of the ecliptic on the meridian, on the other hand, lies on the south–north circle, so it is at the midpoint of the visible half only when one of the equinoxes is rising. But where the latitude arc is smaller than the arc of greatest declination, the meridian point is also at the midpoint of the visible half when its north declination equals the latitude.}{\PrSa{L037}{37}इति\Dn{} तस्मादपक्रममण्डलविपरीतं तद्दृश्यादृश्यमध्यप्रापि मण्डलं दृक्क्षेपमण्डलं, तन्मध्यमपि अपक्रममण्डलमध्यमेव\Dn{} एतदपि प्राग्लग्नं स्यात् त्रिराश्यूनमित्यनेनैव सिद्धम्\Dn{} तन्मण्डले लग्नं दृक्क्षेपलग्नमिति सदा दृश्यार्धमध्यमेव दृक्क्षेपलग्नम्\Dn{} मध्यलग्नं तु दक्षिणोत्तरमण्डललग्नत्वात् विषुवतोरुद्यतोरेव दृश्यार्धमध्यगतं स्यात्\Dn{} यत्र पुनः परमापक्रमचापोनमक्षचापं तत्र मध्यलग्नोदगपक्रमेऽक्षतुल्येऽपि दृश्यार्धमध्यं मध्यलग्नं स्यात्\Dn{}}
\HeadD{Where the circle is centered}
\Row{So only the vertical circle has the observer at its center, not the ecliptic zenith circle. That the latter runs up and down follows from what we have said, since it runs at right angles to the ecliptic and reaches the midpoint of its visible half. Once both are true, it must also pass through the midpoint of the prime vertical. So do not carry “above and below the observer” over to this circle, since that would put its center at the observer.}{तस्माद् दृङ्मण्डलस्यैव द्रष्टृमध्यत्वं, न पुनर्दृक्क्षेपमण्डलस्यापि\Dn{} अधऊर्ध्वत्वं पुनरर्थात् सिद्धम्\Dn{} अपक्रममण्डलविपरीतगतत्वाद् दृश्यार्धप्रापित्वाच्च\Dn{} एतस्मिन्नुभयस्मिन्नपि सति सममण्डलमध्यप्रापित्वमपि स्यादेव\Dn{} तेनोर्ध्वमधस्तादिति अत्र नानुवर्तनीयम् ; येन द्रष्टृमध्यत्वं प्रसज्येत\Dn{}}
\Row{\Mk{mL21.29}{604}{605}{0}{0}But what would be wrong with putting the ecliptic zenith circle on the sphere of the observer too? It is the Sine of the ecliptic zenith distance and its upright that tell us how much the ecliptic tilts in relation to the observer. The Sine gives the tilt with respect to the up-and-down line, and the upright gives it with respect to the horizon. Since the ecliptic is centered at the center of the solid Earth, what measures its tilt ought to have the same center. On the sphere of the observer the Sine of the ecliptic zenith distance would be greater and its upright smaller. For on either sphere the radius is counted as the Radius, 3,438 minutes. So the triangle whose base is the Sine of the ecliptic zenith distance on the sphere of the observer and whose hypotenuse is the radius is of a different shape from the one whose base is the Sine of the ecliptic zenith distance on the sphere of the stars. You cannot use the base, upright, and hypotenuse on the sphere of the observer in a rule of three for the ecliptic. That is the serious problem with putting the ecliptic zenith circle on the sphere of the observer. We will also see why the rule for finding the Sine of the ecliptic zenith distance works when we get to “multiply the middle Sine by the rising Sine” and the rest. So the ecliptic zenith circle belongs on the sphere of the stars alone.}{कः पुनः दृक्क्षेपमण्डलस्यापि दृग्गोलगतत्वे दोषः ? दृक्क्षेपज्यातत्कोटिभ्यां हि द्रष्ट्रपेक्षयापक्रममण्डलस्य तिर्यक्त्वं परिच्छिद्यते\Dn{} तत्र ऊर्ध्वाधःसूत्रापेक्षया तिर्यक्त्वं दृक्क्षेपज्यायाः, क्षितिजापेक्षया तिर्यक्त्वं तत्कोटेः\Dn{} अतोऽपक्रममण्डलस्य घनभूमध्यनाभिकत्वात् तत्तिर्यक्त्वपरिच्छेदकस्यापि तन्नाभिकत्वमेव युज्यते\Dn{} दृग्गोले पुनर्दृक्क्षेपज्याया आधिक्यं तत्कोट्या न्यूनत्वं च स्यात्\Dn{} सर्वत्र त्रिज्यैव हि व्यासार्धम्\Dn{} तस्माद् दृग्गोलगतदृक्क्षेपज्याभुजकं व्यासार्धकर्णकं क्षेत्रमन्यादृशमेव भगोलगतदृक्क्षेपज्याभुजाकादिति दृग्गोलगतभुजाकोटिभ्यां तत्कर्णेन चापक्रममण्डलविषयं त्रैराशिकमपि न युज्यत एव\Dn{} इत्ययं महानेव दोषो दृग्गोलगतत्वे दृक्क्षेपमण्डलस्य\Dn{} ‘मध्यज्योदयजीवे’त्यादिना दृक्क्षेपज्यानयनोपपत्तिरपि सेत्स्यति\Dn{} तस्माद् भगोलगतमेव दृक्क्षेपमण्डलम्\DDn\,२१\DDn{}}
\ifSan\else\par\needspace{290pt}\fi
\HeadC{pL22}{22. A sphere that turns by itself}{Verse 22}{A sphere that turns by itself}{आर्या २२}{गोलयन्त्रम्}
\Row{\Mk{mL22.1}{606}{606}{0}{0}There are many water-driven instruments for telling time. He shows how to make one of them, the sphere, turn, to stand for the others of its kind as well. The same principle of fitting the mechanism applies to all of them, and with the turning sphere there is also the use of shadows and the like to show. So it is the sphere, with its many uses, that he chooses to show:}{कालज्ञानसाधनभूतेषु जलयन्त्रेषु बहुषु सत्स्वेकस्य गोलयन्त्रस्य भ्रमणं प्रदर्शयति सर्वोपलक्षणार्थम्\Dn{} सर्वेषां बीजयोगन्यायसाम्यात् तत्र गोलयन्त्रभ्रमणे छायादियुक्तिश्च प्रदर्शनीयेति तस्योपयोगबाहुल्यात् तदेव प्रदर्श्यते—}
\VerseA{\Lat{kāṣṭhamayaṃ samavṛttaṃ samantataḥ samaguruṃ laghuṃ golam\\\relax pāratatailajalais taṃ bhramayet svadhiyā ca kālasamam}\PrEn{L038}{38}Make a sphere of wood, evenly round, equally heavy on all sides, and light. With mercury, oil, and water, and with your own wits, make it turn in step with time.}{\PrSa{L038}{38}काष्ठमयं समवृत्तं समन्ततः समगुरुं लघुं गोलम्\Dn{}\\ पारततैलजलैस्तं भ्रमयेत् स्वधिया च कालसमम्\DDn\,२२\DDn{}}
\Row{\Mk{mL22.4}{607}{607}{0}{0}“Of wood,” not iron or the like. “Evenly round”: if it is not evenly round because you lack the skill to make it so, the time will be off. Its weight, too, has to be the same all the way around. If one part is heavier, it will turn abruptly without waiting for the string attached to the gourd to pull it. Once the heavy part has dropped, it will not turn back up even when the string tied to the gourd pulls on it. “Light”: it is precisely to keep it light that he says “of wood.”}{इति\Dn{} काष्ठमयं न लोहादिमयम्\Dn{} समवृत्तं, कौशलाभावाद्यदि समवृत्तता हीयेत तर्हि कालस्यान्यथात्वं स्यात्\Dn{} गौरवेणापि समन्ततः साम्येन भाव्यम्\Dn{} यदि क्वचित् गुरुत्वाधिक्यं स्यात् तर्ह्यलाबुसूत्रनिरपेक्षं झटित्येव तत्प्रदेशो भ्रमेत्\Dn{} पुनरलाबुबद्धसूत्रेणाकृष्यमाणमपि नोर्ध्वं भ्रमेत् , गुरुभागस्याधोगतत्वात्\Dn{} लघुं, लाघवायैव हि काष्ठमयत्वमुक्तम्\Dn{}}
\Row{Once you have put it together like this, make it turn “with mercury, oil, and water, and with your own wits.” You can work out how it works for yourself, since the reasoning is not hard to see the way it is in mathematics. Make it turn “in step with time” too. For that, the girth of the tube must vary from top to bottom. If it is the same all the way down, then when there is more water, its greater weight will make it drain too fast. The gourd will move correspondingly faster, and the sphere will make a quarter turn before noon. After that it will get slower and slower. So test all that yourself and make every part of the sphere turn at the same rate. As for how exactly to do it, work that out yourself as well, taking your teacher’s instructions as your starting point:}{एवं बद्धं तं पारततैलजलैः स्वधिया भ्रमयेत्\Dn{} अस्य युक्तिः स्वयमपि ज्ञातुं शक्या, गणितयुक्तिवद् दुर्विज्ञेयत्वाभावात्\Dn{} कालसमं च भ्रमयेत् , कालसमत्वाय नलकस्योर्ध्वाधः परिणाहभेदः कर्तव्यः\Dn{} साम्ये तु जलाधिक्ये तद्गौरवादतिवेगेन जलस्रवणात् तदनुरूपमलाबुवेगस्याप्याधिक्यात् मध्याह्नात् प्रागेव गोलचतुर्भागभ्रमणं स्यात्\Dn{} पुनः पुनः क्रमेण मान्द्यं च\Dn{} तस्मात् तत्सर्वं स्वयमेव परीक्ष्य सर्वावयवं समकालं भ्रमयेत्\Dn{} तत्प्रकारश्च गुरूपदेशतः स्वयमप्यभ्यूह्य ज्ञेयः\Dn{}}
\VerseQ{Fit the mechanism when you are alone, to make the instrument a wonder. \Src{\emph{Sūryasiddhānta} 13.20}}{‘एकाकी योजयेद्वीजं यन्त्रविस्मयकारकम्’}
\Row{That is what we are told. Cover the lower half of the sphere, the tube, the gourd, and the rest with cloth or the like.}{इत्युक्तत्वात्\Dn{} गोलस्याधोऽर्धं नलकालाब्वादिकं च वस्त्रादिना प्रच्छाद्यम्\Dn{}}
\HeadD{The two spheres and their drive}
\Row{Do not turn the prime vertical, the meridian, the horizon, or the other such circles, since they mark noon, sunrise, and the like. So make two spheres. The outer one is called the sphere of the sky, and the inner one the sphere of the stars. What he has just shown, starting with “One circle runs east and west,” is only the sphere of the sky. He showed the sphere of the stars earlier, starting with “From the beginning of Aries to the end of Virgo.”}{तत्र सममण्डलदक्षिणोत्तरक्षितिजादीनां भ्रामणं न कार्यं, मध्याह्नोदयाद्यवधिभूतत्वात् तेषामिति गोलद्वयं कार्यम्\Dn{} तयोः बहिष्ठः खगोल इत्याख्यायते; अन्तःस्थो भगोलश्च\Dn{} तत्रेदानीं ‘पूर्वापर’मित्यादिना प्रदर्शितः खगोल एव\Dn{} भगोलस्तु ‘मेषादेः कन्यान्त’मित्यादिना पूर्वमेव प्रदर्शितः\Dn{}}
\Row{\PrEn{L039}{39}Set a peg at the western cross of the equator and tie one end of a string to it. Run the string eastward underneath, along the rim of the equator, then pull it up and lead it westward along the same rim. Tie a gourd filled with mercury to the end and set the gourd in a tube filled with water. Now open the hole at the bottom of the tube, and the water runs out through it. The water in the tube gets lower and lower. As the water drains away, the gourd inside, weighed down by its load of mercury, pulls the sphere westward. Use your own judgment to set the outflow so that in 30 nāḍikās half the water is left and the sphere makes half a turn. In the next 30 nāḍikās, have the water that is left drain out completely, so that the gourd rests at the bottom of the tube and its string hangs straight down inside it, while the sphere goes on turning at a uniform rate. That is how you use your own wits to make the sphere turn in step with time.}{तत्र घटिकामण्डलस्यापरस्वस्तिके कीलकं निधाय तस्मिन् सूत्रस्यैकमग्रं बद्ध्वा अधो विषुवन्मण्डलपृष्ठेन प्राङ्मुखं नीत्वा तत उपर्याकृष्य प्रत्यङ्मुखं तेनैव नीत्वा तदग्रबद्धं पारतपूरितालाबुजलपूर्णे नलके निदध्यात्\Dn{} ततो नलकस्याधःछिद्रं विवृतं, तेन जलं निस्रवति\Dn{} \PrSa{L039}{39}नलकस्थजलमधोधो गच्छति\Dn{} तद्वशाच्च तत्रस्थमलाबु पारतपूर्त्या गुरुत्वाज्जलं मुञ्चद् गोलं प्रत्यङ्मुखमाकर्षति\Dn{} एवं त्रिंशद्घटिकाभिरर्धसम्मितं यथा जलं भवति, गोलस्य चार्धं भ्रमति, तथा स्वबुद्ध्या जलनिस्रावो योज्यः\Dn{} एवमपराभिस्त्रिंशद्घटिकाभिः नलकस्थमवशिष्टं जलं यथा निश्शेषं स्रवति, अलाबु च नलकस्थले भवति, तद्बद्धसूत्रं चर्जुतया नलकान्तर्लम्बितं, गोलश्च समकालो भ्रमति, तथा च स्वधिया कालसमं गोलं भ्रमयेत्\Dn{}}
\Row{Now the greater the latitude, the more the equator is tilted. With a weight tied to the end of the string running along its rim, the string can slip off the tilted ring and straighten of its own accord, throwing off the time. To keep the string from leaving the ring, groove the rim. So the equator has to be shaped like an anklet. That and the rest are hinted at in “with your own wits.”}{तत्राक्षबाहुल्यानुरूपं घटिकामण्डलस्य तिर्यक्त्वात् तत्पृष्ठगतस्य सूत्रस्य गुरुद्रव्यबद्धाग्रत्वात् तिर्यग्भूतं घटिकामण्डलं विहाय स्वयमृजूभवेत् , कालभेदं विदध्यात्\Dn{} तद्यथा घटिकामण्डलं न जह्यात् , तथा तत्पृष्ठस्य निम्नता कार्या\Dn{} तस्माद् घटिकामण्डलं नू पुराकारं कार्यमित्याद्यपि स्वधियेत्यनेनैव सूचितम्\DDn\,२२\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL23}{23. The half shell of the sphere}{Verse 23}{The half shell of the sphere}{आर्या २३}{अक्षावलम्बकौ}
\Row{This sphere does more than tell time. The same instrument also lets you find the distances between planets, stars, and the like. He shows how:}{न केवलं कालज्ञानसाधनत्वमेवास्य गोलस्य, अपितु एतदेव यन्त्रं ग्रहनक्षत्रादि विवरज्ञानसाधनं, तत्प्रकारमाह—}
\VerseA{\Lat{dṛggolārdhakapāle jyārdhena vikalpayed bhagolārdham\\\relax viṣuvajjīvākṣabhujā tasyās tv avalambakaḥ koṭiḥ}In the half shell of the sphere of the observer, measure off the half of the sphere of the stars by Sines. The equinoctial Sine is the base that comes from the latitude, and the colatitude is its upright.}{दृग्गोलार्धकपाले ज्यार्धेन विकल्पयेद् भगोलार्धम्\Dn{}\\ विषुवज्जीवाक्षभुजा तस्यास्त्ववलम्बकः कोटिः\DDn\,२३\DDn{}}
\Row{Use Sines to measure off the half of the sphere of the stars that is within the half of the sphere of the observer. It is the Sine that measures how far one is from another. Even though the figure between them is an arc, only the Sine gives the distance in a straight line. And that Sine lies on the half shell of the sphere of the observer, since the distance as seen by the observer is measured in minutes on that sphere. What he means is that you must take care to express those minutes in minutes of the sphere of the stars.}{इति\Dn{} दृग्गोलार्धगतं यद् भगोलार्धं तज्ज्यार्धेन परिच्छिन्द्यात्\Dn{} एकस्मादितरस्य विप्रकर्षो ज्यार्धेनैव परिच्छेद्यः ; तदन्तरालक्षेत्रस्य चापाकारत्वेऽप्यृजुतया विप्रकर्षो ज्यार्धेनैव ज्ञेयः\Dn{} तच्च ज्यार्धं दृग्गोलार्धकपालगतमेव, द्रष्ट्रपेक्षया तद्विप्रकर्षस्य दृग्गोललिप्ताप्रमितत्वात्\Dn{} तासां भगोलकलाप्रमितत्वाय यत्नः कार्य इत्यर्थः\Dn{}}
\Row{\PrEn{L040}{40}\Mk{mL23.8}{608}{609}{0}{0}Likewise, take the noon shadow at the equinox on the half sphere of the observer and use the principle of the fast correction to find the equinoctial Sine on the sphere of the stars. That Sine is the base from the latitude, in the triangle with the axle of the sphere as its hypotenuse. Its upright is just the colatitude. That is, it equals the great gnomon at noon on the equinox. He will show later how to convert from either of these two spheres to the other:}{एवं दृग्गोलार्धगतया विषुवद्दिनमध्याह्नछायया शीघ्रस्फुटन्यायेन साधिता या भगोलगता विषुवज्जीवा सा ह्यक्षभुजा गोलाक्षदण्डकर्णस्य भुजा\Dn{} तस्याः कोटिस्तु लम्बक एव\Dn{} \PrSa{L040}{40}विषुवद्दिनमध्याह्नमहाशङ्कुतुल्य इत्यर्थः\Dn{} दृग्गोलभगोलगतयोर्यः पुनरितरेतरं परिणामः स उपरिष्टाद्वक्ष्यते—}
\VerseQ{Because of the Earth, the shift of sight is as much as the Earth’s radius at the horizon, counted from the middle of the sky. \Src{\emph{Āryabhaṭīya} 4.34}}{‘क्षितिजे स्वा दृक्छाया भूव्यासार्धं नभोमध्यात्’}
\HeadD{Strings for latitude and colatitude}
\Row{Tie a string to show the latitude and colatitude. To do this, first tie in the diameter strings of the equator and the six o’clock circle.}{इति\Dn{} अक्षावलम्बकप्रदर्शनाय सूत्रं बध्नीयात्\Dn{} तदर्थं पूर्वं घटिकोन्मण्डलयोः व्याससूत्रं बध्नीयात्\Dn{}}
\Row{Tie one end of a string at the upper cross of the equator and the meridian, and the other at the lower cross. In the same way, tie a string from the north cross of the six o’clock circle and the meridian to their south cross. Likewise tie one from the upper cross of the prime vertical and the meridian to their lower cross. On the horizon, too, tie one from the south cross to the north cross. Each of these four circles has a diameter string from the west cross to the east cross. This is the one diameter string they all share. Make both diameters of the equator reach all the way out to the sphere of the sky.}{तत्र घटिकामण्डलदक्षिणोत्तरमण्डलयोरुपरि स्वस्तिके सूत्रस्यैकमग्रं बद्ध्वाग्रान्तरमधः स्वस्तिके च बध्नीयात्\Dn{} एवमुन्मण्डलदक्षिणोत्तरयोः उत्तरस्वस्तिकात् प्रभृति दक्षिणस्वस्तिकान्तं सूत्रं बध्नीयात्\Dn{} एवं सममण्डलदक्षिणोत्तरमण्डलयोरुपरिस्वस्तिकात् प्रभृत्यधःस्वस्तिकान्तं सूत्रं बध्नीयात्\Dn{} एवं क्षितिजेऽपि याम्यस्वस्तिकात् प्रभृत्युदक्स्वस्तिकान्तं बध्नीयात्\Dn{} एवमेषां मण्डलानां चतुर्णामेकैकं व्याससूत्रं प्रत्यक्स्वस्तिकात् प्रभृति प्राक्स्वस्तिकान्तम्\Dn{} चतुर्णामपि साधारणं व्याससूत्रम्\Dn{} तत्र घटिकामण्डलव्यासमप्युभयं खगोलावधिकं कुर्यात्\Dn{}}
\Row{Now tie one end of a string to the meridian string where the upper diameter of the equator touches it. Run it north through the sphere and tie it to the same string just as far from the zenith. Take the rest down and tie it the same distance north of the lower cross, then take it south and tie it just as far south of the lower cross. Take what remains up and tie it to the end you tied first. That gives you four rectangles with the Sine of the latitude for their bases and the colatitude for their uprights. Or tie one end of a string at a cross of the six o’clock circle and the meridian, and tie it again on the meridian the same distance from the horizon. Take the string to the other cross on the six o’clock circle and tie it to the tip of the iron rod. Tie it on the meridian the same distance from the horizon, and join it to the end you tied first. That gives you another set of four rectangles like those. In the first set, the base runs south and north and equals the Sine of the latitude, while the upright equals the colatitude and runs down and up. In the ones that touch the six o’clock circle, the base is the Sine of the gap between that circle and the horizon. It runs down and up and equals the Sine of the latitude. The upright equals the colatitude and runs south and north.}{पुनर्दक्षिणोत्तरसूत्रे उपरिघटिका व्यासस्पृष्टे सूत्रस्यैकमग्रं बद्ध्वा गोलान्तरुदङ्मुखं सूत्रं नीत्वा खमध्यात् तावत्यन्तरे तस्मिन्नेव बद्ध्वा, सूत्रशेषमधो नीत्वाधःस्वस्तिकादुत्तरतश्च तावत्यन्तरे बद्ध्वा, शेषं दक्षिणतो नीत्वा, अधःस्वस्तिकाद् दक्षिणतस्तावत्यन्तरे बद्ध्वा, सूत्रशेषमूर्ध्वं नीत्वा, पूर्वबद्धाग्रेण सह बध्नीयात्\Dn{} तथा सति चत्वार्यायतचतुरश्रक्षेत्राणि अक्षभुजानि लम्बकोटिकानि भवन्ति\Dn{} यद्वा उन्मण्डलदक्षिणोत्तरस्वस्तिके सूत्रस्यैकमग्रं बद्ध्वा क्षितिजात् तावत्यन्तरे दक्षिणोत्तरमण्डल एव बद्ध्वा उन्मण्डले अपरस्वस्तिकान्तं सूत्रं नीत्वायःशलाकाग्रे बद्ध्वा, क्षितिजात् तावत्यन्तरे दक्षिणोत्तरवृत्ते बद्ध्वा, पूर्वबद्धाग्रेण सह बध्नीयात्\Dn{} तथापि तादृशमायतचतुरश्रक्षेत्रचतुष्टयं स्यात्\Dn{} तत्र पूर्वप्रदर्शितानां दक्षिणोत्तरायताक्षज्यातुल्या भुजा, लम्बकतुल्या अधऊर्ध्वायता कोटिः\Dn{} उन्मण्डलस्पृष्टानां क्षितिजोन्मण्डलान्तरालज्या अधऊर्ध्वायताक्षज्यातुल्या भुजा लम्बकतुल्या दक्षिणोत्तरायता कोटिः\Dn{}}
\Row{\PrEn{L041}{41}There, the radius of the horizon less the arrow of the latitude is the upright shared by two figures. Their other two uprights are Sines on the meridian. Likewise, the upright the four figures shown first have in common is just the radius of the prime vertical less the arrow of the latitude. The other uprights of the four are the Sines on the meridian that run down and up. That is how you measure the tilt of the sphere of the wind with the latitude and colatitude, each in its own setting. The tilt of the sphere of the stars is measured with the ecliptic zenith distance and its upright. This figure differs from one locality to the next according to how far the locality is from the equator. This is what lets us prove the rules for longitude and the like.}{तत्राक्षशरोनं क्षितिजव्यासार्धमेव क्षेत्रद्वयस्य साधारणी कोटिः\Dn{} \PrSa{L041}{41}दक्षिणोत्तरमण्डलगतार्धज्यारूपे तयोरितरे कोट्यौ\Dn{} एवं सममण्डलव्यासार्धमक्षशरोनमेव पूर्वप्रदर्शितानां चतुर्णां साधारणी कोटिः\Dn{} दक्षिणोत्तरवृत्तगता अधऊर्ध्वायता जीवाश्चतुर्णामितराः कोटयः\Dn{} एवं स्वस्वविषयानुसारि वायुगोलतिर्यक्त्वमक्षावलम्बकाभ्यां मीयते\Dn{} भगोलतिर्यक्त्वं दृक्क्षेपतत्कोटिभ्याम्\Dn{} एवं प्रतिक्षेत्रं निरक्षस्वदेशविप्रकर्षानुरूपं भिन्नमिदं क्षेत्रं देशान्तराद्युपपत्तिसिद्ध्यर्थम्\Dn{}}
\HeadD{The local circle and longitude}
\Row{\Mk{mL23.36}{610}{611}{0}{0}On the Earth too, each locality has a different circle of its own. To show this, lay out circles on the Earth as well. Lay out a circle due south and north through your locality, reaching Meru and the Mare’s Mouth, below the meridian on the sphere of the sky. At the equator, lay out a circle due east and west, equal to a great circle of the Earth, below the equator of the sky. The east–west circle that follows the east–west line has already been shown. On the meridian, the gap between the equatorial circle and the east–west circle through your locality is as great as it gets. A quarter of the circumference east from there and a quarter west from there, the two circles cross. For all places due south or north of your locality, those same crossings are at the sides of the Earth, exactly due east and due west. Through the crossings lay out two circles, one across the equatorial circle and the other across the circle through your locality, each at right angles to its own circle. The one straight across the equatorial circle is the six o’clock circle, and the one across the prime vertical is the horizon.}{भूमावपि स्वस्वदेशभूवृत्तं भिन्नम्\Dn{} तत्प्रदर्शनार्थं भूमावपि वृत्तानि कल्पनीयानि\Dn{} स्वदेशसमदक्षिणोत्तरं मेरुबडवामुखप्रापि दक्षिणोत्तरं मण्डलं खगोलस्थयाम्योत्तरमण्डलाधोगतं निरक्षदेशेऽपि समपूर्वापरं भूवृत्ततुल्यं घटिकामण्डलाधोगतं कल्प्यम्\Dn{} पूर्वापरं पूर्वापररेखानुसारि पूर्वमेव प्रदर्शितम्\Dn{} निरक्षदेशवृत्तस्य स्वदेशपूर्वापरवृत्तस्य च यदन्तरालं दक्षिणोत्तरमण्डलगतं तदेव तयोः परमं विवरम्\Dn{} ततः परिधिपादान्तरे प्राक्पश्चाच्च तयोः सम्पातः\Dn{} स्वदेशसमदक्षिणोत्तरगतानां सर्वेषां तत्सम्पातौ समपूर्वापरदिशोरेव भूपार्श्वयोः तत्सम्पाते निरक्षवृत्तविपरीतं स्वदेशवृत्तविपरीतं च, तत्तत्समतिरश्चीनं मण्डलद्वयं कल्प्यम्\Dn{} तत्र निरक्षसमतिरश्चीनमुन्मण्डलं, सममण्डलतिरश्चीनं क्षितिजम्\Dn{}}
\Row{On the six o’clock circle, mark a point in the east and one in the west, one local latitude arc north of the equatorial circle. Draw a circle from east to west through both marks and your locality, smaller than the other circles, with a radius equal to the colatitude. That is the local circle on the Earth. Measured in minutes of the globe of the Earth, its radius equals the colatitude.}{तत्रोन्मण्डले निरक्षवृत्तादुत्तरतः प्राक्पश्चाच्च स्वदेशाक्षचापान्तरे चिह्नं कृत्वा तत्प्रदेशप्रापि स्वदेशप्रापि चान्येभ्योऽल्पं लम्बतुल्यव्यासार्धं वृत्तं पूर्वापरमालिखेत्\Dn{} तत् स्वदेशभूवृत्तम्\Dn{} तद्व्यासार्धं भूगोलकलाभिः लम्बतुल्यम्\Dn{}}
\Row{\PrEn{L042}{42}\Mk{mL23.47}{0}{0}{156}{156}On that circle a yojana makes the same difference in rising time wherever it is. So use the number of yojanas along the local circle between the reference meridian and your locality in a rule of three to find the correction for longitude. Like this: if the yojanas around the local circle on the Earth give the daily motion, what do the yojanas between the two meridians give? Do the same for the time difference due to longitude. If the yojanas around the local circle on the Earth give 60 nāḍikās of longitude time, how many do these yojanas between the two meridians give? And if you know the time, work backward to find the number of yojanas.}{तत्र प्रतियोजनमुदयकालविप्रकर्षभेदस्तुल्य एव सर्वत्र इति स्वदेशभूवृत्तगतैः समरेखास्वदेशान्तरालयोजनैः त्रैराशिकेन देशान्तरसंस्कार आनीयते\Dn{} तद्यथा— यदि स्वदेशभूवृत्तयोजनैः दिनगतिः लभ्यते, तदा देशान्तरयोजनैः कियतीति\Dn{} देशान्तरकालेऽप्येवं त्रैराशिकम्\Dn{} \PrSa{L042}{42}यदि स्वदेशभूवृत्तयोजनैः देशान्तरनाड्यः षष्टिर्लभ्यन्ते, तदामीभिर्देशान्तरयोजनैः कियत्य इति\Dn{} तद्व्यस्तकर्मणा काले ज्ञाते योजनानयनमपि\Dn{}\DDn\,२३\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pL24}{24. The day circle}{Verse 24}{The day circle}{आर्या २४}{स्वाहोरात्रार्धम्}
\Row{Now that he has shown how to find the mean planet and the rest at mean civil sunrise in your own locality as well, he gives four āryā verses to show the interval between mean and true civil sunrise, so that those same positions can be brought to true civil sunrise:}{एवं स्वदेशेऽपि मध्यसावनोदये ग्रहमध्याद्यानयनं प्रदर्श्य तस्यैव स्फुटसावनौदयिकत्वापादनाय मध्यमस्फुटसावनोदयान्तरालं प्रदर्शयितुमार्याचतुष्टयमाह—}
\VerseA{\Lat{iṣṭāpakramavargaṃ vyāsārdhakṛter viśodhya yan mūlam\\\relax viṣuvadudagdakṣiṇatas tad ahorātrārdhaviṣkambhaḥ}Subtract the square of the declination you want from the square of half the diameter and take the root. That is the radius of its day circle, north or south of the equator.}{इष्टापक्रमवर्गं व्यासार्धकृतेर्विशोध्य यन्मूलम्\Dn{}\\ विषुवदुदग्दक्षिणतस्तदहोरात्रार्धविष्कम्भः\DDn\,२४\DDn{}}
\Row{\Mk{mL24.3}{0}{0}{157}{157}He has already shown how to find the declination you want. Where did he show that? At the very beginning of the chapter on the sphere. But he did not show any calculation there. All he did was describe how the planets move. That description, together with the rule of three and the principle of the rule for the Sines, is enough to find the declination. That is what the description was for. Here is the rule of three. If a Sine reckoned from the equinox and equal to the Radius gives a distance from its tip to the equator equal to the Sine of the greatest declination, what distance does the Sine from the same equinox to the point you want on the ecliptic give? That gives you the declination you want.}{इति\Dn{} इष्टापक्रममानयनं पूर्वमेव प्रदर्शितम्\Dn{} क्व पुनरिष्टापक्रमानयनं प्रदर्शितम् ? तदेव हि गोलपादस्यादौ प्रदर्शितम्\Dn{} ननु तत्र न किञ्चिद् गणितकर्म प्रदर्शितम्\Dn{} ग्रहगमनप्रकारकथनमेव केवलं कृतम्\Dn{} तत्कथनेनैव त्रैराशिकज्यार्धसूत्रन्यायसहकृतेनापक्रमानयनस्य सिद्धत्वात् तत्परत्वात् तस्य\Dn{} तत्रैवं त्रैराशिकं— यदि विषुवतः प्रभृत्यर्धज्यया त्रिज्यातुल्यया घटिकामण्डलात् तज्ज्याग्रविप्रकर्षः परमापक्रमज्यातुल्यो लभ्यते, तदा विषुवत एवापक्रममण्डलाभीष्टप्रदेशाग्रज्यया तदग्रविप्रकर्षः कियानितीष्टापक्रमो लभ्यते\Dn{}}
\Row{Why use a Sine in the rule of three? Take mean motion. Even though it is along the arc of its own circle, the rule of three still works for relating mean motions to one another or to the number of days elapsed. Can’t you find the motion south or north here in the same way, using the motion along the arc itself?}{कुतो जीवया त्रैराशिकेनानयनम्\Dn{} यथा— मध्यमगतेः स्ववृत्तचापगताया अपि अन्योन्यं वा अहर्गणेन वा त्रैराशिकेनैव सिद्धिः, एवमत्रापि चापगतयैव गत्या दक्षिणोत्तरगतिरानेतुं न शक्यते\Dn{}}
\HeadD{Laying out the declination Sines}
\Row{\PrEn{L043}{43}\Mk{mL24.12}{612}{612}{0}{0}Here is the answer. To see why, lay out Sines all around the ecliptic, reckoning from both equinoxes. Lay them out with reference to the diameter of the ecliptic that joins the two solstices. On the equator, lay out Sines with reference to the diameter through its crossings with the meridian, and uprights for all of them with reference to the other diameter. Now, on the colure that passes through the solstices, tie one end of a string at the crossing at the end of Gemini, and tie the other the same distance south of the equator. Likewise, run a string north from the end of the other arc and tie it the same distance north of the equator. Half of either string is the Sine of the greatest declination. Tie two more strings, one joining the north ends and one joining the south ends of the first two. Half of either of these is the day radius at the solstice.}{उच्यते— तत्प्रतिपादनायापक्रममण्डले विषुवतोश्च सर्वत्र जीवाः कल्प्याः\Dn{} तत्रापक्रममण्डलस्यायनद्वयान्तं यद् व्याससूत्रं तत्प्रतियोगितया जीवाः कल्प्यन्ते\Dn{} घटिकामण्डले च दक्षिणोत्तरविषुवत्सम्पातव्यासप्रतियोगिन्यः सर्वासामितरव्यासप्रतियोगिन्यश्च कोटयः\Dn{} पुनरयनस्पृग्विषुवन्मण्डले तस्मिन् मिथुनान्तयोगे सूत्रस्यैकमग्रं बद्ध्वा घटिकामण्डलाद्दक्षिणतश्च तावत्यन्तरे बध्नीयात्\Dn{} \PrSa{L043}{43}एवं चापान्तात्प्रभृत्युत्तरतो नीत्वा घटिकामण्डलादुत्तरतश्च तावत्यन्तरे बध्नीयात्\Dn{} तयोरर्धं परमापक्रमज्या\Dn{} तयोरुदगग्रावगाहि याम्याग्रान्तरावगाहि च सूत्रद्वयं बध्नीयात्\Dn{} तदर्धं काष्ठान्त्यस्वाहोरात्रव्यासार्धम्\Dn{}}
\Row{The radius of the ecliptic that reaches the solstice is the hypotenuse. The upright is the radius of the equator less the arrow of the greatest declination. First work out the rule of three for finding the gap between these radii. The point on the circumference touched by the Sine is just as far away. So the rule of three goes like this: if the whole radius as hypotenuse gives a base equal to the Sine of the greatest declination, what does half of it, equal to the Sine of one sign, give? And so on. The base for half that radius is just the declination at the end of Aries and the like.}{तत्रायनावधिकमपक्रममण्डलव्यासार्धं कर्णः\Dn{} परमापक्रमशरोनं घटिकामण्डलव्यासार्धं च कोटिः, तद्व्यासार्धान्तरालानयनत्रैराशिकमेव प्रथमं निरूप्यताम्\Dn{} तद्गतज्यार्धस्पृष्टपरिधिप्रदेशस्यापि तावानेव विप्रकर्ष इति\Dn{} तत्रैवं त्रैराशिकम्— यदि तद्व्यासार्धेन सकलेन कर्णभूतेन परमापक्रमज्यातुल्या भुजा लभ्यते, तदैकराशिज्यातुल्येन तदर्धेन कियतीत्यादि\Dn{} मेषान्ताद्यपक्रम एव तद्व्यासार्धार्धस्य भुजात्वेन लभ्यते\Dn{}}
\Row{\Mk{mL24.25}{0}{0}{158}{158}The same goes wherever you use Sines in a rule of three to find the gap between two circles. Take the radii themselves for the hypotenuse and upright. A segment of the first diameter string serves as the wish, and its distance from the other diameter string is the fruit of the wish. That is also how far the point where the tip of that Sine touches its circumference lies from the circle of the upright. So take any two circular figures of equal size with the same center. From the point where the common diameter meets the circumference, take the Sine to the desired point on the circumference of the circle chosen for the hypotenuse. That Sine is the wish. The measure is the radius of that circle as hypotenuse, and the fruit is the distance of its tip from the other diameter. The result is the distance from the tip of the desired Sine, or from the point it touches on the circumference, to the nearest point within the other circle. If you set out the base, upright, and hypotenuse using the radius where the gap is greatest, the construction is simpler and the reasoning for the rule of three is easy to see. That is why, in “on half the diameter” and “as many as you want,” he shows how to lay out Sines on half the diameter.}{एवं सर्वत्र जीवाभिः त्रैराशिके ययोर्वृत्तयोरन्तरालविषयं त्रैराशिकं तद्व्यासार्धयोरेव कर्णकोटिकल्पनया इच्छात्मकस्यापि तद्व्याससूत्रैकदेशस्य इतरव्याससूत्राद् विप्रकर्ष इच्छाफलत्वेनानेयः\Dn{} स एव तदिच्छाज्याग्रपरिधिसंयोगस्यापि तत्कोटिवृत्ताद् प्रकर्षः\Dn{} एवं सर्वत्र द्वयोर्द्वयोः वृत्तक्षेत्रयोः तुल्यपरिमाणयोः सदेशनाभिकयोः साधारणव्यासाग्रस्पृष्टपरिधिप्रदेशात् कर्णत्वेन कल्पितवृत्तस्याभीष्टपरिधिप्रदेशान्तज्ययेच्छाभूतया तद्वृत्तव्यासार्धेन कर्णभूतेन च प्रमाणेन तदग्रस्येतरव्यासविप्रकर्षेण फलेन चेष्टज्याग्रस्य तत्स्पृष्टपरिधिप्रदेशस्य वा इतरवृत्तस्य तत्परिध्यन्तरालप्रदेशेषु योऽवयवः समीपगः तस्मात् स्वविप्रकर्षः स्यात्\Dn{} तत्र भुजाकोटिकर्णेषु तत्परमान्तरालव्यासार्धसंश्रितया कल्प्यमानेषु कल्पनालाघवात् त्रैराशिकयुक्तेः सुगमत्वं स्यात्\Dn{} अत एव विष्कम्भार्धे यथेष्टानीति विष्कम्भार्धे ज्यार्धानां कल्पनं प्रदर्शितम्\Dn{}}
\HeadD{The radius of the day circle}
\Row{\PrEn{L044}{44}Now suppose you know how far the point you want on the ecliptic lies from the middle of the sphere of the wind, from the track of the equator. The rotating sphere of the wind carries that point around, and the circle it traces is called its day circle. It is smaller than the equator, since it lies entirely on one side of the sphere of the wind. Here he shows how to find its radius. “The declination you want” is the declination of the planet or star at that moment, its distance from the middle of the sphere of the wind. Subtract its square from “the square of half the diameter and take the root.” The result is exactly “the radius of its day circle” for that planet or star. By \emph{ahorātra}, “day and night,” he means the day circle. Its radius, half its diameter, lies “north or south of the equator.” When lights are north of the equator, their day circles lie entirely to the north. For those in the southern half of the sphere, the circles lie entirely to the south, since a day circle is smaller in circumference than a great circle of the sphere. Even when two circles are on the same sphere, only circles that match it in diameter and circumference have two crossings half a circle apart. So the day circles of the lights between the poles are smaller the closer they are to a pole, and larger the closer they are to the equator.}{एवमपक्रममण्डलस्येष्टप्रदेशस्य वायुगोलमध्यप्रदेशाद् घटिकामण्डलमार्गात् विप्रकर्षे ज्ञाते सति भ्रमता वायुगोलेन भ्राम्यमाणस्य तदवयवस्य यद् भ्रमणवृत्तं तत् तस्याहोरात्रवृत्तमित्युच्यते\Dn{} तद् घटिकामण्डलादल्पपरिमाणं वायुगोलैकपार्श्व एव परिसमाप्तत्वात्\Dn{} तद्व्यासार्धानयनमिह प्रदर्श्यते\Dn{} इष्टापक्रमवर्गं ग्रहाणां ताराणां वा योऽपक्रमस्तात्कालिको वायुगोलमध्याद् विप्रकर्षः स इष्टापक्रमः ; तस्य वर्गं व्यासार्धस्य कृतेर्विशोध्य मूलीकृत्य लब्धं यन्मूलं तदेव तस्य ग्रहस्य नक्षत्रस्य वा अहोरात्रार्धविष्कम्भः\Dn{} \PrSa{L044}{44}अहोरात्रशब्देन अहोरात्रवृत्तमुच्यते\Dn{} तस्यार्धविष्कम्भः तद्व्यासार्धं विषुवदुदग्दक्षिणतो गतः\Dn{} विषुवत उदग्गतानां ज्योतिषां स्वाहोरात्रवृत्तं कार्त्स्न्येनोदगेव गतम्\Dn{} दक्षिणगोलगतानां च दक्षिणत एव तद्गोलपरिणाहादल्पत्वादहोरात्रवृत्तस्य\Dn{} एकगोलगतयोरपि द्वयोर्वृत्तयोः तद्गोलपरिणाहाभ्यां तुल्यव्यासपरिणाहयोरेव मण्डलार्धान्तरितौ सम्पातौ स्तः\Dn{} एवं ध्रुवद्वयीमध्यगतानां ज्योतिषां स्वाहोरात्राणि ध्रुवासक्तिवशादल्पप्रमाणानि घटिकामण्डलासक्तिक्रमेण महाप्रमाणानि च\Dn{}}
\Row{But why show how to find the upright here? “The square of the base plus the square of the upright” already gives it. This verse is not there to teach a calculation. It is there just to show the figure. You are to lay out a figure with the declination for its base and the radius for its hypotenuse. Not the figure with the declination for its base and the Sine you want for its hypotenuse, where the rule of three gave you the declination you wanted. Where, then, do you put the hypotenuse or upright for that declination base? All he means to show here is where they go and which circle has a radius equal to that upright. So “Subtract the square of the declination you want from the square of half the diameter and take the root” means just this. Take the figure with the declination for its base and the radius of the sphere for its hypotenuse: its upright is the radius of the day circle. Whatever your object is, a planet or a star, its upright is the radius of its day circle. If that light is north of the equator, its circle, too, is to the north. And the circle is just as far from the equator as the light is. So all he is showing here is the nature of the circle whose radius is the upright.}{कुतः पुनरिह कोट्यानयनं प्रदर्शितं, ‘यश्चैव भुजावर्ग’ इत्यनेनैव सिद्धत्वात्\Dn{} न चैतत्सूत्रं गणितप्रदर्शनपरं, तत्क्षेत्रप्रदर्शनपरमेव\Dn{} अत्रापक्रमभुजकं व्यासार्धकर्णकमपि यत्किञ्चित्क्षेत्रं कल्पनीयम्\Dn{} न पुनरपक्रमभुजकमिष्टज्याकर्णकमेव ; यद्गतेन त्रैराशिकेनेष्टापक्रम आनीतः\Dn{} क्व पुनस्तर्हीष्टापक्रमभुजायाः कर्णः तत्कोटिर्वा कल्प्या इति तत्प्रदेशतत्कोटितुल्यव्यासार्धवृत्तप्रदर्शनपरमेवेदम्\Dn{} तस्माद् इष्टापक्रमवर्गं व्यासार्धकृतेर्विशोध्य यन्मूलमित्यस्यायमेवार्थः\Dn{} इष्टापक्रमभुजकस्य गोलव्यासार्धकर्णकस्य या कोटिः सा तदहोरात्रार्धविष्कम्भः\Dn{} यदिष्टत्वेन विवक्षितं ग्रहो वाप्युडु वा तस्याहोरात्रवृत्तस्य यद् व्यासार्धं तत् तस्य कोटिः\Dn{} यदि तज्ज्योतिर्विषुवत एव उदग्गतं तर्हि तद्वृत्तमप्युदग्गतमेव\Dn{} तद्विषुवतो यावद्विप्रकृष्टं तावद्विप्रकृष्टं च तदिति तत्कोटिमण्डलस्वरूपमेवेह प्रदर्शितम्\Dn{}}
\Row{The hypotenuse runs to the tip of the upright. So the radius from the center of the sphere to the day circle is the hypotenuse. The base is the gap between the hypotenuse and the upright. So it is the gap between the diameter string of the equator and that of the day circle that is the base. And that gap equals the Sine of the declination. So the Sine of the declination itself is the base. The string from the center of the equator to the tip of the Sine of the declination is the radius. The circle traced by its revolving tip is the day circle itself.}{कर्णश्च कोट्यग्रगः\Dn{} तस्माद् गोलमध्यादहोरात्रवृत्तावधि यद्व्यासार्धं स कर्णः\Dn{} कर्णकोट्यन्तरालतुल्या हि भुजा\Dn{} तस्माद् घटिकामण्डलव्याससूत्रस्य स्वाहोरात्रव्याससूत्रस्य च यद्विवरं सा भुजा\Dn{} अपक्रमज्यातुल्यं च तद्विवरम्\Dn{} अतोऽपक्रमज्यैव तद्भुजा\Dn{} घटिकामण्डलमध्यादपक्रमज्याग्रान्तं सूत्रं व्यासार्धम्\Dn{} तदग्रभ्रमणवृत्तमेव स्वाहोरात्रवृत्तम्\Dn{}}
\Row{\PrEn{L045}{45}Then shouldn’t the day circle be as large as the equator, since it is traced by the tip of the radius as it turns? No, because the hypotenuse is tilted. The other end of the radius string as it turns is not the center of that circle. That other end is a distance equal to the declination you want from the center of the circle traced by the tip. The string that measures that distance runs at right angles to the circle. So it is the upright of that hypotenuse that is the radius of the circle. Just as the radius of the circle traced by a whirling firebrand is smaller than the firebrand itself, so when the wind Pravaha whirls the tilted radius of the sphere, the hypotenuse, the circle it traces has a smaller radius than the sphere. That is how he shows what the day circle is.}{\PrSa{L045}{45}तर्हि तदहोरात्रवृत्तमपि घटिकामण्डलतुल्यम् ; यतः तदग्रभ्रमणवृत्तमेतत्\Dn{} नैतदस्ति तिर्यक्त्वात् तस्य कर्णस्य\Dn{} भ्रमतस्तस्य व्यासार्धसूत्रस्य यदितरदग्रं तद्वृत्तस्य तन्नाभिकत्वाभावात्\Dn{} तद्व्यासार्धाग्रभ्रमणवृत्तस्य केन्द्रादिष्टापक्रमतुल्यान्तरे हि तद्व्यासार्धस्येतराग्रम्\Dn{} तद् विप्रकर्षसूत्रं च तद्वृत्ताद्विपरीतदिक्कम्\Dn{} अतस्तत्कर्णस्य कोटिरेव तद्वृत्तव्यासार्धम्\Dn{} यथालातचक्रस्य व्यासार्धं भ्राम्यमाणादुन्मुकादल्पपरिमाणमेव स्यादेवं प्रवहवायुना भ्राम्यमाणस्य तिर्यग्भूतस्य गोलव्यासार्धस्य कर्णात्मकस्य भ्रमणवृत्तव्यासार्धमपि तद्वृत्तव्यासार्धादल्पमेवेति स्वाहोरात्रवृत्तं प्रदर्शितम्\DDn\,२४\DDn{}}
\HeadC{pL25}{25. The rising of the signs at La\9036\105k\81\001}{Verse 25}{The rising of the signs at Laṅkā}{आर्या २५}{लङ्कोदयप्राग्ज्याः}
\Row{\Mk{mL25.1}{613}{613}{0}{0}There are three equinoctial circles: the equator, the colure through the two solstices, and the colure through the two equinoxes. The two colures stand squarely across the equator, at right angles to it. The equator and the colure through the equinoxes divide the sphere of the wind into four quarters, and the ecliptic cuts through two of them as well. The half from Aries onward cuts one quarter along an arc. The six signs from Libra onward cut the quarter opposite it. The gap between the equator and the ecliptic is small, and the gap between the ecliptic and the colure it meets at the colure’s midpoint is large. You can see the division between the two gaps on the solstitial colure.}{यानि त्रीणि विषुवन्मण्डलानि घटिकामण्डलमयनद्वयस्पृष्टं विषुवद्द्वयस्पृष्टं च तेषु घटिकामण्डलविपरीते समतिरश्चीने एवेतरे\Dn{} तत्र घटिकामण्डलेन विषुवत्स्पृष्टेन च विभक्तस्य वायुगोलस्य ये चत्वारः खण्डाः तेषु द्वावपक्रममण्डलेनापि भेदितौ\Dn{} तेष्वेकः पादो मेषाद्यर्धेन धनुराकारेण विदारितः\Dn{} तौल्यादिराशिषट्केण तत्प्रतियोगिदिग्गतः पादश्च\Dn{} तत्र घटिकामण्डलापक्रममण्डलान्तरालमल्पम् अपक्रममण्डलस्य स्वमध्यस्पृष्टविषुवन्मण्डलस्य चान्तरालं महत्\Dn{} तद्विभागश्च अयनस्पृष्टविषुवन्मण्डले दृश्यः\Dn{}}
\Row{The gap between its crossing with the ecliptic and its crossing with the equator measures 24 degrees on its circumference. From its crossing with the equinoctial colure to the solstice on the ecliptic is 66 degrees on its circumference. That is how the 90-degree quarter of the solstitial colure is divided. The rule of three for the smaller figure has already been shown. The other gap is also used to find the time the ecliptic takes to turn, so now he shows the rule of three for that gap:}{स्वस्यापक्रममण्डलस्य च यः संयोगः स्वस्य घटिकामण्डलस्य च यः संयोगः तदन्तरालं तत्परिधौ चतुर्विंशतिभागमितम्\Dn{} स्वस्य विषुवत्स्पृष्टमण्डलस्य च यः संयोगः तस्यापक्रममण्डलगतायनस्य च यदन्तरालं तत्परिधौ षट्षष्टिभागमितम्\Dn{} एवमयनगतविषुवन्मण्डलपरिधेः पादस्य नवतिभागमितस्य विभागः, तत्राल्पक्षेत्रगतं त्रैराशिकं प्रदर्शितम्\Dn{} तदितरान्तरालस्याप्यपक्रममण्डलभ्रमणकालोपयोगाद् तद्गतं त्रैराशिमिदानीं प्रदर्श्यते—}
\VerseA{\Lat{iṣṭajyāguṇitam ahorātravyāsārdham eva kāṣṭhāntyam\\\relax svāhorātrārdhahṛtaphalam ajāl laṅkodayaprāgjyāḥ}Multiply the day radius at the solstice by the Sine you want and divide by the radius of its own day circle. What comes out are the eastward Sines of the risings at Laṅkā, from Aries on.}{इष्टज्यागुणितमहोरात्रव्यासार्धमेव काष्ठान्त्यम्\Dn{}\\ स्वाहोरात्रार्धहृतफलमजाल्लङ्कोदयप्राग्ज्याः\DDn\,२५\DDn{}}
\Row{\PrEn{L046}{46}Here too the wish is the base Sine drawn from the equinox to the point you want on the ecliptic, and the measure is the radius itself. The fruit is the Sine of the other gap, the one that measures 66 degrees, which is the upright corresponding to the Sine of the greatest declination. The fruit of the wish is a Sine on the day circle itself. It starts from the equinoctial colure. That is one rule of three. Here he applies two rules of three at once. In the second, the wish is that very Sine on the day circle. The measure is the radius of the day circle, and the fruit is the Radius. The fruit of the wish is the Sine of the time, in breaths, that it takes for the ecliptic arc of the Sine you want to turn.}{\PrSa{L046}{46}इति\Dn{} अत्रापि विषुवतः प्रवृत्तापक्रममण्डलेष्टप्रदेशभुजाज्यैवेच्छा प्रमाणमपि व्यासार्धमेव\Dn{} इतरान्तरालभागस्य षट्षष्टिभागमितस्य ज्या परमापक्रमज्यायाः कोटिः फलम्\Dn{} इच्छाफलं तु स्वाहोरात्रवृत्तगता ज्या\Dn{} विषुवत्स्पृष्टविषुवन्मण्डलतः प्रवृत्ता इत्येकं त्रैराशिकम्\Dn{} अत्र त्रैराशिकद्वयं युगपत् क्रियते\Dn{} इयं स्वाहोरात्रगतैव ज्येच्छा\Dn{} स्वाहोरात्रविष्कम्भार्धं प्रमाणम् ; व्यासार्धं फलम्\Dn{} इच्छाफलमपक्रममण्डलगतेष्टज्या चापस्य भ्रमणकालासूनां जीवा\Dn{}}
\HeadD{Measuring the turn in breaths}
\Row{\Mk{mL25.21}{614}{614}{0}{0}The day circle is smaller than the equator, but both take exactly the same time to turn. It is like turning a pot. Its belly, mouth, and bottom are different in circumference, but they take the same time to go around. So the day circle too takes 21,600 breaths to go around. It takes one breath, then, to turn through 1/21,600 of that circle. Since the minutes on that circle are smaller, the same Sine will measure more in those minutes. Here is the rule of three. If the equatorial minutes in the day radius give as many minutes of that circle as there are in the Radius, how many minutes of the day circle do you get for the upright, measured in equatorial minutes, of the triangle with the declination you want for its base and the Sine you want on the ecliptic for its hypotenuse? In the first rule the radius is the divisor; in this one it is the multiplier. That leaves the day radius at the solstice as the only multiplier of the Sine you want. The divisor is “the radius of its own day circle.” The result, in minutes of the day circle, is the east–west upright for which the Sine you want is the hypotenuse.}{स्वाहोरात्रवृत्तस्य घटिकामण्डलादल्पत्वेऽपि तदुभयभ्रमणकालस्तुल्य एव\Dn{} यथा घटस्य भ्राम्यमाणस्य तदुदरस्य च बिलस्य च बुध्नस्य च परिणाहभेदेऽपि भ्रमणकालस्तुल्यः\Dn{} एवं स्वाहोरात्रस्यापि भ्रमणे खखषट्घनतुल्या एवासवः\Dn{} तस्मात् तस्य खखषट्घनांशस्य भ्रमणकाल एकः प्राणः\Dn{} ततस्तद्गतानां कलानामल्पत्वात् ताभिर्मीयमाना सा जीवा महती स्यात्\Dn{} तत्रैवं त्रैराशिकम्— यदि स्वाहोरात्रव्यासार्धगताभिः घटिकामण्डलकलाभिः स्ववृत्तकला व्यासार्धतुल्यसङ्ख्या लभ्यन्ते तदेष्टापक्रमभुजकस्यापक्रमगतेष्टज्याकर्णकस्य कोट्या घटिकामण्डलकलामितया स्वाहोरात्रवृत्तगतकलामिता कियतीति\Dn{} पूर्वत्र व्यासार्धं भागहारः, अत्र गुणकार इति, इष्टज्यायाः काष्ठान्त्यस्वाहोरात्रार्धमेव गुणकारः\Dn{} स्वाहोरात्रार्धं भागहारः, फलं स्वाहोरात्रकलामिता पूर्वापरायता इष्टज्याकर्णस्य कोटिः\Dn{}}
\Row{\PrEn{L047}{47}Turn that into an arc, and you have the arc of the upright in minutes of the day circle. Each of those minutes takes one breath to turn. That many breaths, then, is how long the arc of the upright on the day circle takes to turn. The ecliptic arc corresponding to the Sine you want takes just as long, since the two arcs start and finish turning together. They finish together simply because they share that endpoint. They start together because their other ends both start at the equinoctial colure. Since that colure stands straight across the equator, its whole eastern half rises at once. And its whole other half sets at once. So although the starting ends are separate, they rise together, and the two pieces of arc take exactly the same time to turn.}{तच्चापीकृतं स्वाहोरात्रकलामितं तत्कोटिचापम्\Dn{} तेषां हि प्रत्येकं भ्रमणकालः प्राणः\Dn{} ततस्तावद्भिः प्राणैः स्वाहोरात्रगतं तत्कोटिचापं भ्रमति\Dn{} तत्तुल्यश्चेष्टज्यासम्बन्ध्यपक्रमचापभ्रमणकालः ; यत उभयोरपि भ्रमणारम्भ परिसमाप्तिश्च युगपत् स्यात्\Dn{} परिसमाप्त्योरुभयोर्यौगपद्यमुभयोरग्रस्य संश्लिष्टत्वादेव सिद्धम्\Dn{} आरम्भस्य यौगपद्यं पुनरितराग्रयोर्विषुवन्मण्डलादेव प्रवृत्तत्वात्\Dn{} \PrSa{L047}{47}विषुवन्मण्डलस्य हि घटिकामण्डलसमतिरश्चीनत्वात् प्रागर्धं कृत्स्नं युगपदेवोदेति\Dn{} इतरदर्धं कृत्स्नं युगपदेवास्तमेति च\Dn{} एवं विश्लिष्टाग्रयोरप्युदयस्य यौगपद्यात् तदुभयचापखण्डयोर्भ्रमणकालस्तुल्य एव\Dn{}}
\Row{That is why he says “from Aries on”: the starts must be simultaneous. “Aries” stands for the point of the equinox. By saying “Sines” he hints that they can be turned into arcs. “Eastward” tells you the direction in which the Sine extends. The arc of the result is on the day circle. Since the hypotenuse, the Sine you started with, runs slantwise to it, the corresponding arc can be longer and still take just as long to turn. That is what “eastward” shows.}{आरम्भस्य यौगपद्याय ह्यजादित्युक्तम्\Dn{} अजशब्देन विषुवत्प्रदेश उपलक्ष्यते\Dn{} ज्याशब्देन चापीकरणयोग्यत्वं सूचितम्\Dn{} प्राक्शब्देन जीवायाः प्रागायतत्वमुच्यते\Dn{} स्वाहोरात्रसम्बन्धिफलचापस्य यावता कालेन भ्रमणमिष्टज्याकर्णस्य तिर्यक्त्वात् तत्सम्बन्धिचापस्य महतोऽपि तावतैव कालेन भ्रमणं युक्तमिति प्राग्ग्रहणेन द्योत्यते\Dn{}}
\HeadD{How the directions are fixed}
\Row{The ordering of the directions, starting with east, comes from the rotation driven by the wind Pravaha. That is exactly why the day circles run east and west. It is relative to them that the ecliptic is slanted. For a place on the equator, every day circle runs straight east and west. Farther north, the upper part of a day circle tips down to the south and the lower part tips up to the north, in proportion to the latitude. This takes its high and low points out of line directly above and below one another. Even so, its east and west sides still lie east and west. And that is why the upper and lower parts also lie south and north of one another. The upper part is south of the lower, and the lower part is north of the upper. So this is what fixes the directions everywhere, as he shows simply by calling the Sine of the day circle “eastward.”}{प्रागादिदिग्व्यवस्था च प्रवहवायुभ्रमणवशादेव\Dn{} अत एव स्वाहोरात्रवृत्तानां पूर्वापरत्वम्\Dn{} तदपेक्षयैवापक्रममण्डलस्य तिर्यक्त्वमपि\Dn{} निरक्षदेशापेक्षया सर्वाण्यपि स्वाहोरात्रमण्डलानि पूर्वापरायतान्येव\Dn{} उत्तरतः पुनरक्षमहत्त्वानुरूपं स्वाहोरात्रोपरिभागस्य दक्षिणतोऽवनामः, अधोभागस्योत्तरत उन्नामश्च स्यात्\Dn{} अतस्तस्योन्नतप्रदेशस्यावनतप्रदेशस्य चाध ऊर्ध्वत्वं विहन्येत\Dn{} तथापि पूर्वापरपार्श्वयोः पूर्वापरत्वं स्यादेव\Dn{} अत एवोर्ध्वप्रदेशस्याधोभागस्य च परस्परं दक्षिणोत्तरत्वं च स्यात्\Dn{} अधोभागाद्दक्षिणत एवोर्ध्वभागः, ऊर्ध्वभागादुत्तरत एवाधोभागश्चेति\Dn{} तद्वशादेव सर्वत्रापि दिङ्नियम इति च स्वाहोरात्रजीवायाः प्रागायतत्वोक्त्यैव द्योतितः\DDn\,२५\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL26}{26. The Earth Sine}{Verse 26}{The Earth Sine}{आर्या २६}{क्षितिज्या}
\Row{So far I have shown why the parts of the ecliptic near an equinox take less time to turn, and why the time grows as you go farther from it. To show what further difference latitude makes, here is how to find the breaths in half the loss or gain:}{एवमपक्रममण्डलावयवानां विषुवत्प्रत्यासन्नप्रदेशस्य भ्रमणकालस्याल्पत्वं ततः क्रमेण महत्त्वं च तत्त्वतः प्रदर्श्य साक्षे देशे पुनस्ततोऽपि विशेषं प्रदर्शयितुं क्षयवृद्ध्यर्धासवः प्रदर्श्यन्ते—}
\VerseA{\Lat{iṣṭāpakramaguṇitām akṣajyāṃ lambakena hṛtvā yā\\\relax svāhorātre kṣitijā kṣayavṛddhijyā dinaniśoḥ sā}Multiply the Sine of the latitude by the declination you want and divide by the colatitude. That is the Earth Sine on its own day circle, the Sine by which day and night shrink and grow.}{इष्टापक्रमगुणितामक्षज्यां लम्बकेन हृत्वा या\Dn{}\\ स्वाहोरात्रे क्षितिजा क्षयवृद्धिज्या दिननिशोः सा\DDn\,२६\DDn{}}
\Row{\PrEn{L048}{48}The reasoning for the Earth Sine is just like the reasoning for the declination. In both cases you have two circles on the surface of the sphere, each as large around as the sphere itself, with their crossings half a turn apart. And in both cases you use the rule of three to find the distance between the circles, starting from a crossing. The only difference is what serves as the wish and the measure. There they are hypotenuses; here they are uprights. In both cases a base is the fruit, and a base is also the fruit of the wish.}{\PrSa{L048}{48}इति\Dn{} अपक्रमयुक्तिवदेव क्षितिज्यायुक्तिरपि, उभयत्रापि गोलपृष्ठगतयोः गोलतुल्यपरिणाहयोः द्वयोर्वृत्तयोश्चक्रार्धान्तरितसम्पातत्वात्\Dn{} तत्सम्पातात् प्रभृति तदन्तरालानयनविषयत्वात् त्रैराशिकस्य\Dn{} तथापि तस्य चास्य चेच्छाप्रमाणभेदादेव भेदः\Dn{} तत्र हि कर्णात्मके इच्छाप्रमाणे, अत्र कोट्यात्मके\Dn{} उभयत्रापि भुजैव प्रमाणफलमिच्छाफलमपि\Dn{}}
\Row{For the Earth Sine lies on the day circle, runs at right angles to the six o’clock circle, and spans the gap between that circle and the horizon. The hypotenuses are the Sines that lie on the horizon. The upright runs in the direction of a diameter of the six o’clock circle. The base is the Earth Sine, running from the six o’clock circle to its tip on the horizon.}{स्वाहोरात्रवृत्तगतत्वात् , क्षितिज्याया उन्मण्डलविपरीतदिक्कत्वात् , क्षितिजोन्मण्डलान्तरालावगाहित्वाच्च\Dn{} क्षितिजगतानां ज्यानामेव कर्णत्वम्\Dn{} उन्मण्डलव्यासानुरूपा च कोटिः\Dn{} उन्मण्डलात् प्रभृति क्षितिजाग्रा क्षितिज्या भुजा\Dn{}}
\Row{\Mk{mL26.13}{615}{615}{0}{0}To lay out the triangle that gives the fruit for the measure, fasten one end of a string at the northern cross of the horizon. Take it up through the inside of the sphere and fasten the other end on the meridian, as far above the six o’clock circle as the horizon is below it. The lower half of the string is the base of the triangle whose hypotenuse is the radius of the horizon. Subtract the arrow of the string from the radius of the six o’clock circle to get the upright. This equals the Sine of the colatitude, since it is the upright corresponding to the latitude. It is the measure here. Its base, equal to the Sine of the latitude, is the fruit.}{अत्र प्रमाणफलक्षेत्रप्रदर्शनाय क्षितिजोत्तरस्वस्तिके सूत्रस्यैकमग्रं बद्ध्वा गोलान्तरुपरि नीत्वा उन्मण्डलादूर्ध्वं क्षितिजतुल्यान्तरे दक्षिणोत्तरवृत्तेऽन्यदग्रं बध्नीयात्\Dn{} तस्याधोगतमर्धं क्षितिजव्यासार्धकर्णस्य भुजा\Dn{} तच्छरोनं उन्मण्डलव्यासार्धं कोटिः\Dn{} सा च लम्बज्यातुल्या, अक्षकोटित्वात्\Dn{} सेह प्रमाणम्\Dn{} अक्षज्यातुल्या तद्भुजा फलम्\Dn{}}
\Row{The wish, equal to the declination you want, is the Sine that runs on the six o’clock circle from its crossing with the equator as far as the day circle. It runs in the direction of a diameter of the six o’clock circle, since it is the Sine of an arc of that circle. As before, you can lay it off along the northern radius of the six o’clock circle. That gives you the triangle in the northern half of the sphere with the Earth Sine as its base.}{उन्मण्डलघटिकामण्डलसम्पातात् प्रभृति स्वाहोरात्रावधिज्योन्मण्डलगता इष्टापक्रमतुल्येच्छा\Dn{} सा च उन्मण्डलव्यासानुसारिणी, उन्मण्डलपरिध्येकदेशस्य ज्यात्वात्\Dn{} सापि पूर्ववदुन्मण्डलोदग्व्यासार्धे वा कल्प्या\Dn{} एवं उत्तरगोलगतं क्षितिज्याभुजकं क्षेत्रं प्रदर्शितम्\Dn{}}
\Row{In the southern half, fasten one end of a string at the southern cross of the horizon, take it down, and fasten it on the meridian as far below the six o’clock circle as the horizon is above it. Here the upper half of the string is the fruit. The upright is the radius of the six o’clock circle less the arrow of the string. That is the measure. The wish is just the Sine of the desired declination on the six o’clock circle. The Earth Sine itself, on the day circle, is the fruit of the wish. In both halves the hypotenuse is the Sine of the Sun’s amplitude on the horizon.}{दक्षिणगोलेऽपि क्षितिजदक्षिणस्वस्तिके सूत्रस्यैकमग्रं बद्ध्वा अधो नीत्वा उन्मण्डलादधोऽपि क्षितिजान्तरे दक्षिणोत्तरवृत्ते बध्नीयात्\Dn{} अत्र तदुपर्यर्धं फलम्\Dn{} उन्मण्डलव्यासार्धं तच्छरोनं कोटिः\Dn{} सैव प्रमाणम्\Dn{} उन्मण्डलवृत्तस्थेष्टापक्रमज्यैवेच्छा\Dn{} स्वाहोरात्रमण्डलगतैवैच्छाफलात्मिका क्षितिज्या\Dn{} उभयत्रापि क्षितिजगतार्काग्रज्यैव कर्णः\Dn{}}
\Row{\PrEn{L049}{49}Since the hypotenuse is not known, the upright alone serves as the wish. That is precisely why the measure too is an upright, the radius less the arrow. Otherwise the wish and the measure would not be of the same kind. If you find the Sun’s amplitude first, its Sine is the wish and the radius of the horizon is the measure. Even then the Sine of the latitude is still the fruit. And the Earth Sine is still the fruit of the wish.}{तत्र कर्णस्य अज्ञातत्वादेककोट्या इच्छात्वम्\Dn{} अत एव शरोनव्यासार्धस्य कोट्यात्मकस्य प्रमाणत्वं च\Dn{} इतरथेच्छाप्रमाणयोः समानजातित्वं न स्यादिति\Dn{} यदि प्रथममर्काग्रानीयते तर्हि तस्या इच्छात्वं क्षितिजव्यासार्धस्य प्रमाणत्वं च\Dn{} \PrSa{L049}{49}तदाप्यक्षज्यैव फलम्\Dn{} क्षितिज्यैवेच्छाफलमपि\Dn{}}
\Row{The “Earth Sine” is a Sine that has to do with the Earth. It lies “on its own day circle.” It is the “Sine by which day and night shrink and grow.” For the time it takes to turn through its arc is the amount by which they shrink and grow.}{सा क्षितिजा क्षितिसम्बन्धिनी ज्या\Dn{} सा स्वाहोरात्रे स्थिता\Dn{} सा हि दिननिशोः क्षयवृद्धिज्या\Dn{} तच्चापभ्रमणकालेन हि दिननिशोः क्षयवृद्धी स्याताम्\Dn{}}
\HeadD{From the Earth Sine to time}
\Row{As a heavenly body turns on its day circle, it must spend as much time above the six o’clock circle as it does below. That is because the six o’clock circle passes through the side points of its day circle. So the body rises where it touches the horizon, at whatever distance that is from the six o’clock circle. In the northern half of the sphere that point is below the six o’clock circle. Once the body has risen there, the time it takes to reach the six o’clock circle is the excess in half the daylight. For it takes a quarter of a full day to turn from the six o’clock circle to the meridian. At the equator, half the daylight lasts just that long for every body. At a place with latitude, though, the horizon in the northern half of the sphere lies lower, so half the daylight is longer by the time it takes to turn through the gap between the six o’clock circle and the horizon. In the southern half the horizon is above the six o’clock circle, so half the daylight is shorter by the time it takes to turn through that gap.}{स्वाहोरात्रे भ्रमतां ज्योतिषामुन्मण्डलादूर्ध्वभ्रमणकालस्य अधोगतस्वाहोरात्रभ्रमणकालस्य च तुल्यतया भाव्यम्\Dn{} तत्पार्श्वगतत्वादुन्मण्डलस्य\Dn{} तत उन्मण्डलाद् यावत्यन्तरे क्षितिजं स्पृशति तत्र हि उदयः\Dn{} तत्प्रदेशश्चोत्तरगोले उन्मण्डलादधोगत एव\Dn{} तत्रोदितस्य ज्योतिष उन्मण्डलप्राप्तिर्यावता कालेन तावता दिनार्धस्याधिक्यं स्यात्\Dn{} उन्मण्डलदक्षिणोत्तरमण्डलान्तरालभ्रमणकालो हि अहोरात्रपादः\Dn{} निरक्षदेशे तत्तुल्यमेव दिनार्धं सर्वेषामपि\Dn{} साक्षदेशे पुनरुत्तरगोले क्षितिजस्य अधोगतत्वाद् उन्मण्डलक्षितिजान्तरालभ्रमणकालेनाधिकम्\Dn{} दक्षिणगोले तु उन्मण्डलादूर्ध्वगतत्वात् क्षितिजस्य तदन्तरालभ्रमणकालेन न्यूनं च\Dn{}}
\Row{How, then, do you find that time? “On its own day circle” hints at that calculation too. The Earth Sine lies on its own day circle. And the day circle has a smaller circumference than the sphere. So the same principle applies here as for risings at Laṅkā: the Earth Sine counts for more when you measure it in minutes of its own circle than when you measure it in minutes of the sphere. That is because the minutes you measure with on its own circle are smaller. So use the rule of three here too, as for the eastward Sines of the risings at Laṅkā.}{कथं पुनस्तद्भ्रमणकाल आनीयते\Dn{} तदानयनमपि स्वाहोरात्र इत्यनेन सूचितम्\Dn{} स्वाहोरात्रे स्थिता हि क्षितिज्या\Dn{} स्वाहोरात्रवृत्तं च गोलपरिणाहादल्पम्\Dn{} तस्माल्लङ्कोदयन्यायेनात्रापि गोलकलाभिर्मितायाः क्षितिज्यायाः स्वकलाभिर्मीयमानाया आधिक्यं स्यात्\Dn{} मापकभूतानां स्वकलानामल्पत्वात्\Dn{} इति लङ्कोदयप्राग्ज्यावदत्रापि त्रैराशिकम्\Dn{}}
\Row{\Mk{mL26.56}{616}{616}{159}{159}Here is how the rule of three goes: if as many minutes of the sphere as there are in the day radius give as many minutes of the day circle as there are in the Radius, how many minutes of the day circle do you get from as many minutes of the sphere as there are in the Earth Sine? The radius of the sphere is the multiplier. The radius of the day circle is the divisor. The result is the Sine of the arc between the horizon and the six o’clock circle, measured in units of 1/21,600 of its own day circle. Turn that Sine into its arc and you have the breaths it takes to turn through it, since “In a breath a star goes one minute” tells us that a minute and a breath are equal.}{त्रैराशिकवाचोयुक्तिश्चैवम्~— यदि स्वाहोरात्रव्यासार्धतुल्याभिर्गोलकलाभिस्त्रिज्यातुल्याः स्वाहोरात्रवृत्तकला लभ्यन्ते, तदा क्षितिज्यातुल्याभिर्गोलकलाभिः कियत्यः स्वाहोरात्रवृत्तकला लभ्या इति\Dn{} तत्र व्यासार्धं गुणकारः\Dn{} स्वाहोरात्रमितव्यासार्धं भागहारः\Dn{} फलं स्वाहोरात्रवृत्तगता स्वकखखषट्घनांशप्रमिता क्षितिजोन्मण्डलान्तरचापज्या\Dn{} ततस्तच्चापं तद्भ्रमणासवः, ‘प्राणेनैति कलां भ’मिति लिप्ताप्राणयोस्तुल्यत्वोक्तेः\Dn{}}
\HeadD{Why the difference is called cara}
\Row{\PrEn{L050}{50}\Mk{mL26.61}{617}{619}{0}{0}The losses and gains move, taking the form of increases and decreases. That is why the familiar name \emph{cara}, “ascensional difference,” is used. As Govindasvāmin says, “Those very two are called \emph{cara}.” And what is it that increases and decreases? The \emph{Mahābhāṣya} itself settles that where it says, “Six muhūrtas go back and forth. Sometimes they go into the day, sometimes into the night.” That is the idea.}{उपचयापचयरूपेण क्षयवृद्धी चरत इति\Dn{} ‘त एव चरशब्देनाभिधीयेते’ इति गोविन्दस्वामिना प्रसिद्धायाश्चरसंज्ञायाः प्रवृत्तिनिमित्तं दर्शितम्\Dn{} \PrSa{L050}{50}कस्योपचयापचयरूपेणेत्येतन्महाभाष्य एव सिद्धम्\Dn{} ‘षण्मुहूर्ताश्चराचराः ते कदाचिदहर्गच्छन्ति कदाचिद्रात्रिम्’ इत्यत्रेति भावः\Dn{}}
\Row{In the northward half of the year they move by adding to the day and taking away from the night. In the southward half they do the reverse. At the beginning of the northward half there are 24 nāḍikās of daylight and 36 of night. From then on they pass bit by bit out of the night and into the day, until by the end of that half of the year they have made the day 36 nāḍikās long and the night 24. From the very next instant they move bit by bit out of the day and into the night, until by the end of that half they have made the night 36 nāḍikās long and the day 24. So they are always on the move and never stand still for an instant. That is what it means.}{तत्रोत्तरायणे अह्न उपचयं निशाया अपचयं च कुर्वन्तश्चरन्ति\Dn{} दक्षिणायने तु व्यत्ययेन\Dn{} उत्तरायणादौ दिनमानं चतुर्विंशतिनाडिकाः, षट्त्रिंशच्च निशामानम्\Dn{} ततः प्रभृति क्रमेण निशातो विनिर्गच्छन्तोऽवयवशो दिनं प्रविशन्तस्तदन्ते दिनं षट्त्रिंशन्नाड्यात्मकं, चतुर्विंशतिनाड्यात्मिकां च रात्रिं कुर्वन्ति\Dn{} ततः क्षणान्तरात्प्रभृति अह्नोऽवयवशो विनिर्गच्छन्तो रात्रिं प्रविशन्तश्च चरन्तस्तदन्ते रात्रिं षट्त्रिंशन्नाड्यात्मिकां दिनञ्च चतुर्विंशतिनाड्यात्मकं कुर्वन्ति\Dn{} एवं सर्वदापि चरन्तः क्षणमपि न तिष्ठन्तीत्यर्थः\DDn\,२६\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL27}{27. The rising of the signs elsewhere}{Verse 27}{The rising of the signs elsewhere}{आर्या २७}{स्वदेशराश्युदयाः}
\Row{Now he shows how the ascensional difference makes the rising time at your own place differ from the rising time at Laṅkā:}{लङ्कोदयात् स्वदेशकालोदयस्य चरवशाद्यो भेदः तमेव प्रदर्शयति—}
\VerseA{\Lat{udayati hi cakrapādaś caradalahīnena divasapādena\\\relax prathamo 'ntyaś cāthānyau tatsahitena kramotkramataḥ}\Mk{mL27.2}{620}{621}{0}{0}The first and the last quarter of the circle rise in a quarter of a day less the ascensional difference, the other two in a quarter of a day plus as much, in order and in reverse order.}{उदयति हि चक्रपादश्चरदलहीनेन दिवसपादेन\Dn{}\\ प्रथमोऽन्त्यश्चाथान्यौ तत्सहितेन क्रमोत्क्रमतः\DDn\,२७\DDn{}}
\Row{I have said that equal parts of a quarter of the circle take longer and longer to turn as you go from the equinox to the solstice. Still, the whole quarter takes exactly a quarter of a day to turn, so at a place without latitude a quarter of the circle turns in just a quarter of a day. At a place with latitude the first and last quarters turn in a quarter of a full day less the ascensional difference. The two quarters from Cancer on take a quarter of a day plus the ascensional difference. He also means to tell you what order to take them in.}{इति\Dn{} यद्यपि चक्रपादस्य विषुवतः प्रभृत्यायनान्तं महापरिमाणत्वं तदवयवानां तुल्यानामेव भ्रमणकालस्योक्तं तथापि चक्रपादस्य कृत्स्नभ्रमणकालो दिनपादतुल्य एवेति निरक्षदेशे दिनपादेनैव चक्रपादो भ्रमति\Dn{} साक्षदेशे पुनश्चरदलहीनेन अहोरात्रपादेन चक्रपादः प्रथमोऽन्त्यश्च भ्रमति\Dn{} कर्क्यादिपादौ पुनश्चरदलसहितेन दिनपादेन\Dn{} तत्रापि क्रमो विवक्ष्यते\Dn{}}
\Row{The four minutes of arc flanking the two equinoxes all take exactly the same time to turn at a place without latitude. They take less time than the second minute and those after it. Their time is also less than one breath, by a fraction whose denominator is the radius and whose numerator is the difference between that radius and the day radius at the solstice. Correct that time by the ascensional difference belonging to each minute of arc, and you have the times of turning at your own place. In just this way, take the breaths of rising at Laṅkā for each point, and subtract the corresponding breaths of the ascensional difference in the half starting with Capricorn or add them in the half starting with Cancer. The results are the local rising times in breaths for the corresponding base arcs reckoned from the equinoxes. That is what it means.}{विषुवद् द्वयमभितो याश्चतस्रः कलाः तासां निरक्षदेशे भ्रमणकालस्तुल्य एव\Dn{} स द्वितीयादिभ्रमणकालादल्पश्च\Dn{} स चैकस्मात् प्राणाद् व्यासार्धतुल्यच्छेदैः व्यासार्धान्त्यस्वाहोरात्रान्तरालतुल्यैरवयवैर्हीनश्च\Dn{} स स्वकलासम्बन्धिचरसंस्कृतः तासां स्वदेशभ्रमणकालाः स्युः\Dn{} एवं तत्तत्प्रदेशलङ्कोदयासवः तत्तच्चरदलासुभिः हीना युक्ताश्च मृगकर्क्याद्योर्विषुवतः प्रभृति तत्तद्भुजाचापस्य स्वदेशोदयासवः स्युरित्यर्थः\Dn{}}
\HeadD{Mean and true civil days}
\Row{\PrEn{L051}{51}Everything up to this point in the book has given us the full interval between the mean and true civil reckonings for each planet. But how can there be two kinds of civil day, a mean one and a true one? Let us first see what makes them differ for the Sun. Each body’s own civil day is the time from one of its risings to the next. For the Sun this is stated expressly: “The meetings of the Sun and the Earth are civil days.” For the Moon and the rest the same general principle follows from “For any two of them, the difference between their revolutions” and what comes after. The \emph{Sūryasiddhānta} says of the other bodies too:}{\PrSa{L051}{51}एवमेतदन्तेन ग्रन्थेन ग्रहाणां स्वस्वमध्यसावनस्य स्फुटसावनस्य च अन्तरालकालः कात्स्नर्येन प्रतिपादितः\Dn{} कथं पुनः सावनस्य द्वैविध्यं मध्यसावनं स्फुटसावनं चेति\Dn{} तद्भेदकारणं सूर्यसावने तावत् प्रदर्श्यते\Dn{} तस्य तस्योदयद्वयान्तरं हि स्वकीयसावनम्\Dn{} तत्र सूर्यसावनं ‘रविभूयोगा दिवसा’ इति विशेषेण च प्रदर्शितम्\Dn{} चन्द्रादिसावनमपि ‘भगणा द्वयोर्द्वयोः’ इत्यादिना सामान्यन्यायेन सिद्ध्यति\Dn{} सूर्यसिद्धान्ते तेषामपि—}
\VerseQ{Subtract each body’s own revolutions from the risings of the stars. That gives the number of risings of that body in a cycle. \Src{\emph{Sūryasiddhānta} 1.34}}{‘भोदया भगणैः स्वैः स्वैरूनास्तस्योदया युगे”}
\Row{\Mk{mL27.21}{622}{622}{0}{0}This gives the civil days in a cycle for all the planets. The Sun’s civil days, though, are called the Earth days of the cycle. Divide the length of the cycle equally among all those days. If you take every one of them to be of that same length, those are the mean civil days. Those are the days to use for finding the mean positions and the like, since only times of equal length fit the rule of three. The mean positions and so on that you get from the number of days elapsed belong precisely to the end of the last of those days.}{इति सर्वेषां युगसावनदिनानि प्रदर्शितानि\Dn{} यानि पुनः सूर्यसावनदिनानि तानि युगभूदिनान्युच्यन्ते\Dn{} युगकालेन तेषां सर्वेषां तुल्यतया विभक्तो यः कालः तत्तुल्यानि सर्वाण्यपि कल्प्यमानानि मध्यमसावनदिनानि\Dn{} तैरेव मध्यमाद्यानयनं युक्तं, यतस्तुल्यपरिमाणानामेव त्रैराशिकयोग्यता\Dn{} तेष्वतीतदिवसेषु यश्चरमो दिवसः तदवसानकालजमेव अहर्गणेनानीतं मध्यमादिकम्\Dn{}}
\Row{The Sun may rise before that or after it. How? Count as many signs and smaller divisions along the equator as the rule of three gives you for the mean Sun from the number of days elapsed. When that point rises, the count of elapsed mean civil days is complete. A true civil day, though, begins or ends when the center of the Sun’s solid disk on the ecliptic reaches the horizon. There is no rule that the point on the equator corresponding to the mean Sun and the point on the ecliptic corresponding to the true Sun rise together. They do so only occasionally. As a rule they rise at different times. There are three reasons for the difference. The mean Sun differs from the true Sun; even for the true Sun, distance along the ecliptic and time of turning differ; and there is the time the Sun takes to turn between rising at the horizon and rising at the six o’clock circle.}{ततः प्राक् पश्चाच्च स्यात् सूर्योदयः\Dn{} कथम्\Dn{} अहर्गणेन त्रैराशिकानीतं रविमध्यमं यावद्राश्यादिकं घटिकामण्डले तावति प्रदेश उदिते मध्यमसावनेनानीताहर्गणपरिपूर्तिः\Dn{} अपक्रममण्डलस्थार्कबिम्बघनमध्यस्य क्षितिजप्राप्तौ हि स्फुटसावनदिनस्य प्रतिपत्तिश्छेदो वा\Dn{} मध्यमतुल्यघटिकामण्डलप्रदेशस्य स्फुटतुल्यापक्रममण्डलप्रदेशस्य चोदययोः न यौगपद्यनियमः, कादाचित्कमेव यौगपद्यम्\Dn{} प्रायेण भिन्नकालावेव हि तत्प्रदेशोदयौ\Dn{} तद्भेदकारणं त्रिविधम्\Dn{} मध्यमस्फुटभेदः, स्फुटस्यापि कालक्षेत्रभेदः, क्षितिजोन्मण्डलोदयकालान्तरालभ्रमणभेदश्च रवेः\Dn{}}
\HeadD{Finding true positions at sunrise}
\Row{\PrEn{L052}{52}\Mk{mL27.34}{0}{0}{160}{160}Find the time for the true Sun’s base arc by the method already given. Add the shift of the solstices to the true Sun, take the Sine of its base arc, set that Sine down separately, and find the declination and the day circle. Use “Multiply the day radius at the solstice by the Sine you want” and the rest of that rule to get the total in breaths. Then use the very same Sine of the declination to find the breaths of the ascensional difference. In the half starting with Capricorn, subtract them from the total in breaths; in the half starting with Cancer, add them to the total for the base arc. This total in breaths is now the time between the rising of the Sun and the rising of the equinox from which its base arc starts.}{तत्र सूर्यस्फुटभुजायाः काल उक्तप्रकारेण नेयः\Dn{} सूर्यस्फुटेऽयनचलनं प्रक्षिप्य, बाहुज्यां गृहीत्वा, तां पृथग् विन्यस्य अपक्रमं स्वाहोरात्रं चानीय, ‘इष्टज्यागुणितमहोरात्रव्यासार्ध’मित्यादिना तत्प्राणपिण्डं चानीय, पुनस्तदपक्रमज्ययैव चरदलासूनानीय, मकरादिके तत् प्राणपिण्डाद् विशोधयेत् ; कर्क्यादिके भुजाचापप्राणपिण्डे क्षिपेच्च\Dn{} \PrSa{L052}{52}तदा स प्राणपिण्डो रव्युदयस्य स्वभुजामूलविषुवदुदयस्य चान्तरालकालः स्यात्\Dn{}}
\Row{In the first quadrant that is just the time from the rising of the northward equinox to sunrise. In the second quadrant you already have the time for the base arc, and the arc starts at the southward equinox. So subtract that total of breaths from 6 signs. What is left is the time elapsed in the sidereal day at sunrise. In the third quadrant use the total plus 6 signs. In the fourth subtract the total from the whole circle and take what is left as the elapsed sidereal time. That gives you the time elapsed in the sidereal day at sunrise. At the mean instant you want, the one given by the count of days elapsed, the time elapsed in the sidereal day is just equal to the mean Sun. The difference between the two is the interval between mean and true civil time.}{प्रथमपादे स एवोदग्विषुवतः प्रभृति रव्युदयगतकालः स्यात्\Dn{} द्वितीये पादे पुनर्भुजासम्बन्धिकालस्य ज्ञातत्वात् तद्भुजायाश्चावाग्विषुवतः प्रवृत्तत्वाद् रविभुजाप्राणपिण्डं षड्राशिभ्यस्त्यक्त्वा शिष्टं रव्युदयकालज आर्क्षद्युगतकालः स्यात्\Dn{} तृतीये षड्राशियुतः प्राणपिण्डः चतुर्थे मण्डलतः शोधयित्वा शिष्टमार्क्षद्युगतत्वेन ग्राह्यम्\Dn{} एवं रव्युदये आर्क्षद्युगतं स्यात्\Dn{} अहर्गणानीतमध्यमेच्छाकाले रविमध्यमतुल्यमेवार्क्षद्युगतम् इति तयोर्विश्लेषो मध्यमस्फुटसावनान्तरालकालः\Dn{}}
\Row{\Mk{mL27.42}{0}{0}{161}{161}Take the planet’s motion during that interval and add it to the mean position obtained from the mean civil days if the true civil instant is later than the mean one; otherwise subtract it. Now turn the mean Sun thus corrected into the true Sun, and find the time elapsed in the sidereal day at sunrise just as before. Take the difference in minutes between that time and the mean Sun given by the number of days elapsed. Multiply it by the Sun’s daily motion, divide by the minutes in a full circle, and correct the mean Sun from the day count with what comes out, as before. Keep turning the new mean position into the true one and going through the steps again until nothing changes. Once it no longer changes, the difference in minutes between the elapsed sidereal time at sunrise and the mean Sun from the day count is the wish for the mean positions of all the planets and their apogees. Multiply each of their mean motions for one sidereal day by that wish and divide by the minutes in a full circle. Apply the resulting minutes to their respective mean positions just as you did for the Sun. You now have the mean positions of all of them at sunrise.}{तस्य या ग्रहभुक्तिः सा मध्यमसावनात् स्फुटसावनस्याधिक्ये मध्यमसावनानीते ग्रहमध्यमे योज्या ; इतरथा विशोध्या\Dn{} पुनरेतत्संस्कृतं रविमध्यमं स्फुटीकृत्य प्राग्वदेव रव्युदयकालजातमार्क्षद्युगतमानयेत्\Dn{} तस्य अहर्गणानीतरविमध्यमस्य चान्तरालकलाश्च ग्रहभुक्त्या हत्वा चक्रकलाभिर्विभज्य लब्धमहर्गणानीते रविमध्यमे यथोक्तं संस्कुर्यात्\Dn{} पुनस्तन्मध्यमस्यापि स्फुटीकरणादिक्रमेण अविशेषयेत्\Dn{} अविशिष्टस्य रव्युदयार्क्षद्युगतस्य अहर्गणानीतरविमध्यमस्य च अन्तरालकला एव सर्वेषां ग्रहोच्चमध्यमानामिच्छाराशिः\Dn{} तेनार्क्षदिनभवाः स्वमध्यगतीर्हत्वा चक्रकलाप्ताः कलाः तत्तन्मध्यमेऽपि रविवत् संस्कुर्यात्\Dn{} एवं सर्वेषामादित्योदयकालमध्यमं स्यात्\Dn{}}
\HeadD{From civil to sidereal days}
\Row{\PrEn{L053}{53}\Mk{mL27.49}{0}{0}{162}{162}But why is the time elapsed in the sidereal day at the end of a mean civil day equal to the mean Sun? Everybody agrees that one civil day is the length of the cycle divided by the number of Earth days in the cycle. So divide the number of sidereal days in the cycle, which is listed as the number of revolutions of the Earth, by the number of Earth days in the cycle. The quotient is the sidereal time, with something left over, in one civil day. In doing the division, take 1 as the whole-number quotient. The remainder equals the number of revolutions of the Sun, since “The meetings of the Sun and the Earth are civil days.” The number of Earth days in a cycle is the difference between the two, as in “For any two of them, the difference between their revolutions.” So it follows that the remainder equals the number of revolutions of the Sun. Multiply the remainder by the minutes in a circle and divide again by the number of Earth days. The parts you get are breaths, as many as the minutes in the Sun’s daily motion. So a civil day is a sidereal day with the mean Sun’s motion added.}{कथं पुनर्मध्यमसावनाहोरात्रान्ते रविमध्यमतुल्यमार्क्षद्युगतम्\Dn{} युगकालस्य युगभूदिनांश एकं सावनदिनमिति सर्वेषां सम्प्रतिपन्नमेव\Dn{} तस्माद् युगार्क्षदिनगणे भूभगणत्वेन पठिते युगभूदिनैर्विभक्ते यत् फलं तदेकस्य सावनदिनस्यार्क्षदिनं सावयवं स्याद् इति तस्मिन् युगार्क्षदिनगणे युगभूदिनैर्ह्रियमाणे एकं फलं परिपूर्णं ग्राह्यम्\Dn{} तच्छिष्टं च रविभगणतुल्यम् ; ‘रविभूयोगा दिवसा’ इत्युक्तत्वात्\Dn{} \PrSa{L053}{53}भगणा द्वयोर्द्वयोः ये विशेषशेषा इति तयोर्विश्लेषस्य युगभूदिनत्वादेव शिष्टस्य रविभगणतुल्यत्वं सिद्धम्\Dn{} तत् शिष्टाच्चक्रकलाहताद् भूदिनैरेव विभज्य लब्धास्तदंशाः प्राणात्मका रविगतिकलातुल्याः\Dn{} तस्माद् रविमध्यमसहितमार्क्षं दिनमेव सावनदिनम्\Dn{}}
\Row{\Mk{mL27.56}{623}{623}{0}{0}Next, to find the sidereal days corresponding to the civil days elapsed in the Kali age, ask: if one civil day contains this much sidereal time, how much do the civil days elapsed in the Kali age contain? Multiply that very quantity by the number of days elapsed, and you have just the civil day count with the mean Sun added. So when you add the Sun’s revolutions to the number of civil days elapsed, you get the sidereal days that have passed before the sunrise you want. As for the mean position left over after the Sun’s whole revolutions, that is how much time has passed in the current sidereal day. That is why the time elapsed in the current sidereal day at the end of a mean civil day equals the mean Sun. So multiply the number of whole sidereal days elapsed by the minutes in a circle and add the mean Sun in minutes. The mean position for just that many breaths is the very one you also got from the number of days elapsed. To find the breaths at true sunrise, though, there is one difference. Instead of the mean Sun converted into minutes, add only the elapsed sidereal breaths obtained from the true position of the longitude-corrected mean Sun once the iteration no longer changes it. These twenty-seven āryā verses, taken as one statement, are there to tell you how to find those breaths.}{पुनः कलियातसावनदिनसम्बन्ध्यार्क्षदिनानयने यद्येकस्य सावनदिनस्य इयदार्क्षं दिनं तदा कलियातैः कियन्तीति\Dn{} तदेवाहर्गणगुणितं रविमध्यमसहितसावनदिनमेव\Dn{} तस्माद्याताहर्गणे सावनात्मके रविभगणसहिते सति अभीष्टार्कोदयात् प्रागतीतानि आर्क्षदिनानि स्युः\Dn{} पुनरादित्यभगणशेषं यन्मध्यमं वर्तमानार्क्षदिने तत्तुल्यः कालो गत इत्यादित्यमध्यमतुल्यत्वं मध्यमसावनदिनान्ते वर्तमानार्क्षदिनद्युगतस्य\Dn{} तस्माच्चक्रकलाहते यातार्क्षदिनगणे कलीकृते रविमध्यमे च क्षिप्ते या राशिः स्यात् तावतां प्राणानां मध्यममेव याताहर्गणेनाप्यानीतम्\Dn{} स्फुटार्कोदयकालजप्राणानयने पुनरयं विशेषः~— कलीकृतरविमध्यमस्थाने देशान्तरसंस्कृताविशिष्टरविमध्यमस्फुटेनानीत आर्क्षद्युगतप्राण एव क्षेप्य इति, तदानयनपरमिदमार्यासप्तविंशत्यात्मकं वाक्यम्\Dn{}}
\Row{If there is a shift of the solstices, apply it to the mean Sun too before taking the difference between it and the Sun’s total in breaths. For you applied that shift to the true Sun before finding those breaths. But when finding the breaths from the number of days elapsed, do not apply the shift of the solstices. There you simply turn the mean Sun into minutes and add it. The crossing of the equator and the ecliptic, called the equinox, rises before the end of the sidereal day if the shift of the solstices is positive, and after it if the shift is negative. So in the current sidereal day all that is added to the Sun reckoned from the equinox is a piece of the preceding sidereal day equal to the shift of the solstices. This does not change the total breaths elapsed in the cycle. But in the breaths for true sunrise you must make the correction the other way around. Understand that this is to make the breaths belong to the current sidereal day when you add in the whole sidereal days. That is how you find the true position of a planet at sunrise.}{तत्रायनचलने सति रविमध्यमेऽप्ययनचलनं संस्कृत्यैव रविप्राणपिण्डेन सह विश्लेषेण कार्यम्\Dn{} यतो रविस्फुटेऽयनचलनं संस्कृत्यैव तत्प्राणा आनीताः\Dn{} याताहर्गणप्राणानयने पुनरयनचलनं न कार्यम्\Dn{} केवलमध्यममेव तत्र लिप्तोकृत्य क्षेप्यं, यत आर्क्षदिनावसानात् प्रागेव घटिकापक्रमयोगो विषुवदाख्य उदेति, अयनचलनस्य धनत्वे ऋणत्वे पश्चाच्च\Dn{} अतो वर्तमानार्क्षदिने पूर्वार्क्षदिनैकदेश एव अयनचलनतुल्यो विषुवदादित्याय प्रक्षिप्यते\Dn{} तेन न युगयातप्राणपिण्डस्य भेदः\Dn{} स्फुटार्कोदयप्राणेषु पुनर्व्यत्ययेन च संस्कार्यम्\Dn{} आर्क्षदिनप्रक्षेपणे वर्तमानार्क्षदिनजत्वायेति बोद्धव्यम्\Dn{} एवमुदयकाले ग्रहस्फुटं प्रदर्शितम्\Dn{}}
\HeadD{Why local rising times differ}
\Row{\PrEn{L054}{54}Besides, the same verse hints at how to find the ascendant and the like at a time of your choosing. For it has shown why the rising time differs for each part of the ecliptic, depending on how it rises. How? “For” hints that there is a proof here. The first quadrant rises in just the order in which you work it out. For its first degree, the time you found as the Laṅkā rising time is the time it takes to rise at the six o’clock circle. At your own place it rises in that time less the ascensional difference, since the equinox at the start of the degree rises at the six o’clock circle and at the horizon at exactly the same instant.}{किञ्च, अभीष्टकालोदयलग्नाद्यानयनमप्यत्रैव सूचितं यतोऽपक्रममण्डलावयवानामुदयप्रकारभेदनिमित्तः प्रत्यवयवमुदयकालभेदः अत्रोपपादितः\Dn{} \PrSa{L054}{54}कथम्\Dn{} अत्र हिशब्देनोपपत्तिः सूचिता\Dn{} तत्र प्रथमपाद आनयनक्रमेणैव उदेति\Dn{} तत्र प्रथमभागस्य यावानुन्मण्डलोदयकालो लङ्कोदयकालत्वेनानीतः\Dn{} ततः स्वदेशचरदलहीनेनैव कालेन स्वदेश उदेति, यतस्तदादेर्विषुवत उन्मण्डलोदयः क्षितिजोदयश्च युगपदेव\Dn{}}
\Row{The far end of the degree, though, rises at the horizon before it rises at the six o’clock circle, since north of the equator the northern half of the horizon lies below the six o’clock circle. The time between rising at the horizon and rising at the six o’clock circle is called the ascensional difference. So the rising starts at the same instant at places with and without latitude but ends sooner where there is latitude. That makes the local rising time shorter than the rising time where there is no latitude. Similarly, in the last quadrant the last degree finishes rising at the same time in both places but starts at different times. Here the horizon lies higher, so the degree starts rising at the horizon only after it starts rising at the six o’clock circle. Since it starts later and finishes at the same time, the rising takes less time at a place with latitude. For all the parts on the northward course the time is shorter in just this way: they start rising higher up and finish farther down. The farther the parts are from the equinox, the longer their rising times become, step by step.}{तदग्रस्य तु उन्मण्डलोदयात् प्रागेव क्षितिजोदयः, यतो निरक्षदेशादुत्तरतः क्षितिजोदगर्धमुन्मण्डलादधोगतम्\Dn{} क्षितिजोन्मण्डलोदयान्तरकालश्च चरदलाख्यः\Dn{} तेन साक्षनिरक्षदेशयोर्युगपत् प्रारब्धस्य साक्षे प्रागेवावसानात् निरक्षदेशोदयकालादल्पत्वं साक्षदेशोदयकालस्य\Dn{} एवमन्त्यपादेऽन्त्यभागस्य युगपदुदयावसानं, भिन्नकालश्च प्रारम्भः\Dn{} तत्र क्षितिजस्योर्ध्वगतत्वाद् उन्मण्डलोदयात् पश्चादेव क्षितिजोदय इति पश्चात् प्रारम्भाद् युगपत् समाप्तेश्च निरक्षोदयादल्पकालत्वं साक्षोदयस्य\Dn{} एवमुदगयनगतानां सर्वेषामवयवानामूर्ध्वमुदयारम्भादधः परिसमाप्तेश्चाल्पकालत्वम्\Dn{} विषुवतो विप्रकृष्टानां क्रमेणाधिक्यं च स्यात्\Dn{}}
\Row{\PrEn{L055}{55}For the risings at Laṅkā that increase makes sense: the multiplicand stays the same, but the divisors, the radii of the respective day circles, keep getting smaller, and the full tabular Sine is the multiplier. All of this follows from the calculation. In the local risings too, once you apply the correction for the ascensional difference, each interval is greater than the one before it, precisely because the portions of the ascensional difference you subtract keep getting smaller. For parts on the southward course, the rising ends south of the point on the horizon where it began. The point where it ends lies higher than the other on the sphere of the wind, so you must add the corresponding portions of the ascensional difference. In the three signs starting with Cancer those portions grow in order, and in the three starting with Libra they grow in reverse order. The correction makes up for the shortfall in the Laṅkā rising times, since here the ascensional difference is added. For the northward equinox it is subtracted, so there is a great disparity there between time and space. That is what he means by “in order and in reverse order.” In an odd quadrant the base arc rises in order. In an even quadrant it is again the base arc that rises, but in reverse order. It is not the signs and smaller divisions that rise in reverse order: it is the base arc that has its head pointing the other way there.}{लङ्कोदयानां तावदाधिक्यं गुण्यस्य साम्येऽपि हारकाणां तत्तत्स्वाहोरात्राणां क्रमेण ह्रासात् सकलायाः पिण्डज्याया गुणकारत्वाच्च युज्यत एव\Dn{} गणितसिद्धं चैतत् सर्वं, स्वदेशोदयानामपि चरसंस्कारवशात् पूर्वखण्डापेक्षयोत्तरखण्डानां महत्त्वे शोध्यानां चरखण्डानां क्रमेणाल्पत्वादेव सिद्धम्\Dn{} दक्षिणायनावयवानां च उदयारम्भक्षितिजप्रदेशाद् दक्षिणत एवावसानात् तत्प्रदेशस्य वायुगोल ऊर्ध्वगतत्वादितरस्मात् तत्तच्चरदलखण्डाः क्षेप्याः\Dn{} तत्र कर्क्यादित्रिके क्रमेण, तुलादित्रिके चोत्क्रमेण चरदलखण्डानां महत्त्वात् तत्संस्काराल्लङ्कोदयानां निम्नत्वं प्रतिपूर्येत, धनात्मकत्वात् तत्र चरस्य\Dn{} उदग्विषुवत्यृणात्मकत्वात् कालक्षेत्रयोर्वैषम्यं महदेव स्यात्\Dn{} ‘क्रमोत्क्रमत’ इत्यनेन एतद्विवक्ष्यते\Dn{} ओजे पदे भुजायाः क्रमेणोदयः\Dn{} युग्मपदेऽपि भुजाया एवोत्क्रमेणोदयः\Dn{} \PrSa{L055}{55}न पुना राश्यादीनाम् अवाक्च्छिरत्वात् तत्र भुजाया इति\Dn{}}
\HeadD{Finding the ascendant}
\Row{\Mk{mL27.93}{624}{624}{0}{0}Once you know the rising times of the different parts of the ecliptic, it is easy to find the ascendant for whatever time of day you want. How? At sunrise the ascendant is just the true Sun. Add the angular distance corresponding to the time elapsed in the day, and you have the ascendant. For this, determine separately for the halves beginning with Capricorn and Cancer the local rising times in breaths calculated from 225 and the entries after it.}{एवं तत्तत्क्षेत्रावयवानामुदयकाले ज्ञाते इष्टद्युगतेन तत्कालोदयलग्नानयनमपि सुगमम्\Dn{} कथम्\Dn{} उदये तावदादित्यस्फुटतुल्यं हि लग्नम्\Dn{} तत्र द्युगतसम्बन्धिक्षेत्रे क्षिप्ते खलु उदयलग्नं स्यात्\Dn{} तदर्थं मख्यादिभिरानीता स्वदेशोदयप्राणा मृगकर्क्याद्योः पृथक् पृथगवधार्याः\Dn{}}
\Row{\Mk{mL27.98}{0}{0}{163}{163}Take the Sun with the shift of the solstices included and see which arc it is in. Multiply the minutes still to go in that arc by its rising time in breaths and divide by 225. Subtract the breaths you get from the breaths elapsed in the day, and add the rest of the arc to the Sun. From the breaths still left, subtract the rising times of as many whole arcs as you can, and add that many arcs to the Sun too. Multiply the remaining breaths by 225, divide by the rising time of the next arc, and add the resulting minutes. Then subtract the shift of the solstices. That is the ascendant. Add 6 signs to get the setting point, since the time it takes the rising point to rise is just the time it takes the setting point to set. Or else, in the Laṅkā rising times, reverse the ascensional difference corrections for the halves beginning with Capricorn and Cancer. Use the resulting tabulated setting times in breaths and the breaths elapsed in the night to find the setting point in the same way.}{तेषु सायनार्कवर्तमानचापोदयप्राणैः तद्गन्तव्यकला हत्वा, मख्या विभज्य, लब्धान् प्राणान् द्युगतप्राणेभ्यो हित्वा, चापशेषं रवौ क्षिप्त्वा, तदेष्यचापानां यावतां प्राणा द्युगतशेषाच्छोध्यास्तावतश्चापभागानपि क्षिप्त्वा शेषासून् मख्या हत्वा, तदुदयप्राणैर्हृत्वा, आप्ताः कलाश्च क्षिप्त्वा, अयनचलनं विशोधयेत्\Dn{} तद् उदयलग्नम्\Dn{} षड्भाधिकमस्तलग्नं यत उद्यत उदयकालतुल्योऽस्तं गच्छतोऽस्तकालेऽपि\Dn{} यद्वा लङ्कोदयेषु मृगकर्क्याद्योर्व्यत्ययेन चरं संस्कृत्य पठितैरस्तप्राणैर्निशागतासुभिश्च एवमेवास्तलग्नमानयेत्\Dn{}}
\Row{\Mk{mL27.102}{625}{626}{0}{0}To find the time elapsed in the day, work out the elapsed sidereal time for the Sun and for the ascendant as before and take the difference. Either way, use the Sun at the time in question, not the Sun at sunrise, since the elapsed nāḍikās and so on are divisions of a civil day. If you took the Sun at sunrise, you would have to use elapsed sidereal breaths too. Those are not ordinarily used, so it is the elapsed civil time that you use to find the ascendant. In the same way, use the Laṅkā rising times and the breaths from meridian passage to find the point of the ecliptic on the meridian. Add 6 signs to that for the point of the ecliptic on the lower meridian. All of this follows from the principles of calculation and of the sphere used here. That is the idea.}{द्युगतकालज्ञानाय प्राग्वदर्कलग्नयोरार्क्षद्युगतमानीय विश्लेषयेत्\Dn{} अत्रोभयथापि रविस्तात्कालिक एव ग्राह्यो, नौदयिकः, द्युगतनाड्यादेः सावनावयवत्वात्\Dn{} औदयिकार्कग्रहणे हि द्युगतासवोऽप्यार्क्षा एव ग्राह्याः, तेषामप्रसिद्धत्वात्\Dn{} सावनद्युगतेनैव लग्नमानीयते\Dn{} एवमेव लङ्कोदयैः नतासुभिश्च मध्यलग्नानयनं कार्यम्\Dn{} तच्च षड्भाधिकं पाताललग्नम्\Dn{} एतत्सर्वमत्रोक्तैर्गणितगोलन्यायैः सिद्धमेवेति भावः\DDn\,२७\DDn{}}
\ifSan\else\par\needspace{308pt}\fi
\HeadC{pL28}{28. The height of the Sun from the time of day}{Verse 28}{The height of the Sun from the time of day}{आर्या २८}{इष्टशङ्कुः}
\Row{Now that I have shown how to find the planets and the rest at the time you want, I will show you how to find the shadow, so that you can tell when that time comes. By day it is by the shadow that you tell how much time has passed, and even at night you can tell the elapsed time from the shadow cast by one light in the sky or another. So he gives the gnomon, which governs how the shadow shortens and lengthens:}{एवमभीष्टकाले ग्रहाद्यानयनं प्रदर्श्य तत्कालज्ञापनार्थं छायानयनं प्रदर्श्यते\Dn{} छाययैव हि दिने गतकालविज्ञानं, रात्रावपि यस्य कस्यचित् ज्योतिषः छाययैव गतकालो ज्ञातुं शक्य इति छायाह्रासवृद्धिहेतुः शङ्कुः प्रदर्श्यते~—}
\VerseA{\Lat{svāhorātreṣṭajyāṃ kṣitijād avalambakāhatāṃ kṛtvā\\\relax viṣkambhārdhavibhakte dinasya gataśeṣayoḥ śaṅkuḥ}\PrEn{L056}{56}Multiply the Sine you want on its own day circle, taken from the horizon, by the colatitude and divide by half the diameter. That is the gnomon for what has passed of the day, or for what is left of it.}{\PrSa{L056}{56}स्वाहोरात्रेष्टज्यां क्षितिजादवलम्बकाहतां कृत्वा\Dn{}\\ विष्कम्भार्धविभक्ते दिनस्य गतशेषयोः शङ्कुः\DDn\,२८\DDn{}}
\Row{\Mk{mL28.4}{627}{628}{0}{0}Suppose the calculation already given tells you that Devadatta’s initiation is to take place when so many days have passed and so much of the day is gone. The only way to tell whether that time has now come is to measure the shadow with a gnomon. That calls for a further effort. This passage shows what to do, and that is how it connects with the last one. The Sine on the day circle at the time you want is the “Sine you want on its own day circle.” It is the Sine for the breaths that have passed or are still to go in the day. Take it starting right at the horizon, since that is where the body rises and sets.}{इति\Dn{} एतस्मिन्नहर्गण एतावति द्युगते देवदत्तस्योपनयनं कार्यमिति पूर्वोक्तेनैव गणितेन ज्ञाते स कालः पुनरिदानीं प्राप्तो वा नवेत्येतच्छङ्कुयन्त्रेण छायां परिच्छिद्यैव ज्ञातुं शक्यमिति, तदर्थमपि यत्नान्तरं कार्यमिति तत्प्रदर्शनपरत्वादस्य ग्रन्थस्य पूर्वेण सह सम्बन्धः\Dn{} अभीष्टकाले या स्वाहोरात्रवृत्तगता ज्या सा स्वाहोरात्रेष्टज्या\Dn{} सा दिनगतस्य दिनगन्तव्यस्य वा प्राणात्मकस्य जीवैव\Dn{} ततः क्षितिजादेव प्रवृत्ता ग्राह्या, क्षितिजे हि उदयमस्तं च गच्छतीति\Dn{}}
\Row{What this says is that the chord between the point on the day circle occupied by the center of the Sun’s solid disk at the time you want and the point level with the horizon would not be a half-chord. You see, a chord starting at the side of the day circle would run straight up and down at a place without latitude. At a place with latitude it would slant only in the north–south direction, not east–west. But the horizon is not at the side of the day circle. It is the six o’clock circle that passes through the side points of the day circles.}{एतदुक्तं भवति— स्वाहोरात्रे यत्राभीष्टकालेऽर्कबिम्बघनमध्यं वर्तते, क्षितिजसमश्च यः प्रदेशः तदन्तरालज्या न ह्यर्धात्मिका स्यात्\Dn{} यतः स्वाहोरात्रपार्श्वतः प्रवृत्तेह जीवा निरक्षदेशेऽधऊर्ध्वायता स्यात्\Dn{} साक्षदेशेऽपि तस्या दक्षिणोत्तरतयैव तिर्यक्त्वम्\Dn{} नापि पूर्वापरतया\Dn{} क्षितिजस्य स्वाहोरात्रपार्श्वत्वाभावात्\Dn{} उन्मण्डलप्रदेश एव हि स्वाहोरात्राणां पार्श्वभागः\Dn{}}
\Row{So in the northern half of the sphere, where the horizon is below the six o’clock circle, a half-chord of the day circle starting at the horizon would tilt back a little. Its upper end would be east of its lower end. In the southern half, on the other hand, the tip is tilted down, and its upper end would be farther west. On the western half of the sphere the directions are reversed. Either way the chord would slant. To avoid that, take the Sine from the six o’clock circle itself.}{तस्माद् उत्तरगोले उन्मण्डलादधोगतत्वात् क्षितिजस्य ततः प्रवृत्ता स्वाहोरात्रवृत्तार्धज्या ईषदुत्ताना स्यात्\Dn{} ततस्तस्योर्ध्वाग्रमधोऽग्रात् प्राग्गतम्\Dn{} दक्षिणगोले पुनस्तदग्रस्यावनतत्वाद् ऊर्ध्वाग्रं प्रत्यग्गतम्\Dn{} प्रत्यक्कपाले तु विपरीतम्\Dn{} तस्माद् उभयथापि तस्या जीवायास्तिर्यक्त्वं स्यात्\Dn{} तन्माभूदित्युन्मण्डलादेव ज्याग्रहणं कार्यम्\Dn{}}
\Row{\PrEn{L057}{57}So in the northern half subtract the breaths of the ascensional difference from the breaths elapsed in the day and take the Sine of the remainder alone. In the southern half take the Sine after adding them. This is indeed a half-chord. But in the northern half, if you take it as the hypotenuse, the corresponding upright gives you only a piece of the gnomon. It does not give you the whole gnomon, because the Sine serving as its hypotenuse starts at the six o’clock circle, above the Earth’s side. In the southern half the Sine running upward from the six o’clock circle is a half-chord too. But only that Sine less the Earth Sine is the hypotenuse of the triangle whose upright is the gnomon. So that hypotenuse is not a half-chord either. It is a Sine difference.}{तत उत्तरगोले द्युगतासुभ्यश्चरासूंस्त्यक्त्वा शिष्टत एव जीवा ग्राह्या, दक्षिणगोले तु चरप्राणसहितेभ्यः\Dn{} सा चार्धात्मिकैव\Dn{} कर्णभूतया तया तु तत्कोटिरूपः शङ्कुखण्ड एवोदग्गोले लभ्यते\Dn{} न कृत्स्नः शङ्कुः ; भूपार्श्वादूर्ध्वगतादुन्मण्डलादेव तत्कर्णभूताया जीवायाः प्रवृत्तेः\Dn{} दक्षिणगोले चोन्मण्डलादूर्ध्वगता ज्यार्धात्मिकैव\Dn{} सा क्षितिज्योनैव श्रुतिः शङ्कुकोटिकत्र्यश्रस्य\Dn{} \PrSa{L057}{57}अतः सापि नार्धज्या\Dn{} किन्तु खण्डज्यैव\Dn{}}
\Row{\Mk{mL28.29}{629}{629}{0}{0}The gnomon, though, taken in the circle corresponding to the vertical circle, is the half-chord from the crossing of the horizon and the vertical circle to the center of the planet’s solid disk. It is the upright here. That is what we have to find, since the shadow depends on it. So the hypotenuse corresponding to that upright is what you must take as the wish. And it starts at the horizon itself. That is why he says “taken from the horizon.”}{दृङ्मण्डलप्रतिमण्डलगतः शङ्कुस्तु क्षितिजदृङ्मण्डलसम्पातात्प्रभृति ग्रहबिम्बघनमध्याग्रार्धज्या\Dn{} सा ह्यत्र कोटिः\Dn{} सैवेहानेया, तदधीनत्वाच्छायायाः\Dn{} ततस्तत्संबन्धी कर्ण एवेच्छात्वेन ग्राह्यः\Dn{} स च क्षितिजादेव प्रवृत्तः\Dn{} अत उक्तं क्षितिजादिति\Dn{}}
\HeadD{Finding the gnomon from the Sine}
\Row{\Mk{mL28.35}{0}{0}{164}{164}How, then, do you find that hypotenuse? To the Sine starting at the six o’clock circle add the Sine of the ascensional difference that lies in the gap between the horizon and that circle. That gives the whole hypotenuse in the north. In the south, subtract it. The resulting chord is neither a full chord nor a half-chord. Here is the shape of the figure. In the northern half the part cut off by the arc is more than a semicircle. In the southern half it is less. What is it, then? It is just a Sine difference.}{कथं पुनस्तस्य कर्णस्यानयनम्\Dn{} उन्मण्डलात् प्रवृत्तायां जीवायां क्षितिजोन्मण्डलान्तरालगता तच्चरज्यापि योज्या\Dn{} तदानीं कृत्स्नः कर्णः सिद्ध्यति सौम्ये\Dn{} याम्ये शोध्या च\Dn{} सा पुनर्न समस्तज्या, नाप्यर्धज्या\Dn{} एवमस्य क्षेत्रस्याकृतिः\Dn{} उत्तरगोले अर्धादधिकं तच्चापक्षेत्रम्\Dn{} दक्षिणगोलेऽर्धादूनमेव\Dn{} का तर्हि, खण्डज्यात्मिकैव\Dn{}}
\Row{\Mk{mL28.44}{630}{630}{0}{0}The Sine you get is measured in minutes of 1/21,600 of half the day circle, since it was the Sine for the breaths gone by or still to go in the day that you took. A breath is exactly the time it takes to turn through 1/21,600 of the day circle. So to get the Sine in minutes of the circle of the stars, use this rule of three: if as many minutes of the day circle as there are in the Radius give as many minutes of the circle of the stars as there are in the day radius, the one we found as the upright corresponding to the declination, how many minutes of the circle of the stars do these many minutes of the day circle give? Multiply the Sine by the day radius and divide by the Radius. That is why he says “on its own day circle.” Now to find the gnomon, use this rule of three: if at a place with latitude a day-circle Sine equal to half the diameter, taken as the hypotenuse, gives the colatitude as the upright, what upright does this “Sine you want on its own day circle” give? What you get is the height of the tip of that Sine. That is the height of the Sun itself, because the Sine you want on its day circle ends at the Sun. That is how to find the gnomon “for what has passed of the day, or for what is left of it.”}{एवमानीता जीवा स्वाहोरात्रार्धखखषड्घनांशकलाप्रमितैव ; यतो दिनगतशेषयोः प्राणानामेव जीवा गृहीता\Dn{} स्वाहोरात्रखखषड्घनांशभ्रमणकालतुल्य एव च प्राणः\Dn{} तस्मात् तस्या ज्योतिश्चक्रकलाप्रमिताया लाभायेदं त्रैराशिकम्~— यदि त्रिज्यातुल्याभिः स्वकलाभिरपक्रमकोटितयानीतस्वाहोरात्रव्यासार्धतुल्या ज्योतिश्चक्रकला लभ्यन्ते, तदैतावतीभिः स्वकलाभिः कियत्यो ज्योतिश्चक्रकला लभ्या इति\Dn{} स्वाहोरात्रव्यासार्धेन हत्वा त्रिज्यया हरणं कार्यं तस्याः, तदर्थं स्वाहोरात्रग्रहणम्\Dn{} तया शङ्क्वानयने पुनरिदं त्रैराशिकम्~— यदि साक्षदेशे विष्कम्भार्धतुल्यायाः स्वाहोरात्रजीवायाः कर्णभूताया लम्बकतुल्या कोटिर्लभ्यते, तदास्याः स्वाहोरात्रेष्टज्यायाः कियतीति स्वाहोरात्रेष्टज्याग्रस्योच्छ्रितिर्लभ्यते\Dn{} सैव रवेरुच्छ्रितिः, रव्यग्रत्वात् स्वाहोरात्रेष्टज्यायाः\Dn{} एवं दिनगतस्य शेषस्य वा शङ्कुः कार्य इत्यर्थः\Dn{}}
\Row{From here on the calculation follows from the reasoning in the chapter on mathematics. From “The square of the base” and what follows, we know that the shadow is the square root of the difference between the squares of the gnomon and the Radius. And by setting up the gnomon’s own circle and using the rule of three, we can also find the shadow and its hypotenuse in fingerbreadths for a 12-fingerbreadth gnomon. There is nothing left to say about that here. That is the idea. Once you have measured the shadow, you can find how much of the day has passed or is left simply by working backward.}{इतःपरं कर्म गणितपादोक्तयुक्तया सिद्धम्\Dn{} तत्र ‘यश्चैव भुजावर्ग’ इत्यादिना शङ्कुत्रिज्यावर्गान्तरमूलं छायेति सिद्धम् स्ववृत्तकल्पनया त्रैराशिकसूत्रेण च द्वादशाङ्गुलशङ्कुच्छायाकर्णाङ्गुलानयनमपि सिद्धम् इति, न किञ्चिदिह वक्तव्यमवशिष्टमिति भावः\Dn{} छायायां प्रमाय ज्ञातायां दिनगतगन्तव्यानयनमपि विपरीतकर्मणैव सिद्धम्\DDn\,२८\DDn{}}
\ifSan\else\par\needspace{224pt}\fi
\HeadC{pL29}{29. The base of the gnomon}{Verse 29}{The base of the gnomon}{आर्या २९}{शङ्क्वग्रम्}
\Row{\PrEn{L058}{58}Next he takes up a related question: how to find the base in this figure:}{\PrSa{L058}{58}अतः प्रासङ्गिकमेतत् क्षेत्रगतभुजानयनं प्रदर्श्यते~—}
\VerseA{\Lat{viṣuvajjīvāguṇitaḥ sveṣṭaḥ śaṅkuḥ svalambakena hṛtaḥ\\\relax astamayodayasūtrād dakṣiṇataḥ sūryaśaṅkvagram}Multiply the gnomon you want by the equinoctial Sine and divide by its colatitude. That is the base of the Sun’s gnomon, to the south of the line of setting and rising.}{विषुवज्जीवागुणितः स्वेष्टः शङ्कुः स्वलम्बकेन हृतः\Dn{}\\ अस्तमयोदयसूत्राद् दक्षिणतः सूर्यशङ्क्वग्रम्\DDn\,२९\DDn{}}
\Row{But then there was no need to say that either, was there? It already follows from the verse on the rule of three. There is nothing wrong with that. This verse is there to make the reasoning clear and to show how the base of the gnomon helps you find the base of the shadow.}{इति\Dn{} तर्हि तदपि न वक्तव्यम्\Dn{} त्रैराशिकसूत्रेणैव सिद्धत्वात्\Dn{} नैष दोषः\Dn{} एतद्युक्तिवैशद्याय छायाभुजानयने शङ्क्वग्रोपयोगप्रदर्शनाय चेदं सूत्रमारभ्यत इति\Dn{}}
\Row{Here is how to lay out the figure. Fasten one end of a string to the horizon a Sine of the amplitude away from the eastern cross, and fasten the other just as far from the western cross. That is how to show the line of setting and rising in either half of the sphere. Now fasten one end of a string at the point on the day circle occupied by the Sun’s disk, and the other at the nearest point on the line of setting and rising. That is the Sine you want on its own day circle.}{तस्मादेवमिह क्षेत्रं प्रदर्शनीयम्\Dn{} पूर्वस्वस्तिकाद् अग्रान्तरे क्षितिजे सूत्रस्यैकमग्रं बद्ध्वा परस्वस्तिकादपि तावत्यन्तर एव बध्नीयात्\Dn{} एवमुभयोर्गोलयोरस्तोदयसूत्रं प्रदर्श्यम्\Dn{} स्वाहोरात्रे पुनः यत्र भास्वद्बिम्बमवतिष्ठते, तत्र सूत्रस्यैकमग्रं बद्ध्वा अन्यदग्रमस्तोदयसूत्रे तत्सन्निकृष्टप्रदेशे बध्नीयात्\Dn{} सा स्वाहोरात्रेष्टज्या\Dn{}}
\Row{On the six o’clock circle too, fasten the ends of a string at the eastern and western points where it meets the day circle. That is the line of setting and rising on the six o’clock circle. The piece of the desired day-circle Sine equal to the gap between the two lines of setting and rising is the Earth Sine. That same length, measured in minutes of the day circle, is the Sine of the ascensional difference. So you have found the two pieces of the hypotenuse, the Sine you want on its day circle, separately and added them. The upright of the figure is the great gnomon itself. The distance from its foot to the line of setting and rising is the base of the gnomon. And that is always to the south. As he says:}{उन्मण्डलेऽपि स्वाहोरात्रस्पृष्टयोः पूर्वापरदिशोः सूत्रस्याग्रद्वयं बध्नीयात्, तद् उन्मण्डलास्तोदयसूत्रम्\Dn{} यः पुनरुभयोरस्तोदयसूत्रयोरन्तरालतुल्यस्वाहोरात्रेष्टज्याखण्डः, सा क्षितिज्या\Dn{} सैव स्वकलाप्रमिता चरज्या\Dn{} एवं स्वाहोरात्रेष्टज्याकर्णस्य द्वौ खण्डौ पृथगानीय योजितौ\Dn{} महाशङ्कुरेवास्य क्षेत्रस्य कोटिः\Dn{} तन्मूलस्य अस्तोदयसूत्रस्य चान्तरालं शङ्क्वग्रम्\Dn{} तच्च नित्यदक्षिणम् ; तदुक्तम्~—}
\VerseQ{That is the base of the Sun’s gnomon, to the south of the line of setting and rising. \Src{\emph{Āryabhaṭīya} 4.29}}{‘अस्तमयोदयसूत्राद् दक्षिणतः सूर्यशङ्क्वग्रम्’}
\Row{That is the base of the triangle.}{इति\Dn{} सा भुजा\DDn\,२९\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL30}{30. Where the Sun rises and sets}{Verse 30}{Where the Sun rises and sets}{आर्या ३०}{अर्काग्रा}
\Row{The hypotenuse of the triangle with the Earth Sine as base and the declination as upright was not given before. Now he gives it:}{यः पुनः क्षितिज्याभुजकस्यापक्रमकोटिकस्य कर्णः पूर्वमनुक्तः स इदानीं प्रदर्श्यते~—}
\VerseA{\Lat{paramāpakramajīvām iṣṭajyārdhāhatāṃ tato vibhajet\\\relax jyā lambakena labdhārkāgrā pūrvāpare kṣitije}Multiply the Sine of the greatest declination by the Sine you want, and divide by the Sine of the colatitude. What comes out is the Sine of the Sun’s amplitude on the horizon, in the east and in the west.}{परमापक्रमजीवामिष्टज्यार्धाहतां ततो विभजेत्\Dn{}\\ ज्यालम्बकेन लब्धार्काग्रा पूर्वापरे क्षितिजे\DDn\,३०\DDn{}}
\Row{\PrEn{L059}{59}By “you want” he means the base arc of the Sun, since it is the Sine of the Sun’s amplitude that we are finding here. The rule also shows how to find the Moon’s amplitude and the rest. So the meaning is this: multiply the Sine of the greatest declination by the Sine of the Sun’s base arc and divide by the Sine of the colatitude. What comes out is the Sine of the Sun’s amplitude. It is the Sine whose tip is at the place where the Sun rises. “On the horizon, in the east and in the west” means that it lies in the eastern and western halves of the horizon, to show how far the places of sunrise and sunset are from the east–west line.}{\PrSa{L059}{59}इति\Dn{} इष्टशब्देन आदित्यभुजा विवक्ष्यते, अर्काग्राया इहानीयमानत्वात्\Dn{} प्रदर्शनं चैतदिन्द्वग्रादेः\Dn{} तदयमर्थः~— परमापक्रमजीवामादित्यभुजज्यया हत्वा ज्यालम्बकेन विभजेत्\Dn{} तत्र लब्धार्काग्रा ज्या\Dn{} उद्यदादित्यप्रदेशेऽग्रं यस्याः सा जीवार्काग्रा\Dn{} पूर्वापरे क्षितिजे सा पूर्वापरक्षितिजार्धयोः पूर्वापरसूत्रादर्कोदयास्तमयविप्रकर्षप्रदर्शनायावतिष्ठते\Dn{}}
\Row{Here again two rules of three have been combined. The first gives the declination. I have already shown that one. To lay out the figure for the second, start at the crossing of the day circle and the six o’clock circle. On either side of it, fasten an end of a string to the day circle, as far from the crossing as the gap between the horizon and the six o’clock circle. Half that string is the Earth Sine.}{अत्रापि त्रैराशिकद्वयमेकीकृतम्\Dn{} तत्र प्रथमेन अपक्रम आनीयते\Dn{} तच्च पूर्वमेव प्रदर्शितम्\Dn{} द्वितीयत्रैराशिकक्षेत्रप्रदर्शनाय स्वाहोरात्रोन्मण्डलसम्पातादुभयतः क्षितिजोन्मण्डलविवरान्तरे स्वाहोरात्रवृत्ते सूत्राग्रद्वयं बध्नीयात्\Dn{} तदर्धं क्षितिज्या\Dn{}}
\Row{Fasten another Earth Sine in the same way on the day circle just as far into the other half of the sphere. Now fasten another string between the midpoints of the two Earth Sine strings. Half of it is the Sine of the declination on the six o’clock circle. Fasten one end of a string where that string crosses the equator, and the other at the tip of the Earth Sine on the horizon. It is the Sine of the Sun’s amplitude, and it serves as the hypotenuse. Here the wish for finding the Sine of the Sun’s amplitude is the Sine of the declination, which is the upright, and the measure is the colatitude. If an upright equal to the Sine of the colatitude gives a hypotenuse equal to the radius, what does an upright equal to the declination give? That is how you get the Sine of the Sun’s amplitude.}{इतरगोलेऽपि तावति स्वाहोरात्रमण्डले एवमेव क्षितिज्यां बध्नीयात्\Dn{} क्षितिज्यासूत्रमध्ययोः पुनरन्यत् सूत्रं बध्नीयात्\Dn{} तदर्धमपक्रमज्योन्मण्डलगता\Dn{} तद्धटिकामण्डलसम्पाते सूत्रस्यैकमग्रं बद्ध्वा अन्यत् क्षितिज्याग्रे क्षितिजे बध्नीयात्\Dn{} सा अर्काग्रा ; सा कर्णभूता\Dn{} अपक्रमज्यया कोट्येच्छात्मिकया लम्बकेन प्रमाणेन चेहार्काग्रानीयते\Dn{} यदि लम्बकतुल्यया कोट्या व्यासार्धतुल्यः कर्णो लभ्यते, तदापक्रमतुल्यया कियानित्यर्काग्रा ज्या लभ्यते\Dn{}}
\Row{\Mk{mL30.22}{0}{0}{165}{165}In finding the declination, the radius is the divisor. In finding the Sine of the amplitude from the declination, the radius is the multiplier. The two are equal and cancel, so the multiplier of the Sine you want is the Sine of the greatest declination, the divisor is the colatitude, and the result is the Sine of the Sun’s amplitude. For bodies that have latitude, though, find their own Sines of the amplitude from the Sine of their true declination, not from the Sine of the base arc with the shift of the solstices included, nor from the Sine of the base arc reckoned from the node. Because of their latitude, their Sines of greatest declination are not all the same. For them you must carry out the second rule of three on its own. To show that, he specifies “the Sun’s amplitude.” That is why Bhāskara puts it this way too:}{तत्रापक्रमानयने व्यासार्धं भागहारः\Dn{} तेनार्काग्रानयने व्यासार्धं गुणकारः\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोरिष्टज्यार्धस्य परमापक्रमज्या गुणकारः, लम्बको भागहारः, फलमर्काग्रा इति\Dn{} विक्षेपवतां पुनः स्फुटापक्रमज्ययैव स्वाग्रज्यानयनं, न पुनः सायनभुजज्यया पातोनभुजज्यया च\Dn{} तेषां विक्षेपवशात् परमापक्रमज्याया नानात्वात्\Dn{} ततस्तेषां द्वितीयत्रैराशिकं पृथगेव कार्यम् इति ज्ञापयितुमर्काग्रेति विशिष्यते\Dn{} अत एव भास्करोऽप्येवमाह~—}
\VerseQ{Multiply the base Sine of the hot-rayed Sun by the greatest declination and divide by the colatitude. They call what comes out the Sine of the Sun’s amplitude. \Src{\emph{Laghubhāskarīya} 3.21}}{‘क्षुण्णां परमया क्रान्त्या भुजाज्यामुष्णदीधितेः\Dn{}\\ लम्बकेन विभज्याप्तामर्काग्रां तां प्रचक्षते\DDn{}’}
\Row{\PrEn{L060}{60}In a rule of three, you see, it is the fruit that should be multiplied by the wish. That is how the verse on the rule of three lays it down. So as not to go against that, here Āryabhaṭa says “Multiply the Sine of the greatest declination.” Bhāskara has it the other way around, “Multiply the base Sine by the greatest declination,” since the result is the same.}{इति\Dn{} त्रैराशिके हि इच्छाराशिना फलहननमेव युक्तम्\Dn{} इति च स्थापितं त्रैराशिकसूत्रे\Dn{} \PrSa{L060}{60}तदविघातार्थमिह परमापक्रमजीवामित्युक्तम्\Dn{} भास्करस्तु फलसाम्यात् ‘क्षुण्णां परमया क्रान्त्या भुजाज्याम्’ इति विपर्ययेणोक्तवान्\Dn{}}
\HeadD{Finding the base of the shadow}
\Row{You can also find the base of the shadow from this. Add the Sine of the Sun’s amplitude and the base of the gnomon in the southern half of the sphere, and take their difference in the northern half. That gives the base of the shadow. Why you add or subtract is plain: the Sine of the Sun’s amplitude is the distance between the east–west line and the line of setting and rising. In the southern half, the line of setting and rising lies south of the east–west line. Still farther south, at a distance equal to the base of the gnomon, is the gnomon. So the sum of the two distances is the distance from the east–west line to the gnomon. That is the north–south base of the shadow. The distance from where that base crosses the east–west line to the center of the circle is the upright. The shadow itself is the hypotenuse.}{छायाभुजानयनमप्यत्रैव सिद्धम्\Dn{} यतोऽग्रद्वययोगो वियोगश्च याम्योत्तरगोलयोश्छाया भुजा\Dn{} तद्योगवियोगयुक्तिश्च स्पष्टा ; यतः पूर्वापरसूत्रस्य अस्तोदयसूत्रस्य चान्तरालमर्काग्रा\Dn{} याम्यगोले ह्यस्तोदयसूत्रं पूर्वापरसूत्राद् याम्यदिग्गतम्\Dn{} ततोऽपि दक्षिणतः शङ्क्वग्रान्तरे च शङ्कुः\Dn{} ततस्तदन्तरालद्वययोग एव शङ्कुपूर्वापरसूत्रान्तरालम्\Dn{} सैव छाया भुजा दक्षिणोत्तरायता\Dn{} तत्पूर्वापरसूत्रसम्पातस्य वृत्तमध्यस्य च अन्तरालं कोटिः\Dn{} तत्कर्णभूता हि छाया\Dn{}}
\Row{\Mk{mL30.44}{631}{631}{0}{0}In the northern half the two lengths go in opposite directions, so take the difference. If the base of the gnomon is smaller than the Sine of the Sun’s amplitude, the gnomon is north of the east–west line by the amplitude Sine less the base of the gnomon. So the base is northward. If instead the base of the gnomon is greater and you subtract the amplitude Sine from it, the gnomon goes so far south from the line of setting and rising that it crosses the east–west line. The base that is left is southward. The square root of the difference between the squares of the shadow and the base is the upright. It points east in the eastern half of the sphere and west in the western half. Multiply each of these two lengths by 12 and divide by the gnomon to get its length in fingerbreadths, pointing in the opposite direction.}{उदग्गोलेऽग्रयोर्भिन्नदिक्कत्वाद् वियोगः\Dn{} तत्रार्काग्रायाः शङ्क्वग्रस्याल्पत्वे शङ्क्वग्रविशुद्धार्काग्रा यावती पूर्वापरसूत्रादुदक् तावत्प्रदेशगतः शङ्कुः\Dn{} ततः सा सौम्यैव भुजा\Dn{} यदा पुनः शङ्क्वग्रस्याधिक्यात् ततोऽर्काग्रा विशोध्यते, तदास्तोदयसूत्राद् दक्षिणतो गच्छता शङ्कुना पूर्वापरसूत्रस्योल्लङ्घनात् तत्र शिष्टा भुजा याम्यैव\Dn{} तच्छायावर्गान्तरमूलं कोटिः\Dn{} सा प्राक्कपाले प्राची, प्रतीची च प्रत्यक्कपाले, एतद्द्वयं द्वादशघ्नं शङ्कुभक्तमङ्गुलात्मकं व्यस्तदिक्कं च\Dn{}}
\Row{Even if you do not know the directions, it is easy to find them with three strings of these lengths. If you do not know the latitude, you can still find the directions at a solstice. When the shadows in the eastern and western halves are equal, use the line between their tips and a line at right angles to it. Or else find them from the line of setting and rising for a star marked out on a round piece of level ground. That too follows from the figures given here for the day circle, the ground, and the rest.}{अनवगतदिक्कस्य दिगवगमनमप्येतत्तुल्यैस्त्रिभिः सूत्रैः सुकरम्\Dn{} अनवगताक्षस्य दिगवगमनं तु अयनसन्धौ पूर्वापरकपालयोश्छाययोस्तुल्ययोः तदग्रद्वयान्तरालसूत्रेण तद्विपरीतसूत्रेण च स्यात्\Dn{} वृत्ताकारसमतलस्थलीगतनक्षत्रास्तोदयसूत्रवशाद्वा वेद्यम्\Dn{} इत्येतदप्यत्रोक्तैः स्वाहोरात्रभूम्याकृत्यादिभिः सिद्धम्\Dn{}}
\Row{\PrEn{L061}{61}\Mk{mL30.54}{0}{0}{166}{166}Besides, around noon the shadow shortens and lengthens slowly, while its upright changes quickly. So the time found from the upright is more exact than the time found from the shadow. Another use of the upright, then, is to tell the time more exactly. It changes quickly because it depends on the Sine of the time from meridian passage. That Sine starts at the crossing of the day circle and the meridian. It therefore runs east–west, which makes it the upright. To get the upright, you still have to multiply that Sine by the day radius and divide by the Radius. Find its length in fingerbreadths as before.}{किञ्च मध्याह्ने छायाह्रासवृद्ध्योर्मान्द्यात् तत्कोट्याः शैघ्र्याच्च छायानीतकालात् कोट्यानीतकालः सूक्ष्मः इति कालस्य सूक्ष्मतया ज्ञानमपि कोट्याः प्रयोजनम्\Dn{} शैघ्र्यं च कोट्या नतकालज्याधीनत्वात्\Dn{} नतज्यायाः स्वाहोरात्रदक्षिणोत्तरमण्डलसम्पातात् प्रवृत्तेः पूर्वापरायतत्वात् कोटित्वम्\Dn{} सापि द्युज्याहता त्रिज्याहृतैव कोटिः\Dn{} \PrSa{L061}{61}तदङ्गुलानयनं प्राग्वत्\Dn{}}
\HeadD{The part from the equinoctial shadow}
\Row{\Mk{mL30.59}{632}{632}{0}{0}You can also find the base in fingerbreadths by working out the two lengths separately in fingerbreadths and then adding or subtracting them. The part that comes from the base of the gnomon is always equal to the equinoctial shadow. For all the other triangles that give this part have the same shape as the triangle with the equinoctial shadow for its base. You can see it by calculation too. If the base for a gnomon 12 fingerbreadths high is the equinoctial shadow, what is the base when the Sine of the colatitude is the upright? In that rule of three, which gives the Sine of the latitude, the multiplier of the equinoctial shadow is the colatitude. The divisor is 12.}{भुजाङ्गुलानयनमप्यग्रयोरङ्गुलं पृथगानीय तत्संयोगेन वियोगेन वा कार्यम्\Dn{} तत्र शङ्क्वग्रांशः सर्वदा विषुवच्छायासमः\Dn{} यतो विषुवच्छायाभुजकत्र्यश्रसमानाकृतित्वं तन्निमित्तानामितरेषामपि\Dn{} गणितकर्मणाप्येतज्ज्ञेयम्\Dn{} यदि द्वादशाङ्गुलशङ्कुकोटिकस्य विषुवच्छाया भुजा तदावलम्बककोटिकस्य कियतीति\Dn{} यदाक्षज्याविषयं त्रैराशिकं तत्र विषुवच्छायाया लम्बको गुणकारः\Dn{} द्वादशसङ्ख्यो हारः\Dn{}}
\Row{Then, to find the base of the gnomon, the multiplier of the Sine of the latitude is the gnomon you want. The colatitude is the divisor. The result is the base of the gnomon. If the gnomon you want gives this base, what base does a gnomon of 12 give? That is the rule of three for finding, in fingerbreadths, the part of the shadow’s base that comes from the gnomon’s base.}{शङ्क्वग्रानयने पुनरक्षज्याया इष्टशङ्कुः गुणकारः\Dn{} लम्बको भागहारः\Dn{} फलं शङ्क्वग्रम्\Dn{} यदीष्टशङ्कोः शङ्क्वग्रं भुजा तदा द्वादशसङ्ख्यस्य कियतीति\Dn{} शङ्क्वग्रसम्बन्धिछायाभुजाङ्गुलानयने त्रैराशिकम्\Dn{}}
\Row{In the first of these rules the colatitude multiplies the equinoctial shadow. In the second it is the divisor. The two are equal and cancel, so the multiplier of the equinoctial shadow is the gnomon you want. The divisor is 12. The result is the base of the gnomon. Next, to get it in fingerbreadths, the multiplier of the gnomon’s base is 12. The divisor is the gnomon you want. So the multiplier and divisor from the earlier calculation become the divisor and multiplier in the later one. That is why, even after three rules of three, you get back just the equinoctial shadow you started with.}{तेषु पूर्वत्र विषुवच्छायाया गुणकारो लम्बकः\Dn{} द्वितीये भागहारः\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोर्विषुवच्छायाया इष्टशङ्कुः गुणकारः\Dn{} द्वादशसङ्ख्यो हारः\Dn{} फलं शङ्क्वग्रम्\Dn{} अङ्गुलानयने पुनः शङ्क्वग्रस्य द्वादशसङ्ख्यो गुणकारः\Dn{} इष्टशङ्कुः हारः\Dn{} ततः पूर्वत्र यौ गुणकारभागहारौ तावेवोत्तरत्र भागहारगुणकारौ स्तः\Dn{} अतः पूर्वं न्यस्ता विषुवच्छायैव त्रैराशिकत्रयेणापि लभ्यते\Dn{}}
\Row{Or you can do it with just two rules of three, not three. Here is the first: if an upright of 12 has the equinoctial shadow for its base, what base does the gnomon you want have? That gives the base of the gnomon. If the gnomon you want gives this base, what base does 12 give? That is the second. Again you get the equinoctial shadow. So this part of the shadow’s base is always northward, since the base of the gnomon is always southward and the shadow points the other way.}{अत्र द्वे एव वा त्रैराशिके स्तः, न त्रीणि सन्ति\Dn{} यथा~— यदि द्वादशसङ्ख्याकोट्या विषुवद्भा भुजा तदेष्टशङ्कोः कियतीत्याद्यः\Dn{} तत्र शङ्क्वग्रं लभ्यते\Dn{} यदीष्टशङ्कोः शङ्क्वग्रं भुजा तदा द्वादशसङ्ख्यस्य कियतीति द्वितीयम्\Dn{} तत्रापि विषुवच्छायैव लभ्यते, इति भुजायास्तदंशः सौम्य एव सदा, नित्यदक्षिणत्वाच्छङ्क्वग्रस्य छायायाश्च तद्विपरीतदिक्कत्वात्\Dn{}}
\Row{\Mk{mL30.85}{0}{0}{167}{167}So at the equinox, even away from noon, the tip of the shadow at any instant touches the very line that lies north of the east–west line by as many fingerbreadths as the equinoctial shadow. That line too is therefore called the equinoctial line. But when there is a Sine of the Sun’s amplitude, the tip of the shadow lies south of the equinoctial line in the northern half of the sphere and north of it in the southern half, by just the number of fingerbreadths in the amplitude at that moment. The \emph{Brahmasiddhānta} says:}{तस्मात् पूर्वापररेखाया उत्तरतो विषुवद्भाङ्गुलविप्रकृष्टायां रेखायामेव मध्याह्नादन्यत्रापि विषुवति तात्कालिकच्छायाग्रं स्पृशति\Dn{} अतः सापि विषुवत्संज्ञरेखा\Dn{} अर्काग्रायां सत्यां पुनः सौम्येतरयोर्गोलयोर्विषुवद्रेखाया याम्योत्तरयोर्दिशोः तात्कालिकाग्राङ्गुलविप्रकृष्टे प्रदेश एव छायाग्रं स्यात्\Dn{} तदुक्तं ब्रह्मसिद्धान्ते~—}
\VerseQ{\PrEn{L062}{62}The distance between the tip of the shadow you want and the equinoctial line is called the amplitude. \Src{\emph{Sūryasiddhānta} 3.7}}{\PrSa{L062}{62}“इष्टच्छायाग्रविषुवन्मध्यमग्राभिधं भवेत्\Dn{}”}
\Row{The \emph{Sūryasiddhānta} also says:}{इति\Dn{} सूर्यसिद्धान्तेऽप्युक्तम्~—}
\VerseQ{The distance between the shadow you want and the equinoctial line is called the amplitude. \Src{\emph{Sūryasiddhānta} 3.7}}{“इष्टच्छायाविषुवतोर्मध्यमग्राभिधीयते\Dn{}”}
\Row{The expression \emph{arkāgrā}, “Sine of the Sun’s amplitude,” is feminine because the word it qualifies is \emph{jyā}, “Sine.” The idea is that the corresponding part of the shadow’s base is also called \emph{agrā}, “amplitude.”}{इति\Dn{} अर्काग्राया विशेष्यस्य ज्यात्वात् स्त्रीत्वम्\Dn{} ततः तत्सम्बन्धिनी छायाभुजाप्यग्राभिधीयते इत्याशयः\Dn{}}
\HeadD{What makes the amplitude vary}
\Row{It changes from one instant to the next. There are two reasons for that: the shadow’s hypotenuse in fingerbreadths changes, and the Sine of the amplitude changes. The Sine of the Sun’s amplitude itself depends on two things, the declination and the colatitude. So there are three things that make the amplitude in fingerbreadths vary: the Sine of the Sun’s base arc, the Sine of the colatitude, and the shadow’s hypotenuse.}{सा प्रतिक्षणं भिन्ना\Dn{} तद्भेदकारणं द्विविधं~— छायाकर्णाङ्गुलभेदोऽग्रज्याभेदश्च\Dn{} अर्काग्राया अपि कारणद्वयं विद्यते~— अपक्रमो लम्बकश्च\Dn{} अतोऽङ्गुलात्मिकाया अग्राया भेदकारणं त्रिविधं~— रविभुजाज्या, लम्बकज्या, छायाकर्णश्च\Dn{}}
\Row{But how do you know that as the Sun comes closer to the horizon or goes farther from it, the shadow’s hypotenuse alone makes the amplitude grow or shrink, and not the shadow itself, the upright, or the time from meridian passage? Here is the answer. The rule of three is this: if on the sphere of the stars, whose radius is the Radius, you have so many minutes for the shadow’s hypotenuse, upright, base, Sine of the Sun’s amplitude, and so on, how many fingerbreadths of shadow and the rest do you get on a sphere whose radius equals the shadow’s hypotenuse in fingerbreadths? On the sphere of the stars, a change in the time from the meridian changes the shadow and the other lengths, not the Sine of the Sun’s amplitude. At any given instant it is the same for observers east and west on the same circle of latitude on Earth, even though their times from the meridian differ. In the rule of three for finding the length in fingerbreadths, the radius is always the divisor, in every case. The only thing that varies with the time from the meridian is the wish, the shadow’s hypotenuse.}{ननु छायाकर्ण एव क्षितिजासत्तिर्विप्रकर्षवशाज्जायमानयोर्वृद्धिह्रासयोर्हेतुः, न छाया नापि कोटिः, न च नतकालः, इति कथं निश्चीयते\Dn{} उच्यते~— यदि त्रिज्यातुल्यविष्कम्भार्धे भगोले इयत्यश्छायाकर्णकोटिभुजार्काग्रादिलिप्ताः, तदा छायाकर्णाङ्गुलतुल्यविष्कम्भार्धे कियन्ति छायाद्यङ्गुलानीति ह्यत्र त्रैराशिकम्\Dn{} तत्र भगोलगतानां छायादीनामेव नतभेदाद् भेदो नार्काग्रायाः\Dn{} सा हि एकस्मिन् भूवृत्ते पूर्वापरदिग्गतानां नतभेदेऽपि समैव तात्कालिकी\Dn{} तदङ्गुलानयनत्रैराशिके सर्वत्र सदापि व्यासार्धमेव भागहारः\Dn{} तत्रेच्छाभूतस्य छायाकर्णस्यैव नतवशाद् भेदः\Dn{}}
\Row{So it is that alone that changes the fruit of the wish, the number of fingerbreadths in the Sun’s amplitude. The other rules of three for the amplitude in fingerbreadths take the shadows and other lengths on the small and large spheres as wish and measure. The wish and the measure, the shadows and other lengths on the two spheres, correspond at one and the same instant. Here it is their hypotenuses that correspond. So the lengths on the small sphere serve as multipliers, and those on the large sphere as divisors, only as stand-ins for their hypotenuses. Thus over the course of the day the Sun’s amplitude in fingerbreadths grows and shrinks just as the shadow’s hypotenuse in fingerbreadths does.}{ततस्तद्वशादेव तदिच्छाफलस्य अर्काग्राङ्गुलसङ्ख्याया भेदः यानि पुनरग्राङ्गुलविषयाणि त्रैराशिकान्तराणि अल्पमहागोलगतछायादीच्छाप्रमाणानि\Dn{} उभयगोलगतानां छायादीच्छाप्रमाणानामेककालिको मिथः सम्बन्धः\Dn{} तत्कर्णयोरिहैव\Dn{} ततः कर्णप्रतिनिधित्वेनैवाल्पगोलगतानां छायादीनां गुणकारत्वं महाक्षेत्रगतानां भागहारत्वं चेति छायाकर्णाङ्गुलवृद्धिह्रासवदेव दिनावयवेऽप्यङ्गुलात्मिकाया अर्काग्राया अपि वृद्धिह्रासौ\Dn{}}
\Row{\PrEn{L063}{63}\Mk{mL30.110}{633}{633}{0}{0}It will not do to set up a rule of three like this: if this many fingerbreadths of shadow give this many fingerbreadths of amplitude, how many will that many fingerbreadths of shadow give? Their connection depends on another condition. Only the shadow’s hypotenuse and the amplitude in fingerbreadths have an unconditional connection. As for the change due to declination, it is mentioned to show what to do differently when finding the directions from the Sun away from a solstice:}{यद्येतावद्भिश्छायाङ्गुलैरेतावदग्राङ्गुलं लब्धं, तदैतावद्भिः कियदिति न त्रैराशिकं कर्तुं युक्तम्\Dn{} औपाधिकत्वात् तत्सम्बन्धस्य\Dn{} छायाकर्णाग्राङ्गुलयोरेवानौपाधिकः सम्बन्धः\Dn{} \PrSa{L063}{63}यः पुनरपक्रमवशाद् भेदः, स चायनसन्धितोऽन्यत्र सवितरि दिगवगमने विशेषं प्रदर्शयितुमुक्तः—}
\VerseQ{\Mk{mL30.114}{0}{0}{168}{168}Take the difference between the earlier and later Sines of the declination, multiply it by the shadow’s hypotenuse in fingerbreadths, and divide by the colatitude. Shift the eastern point by that amount in the direction given by the half of the year. \Src{\emph{Tantrasaṅgraha}}}{‘भेदात् पूर्वापरक्रान्त्योः छायाकर्णाङ्गुलाहतात्\Dn{}\\ लम्बकाप्तं पूर्वबिन्दोर्नीत्वा कार्योऽत्र सोऽयनात्\DDn{}’}
\Row{\Mk{mL30.115}{634}{634}{0}{0}Besides, the base and upright of the shadow cannot grow and shrink the way the shadow does. If they grew and shrank with the shadow, it would point in the same direction even as the time changed. Yet you see it pointing in a different direction at every instant: at noon it runs north–south, and at other times it points another way. Anyone who knows the rule of three and the principles of base and upright and the rest can work all this out from the shadow, its hypotenuse, and the amplitude. The principle of equal gnomons proves it too.}{इति\Dn{} अपि च छायावृद्धिह्रासवत् तद्भुजाकोटिवृद्धिह्रासौ नैव युज्येते\Dn{} यदि छायावशात् तयोर्वृद्धिह्रासौ, तर्हि कालभेदेऽप्येकदिङ्मुखी स्यात् छाया\Dn{} दृश्यते च प्रतिक्षणं भिन्नदिक्कैव, यतो मध्याह्ने दक्षिणोत्तरायता अन्यदा दिगन्तराभिमुखी च\Dn{} एतत्सर्वं छायाकर्णाग्रैः त्रैराशिकभुजा कोट्यादिन्यायज्ञैर्ज्ञातुं शक्यम्\Dn{} समशङ्कुन्यायेन च सेत्स्यतीति\DDn\,३०\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL31}{31. The Sun due east or due west}{Verse 31}{The Sun due east or due west}{आर्या ३१}{समशङ्कुः}
\Row{Now he gives the rule for finding the gnomon on the prime vertical, which is the point of all this:}{तत्सारभूतसमशङ्क्वानयनमाह—}
\VerseA{\Lat{sā viṣuvajjyonā ced viṣuvadudaglambakena saṅguṇitā\\\relax viṣuvajjyayā vibhaktā labdhaḥ pūrvāpare śaṅkuḥ}If it is less than the equinoctial Sine and lies north of the equator, multiply by the colatitude and divide by the equinoctial Sine. What comes out is the gnomon on the prime vertical.}{सा विषुवज्ज्योना चेद् विषुवदुदग्लम्बकेन सङ्गुणिता\Dn{}\\ विषुवज्ज्यया विभक्ता लब्धः पूर्वापरे शङ्कुः\DDn\,३१\DDn{}}
\Row{The Sun, a planet, or a star can cross the prime vertical only if that Sine of declination lies “north of the equator,” in the northern half of the sphere, and is “less than the equinoctial Sine.” That tells you when the rule applies: in the southern country, even in the northern half of the sphere, the prime vertical is crossed only at certain times. But it is the Sine of the amplitude, not the Sine of declination, that is to be multiplied by the Sine of the colatitude and divided by the equinoctial Sine. What comes out is the gnomon on the due east–west circle. A gnomon on that circle is just what we mean by “the gnomon on the prime vertical.”}{इति\Dn{} सा अपक्रमजीवा विषुवदुदग् उदग्गोलगा विषुवज्ज्योना चेदेव रवेः ग्रहाणां भानां वा सममण्डलप्रवेशः सम्भवति\Dn{} इति दक्षिणापथे उत्तरगोलेऽपि सममण्डलप्रवेशस्य कादाचित्कत्वात् तदानयनविषयः प्रदर्शितः\Dn{} लम्बकेन सङ्गुणिता सार्काग्रैव नापक्रमज्या विषुवज्ज्यया विभक्ता कार्या\Dn{} तत्र लब्धः पूर्वापरे शङ्कुः\Dn{} पूर्वापरमण्डलस्थः शङ्कुः सममण्डलशङ्कुरिति यावत्\Dn{}}
\Row{Here again the hypotenuse is the Sine on the day circle for the moment of crossing the prime vertical. The gnomon on the prime vertical is the upright, and the base is the base of the gnomon at that moment. It is equal to the Sine of the amplitude, because the gnomon stands on the due east–west line. For the Sine of the amplitude measures the distance between the due east–west line and the line of setting and rising. At the crossing of the prime vertical the base of the gnomon measures exactly that distance too. That is why the two are equal.}{अत्रापि सममण्डलप्रवेशकालभवा स्वाहोरात्रेष्टज्यैव कर्णः\Dn{} सममण्डलशङ्कुः कोटिः; तत्कालशङ्क्वग्रमेव भुजा\Dn{} तच्च अर्काग्रतुल्यं, समपूर्वापरसूत्रस्थत्वाच्छङ्कोः\Dn{} पूर्वापरास्तोदयसूत्रान्तरालतुल्या ह्यग्रज्या\Dn{} शङ्क्वग्रे च सममण्डलप्रवेशे तत्तुल्यमेवेति तयोः साम्यम्\Dn{}}
\Row{\PrEn{L064}{64}Tie one end of a string at the foot of the gnomon on the prime vertical. Tie the other where the rising-and-setting line of the six o’clock circle crosses the desired Sine on the day circle. That divides the triangle in two. At the equator their uprights and hypotenuses are equal and their bases are zero, so even the triangle dwindles to nothing. As the base and upright given by the latitude and colatitude grow and shrink, the three triangles change shape from place to place. But at any one place they are all of the same shape, because the growth of their sides follows the elevation of the pole.}{अत्र सममण्डलशङ्कुमूले सूत्रस्यैकमग्रं बद्ध्वा उन्मण्डलास्तोदयसूत्रस्वाहोरात्रेष्टज्यासम्पातेऽन्यदग्रं बध्नीयात्\Dn{} तदा द्विधा भिन्नमिदं त्र्यश्रक्षेत्रम्\Dn{} निरक्षदेशे तेषां कोटिकर्णयोः साम्याद् भुजाशून्यत्वाच्च, त्र्यश्रोऽपि शून्यतामेति\Dn{} \PrSa{L064}{64}ततः क्रमेण अक्षावलम्बकभुजाकोटिवृद्धिह्रासानुरूपमेतत् त्र्यश्रत्रयं प्रतिदेशं नानाकारमपि एकस्मिन् देशे तुल्याकारमेव, यतस्तेषां बाहुसक्ता वृद्धिर्ध्रुवोच्छ्रयानुसारिणी\Dn{}}
\Row{Of the three, the large triangle has the Sine of the amplitude for its base, the gnomon on the prime vertical for its upright, and the desired Sine on the day circle for its hypotenuse. In the lower piece the desired Sine of declination is the upright, the Earth Sine is the base, and the Sine of the amplitude is the hypotenuse. In the upper piece the gnomon on the prime vertical is the hypotenuse, the desired Sine of declination is the base, and the upright is the desired half-chord on the day circle above the six o’clock circle. Those are the three triangles. Given any one of the base, upright, and hypotenuse, you can find the others in just the same way by the rule of three, using the Sines of the latitude and colatitude and the radius.}{त्रिष्वपि महतः क्षेत्रस्यार्काग्रा भुजा, समशङ्कुः कोटिः, स्वाहोरात्रेष्टज्यैव कर्णश्च\Dn{} अधःखण्डस्येष्टापक्रमज्या कोटिः, क्षितिज्या भुजा, अर्काग्रा कर्णः\Dn{} ऊर्ध्वखण्डस्य तु समशङ्कुः कर्णः, इष्टापक्रमज्या भुजा, उन्मण्डलोर्ध्वगतस्वाहोरात्रेष्टज्यार्धात्मिका कोटिः\Dn{} एवमिदं त्र्यश्रत्रयम्\Dn{} तत्र भुजाकोटिकर्णेष्वेकेन ज्ञातेन अक्षावलम्बकव्यासार्धैस्त्रैराशिकेनैवान्यानयनं समानमेव\Dn{}}
\Row{Here the rule of three is used specifically to find the gnomon on the prime vertical from the Sine of the amplitude. A base equal to the Sine of the latitude gives an upright equal to the Sine of the colatitude. What, then, does the Sine of the amplitude give? All this and the rest follows as soon as you show the figure. So there are many ways to find the gnomon on the prime vertical. That is why Bhāskara too says:}{तत्र अर्काग्रज्यया समशङ्क्वानयन एव त्रैराशिकम्\Dn{} अक्षज्यातुल्यया भुजया लम्बकतुल्या कोटिर्लभ्यते\Dn{} तदग्रज्यया कियतीति\Dn{} इत्यादिकं सर्वं तत्क्षेत्रप्रदर्शनेनैव सिद्धम्\Dn{} एवं बहुधा समशङ्क्वानयनं स्यात्\Dn{} अत एव भास्करोऽप्याह~—}
\VerseQ{\Mk{mL31.29}{0}{0}{169}{169}Take a north declination whose Sine is smaller than the Sine of the geographical latitude. Multiply its Sine by half the diameter and divide by the Sine of the geographical latitude. The quotient is the Sun’s gnomon on the due east–west circle. \Src{\emph{Laghubhāskarīya} 3.22}}{‘पलज्योनामुदक्क्रान्तिं विष्कम्भार्धहतां हरेत्\Dn{}\\ समपूर्वापरः शङ्कुर्लब्धार्कस्य पलज्यया\DDn{}’}
\Row{Here you find the hypotenuse from the base, so the Sine of the geographical latitude, which serves as a base, is the measure. The radius, which serves as a hypotenuse, is the fruit. That is why it makes sense to multiply the Sine of declination by half the diameter and divide it by the Sine of the geographical latitude. All three quantities belong to the upper piece of the triangle we showed before.}{इति\Dn{} तत्र भुजया कर्ण आनीयते इति भुजात्मिका पलज्याप्रमाणम्\Dn{} कर्णात्मकं व्यासार्धं च फलम्\Dn{} अत एव विष्कम्भार्धगुणनं पलज्याहरणं चापक्रमस्य युज्यते\Dn{} एतत्त्रयमपि पूर्वप्रदर्शितत्र्यश्रोर्ध्वखण्डगतम्\Dn{}}
\HeadD{The shadow on the prime vertical}
\Row{\Mk{mL31.35}{635}{635}{170}{170}When the Sun is on the prime vertical, there are many ways to find the shadow hypotenuse too. Here is the rule of three: if the gnomon on the prime vertical has the radius as its hypotenuse, what hypotenuse does a gnomon of 12 fingerbreadths have? Or multiply the Sine of the latitude by 12 and divide by the Sine of declination. The quotient is the shadow hypotenuse when the Sun is on the prime vertical. For if you divide half the diameter into as many parts as there are units in the Sine of the latitude, the gnomon on the prime vertical consists of as many of these parts as there are units in the Sine of declination.}{सममण्डलस्थेऽर्के छायाकर्णानयनमपि बहुधा कार्यम्\Dn{} यदि समशङ्कोः व्यासार्धं कर्णः तदा द्वादशाङ्गुलशङ्कोः कियानिति हि तत्र त्रैराशिकम्\Dn{} द्वादशहताया वा अक्षज्यायाः क्रान्तिज्याप्तः सममण्डलगेऽर्के छायाकर्णः\Dn{} यतो विष्कम्भार्धाक्षज्यांशाः क्रान्तिज्यातुल्याः समशङ्कुत्वं लभन्ते\Dn{}}
\Row{Or use these two inverse rules of three. If a gnomon equal to the radius has a shadow hypotenuse of 12, how long is the shadow hypotenuse with a gnomon of this length? Since the rule of three is inverse, the wish is the divisor. The measure is the multiplier. This way too, dividing 12 times the radius by the gnomon gives the shadow hypotenuse.}{यद्वेमे व्यस्तत्रैराशिके\Dn{} यदि व्यासार्धतुल्ये शङ्कौ द्वादशसङ्ख्या छायाकर्णः तदा एतावति शङ्कौ कियान् छायाकर्ण इति\Dn{} अस्य त्रैराशिकस्य व्यस्तत्वाद इच्छाराशिः भागहारः\Dn{} प्रमाणराशिः गुणकारः\Dn{} एवमपि द्वादशघ्नाद् व्यासार्धाच्छङ्कुनाप्तश्छायाकर्णः\Dn{}}
\Row{\PrEn{L065}{65}Here is the second one: if a north declination equal in Sine to the Sine of the latitude gives a shadow hypotenuse of 12 on the prime vertical, what does the declination in question give? Here the desired Sine of declination is the wish, so it is the divisor. The Sine of the latitude is the measure, so it is the multiplier. The fruit of the measure, 12, is the multiplicand. Or multiply the Sine of the colatitude by the equinoctial shadow and divide by the Sine of the north declination, which is less than the latitude. That gives the shadow hypotenuse on the prime vertical.}{\PrSa{L065}{65}यद्यक्षज्यातुल्य उदगपक्रमे द्वादशसङ्ख्यः सममण्डलछायाकर्णः, तदैतावत्यपक्रमे कियानिति द्वितीयम्\Dn{} इहेष्टापक्रमस्येच्छात्वाद् भागहारत्वम्\Dn{} अक्षज्यायाः प्रमाणत्वाद् गुणकारत्वं च\Dn{} द्वादशसङ्ख्यं प्रमाणफलं गुण्यम्\Dn{} यद्वा विषुवच्छायाहताल्लम्बकादक्षोनोदक्क्रान्तिज्याप्तः सममण्डलछायाकर्णः\Dn{}}
\Row{\Mk{mL31.49}{636}{636}{0}{0}Why? Because 12 times the Sine of the latitude has the same numerical value as the equinoctial shadow times the Sine of the colatitude. Why do they have the same value? The product of the base of the large figure and the upright of the small one is the Sine of the latitude times 12. The product of the upright of the large figure and the base of the small one is the equinoctial Sine times the Sine of the colatitude. That is why their numerical values are equal. Or put it this way: if a triangle with an upright of 12 has the equinoctial shadow as its base, what is the base of a triangle whose upright is the Sine of the colatitude? That is the rule of three for finding the Sine of the latitude: divide the product of the equinoctial shadow and the Sine of the colatitude by 12. If you multiply the result by 12 again, you get the very same product, because dividing by 12 is how you got the Sine in the first place. So the two products are equal.}{कुतः, द्वादशहताक्षज्याया विषुवद्भाघ्नलम्बकज्यायाश्च सङ्ख्यासाम्यात्\Dn{} कुतः सङ्ख्यासाम्यम्\Dn{} महाक्षेत्रगतभुजाया अल्पक्षेत्रगतकोट्याश्च संवर्गोऽक्षज्याद्वादशाभ्यासः\Dn{} महाक्षेत्रगतकोट्या अल्पक्षेत्रगतभुजायाश्च घातो विषुवज्ज्यालम्बकवधः\Dn{} अतः सङ्ख्यासाम्यम्\Dn{} यद्वा यदि द्वादशकोटिकस्य विषुवद्भा भुजा तदावलम्बककोटिकस्य कियती इति\Dn{} यदक्षज्यानयने त्रैराशिकं तत्र विषुवद्भालम्बकाभ्यासाद् द्वादशभिरक्षज्या लभ्यते\Dn{} तस्यां पुनर्द्वादशभिरेव हतायां स एव घातः स्यात् ; यतो द्वादशभिरात्मलाभोऽभूद् इत्युभयोर्घातयोस्तुल्यत्वम्\Dn{}}
\Row{\Mk{mL31.57}{637}{637}{171}{171}If you measure the noon shadow and its hypotenuse, you can find the hypotenuse on the prime vertical from those two as well. How? Only if the tip of the noon shadow lies between the due east–west line and the equinoctial shadow line will the Sun cross the prime vertical that day. In that case subtract the noon shadow from the equinoctial shadow and take what remains as the amplitude in fingerbreadths. If this noon amplitude gives the shadow hypotenuse at noon, what will an amplitude equal to the equinoctial shadow give? The \emph{Sūryasiddhānta} says:}{मध्याह्नछायाकर्णौ प्रमाय ज्ञात्वा ताभ्यामपि सममण्डलकर्ण आनेतुं शक्यः\Dn{} कथम्, यदि पूर्वापरविषुवद्रेखान्तरालगं छायाग्रं तर्ह्येव तस्मिन्नहनि भास्वतः सममण्डलप्रवेशः स्यात्, तदा विषुवच्छायाया मध्याह्नछायां त्यक्त्वा शिष्टमग्राङ्गुलं ज्ञेयम्\Dn{} यद्यनेन मध्याह्नाग्रया तात्कालिकछायाकर्णो लभ्यते तदा विषुवच्छायातुल्यया अग्रया कियानिति\Dn{} उक्तं च सूर्यसिद्धान्ते~—}
\VerseQ{Multiply the Sines of the colatitude and the latitude by the equinoctial shadow and by 12, respectively. Divide each by the Sine of declination. Both quotients give the hypotenuse when the Sun is on the prime vertical.}{‘लम्बाक्षजीवे विषुवच्छायाद्वादशसङ्गुणे\Dn{}\\ क्रान्तिज्याप्तौ तु तौ कर्णौ सममण्डलगे रवौ\DDn{}}
\VerseQ{When the declination is north and less than the latitude, multiply the noon hypotenuse by the equinoctial shadow and divide by the noon amplitude. That is the hypotenuse. \Src{\emph{Sūryasiddhānta} 3.26–27}}{सौम्याक्षोना यदा क्रान्तिः स्यात् तदा द्युदलश्रवः\Dn{}\\ विषुवच्छाययाभ्यस्तः कर्णो मध्याग्रयोद्धृतः\DDn{}’}
\HeadD{Longitude and time from the crossing}
\Row{The same reasoning lets you find the Sun’s true position from the gnomon on the prime vertical. Bhāskara gives that rule too:}{इति\Dn{} सममण्डलशङ्कुनार्कस्फुटानयनमप्यनयैव युक्त्या सेत्स्यति\Dn{} तदप्याह भास्करः~—}
\VerseQ{\PrEn{L066}{66}Multiply the gnomon obtained by the shadow procedure by the Sine of the geographical latitude and divide by the Sine of the greatest declination. The quotient is a Sine whose arc is in minutes.}{\PrSa{L066}{66}‘छायाविधानसम्प्राप्तः शङ्कुः क्षुण्णः पलज्यया\Dn{}\\ क्रान्त्या परमया भक्तो लब्धजीवा कलाधनुः\DDn{}}
\VerseQ{\Mk{mL31.67}{0}{0}{172}{172}The Sun’s position is also given by subtracting that arc from half a circle. This is the Sun found from the gnomon and shadow in the direction of the prime vertical. \Src{\emph{Laghubhāskarīya} 3.24–25}}{तिग्मांशुर्मण्डलार्धाच्च परिशुद्धोऽभिधीयते\Dn{}\\ सममण्डलदिङ्मार्गशङ्कुछायाप्रसाधितः\DDn{}’}
\Row{\Mk{mL31.68}{638}{639}{0}{0}This is simply the calculation of the gnomon on the prime vertical worked backward. To reverse it, first combine the rule of three for the declination and the rule of three for the gnomon on the prime vertical. In the first the radius is the divisor. In the second it is the multiplier. The two are equal and cancel, leaving the Sine of the greatest declination as the multiplier of the desired base Sine. The Sine of the latitude is the divisor. The result is the gnomon on the prime vertical. That is why the gnomon on the prime vertical, multiplied by the Sine of the latitude and divided by the radius, can also give the Sun’s base Sine.}{इति\Dn{} समशङ्क्वानयनविपरीतकर्मैवैतत्\Dn{} तत्र अपक्रमविषयं समशङ्कुविषयं च त्रैराशिकमेकीकृत्य समशङ्क्वानयनस्य वैपरीत्यमस्य\Dn{} तत्र पूर्वत्र व्यासार्धं भागहारः\Dn{} उत्तरत्र गुणकारः\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोरिष्टभुजज्यायाः परमापक्रमो गुणकारः\Dn{} अक्षज्या भागहारः\Dn{} फलं समशङ्कुरिति\Dn{} अत एवाक्षज्याहतः समशङ्कुर्व्यासार्धाप्तो भानुभुजाज्यापि स्यात्\Dn{}}
\Row{\Mk{mL31.77}{640}{641}{0}{0}This also lets you find how far from noon the Sun is when it crosses the prime vertical. Here is how. We said that the desired Sine on the day circle, from the six o’clock circle to the prime vertical, is the upright in the triangle whose hypotenuse is the gnomon on the prime vertical. Its base is the Sine of declination. So multiply the Sine of declination by the Sine of the colatitude and divide by the Earth Sine. The quotient is that upright. Take the square root of the difference between its square and the square of the day radius. That is the Sine of the arc on the day circle between the meridian and the prime vertical. At that moment it is also the great shadow. At other times it is the upright of the shadow hypotenuse that gives the Sine of the arc on the day circle between the Sun and the meridian.}{एतद्द्वारा सममण्डलप्रवेशनतानयनमपि सेत्स्यति\Dn{} तद्यथा~— उन्मण्डलात्प्रभृति सममण्डलान्ता स्वाहोरात्रेष्टज्या समशङ्कुकर्णस्य कोटिरित्युक्तम्\Dn{} तद्भुजा च अपक्रमज्या\Dn{} तस्मादपक्रमज्यां लम्बकेन हत्वा क्षितिज्यया हृत्वा लब्धा तत्कोटिः\Dn{} तस्याः स्वाहोरात्रार्धस्य च वर्गान्तरमूलं दक्षिणोत्तरसममण्डलान्तरालगतस्वाहोरात्रचापस्य ज्या\Dn{} सैव तदानीं महाछायापि\Dn{} अन्यदा छायाकर्णस्य कोटिरेव सवितृवियदन्तरस्वाहोरात्रचापज्या\Dn{}}
\Row{In finding the Sine of declination from the Sun’s base Sine, the radius is the divisor. The Sine of the greatest declination is the multiplier. Then, in finding the upright from the Sine of declination, the Sine of the colatitude is the multiplier. The Sine of the latitude is the divisor. Since the Sine that is the upright lies on the day circle, you have to find the time of its turning from that upright as measured on its own day circle.}{रविभुजया अपक्रमज्यानयने व्यासार्धं भागहारः\Dn{} परमापक्रमो गुणकारः\Dn{} पुनस्तया कोट्यानयने लम्बको गुणकारः\Dn{} अक्षज्या भागहारः\Dn{} कोटिज्यायाः स्वाहोरात्रवृत्तगतत्वात् तद्भ्रमणकालानयनं स्वाहोरात्रप्रमितयैव कोट्या कार्यम् इति\Dn{}}
\Row{\Mk{mL31.89}{642}{643}{0}{0}To convert it, the Radius is the multiplier. The day radius is the divisor. So when the equal radius factors cancel, the multiplier of the Sun’s base Sine is the product of the Sine of the colatitude and the Sine of the greatest declination. The divisor is the product of the Sine of the latitude and the day radius. The result is the time Sine for the interval between the six o’clock circle and the prime vertical. Its Cosine is the time Sine for the Sun’s distance from the meridian. The arc of that Sine gives the breaths from noon at the crossing of the prime vertical. Bhāskara gives that rule too:}{तत्परिणामे व्यासार्धं गुणकारः\Dn{} स्वाहोरात्रार्धं भागहारः\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोर्भानुभुजाज्याया लम्बकपरमापक्रमघातो गुणकारः\Dn{} अक्षज्यास्वाहोरात्रार्धघातो भागहारः\Dn{} फलम् उन्मण्डलसममण्डलान्तरकालज्या\Dn{} तत्कोटिः सवितृवियदन्तरकालज्या\Dn{} तच्चापं सममण्डलनतासवः\Dn{} तच्चाह भास्करः~—}
\Row{\PrEn{L067}{67}\Mk{mL31.97}{0}{0}{173}{173}Or multiply the Sun’s base Sine by the Sine of the greatest declination and divide by the radius of the day circle. Multiply the quotient by the Cosine of the latitude and divide by the Sine of the latitude. Subtract the square of that quotient from the square of the Radius and take the square root. Its arc gives the breaths from the middle of the sky.}{\PrSa{L067}{67}‘भानोर्भुजामभिहतां परमापमेन\\ द्युव्यासभेदभजिताप्तहताक्षकोटिः\Dn{}\\ अक्षज्ययाप्तकृतिशुद्धकृतेस्त्रिमौर्व्या\\ मूलस्य काष्ठमसवो गगनावधेर्वा\DDn{}’ इति\DDn\,३१\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL32}{32. The Sun at noon}{Verse 32}{The Sun at noon}{आर्या ३२}{मध्याह्नशङ्कुच्छाये}
\Row{To find the gnomon at a time of your choosing from the greatest gnomon, he first shows what that greatest gnomon is:}{परशङ्कुनेष्टशङ्क्वानयनाय तं प्रदर्शयति~—}
\VerseA{\Lat{kṣitijād unnatabhāgānāṃ yā jyā sā paro bhavec chaṅkuḥ\\\relax madhyān natabhāgajyā chāyā śaṅkos tu tasyaiva}The Sine of the degrees by which it has risen above the horizon is the greatest gnomon. The Sine of the degrees by which it has come down from the middle is the shadow of that same gnomon.}{क्षितिजादुन्नतभागानां या ज्या सा परो भवेच्छङ्कुः\Dn{}\\ मध्यान्नतभागज्या छाया शङ्कोस्तु तस्यैव\DDn\,३२\DDn{}}
\Row{\Mk{mL32.3}{0}{0}{174}{174}By “the degrees by which it has risen above the horizon” he means the degrees along the meridian, from its cross with the horizon up to the upper part of the day circle. Their Sine is “the greatest gnomon” for that day. Count the degrees down from the zenith along the meridian as far as the day circle. Their Sine is “the shadow of that same gnomon.” How then do you find the gnomon? Add the product of the Sines of the latitude and declination to the product of the day radius and the Sine of the colatitude. Divide by the Radius, and the quotient is the greatest gnomon in the northern half of the sphere. In the southern half take the difference and divide by the Radius. This follows from the reasoning for finding Sine differences.}{इति\Dn{} क्षितिजादुन्नतभागानां क्षितिजदक्षिणोत्तरमण्डलस्वस्तिकात् प्रभृति स्वाहोरात्रोर्ध्वप्रदेशान्तं यावद् ये दक्षिणोत्तरमण्डलगता भागाः, त इह क्षितिजादुन्नतभागा विवक्षिताः\Dn{} तेषां या ज्या सा तस्मिन्नहनि परः शङ्कुः\Dn{} खमध्याद् दक्षिणोत्तरमण्डलमार्गेण स्वाहोरात्रान्तं ये नतभागाः तज्ज्यैव तस्य शङ्कोश्छाया च\Dn{} कथं पुनः तच्छङ्क्वानयनम्\Dn{} अक्षापक्रमघातं द्युज्यालम्बकघातं च संयोज्य त्रिज्ययाहृत्वाप्तमुत्तरगोले परः शङ्कुः\Dn{} वियोज्य त्रिज्यया हृत्वाप्तं दक्षिणगोले\Dn{} एतच्च खण्डज्यानयनयुक्तिसिद्धम्\Dn{}}
\Row{With that you can find the gnomon for any time on that day. If the Sine for half the duration of daylight gives the greatest gnomon, what does the time Sine for the part of the day gone by or still to go give? The \emph{Sūryasiddhānta} gives those two Sines:}{अनेन पुनस्तद्दिने शङ्क्वानयनमेवम्\Dn{} यदि दिनार्धकालज्यया परः शङ्कुर्लभ्यते, तदा दिनगतगन्तव्यज्यया कियानिति\Dn{} ते ज्ये चाह सूर्यसिद्धान्ते~—}
\VerseQ{\Mk{mL32.14}{644}{644}{0}{0}The Radius, increased by the Sine of the northern ascensional difference or diminished by the southern one, is the final Sine. \Src{\emph{Sūryasiddhānta} 3.35}}{‘त्रिज्योदक्चरजा युक्ता याम्यया तु विवर्जिता\Dn{} अन्त्या’}
\Row{\PrEn{L068}{68}\Mk{mL32.15}{0}{0}{175}{176}This is the time Sine for half the duration of daylight. Subtract from it the Versed Sine of the time from noon, and you have the time Sine you want. With those two and the shadow hypotenuse at noon on that day, you can also find the desired shadow hypotenuse by an inverse rule of three. If the final Sine gives this much for the hypotenuse, what does the time Sine you want give? Since this is an inverse rule of three, the wish itself is the divisor. So the multiplier of that day’s noon hypotenuse is the final Sine. The divisor is the desired time Sine.}{इति\Dn{} इयं दिनार्धकालज्या\Dn{} सैव नतोत्क्रमज्योना अभीष्टकालज्या\Dn{} ताभ्यां तद्दिनार्धछायाकर्णेन च इष्टछायाकर्णानयनमपि व्यस्तत्रैराशिकेनानेयम्\Dn{} अन्त्यया इयान् कर्णो लभ्यते, इष्टकालज्यया कियानिति\Dn{} तत्रास्य व्यस्तत्रैराशिकत्वादिच्छैव भागहारः\Dn{} तस्मात् तद्दिनमध्याह्नकर्णस्य अन्त्या गुणकारः\Dn{} \PrSa{L068}{68}इष्टकालज्या भागहारः\Dn{}}
\Row{Why, though, is the wish the divisor in an inverse rule of three? Because when the wish grows the fruit shrinks, and when the wish shrinks the fruit grows. As the verse says:}{कुतः पुनर्व्यस्तत्रैराशिके इच्छाराशिर्भागहारः\Dn{} इच्छावृद्धौ फलस्य ह्रासाद्, इच्छाह्रासे फलस्य वृद्धेश्च\Dn{} तथाचोक्तम्~—}
\VerseQ{\Mk{mL32.26}{0}{0}{177}{177}In the inverse rule of three, the fruit is the product of the measure and its fruit, divided by the wish. \Src{\emph{Brāhmasphuṭasiddhānta} 12.11}}{‘व्यस्तत्रैराशिकफलमिच्छाभक्तः प्रमाणफलघातः\Dn{}’}
\Row{\Mk{mL32.27}{0}{0}{178}{178}Multiply the noon hypotenuse by the sum or the difference of the Earth Sine and the day radius, and divide by the desired Sine on its own day circle. This also gives the shadow hypotenuse for the desired time. Or, at any time, divide the product of the Radius and the equinoctial hypotenuse by the desired Sine on its own day circle, and you have the hypotenuse you want. Or take a shadow hypotenuse known for any time and multiply it by the corresponding Sine on the day circle measured above the horizon. Divide by the Sine above the horizon on the day circle for the time you want, and you get the shadow hypotenuse for that time, always and anywhere on the same circle of latitude. All this and the like follows from his use of “greatest,” which hints at the rule of three.}{इति\Dn{} क्षितिज्याद्युदलसमासेन विश्लेषेण वा मध्याह्नकर्णं हत्वा स्वाहोरात्रेष्टज्यया हरेत्\Dn{} तत्रापि इष्टकालछायाकर्णो लभ्यते\Dn{} सदापि वा त्रिज्याविषुवत्कर्णघातात् स्वाहोरात्रेष्टज्यया इष्टकर्ण आप्यते\Dn{} तेन यदा कदाचिज्ज्ञातं छायाकर्णं वा तत्सम्बन्धिस्वाहोरात्रेष्टज्यया क्षितिजोर्ध्वगतया हत्वा तस्मिन्नेव भूवृत्ते सर्वत्रापि सदापि क्षितिजोर्ध्वगतस्वाहोरात्रज्यया इष्टकालछायाकर्णो लभ्यः ; इत्यादिकं परग्रहणस्य त्रैराशिकसूचनात् सिद्धम्\Dn{}}
\HeadD{Shadows on the meridian and diagonals}
\Row{\Mk{mL32.32}{0}{0}{179}{179}The second half of the verse says that you can work out the shadow on its own, without the gnomon. The shadow of that gnomon is just “the Sine of the degrees by which it has come down from the middle.” Wherever you take it, the shadow is really the Sine along the vertical circle from the zenith to the center of the planet’s body, and the gnomon is the Sine from the horizon. But away from the meridian it is hard to pick out the degrees of descent and altitude separately, so there you cannot find them as Sines of those arcs. At noon, add the latitude and declination to get the degrees from the zenith in the southern half of the sphere, and take their difference in the northern half. For the altitude, take the difference of the colatitude and declination in the south and their sum in the north. And when the number of degrees is greater than 90, the principle itself tells you to subtract 90. Here too you get an exact result by adding or subtracting the Sine of the latitude times the day radius and the Sine of declination times the Sine of the colatitude, with both products divided by the Radius.}{तच्छायाविषयमपि शङ्कुनिरपेक्षं कर्म कर्तुं शक्यम् इत्युत्तरार्धेनोच्यते\Dn{} तस्य शङ्कोश्छायापि मध्यान्नतभागज्यैव\Dn{} यद्यपि ग्रहबिम्बघनमध्यान्ता खमध्यात् प्रवृत्तार्धज्यैव सर्वत्र छायादृङ्मण्डलानुसारिणी, क्षितिजात् प्रवृत्ता च शङ्कुः तथापि दक्षिणोत्तरमण्डलादन्यत्र नतोन्नतभागानां विविच्य ग्रहणं दुष्करमिति तज्ज्यात्वेनानेतुं शक्यते\Dn{} मध्याह्ने तु अक्षापक्रमचापसंयोगवियोगाभ्यां याम्योदग्गोलयोर्नतभागा ग्राह्याः\Dn{} लम्बकापक्रमवियोगयोगाभ्यां चोन्नताः\Dn{} नवत्यधिकानां नवतिविशोधनं च न्यायसिद्धम्\Dn{} अत्रापि अक्षापक्रमज्ययोर्द्युज्यालम्बकहतयोस्त्रिज्याहृतयोः संयोगे वियोगे च सूक्ष्मता स्यात्\Dn{}}
\Row{\Mk{mL32.39}{645}{645}{0}{0}This is where the shadow at an intermediate compass point comes in as well. We have shown the shadows running east–west and north–south. The idea is that the diagonal shadow is easy to find because its own base and upright are equal. Bhāskara finds it by repeating the operation until nothing changes. But that is not a good way to do it, since there are other methods. It only makes sense to keep repeating until nothing changes if there is no other way. With so many ways to find a gnomon and shadow on a diagonal, there are cases where you can just apply this very rule again.}{अत्रैव विदिक्छायाया अपि सङ्गतिः\Dn{} पूर्वापरायताया दक्षिणोत्तरायतायाश्च प्रदर्शितत्वात्\Dn{} सा स्वभुजाकोट्योः साम्यादेव सुगमा इति भावः\Dn{} तदानयनमविशेषकर्मणाह भास्करः\Dn{} तन्न चारु, प्रकारान्तराणां विद्यमानत्वात्\Dn{} गत्यन्तराभाव एव ह्यविशेषणं युक्तम्\Dn{} कोणशङ्कुछायाविषयेषु बहुषु उपायेषु विद्यमानेषु क्वचिदिदमेव सूत्रमावृत्त्या योज्यम्\Dn{}}
\Row{\PrEn{L069}{69}How? Among the gnomons for cardinal and intermediate directions, there is still one we have not dealt with: the one on a diagonal. It too is simply “the Sine of the degrees by which it has risen above the horizon.” Its shadow is just the Sine of the degrees down from the zenith. For on the diagonal circle too you can pick out the degrees up from the horizon and down from the zenith, both ending where the day circle meets it. There too, the Sines of those arcs are the gnomon and the shadow. On the meridian they follow simply by adding or subtracting the latitude, declination, colatitude, and the like. The difference here is that you use the rule of three to get two Sines that serve as hypotenuses on the diagonal circle, and then add or subtract their arcs. Here are the verses:}{कथम्, अपरः दिग्विदिग्गतेषु शङ्कुषु योऽनुक्तः कोणगतः शङ्कुः सोऽपि क्षितिजादुन्नतभागानां ज्यैव\Dn{} \PrSa{L069}{69}तच्छायापि खमध्यान्नतभागज्यैव, यतः कोणमण्डलेऽपि स्वाहोरात्रस्पृष्टप्रदेशावधिकाः क्षितिजादुन्नतभागाः खमध्यान्नतभागाश्च विविच्यावगन्तुं शक्याः\Dn{} तत्रापि तज्ज्ये एव शङ्कुछाये भवेतामिति\Dn{} तत्र दक्षिणोत्तरमण्डलेऽक्षापक्रमावलम्बकादिसंयोगवियोगमात्रेणैव सिद्ध्येयुः\Dn{} इह तु ततस्त्रैराशिकसिद्धकोणमण्डलगतकर्णभूतज्याद्वयचापसंयोगवियोगतस्तत्सिद्धिरिति विशेषः\Dn{} तत्रेमे श्लोकाः~—}
\VerseQ{Double the square of the equinoctial shadow, and take that same quantity with the square of the gnomon added. Use the square roots of those two quantities as multiplier and divisor of the Radius, respectively, to get the diagonal shadow at the equinox.}{‘द्विघ्नो यः पलभावर्गः शङ्कुवर्गयुतश्च सः\Dn{}\\ तन्मूलगुणहाराभ्यां विषुवे स्याद् विदिक्प्रभा\DDn{}}
\VerseQ{\Mk{mL32.53}{0}{0}{180}{180}Divide 12 times the radius by that divisor for the corresponding gnomon. Multiply the shadow by the desired Sine of declination and divide by the Sine of the latitude.}{व्यासार्धाद् द्वादशघ्नात्तु तच्छङ्कुर्हारकोद्धृतः\Dn{}\\ अक्षज्यया हरेच्छायां हत्वेष्टापक्रमज्यया\DDn{}}
\VerseQ{\Mk{mL32.54}{646}{646}{0}{0}The Sine of the difference or sum of those shadow arcs is the diagonal shadow in the two halves of the sphere, respectively. The gnomon comes from the sum or difference of the result and the equinoctial diagonal gnomon.}{तद्भाधनुर्भिदैक्यज्याकोणभागोलयोः क्रमात्\Dn{}\\ लब्धस्य विषुवत्कोणशङ्कोर्योगान्तरान्नरः\DDn{}’}
\Row{Here is the rule of three. If a base equal to the Sine of the latitude gives as its hypotenuse the Sine from the crossing of the equator and the diagonal circle to the zenith, what does a base equal to the desired Sine of declination give? It gives the Sine from the equator’s crossing with the diagonal circle to the day circle’s crossing with it. That step is left unstated here for the same reason as in the calculation of declination: it follows from the rule of three. There you start from the crossing of two circles, take the Sine along the circle that carries the hypotenuse, and find how far its tip is from the other circle. The Sine you find is the base. Here you find a Sine that serves as a hypotenuse from the base. That is the only difference.}{इति\Dn{} अत्रेदं त्रैराशिकम्\Dn{} यद्यक्षज्यातुल्यया भुजया घटिकाकोणमण्डलसम्पातात् खमध्यावधिका ज्या कर्णभूता लभ्यते, तदेष्टापक्रमज्यया भुजया कियतीति\Dn{} घटिकाकोणमण्डलसम्पातात्प्रभृति द्युवृत्तकोणमण्डलसम्पातावधिका ज्या लभ्यते\Dn{} यथापक्रमानयनमपि त्रैराशिकसिद्धत्वान्नोक्तं, तथैवेदमपि नोक्तम्\Dn{} तत्र मण्डलद्वयसम्पातात्प्रभृति कर्णानुसारिमण्डलज्यया तदग्रस्येतरमण्डलाद्विप्रकर्षो भुजारूपो गुणः साध्यते\Dn{} इह तु भुजया कर्णरूपो गुणः, इत्येव केवलं विशेषः\Dn{}}
\Row{\PrEn{L070}{70}\Mk{mL32.62}{0}{0}{181}{181}When the Sun is on the equator and on the diagonal circle, its amplitude in fingerbreadths is zero. Both the base and the upright are then equal to the equinoctial shadow, so the length of the shadow in fingerbreadths is just the square root of twice the square of the equinoctial shadow. Then, with its gnomon and hypotenuse, the rule of three gives the Sines of descent and altitude on the diagonal circle as the shadow and gnomon, respectively. The hypotenuse for a declination equal to the latitude, taken as a base, is equal to that shadow itself. How much, then, does the desired declination give? You get the Sine from the crossing of the diagonal circle with the equator to its crossing with the day circle. Its arc is the distance along the diagonal circle between the equator and the Sun. The arc of the hypotenuse corresponding to the latitude is the distance along the diagonal circle between the equator and the zenith. The rest is as before.}{विषुवत्स्थे भास्वति च कोणमण्डलगतेऽग्राङ्गुलाभावाद् भुजाकोट्योरुभयोरपि पलभातुल्यत्वात् पलभाङ्गुलवर्गाद् द्विगुणान्मूलमेव छायाङ्गुलमपि\Dn{} ततस्तच्छङ्कुकर्णैस्त्रैराशिकेन कोणमण्डलगतनतोन्नतज्ये छायाशङ्कुरूपे सेत्स्यतः\Dn{} तच्छायातुल्य एव अक्षतुल्यस्यापक्रमस्य भुजात्मकस्य कर्णः\Dn{} तत इष्टापक्रमस्य कियानिति कोणघटिकामण्डलसम्पाताद् द्युवृत्तकोणमण्डलसम्पातावधिका ज्या लभ्यते\Dn{} \PrSa{L070}{70}तच्चापं कोणमण्डलगतं विषुवदर्कान्तरालम्\Dn{} अक्षसम्बन्धिनः कर्णस्य चापं कोणमण्डलगतं विषुवत्खमध्यान्तरालम्\Dn{} शिष्टं पूर्ववत्\Dn{}}
\HeadD{A shadow in any direction}
\Row{By the same proof you can find the gnomon and shadow facing any direction you want. The person setting the problem should give either the arc on the horizon from the east or west cross to the vertical circle, or the gap from the south or north cross to that circle, and ask for the gnomon, shadow, and the like. Take the two Sines from the two crosses to where the vertical circle meets the horizon. The one that runs north and south is the base of the shadow scaled to the circle of the Radius. The other is the upright. Now here is the rule of three: if this base gives an upright of this length, what will a base equal to the equinoctial shadow give? You get the upright in fingerbreadths.}{अनयैवोपपत्त्या इष्टदिगभिमुखशङ्कुच्छाये अपि ज्ञेये\Dn{} तत्रोद्देशकेन क्षितिजगतं पूर्वापरस्वस्तिकदृङ्मण्डलान्तरालचापं याम्योदक्स्वस्तिकदृङ्मण्डलविवरं वा उद्दिश्य शङ्कुछायादिकं प्रष्टव्यम्\Dn{} तयोश्च दृङ्मण्डलाग्रे स्वस्तिकाभ्यां प्रवृत्ते ये ज्ये तयोर्दक्षिणोत्तरायता हि त्रिज्यावृत्तपरिणता छाया भुजा\Dn{} अन्या च कोटिः\Dn{} तत इदं त्रैराशिकम्~— यद्यनया भुजया इयती कोटिर्लभ्यते तदा विषुवच्छायातुल्यया कियतीति\Dn{} अङ्गुलात्मिका कोटिर्लभ्यते\Dn{}}
\Row{The square root of the sum of its square and the square of the equinoctial shadow is the length of the shadow in fingerbreadths. Add the square of that shadow to the square of the gnomon and take the square root. That is the hypotenuse called the radius of its own circle. The rest is as before. This too can be set down in verse:}{तद्विषुवच्छायावर्गयोगमूलं च छायाङ्गुलम्\Dn{} तच्छङ्कुवर्गयोगमूलं स्ववृत्तविष्कम्भार्धाख्यः कर्णः\Dn{} शेषं पूर्ववत्\Dn{} तदपि श्लोकैर्निबद्ध्यते~—}
\VerseQ{Multiply the equinoctial shadow by the Sine of the gap between the vertical circle and the south or north cross, and divide by the Sine of the gap from the other cross. That is the upright. The equinoctial shadow is the base.}{‘दृङ्मण्डलयाम्योदक्स्वस्तिकविवरज्यया हता पलभा\Dn{}\\ इतरस्वस्तिकविवरज्याप्ता कोटिर्भुजा पलभा\DDn{}}
\VerseQ{\Mk{mL32.80}{0}{0}{182}{182}Their hypotenuse is the equinoctial shadow in that direction. Add its square to the square of the gnomon and take the square root for the shadow hypotenuse. Use the reasoning already given to find the corresponding gnomon and Sine of the zenith distance.}{कर्णो विषुवति तद्दिक्प्रभाकृतियुतैश्च तच्छङ्कोः\Dn{}\\ मूलं छायाकर्णो युक्त्या तच्छङ्कुदृग्गुणौ कुर्यात्\DDn{}}
\VerseQ{Multiply the Sine of the zenith distance by the desired Sine of declination and divide by the Sine of the latitude. The quotient takes the place of the desired declination, and that Sine of the zenith distance takes the place of the Sine of the latitude.}{इष्टापक्रमगुणितं दृग्गुणमक्षज्यया हरेल्लब्धम्\Dn{}\\ इष्टापक्रमवत् स्यादक्षज्यावत् स दृग्गुणस्ताभ्याम्\DDn{}}
\VerseQ{With those two, find the shadow and the gnomon in the desired direction just as you would at noon, at any time and anywhere on Earth. Use their Cosines as you would the Sine of the colatitude and the day radius.}{छायानरौ दिनार्धवदिष्टाशायां नयेत् सदैव भुवि\Dn{}\\ तत्कोटिभ्यां लम्बकदिनगुणकार्यं च कार्यमिह\DDn{}’}
\Row{\PrEn{L071}{71}If you set up a circle straight across both the equator and the diagonal circle, you can also work out other procedures for these problems from the altitudes and depressions in the desired direction and the like. A circle is straight across two other circles if it meets them a quarter of a revolution away from their crossings. It will then also pass through the middles of the pieces of the sphere cut off by the two circles. Here it therefore passes through the two poles and the points on the horizon in the other diagonal direction. I will not give those procedures here: they follow from the reasoning already given, and I do not want the book to grow too long.}{इति\Dn{} घटिकाकोणमण्डलसमतिरश्चीनमण्डलकल्पनायामपि तदिष्टदिगुन्नत्यवनत्यादिभिरप्येतद्विषयाणि कर्मान्तराणि सिद्ध्येयुः\Dn{} द्वयोर्द्वयोः मण्डलयोः समतिरश्चीनत्वं तत्सम्पाताभ्यां चक्रपादान्तरितस्पृशो वृत्तस्य स्यात्\Dn{} तथा सति मण्डलद्वयभिन्नगोलकपालमध्यस्पृक्त्वमपि तिरश्चीनमण्डलस्य स्यादितीह ध्रुवौ विदिगन्तरक्षितिजप्रदेशौ च स्पृशति\Dn{} \PrSa{L071}{71}तत्कर्माण्यत्रोक्तयुक्तिसिद्धत्वाद् ग्रन्थविस्तरभयाच्च मया नोच्यन्ते\Dn{}}
\HeadD{The gnomon and the ascendant}
\Row{\Mk{mL32.88}{647}{647}{183}{183}Or take the degrees by which the ecliptic is raised, measured along the ecliptic zenith circle, as the degrees of altitude above the horizon. Their Sine is the Cosine corresponding to the ecliptic zenith distance. At that moment it is the greatest gnomon for all the points along the ecliptic. With that as the fruit, the radius as the hypotenuse, and the Sine of the distance between the Sun and the ascendant as the wish, find the gnomon for the point you want. Bhāskara says:}{यद्वा दृक्क्षेपमण्डलगत्या यावत्यपक्रममण्डलस्योन्नतिः तद्भागा वा क्षितिजादुन्नतभागाः, तेषां जीवा दृक्क्षेपकोटिः\Dn{} सा तत्कालेऽपक्रममण्डलपरिधिप्रदेशशङ्कूनां परः शङ्कुः\Dn{} तेन फलेन व्यासार्धकर्णेन चादित्यलग्नविवरज्यया च अभीष्टप्रदेशशङ्कुरानेयः\Dn{} तदुक्तं भास्करेण~—}
\VerseQ{\Mk{mL32.92}{648}{648}{0}{0}Multiply what is called the middle colatitude established for that moment by the Sine of the degrees between the Sun and the ascendant, and divide by half the diameter. That gives the true gnomon. For the shadow, subtract its square from the square of the radius of the sphere and take the square root. \Src{\emph{Mahābhāskarīya} 3.21}}{‘आदित्यलग्नविवरांशगुणेन हत्वा\\ तत्कालमध्यपरिनिष्ठितलम्बकाख्यम्\Dn{}\\ विष्कम्भभेदभजितस्फुटशङ्कुरुक्तः\\ तद्गोलभेदकृतिशुद्धपदं प्रभा वा\DDn{}’}
\Row{He also tells us what the middle colatitude established for that moment is:}{इति\Dn{} तत्कालमध्यपरिनिष्ठितलम्बकं च स एवाह~—}
\VerseQ{The square root of the difference between the squares of the middle Sine for the Sun’s orbit and the Radius is what those who know the sphere call the middle colatitude for that moment. \Src{\emph{Mahābhāskarīya} 3.22}}{‘रविकक्ष्यामध्यज्यात्रिज्याकृत्योर्विशेषपदम्\Dn{}\\ तत्कालमध्यजातो गोलज्ञैर्लम्बकः कथितः\DDn{}’}
\Row{\Mk{mL32.96}{649}{649}{0}{0}By “middle Sine” here he means the Sine of the ecliptic zenith distance, because the highest point of the ecliptic lies in the middle of its visible half. That is also why the \emph{Sūryasiddhānta} calls it the middle ascendant:}{इति\Dn{} तत्र मध्यज्याशब्देन दृक्क्षेपज्या विवक्षिता, दृश्यार्धमध्यगत्वाद् दृक्क्षेपलग्नस्य\Dn{} अत एव तस्य मध्यलग्नत्वमप्याह सूर्यसिद्धान्ते~—}
\VerseQ{\Mk{mL32.99}{650}{650}{0}{0}When the Sun is at the middle ascendant, there can be no parallax in longitude. \Src{\emph{Sūryasiddhānta} 5.1}}{‘मध्यलग्नसमे भानौ हरिजस्य न सम्भवः\Dn{}’}
\Row{When the Sun is at the highest point of the ecliptic, its parallax in longitude is zero. That is why the highest point is called “the middle ascendant” here. So the Sine of the altitude along the ecliptic zenith circle is the greatest gnomon. The Sine of the degrees down to that point from the top of the ecliptic zenith circle is the shadow of that greatest gnomon. By working backward from the gnomon you can also find the ascendant. I gave the rule in the \emph{Tantrasaṅgraha}:}{इति\Dn{} यतो दृक्क्षेपलग्नसमे भानौ लम्बनस्य शून्यता तस्माद् दृक्क्षेपलग्नमिह मध्यलग्नमित्युक्तम्\Dn{} तस्माद् दृङ्क्षेपमण्डलगतोन्नतज्या परशङ्कुः\Dn{} दृक्क्षेपमण्डलमध्यात् तदवधिका या सा नतज्या, सैव तस्य परशङ्कोः छाया\Dn{} एतद्विपरीतकर्मणा शङ्कुना लग्नानयनमपि कार्यम्\Dn{} उक्तं च तन्मया तन्त्रसङ्ग्रहे~—}
\VerseQ{Take the breaths down from noon or up from midnight, and subtract their Versed Sine from the Radius. If the breaths are counted down from noon, add the Sine of the ascensional difference. \Src{\emph{Tantrasaṅgraha}}}{‘मध्याह्नाद्वा नतप्राणा निशीथाद्वोन्नतासवः\Dn{}\\ ये तद्बाणोनितास्त्रिज्याश्चरज्याढ्या नता यदि\DDn{}}
\VerseQ{If they are counted up from midnight, subtract it. In the southern half of the sphere do the reverse. Multiply by the product of the day radius and the Sine of the colatitude, divide by the Radius, and then divide again as follows:}{उन्नताश्चेच्चरज्योना गोले याम्ये विपर्ययात्\Dn{}\\ द्युज्यालम्बकघातघ्ना त्रिज्याप्ता च पुनर्हृता\DDn{}}
\VerseQ{\PrEn{L072}{72}\Mk{mL32.108}{0}{0}{184}{184}Divide by the Cosine corresponding to the Sine of the ecliptic zenith distance. Add the arc of the quotient to the Sun’s longitude. In the eastern half of the sphere, that gives the ascendant. At night, subtract the arc instead.}{\PrSa{L072}{72}कोट्या दृक्क्षेपजीवाया लब्धचापं रवौ क्षिपेत्\Dn{}\\ तल्लग्नं प्राक्कपाले स्यान्निशि चेत्तद्विवर्जितम्\DDn{}}
\Row{If the Sun is in the western half, you get the descendant, with the daytime and nighttime operations reversed. The point midway between the ascendant and the descendant is called the highest point of the ecliptic.}{प्रत्यग्गतेऽस्तलग्नं स्याद् व्यस्तमेव दिवानिशोः\Dn{}\\ प्राक्पश्चाल्लग्नयोर्मध्यं लग्नं दृक्क्षेपसंज्ञितम्\DDn{}’ इति\DDn\,३२\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pL33}{33. The ecliptic zenith distance}{Verse 33}{The ecliptic zenith distance}{आर्या ३३}{दृक्क्षेपः}
\Row{Now he tells us how to find the two quantities:}{अथ तयोरानयनमाह~—}
\VerseA{\Lat{madhyajyodayajīvāsaṃvarge vyāsadalahṛte yat syāt\\\relax tan madhyajyākṛtyor viśeṣamūlaṃ svadṛkkṣepaḥ}Multiply the middle Sine by the rising Sine and divide by half the diameter. The root of the difference between the square of this and the square of the middle Sine is its own ecliptic zenith distance.}{मध्यज्योदयजीवासंवर्गे व्यासदलहृते यत् स्यात्\Dn{}\\ तन्मध्यज्याकृत्योर्विशेषमूलं स्वदृक्क्षेपः\DDn\,३३\DDn{}}
\Row{\Mk{mL33.3}{651}{652}{0}{0}First let us show the figure. One string runs between the ascendant and the descendant, the other between the crossings of the horizon with the ecliptic zenith circle. The strings lie straight across each other and are the diameters of the ecliptic and the ecliptic zenith circle, respectively. The circle that goes down and up from the ascendant is called the prime vertical of the ecliptic zenith distance. The space between it and the ecliptic is called the ecliptic zenith distance. To find the greatest ecliptic zenith distance here, take as the fruit the ecliptic zenith distance of the meridian point of the ecliptic as found from its own Sine, as the wish the Radius, and as the measure the Sine of the distance from the horizon to the meridian point. First take the middle Sine as the wish, the Sine of the distance between the ecliptic zenith circle and the meridian as the fruit, and the radius of the meridian as the hypotenuse. The fruit of the wish is the Sine of the distance from the meridian point to the highest point of the ecliptic. In using the rule of three for the separation of two circles whose crossings are half a circle apart, you carry over the principle for declination every time. We said that before, so there is nothing more to say about it here.}{इति\Dn{} अत्र प्रथमं तत्क्षेत्रं प्रदर्श्यते\Dn{} प्राक्पश्चाल्लग्नान्तं यत् सूत्रं यच्च क्षितिजदृक्क्षेपमण्डलसम्पातावधिकं ते च मिथः समतिरश्चीने क्रमेणापमण्डलदृक्क्षेपव्यासौ\Dn{} लग्नाध ऊर्ध्वमपि यद् वृत्तं तद् दृक्क्षेपसममण्डलसंज्ञम्, अपमण्डलतद्विवरं दृक्क्षेपाख्यम्\Dn{} परोऽत्र दृक्क्षेपः मध्याख्यलग्नजेन स्वज्यानीतेन फलेनेच्छया त्रिज्यया प्रमाणेन क्षितिजमध्यलग्नान्तरगुणेन च आनेयः\Dn{} तत्र मध्यज्ययेच्छया दृक्क्षेपदक्षिणोत्तरमण्डलविवरगुणेन दक्षिणोत्तरव्यासार्धकर्णेन च इच्छाफलभूतो मध्यलग्नदृक्क्षेपलग्नविवरगुणः प्रथममानीयते\Dn{} मण्डलार्धान्तरितसम्पातवृत्तद्वयविवरे त्रैराशिके सर्वत्रापक्रमन्यायोऽतिदेश्य इति पूर्वमेवोक्तत्वाद् अत्र न किञ्चिदपि वक्तव्यम्\Dn{}}
\Row{The middle Sine is found in the same way as the Sun’s noon shadow. That too follows from the rules of three Mādhava gave for the sum and difference of two Sines. With southern declination, add the declination and the latitude. With northern declination, take their difference. Here again, take the product of the Sines of the colatitude and the meridian point’s declination, and the product of the Sine of the latitude and that point’s day radius. Divide their sum or difference by the Radius. In the subtraction, if it is the declination–colatitude product that has something left over, the middle Sine and the Sine of the ecliptic zenith distance are north. Otherwise they are both south.}{मध्यज्यापि रविमध्याह्नछायावत् सिद्धा\Dn{} सापि माधवोक्तज्याद्वयसंयोगवियोगत्रैराशिकाभ्यामेव सिद्धा\Dn{} तत्र याम्यापक्रमाक्षयोः योगः कार्यः\Dn{} सौम्यापक्रमाक्षयोर्विश्लेषश्च\Dn{} तत्रापि लम्बकमध्यलग्नापक्रमयोरक्षमध्यलग्नस्वाहोरात्रयोश्च घातयोर्योगो वियोगो वा त्रिज्यया हर्तव्यः\Dn{} वियोगेऽपक्रमलम्बघाते शिष्टे सौम्ये मध्यज्यादृक्क्षेपज्ये, अन्यदा याम्ये एव\Dn{}}
\Row{\PrEn{L073}{73}Tie one end of a string to the south cross on the horizon. Go east or west from it, in the direction of the ecliptic zenith distance, to the crossing of the ecliptic zenith circle and the horizon. Go just as far beyond that crossing on the horizon and tie the other end there. The half of the string that touches the end of the north–south line is the fruit Sine here. It is equal to the rising Sine, because the space between the ecliptic zenith circle and the meridian is equal to the space between the vertical circle through the ascendant and the due east–west vertical circle. As you know, the Sine of the rising amplitude runs north and south. By analogy you might take the Sine on the horizon for the gap between the meridian and the ecliptic zenith circle to run east and west.}{तत्र क्षितिजे दक्षिणस्वस्तिके सूत्रस्यैकमग्रं बद्ध्वा ततः प्राक् पश्चाद्वा दृक्क्षेपदिशि दृक्क्षेपक्षितिजयोगादपरतोऽपि तावत्यन्तरे क्षितिजे बध्नीयात्\Dn{} \PrSa{L073}{73}तदर्धं दक्षिणोत्तरसूत्राग्रस्पृष्टमिह फलज्या\Dn{} सा चोदयज्यातुल्या, यतो दृक्क्षेपदक्षिणोत्तरमण्डलयोर्विवरेण तुल्यमस्तोदयलग्नसममण्डलस्य पूर्वापरसममण्डलस्य च विवरम्\Dn{} तत्रोदयाग्रज्या दक्षिणोत्तरायततया प्रसिद्धा\Dn{} तदनुसारेण याम्योत्तरदृक्क्षेपमण्डलविवरभवा क्षितिजगता पूर्वापरतया प्रतीयेत\Dn{}}
\Row{Here, though, take it as starting at the ecliptic zenith circle and ending at the meridian cross. For the half-chord we need runs from the highest point of the ecliptic, which stands above all its other parts, to the crossing of the ecliptic with the meridian. We need it as the base of the triangle whose upright is the meridian point’s ecliptic zenith distance and whose hypotenuse is the middle Sine. For the Sine of the distance between the highest point of the ecliptic and the meridian point is that base. The fruit of the measure has to be the same kind of thing as the fruit of the wish, so on the horizon too we take the meridian as the far end. The Sine of the space between the two circles is equal either way, so you can take it whichever way suits the result you need. This too was shown as a principle about the space between circles.}{इह तु दृक्क्षेपमण्डलतः प्रवृत्ता दक्षिणोत्तरमण्डलस्वस्तिकाग्रा कल्प्या, यतोऽपक्रममण्डलस्य दृक्क्षेपलग्नात् सर्वेभ्यः स्वावयवेभ्यः उन्नता दक्षिणोत्तरापक्रममण्डलसम्पातान्तार्धज्या ज्ञेया, मध्यलग्नदृक्क्षेपकोटिकस्य मध्यज्याकर्णकस्य त्र्यश्रस्य भुजाया ज्ञेयत्वात्\Dn{} दृक्क्षेपलग्नमध्यलग्नान्तरालज्या हि तद्भुजा\Dn{} यादृगिच्छाफलं प्रमाणफलेनापि तादृशा भवितव्यमिति क्षितिजेऽपि दक्षिणोत्तरमण्डलाग्रा कल्प्यते\Dn{} मण्डलद्वयान्तरज्योभयथापि तुल्यैवेति तत्तत्फलानुसारेण यथेष्टं कल्प्येत्यपि मण्डलान्तरालन्यायत्वेन प्रदर्शितम्\Dn{}}
\HeadD{The base and upright on the sphere}
\Row{\Mk{mL33.25}{653}{653}{0}{0}Here you should also set up an upright circle. The Sine of the meridian point’s ecliptic zenith distance that serves as an upright lies in it. It passes through the meridian point of the ecliptic and is everywhere the same distance from the ecliptic zenith circle. That distance here is the product of the middle Sine and the rising Sine divided by half the diameter. It is just the Sine of the distance between the two points of the ecliptic. To show it, tie one end of a string at the meridian point, and tie the other on the ecliptic at the same distance on the far side of the ecliptic zenith circle. The half that touches the meridian point is the base of the triangle whose hypotenuse is the middle Sine. On the horizon mark a point toward the north or south cross, at a distance from the crossing with the ecliptic zenith circle equal to the arc between the meridian point and the highest point. In the other half of the horizon, mark a point just as far from the corresponding crossing, on the side away from the north or south cross. Fasten a circle going down and up through the two marks. It meets the vertical circle through the ascendant at that same distance from the zenith. Then find as the upright the half-chord ending at the meridian point, the Sine of that point’s ecliptic zenith distance.}{अत्र पुनः कोटिमण्डलमपि कल्प्यं, यद्गता कोट्यात्मिका मध्यलग्नदृक्क्षेपज्या\Dn{} तच्च मध्यलग्नस्पृष्टं दृक्क्षेपमण्डलात् सर्वत्र समान्तरालम्\Dn{} तदन्तरालमिह मध्यज्योदयजीवासंवर्गाद् व्यासदलहृतम्\Dn{} तदेव लग्नद्वयान्तरालज्यार्धम्\Dn{} तत्प्रदर्शनार्थं मध्यलग्ने सूत्रस्यैकमग्रं बद्ध्वा दृक्क्षेपमण्डलापरभागेऽपि अपक्रममण्डले तावत्यन्तरेऽन्यदग्रं बध्नीयात्\Dn{} मध्यलग्नस्पृष्टं तदर्धमिह मध्यज्याकर्णस्य भुजा\Dn{} दृक्क्षेपमण्डलक्षितिजसम्पातान्मध्यलग्नदृक्क्षेपलग्नान्तरालचापसमे दक्षिणोत्तरस्वस्तिकासन्ने चिह्नं कृत्वा तन्मण्डलार्धे क्षितिजदृक्क्षेपसम्पाताच्च तावत्यन्तरे दक्षिणोत्तरस्वस्तिकापरभागेऽपि चिह्नं कृत्वा तदुभयस्पृगधऊर्ध्वं मण्डलं बध्नीयात्\Dn{} तत् खमध्यादपि लग्नसममण्डले तावत्यन्तरे स्पृशति\Dn{} ततो मध्यलग्नान्तार्धज्यामध्यलग्नदृक्क्षेपज्येह कोटित्वेनानीयते\Dn{}}
\Row{\PrEn{L074}{74}Here the term \emph{dṛkkṣepa}, “ecliptic zenith distance,” covers the whole separation between the ecliptic and the vertical circle through the ascendant, growing as you go up from the horizon. Just as we call the distance of a point on the ecliptic from the equator its declination, so here we call the distance of a point on the ecliptic from the vertical circle through the ascendant its ecliptic zenith distance. That is the idea. That is why he says, “The root of the difference between the square of this and the square of the middle Sine is its own ecliptic zenith distance.”}{इहापमण्डललग्नसममण्डलयोरन्तरालं क्षितिजात् प्रभृति वर्धमानं कृत्स्नमपि दृक्क्षेपशब्दवाच्यम्\Dn{} \PrSa{L074}{74}यथापक्रममण्डलेष्टप्रदेशस्य घटिकामण्डलाद् विप्रकर्षोऽपक्रमशब्देनोच्यते, एवमत्रापि लग्नसममण्डलादपक्रममण्डलगतेष्टप्रदेशस्य विप्रकर्षो दृक्क्षेपशब्दवाच्य इति भावः\Dn{} अत उक्तं~— ‘तन्मध्यज्याकृत्योर्विशेषमूलं स्वदृक्क्षेप’ इति\Dn{}}
\Row{\Mk{mL33.37}{654}{654}{0}{0}Since the middle Sine is the hypotenuse for this base and upright, they are both Sines in the circle of the middle Sine itself. To make that clear, fasten a middle-Sine circle here as well. Make an evenly round circle with a diameter twice the middle Sine. Fasten it across all the vertical circles that far from their upper cross on either side, taking the arc of the middle Sine as the distance. That is the middle-Sine circle. Now take the string we fastened on the ecliptic with both ends the same distance from the ecliptic zenith circle. Its half, which is the fruit of the wish and serves as the base, now reaches the middle-Sine circle. So it is also a Sine in that circle. The middle-Sine circle meets the ecliptic zenith circle and the ecliptic. Where it meets the ecliptic zenith circle it is outside the ecliptic, because the middle Sine is greater than the Sine of the ecliptic zenith distance. It is greater because the highest point of the ecliptic stands higher than the meridian point. And the highest point stands higher than all the other parts of the ecliptic precisely because it is midway along its visible half.}{एतद्भुजाकोट्योः मध्यज्याकर्णकत्वान्मध्यज्यामण्डलगते ज्ये एव ते इति तद्वैशद्याय मध्यज्यामण्डलमपीह बन्धनीयम्\Dn{} तद्यथा~— मध्यज्याद्विगुणव्यासं समवृत्तं निर्माय उपरि स्वस्तिकमभितः सर्वेष्वधऊर्ध्वमण्डलेषु मध्यज्याचापान्तरितेषु बध्नीयात्\Dn{} तन्मध्यज्यामण्डलम्\Dn{} यत्पुनरिह सूत्रमपक्रममण्डले दृक्क्षेपमण्डलात् तुल्यान्तरालं बद्धं तदर्धमिहेच्छाफलं भुजारूपं तदिदानीं मध्यज्यामण्डलस्पृग् भवति\Dn{} अतो मध्यज्यामण्डलजीवा च सा\Dn{} मध्यज्यामण्डलं च दृक्क्षेपापक्रममण्डलेऽपक्रममण्डलाद्बहिरेव स्पृशति, दृक्क्षेपगुणान्मध्यज्याया आधिक्यात्\Dn{} तदाधिक्यं च मध्यलग्नाद् दृक्क्षेपलग्नस्योच्छ्रितत्वात्\Dn{} दृश्यार्धमध्यगतत्वादेव दृक्क्षेपलग्नस्यापक्रममण्डलावयवान्तरेभ्य उच्छ्रितिः\Dn{}}
\Row{You must also show on the middle-Sine circle the upright of the triangle whose hypotenuse is the middle Sine, the one he calls “its own ecliptic zenith distance.” From the point where the vertical circle through the ascendant touches the middle-Sine circle, mark off equal distances to either side, with one end of the string tied at the meridian point. The half of the string that touches the meridian point is the upright here. All this should be shown in a drawing too.}{अत्र स्वदृक्क्षेपशब्दोक्ता मध्यज्याकर्णकोटिरपि मध्यज्यामण्डले प्रदर्श्या\Dn{} मध्यज्यामण्डले यत्र लग्नसममण्डलं स्पृशति तत उभयतस्तुल्यान्तरालं मध्यलग्नबद्धं यत् सूत्रं तस्य मध्यलग्नस्पृष्टार्धमिह कोटिः\Dn{} एतत् सर्वं छेद्यकेऽपि प्रदर्श्यम्\Dn{}}
\HeadD{The drawing and Mādhava’s rule}
\Row{\PrEn{L075}{75}\Mk{mL33.48}{655}{655}{0}{0}First draw the horizon circle with a string the length of the radius. Keeping the same center, draw another circle with a string the length of the middle Sine. Draw the east–west and the north–south lines. From the mark at the east end, go toward the ascendant by an arc equal to the amplitude of the ascendant, and draw a line from there through the center to the descendant. Use a fish at its middle to draw the diameter line of the ecliptic zenith circle too. Then stretch a string through the crossing of the middle-Sine circle and the north–south line, keeping it the same distance all along from the diameter of the ecliptic zenith circle, and draw a line. Next stretch a string through that same crossing, running in the direction of, and at a constant distance from, the radius shared by the vertical circle through the ascendant and the ecliptic. Draw the line as far as the horizon. That is how to lay out the figure.}{प्रथमं व्यासार्धसूत्रेण क्षितिजवृत्तमालिख्य तन्मध्यमेव मध्यं कृत्वा मध्यज्यासूत्रेणापि वृत्तमालिखेत्\Dn{} तत्र पूर्वापररेखां दक्षिणोत्तररेखां चालिख्य पूर्वरेखाग्रवेधाल्लग्नदिशि लग्नाग्राचापतुल्यान्तरात् प्रभृति वृत्तकेन्द्रगामिनीमस्तलग्नगतान्याग्रां रेखामालिख्य तन्मध्यगतमत्स्येन दृक्क्षेपमण्डलव्यासरेखामपि लिखेत्\Dn{} पुनः मध्यज्यामण्डलदक्षिणोत्तरसम्पातस्पृक्सूत्रं दृक्क्षेपमण्डलव्यासतः सर्वत्र तुल्यान्तरालं प्रसार्य रेखां कुर्यात्\Dn{} पुनरपि मध्यज्यादक्षिणोत्तररेखासम्पातस्पृष्टं लग्नसममण्डलापक्रममण्डलयोः साधारणाद् व्यासार्धात् कार्त्स्न्येन तुल्यान्तरालं तद्दिगनुसारि सूत्रं प्रसार्यापि क्षितिजान्तां रेखां कुर्यात्\Dn{} \PrSa{L075}{75}एवमिह क्षेत्रच्छेदः\Dn{}}
\Row{\Mk{mL33.53}{656}{656}{0}{0}Of the lines parallel to the line from the ascendant to the descendant here, take the last one drawn in the order given. Half of it is exactly the upright corresponding to the meridian point’s ecliptic zenith distance. So it is not the radius of the circle of the zenith distance in longitude itself. You must therefore fasten a circle to match that radius on the sphere too. It touches the highest point of the ecliptic.}{येह लग्नात् समान्तराला रेखा इहोक्तिक्रमाच्चरमा तदर्धमेव मध्यलग्नदृक्क्षेपकोटिः\Dn{} अतो दृग्गतिमण्डलव्यासार्धमपि न तदेव\Dn{} तस्माद् गोलेऽपि तदनुरूपं मण्डलं बन्धनीयम्\Dn{} तच्च दृक्क्षेपलग्नस्पृष्टम्\Dn{}}
\Row{Take the upright line that passes through the meridian point. Half of the part inside the middle-Sine circle is the base here. Half of the part of the other off-center line that lies inside the middle-Sine circle is the upright. Or take the distance from the center to the last line as the upright. It lies along the radius of the ecliptic zenith circle. The distance from the center to the other line is the base. It lies along the radius of the vertical circle through the ascendant. The figure is thus a rectangle. All the proofs concerning the ecliptic zenith distance should be shown on it.}{तन्मध्यलग्नस्पृष्टकोटिरेखाया मध्यज्यामण्डलान्तर्गतो यो भागः तदर्धमिह भुजा\Dn{} या पुनरितरापि वृत्तकेन्द्रविप्रकृष्टा रेखा तस्या मध्यज्यामण्डलान्तर्गतार्धमिह कोटिः\Dn{} यद्वा चरमरेखाकेन्द्रविप्रकर्षो वा दृक्क्षेपमण्डलव्यासार्धगता कोटिः\Dn{} केन्द्रेतररेखाविप्रकर्षो भुजा\Dn{} सा च लग्नसममण्डलव्यासार्धगता\Dn{} एवमिदमायतचतुरश्रं क्षेत्रम्\Dn{} अत्र दृक्क्षेपसम्बन्धिन्यः सर्वोपपत्तयः प्रदर्श्याः\Dn{}}
\Row{So to find the greatest ecliptic zenith distance at that moment, take the meridian point’s own ecliptic zenith distance as the fruit, the Sine of its distance from the horizon as the measure, and half the string tied between the highest point of the ecliptic and the point opposite it as the wish. The word “own” is there to hint at that rule of three. This, though, is the meridian point’s own ecliptic zenith distance. So the only question still open here is: what is the greatest ecliptic zenith distance at that moment? The rule of three settles that question too. Mādhava of Saṅgamagrāma, who knew how the sphere works, showed it this way:}{एवं मध्यलग्नस्य स्वदृक्क्षेपेण फलेन स्वक्षितिजान्तरालज्यया प्रमाणेन च दृक्क्षेपलग्नद्वयबद्धसूत्रस्यार्धेनेच्छाभूतेन च तात्कालिकपरमदृक्क्षेपो ज्ञेयः इति तत् त्रैराशिकसूचनाय स्वग्रहणं कृतम्\Dn{} अयं तु मध्यलग्नस्य स्वदृक्क्षेपः\Dn{} कः पुनः तदानीं परमदृक्क्षेप इत्येव पुनरिहावशिष्टा जिज्ञासा\Dn{} सा तु त्रैराशिकसूत्रेणापि शमयितव्या\Dn{} तच्च सङ्गमग्रामजेन गोलतत्त्वविदा माधवेन प्रदर्शितम्~—}
\VerseQ{The ascendant less three signs is the highest point of the ecliptic. Square the Sine of the distance from that point to the meridian point and subtract it from the square of the middle Sine.}{‘लग्नं त्रिभोनं दृक्क्षेपलग्नं तन्मध्यलग्नयोः\Dn{}\\ वर्गीकृत्यान्तरालज्यां मध्यज्यावर्गतस्त्यजेत्\DDn{}}
\VerseQ{\Mk{mL33.70}{0}{0}{185}{185}Subtract it from the square of the Radius too. The two square roots are the multiplier and divisor, respectively. With them you can always get the ecliptic zenith distance from the Radius.}{त्रिज्याकृतेश्च तन्मूले क्रमशो गुणहारकौ\Dn{}\\ ताभ्यां दृक्क्षेपसंसिद्धिः त्रिज्याया जायते सदा\DDn{}’}
\Row{\PrEn{L076}{76}The Sine of the distance from the highest point of the ecliptic to the meridian point is just the product of the middle Sine and the rising Sine divided by half the diameter. After that the operation is the same in both accounts. For when Āryabhaṭa says, “The root of the difference between the square of this and the square of the middle Sine is its own ecliptic zenith distance,” he is calling the upright with the middle Sine as hypotenuse its own ecliptic zenith distance. Mādhava too shows that it is the square root of the difference between the squares of the Sine of the gap and the middle Sine. And the rule of three hinted at by the word “own” is just what Mādhava spelled out.}{इति\Dn{} अत्र या दृक्क्षेपलग्नमध्यलग्नान्तरालजीवा सैव मध्यज्योदयजीवासंवर्गाद् व्यासदलाप्ता\Dn{} इतःपरमुभयत्रापि समानं कर्म\Dn{} तथाहि~— ‘तन्मध्यज्याकृत्योर्विशेषमूलं स्वदृक्क्षेप’ इति मध्यज्याकर्णकोटिरिह स्वदृक्क्षेपतयोक्ता\Dn{} सैव माधवेनापि अन्तरालज्याया मध्यज्यायाश्च वर्गान्तरमूलत्वेन प्रदर्शिता\Dn{} \PrSa{L076}{76}यत् पुनरिह स्वशब्देन सूचितं त्रैराशिकं तदेव माधवेन विस्पष्टं प्रदर्शितम्\Dn{}}
\Row{How? Subtract that squared Sine of the gap from the square of the Radius too, that is, from the square of half the diameter. “The two square roots are the multiplier and divisor, respectively”: the root after subtracting from the square of the middle Sine is the multiplier, and the root after subtracting from the square of the Radius is the divisor. With those as the fruit and the measure, you “get the ecliptic zenith distance” for the Radius as the wish. To get the ecliptic zenith distance is to find it correctly, to know it exactly. And that works “always.”}{कथम्\Dn{} त्रिज्याकृतेश्च तां वर्गीकृतामन्तरालज्यां व्यासार्धकृतेश्च त्यजेत्\Dn{} तन्मूले शिष्टयोर्मूले क्रमशो गुणहारकौ मध्यज्यावर्गतस्त्यक्त्वा मूलीकृतं गुणकारः, त्रिज्याकृतेस्त्यक्त्वा मूलीकृतं हारकः\Dn{} ताभ्यां फलप्रमाणाभ्यां इच्छायास्त्रिज्याया दृक्क्षेपसंसिद्धिः\Dn{} दृक्क्षेपस्य सम्यक्सिद्धिस्तत्त्वज्ञानमिति यावत्, सदा जायते\Dn{}}
\HeadD{Why the two values differ}
\Row{Here the fruit and measure themselves can change from moment to moment. They do not differ merely because they are different parts of the figure. Even though the figure formed by the gap between the ecliptic and the vertical circle through the ascendant changes from moment to moment, this rule of three always makes sense. For the figures of the wish and the measure are both of the same shape. It is only if the two are of different shapes that a rule of three from one to the other would not work. So using “own” to show that this quantity is the fruit makes perfect sense. That is Mādhava’s view too.}{इह फलप्रमाणयोरपि प्रतिक्षणं भेदः स्यात्\Dn{} न केवलं क्षेत्रावयवभेदेनैव भेदः\Dn{} अपक्रममण्डललग्नसममण्डलयोरन्तरालक्षेत्रस्य प्रतिक्षणं भिद्यमानत्वेऽपि इदं त्रैराशिकं सदापि युक्तियुक्तम्\Dn{} इच्छाप्रमाणक्षेत्रयोरुभयोरपि तुल्याकारत्वात्\Dn{} तयोर्नानाकारत्व एव हि परस्परं त्रैराशिकं न युज्यते\Dn{} इति स्वशब्देनास्य फलत्वप्रदर्शनमुपपन्नमेवेति माधवस्याप्यभिप्रायः\Dn{}}
\Row{Now the square root left after subtracting the square of the Sine of the gap from the square of the Radius is just the Sine of the distance from the horizon to the meridian point of the ecliptic. For the highest point is three signs away from the ascendant on the horizon. Sometimes the meridian point is on the rising side of the highest point, and sometimes it is on the setting side. Here is how you tell. If the rising Sine and the middle Sine point in the same direction, the meridian point is on the rising side of the highest point. If the middle Sine and the setting Sine point in the same direction, the meridian point is on the setting side. Either way, the arc between the meridian point and the nearer ascendant on the horizon is three signs less the arc between the highest point and the meridian point. That is why we subtract the square from the square of the radius. Now apply the rule of three: if the Sine from the horizon to the meridian point as hypotenuse gives the ecliptic zenith distance of the meridian point, what does the Radius, the Sine from the ascendant to the highest point, give? It gives the greatest ecliptic zenith distance. That changes from moment to moment. Still, to find the greatest ecliptic zenith distance at any moment, use the meridian point’s ecliptic zenith distance and the Sine of its elevation at that same moment, together with the radius. That is what this means.}{तत्र त्रिज्याकृतेरन्तरालज्यावर्गं विशोध्य यन्मूलीकृतं क्षितिजमध्यलग्नान्तरालज्यैव सा\Dn{} यतः क्षितिजलग्नाद् दृक्क्षेपलग्नं राशित्रयान्तरितम्\Dn{} दृक्क्षेपलग्नात् प्राग्लग्नभागे कदाचिन्मध्यलग्नं, कदाचिदस्तलग्नभागे\Dn{} तत्रैवं विभागः ; यदोदयज्याया मध्यज्यायाश्च दिक्साम्यं, तदा दृक्क्षेपलग्नात् प्राग्लग्नभागे मध्यलग्नम्\Dn{} यदा पुनर्मध्यज्याया अस्तज्याया दिक्साम्यं तदा अस्तलग्नभागे\Dn{} सर्वथापि दृक्क्षेपलग्नमध्यलग्नान्तरालचापोनं राशित्रयं मध्यलग्नासन्नक्षितिजलग्नयोरन्तरालचापम् इति व्यासार्धवर्गात् तद्विशोधनम्\Dn{} तत्रैवं त्रैराशिकम्~— क्षितिजात् प्रभृति मध्यलग्नान्तज्यया कर्णभूतया मध्यलग्न दृक्क्षेपो दृक्क्षेपत्वेन लभ्यते, तदा लग्नात् प्रभृति दृक्क्षेपलग्नान्तज्यया त्रिज्यया कियानिति परमदृक्क्षेपो लभ्यते\Dn{} स च प्रतिक्षणं भिन्नः\Dn{} तथाप्यैककालिकाभ्यां मध्यलग्नदृक्क्षेपतदुन्नतज्याभ्यां व्यासार्धेन च तात्कालिकः परमदृक्क्षेप आनेय इत्यर्थः\Dn{}}
\Row{\PrEn{L077}{77}But Bhāskara and others say the ecliptic zenith distance is simply the square root of the difference between two squares, that of the result of the division by the Radius and that of the middle Sine, the hypotenuse. That is not right. For the ecliptic zenith distance is the distance of the highest point of the ecliptic from the radius of the vertical circle through the ascendant. Along the radius to the highest point, the distance grows steadily from the center of the solid Earth all the way to that point. As it grows, it reaches the distance between the tip of the ecliptic radius and the radius-string of the vertical circle through the ascendant. That is the greatest ecliptic zenith distance. The ecliptic zenith distance you get as an upright by subtracting the square of the base from the square of the middle Sine and taking the root is only the distance at the tip of a shortened radius. That radius lacks the arrow for the arc between the highest point and the meridian point of the ecliptic. And that distance is just the distance in the middle-Sine circle from the center to the last line.}{यत् पुनर्भास्करादिभिरुक्तं~— त्रिज्याप्तफलस्य मध्यज्याकर्णस्य च वर्गविश्लेषमूलमेव दृक्क्षेप इति, तदयुक्तम्\Dn{} \PrSa{L077}{77}यतो दृक्क्षेपलग्नस्य लग्नसममण्डलव्यासार्धाद्विप्रकर्षो दृक्क्षेपः\Dn{} विप्रकर्षश्च दृक्क्षेपलग्नव्यासार्धे घनभूमध्यात् प्रभृति दृक्क्षेपलग्नान्तं क्रमेण वर्धते\Dn{} एवं वर्धमानो विप्रकर्षः सममण्डलव्यासार्धसूत्रादपमण्डलाग्रव्यासार्धाग्रस्य यावान् विप्रकर्षः\Dn{} स एव परमो दृक्क्षेपः\Dn{} इह यः पुनर्मध्यज्याकर्णवर्गाद् भुजावर्गं विशोध्य मूलीकृतः कोटिरूपो दृक्क्षेपः, स हि दृक्क्षेपलग्नमध्यलग्नान्तरालशरोनव्यासार्धखण्डाग्रभव एव विप्रकर्षः\Dn{} स च मध्यज्यामण्डलगत एव चरमरेखाकेन्द्रविप्रकर्षः\Dn{}}
\Row{\Mk{mL33.104}{657}{657}{0}{0}It is the gap between the circle of the zenith distance in longitude and the vertical circle through the ascendant that is the greatest ecliptic zenith distance. The meridian point’s own ecliptic zenith distance found here is only as large as the gap between the upright circle through the meridian point and the vertical circle through the ascendant. The inner circle is the one that touches the highest point of the ecliptic. All the upright circles lie in relation to the circle of the zenith distance in longitude as the day circles lie in relation to one another. The upright circle that touches the meridian point and belongs to its own ecliptic zenith distance is not as far from the vertical circle through the ascendant as the circle of the zenith distance in longitude, which touches the highest point. For the arrow of the ecliptic arc above the middle-Sine circle slants just as the radius-string to the highest point does, so the highest point stands away from the circle that touches the meridian point. Going from the zenith in the direction of the ecliptic zenith distance, the upright circle of the meridian point’s own ecliptic zenith distance is larger than the circle of the zenith distance in longitude, because it is nearer the vertical circle through the ascendant. So the meridian point’s own ecliptic zenith distance falls short of the Sine of the ecliptic zenith distance by just the gap between its upright circle and the circle of the zenith distance in longitude. Thus the Sine of the greatest ecliptic zenith distance, the one used to find parallax in latitude and the like, is always greater than the Sine of the meridian point’s own ecliptic zenith distance. That could hardly be clearer.}{यत् पुनर्दृग्गतिमण्डलं तस्य लग्नसममण्डलस्य च विप्रकर्ष एव परमो दृक्क्षेपः\Dn{} इहानीतस्वदृक्क्षेपो मध्यलग्नस्पृष्टस्वकोटिमण्डलसममण्डलयोरन्तरालसम एव\Dn{} तच्चान्तर्गतं मण्डलं दृक्क्षेपलग्नाग्रस्पृष्टम्\Dn{} दृग्गतिमण्डलात् स्वाहोरात्रवच्च सर्वेषां कोटिमण्डलानामवस्थितिः\Dn{} तत्र लग्नसममण्डलाद् यावद्विप्रकृष्टं दृक्क्षेपलग्नस्पृष्टं दृग्गतिमण्डलं मध्यलग्नस्पृष्टं स्वदृक्क्षेपकोटिमण्डलं न तावद्विप्रकृष्टम्\Dn{} मध्यज्यामण्डलोपरिगतापक्रमचापस्य यः शरः तस्यापि दृक्क्षेपलग्नाग्रव्यासार्धसूत्रवत् तिर्यक्त्वान्मध्यलग्नस्पृष्टा दृक्क्षेपलग्नस्य विप्रकृष्टता\Dn{} खमध्याद् दृक्क्षेपदिगनुसारेण स्वदृक्क्षेपकोटिमण्डलस्य च दृग्गतिमण्डलान्महत्त्वं लग्नसममण्डलासन्नत्वात् स्वदृक्क्षेपकोटिमण्डलस्य\Dn{} तस्मात् स्वदृक्क्षेपकोटिमण्डलस्य दृग्गतिमण्डलस्य च यदन्तरालं तावता दृक्क्षेपज्यातोऽल्पत्वं, स्वदृक्क्षेपस्य स्यात्\Dn{} तस्मात् सर्वदापि स्वदृक्क्षेपज्यातोऽधिकत्वमेव नत्यादिसाधनभूतपरमदृक्क्षेपज्यायाः\Dn{} अतिस्पष्टमेवेदम्\Dn{}}
\HeadD{The true values of the two parts}
\Row{\PrEn{L078}{78}Starting from the ascendant, the circumference of the ecliptic grows steadily farther from the vertical circle through the ascendant. Three signs from the ascendant, in the middle of the visible half, is the point called the highest point of the ecliptic, whose distance is greater than that of any other point. It is just like the greatest declination, which is greatest at the solstice. That is why the chord joining the two crossings of the middle-Sine circle and the ecliptic lies below the highest point and stands a shorter distance away, being nearer than that point to the observer’s upward line. In the middle-Sine circle, take the perpendicular distance between the midpoint of the full chord shared by the middle-Sine circle, the ecliptic, and the upright circle of the meridian point’s own ecliptic zenith distance, and the radius of the vertical circle through the ascendant. That distance is exactly the square root of the difference between the squares of the middle Sine and its base. It is smaller than the distance between the highest point of the ecliptic and the radius of the vertical circle through the ascendant, which is called the Sine of the ecliptic zenith distance. So the meridian point’s own ecliptic zenith distance found here is smaller than the Sine of the ecliptic zenith distance at the highest point of the ecliptic. I swear to it 100 times. That is why the \emph{Sūryasiddhānta} says:}{लग्नात् प्रभृत्यपक्रममण्डलपरिधेर्लग्नसममण्डलाद् विप्रकर्षः क्रमेण वर्धमानो लग्नाद् राशित्रयान्तरे दृश्यार्धमध्ये दृक्क्षेपलग्नाख्य एव महान् अवयवान्तरविप्रकर्षात्\Dn{} यथायन एव परमापक्रमो महान्\Dn{} तस्माद् दृक्क्षेपलग्नादधोगताया मध्यज्यामण्डलापक्रममण्डलयोः सम्पातद्वयस्पृष्टाया जीवाया दृक्क्षेपलग्नाद् द्रष्टुरूर्ध्वसूत्रासन्नत्वादल्प एव विप्रकर्षः\Dn{} \PrSa{L078}{78}मध्यज्यामण्डलापक्रममण्डलस्वदृक्क्षेपकोटिमण्डलसाधारणभूतायाः समस्तज्याया मध्यस्य सममण्डलव्यासार्धस्य च ऋजुतया यद् विवरं मध्यज्यामण्डलगतं तदेवेह मध्यज्यावर्गस्य तद्भुजावर्गस्य च विश्लेषमूलम्\Dn{} तच्च दृक्क्षेपलग्नस्य सममण्डलव्यासार्धस्य च विवराद् दृक्क्षेपज्याख्यादल्पमेव\Dn{} तस्मादत्रानीतस्वदृक्क्षेपो दृक्क्षेपलग्नदृक्क्षेपज्याया अल्प एव स्यादिति शतकृत्वः शपथयामः\Dn{} अत एव सूर्यसिद्धान्तेऽप्येवमुक्तम्~—}
\VerseQ{For the vināḍikās of the new or full moon, find the ascendant using the local rising times in breaths. Multiply its Sine by the Sine of the greatest declination and divide by the Sine of the colatitude. The result is called the rising Sine.}{‘लग्नं पर्वविनाडीनां कुर्यात् स्वैरुदयासुभिः\Dn{}\\ तज्ज्यान्त्यापक्रमज्याघ्ना लम्बज्याप्तोदयाभिधा\DDn{}}
\VerseQ{At the same moment, use the rising times at Laṅkā to find the ascendant as already described. This is called the meridian point. Add its declination to the degrees of geographical latitude if their directions agree. Otherwise take the difference.}{तदा लङ्कोदयैर्लग्नं मध्यसंज्ञं यथोदितम्\Dn{}\\ तत्क्रान्त्यक्षांशसंयोगो दिक्साम्येऽन्तरमन्यथा\DDn{}}
\VerseQ{From what remains you get the degrees of distance from the zenith. Their Sine is called the middle Sine. Multiply the middle Sine by the rising Sine, divide by the Radius, and square the result.}{शिष्टान्नतांशास्तन्मौर्वी मध्यज्या साभिधीयते\Dn{}\\ मध्योदयज्ययाभ्यस्ता त्रिज्याप्ता वर्गितात् फलात्\DDn{}}
\VerseQ{Take the difference between that square and the square of the middle Sine. The square root of what remains is the ecliptic zenith distance. The square root of the difference between its square and the square of the Radius is the gnomon, the zenith distance in longitude.}{मध्यज्यावर्गविश्लेषाद् दृक्क्षेपः शेषतः पदम्\Dn{}\\ तत्त्रिज्यावर्गविश्लेषान्मूलं शङ्कुः स दृग्गतिः\DDn{}}
\VerseQ{The Sine and Cosine of the degrees from the zenith give the true ecliptic zenith distance and zenith distance in longitude. \Src{\emph{Sūryasiddhānta} 5.3–7}}{नतांशबाहुकोटिज्ये स्फुटे दृक्क्षेपदृग्गती\DDn{}’}
\Row{Even there they say, “The Sine and Cosine of the degrees from the zenith give the true ecliptic zenith distance and zenith distance in longitude,” to show that the ecliptic zenith distance just given is not the true one. Take the degrees down from the zenith to the highest point of the ecliptic along the ecliptic zenith circle. The Sine of just that arc is the true Sine of the ecliptic zenith distance. The value given here is only rough. The Sine of its zenith distance is precisely the Sine of those degrees of descent. And we have shown how to find the Sine of the zenith distance. So find the Sine of the zenith distance of the highest point of the ecliptic just as you would for the Sun. That is the true Sine of the ecliptic zenith distance. Its Cosine is the true zenith distance in longitude.}{इति\Dn{} अत्रापि पूर्वोक्तस्य दृक्क्षेपस्यास्फुटत्वख्यापनाय ‘नतांशबाहुकोटिज्ये स्फुटे दृक्क्षेपदृग्गती’ इत्युक्तम्\Dn{} खमध्यदृक्क्षेपलग्नस्य दृक्क्षेपमण्डलगता ये नतभागाः तज्ज्यैव स्फुटा दृक्क्षेपज्या\Dn{} अत्रोक्तस्य स्थौल्यमेव\Dn{} तस्य दृग्ज्यैव नतांशज्या\Dn{} दृग्ज्यानयनं चोक्तम्\Dn{} तस्माद् रविवद् दृक्क्षेपलग्नस्य दृग्ज्यैवानीयतां, सैव स्फुटा दृक्क्षेपज्या\Dn{} तत्कोटिज्या च स्फुटा दृग्गतिः\Dn{}}
\Row{\PrEn{L079}{79}Why, then, give a rough ecliptic zenith distance? To show how the highest point of the ecliptic differs from the meridian point. Only once you know the difference can you grasp what the highest point and the Sine of the ecliptic zenith distance really are. The whole purpose of this operation is to show the figure. The base with the middle Sine as its hypotenuse is the Sine of the gap between the meridian point and the highest point, so it would have been enough to show the base alone. But you can also find the ecliptic zenith distance by way of it, which is why he also gives the way to find the upright. The ecliptic zenith distance is always a little greater than that upright. When the base is small, the roughness of this ecliptic zenith distance is small too. Only when the base is large do you need to find it as you would the Sine of a zenith distance.}{किमर्थं तर्हि स्थूलो दृक्क्षेपः प्रदर्शितः\Dn{} मध्यलग्नाद् दृक्क्षेपलग्नस्य भेदप्रदर्शनार्थम्\Dn{} भेदे ज्ञात एव हि दृक्क्षेपलग्नस्य दृक्क्षेपज्यायाश्च तत्त्वतः प्रतिपत्तिरिति, तत्क्षेत्रप्रदर्शनपरमेवेदं कर्म\Dn{} मध्यज्याकर्णस्य भुजा हि मध्यलग्नदृक्क्षेपलग्नयोरन्तरालज्या इति भुजाप्रदर्शनेनैवात्र कृतार्थता स्यात्\Dn{} \PrSa{L079}{79}तद्वारा दृक्क्षेपोऽप्यानेय इति तत्कोट्यानयनमप्युक्तम्\Dn{} अस्याः कोट्या ईषदधिक एव सदा दृक्क्षेपः\Dn{} तद्भुजाया अल्पत्वेऽस्य दृक्क्षेपस्य स्थौल्यमप्यल्पमेव\Dn{} तन्महत्त्व एव पुनर्दृग्ज्यावदानयनम्\Dn{}}
\Row{But if anyone can see how to find it this way too, let them do it that way. Then there is only one rule of three left to do here. That too follows the slant of the ecliptic. The idea is that the slant of the Sine that ends at the meridian point is just as easy to see at the full radius. So no correction for latitude is to be made here. That is why the master Parameśvara says:}{यदि कस्यचित् पुनरनेनापि तदानयनं स्फुरेत् तर्हि तथैवानीयताम् तेन इहैकं त्रैराशिकमेवावशिष्टम्\Dn{} तदप्यपक्रमतिर्यक्त्वानुरूपम्\Dn{} यदिदं मध्यलग्नान्ताया जीवायास्तिर्यक्त्वं तद् व्यासार्धेऽपि सुगममेवेत्यभिप्रायः\Dn{} तस्मादत्र विक्षेपसंस्कारो न कार्यः\Dn{} अत एवोक्तं परमेश्वराचार्येण~—}
\VerseQ{Do not apply the latitude correction for the meridian point, or the one for the ascendant either.}{‘मध्यलग्नस्य विक्षेपो न कार्यो लग्नजस्तथा\Dn{}’}
\Row{\Mk{mL33.148}{658}{658}{0}{0}It is the Sine of the ecliptic zenith distance on the ecliptic, not the one on the inclined circle, that serves to find parallax in latitude. The \emph{Siddhāntadīpikā} proves this: “Parallax in latitude follows the ecliptic. That is why it is seen even for the Moon; it has been established that it does not depend on the Moon’s latitude.”}{इति\Dn{} अपक्रममण्डलदृक्क्षेपज्याया एव नतिसाधनत्वं, न पुनर्विक्षेपमण्डलगताया इत्येतच्च सिद्धान्तदीपिकायामुपपादितम्~— ‘अपक्रमानुसारेण नतिः, तस्माद्विधोरपि दृश्यते, न तु विक्षेपवशादिति च निश्चितम्’ इति\Dn{}}
\Row{It also says, “So do not apply a latitude correction when finding parallax in latitude.” So it is the rule of three stated by Mādhava that Āryabhaṭa is pointing to with the word “own,” not a different Sine of the ecliptic zenith distance for each planet according to its difference in latitude.}{‘अतो न कार्यो विक्षेपसंस्कारो नतिसाधने’ इति च\Dn{} तस्मात् माधवोक्तत्रैराशिकमेव स्वग्रहणेनार्यभटेन ज्ञापितं, न पुनर्विक्षेपभेदात् प्रतिग्रहं दृक्क्षेपज्याभेदः\Dn{}}
\HeadD{The same reasoning for Laṅkā}
\Row{\Mk{mL33.152}{659}{659}{0}{0}The same reasoning on the sphere applies to finding the rising times at Laṅkā. Wherever a calculation comes from the separation of two circles centered at the center of a solid sphere, the reasoning must be alike. The calculation of the risings at Laṅkā is the model, and the calculation of the ecliptic zenith distance and the rest is an adaptation. It is the model because the space between the ecliptic and the equator is fixed. Besides, the ecliptic and the equator are well known from lying midway on the sphere of the stars and the sphere of the wind. It makes sense, then, to take what comes from the separation between them as the model and the procedure for the ecliptic zenith distance as its adaptation. That is the idea. Here the meridian stands in for the ecliptic, and the ecliptic zenith circle for the equator. For the fruit Sine lies straight across the direction of the radius of the ecliptic zenith circle that touches the horizon, and its tip touches the meridian.}{इयं गोलयुक्तिः लङ्कोदयानयनेऽपि समाना, यतः सर्वत्रापि गोलघनमध्यनाभिकमण्डलद्वयविवरनिमित्तानां गणितानां स्यादेव युक्तिसाम्यम्\Dn{} तत्र लङ्कोदयानयनं प्रकृतिः, दृक्क्षेपाद्यानयनं विकृतिः\Dn{} अपक्रममण्डलस्य विषुवन्मण्डलानां च विवरस्य स्थिरत्वात् तद्विवरनिमित्तस्य प्रकृतित्वम्\Dn{} तत्रापि भगोलवायुगोलमध्यगतत्वाद् अपक्रमघटिकामण्डलयोः प्रसिद्धत्वात् तद्विवरनिमित्तस्य प्रकृतित्वं युक्तं, यतो दृक्क्षेपविषयस्य तद्विकृतित्वं युक्तमिति भावः\Dn{} अत्र दक्षिणोत्तरमण्डलमपक्रमस्थानीयं, घटिकामण्डलस्थानीयं च दृक्क्षेपमण्डलम्\Dn{} क्षितिजस्पृष्टदृक्क्षेपमण्डलव्यासार्धदिक्समतिरश्चीनत्वाद् दक्षिणोत्तरमण्डलस्पृष्टाग्रत्वाच्च\Dn{}}
\Row{\PrEn{L080}{80}Here the circle that stands in for the day circle of the base that is the fruit of the wish lies on one side of the ecliptic zenith circle and touches the meridian point. Of the north and south crosses, take the one on the same side as the meridian point. The line with one end at that cross and the other on the horizon at twice the arc of the rising Sine from the other cross stands in for the day radius at the solstice. The whole gap between that line and the radius of the ecliptic zenith circle is equal to the rising Sine. The rising Sine stands in for the Sine of the greatest declination. The base with the middle Sine as hypotenuse, found by the rule of three, is to be taken as the desired Sine of declination. As for its upright, the one called “its own ecliptic zenith distance,” take it as corresponding to the day radius at the solstice, multiplied by the desired Sine and divided by the Radius. It is implicit there; here it is brought out. The vertical circle through the ascendant is like the colure that passes through the equinoxes. The ascendant and the descendant are like the two poles. The ecliptic here is like the circle there that touches the tip of the desired Sine and both poles.}{इहेच्छाफलभूताया भुजायाः स्वाहोरात्रस्थानीयं च दृक्क्षेपमण्डलैकपार्श्वगतं मध्यलग्नस्पृष्टं दक्षिणोत्तरस्वस्तिकयोः यन्मध्यलग्नसमानदिक्कं, तत्स्पृष्टैकाग्रेतरस्वस्तिकादुदयज्याचापद्विगुणान्तरक्षितिजस्पृष्टापराग्रा या रेखा सा अन्त्यद्युज्यास्थानीया\Dn{} \PrSa{L080}{80}तद्दृक्क्षेपमण्डलव्यासार्धयोरन्तरालं कृत्स्नमुदयज्यातुल्यम्\Dn{} उदयज्या च परमापक्रमस्थानीया\Dn{} त्रैराशिकानीता मध्यज्याकर्णभुजा इष्टापक्रमवत् कल्प्या\Dn{} या पुनः स्वदृक्क्षेपशब्दोक्ता तत्कोटिः, सा पुनरिष्टज्यागुणितात् काष्ठान्त्यस्वाहोरात्रात् त्रिज्याहृतवत् कल्प्या\Dn{} सा तत्र निगूढा इहाविष्कृता\Dn{} लग्नसममण्डलं च विषुवत्स्पृष्टविषुवन्मण्डलवत्\Dn{} लग्नद्वयं च ध्रुवद्वयवत्\Dn{} तत्रेष्टज्याग्रे ध्रुवद्वये च स्पृष्टं यन्मण्डलं तद्वदिहापक्रममण्डलम्\Dn{}}
\Row{This calculation of the ecliptic zenith distance is easy to see in a drawing. But you cannot show the reasoning for the risings at Laṅkā in a drawing if you set it up with the northward equinoctial point rising. To show it, you would have to tie strings on the sphere itself. But the figure lies in the invisible half of the sphere, so you will not readily see it in your mind. Put the equinoctial point at the zenith instead. Then you can work out the reasoning or show it in a drawing. That too is hinted at by “eastward Sines.” He states the rule of three for this base to show that the hypotenuses that are the wish and the measure lie on the meridian.}{एतद् दृक्क्षेपानयनं छेद्यके सुगमम्\Dn{} लङ्कोदयानयनयुक्तिस्तु उदग्विषुवत्युद्यति कल्प्यमाने छेद्यके प्रदर्शयितुं न शक्या\Dn{} ततो गोले सूत्राणि बद्ध्वैव प्रदर्श्या\Dn{} तत्क्षेत्रस्यादृश्यार्धगतत्वात् तत्र बुद्धिर्न स्फुरेत्\Dn{} अतो विषुवत्प्रदेशं खमध्यगं कृत्वा तद्युक्तिर्निरूप्या, छेद्यके प्रदर्श्या वा\Dn{} तदपि प्राग्ज्येत्यनेन सूचितम्\Dn{} एतद्भुजात्रैराशिकोक्तिरिच्छाप्रमाणभूतकर्णयोर्दक्षिणोत्तरमण्डलगतत्वख्यापनार्थम्\Dn{}}
\Row{There, the words “the square of the declination you want” and the rest show the day circle, so you can set up the circle for this base and upright as well. Its radius too is just the square root of the difference between the squares of the base and the Radius. That also establishes why it is the divisor here in finding the ecliptic zenith distance. And the square root of the difference between the squares of the rising Sine and the Radius is the multiplicand, with the middle Sine as its multiplier. Here you do not find the upright of the middle Sine by the rule of three. You take the square root of the difference between its square and the square of its own base. So the upright lies in the upright circle itself. It is the Sine of so many degrees in that circle. How long, then, is the Sine of just that many degrees on the great circle, whose radius is the Radius and serves as the hypotenuse? You need another rule of three to find the greatest ecliptic zenith distance.}{तत्रेष्टापक्रमवर्गमित्यादिना स्वाहोरात्रमण्डलस्य प्रदर्शितत्वाद्, एतद्भुजाकोटिमण्डलमपि शक्यं कल्पयितुम्\Dn{} तद्विष्कम्भार्धमपि भुजात्रिज्यान्तरवर्गमूलमेव\Dn{} इतीह दृक्क्षेपानयनेऽपि तस्य हारकत्वमपि सिद्धम्\Dn{} उदयज्यात्रिज्यावर्गान्तरमूलस्य गुण्यत्वं च गुणकारत्वं च मध्यजीवायाः\Dn{} अत्र न मध्यज्याकोटिः त्रैराशिकेनानीयते ; किन्तु स्वभुजावर्गान्तरमूलीकरणेन\Dn{} ततः कोटिमण्डलगतैव सा\Dn{} सा कोटिमण्डले तावतिथांशस्य ज्या\Dn{} ततो महति मण्डले कर्णभूतत्रिज्याव्यासार्धेऽपि तावतिथांशस्य कियतीति त्रैराशिकान्तरं कार्यमिह परमदृक्क्षेपसिद्ध्यर्थम्\Dn{}}
\Row{\PrEn{L081}{81}\Mk{mL33.182}{660}{661}{186}{186}If there too you find the upright by subtracting the square of the desired Sine of declination from the square of the desired Sine and taking the square root, the resulting eastward Sine for the rising at Laṅkā lies on the day circle. You cannot turn it into its arc with 225 and the tabular Sines that follow it, and the minutes of that arc would not match the breaths of its turning. So convert it to the Sine for the same number of degrees on the circle of the Radius: multiply by the Radius and divide by the day radius. So by the principle that details taught in different places are brought together, you should use both operations in both cases.}{यदि तत्रापीष्टापक्रमवर्गमिष्टज्यावर्गाद् विशोध्य मूलीकृत्य कोटिरानीयते, तस्या लङ्कोदयप्राग्ज्यायाः स्वाहोरात्रमण्डलगतत्वाद् मख्यादिभिश्चापीकर्तुमशक्यत्वात् तत्कलानां स्वभ्रमणकालप्राणसाम्याभावाच्च त्रिज्यावृत्ततावतिथांशज्यात्वं त्रिज्यागुणनं स्वाहोरात्रहरणं च कार्यम्\Dn{} \PrSa{L081}{81}तस्माद्गुणोपसंहारन्यायेनोभयत्राप्युभयं कर्म योज्यम्\DDn\,३३\DDn{}}
\HeadC{pL34}{34. The zenith distance in longitude, and the shift of sight}{Verse 34}{The zenith distance in longitude, and the shift of sight}{आर्या ३४}{दृग्गतिर्लम्बनं च}
\Row{In eclipses, meetings of planets, and the like, we also use the ecliptic zenith distance to find the two sides of a triangle whose hypotenuse is the parallax in the circle of the Sine of the zenith distance. The upright follows the ecliptic, and the base, at right angles to it, is called the parallax in latitude. We find the parallax in latitude from the ecliptic zenith distance, and the upright, the parallax in longitude, from the zenith distance in longitude. So he now tells us how to find the Sine of the zenith distance in longitude at a given time:}{ग्रहणग्रहयोगादौ दृग्ज्यामण्डलगतस्य लम्बनकर्णात्मकस्यापक्रममण्डलानुसारिकोट्याः तद्विपरीतदिशो नत्याख्याया भुजायाश्चानयनेऽपि दृक्क्षेपस्योपयोगात् तत्र दृक्क्षेपान्नत्यानयनं दृग्गतेश्च कोटिलम्बनानयनमितीष्टदृग्गतिज्यानयनमिहोच्यते~—}
\VerseA{\Lat{dṛgdṛkkṣepakṛtiviśeṣitasya mūlaṃ svadṛggatiḥ kuvaśāt\\\relax kṣitije svā dṛkchāyā bhūvyāsārdhaṃ nabhomadhyāt}\Mk{mL34.2}{662}{662}{0}{0}The root of the difference between the squares of the Sine of the zenith distance and of the ecliptic zenith distance is its own zenith distance in longitude. Because of the Earth, the shift of sight is as much as the Earth’s radius at the horizon, counted from the middle of the sky.}{दृग्दृक्क्षेपकृतिविशेषितस्य मूलं स्वदृग्गतिः कुवशात्\Dn{}\\ क्षितिजे स्वा दृक्छाया भूव्यासार्धं नभोमध्यात्\DDn\,३४\DDn{}}
\Row{The \emph{Sūryasiddhānta} gives only the greatest zenith distance in longitude. Parameśvara shows how to use that to find the zenith distance in longitude of the Moon and the other planets at a given time:}{इति\Dn{} सूर्यसिद्धान्ते तु परमैव दृग्गतिः प्रदर्शिता\Dn{} तया पुनः चन्द्रादीनामिष्टदृग्गत्यानयनं प्रदर्श्यते परमेश्वराचार्येण~—}
\VerseQ{\Mk{mL34.6}{663}{664}{187}{187}Subtract the square of the ecliptic zenith distance from the square of the radius. Take the root of what is left and multiply by it the Sine of the interval between the Sun and the highest point of the ecliptic. Divide by half the diameter, then divide the result again by 863. That gives the parallax in longitude in nāḍikās. Repeat the calculation in the same way to get the true result.}{‘दृक्क्षेपस्य कृतिं विशोध्य कृतितो व्यासस्य शेषस्य य\\ न्मूलं तेन समभ्यसेद् द्युमणिदृक्क्षेपान्तरोत्थं गुणम्\Dn{}\\ व्यासार्धेन तु संहरेत् पुनरपि प्राप्तं त्रिषड्दन्तिभिः\\ प्राप्ता लम्बननाडिकाः पुनरपि स्पष्टा स्युरेवं कृताः\DDn{}’}
\Row{Subtract the square of the declination you want from the square of the base Sine on the ecliptic and take the root. This gives the eastward Sine of rising at Laṅkā on the day circle, as the upright in the triangle whose hypotenuse is the chosen Sine on the ecliptic. It is just the same here with “the root of the difference between the squares of the Sine of the zenith distance and of the ecliptic zenith distance.” The construction of the circle of the zenith distance in longitude that Parameśvara speaks of follows the same pattern as the first rule of three I showed there, implicit in “by the Sine you want” and the rest. Still, it can differ from the construction given earlier. Take the ecliptic in place of the equator, and treat the circle of the upright of the ecliptic zenith distance as a day circle. Earlier I showed it as a day circle of the prime vertical. That construction too is indicated by “because of the Earth.”}{इति\Dn{} यथेष्टापक्रमवर्गमपमण्डलभुजाज्यावर्गाद् विशोध्य मूलीकृत्य स्वाहोरात्रवृत्तस्था लङ्कोदयप्राग्ज्या अपक्रमेष्टज्याकर्णस्य कोटिरूपानीयते, तद्वदेव दृग्दृक्क्षेपकृतिविशेषितस्य मूलमित्येतदपि\Dn{} तत्रेष्टज्यागुणितमित्यादिना यदन्तर्नीतं प्रथमत्रैराशिकं प्रदर्शितं तद्वदेव परमेश्वरोक्तं दृग्गतिमण्डलकल्पनं पुनः पूर्वप्रदर्शिताद् विलक्षणमपि स्यात्\Dn{} अपक्रममण्डलं घटिकामण्डलस्थानीयं कल्पयित्वा दृक्क्षेपकोटिमण्डलं स्वाहोरात्रवत् कल्पयेत्\Dn{} पूर्वं सममण्डलस्वाहोरात्रवत् प्रदर्शितम्\Dn{} तत्कल्पनमपि कुवशादित्यनेन दर्शितम्\Dn{}}
\Row{\PrEn{L082}{82}The idea is this. Picture a circle on the globe of the Earth too, aligned with the ecliptic. It is as large as the Earth’s equator. It moves as the ecliptic does. As it moves, the place of the ecliptic zenith distance can change too. It reaches north as far as Avanti. Out at sea, too, the circle that turns on the Earth as the ecliptic does sweeps over the same distance from the equator. So everywhere in that belt there can be a moment when the ecliptic zenith distance is zero within a single sidereal day.}{अयमभिप्रायः~— अपक्रममण्डलानुसारि भूगोलेऽपि मण्डलं कल्पयेत्\Dn{} तन्निरक्षदेशभूवृत्ततुल्यम्\Dn{} तदपक्रममण्डलवच्चलति\Dn{} तच्चलनवशाद् दृक्क्षेपदेशोऽपि भिद्येत\Dn{} \PrSa{L082}{82}तत् पुनरुदगवन्त्यवधि\Dn{} समुद्रेऽपि निरक्षदेशात् तावदवधि, अपक्रममण्डलवद् भ्रमद्भूमण्डलं परिरभते\Dn{} तस्मात् तदन्तरालप्रदेशे सर्वत्रापि एकस्मिन्नार्क्षदिने अदृक्क्षेपत्वं सम्भवति\Dn{}}
\Row{As the 12 signs rise, whenever and wherever the circle where the ecliptic zenith distance is zero lies, and in whatever direction, the circle of the zenith distance in longitude lies to one side of it in the same direction and shrinks as the observer gets farther away. At a quarter of the Earth’s circumference from any point on the circle where the ecliptic zenith distance is zero, it shrinks to nothing on either side. At the time you want, your circle of the zenith distance in longitude reaches the line to the Sun. Take the circle at right angles to the circle where the ecliptic zenith distance is zero, and measure from it along the circle of the zenith distance in longitude to where you are. The Sine of that distance is the zenith distance in longitude here on Earth. That is the wish for the parallax in longitude in minutes. The Sine of the interval between the ecliptic zenith circle and the circle of the zenith distance in longitude, itself called the ecliptic zenith distance, is the wish for the parallax in latitude in minutes. The Sine of the zenith distance itself is the wish for the parallax as a whole in minutes. All of this is hinted at by “because of the Earth.”}{द्वादशराशिषूद्यत्सु यदा यदा यत्र यत्र यद्दिगनुसारि अदृक्क्षेपमण्डलं तत एकपार्श्वे तद्दिगनुसारि ततो द्रष्टृविप्रकर्षवशाद्ध्रसद्दृग्गतिमण्डलमदृक्क्षेपमण्डलसर्वावयवाद् भूपरिधिपादावधि गत्वा उभयतः शून्यतामेति\Dn{} तत्रेष्टकाले यत् स्वदृग्गतिमण्डलं तदादित्यसूत्रप्रापि\Dn{} अदृक्क्षेपमण्डलविपरीतं यद्वृत्तं ततो यावद्विप्रकृष्टं दृग्गतिमण्डलगत्या स्वस्थानं तदर्धज्येह दृग्गतिर्भूगता\Dn{} सैव लम्बनलिप्तेच्छा\Dn{} दृक्क्षेपदृग्गतिमण्डलान्तरालज्या दृक्क्षेपाख्या नतिलिप्तेच्छा\Dn{} दृग्ज्यैव मुख्यलम्बनलिप्तेच्छा\Dn{} इत्येतत् सर्वमिह कुवशादित्यनेन सूचितम्\Dn{}}
\Row{Both figures, for parallax in latitude and for parallax in longitude, follow as soon as we have the parallax in minutes along the Sine of the zenith distance. So that is what he shows: “The shift of sight is as much as the Earth’s radius at the horizon, counted from the middle of the sky.” At the middle of the sky there is no shadow, so there is no shift of sight either. It is just as at the apogee, where there is no difference between the mean and true Sines because neither Sine is there in the first place. The reasoning here is just the same as for the true position found from the fast apogee.}{तत्र दृग्ज्यागतलम्बनलिप्तानयनेनैव नतिलम्बनक्षेत्रे उभे अपि सिद्धे इति, तदेव प्रदर्शयति~— ‘क्षितिजे स्वा दृक्छाया भूव्यासार्धं नभोमध्यात्\Dn{}’ इति\Dn{} नभोमध्ये छायाभावादेव दृक्छायाया अप्यभावः\Dn{} यथोच्चप्रदेशे मध्यमस्फुटज्ययोरन्तरस्याप्यभावस्तयोरेवाभावाद् एवमत्रापि\Dn{} शीघ्रस्फुटयुक्तिवदेवात्रापि युक्तिः\Dn{}}
\HeadD{The two lines of sight}
\Row{The Sine of the zenith distance on the sphere of the stars belongs to an observer at the center of the solid Earth. So take the circle centered at the center of the sphere of the stars and reaching out to the planet’s disk, with one diameter along the up-and-down line of the observer on the Earth’s surface and the perpendicular diameter lying in the horizon. That takes the place of the eccentric circle here. A circle of the same size, centered on the observer and running up and down and in the direction of the planet, takes the place of the orbit circle. The vertical circle, on the sphere of the observer for that planet, is the circle of the hypotenuse. Take the zenith as the perigee, since there the eccentric circle lies below the circle for the planet we are considering. The middle of the half of the sphere of the stars hidden by the Earth takes the place of the apogee, since it is farther from the observer. Whatever the downward tilt of the line to the planet for an observer at the center of the solid Earth, it is greater still for an observer on the Earth’s surface. The two upper ends are at the same point, but the other ends are separated along the vertical. On the observer’s upward line from the center of the solid Earth to the zenith, the foot of the hypotenuse for the calculated shadow touches the bottom of that line. The foot of the hypotenuse for the shadow we want touches the same line at the Earth’s surface. So the latter hypotenuse has the greater slant.}{तत्र भगोलगता दृग्ज्या घनभूमध्यगतद्रष्टृसम्बन्धिनी इति भगोलनाभिकं ग्रहबिम्बान्तं भूपृष्ठगतद्रष्टुरधऊर्ध्वगतैकव्यासं क्षितिजस्थतद्विपरीतव्यासं यद्वृत्तं तदिह प्रतिमण्डलस्थानीयम्\Dn{} द्रष्टृमध्यमपि तावत्परिमाणमधऊर्ध्वगं ग्रहदिङ्मार्गगं तदिह कक्ष्यामण्डलस्थानीयम्\Dn{} दृङ्मण्डलं च कर्णमण्डलं, तद्ग्रहदृग्गोलगतम्\Dn{} तत्र खमध्यं नीचस्थानीयं ज्ञेयग्रहमण्डलादधोगतत्वात् प्रतिमण्डलस्य\Dn{} भूमिछन्नभगोलार्धमध्यमुच्चस्थानीयं द्रष्टुर्विप्रकृष्टत्वात् तस्य\Dn{} तत्र घनभूमध्यगतद्रष्टृग्रह सूत्रस्य यावदवनामः भूपृष्ठगतद्रष्टुर्ग्रहसूत्रस्य ततोऽप्यवनामः स्यात्, द्वयोरूर्ध्वाग्रयोरेकप्रदेशगत्वेऽपीतराग्रयोरधऊर्ध्वविप्रकर्षात्\Dn{} घनभूमध्याद् विनिर्गतं द्रष्टुरूर्ध्वसूत्रं यत् खमध्यान्तं तन्मूले गणितानीतछाया कर्णमूलं स्पृशति, ज्ञेयायाश्छायायाः कर्णस्य मूलं तस्मिन्नेव सूत्रे भूतले स्पृशति, इति तस्य तिर्यक्त्वस्याधिक्यं स्यात्\Dn{}}
\Row{\PrEn{L083}{83}That excess of downward tilt is the parallax in the vertical circle. Add it to the arc of the Sine of the zenith distance. Subtract it from the arc of the gnomon. Those give the shadow and the gnomon for the observer on the Earth’s surface. Extend the line to the planet as far as the circle we took for the orbit circle. Tie one end of a string where the line touches the circumference and the other end on the same circle, in the plane of the vertical circle, equally far from the zenith on the opposite side. Half that string is the shadow corrected for parallax.}{\PrSa{L083}{83}तस्यावनामस्य यावदाधिक्यं तदेव दृङ्मण्डलगतं लम्बनं दृग्ज्याचापे संयोज्यम्\Dn{} शङ्कुचापाच्च शोध्यम्\Dn{} भूपृष्ठगतस्य द्रष्टुस्तावेव छायाशङ्कू\Dn{} तत्र यत् कक्ष्यामण्डलतया कल्पितं तदन्तं ग्रहसूत्रं नीत्वा तत्स्पृष्टपरिधौ सूत्रस्यैकमग्रं बद्ध्वा तत्कक्ष्यामण्डले दृङ्मण्डलानुसारिणि खमध्यादितरभागेऽपि तावत्यन्तरेऽन्यदग्रं बध्नीयात्\Dn{} तदर्धमिह लम्बिता छाया\Dn{}}
\Row{On the circle we called the eccentric circle, centered at the center of the solid Earth and lying in the plane of the vertical circle, take the arc from the zenith to the planet. On the orbit circle tie one end of a string that far from its zenith on the planet’s side, and the other just as far on the opposite side. Half of it equals the calculated shadow. For the distance from the planet to the zenith is the same here as on the eccentric circle centered at the center of the sphere of the stars. It is on the eccentric circle that we get the shadow by way of the Sine we want on the day circle. The shadow shown on the orbit circle equals that one and so is shorter than the shadow that reaches to the planet’s disk on that circle. Once both shadows are shown on the same circle, it is easy to see the parallax, which is the difference of their arcs.}{घनभूमध्यनाभिके दृङ्मण्डलानुसारिणि प्रतिमण्डलाख्ये यत्र ग्रहो वर्तते खमध्यात् तावदन्तं यच्चापं, कक्ष्यामण्डलखमध्यादपि ग्रहभागे सूत्रस्यैकमग्रं बद्ध्वा इतरभागेऽपि तावत्यन्तरेऽन्यद् बध्नीयात्\Dn{} तदर्धं गणितानीतच्छायातुल्यम्\Dn{} भगोलमध्यप्रतिमण्डलग्रहखमध्यविप्रकर्षसाम्यादस्यापि\Dn{} प्रतिमण्डलगता हि स्वाहोरात्रेष्टज्याद्वारानीता छाया\Dn{} तत्तुल्यत्वात् कक्ष्यामण्डलप्रदर्शिताया अपि तद्गतग्रहबिम्बान्तच्छायाया अल्पत्वम्, इति छायाद्वयमप्येकस्मिन्मण्डले प्रदर्श्यमाने तच्छायाचापान्तरात्मकस्य लम्बनस्य सुगमत्वं स्यात्\Dn{}}
\HeadD{On the observer’s sphere}
\Row{Or else show both shadows on the sphere of the observer. Even there, the uncorrected shadow is measured in minutes of the sphere of the stars. If you measured it in minutes of the sphere of the observer, the number would be larger. Or you can take that very excess as the parallax. Or else take the same number of minutes on the sphere of the observer as the common number on the orbit circle and the eccentric circle, but use the observer’s own minutes. The minutes used on those two circles are minutes of the sphere of the stars. The minutes on the visible half of the circle on the observer’s sphere are shorter than those, so the shadow measured in them is shorter. The numbers are meant to agree only because the measures differ. On the sphere of the observer this shadow ends above the planet, since it does not reach that far and is a Sine. Or take the difference between it and the Sine that reaches to the planet on that circle as the parallax.}{यद्वा दृग्गोलेऽपि तच्छायाद्वयं प्रदर्श्यम्\Dn{} दृग्गोलेऽपि केवला छाया भगोलकलाप्रमिता\Dn{} तस्या दृग्गोलकलाप्रमितत्वे सङ्ख्याया आधिक्यं स्यात्\Dn{} तदाधिक्यमेव वा लम्बनम्\Dn{} यद्वा दृग्गोलेऽपि स्वकलाप्रमिता तावत्सङ्ख्या कल्प्या, यावत्सङ्ख्या कक्ष्याप्रतिमण्डलयोः समाना कल्पिता, सा भगोलकला\Dn{} दृग्गोलवृत्तकलानां दृश्यार्धगतानां ततोऽल्पत्वात् तत्प्रमितेयमल्पैव छाया\Dn{} मापकभेदादेव सङ्ख्यासाम्यं विवक्षितम्\Dn{} सा दृग्गोले ग्रहादूर्ध्वमेव विश्राम्यति, तावद्दीर्घाभावाज्ज्यारूपत्वाच्च\Dn{} तस्याः स्ववृत्तगतग्रहावधिज्यायाश्च यदन्तरं तद्वा लम्बनम्\Dn{}}
\Row{\PrEn{L084}{84}Either way, the shadow from the zenith to the planet’s disk for the observer at the Earth’s center and for the observer on its surface has the same number when measured with one and the same measure. But the numbers for the hypotenuse lines are not the same when the measures are minutes of circles centered on their respective observers and passing through the planet’s disk. Because of that difference in number, the line of sight from the Earth’s surface to the planet, which is the hypotenuse, drops away from the other line. On the sphere of the observer and on the orbit circle we showed two shadows each, one as far as the planet and one above it. The higher one equals the shadow on the eccentric circle. The two hypotenuses for these shadows start at the observer’s station. The one reaching the solid center of the planet’s disk tilts down from the other, because its tip is farther from the upward line than the other’s, while their lower ends touch. Of the two, the less tilted hypotenuse points in precisely the same direction as the hypotenuse from the center of the solid Earth, since they have the same slant. So I have shown both on the sphere of the observer itself. When the downward tilt at the tip of the hypotenuse reaching the planet from the Earth’s surface is shown against the other hypotenuse on one sphere, you can see the gap between them and the tilt is clear.}{सर्वथापि भूमध्यगतस्य द्रष्टुस्तत्स्पृष्ठगतस्य च खमध्याद् ग्रहबिम्बान्ता छाया एकेनैव मापकेन मीयमाना तुल्यसङ्ख्यापि तत्तद्द्रष्टृमध्यग्रहबिम्बपरिधिवृत्तकलाभिर्मीयमाना न तुल्यसङ्ख्या कर्णसूत्रस्य\Dn{} \PrSa{L084}{84}तत्सङ्ख्याभेदवशाद् भूपृष्ठगतस्य द्रष्टुर्ग्रहदृष्टिसूत्रं कर्णात्मकमन्यस्माल्लम्बते\Dn{} तत्र दृग्गोले कक्ष्यामण्डले च ये द्वे द्वे छाये प्रदर्शिते ग्रहावधिका ततऊर्ध्वगता च, तयोरूर्ध्वगता प्रतिमण्डलछायातुल्यैव\Dn{} तयोर्यौ कर्णौ द्रष्ट्रधिष्ठितप्रदेशादेव प्रवृत्तौ, तयोर्ग्रहबिम्बघनमध्यप्रापिणोऽन्यस्मात् कर्णाद् योऽवनामः, ऊर्ध्वसूत्रादन्यस्मादपि विप्रकृष्टाग्रत्वाद् अधोग्रयोः संस्पृष्टत्वाच्च, तत्र यदल्पावनामः कर्णः तस्य घनभूमध्यगतकर्णस्य च दिगेकैव तिर्यक्त्वसाम्यात्\Dn{} तस्माद् भूपृष्ठगतस्य ग्रहप्रापिकर्णस्यान्यस्माद् यदग्रस्यावनामः तस्यैकस्मिन् गोल एव प्रदर्शने कर्णयोर्विवरस्य दृश्यमानत्वाद् विस्पष्टता स्यादिति, दृग्गोल एवोभयमपि प्रदर्शितम्\Dn{}}
\HeadD{Calculating parallax and shadow}
\Row{To set out the rule of three for that parallax, he gives the measure and the fruit here: “the shift of sight ... at the horizon.” At the horizon the shadow is equal to the radius, and the greatest fruit, the shift of sight, equals the Earth’s radius in minutes. What shift of sight, then, goes with the smaller Sine of the zenith distance reckoned from the middle of the sky? The Earth’s radius is the multiplier. The radius is the divisor. The result is the parallax in yojanas. To turn it into minutes, the radius is again the multiplier. The true hypotenuse in yojanas is the divisor.}{तस्य लम्बनस्य त्रैराशिकप्रदर्शनाय प्रमाणफले इह प्रदर्श्येते~— क्षितिजे स्वा दृक्छायेति\Dn{} क्षितिजे छायाया व्यासार्धतुल्यत्वाद्, भूव्यासार्धलिप्तातुल्यमन्त्यफलं दृक्छाया, तदा ततोऽल्पाया नभोमध्यात् प्रवृत्ताया दृग्ज्यायाः कियती दृक्छायेति\Dn{} तत्र भूव्यासार्धं गुणकारः\Dn{} व्यासार्धं भागहारः\Dn{} फलं योजनात्मकं लम्बनम्\Dn{} तल्लिप्तीकरणे पुनर्व्यासार्धं गुणकारः\Dn{} स्फुटयोजनकर्णो भागहारः\Dn{}}
\Row{\Mk{mL34.70}{0}{0}{188}{188}In the first rule of three the radius is the divisor. In the other it is the multiplier. So the two cancel, being equal, and the multiplier for the shadow you want is the Earth’s radius. The divisor is the true hypotenuse in yojanas. The result is the parallax in minutes. Or else this is just one rule of three. If the circle with the true hypotenuse in yojanas as radius gives a Sine of as many minutes as the shadow, how many minutes does the Sine come to on the Earth’s circle, with the Earth’s radius for hypotenuse? That gives the base result on the circle of the Earth, which takes the place of the circle of high and low.}{तत्र प्रथमत्रैराशिके व्यासार्धं भागहारः\Dn{} सोऽन्यत्र गुणकारः\Dn{} ततस्तयोस्तुल्यत्वान्नष्टयोरिष्टछायाया भूव्यासार्धं गुणकारः\Dn{} स्फुटयोजनकर्णो भागहारः\Dn{} फलं लम्बनलिप्ताः\Dn{} यद्वैकमेवेदं त्रैराशिकं~— यदि स्फुटयोजनकर्णव्यासार्धे छायातुल्या लिप्ता ज्या, तदा भूव्यासार्धकर्णे भूवृत्ते कियती लिप्ता ज्या, इत्युच्चनीचवृत्तस्थानीये भूमण्डले भुजाफललब्धिः\Dn{}}
\Row{\PrEn{L085}{85}\Mk{mL34.76}{665}{665}{189}{189}Or else work out the upright and base results from the gnomon and the shadow. Subtract the upright result from the Radius. Add the square of what is left to the square of the base result and take the root. That is the observer’s hypotenuse. Multiply the great shadow by the Radius and divide by the observer’s hypotenuse. This too gives the shadow corrected for parallax. Subtract the square of that shadow from the square of the Radius and take the root of what is left. That is its gnomon. This is how to find the true gnomon and shadow in every case.}{यद्वा शङ्कुछायाभ्यां कोटिभुजाफले आनीय त्रिज्यायाः कोटिफलं त्यक्त्वा शिष्टस्य भुजाफलवर्गस्य च योगमूलं दृक्कर्णः\Dn{} महाछायां त्रिज्यया हत्वा दृक्कर्णेन हरेत्\Dn{} \PrSa{L085}{85}तत्रापि लम्बिता छाया लभ्यते\Dn{} तच्छायावर्गं त्रिज्यावर्गाद् विशोध्य शिष्टस्य मूलं तच्छङ्कुः\Dn{} एवं सर्वत्र स्फुटशङ्कुछाये आनेये\Dn{}}
\Row{\Mk{mL34.81}{0}{0}{190}{190}When working backward from a shadow, find the great shadow using the radius of the shadow’s own circle as hypotenuse and using the shadow of a 12-fingerbreadth gnomon. Multiply the great shadow by the Earth’s radius in yojanas and divide by the true hypotenuse in yojanas. Subtract the arc of the result from the arc of the Sine of the zenith distance found from the shadow in fingerbreadths. Add the radius of the disk in minutes. Subtract the square of the Sine of that arc from the square of the Radius and take the root. Using the gnomon so obtained, work backward to find how much time has passed or is still to come. When finding the shadow from the time, add the radius in minutes to the arc of the gnomon, since rays shine from the Sun’s upper half as well and the shadow is measured to that limit.}{विपरीतच्छायायां स्ववृत्तविष्कम्भार्धकर्णेन द्वादशाङ्गुलशङ्कुच्छायया चानीतां महाच्छायां भूव्यासार्धयोजनैर्हत्वा स्फुटयोजनकर्णेन हरेत्\Dn{} लब्धचापं छायाङ्गुलानीतदृग्ज्याचापाद् विशोधयेत्\Dn{} बिम्बलिप्ताव्यासार्धं च क्षिपेत्\Dn{} तज्ज्यावर्गं त्रिज्यावर्गतस्त्यक्त्वा मूलीकृत्य लब्धेन शङ्कुना विपरीतकर्मणा गतगन्तव्यकालानयनम्\Dn{} कालेन छायानयने शङ्कुचापे लिप्ताव्यासार्धं क्षिपेत् ; भानोरूर्ध्वार्धादपि रश्मिस्फुरणात् तदवधिकत्वाय छायायाः\Dn{}}
\HeadD{Finding the meeting of planets}
\Row{In just the same way, multiply the Sine of the zenith distance in longitude by the Earth’s radius in yojanas and divide by the true hypotenuse in yojanas. Add the resulting parallax in longitude, in minutes and smaller units, to a planet whose longitude exceeds that of the highest point of the ecliptic. When the two planets thus corrected for parallax in longitude have the same longitude, that is precisely when their disks are closest. If they differ, multiply the difference by 60 and divide by the difference of their daily motions. The result is the time in nāḍikās and smaller units. If the faster planet is ahead, the meeting has passed; otherwise it is yet to come. So to find how much of the day has passed at the meeting, subtract that time from the elapsed time of day you started with in the first case, and add it in the second. At the time so found, find the ascendant and the rest again. Use the ecliptic zenith distance, the zenith distance in longitude, the Sine of the zenith distance and so on to find the parallax in longitude of each planet as before. Apply each to its own true longitude, derive another time from the difference, and repeat until the time of the meeting no longer changes.}{एवमेव दृग्गतिज्यां भूव्यासार्धयोजनैर्हत्वा स्फुटयोजनकर्णाप्तं लिप्ताद्यं लम्बनं दृक्क्षेपलग्नादधिके ग्रहे योजयेत्\Dn{} एवं संस्कृतलम्बनयोर्ग्रहयोः यदा साम्यं तदैव तद्बिम्बयोः परः सन्निकर्षः\Dn{} भेदे पुनस्तदन्तरं षष्ट्या हत्वा तद्गत्यन्तरेण हृत्वाप्तं नाड्यादिकः कालः\Dn{} शीघ्रगतेर्ग्रहस्याधिक्ये गतो योगः, अन्यदा गम्यः\Dn{} ततो योगकालद्युगताप्तये इष्टकालद्युगतात् क्रमाच्छोध्यो योज्यश्च स योगकालः\Dn{} पुनस्तत्रापि लग्नादिकमानीय दृक्क्षेपदृग्गतिदृग्ज्यादिद्वारा पूर्ववदुभयोर्लम्बनमानीय स्वे स्वे स्फुटे संस्कृत्य तदन्तरादपि कालमानीय योगकालं निश्चलीकुर्यात्\Dn{}}
\Row{\Mk{mL34.92}{666}{666}{0}{0}Then at the time of the meeting find the latitude of any planet that has latitude. As before, find the parallax in latitude in minutes from the Sine of the ecliptic zenith distance, the Earth’s radius, and the true hypotenuse in yojanas. When the latitude and the ecliptic zenith distance have the same direction, add. When their directions differ, subtract. Take the sum or difference of the two parallaxes in latitude as the parallax in latitude for the pair. In finding the parallax in latitude, use the ecliptic zenith distance only after correcting it for the planet’s own latitude at that time. If both planets are on the same side of the vertical circle through the ascendant, take the difference. If they are on different sides, take the sum. Then the sum or difference of that parallax in latitude and the latitude is the true separation in latitude.}{पुनर्योगकाले विक्षेपवतो विक्षेपमानीय दृक्क्षेपज्यायाश्च भूव्यासार्धस्फुटयोजनकर्णाभ्यां पूर्ववन्नतिलिप्ता आनीय क्षेपदृक्क्षेपयोर्दिक्साम्ये योगं कुर्यात्\Dn{} भेदे च विश्लेषम्\Dn{} उभयोर्नतियोगो वियोगो वा नतित्वेन ग्राह्यः\Dn{} नत्यानयने दृक्क्षेपश्च स्वतत्कालविक्षेपसंस्कृत एव ग्राह्यः\Dn{} उभयोर्लग्नसममण्डलादेकदिग्गतत्वे वियोगः\Dn{} नानादिग्गतत्वे संयोगः\Dn{} पुनस्तन्नतिविक्षेपयोर्योगो वियोगो वा स्फुटनतिः\Dn{}}
\Row{\PrEn{L086}{86}Work out the full diameter of the disk in minutes, just as for the Earth’s diameter. If the true separation in latitude is less than half the sum of the diameters of the one covered and the one that covers it, then, for the Sun and Moon, an eclipse is possible. For two star-planets, one covers the other. If the true separation in latitude is greater, neither happens. All of this follows from the principles alone.}{भूव्यासस्येव कृत्स्नबिम्बव्यासस्यापि लिप्तामानं नेयम्\Dn{} तत्र छाद्यछादकयोर्बिम्बमानयोगार्धात् स्फुटनतेरल्पत्वे सूर्याचन्द्रमसोश्चेद् ग्रहणसम्भवः\Dn{} ताराग्रहयोश्चेद् भेदः\Dn{} \PrSa{L086}{86}स्फुटनतेराधिक्ये उभयमपि नैव स्यात्\Dn{} इत्येतत् सर्वं न्यायसिद्धमेव\DDn\,३४\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL35}{35. The correction for the latitude of the place}{Verse 35}{The correction for the latitude of the place}{आर्या ३५}{आक्षदृक्कर्म}
\Row{A lunar eclipse proceeds in the same way everywhere, but you can see it only where the Moon is visible during the eclipse. Its shadow too is to be reckoned only when the Moon is visible. So to show the ascendant at its rising and setting, he says:}{चन्द्रग्रहणस्य सर्वत्राप्येकप्रकारत्वेऽपि यत्र ग्रहणस्थितिकाले तस्य दृश्यत्वं तत्रैव ग्रहणस्यापि दृश्यत्वं तच्छायापि तस्य दृश्यत्व एव गण्या इति तदुदयास्तमयलग्नप्रदर्शनायाह~—}
\VerseA{\Lat{vikṣepaguṇākṣajyā lambakabhajitā bhaved ṛṇam udaksthe\\\relax udaye dhanam astamaye dakṣiṇage dhanam ṛṇaṃ candre}Multiply the Sine of the geographical latitude by the latitude and divide by the colatitude. When the Moon stands in the north, this is subtracted at rising and added at setting. When it stands in the south, it is added at rising and subtracted at setting.}{विक्षेपगुणाक्षज्या लम्बकभजिता भवेदृणमुदक्स्थे\Dn{}\\ उदये धनमस्तमये दक्षिणगे धनमृणं चन्द्रे\DDn\,३५\DDn{}}
\Row{\Mk{mL35.3}{0}{0}{191}{191}What we want here is the difference in rising time, at one and the same place with geographical latitude, between a Moon at the solstice with and without latitude. It is just the difference between the ascensional differences for the uncorrected and the true declinations. So what he means by “latitude” here is the declination due to the latitude. And it is only the Sine difference corresponding to the latitude. To get the Sine difference, multiply the full chord of the arc by the Cosine at the middle of the arc and divide by the radius. The day radius is the Cosine of the declination. The day radius at the middle of the arc here is, more or less, half the sum of the day radii for the declination in question and the true declination.}{इति\Dn{} एकस्मिन्नेव साक्षदेशे विक्षेपसदसद्भावयोर्यदुदयविवरमयनान्तस्थचन्द्रस्य तदिहानेयम्\Dn{} तच्च केवलापक्रमस्य स्फुटापक्रमस्य च चरभेद एव\Dn{} तस्माद् विक्षेपशब्देनेह विक्षेपसम्बन्ध्यपक्रम एव विवक्ष्यते\Dn{} स च विक्षेपसम्बन्धिज्याखण्ड एव\Dn{} ज्याखण्डश्च तच्चापमध्यकोट्या तत्समस्तज्यां निहत्य व्यासार्धेन हृत्वाप्तं फलम्\Dn{} स्वाहोरात्रज्यैव हि अपक्रमस्य कोटिः\Dn{} चापमध्यगतस्वाहोरात्रमिह इष्टापक्रमस्फुटापक्रमस्वाहोरात्रयोगार्धमेव प्रायशः\Dn{}}
\Row{Then multiply the Earth Sine obtained from that Sine difference by the radius and divide by the day radius, just as for the ascensional difference. But the second rule of three reverses the first, so neither of those operations is needed. Just multiply the latitude by the Sine of the geographical latitude and divide by the colatitude. Here the Sine of the geographical latitude is the fruit and the latitude is the wish. That is why he says “Multiply the Sine of the geographical latitude by the latitude and divide by the colatitude.” When the Moon stands in the north, subtract the result at rising. Add it at setting. When the Moon stands in the south, add and subtract, respectively. The Moon stands here for any other planet with latitude as well.}{पुनस्तत्खण्डज्यानीतायाः क्षितिज्यायाश्चरवद्व्यासार्धगुणनं स्वाहोरात्रहरणं च कार्यम्\Dn{} तस्मात् पूर्वत्रैराशिकव्यस्तत्वाद् द्वितीयस्य तदुभयमपि न कर्तव्यम् इति विक्षेपमेवाक्षज्यया हत्वा लम्बकेन हरेत्\Dn{} तत्राक्षज्यायाः फलत्वाद् विक्षेपस्य चेच्छात्वाद् विक्षेपगुणाक्षज्या लम्बकभजितेत्युक्तम्\Dn{} तत्फलमुदक्स्थे चन्द्रमसि उदये ऋणं भवेत्\Dn{} अस्तमये धनं च भवेत्\Dn{} दक्षिणगे चन्द्रमसि क्रमाद्धनमृणं च भवेत्\Dn{} चन्द्रग्रहणं विक्षेपवदुपलक्षणम्\Dn{}}
\HeadD{Why the first correction is rough}
\Row{\PrEn{L087}{87}But isn’t that result only rough too? What you get from the Sine difference of the declination alone is not the difference of the ascensional differences. What is it then? The latter is greater still. Take the case where the true declination is greater. To find the ascensional difference for the uncorrected declination, multiply its own Earth Sine by the radius and divide by the radius of its day circle. At that time this day radius is larger than the true day radius. For the smaller the declination, the larger the day circle. In finding the true ascensional difference too, the divisor is the radius of its day circle.}{नन्वेतत्फलमपि स्थूलमेव\Dn{} केवलमपक्रमखण्डज्यानीतमेव न चरान्तरम्\Dn{} किं तर्हि ततोऽप्यधिकमेव\Dn{} स्फुटापक्रमस्याधिक्ये तावत् केवलापक्रमचरानयने स्वक्षितिज्याया व्यासार्धहतायाः स्वाहोरात्रार्धमेव भागहारः\Dn{} \PrSa{L087}{87}तच्च तदानीं स्फुटस्वाहोरात्रादधिकमेव\Dn{} अपक्रमाल्पत्वे स्वाहोरात्रस्याधिक्यात्\Dn{} स्फुटापक्रमचरानयनेऽपि स्वाहोरात्रव्यासार्धं भागहारः\Dn{}}
\Row{\Mk{mL35.25}{667}{667}{192}{192}So the difference comes not just from the difference in the Earth Sines, but also from dividing the whole Earth Sine by a different divisor. The part of the true Earth Sine that equals the Earth Sine for the uncorrected declination must also be divided by the true day radius. So multiply the uncorrected Earth Sine by the difference between the day radii and divide by the true day radius. Add that result too to this correction for the observer. Even when the true declination is smaller, the difference of the ascensional differences still exceeds the ascensional result obtained from the Sine difference. For in that case it is the uncorrected ascensional difference that exceeds the true one. Since its day radius is smaller, the result obtained by dividing by it is correspondingly larger. Here too add the result from the difference of the day radii. Besides, it is only after turning those breaths into minutes that they can be used as a correction, since it is the ascendant at the planet’s rising that is to be found. What we get here, though, is just the number of breaths between the rising of the point on the ecliptic corresponding to the planet’s true longitude and the rising of the planet with its latitude. The correction to apply is the change in the ascendant in just that time.}{तस्मात् क्षितिज्याखण्ड एव न भेदकारणं, सकलायाः क्षितिज्याया हारभेदश्च\Dn{} तत्र स्फुटक्षितिज्यायाः केवलापक्रमक्षितिज्यातुल्यो यः खण्डः सोऽपि स्फुटस्वाहोरात्रेणैव हर्तव्यः\Dn{} तस्मात् केवलक्षितिज्यां स्वाहोरात्रान्तरेण हत्वा स्फुटस्वाहोरात्रेण हृत्वाप्तं फलमप्यस्मिन् दर्शनसंस्कारे योजनीयम्\Dn{} एवं स्फुटापक्रमस्याल्पत्वेऽपि ज्याखण्डानीताच्चरादधिकमेव चरान्तरं, तदा स्फुटचरात् केवलचरस्याधिक्यात्\Dn{} तत्स्वाहोरात्रस्य न्यूनत्वात् तद्धृतस्य फलस्य ततोऽप्याधिक्यात् तत्रापि स्वाहोरात्रान्तरोत्थफलं क्षेप्यम्\Dn{} किञ्च तत्प्राणानां लिप्तीकृतानामेव तत्र संस्कार्यत्वं यतोऽत्र ग्रहोदयलग्नस्यानेयत्वम्\Dn{} अत्र तु ग्रहस्फुटतुल्यापक्रमप्रदेशोदयस्य विक्षिप्तग्रहोदयस्य चान्तरालभवाः प्राणा एवानीयन्ते\Dn{} तावता कालेन लग्नस्य यदन्तरं तदेवात्र संस्कार्यमिति\Dn{}}
\Row{But surely half the sum of the day radii is not the day radius at the middle of the latitude arc? After all, the Sine differences for the two halves of the latitude are different. There is nothing wrong with that. The difference is small, and this is a calculation for practical use. That is why Mādhava too says, about turning a Sine into its arc:}{नन्वत्र स्वाहोरात्रयोगार्धमपि न विक्षेपमध्यस्वाहोरात्रं स्यात्\Dn{} विक्षेपदलयोरपि खण्डज्याभेदादिति चेत्, नैष दोषः\Dn{} तस्यान्तरस्याल्पत्वाद् व्यावहारिकत्वाच्चास्य कर्मणः\Dn{} अत एव माधवोऽप्याह चापीकरणे~—}
\VerseQ{\Mk{mL35.37}{0}{0}{193}{193}Divide the sum of the Cosines of two close Sines by the difference of the Sines. Divide twice the Radius by that divisor. The result is the difference of their arcs. \Src{\emph{Tantrasaṅgraha}}}{‘ज्ययोरासन्नयोर्भेदभक्तस्तत्कोटियोगतः\Dn{}\\ छेदस्तेन हृता द्विघ्ना त्रिज्या तद्धनुरन्तरम्\DDn{}’}
\Row{In the rule for finding a Sine, the divisor was obtained by dividing the Radius by half the difference of the smaller and larger arcs. The very same divisor is found here. In that rule, dividing twice the Cosine at the midpoint by this divisor gives the Sine difference. Here it is the other way around: dividing twice the Cosine by the Sine difference gives the divisor itself. Twice the midpoint Cosine is just the sum of the Cosines at the tips of the smaller and the larger arcs. For half that is the midpoint Cosine. So he too takes half the sum of the Cosines as the midpoint Cosine.}{इति\Dn{} अत्र ज्याग्रहणे ऊनाधिकधनुषोऽर्धेन त्रिज्यां हृत्वा यश्छेद अनीतः स एवेहाप्यानीयते\Dn{} तत्र तन्मध्यकोट्या द्विघ्नायाश्छेदाप्तं फलं ज्याखण्डतया लभ्यते\Dn{} इह तद्वैपरीत्येन ज्याखण्डहृता द्विघ्ना कोटिरेव छेदः\Dn{} द्विघ्ना मध्यकोटिरेव ऊनाधिकधनुरग्रद्वयकोटियोगः\Dn{} तदर्धस्य मध्यकोटित्वाद्\Dn{} इति, कोटियोगार्धमेव तेनापि मध्यकोटित्वेनाङ्गीकृतम्\Dn{}}
\HeadD{Which Sine to calculate}
\Row{\PrEn{L088}{88}\Mk{mL35.45}{668}{668}{0}{0}What is the point of the half verse in the \emph{pathyāvaktra} meter that comes between the rules for finding a Sine and for finding an arc? When you need both the base Sine and the Cosine, find the smaller by the rule beginning “the base and upright you want.” Then take the square root of the difference between its square and the square of the Radius to find the larger one, not the other way around. Otherwise the result will be rough. This is meant to prevent that:}{तत्र ज्याचापग्रहणवाक्ययोर्मध्यगतं पथ्यावक्राह्वयार्धं किमर्थम् ? ज्याग्रहणे भुजाकोट्योरुभयोरपि ग्राह्यत्वे तयोरल्पामिष्टदोःकोटीत्यादिनानीय तत्त्रिज्यावर्गविश्लेषमूलेन महत्येवानेया\Dn{} \PrSa{L088}{88}इतरथा स्थौल्यं स्यादिति, स्थौल्यनिराकरणपरमिदम्~—}
\VerseQ{Subtract the square of the smaller from the square of the Radius and take the root of what is left. That is the other. \Src{\emph{Tantrasaṅgraha}}}{‘तत्राल्पीयःकृतिं त्यक्त्वा पदं त्रिज्याकृतेः परः\Dn{}’}
\Row{Of the two Sines, the base and the upright, subtract only the square of the smaller one from the square of the Radius and take the root. “The other” is the other, larger Sine. You are not to subtract the square of the larger from the square of the Radius and take the root as the smaller Sine. For the error that arises from leaving out a fractional part of the root is greater that way. Both operations are justified by “The square of the base plus the square of the upright is the square of the hypotenuse.” But leaving out a fractional part of a large quantity can make a large difference in its square. So when that square is subtracted from the square of the Radius, the difference in what is left can be large as well.}{इति\Dn{} तत्र भुजाकोटिगुणयोरुभयोर्मध्ये अल्पीयसो गुणस्यैव कृतिं त्रिज्याकृतेस्त्यक्त्वानीतं पदं परः परो महान् गुणः\Dn{} न तु महीयसः कृतिं त्रिज्याकृतेस्त्यक्त्वानीतं पदमल्पगुणत्वेन ग्राह्यम्\Dn{} यथा तत्पदस्यावयवोपेक्षया जायमानस्य स्थौल्यस्याधिक्यात्\Dn{} तत्रोभयोरपि कर्मणोः ‘यश्चैव भुजावर्गः कोटीवर्गश्च कर्णवर्गः सः’ इति युक्तियुक्तत्वेऽपि महतो राशेर्वर्गस्यावयवोपेक्षया जायमानस्यान्तरस्य महत्त्वं स्यात्\Dn{} ततस्तस्मिन् त्रिज्यावर्गात् त्यक्ते शिष्टस्याप्यन्तरस्य महत्त्वं स्यात्\Dn{}}
\Row{\Mk{mL35.54}{669}{670}{0}{0}For example, if you leave out a fraction of \Fr{1}{2} from the Sine at the last arc, its square is in error by as much as that Sine. So there is just as much error in the other square too. The root of that other square is the Sine at the first arc. If that Sine is 100, divide the Sine at the last interval by twice that, 200. The quotient is 17. So that is how much error there is. If, on the other hand, the smaller Sine is only 5, the Sine at the last arc divided by 10 is greater than 300, and the root would be off by that much. This is a very large error indeed. So this needs to be kept in mind in every case.}{तद्यथा~— अन्त्यचापगतगुणस्य रूपार्धावयवोपेक्षायां वर्गे तज्ज्यातुल्यमन्तरं स्यात्\Dn{} ततस्तदितरवर्गेऽपि तावदन्तरं स्यात्\Dn{} तन्मूलं च प्रथमचापगतगुण एव\Dn{} तस्य शतसङ्ख्यत्वे द्विगुणेन तेन शतद्वयेनान्त्यखण्डगुणे ह्रियमाणे फलं सप्तदशसङ्ख्यम्\Dn{} तस्मात् तत्र तावदन्तरं स्यात्\Dn{} यदि पुनः पञ्चसङ्ख्य एव तत्राल्पो गुणः तर्हि दशभिर्ह्रियमाणस्यान्त्यचापगुणस्य शतत्रयादप्याधिक्यात् तन्मूलं तावदन्तरं स्यादिति महानेवायं दोषः\Dn{} तस्मात् सर्वत्राप्येतत् चिन्त्यम्\Dn{}}
\Row{Here too the declination would be rough if you found it by subtracting the square of the day radius from the square of the Radius and taking the root. But the day radius found from the difference between the squares of the declination and the Radius has no such roughness, since with a small declination the difference in the day radii is small. The second correction I showed for this visibility correction is small. Even if you leave it out, there is no perceptible difference in practice. In the \emph{Mānasa}, though, it says to apply the difference of the ascensional differences in breaths only after turning them into minutes:}{एवमत्रापि स्वाहोरात्रवर्गं त्रिज्याकृतेस्त्यक्त्वा मूलीकृतस्यापक्रमस्य स्थौल्यमेव स्यात्\Dn{} अपक्रमत्रिज्यावर्गान्तरस्य स्वाहोरात्रस्य न स्थौल्यमित्यपक्रमाल्पत्वे स्वाहोरात्रभेदस्याल्पत्वात्\Dn{} यदस्य दर्शनसंस्कारस्य द्वितीयः संस्कारः प्रदर्शितः तस्याल्पत्वात् तस्मिन् अक्रियमाणेऽपि न व्यवहारे विशेष उपलभ्यः\Dn{} मानसे पुनश्चरान्तरप्राणलिप्ता एव संस्कार्यत्वेनोक्ताः~—}
\VerseQ{\Mk{mL35.65}{671}{671}{0}{0}Multiply the correction to the ascensional difference by 15 and divide by the rising time of its own sign to get degrees and smaller units. Add or subtract the result from the planet according to its latitude. Do the opposite when six signs have been added to the planet.}{‘तिथिघ्नात् चरसंस्कारात् स्वोदयेनांशकादिकम्\Dn{}\\ स्वर्णं क्षेपवशात् कार्यं ग्रहे षड्भयुतेऽन्यथा\DDn{}’}
\Row{\PrEn{L089}{89}\Mk{mL35.66}{672}{672}{194}{194}The words “the equinoctial shadow multiplied by 20” and the rest give twice the ascensional difference, so the correction given is doubled too. Multiplying that correction by 15 therefore amounts to multiplying by 30 the vināḍikās in the difference of the halved values. Here too is a rule of three. If the rising time in vināḍikās of a sign at your location gives 30 degrees, how many degrees do the vināḍikās of the ascensional difference due to latitude give? Multiply the vināḍikās in the difference of the ascensional differences by 30 and divide by the rising time in vināḍikās of that sign.}{\PrSa{L089}{89}इति\Dn{} तत्र ‘नखघ्ना विषुवच्छाये’त्यादिना द्विगुणस्य चरस्योक्तत्वात् तत्संस्कारस्यापि द्विगुणात्मकस्योक्तत्वात् चरसंस्कारस्य तिथिगुणने चरदलान्तरविनाडीनां त्रिंशद्गुणनमेव कृतं स्यात्\Dn{} तत्रेदमपि त्रैराशिकं~— यदि स्वदेशराश्युदयविनाडीभिस्त्रिंशदंशा लभ्यन्ते तदा विक्षेपसम्बन्धिचरविनाडीभिः कियन्त इति\Dn{} चरान्तरविनाड्यस्त्रिंशद्धतास्तद्राश्युदयविनाडीभिः ह्रियन्ते\DDn\,३५\DDn{}}
\ifSan\else\par\needspace{293pt}\fi
\HeadC{pL36}{36. The correction for the solstices}{Verse 36}{The correction for the solstices}{आर्या ३६}{आयनदृक्कर्म}
\Row{Having shown the change in the ascendant due to a planet’s latitude that applies at places with geographical latitude, he now shows the change that applies at places with or without geographical latitude:}{एवं साक्षदेशसाधारणं विक्षेपहेतुकं लग्नान्तरं प्रदर्श्य साक्षनिरक्षसाधारणं लग्नान्तरं प्रदर्शयति~—}
\VerseA{\Lat{vikṣepāpakramaguṇam utkramaṇaṃ vistarārdhakṛtibhaktam\\\relax udagṛṇadhanam udagayane dakṣiṇage dhanam ṛṇaṃ yāmye}\Mk{mL36.2}{673}{673}{0}{0}Multiply the reversed Sine by the latitude and by the declination and divide by the square of half the diameter. When the Moon stands in the north, this is subtracted on its northward course and added on its southward course. When it stands in the south, it is added on the first and subtracted on the second.}{विक्षेपापक्रमगुणमुत्क्रमणं विस्तरार्धकृतिभक्तम्\Dn{}\\ उदगृणधनमुदगयने दक्षिणगे धनमृणं याम्ये\DDn\,३६\DDn{}}
\Row{\Mk{mL36.3}{674}{674}{0}{0}The sphere on which to show why this works is the equatorial one. A planet is displaced at right angles to the ecliptic from the point on it matching its true longitude. So its latitude lies on the circle through the planet and the pole of the ecliptic. The latitudes of stars are shown in just the same way. But stars can have a large latitude. A star displaced from near an equinox can even rise when the fourth sign from its own is on the ascendant. But for stars displaced from a solstice, there is not the slightest difference in rising at a place on the equator. So whenever a star is at a solstice, there may still be some correction for the observer from the solstices if its latitude is large. Whenever a star is displaced from an equinox, if its latitude is large, its ascendant at rising may differ from its position on the ecliptic by nearly as many minutes as there are in its arc of latitude.}{इति\Dn{} अस्य युक्तिर्निरक्षगोल एव प्रदर्श्या\Dn{} अपक्रममण्डले ग्रहस्फुटतुल्यो यः प्रदेशस्ततोऽपक्रममण्डलवैपरीत्येनैव हि ग्रहा विक्षिप्यन्ते\Dn{} अतो ग्रहस्पृष्टराशिकूटमण्डलगत एव विक्षेपः\Dn{} एवंभूता एव ताराणामपि विक्षेपाः प्रदर्श्यन्ते\Dn{} ताराणां तु विक्षेपाधिक्यसम्भवात् स्वाधिष्ठितराशेश्चतुर्थे राशावपि लगत्युदयः सम्भवति विषुवत्समीपतो विक्षिप्तानाम्\Dn{} अयनतो विक्षिप्तानां तु निरक्षदेशे न मनागप्यन्तरं स्यादुदयस्य\Dn{} तेन यदा यद्यन्नक्षत्रमयनस्थं तदा तस्य विक्षेपमहत्त्वेनायनदर्शनसंस्कारः कियांश्चिदपि स्यात्\Dn{} यदा यद्यन्नक्षत्रं विषुवतो विक्षिप्तं तस्य विक्षेपमहत्त्वे तदाक्रान्तापक्रममण्डलकलायाः प्रायेण विक्षेपचापकलान्तरमपि तदुदयलग्नं स्यात्\Dn{}}
\Row{\PrEn{L090}{90}But why say “whenever a star is at a solstice”? You make it sound as if even the fixed stars reach the solstices and equinoxes only at certain times. Here is the answer. The stars are fixed only on the sphere of the stars. Citrā, for example, is always at the junction of Virgo and Libra. And Revatī is at the junction of Pisces and Aries. Just as Uttarāṣāḍhā is always in the middle of Pūrvāṣāḍhā, and Agastya is always at the 80th degree south from the end of Gemini, so all the stars remain at fixed places in Aries and the other signs, in those very degrees. They never move out of their own places. But the whole sphere of the stars moves, and so the stars on it move along with it.}{कुतः पुनरत्र यदा यन्नक्षत्रमयनस्थितमिति, नक्षत्राणां निश्चलत्वेऽपि अयनविषुवत्प्रापणं कादाचित्कमिवोच्यते\Dn{} अत्रोच्यते~— ताराणां भगोल एव निश्चलत्वम्\Dn{} यथा चित्रा सदापि कन्यातुलासन्धिगैव\Dn{} एवं रेवत्यपि मीनमेषसन्धिगता\Dn{} यथावोत्तराषाढा सर्वदापि पूर्वाषाढमध्यगता, यथा चागस्त्योऽपि मिथुनान्तादेव सर्वदा याम्यायामशीतितमे भागे स्थितः, एवं सर्वा अपि तारकाः सर्वदापि मेषादि राशिषु तदंशेष्वपि क्वचिदेव सर्वदापि वर्तन्ते\Dn{} \PrSa{L090}{90}न पुनः स्वस्थानात् कदाचिदपि चलन्ति\Dn{} तथापि कृत्स्नस्य भगोलस्यैव चलनात् तत्स्था अपि तारास्तदनुरूपं चलन्त्येव\Dn{}}
\Row{For instance, the star described as “Agastya at the end of Gemini, in the 80th degree to the south” is now on the southward stretch of the ecliptic. For nowadays the solstice is in the first half of Gemini. So nowadays there must be a correction for the observer from the solstices for that star too.}{यथा ‘अशीतिभागे याम्यायामगस्त्यो मिथुनान्तगः’ इत्युक्तोऽगस्त्य इदानीं दक्षिणायनकाष्ठगत एव\Dn{} यत इदानीं मिथुनस्य पूर्वार्ध एवायनप्रदेशः\Dn{} तस्मादिदानीं तस्याप्ययनदर्शनसंस्कारः स्यादेव\Dn{}}
\HeadD{The correction at the equator}
\Row{So at a place on the equator, when a heavenly body at a solstice rises, its circle through the pole of the ecliptic coincides with the equatorial observer’s horizon, which is called the six o’clock circle. At that moment the ecliptic runs straight up and down, so there is no ecliptic zenith distance. For the elevation of the pole of the ecliptic is the ecliptic zenith distance. But when the northward equinox rises at a place on the equator, the circle of the signs is as slanted as it can be, so stars displaced from the equinox stand away from the six o’clock circle. A star displaced to the north is then above the six o’clock circle. A star displaced southward from the northward equinox is then below it. Here we calculate the gnomon of a planet displaced in this way when the ascendant equals the planet’s true longitude.}{तस्मादयनसन्धिस्थानां ज्योतिषां निरक्षदेशोदयसमये तद्राशिकूटमण्डलं निरक्षदेशक्षितिजेनोन्मण्डलाख्येन सहैकतां गतम्\Dn{} तदानीं तस्यापक्रममण्डलस्याधऊर्ध्वत्वाद् दृक्क्षेपाभावात्\Dn{} राशिकूटोन्नतिर्हि दृक्क्षेपः\Dn{} यदा पुनर्निरक्षदेश उदग्विषुवदुदेति, तदा राशिचक्रस्यातितिर्यक्त्वाद् विषुवतो विक्षिप्तानामुन्मण्डलाद् विप्रकृष्टत्वं स्यात्\Dn{} यद्युदग्विक्षिप्तः, तर्हि उन्मण्डलादूर्ध्वस्थः\Dn{} यदोदग्विषुवतो दक्षिणतो विक्षिप्तः तदाधस्थः\Dn{} एवं विक्षिप्तस्य लग्ने स्वस्फुटसमे शङ्कुरिहानीयते\Dn{}}
\Row{\Mk{mL36.29}{675}{675}{0}{0}If the gnomon points up, the correction is negative. At rising, when the gnomon extends below the six o’clock circle, the correction is positive. At setting it is the other way around. Here is the rule of three. If a latitude Sine equal to the Radius gives a base equal to the ecliptic zenith distance, what base will the latitude in question give? That gives the planet’s gnomon when the ascendant equals its true longitude. The ecliptic zenith distance changes from moment to moment as the pole of the ecliptic turns. When the point of the winter solstice rises, the ascendant lies south of the eastern cross by the greatest declination. So its northern ecliptic pole rises on the six o’clock circle that same greatest declination east of the northern cross. The southern pole of the ecliptic sets at the same time, the same distance west of the southern cross. From there the turning of the wind Pravaha takes the northern pole up to the meridian in 15 nāḍikās, for by then the northward equinox is rising.}{तस्योर्ध्वमुखत्वे ऋणत्वम्\Dn{} उदये शङ्कोरुन्मण्डलादधोगतत्वे धनत्वं च\Dn{} अस्तमये तद्विपरीतम्\Dn{} अत्रैवं त्रैराशिकं— यदि त्रिज्यातुल्येन विक्षेपेण दृक्क्षेपतुल्या भुजा लभ्यते, तदेष्टविक्षेपेण कियतीति ग्रहस्फुटसमे लग्ने ग्रहशङ्कुर्लभ्यते\Dn{} दृक्क्षेपश्च राशिकूटभ्रमणवशात् प्रतिक्षणं भिन्नः\Dn{} उत्तरायणकाष्ठादावुद्यति सति, पूर्वस्वस्तिकाद्दक्षिणतः परमापक्रमतुल्ये लग्नत्वात् तस्य राशिकूटप्रदेशोऽप्युत्तरस्वस्तिकात् प्राक् परमापक्रमतुल्ये उन्मण्डलप्रदेशे उदेति\Dn{} दक्षिणराशिकूटप्रदेशोऽपि दक्षिणस्वस्तिकात् पश्चात् तावति प्रदेशे तदास्तमेति\Dn{} ततः प्रवहवायुभ्रमणवशात् पञ्चदशघटिकातुल्ये काले मध्याह्नं प्राप्नोत्युदग्गतः, उदग्विषुवत उद्यत्त्वात् तदानीम्\Dn{}}
\Row{\PrEn{L091}{91}\Mk{mL36.37}{676}{676}{0}{0}The other pole has reached the meridian below. Take the breaths of rising time from the solstice back to the base arc reached by the planet. With the Sine of that interval, find by the rule of three how far the two poles stand from the horizon. That very distance from the horizon is the ecliptic zenith distance. So subtract the arc of the eastward Sine of rising at Laṅkā from three signs, take the Sine of what is left, and use it to find the Sine you want on the day circle of the pole of the ecliptic. How? The day radius of the pole of the ecliptic is just the Sine of the greatest declination. Multiply the Sine of the time between the solstice and the planet by the Sine of the greatest declination and divide by the Radius. At the equator there is no geographical latitude, so the Sine you want on the day circle is itself the gnomon.}{अन्यश्च निशीथं गतः\Dn{} ततोऽयनान्तात्प्रभृति उत्क्रमेण यावन्तोऽसवो ग्रहाक्रान्तभुजाया ऊर्ध्वगताः स्युः, तज्जीवयेह त्रैराशिकेन तयोः क्षितिजाद्विप्रकर्ष आनेयः\Dn{} \PrSa{L091}{91}तत्क्षितिजविप्रकर्ष एव हि दृक्क्षेपः\Dn{} तस्माल्लङ्कोदयप्राग्ज्याचापं राशित्रयात् त्यक्त्वा शिष्टस्य जीवां गृहीत्वा तया राशिकूटस्वाहोरात्रेष्टज्यामानयेत्\Dn{} कथम्\Dn{} परमापक्रमतुल्यैव हि राशिकूटद्युज्या\Dn{} ततोऽयनान्तग्रहान्तरालकालज्यां परमापक्रमज्यया हत्वा त्रिज्यया हरेत्\Dn{} निरक्षदेशेऽक्षाभावात् स्वाहोरात्रेष्टज्यैव तच्छङ्कुश्च\Dn{}}
\Row{Then here is the rule of three. If a latitude Sine equal to the Radius gives a base equal to the elevation of the ecliptic pole, what base does the latitude Sine you want give? This gives the gnomon of the planet when its true longitude is on the ascendant. In the first rule of three the Sine of the greatest declination is the multiplier. The radius is the divisor. In the second, the latitude Sine is the multiplier and the radius is again the divisor. That is why he says “Multiply the Sine reckoned back from the solstice by the Sine of the latitude and by the Sine of the greatest declination, and divide by the square of half the diameter.” The compound \emph{vikṣepāpakramaguṇam} means “multiplied by the latitude and the declination.” For whatever multiplier you multiply the multiplicand by, the new multiplicand is that many times the number you first set down.}{तत इदं त्रैराशिकं— यदि त्रिज्यातुल्यया विक्षेपज्यया राशिकूटोन्नतितुल्या भुजा लभ्यते तदेष्टविक्षेपज्यया कियतीति ग्रहस्फुटतुल्ये लग्ने ग्रहशङ्कुर्लभ्यते\Dn{} तत्र प्रथमत्रैराशिके परमापक्रमज्यया गुणकारः\Dn{} व्यासार्धं भागहारः\Dn{} द्वितीये विक्षेपज्यया गुणकारः, भागहारश्च व्यासार्धमेव\Dn{} अत उक्तं— विक्षेपापक्रमगुणमुत्क्रमणं विस्तरार्धकृतिभक्तम् इति\Dn{} विक्षेपापक्रमाभ्यां गुणितं विक्षेपापक्रमगुणम्\Dn{} येन हि गुणकारेण गुण्यो गुणितः स पुनर्गुण्यस्तेन न्यस्तात् तावद्गुणः स्यात्\Dn{}}
\Row{By “reckoned back” he means the interval from the solstice to where the planet is. He says, “In the half shell of the sphere of the observer, measure off the half of the sphere of the stars by Sines.” So here too the space between any two points is to be measured by a Sine. It is not just the arc itself that is meant here. What is it then? The Sine of the arc. So when the planet’s base arc is given in minutes, the Sine of its complementary arc is what he calls the “Sine reckoned back from the solstice.” In the first rule of three its multiplier is the greatest declination. In the second it is the latitude. So their product is the multiplier. Since the same radius is the divisor in both rules, its square is the divisor.}{उत्क्रमणशब्देनायनान्तात् प्रभृति ग्रहाक्रान्तावधिको गृह्यते\Dn{} ‘दृग्गोलार्धकपाले ज्यार्धेन विकल्पयेद् भगोलार्धम्’ इत्युक्तत्वाद् द्वयोर्द्वयोरन्तरालप्रदेशो ज्यार्धेनैवेह विकल्पनीयः\Dn{} तस्मान्न केवलं तच्चापमिह ग्राह्यम्\Dn{} किं तर्हि तज्ज्यैव ग्राह्या\Dn{} तस्माद् ग्रहभुजाकलाचापस्य यत् कोटिचापं तज्जीवेहोत्क्रमणशब्देनोच्यते\Dn{} तस्याः प्रथमत्रैराशिके परमापक्रमो गुणकारः\Dn{} द्वितीये विक्षेपश्च\Dn{} ततस्तद्घातो गुणकारः\Dn{} उभयत्रापि व्यासार्धस्यैव भागहारत्वात् तद्वर्ग एव भागहारः\Dn{}}
\Row{For a planet on its northward course, subtract the result for a north latitude and add it for a south latitude. On its southward course, add for a north latitude and subtract for a south latitude. When the latitude and the course have the same direction, the planet is west of the ascendant. So subtract the result from the ascendant to get the ascendant at the planet’s rising. When the directions are opposite, the planet is east of the ascendant. So add the difference to the planet’s true longitude to get the ascendant at its rising. Maya gives the same thing in his short rule:}{तत्फलं पुनरुदगयनस्थे ग्रहे उदग्दक्षिणगे विक्षेपे यथाक्रममृणधनं, याम्येऽयने उदग्दक्षिणगे विक्षेपे धनमृणम्\Dn{} विक्षेपायनयोर्दिक्साम्ये लग्नात् प्रत्यग्गतत्वाद् ग्रहस्य ग्रहोदयलग्नसिद्ध्यर्थं तत्फलं लग्नादृणम्\Dn{} दिशोर्वैपरीत्ये लग्नात् प्राग्गतत्वाद् ग्रहस्य तदन्तरफलं ग्रहस्फुटे क्षेप्यं, ग्रहोदयलग्नसिद्ध्यर्थम्\Dn{} एतदेव लाघविकेन मयेन—}
\VerseQ{\PrEn{L092}{92}Multiply the minutes of latitude by the degrees of declination of the planet with three signs added. The result is in seconds. Add it when the declination and latitude have different directions, and subtract it when they have the same direction. \Src{\emph{Sūryasiddhānta} 7.10}}{\PrSa{L092}{92}‘सत्रिभग्रहजक्रान्तिभागघ्नाः क्षेपलिप्तिकाः\Dn{}\\ विकलाः स्वमृणं क्रान्तिक्षेपयोर्भिन्नतुल्ययोः\DDn{}’}
\HeadD{From altitude to rising longitude}
\Row{\Mk{mL36.66}{677}{677}{0}{0}But how can he call the gnomon itself positive or negative here? Surely that sign belongs to the figure corresponding to the time of its turning. True. It is only the figure corresponding to it that can properly be positive or negative. So two more rules of three are needed. In the first, take that gnomon as the upright and find the hypotenuse. That is the Sine of the interval between the planet and the six o’clock circle, on the circle whose radius is the Cosine of the latitude. Since the Sine is on that circle, its minutes are shorter, though the circle’s radius in its own minutes equals the Radius. The second rule of three converts the Sine on the latitude-Cosine circle to the circle of the Radius.}{इत्युक्तम्\Dn{} कथं पुनरिह शङ्कोरेव धनर्णत्वमुक्तम्\Dn{} तद्भ्रमणकालक्षेत्रस्य हि धनर्णता युक्ता\Dn{} सत्यम्\Dn{} तत्सम्बन्धि क्षेत्रस्यैव हि धनर्णत्वं युज्यते\Dn{} तदर्थं पुनरपि त्रैराशिकद्वयं कार्यम्\Dn{} तेन शङ्कुना कोटिभूतेन कर्णरूपा विक्षेपकोटिमण्डलगता ग्रहोन्मण्डलान्तरालज्या प्रथमत्रैराशिकेनानीयते\Dn{} तस्याः पुनर्विक्षेपकोटिमण्डलगतत्वात् तत्कलानामल्पत्वात् तन्मण्डलस्यापि स्वकलाभिर्व्यासार्धतुल्यत्वात् तस्याः कोटिमण्डलजीवाया व्यासार्धवृत्तपरिणमनं द्वितीयेन\Dn{}}
\Row{The first rule of three goes like this: if the Cosine of the ecliptic zenith distance gives a hypotenuse equal to the radius, what hypotenuse does the gnomon as upright give? This gives the Sine of the interval between the planet and the horizon on the latitude-Cosine circle. To convert it in turn to the circle of the Radius, the radius is again the multiplier. The Cosine of the latitude is the divisor. The result is the Sine of the interval between the circle through the ecliptic pole and the planet, and the circle through the ecliptic pole and the point of the ecliptic that rises with the planet. Turn that Sine into its arc and use it to correct the planet’s true longitude. So there are four rules of three here. In the first two the radius is the divisor, and in the last two it is the multiplier. When all four equal factors have canceled, multiply the Cosine of the planet’s longitude reckoned from the equinox by the product of the latitude Sine and the Sine of the greatest declination. The divisor is the product of the Cosine of the latitude and the day radius for the declination corresponding to the complement of the planet’s rising time reckoned from the equinox. The result is the Sine of the interval between the ascendant at the planet’s rising and the planet’s true longitude. Use the Cosine for the time of the planet’s rising here, and repeat the calculation until nothing changes.}{तत्रैवं प्रथमत्रैराशिकं— यदि दृक्क्षेपकोट्या व्यासार्धतुल्यः कर्णो लभ्यते, तदा तच्छङ्कुकोटिकस्य कियान् कर्ण इति विक्षेपकोटिमण्डलगता ग्रहक्षितिजान्तरगता ज्या लभ्यते\Dn{} तस्याः पुनर्व्यासार्धवृत्तपरिणमनेऽपि व्यासार्धं गुणकारः\Dn{} विक्षेपकोटिर्भागहारः\Dn{} फलं ग्रहस्पृष्टराशिकूटमण्डलस्य ग्रहोदयेऽपक्रममण्डलोद्यत्प्रदेशराशिकूटमण्डलस्य चान्तरालज्या\Dn{} ततस्तच्चापीकृतं ग्रहस्फुटे संस्कार्यम्\Dn{} एवमिह त्रैराशिकचतुष्टयं विद्यते\Dn{} तत्र पूर्वयोर्व्यासार्धं भागहारः, उत्तरयोर्व्यासार्धमेव गुणकारश्च\Dn{} ततश्चतुर्षु तुल्यत्वान्नष्टेषु सायनग्रहकोटिज्यायाः क्षेपपरमापक्रमघातो गुणकारः\Dn{} सायनग्रहकालकोट्यपक्रमस्वाहोरात्रस्य विक्षेपकोट्याश्च घातो भागहारः\Dn{} फलं ग्रहोदयलग्नग्रहस्फुटयोरन्तरालज्या\Dn{} ग्रहोदयकालकोटिज्येह ग्राह्येत्यत्राविशेषश्च कार्यः\Dn{}}
\Row{By this same proof the pair of corrections for the observer can be made together at a place with geographical latitude too. Mādhava says so:}{अनयैवोपपत्त्या साक्षदेशेऽपि दर्शनसंस्कारयुगलं युगपत्कर्तुं शक्यम्\Dn{} तच्चाह माधवः—}
\VerseQ{\Mk{mL36.87}{0}{0}{195}{195}Take the product of the latitude Sine and the Sine of the ecliptic zenith distance, multiply it by the Radius, and divide by the product of their Cosines. Turn the result into its arc. At the rising of the Moon or another planet, add that arc if the two directions differ and subtract it if they agree. At setting do the opposite. \Src{\emph{Tantrasaṅgraha}}}{‘विक्षेपदृक्क्षेपवधे त्रिमौर्व्या\\ निहत्य तत्कोटिवधेन भक्ते\Dn{}\\ धनुर्धनर्णं हरिदैक्यभेदात्\\ तयोः शशाङ्काद्युदयेऽन्यथास्ते\DDn{}’}
\Row{\PrEn{L093}{93}\Mk{mL36.88}{678}{678}{0}{0}Since finding the ecliptic zenith distance has been done separately, only three rules of three are left here. The first is this: if a latitude Sine equal to the Radius gives a base equal to the Sine of the ecliptic zenith distance, what base does the latitude Sine in question give? That base is the upright in the second rule of three: if the Cosine of the ecliptic zenith distance gives a hypotenuse equal to the Radius, what hypotenuse does this upright give? To convert it to the circle of the Radius, use this rule of three: if a Sine equal to the Cosine of the latitude gives a Sine equal to the Radius when the circle is measured in its own 21,600 parts, what will this Sine on the latitude-Cosine circle give? In the first rule of three, the ecliptic zenith distance is the multiplier for the latitude and the radius is the divisor. In the second, the radius is the multiplier and the Cosine of the ecliptic zenith distance is the divisor. In the third, the radius is again the multiplier and the Cosine of the latitude is the divisor. That makes one division by the Radius and two multiplications by it. So you need multiply only once. Multiplying and dividing by the same thing gives the same result as not doing either. So the ecliptic zenith distance and the Radius are the two multipliers for the latitude, and the product of the Cosines of the latitude and the ecliptic zenith distance is the divisor. That is why he says “Take the product of the latitude Sine and the Sine of the ecliptic zenith distance, multiply it by the Radius, and divide by the product of their Cosines.”}{\PrSa{L093}{93}इति\Dn{} अत्र दृक्क्षेपानयनस्य पृथक्कृतत्वात् त्रैराशिकत्रयमेवावशिष्टम्\Dn{} तच्चैवं— यदि त्रिज्यातुल्यया विक्षेपज्यया दृक्क्षेपज्यातुल्या भुजा लभ्यते, तदेष्टविक्षेपज्यया कियतीति प्रथमम्\Dn{} सा पुनः द्वितीयत्रैराशिके कोटिः, तयेदं त्रैराशिकं— यदि दृक्क्षेपकोट्या त्रिज्यातुल्यः कर्णः, तदास्याः कियानिति द्वितीयम्\Dn{} तस्य व्यासार्धपरिणमने पुनरिदं— विक्षेपकोटितुल्यायां तज्जीवायां त्रिज्यातुल्या स्ववृत्तखखषड्घनांशज्या लभ्यते, तदास्या विक्षेपकोटिमण्डलगतायाः कियतीति\Dn{} तत्र पूर्वत्रैराशिके विक्षेपस्य दृक्क्षेपो गुणकारः, व्यासार्धं भागहारः\Dn{} द्वितीये व्यासार्धं गुणकारः, दृक्क्षेपकोटिर्भागहारः\Dn{} तृतीये तु व्यासार्धमेव गुणकारः, विक्षेपकोटिर्भागहारः\Dn{} तत्र त्रिज्यया सकृद्धरणं कार्यं, द्विर्गुणनं च\Dn{} ततः सकृदेव गुणनं कार्यम्\Dn{} एकेनैव गुणनहरणयोः कृतयोरकृतयोश्च फलस्य तुल्यत्वात्\Dn{} तस्माद् विक्षेपस्य दृक्क्षेपत्रिज्ये गुणकारौ, विक्षेपदृक्क्षेपकोटिघातश्च भागहारः\Dn{} अत उक्तम्— ‘विक्षेपदृक्क्षेपहते त्रिमौर्व्या निहत्य तत्कोटिवधेन भक्ते’ इति\Dn{}}
\Row{Here \emph{yad}, “what,” and \emph{tad}, “that,” have to be supplied: take the arc of what you get. At the rising of the Moon or another planet it is added or subtracted, depending on whether the latitude and the ecliptic zenith distance differ in direction or agree: added when the directions differ, subtracted when they agree. At setting it is the other way around. “At rising” and “at setting” show that it is the latitude and ecliptic zenith distance at the time of rising or setting that you must use. It follows from this that you must repeat until nothing changes. Finding the ecliptic zenith distance requires the ascendant at the planet’s rising, and finding that ascendant requires the ecliptic zenith distance. Each depends on the other, and repeating until nothing changes is how we get around this everywhere.}{अत्र यच्छब्दतच्छब्दावध्याहार्यौ\Dn{} यल्लब्धं तस्य धनुरिति\Dn{} शशाङ्काद्युदये तयोर्विक्षेपदृक्क्षेपयोः हरिदैक्यभेदाद्धनर्णम्; अन्यथा चास्ते\Dn{} हरिद्भेदे धनम्, ऋणमैक्ये\Dn{} उदय अस्त इत्येताभ्यां उदयकालजोऽस्तकालजश्च विक्षेपदृक्क्षेपाविह ग्राह्याविति सिद्धम्\Dn{} तत एवाविशेषकरणमपि सिद्धम्\Dn{} ग्रहोदयलग्ने निमित्तं दृक्क्षेपानयनं, दृक्क्षेपनिमित्तं च ग्रहोदयलग्नानयनमित्यन्योन्याश्रयत्वात् तत्परिहारायैव हि सर्वत्राविशेषः क्रियते\Dn{}}
\HeadD{How the \emph{Mānasa} combines the corrections}
\Row{In the \emph{Mānasa} too the two corrections for the observer are made together:}{मानसेऽपि दर्शनसंस्कारयुगलं युगपत् क्रियते—}
\VerseQ{\Mk{mL36.109}{679}{680}{0}{0}Multiply the latitude by the deflection and divide by 900. The result is in degrees. Add it when the latitude and deflection have different directions, and subtract it when they have the same direction. With that correction, a planet between the two setting Suns is set.}{‘विक्षेपो भिन्नतुल्यांशवलनघ्नः खखाङ्ककैः\Dn{}\\ हृतोंऽशास्तैर्युतोनः सन् ग्रहोऽर्कास्तान्तरेऽस्तगः\DDn{}’}
\Row{\PrEn{L094}{94}What you get by dividing the latitude multiplied by the deflection by 900 is in degrees and smaller units. Add it to the planet’s longitude when the deflection and latitude have different directions; subtract it when they have the same direction. Once corrected for the observer in this way, the planet is set when it falls between the two setting Suns and visible when it falls outside them. The two setting Suns are given as well:}{इति\Dn{} वलनघ्नाद्विक्षेपान्नवशतहृतं यत् तदंशादि वलनविक्षेपयोर्भिन्नदिक्कयोर्ग्रहे योज्यं, तुल्यदिक्कयोः शोद्ध्यम्\Dn{} \PrSa{L094}{94}एवं दृक्कर्मसंस्कृतः सन् ग्रहो यदार्कास्तद्वयान्तरालगस्तदास्तङ्गतः, यदा तद्बहिर्गतस्तदा दृश्यः\Dn{} अस्तार्कद्वयमप्युक्तं—}
\VerseQ{\Mk{mL36.114}{681}{682}{0}{0}Starting with the Moon, multiply 300 by the respective numbers of degrees, 12, 16, 13, 11, 8, and 15, and divide by the rising times of the signs in the east. Add or subtract the results from the Sun to get the setting Sun.}{‘सूर्याष्टिविश्वरुद्राष्टतिथ्यंशघ्नैः खखाग्निभिः\Dn{}\\ प्राग्भोदयाप्तैर्युक्तोनः सूर्योऽस्तार्कः शशाङ्कतः\DDn{}’}
\Row{\Mk{mL36.115}{0}{0}{196}{196}For the Moon and the planets after it, multiply 300 by 12 and the other numbers, respectively. For each planet, divide its product by the rising time in vināḍikās in the east, that is, the rising time of the sign occupied by the Sun. Subtract the resulting degrees and smaller units from the Sun’s longitude. That is one setting Sun. Take the product set down separately, divide it by the rising time in vināḍikās of the seventh sign from that one, and add the result to the Sun’s longitude. That is the other setting Sun.}{इति\Dn{} चन्द्रादीनां सूर्यादिभिर्गुणिताः खखाग्नयः\Dn{} पृथक् पृथक् प्राग्भोदयविनाडीभिः सूर्यग्रहाक्रान्तराश्युदयविनाडीभिराप्तमंशादिकमर्काच्छोधयेत्\Dn{} तदेकोऽस्तार्कः\Dn{} पृथक्स्थात् तत्सप्तमराश्युदयविनाड्याप्तमर्के क्षिपेत् , स इतरोऽस्तार्कः\Dn{}}
\Row{Why should the product of the deflection and the latitude divided by 900 give the correction for the observer in degrees and smaller units? What we call deflection is the slanting displacement of the planet’s head and tail, or of its sides. Take a planet whose disk has its solid center on the ecliptic. The places where the ecliptic cuts through the disk and comes out to the east and west are its head and tail. If the head is deflected north, the tail is deflected south. The north side is then raised and the south side lowered. The rule is that the upper part of the disk is deflected in the direction of the ecliptic zenith distance and the lower part in the opposite direction. The deflection of the sides is just as great as that of the head and tail. The latitude follows that direction.}{कुतो वलनविक्षेपघातात् खखाङ्काप्तमंशादि दृक्कर्मफलं स्यात्\Dn{} तद्धि वलनं नाम, ग्रहस्य मुखपुच्छयोः पार्श्वयोर्वा यत्तिर्यग्गमनम्\Dn{} अपक्रममण्डलगतघनमध्यस्य ग्रहबिम्बस्य प्राक्प्रतीच्योर्यत्रापक्रममण्डलं बिम्बमुद्भिद्य विनिःसरति, तयोर्मुखत्वं पुच्छत्वं च\Dn{} तत्र मुखवलनं सौम्यं चेत् पुच्छवलनं याम्यम्\Dn{} तदोदक्पार्श्वमुन्नतम्; अवनतं च दक्षिणपार्श्वम्\Dn{} तत्र बिम्बस्योर्ध्वभागस्य दृक्क्षेपदिशि वलनं तद्विपरीतदिशि चाधोभागस्येति नियमः\Dn{} ग्रहस्य मुखपुच्छयोर्यावद्वलनं तावदेव पार्श्वयोरपि\Dn{} विक्षेपश्च तद्दिगनुसारी\Dn{}}
\Row{\Mk{mL36.128}{683}{683}{197}{197}The deflection stated in the \emph{Mānasa} is on the tooth circle. That is why 16 is used for the radius. The deflection in fingerbreadths is used for the ecliptic zenith distance, and the small difference between the Radius and the Cosine of the latitude is ignored. A rule of three establishes the result. So multiply the latitude by the deflection and divide by the square root of the difference between the square of 16 and the square of the deflection. Then 15 was taken as the divisor because it is close to that Cosine. The divisor was also multiplied by 60 to give the result in degrees. So the divisor is 900. The result is in degrees and smaller units.}{मानसोक्तं च वलनं रदमण्डलगतमेव\Dn{} अतो व्यासार्धत्वेन षोडशकं गृहीतम्\Dn{} वलनाङ्गुलं च दृक्क्षेपतया त्रिज्याविक्षेपकोट्योरल्पान्तरत्वादुपेक्षितं च\Dn{} तत्साधनं त्रैराशिकम्\Dn{} अतो विक्षेपस्य वलनगुणनं वलनषोडशकवर्गान्तरमूलेन हरणं चेह कार्यम्\Dn{} ततः कोटिसामीप्याय पञ्चदशसङ्ख्यो हारो गृहीतः\Dn{} फलस्यांशकत्वाय षष्ट्या गुणितश्च\Dn{} ततः खखाङ्कसङ्ख्यो हारः\Dn{} फलमंशादिकम्\Dn{}}
\Row{The two deflections are rough, and so is the actual deflection found as their sum or difference. That is why the correction for the observer is rough too. Even so, intelligent people will see the reasoning at once. The \emph{Mānasa} deflection has the opposite direction to the ecliptic zenith distance in the eastern half and the same direction in the western half, so the signs can come out the same too:}{अत्र वलनयोः स्थौल्यात् तद्भेदैक्यात्मकपारमार्थिकवलनस्यापि स्थौल्यादेव दृक्फलस्यापि स्थौल्यम्\Dn{} तथापि धीमतां स्फुरेदेव युक्तिः\Dn{} अत्र मानसवलनस्य प्राक्कपाले दृक्क्षेपविपरीतदिक्कत्वात् प्रत्यक्कपाले समानदिक्कत्वाच्च धनर्णसाम्यमपि स्यात्\Dn{}}
\VerseQ{\PrEn{L095}{95}\Mk{mL36.140}{684}{684}{0}{0}Multiply the equinoctial shadow by the time from the meridian at mid-conjunction and divide by 12. That gives the deflection on the tooth circle: north in the east, south in the west.}{\PrSa{L095}{95}‘युतिमध्यनताभ्यस्ता पलभा भानुभाजिता\Dn{}\\ प्रागुदग्दक्षिणं पश्चाद्वलनं रदमण्डले\DDn{}}
\VerseQ{Double the smaller of the intervals between the planet and the two solstices. That gives the deflection from the solstices. The sum or difference of the two deflections gives the actual deflection.}{ग्रहेणायनयोरल्पमन्तरं द्विघ्नमायनम्\Dn{}\\ वलनं स्यात् तयोर्योगविश्लेषात् पारमार्थिकम्\DDn{}’}
\Row{That is the rule for finding the deflection. This works because the deflection from the solstices on the circle of the Radius equals the declination at the complementary arc, and the deflection from geographical latitude equals the geographical latitude, so their sum or difference is roughly equal to the ecliptic zenith distance. When both corrections for the observer have been applied, a planet with longitude greater than the ascendant is not visible, and neither is one with longitude less than the descendant. A planet above the descendant and below the ascendant is in the visible half and so is visible.}{इति हि वलनानयनमुक्तम्\Dn{} व्यासार्धमण्डलगतायनवलनस्य कोट्यपक्रमसाम्यादाक्षस्य चाक्षसाम्यात् तद्योगस्य विश्लेषस्य वा प्रायेण दृक्क्षेपसाम्याच्च तदुपपद्यते\Dn{} एवं कृतदर्शनसंस्कारयुगले ग्रहे लग्नादधिके ग्रहो न दृश्यः, अस्तलग्नादूने च\Dn{} अस्तलग्नादूर्ध्वमुदयलग्नादधश्च ग्रहो दृश्यार्धगतत्वाद् दृश्य एव\DDn\,३६\DDn{}}
\ifSan\else\par\needspace{257pt}\fi
\HeadC{pL37}{37. What covers what}{Verse 37}{What covers what}{आर्या ३७}{ग्राह्यग्राहकौ}
\Row{Now he shows how an eclipse happens, which is why we have been talking about what is visible and what is not. First he explains what covers what in each eclipse, and then shows how the two eclipses differ:}{यदर्थमिह दृश्यादृश्यत्वमुक्तं तदेव ग्रहणं प्रदर्शयति\Dn{} तत्र द्वयोर्ग्रहणयोश्छाद्यछादकभावोपपत्तिप्रदर्शनपुरःसरं ग्रहणयोर्विशेषं प्रदर्शयति—}
\VerseA{\Lat{candro jalam arko 'gnir mṛd bhūcchāyāpi yā tamas tad dhi\\\relax chādayati śaśī sūryaṃ, śaśinaṃ mahatī ca bhūcchāyā}The Moon is water, the Sun is fire, the Earth is soil, and its shadow is that darkness. The Moon covers the Sun, and the great shadow of the Earth covers the Moon.}{चन्द्रो जलमर्कोऽग्निर्मृद्भूच्छायापि या तमस्तद्धि\Dn{}\\ छादयति शशी सूर्यं, शशिनं महती च भूच्छाया\DDn\,३७\DDn{}}
\Row{The Moon’s disk is made of water and the Sun’s disk consists of the element fire. The Moon shines only when the Sun’s light falls on its disk. So it makes sense that the Earth’s shadow is what seizes the Moon. Where the Earth blocks the Sun so that not the least part of the Sun’s disk can be seen, just that part of space is called the shadow of the Earth, because none of the Sun’s rays reach it. When the Moon enters it, those rays no longer reach the Moon either, and the loss of its light is the eclipse. This is well known from another treatise:}{इति\Dn{} चन्द्रबिम्बस्य जलमयत्वादर्कबिम्बस्य च तेजोधातुत्वात् तद्विम्बे तत्तेजःसंपर्कादेव तस्य प्रकाशमानत्वात् भूच्छायायाश्चन्द्रं प्रति ग्राहकत्वमुपपद्यते\Dn{} यत्र भूम्या तिरोहितत्वात् सूर्यबिम्बस्य कश्चिदंशोऽपि न दृश्यते\Dn{} तद्भाग एवान्तरिक्षे तद्रश्मिराहित्याद् भूच्छायेत्युच्यते इति तद्देशं प्रविष्टस्य चन्द्रस्यापि तद्रश्मिसम्पर्काभावाद् दीप्त्यभाव एव ग्रहणम्\Dn{} प्रसिद्धं चैतच्छास्त्रान्तरे—}
\VerseQ{The Sun is a ball of light. The planets and stars are balls of water. They are seen to shine because the Sun’s rays light them up.}{‘तेजसां गोलकः सूर्यो ग्रहर्क्षाण्यम्बुगोलकाः\Dn{}\\ प्रभावन्तो हि दृश्यन्ते सूर्यरश्मिविदीपिताः\DDn{}’}
\Row{\PrEn{L096}{96}\Mk{mL37.10}{685}{686}{0}{0}Since the Moon is below the Sun, it can cover the Sun even though it is mainly water. But by the reasoning worked out in the chapter on the reckoning of time, Venus too comes below the Sun when it goes retrograde. Why then should it not sometimes cover the Sun at conjunction, when it has no latitude? Because its disk is clear as crystal, we say. The Moon, though mainly water, has more of the earth element than is required for the mere blending of the five elements, and so it can cover the Sun. And in “the Earth is soil” he means only that soil predominates in it, since by saying “made of earth, water, fire, and air” he tells us that it is made of the five elements. So too “the Moon is water” and the rest mean only that water predominates, and so on.}{इति\Dn{} चन्द्रस्य सूर्यादधोगतत्वाज्जलांशप्राचुर्येऽपि सूर्यं प्रति छादकत्वमपि युज्यते\Dn{} तर्हि सितस्यापि कालक्रियापादसमुद्घाटितयुक्त्या वक्रसमये सूर्यादधोगतत्वात् तत्संयोगे विक्षेपाभावे कदाचित् सूर्यछादकत्वं कुतो न स्यात्\Dn{} \PrSa{L096}{96}स्फटिकवत् स्वच्छत्वात् तद्बिम्बस्येति ब्रूमः\Dn{} चन्द्रस्य जलप्राचुर्येऽपि पञ्चीकरणमात्रापेक्षितान्मृदंशस्याधिक्याच्छादकत्वं युज्यते\Dn{} मृद्भूरित्यत्रापि मृत्प्राचुर्यमेव भुवो विवक्षितं, मृज्जलशिखिवायुमय इति पाञ्चभौतिकत्वोक्तेः, एवं चन्द्रो जलमित्यादावपि जलप्राचुर्यमेव विवक्षितम्\Dn{}}
\Row{The word \emph{hi}, “as everyone knows,” shows that a shadow is darkness in ordinary experience. So it makes sense to say, “The Moon covers the Sun, and the great shadow of the Earth covers the Moon.” It is precisely because the Earth’s shadow, which covers the Moon, is larger than the Moon it covers that the visible part has blunt horns in a partial eclipse. At a solar eclipse, on the other hand, the two disks are usually about the same size, and that is why the horns are sharp. That is the difference between the two eclipses conveyed by the word “great.”}{छायायास्तमस्त्वं लोके प्रसिद्धमेवेति हिशब्देन द्योतितम्\Dn{} अत एतद्युज्यते— छादयति शशी सूर्यं, शशिनं महती च भूच्छाया इति\Dn{} भूच्छायायाश्छादिकायाश्छाद्याच्छशिनो महत्त्वादेव खण्डग्रहणे दृश्यभागस्य कुण्ठविषाणत्वमपि\Dn{} सूर्यग्रहणे तु प्रायेणोभयोः साम्यादेव तीक्ष्णविषाणत्वं चेति य उभयोर्ग्रहणयोः विशेषः, स महच्छब्देन द्योत्यते\DDn\,३७\DDn{}}
\ifSan\else\par\needspace{325pt}\fi
\HeadC{pL38}{38. The middle of an eclipse}{Verse 38}{The middle of an eclipse}{आर्या ३८}{ग्रहणमध्यम्}
\Row{The Sun and the Earth’s shadow have no latitude, so an eclipse is possible only when the Moon’s latitude too is zero or small. Eclipses thus happen only occasionally, since they depend on the new or full moon and on the node. Even then, because the Earth’s shadow is large, because parallax makes no difference to a lunar eclipse, and because a lunar eclipse is not confined to one place, there will be many lunar eclipses in a cycle and few solar eclipses. So he says:}{तत्र रविभूच्छाययोर्विक्षेपाभावात् चन्द्रस्यापि विक्षेपाभावेऽल्पत्व एव वा ग्रहणसम्भवः, एवं पर्वपातापेक्षया ग्रहणयोः कादाचित्कत्वम्\Dn{} तत्रापि भूच्छायाया महत्त्वात् चन्द्रग्रहणस्य लम्बनेन विशेषाभावात् क्वाचित्कत्वाभावाच्च तद्ग्रहणानि भूयांसि स्युः; विरलानि च भास्वद्ग्रहणानि युगे इत्याह—}
\VerseA{\Lat{sphuṭaśaśimāsānte 'rkaṃ pātāsanno yadā praviśatīnduḥ\\\relax bhūcchāyāṃ pakṣānte tadādhikonaṃ grahaṇamadhyam}When the Moon, close to a node, enters the Sun at the end of a true lunar month, or the shadow of the Earth at the end of the half month, the middle of the eclipse comes later or earlier.}{स्फुटशशिमासान्तेऽर्कं पातासन्नो यदा प्रविशतीन्दुः\Dn{}\\ भूच्छायां पक्षान्ते तदाधिकोनं ग्रहणमध्यम्\DDn\,३८\DDn{}}
\Row{\PrEn{L097}{97}\Mk{mL38.4}{687}{687}{0}{0}When the Moon, close to a node, enters the Sun at the end of a true lunar month, and when it enters the Earth’s shadow at the end of the half month, the middle of the solar or lunar eclipse, respectively, “comes later or earlier.” The middle of the eclipse shifts to a point after or before that time. The Sun’s eclipse shifts because of parallax in longitude, the Moon’s because of its latitude. Parallax grows to as much as 4 nāḍikās at the horizon, so if the new moon falls in the first or last watch of the day, the middle of the solar eclipse can even come at night. For the body that covers the Sun has gone very far off. And it does not happen everywhere, any more than the covering of the Sun by a cloud does. So too in the \emph{Sūryasiddhānta}:}{इति\Dn{} इन्दुः पातासन्नः स्फुटशशिमासान्ते यदार्कं प्रविशति, यदा स एव पक्षान्ते भूच्छायां प्रविशति तदा सूर्याचन्द्रमसोर्ग्रहणमध्यम् अधिकोनं तत ऊर्ध्वमधश्च चलति, ग्रहणमध्यम्\Dn{} सूर्यस्य लम्बनवशाच्चलनं, विक्षेपवशाच्चन्द्रस्य\Dn{} लम्बनस्य क्षितिजान्ते नाडिकाचतुष्कान्तं वृद्धेर्दिनाद्यान्त्ययामयोः पर्वणि सूर्यग्रहणमध्यं रात्रावेवापि स्यात्\Dn{} \PrSa{L097}{97}छादकस्यातिदूरगत्वात्\Dn{} तदपि न सार्वत्रिकं, यथा मेघच्छादनम्\Dn{} तथा च सूर्यसिद्धान्ते—}
\VerseQ{The Moon covers the Sun from below, like a cloud. \Src{\emph{Sūryasiddhānta} 4.9}}{‘छादको भास्करस्येन्दुरधस्ताद् घनवद् भवेत्\Dn{}’}
\Row{But how does latitude cause the middle of a lunar eclipse to shift from the end of the half month? That too will follow from the calculation of the bite at a given time.}{इति\Dn{} कथं पुनर्विक्षेपवशात् चन्द्रग्रहणमध्यस्य पक्षान्ताच्चलनम्\Dn{} तदपि इष्टग्रासेनैव सेत्स्यति\DDn\,३८\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL39}{39\9040\02340. The shadow of the Earth}{Verses 39–40}{The shadow of the Earth}{आर्याः ३९–४०}{भूच्छाया}
\Row{The parallax in longitude and the other things peculiar to a solar eclipse have already been shown. Now he shows the shadow of the Earth and the other things peculiar to a lunar eclipse:}{सूर्यग्रहणासाधारणलम्बनादिकं वस्तु पूर्वमेव प्रदर्शितम्\Dn{} अथ सोमग्रहणासाधारणं भूच्छायादिकं प्रदर्शयति—}
\VerseA{\Lat{bhūravivivaraṃ vibhajed bhūguṇitaṃ tu ravibhūviśeṣeṇa\\\relax chāyāyā dīrghatvaṃ labdhaṃ bhūgolaviṣkambhāt}Multiply the distance between the Earth and the Sun by the Earth and divide by the difference between the Sun and the Earth. What comes out is the length of the shadow, from the diameter of the Earth’s globe on.}{भूरविविवरं विभजेद् भूगुणितं तु रविभूविशेषेण\Dn{}\\ छायाया दीर्घत्वं लब्धं भूगोलविष्कम्भात्\DDn\,३९\DDn{}}
\VerseA{\Lat{chāyāgracandravivaraṃ bhūviṣkambheṇa tat samabhyastam\\\relax bhūcchāyayā vibhaktaṃ vidyāt tamasaḥ svaviṣkambham}Multiply the distance between the tip of the shadow and the Moon by the diameter of the Earth and divide by the shadow of the Earth. That is to be known as the diameter of the darkness.}{छायाग्रचन्द्रविवरं भूविष्कम्भेण तत् समभ्यस्तम्\Dn{}\\ भूच्छायया विभक्तं विद्यात् तमसः स्वविष्कम्भम्\DDn\,४०\DDn{}}
\Row{\Mk{mL39.5}{688}{690}{0}{0}“The distance between the Earth and the Sun” is the space between the solid center of the Earth’s disk and the solid center of the Sun’s disk. It is called the true hypotenuse in yojanas. “Multiply” it “by the Earth” and divide “by the difference between the Sun and the Earth.” That is, subtract the Earth’s disk diameter in yojanas, given as 1,050, from the Sun’s disk diameter in yojanas, given as 4,410, and divide by the remaining 3,300. The quotient is the length of the Earth’s shadow. Starting at the diameter of the Earth’s globe, the shadow tapers steadily until it narrows like the point of a needle and vanishes.}{इति\Dn{} भूरविविवरं भूबिम्बघनमध्यस्य रविबिम्बघनमध्यस्य च यदन्तरालम्\Dn{} यस्य स्फुटयोजनकर्णाख्या\Dn{} भूगुणितं तद् रविभूविशेषेण रविबिम्बस्य ‘घ्रिञे’ति प्रदर्शितस्य भूमेश्च ‘ञिले’ति प्रदर्शितस्य च बिम्बस्य योजनव्यासयोर्विशेषेण भूमियोजनव्यासं सूर्ययोजनव्यासाद् विशोध्य शिष्टेन शतत्रयाधिकसहस्रत्रयेण विभजेत्\Dn{} तत्र लब्धं भूच्छायाया दैर्घ्यं भूगोलविष्कम्भात् प्रभृति क्रमेण हीयमानपरिणाहम् एतावत्प्रदेशं गत्वा सूच्यग्रवदल्पीभूय शून्यतामियात्\Dn{}}
\Row{\PrEn{L098}{98}To show why, stretch two strings from the ends of the Sun’s diameter past the ends of the Earth’s diameter until they meet. Draw it in just this way on the ground. Here the perpendicular runs from the tip of the Earth’s shadow to the solid center of the Sun’s disk. The space between the strings narrows steadily along it, so use this rule of three: if a decrease, as base, equal to the difference between the Sun and the Earth gives a length equal to the Sun’s true hypotenuse in yojanas, what length does a decrease equal to the Earth’s diameter give? That gives the length of the center line of the Earth’s shadow. Or take the Earth’s radius as the gnomon. The distance between the Earth and the Sun is the difference between the gnomon and the base, and the radius of the Sun’s disk is the base. Then you get the length of the shadow by the rule beginning “Multiply the distance between the gnomon and the base by the gnomon.” Here, though, the calculation uses double these values, since it is quicker not to halve the diameter of the Earth and the difference between the Sun and the Earth.}{अस्योपपत्तिप्रदर्शनाय रविविष्कम्भात् प्रभृति भूविष्कम्भप्रापि सूत्रद्वयं तावत् प्रसारयेत्, यत्र तयोर्योगः स्यात्\Dn{} अथैवमेव भूमौ लिखेत्\Dn{} भूच्छायाग्रात् प्रभृति सूर्यबिम्बघनमध्यान्तमिह लम्बः\Dn{} तद्विवरस्य क्रमेण ह्रासात् तेन त्रैराशिकं— रविभूविशेषतुल्येन ह्रासेन भुजारूपेण रविस्फुटयोजनकर्णतुल्य आयामो लभ्यते, तदा भूव्यासतुल्येन ह्रासेन कियानायाम इति\Dn{} भूछायामध्यसूत्रस्य दैर्घ्यं लभ्यते\Dn{} \PrSa{L098}{98}अथवा भूव्यासार्धमिह शङ्कुः\Dn{} भूरविविवरं शङ्कुभुजाविवरं, रविबिम्बव्यासार्धं भुजा\Dn{} तत्र शङ्कुगुणमित्यादिना इह छायादैर्घ्यमानीयते\Dn{} किन्तु द्विगुणाभ्यामिह कर्म क्रियते, भूव्यासस्य रविभूविशेषस्य चार्धीकरणाभावे लाघवं स्यादिति\Dn{}}
\HeadD{Where the shadow really starts}
\Row{\Mk{mL39.19}{691}{692}{198}{198}But why does he say “from the diameter of the Earth’s globe on”? Since the Earth’s disk is smaller than the Sun’s, more than half of it is lit and less than half is in shadow. The string running along the rims of the Sun and the Earth only touches the Earth some arc away from the end of its diameter, on the shadow side. The point on the circumference where the string touches must be offset from the end of the diameter by the same angle as the hypotenuse line is slanted from the perpendicular. True. Multiply the Earth’s radius by half the difference between the Sun and the Earth. Divide by the square root of the sum of the squares of the Sun’s true hypotenuse in yojanas and half that difference of diameters. The string touches the Earth precisely at the tip of a Sine that long, measured from the diameter of the Earth’s globe. Double the arrow of that Sine and subtract it from the Earth’s radius. What is left equals the distance between the two strings where they touch the Earth’s rim. Even that does not change the result.}{ननु कथं भूगोलविष्कम्भादित्युक्तम्\Dn{} रविबिम्बाद् भूबिम्बस्याल्पत्वाद् दीप्यमानप्रदेशस्यार्धादाधिक्यात् भूछायाभागस्य न्यूनत्वाच्च भूविष्कम्भाग्राद् भूच्छायाभागे कियच्चिच्चापं विहायैव रविभूपरिधिगं सूत्रं स्पृशति\Dn{} लम्बसूत्राद्यावत् कर्णसूत्रस्य तिर्यक्त्वं विष्कम्भाग्रचापाद् एतत्स्पृष्टस्य चापस्यापि तावता तिर्यक्त्वेन भाव्यम्\Dn{} सत्यम्\Dn{} भूव्यासार्धं रविभूविशेषार्धेन हत्वा रविस्फुटयोजनकर्णतद्बिम्बविशेषार्धवर्गयोगपदेन हृत्वा यदाप्तं तावत्या अर्धज्याया अग्र एव भूगोलविष्कम्भात् स्पृशति\Dn{} ततस्तच्छरं द्विगुणं भूव्यासार्धाद् विशोध्य शिष्टेन तुल्यं सूत्रयोर्भूपरिधिस्पृग्विवरम्\Dn{} तेनापि न फलभेदः\Dn{}}
\Row{Working in the same way with the Sun’s radius gives just the Sine by which the point of contact of the string is offset from the Sun’s diameter. So the wish and the measure shrink in the same proportion, and the fruit does not change. Only the point from which the Earth’s shadow is measured changes. This length of shadow starts not at the Earth’s diameter but at the offset given by the Sine found here. So add that Sine to the length reckoned from the Earth’s half diameter. Then subtract the Moon’s true hypotenuse in yojanas from that length of shadow. What is left is “the distance between the tip of the shadow and the Moon.” “Multiply” that “by the diameter of the Earth and divide by the shadow of the Earth.” The result is “the diameter of the darkness.” That is, find the diameter of the darkness where the Moon’s orbit lies.}{सूर्यव्यासार्धादप्येवमानीतं यत् फलं तद् विष्कम्भादपि तावदर्ध एवैतत् सूत्रं स्पृशति\Dn{} तस्माद् इच्छाप्रमाणयोरेकरूपेणैव ह्रासान्न फलभेदः\Dn{} तस्या भूच्छायाया अवधेरेव भेदः\Dn{} न भूविष्कम्भात् प्रवृत्तमिदं छायादैर्घ्यम्, अत्रानीतार्धज्यान्तरात् प्रभृत्येव\Dn{} तस्मात् सार्धज्या भूव्यासार्धदैर्घ्ये क्षेप्या\Dn{} ततस्तस्मात् छायादैर्घ्यात् चन्द्रस्फुटयोजनकर्णं विशोध्य शिष्टं छायाग्रचन्द्रविवरम्\Dn{} तदेव भूविष्कम्भेण समभ्यस्य भूछायया विभक्तं तमसः स्वविष्कम्भो भवेत्\Dn{} चन्द्रकक्ष्याप्रदेशगतं तमोविष्कम्भं विद्यात्\Dn{}}
\Row{\PrEn{L099}{99}Here too the multiplier is the diameter less twice the arrow of the Sine obtained earlier. The divisor is just the unadjusted length of the Earth’s shadow. Not the length with that Sine added. I have shown this refinement only to bring out the reasoning. It is not a difference you can see for yourself in an eclipse. The discrepancy that comes from the different disk sizes given in different treatises is much greater than this. So this comes up only when examining the reasoning, not in actual practice. Here and there the authors of treatises leave out operations that make so little difference. People who know the reasons can find them for themselves. Find the diameter of the shadow in minutes just as you do for the Moon.}{अत्रापि पूर्वलब्धज्याशरद्वयोनेनैव विष्कम्भेण गुणनं कार्यम्\Dn{} केवलयैव भूच्छायया हरणञ्च\Dn{} न पुनस्तदर्धज्यायुक्तया\Dn{} युक्तिप्रथनार्थमेवायं विशेषः प्रदर्शितः\Dn{} न पुनरयं विशेषो ग्रहणे प्रत्यक्षत उपलभ्यः\Dn{} शास्त्रेषु नानोच्यमानबिम्बपरिमाणभेदाज्जायमानो भेद इतोऽपि सुमहान्\Dn{} तस्माद् युक्तिनिरूपणदशायामेवेयं कथा, न पुनर्व्यवहारकाले\Dn{} \PrSa{L099}{99}ईदृशमल्पफलं कर्म तत्र तत्र तन्त्रकारैरप्रदर्शितं युक्तिविद्भिरुपलभ्यम्\Dn{} अस्यापि लिप्ताव्यासानयनं चन्द्रवदेव\DDn{} ३९— ४०\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL40}{41. Half the duration}{Verse 41}{Half the duration}{आर्या ४१}{स्थित्यर्धम्}
\Row{Now he shows how to find half the duration from the sizes of the one that is covered and the one that covers it, and from the distance between them:}{अथ छाद्यच्छादकमानाभ्यां तद्विवरेण च स्थित्यर्धानयनं प्रदर्श्यते—}
\VerseA{\Lat{tacchaśisamparkārdhakṛteḥ śaśivikṣepavargitam apohya\\\relax sthityardhaṃ tanmūlaṃ jñeyaṃ candrārkadinabhogād}From the square of half the sum of this and the Moon subtract the square of the Moon’s latitude. The root of that is half the duration, to be known by the daily motions of the Moon and the Sun.}{तच्छशिसम्पर्कार्धकृतेः शशिविक्षेपवर्गितमपोह्य\Dn{}\\ स्थित्यर्धं तन्मूलं ज्ञेयं चन्द्रार्कदिनभोगाद्\DDn\,४१\DDn{}}
\Row{\Mk{mL40.3}{0}{0}{199}{199}Take “half the sum of this and the Moon,” in minutes, square it, and subtract the square of the Moon’s latitude. The root of what is left is “half the duration.” That is the distance for half the duration. The corresponding time is then to be found by “the daily motions of the Moon and the Sun.” Here is the rule of three: if the difference between the daily motions gives 60 nāḍikās, how many does this distance for half the duration give?}{इति\Dn{} तच्छशिसम्पर्कार्धस्य लिप्तात्मकस्य कृतेः शशिविक्षेपवर्गितमपोह्य यच्छिष्टं तन्मूलं स्थित्यर्धं ज्ञेयम्\Dn{} तत् स्थित्यर्धक्षेत्रम्\Dn{} तस्य कालः पुनश्चन्द्रार्कदिनभोगाभ्यां ज्ञेयः\Dn{} अत्रेदं त्रैराशिकं— यदि दिनगत्यन्तरेण षष्टिर्नाड्यो लभ्यन्ते तदानेन स्थित्यर्धक्षेत्रेण कियत्य इति\Dn{}}
\Row{For the half durations at the touch and the release, it is the Moon’s latitude at each of those times that you square and subtract from the square of half the sum of the diameters. This follows directly from the rule he will give for the bite at a chosen time.}{स्पर्शमोक्षस्थित्यर्धयोः स्वस्वकालशशिविक्षेप एव वर्गीकृत्य सम्पर्कार्धवर्गाच्छोध्यः\Dn{} एतच्चेष्टकालग्रासेन वक्ष्यमाणेनैव सिद्धम्\DDn\,४१\DDn{}}
\ifSan\else\par\needspace{224pt}\fi
\HeadC{pL41}{42. Half the totality}{Verse 42}{Half the totality}{आर्या ४२}{विमर्दार्धम्}
\Row{\Mk{mL41.1}{693}{693}{0}{0}Now he tells us how to find the times of closing and opening:}{अथ निमीलनोन्मीलनकालज्ञानार्थमाह—}
\VerseA{\Lat{candravyāsārdhonasya vargitaṃ yat tamomayārdhasya\\\relax vikṣepakṛtivihīnaṃ tasmān mūlaṃ vimardārdham}Take half of the darkness less the radius of the Moon, square it, subtract the square of the latitude, and take the root. That is half the totality.}{चन्द्रव्यासार्धोनस्य वर्गितं यत् तमोमयार्धस्य\Dn{}\\ विक्षेपकृतिविहीनं तस्मान्मूलं विमर्दार्धम्\DDn\,४२\DDn{}}
\Row{Square “half of the darkness less the radius of the Moon,” subtract the square of the latitude, and take the root. That gives “half the totality” as well. This too is to be found from the daily motions of the Moon and the Sun. Multiply the result by 60 and divide by the difference between their motions to get half the totality.}{इति\Dn{} चन्द्रव्यासार्धोनस्य तमोमयार्धस्य यद् वर्गितं विक्षेपकृतिविहीनं तस्मान्मूलं विमर्दार्धमपि ज्ञेयम्\Dn{} तच्च चन्द्रार्कदिनभोगादेव\Dn{} तच्च षष्टिघ्नं गत्यन्तरहृतं विमर्दार्धम्\Dn{}}
\Row{The half duration you get at first is the same for the touch and the release, and the half totality is the same for the closing and the opening. They differ only when you work them out from the latitude at each of the respective times. So for each pair, subtract one from the time of the greatest bite and add the other to it. That gives the touch and the release, and the closing and the opening.}{स्थित्यर्धं विमर्दार्धमपि प्रथममास्थितं स्पर्शमोक्षयोर्निमीलनोन्मीलनयोः साधारणमेव\Dn{} पुनः स्वस्वकालविक्षेपानीतयोरेव भेदः\Dn{} एवं स्थित्यर्धद्वयं विमर्दार्धद्वयं च परमग्रासकालाच्छोध्यं योज्यं च\Dn{} तदा स्पर्शमोक्षौ निमीलनोन्मीलने च स्याताम्\Dn{}}
\Row{\PrEn{L100}{100}\Mk{mL41.11}{694}{694}{0}{0}But how can the time of the Moon’s greatest bite shift from the end of the half month? Surely the bite is smaller on either side of it. Suppose half the sum of the diameters is 60. Going toward the node, the latitude would decrease by half a minute in half a nāḍikā. The difference in motions in that time is 6 minutes, and its square is less than the sum of the diameters. So taking the root after adding that square gives an increase of less than half a minute. The decrease due to the falling latitude is therefore greater than the increase due to the distance for half the duration. Since the disks are closer together then, that is precisely when the bite is greatest. So the greatest bite can occur on the first lunar day or on the full-moon day. This too follows from the rule for the bite at a chosen time.}{कथं पुनश्शशाङ्कस्य परमग्रासकालः पक्षान्ताच्चलति; तत्पार्श्वभेदादल्पग्रास एव\Dn{} \PrSa{L100}{100}तत्र सम्पर्कार्धस्य षष्टिसङ्ख्यत्वे पातभागे घटिकार्धेन विक्षेपस्य लिप्तार्धन्यूनत्वं स्यात्\Dn{} तद्गत्यन्तरस्य लिप्ताषट्कत्वात् तद्वर्गस्य सम्पर्कादल्पत्वात् तद्वर्गसंयोगमूलेन लिप्तार्धादल्पमेवाधिक्यम्\Dn{} ततस्तत्र स्थित्यर्धक्षेत्रवशाज्जायमानादाधिक्याद् विक्षेपह्रासवशाज्जायमानस्याल्पत्वस्याधिक्यम्\Dn{} तस्मात् तदानीं बिम्बान्तरस्य न्यूनत्वात् तदैव परमो ग्रासः\Dn{} एवं प्रतिपदि राकायां वा परमग्रासः सम्भवति तदपीष्टग्रासेनैव सिद्धम्\DDn\,४२\DDn{}}
\ifSan\else\par\needspace{240pt}\fi
\HeadC{pL42}{43. What stays bright}{Verse 43}{What stays bright}{आर्या ४३}{ग्रासशेषः}
\Row{Suppose the eclipse is not total. How much of the diameter of the Moon’s disk is visible at the end of the half month? To show this, he says:}{समस्तग्रहणाभावे पर्वान्तचन्द्रमण्डलव्यासे कियान् प्रदेशो दृश्य इत्येतत्प्रदर्शयितुमाह—}
\VerseA{\Lat{tamaso viṣkambhārdhaṃ śaśiviṣkambhārdhavarjitam apohya\\\relax vikṣepād yac cheṣaṃ na gṛhyate tac chaśāṅkasya}Subtract the radius of the Moon from the radius of the darkness, and this from the latitude. What is left is the part of the Moon that is not seized.}{तमसो विष्कम्भार्धं शशिविष्कम्भार्धवर्जितमपोह्य\Dn{}\\ विक्षेपाद्यच्छेषं न गृह्यते तच्छशाङ्कस्य\DDn\,४३\DDn{}}
\Row{The distance between the center of the Earth’s shadow and the center of the Moon’s disk at the end of the half month is the latitude at that moment. If the latitude is zero then, the Moon’s center is right at the center of the darkness. Then the bite is total, because the radius of the darkness is the greater of the two. All the way around the Moon’s rim, the rim of the Earth’s shadow stands off by just the difference between the two radii. The Sun’s rays are therefore far away, and that is why he will describe the particular color of the seized disk of the Moon by saying that “in the middle of the darkness it is a dark copper red.”}{इति\Dn{} भूच्छायामध्यस्य चन्द्रबिम्बमध्यस्य च यत् पर्वान्तकाले विवरं स एव तदानीं विक्षेपः\Dn{} पर्वान्ते विक्षेपस्य शून्यत्वे तमोमद्ध्यं एव शशिमध्यमपि\Dn{} तदानीं समस्तग्रासश्च स्यात्\Dn{} तमसो विष्कम्भार्धस्य आधिक्यात्\Dn{} तच्चन्द्रपरिधेः समन्तत उभयोर्व्यासार्धान्तरप्रदेश एव भूच्छायापरिधिः\Dn{} अत एवार्करश्मिविप्रकर्षात् ग्रस्तस्य चन्द्रबिम्बस्य वर्णविशेषं वक्ष्यति ‘स कृष्णताम्रस्तमोमध्ये’ इति\Dn{}}
\Row{\PrEn{L101}{101}But suppose that at full moon the latitude equals the difference between the radii. Then the center of the Moon’s disk stands just that far from the center of the Earth’s shadow. Extend a string along the latitude line. The Moon’s rim is one lunar radius from its center, and a length of the shadow’s radius equal to the latitude lies below that center. So the shadow’s rim meets the Moon’s rim. Even then the bite is total. If the latitude exceeds that difference, a length of the Moon’s radius equal to the excess lies outside the Earth’s shadow. So that part is visible. This is the figure he is showing when he says, “Subtract the radius of the Moon from the radius of the darkness, and this from the latitude. What is left is the part of the Moon that is not seized.”}{यस्मिन् पर्वणि पुनरुभयोर्व्यासार्धान्तरतुल्यो विक्षेपः तदा भूच्छायामध्यात् तावद्विप्रकर्षे चन्द्रबिम्बमध्यम्\Dn{} ततो विक्षेपसूत्रमार्गेण सूत्रे प्रसार्यमाणे चन्द्रबिम्बमध्यात् स्वपरिधेः स्वव्यासार्धान्तरितत्वाद् भूच्छायाव्यासार्धस्यापि विक्षेपतुल्यस्य खण्डस्याधोगतत्वात् तत्परिधेरपि चन्द्रबिम्बपरिधौ संयोगः स्यात्\Dn{} तेन तदानीमपि समस्तग्रासः स्यात्\Dn{} विक्षेपस्य तत आधिक्ये यावदाधिक्यं स्यात् चन्द्रव्यासार्धस्य, तावान् प्रदेशो भूच्छायाया बहिर्गतः स्यात्\Dn{} \PrSa{L101}{101}अतः स प्रदेशो दृश्यः\Dn{} इत्येतत्क्षेत्रप्रदर्शनाय ‘तमसो विष्कम्भार्धं शशिविष्कम्भार्धवर्जितमपोह्य विक्षेपाद् यच्छिष्टं न गृह्यते तच्छशाङ्कस्य’ इत्युक्तम्\Dn{}}
\Row{In working out the reasoning, think of “half the sum of the diameters” in the same way, as the two radii put together. For when the latitude equals the sum of the radii, the two rims meet. The circles overlap only when the latitude is smaller than that. If it is greater, there is no eclipse, precisely because each circle lies outside the other. Even when the latitude is smaller, how do you know when the rims meet, before and after? You can tell just from the upright to the latitude in the circle whose radius is half the sum of the diameters. When the east–west distance between the two is equal to that upright, the straight-line distance between the centers of their disks is equal to its hypotenuse. That is why he says to subtract the square of the latitude from the square of the hypotenuse, which equals half the sum of the diameters. The root of what is left is the distance for half the duration.}{एवं सम्पर्कार्धमपि तद्व्यासार्धैक्यमिति युक्तिनिरूपणे कल्प्यम्\Dn{} यत उभयोर्व्यासार्धयोगसाम्ये विक्षेपस्योभयोः परिधिसंयोगः स्यात्\Dn{} ततो विक्षेपस्याल्पत्व एव वृत्तयोः संश्लेषः स्यात्\Dn{} आधिक्ये उभयोर्मिथो बहिर्गतत्वादेव ग्रहणाभावः\Dn{} विक्षेपस्याल्पत्वेऽपि प्राक् पश्चाच्च कदा परिधिसंयोग इत्येतत् सम्पर्कार्धवृत्तगतया क्षेपकोट्यैव ज्ञायते\Dn{} यदा क्षेपकोटितुल्यं पूर्वापरविवरमुभयोः स्यात् , तदा बिम्बमध्ययोर्ऋजुतया विवरं तत्कर्णतुल्यं स्यात्\Dn{} अत एव सम्पर्कार्धतुल्यस्य कर्णस्य वर्गात् क्षेपवर्गं विशोध्य शिष्टस्य मूलं स्थित्यर्धक्षेत्रं ज्ञेयमित्युक्तम्\DDn\,४३\DDn{}}
\ifSan\else\par\needspace{242pt}\fi
\HeadC{pL43}{44. The bite at a given moment}{Verse 44}{The bite at a given moment}{आर्या ४४}{इष्टग्रासः}
\Row{With the very same proof he shows how to find the bite at a chosen time:}{अनयैवोपपत्त्येष्टग्रासानयनमपि प्रदर्शयति—}
\VerseA{\Lat{vikṣepavargasahitāt sthityardhād iṣṭavarjitān mūlam\\\relax samparkārdhāc chodhyaṃ śeṣas tātkāliko grāsaḥ}Subtract what you want from half the duration, square it, add the square of the latitude, and take the root. Subtract this from half the sum of the diameters. What is left is the bite at that moment.}{विक्षेपवर्गसहितात् स्थित्यर्धादिष्टवर्जितान्मूलम्\Dn{}\\ सम्पर्कार्धाच्छोध्यं शेषस्तात्कालिको ग्रासः\DDn\,४४\DDn{}}
\Row{\Mk{mL43.3}{695}{695}{0}{0}He says to “subtract what you want from half the duration.” And what else does he say about it? “Add the square of the latitude.” Only a square can be added to a square, so by implication he is speaking of its square. “Half the duration” with “what you want” subtracted is the east–west distance at the chosen time. That equals the difference between the true positions.}{इति\Dn{} स्थित्यर्धादिष्टवर्जितात्, पुनरपि किं विशिष्टात् विक्षेपवर्गसहितात्\Dn{} वर्ग एव वर्गो योज्य इति लक्षणया तद्वर्ग एवोच्यते\Dn{} इष्टवर्जितं स्थित्यर्धमपीष्टकालपूर्वापरविवरम्\Dn{} तच्च स्फुटान्तरतुल्यम्\Dn{}}
\Row{So take the difference, at the time you want, between the Sun with 6 signs added and the true Moon. Add the square of the latitude to the square of that difference and take the root. That is the distance between the centers of the two disks at that time. When the distance between the centers equals half the sum of the diameters, their rims meet. So subtract that distance from half the sum of the diameters. The remainder is how far the Moon’s disk has entered the Earth’s shadow, and that is the bite at the chosen time. That is how you tell the part that is seized from the part that is visible at that time.}{तस्माद् इष्टकाले षड्भयुक्तार्कस्य चन्द्रस्फुटस्य च यद् विवरं विक्षेपवर्गसहितात् तद्वर्गाद्यन्मूलं तदिष्टकाले द्वयोर्बिम्बकेन्द्रान्तरं स्यात्\Dn{} यतो बिम्बान्तरे सम्पर्कार्धतुल्ये तयोः परिधिसंयोगः तत एव बिम्बान्तरे सम्पर्कार्धात् त्यक्ते शिष्टं यत् चन्द्रबिम्बस्य, तावान् प्रदेशो भूच्छायायां प्रविष्टः स्यादिति तत्तुल्य एवेष्टकाले ग्रासः\Dn{} एवं तत्काले ग्रस्तस्य दृश्यभागस्य च विभागः\Dn{}}
\Row{\PrEn{L102}{102}\Mk{mL43.11}{696}{696}{0}{0}But how do you make that division over the whole disk? That is shown in the rule beginning “Subtract the bite.” Now for the shift of the middle of the lunar eclipse from the end of the half month. The Moon and the Earth’s shadow are closest only when the arcs they have traversed are equal on the circle midway between the inclined circle and the ecliptic. That is exactly when the eclipse is at its middle. When the true positions agree, however, all that is equal are the arcs traversed on the circle of the latitude upright and on the ecliptic. I put it this way in the \emph{Grahaṇanirṇaya}:}{कथं पुनः सकलेऽपि बिम्बे इत्येतद् ‘ग्रासोन’ सूत्रे प्रदर्शितमिति शशिग्रहणमध्यस्य पक्षान्ताच्चलनम्\Dn{} शशितमसोः परमासत्तिर्विक्षेपापक्रममण्डलयोः मध्यवृत्तभुक्तिसाम्य एव हि स्यात्\Dn{} \PrSa{L102}{102}तदैव ग्रहणमध्यं च\Dn{} स्फुटसाम्ये तु विक्षेपकोटिमण्डलापक्रममण्डलयोः भुक्तभागसाम्यमेव स्यात्\Dn{} तदुक्तं मया ग्रहणनिर्णये—}
\VerseQ{\Mk{mL43.16}{697}{697}{0}{0}Multiply the base Sine of the Sun less the node by the Cosine of the greatest latitude and divide by the Cosine of the corresponding latitude. Add the square of that latitude to the square of the result.}{‘परमक्षेपकोटिघ्नः पातोनार्कभुजागुणः\Dn{}\\ स्वेष्टविक्षेपकोट्याप्तः तत्क्षेपकृतियोगतः\DDn{}}
\VerseQ{Take the root and turn it into its arc. Multiply the difference between this arc and the base arc of the Sun less the node by 60 and divide by the difference between the motions. The result is to be added}{पदं यच्चापितं यच्च पातोनार्कभुजाधनुः\Dn{}\\ तद्विशेषं हतं षष्ट्या गत्यन्तरहृतं क्षिपेत्\DDn{}}
\VerseQ{\Mk{mL43.18}{0}{0}{200}{200}to the time of new or full moon when the latitude is in an even quadrant, and subtracted when it is in an odd quadrant. Corrected this way, the time of new or full moon is true for an eclipse of the Sun or Moon. \Src{\emph{Siddhāntadarpaṇa}}}{पर्वान्ते युक्पदे क्षेपे शोधयेद् विषमे पदे\Dn{}\\ एवं कृतोऽपि पर्वान्तः सूर्येन्द्वोर्ग्रहणे स्फुटम्\DDn{}’}
\Row{This follows from the principle of the distance between circles. The same way of finding half the duration and the rest applies to the Sun as well. In that case, though, it is all entangled with parallax in latitude and the like. To show the reasoning for half the duration on its own, he shows it for the lunar eclipse, where there is no parallax in longitude and the like. That is why Bhāskara too puts the lunar eclipse first in the \emph{Laghubhāskarīya}.}{इति\Dn{} अस्य युक्तिः मण्डलान्तरालन्यायेन सिद्ध्यति\Dn{} स्थित्यर्धाद्यानयनं सूर्यस्यापि समानम्\Dn{} तत्र नत्यादिसङ्कीर्णत्वात् स्थित्यर्धयुक्तिमात्रं पृथगुपादाय प्रदर्शयितुं लम्बनादिरहिते शशिग्रहणे तद्युक्तिः प्रदर्शिता\Dn{} अत एव भास्करेणापि लघुभास्करीये सोमग्रहणं प्रथमं प्रदर्शितम्\DDn\,४४\DDn{}}
\ifSan\else\par\needspace{275pt}\fi
\HeadC{pL44}{45. The deflection}{Verse 45}{The deflection}{आर्या ४५}{वलनम्}
\Row{Now he shows how to find the deflection, which is common to the two eclipses. Like the correction for the observer, it is of two kinds. He starts with the one from geographical latitude:}{अथोभयोः समानं दिग्वलनं प्रदर्शयितुमाह\Dn{} तच्च द्विविधं दर्शनसंस्कारवत्\Dn{} तत्राक्षं प्रथमं दर्शयति—}
\VerseA{\Lat{madhyāhnāt kramaguṇito 'kṣo dakṣiṇato 'rdhavistarahṛto dik\\\relax sthityardhāc cārkendvos trirāśisahitāyanāt sparśe}\Mk{mL44.4}{698}{698}{0}{0}The latitude, multiplied by the Sine counted from noon and divided by half the diameter, is the direction, from the south. And at the touch, with half the duration, there is that of the Sun and the Moon, from the solstice with three signs added.}{मध्याह्नात् क्रमगुणितोऽक्षो दक्षिणतोऽर्धविस्तरहृतो दिक्\Dn{}\\ स्थित्यर्धाच्चार्केन्द्वोस्त्रिराशिसहितायनात् स्पर्शे\DDn\,४५\DDn{}}
\Row{\PrEn{L103}{103}At a place on the equator, a planet at a solstice has no deflection of direction at any time. Here, though, it vanishes only at noon. The reason is best shown on the equator itself, since the equator too is one of the day circles. It is only for places on the equator that the day circles run due east and west. North of there, the upper part tilts down to the south. The lower part rises to the north. The geographical latitude measures how far they slant away from the up–down direction. Their extent up and down is measured by the colatitude. Take a length equal to the radius on the diameter line. That is the hypotenuse, and its upright is just the colatitude. Its base is just the geographical latitude. The points where the day circles meet the six o’clock circle correspond to the equinoxes, since the slant is greatest there. The points where they meet the meridian correspond to the solstices, since the circumference there runs due east and west and there is no deflection.}{इति\Dn{} निरक्षदेशेऽयनान्तस्थस्य ग्रहस्य दिग्वलनं कदाचिदपि न स्यात्\Dn{} इह तु मध्याह्न एव तदभावः\Dn{} तद्युक्तिः घटिकामण्डल एव प्रदर्श्या स्वाहोरात्रान्तर्भावात् तस्यापि\Dn{} निरक्षदेश एव हि स्वाहोरात्रवृत्तानि पूर्वापरायतानि\Dn{} तत उत्तरतस्तूर्ध्वभागो दक्षिणत एवावनतः\Dn{} अधोभागस्तूत्तरत एवोन्नतः, तेषामधऊर्ध्वदिगपेक्षया तिर्यक्त्वमक्षेण परिछिद्यते\Dn{} अधऊर्ध्वायतत्वं च लम्बकेन\Dn{} तद्व्याससूत्रे व्यासार्धतुल्यप्रदेशस्य कर्णात्मकस्य लम्बकतुल्यैव कोटिः\Dn{} अक्षतुल्यैव भुजा\Dn{} \PrSa{L103}{103}तेषामुन्मण्डलस्पृष्टावयवा एव विषुवत्स्थानीयाः, तत्र तिर्यक्त्वस्याधिक्याद् दक्षिणोत्तरमण्डलस्पृष्टा एवायनस्थानीयाः तत्परिधिभागस्य समपूर्वापरत्वात् दिग्वलनाभावात्\Dn{}}
\Row{First suppose the Sun rises at the crossing of the equator and the six o’clock circle. For observers on the equator, the point at the side of the Sun is exactly where the six o’clock circle, passing from the center of the Sun’s globe, breaks through its surface. The two points on its surface that the equator touches are the upper and lower points. At a place with geographical latitude, then, the direction lines turn and run at a slant. That is what we mean here by the deflection from geographical latitude. At sunrise, on a circle of the full radius, it equals the arc of the geographical latitude. For at a place with geographical latitude, the north and south tips of the diameter of the six o’clock circle stand a geographical latitude away from the horizon. So the deflection at the north and south sides of the disk is just as much as the geographical latitude. In the up and down directions too, the equator stands off from the prime vertical by just as much as the geographical latitude. Thus at rising the deflection is exactly the arc of the geographical latitude. From the deflection on the circle of full radius, then, you can find the deflection on the planet’s disk by the rule of three. At noon, on the other hand, there is no deflection of the planet, because the day circles run due east and west where they meet the meridian.}{तत्र तावद्घटिकोन्मण्डलसम्पाते रवावुद्यति निरक्षदेशस्थानां तद्घनमध्यात् तत्पृष्ठे यत्रोन्मण्डलमुद्भिद्य विनिर्गच्छति, स एव पार्श्वदेशः\Dn{} यत्र तत्पृष्ठे घटिकामण्डलं स्पृशति तत्प्रदेशावूर्ध्वोधोगतौ\Dn{} ततो यत् साक्षदेशे दिग्वलनं दिक्सूत्राणां तिर्यग्गमनं तदिहाक्षदिग्वलनम्\Dn{} तच्चोदये व्यासार्धमण्डलेऽक्षचापतुल्यम्\Dn{} यतः साक्षदेशे उन्मण्डलदक्षिणोत्तरव्यासाग्रयोः क्षितिजादक्षतुल्यो विप्रकर्षः, ततो बिम्बस्य दक्षिणोत्तरयोरक्षतुल्यमेव दिग्वलनम्\Dn{} अधऊर्ध्वदिशोश्च सममण्डलाद् घटिकामण्डलस्य विप्रकर्षोऽक्षतुल्य एव\Dn{} एवमुदयेऽक्षचापतुल्यमेव दिग्वलनम्\Dn{} तस्माद् व्यासार्धमण्डलवलनाद् ग्रहबिम्बदिग्वलनमपि त्रैराशिकसिद्धम्\Dn{} मध्याह्ने पुनः ग्रहस्य दिग्वलनं न स्यात्; स्वाहोरात्रमण्डलानां दक्षिणोत्तरस्पृष्टभागस्य समपूर्वापरत्वात्\Dn{}}
\HeadD{How to measure the deflection}
\Row{Now when the time from noon is 5 nāḍikās, the center of the Sun’s globe is \Fr{1}{12} of the way around the equator to the east of its cross with the meridian. At that moment the circle of full radius centered on that point meets the equator a quarter of its circumference away, both to the east and to the west. So that circle meets the equator \Fr{1}{12} of the way around above its western cross and \Fr{1}{12} of the way around below its eastern cross. The distance of those two points on the equator from the prime vertical is half the geographical latitude. For at its midpoint, where the equator is a radius up from the horizon, the distance is equal to the Sine of the geographical latitude. The rule of three asks: what distance from the prime vertical do you get for the Sine of the equator’s rise, which is the Sine of one sign? It works just like declination. Since the Sine of one sign is half the Radius, the deflection there is exactly half the Sine of the geographical latitude.}{यदा पुनः पञ्चघटिकातुल्यो नतकालः, तदा घटिकामण्डलदक्षिणोत्तरस्वस्तिकात् प्राग्भागे घटिकामण्डलद्वादशांशे रविबिम्बघनमध्यं स्यात्\Dn{} तदानीं तन्मध्यं व्यासार्धमण्डलं, ततः प्राक् पश्चाच्च घटिकामण्डलपरिधिपादांशे स्पृशति\Dn{} तदा घटिकामण्डलापरस्वस्तिकादूर्ध्वं तद् द्वादशांशे तद्व्यासार्धमण्डलं स्पृशति\Dn{} पूर्वस्वस्तिकादधश्च द्वादशांशे घटिकामण्डलतत्प्रदेशयोः सममण्डलाद् विप्रकर्षोऽक्षार्धतुल्यः\Dn{} यतः क्षितिजप्रदेशात् प्रभृति व्यासार्धतुल्ये स्वमध्येऽक्षज्यातुल्यो विप्रकर्षः, घटिकामण्डलोन्नतज्यया एकराशिज्यया सममण्डलाद्विप्रकर्षः कियान् लभ्यते इति तत्र त्रैराशिकम्\Dn{} तच्च अपक्रमवदेव\Dn{} तस्माद् एकराशिज्यायास्त्रिज्यार्धतुल्यत्वाद् अक्षज्यार्धमेव तत्र वलनम्\Dn{}}
\Row{\PrEn{L104}{104}\Mk{mL44.32}{699}{699}{0}{0}So at 5 nāḍikās from noon it is the ordinary Sine, the Sine of one sign, that you use to find the deflection. Not the Versed Sine of one sign. So here too the word \emph{utkrama} is used just because the reckoning runs upward. It does not mean the Versed Sine. If you have seen for yourself how a Sine and its arc go together, this is perfectly clear from the principle of Sine differences too:}{तस्मात् पञ्चघटिके नतकाले तत्क्रमज्ययैव एकराशिज्याया वलनमानेयम्\Dn{} न पुनरेकराश्युत्क्रमज्यया\Dn{} तस्माद् अत्राप्युत्क्रमशब्द ऊर्ध्वतः प्रवृत्तत्वादेव वर्तते\Dn{} \PrSa{L104}{104}न पुनस्तेनोत्क्रमज्या विवक्ष्यते\Dn{} साक्षात्कृतज्याचापसम्बन्धानां विशदमेवैतद् ज्याखण्डन्यायसाम्यादपि—}
\VerseQ{Take a circle running due east and west through the center of the Sun as it stands on the equator. Its distance from the prime vertical is the same all the way around.}{‘समपूर्वापरं वृत्तं घटिकास्थार्कमध्यगम्\Dn{}\\ सममण्डलतस्तस्य विवरं सर्वगं समम्\DDn{}}
\VerseQ{The distance between the two at the Sun’s rim is the deflection from geographical latitude. In the Sine-difference figure, take half the Sun’s apparent diameter from the horizon as the hypotenuse; the base is the one from the geographical latitude.}{अक्षजं वलनं भानोः परिधौ विवरं तयोः\Dn{}\\ ज्याखण्डे क्षितिजाद्भानोः मानार्धे श्रवणेऽक्षदोः\DDn{}}
\VerseQ{On the circle of half the sum of the diameters, the corresponding part of the base from geographical latitude differs according to how you draw it. The Sine of the arc multiplied by the upright at the middle and divided by the Radius gives the Sine difference.}{सम्पर्कार्धेऽक्षदोःखण्डो नाना तल्लेखनानुगम्\Dn{}\\ धनुर्ज्या मध्यकोटिघ्ना त्रिज्याप्ता गुणखण्डकः\DDn{}}
\VerseQ{\Mk{mL44.40}{700}{700}{0}{0}Multiply that by the geographical latitude and divide by the Radius. This gives the result on the circle whose radius is the Sine of the arc. So take the Sine for the breaths from noon, from the table beginning at 225, multiply by the geographical latitude, and divide by the Radius.}{अक्षघ्नस्त्रिज्यया भक्तो धनुर्ज्यावृत्तजं हि तत्\Dn{}\\ तस्मान्नतासु मख्यादि ज्याक्षघ्ना त्रिज्यया हृता\DDn{}}
\VerseQ{\Mk{mL44.41}{0}{0}{201}{201}That result is for the circle of the Radius. Find it on the circle you want by proportion. Take the product of the Sine of the time from noon and the Sine of the geographical latitude, divide by the Radius, and take the arc of the result.}{त्रिज्यामण्डलजं तद्धि ज्ञेयमिष्टेऽनुपाततः\Dn{}\\ नतज्याक्षज्ययोर्घातः त्रिज्याप्तस्तस्य कार्मुकम्\DDn{}}
\VerseQ{That is what the \emph{Sūryasiddhānta} says, and the arc there is on the circle of the Radius. Think of the deflection from the solstices in just the same way, as the distance between the day circle and the ecliptic,}{इत्युक्तं सूर्यसिद्धान्ते त्रिज्यावृत्ते हि तद्धनुः\Dn{}\\ एवमेवायनं चिन्त्यं द्युज्यापक्रमवृत्तयोः\DDn{}}
\VerseQ{taken on the Sun’s circle, or, for the Moon too, on the circle of half the sum of the diameters. There it is the declination of the segment of the base, and its arc gives the minutes of deflection.}{विवरं भास्वतो वृत्ते मानैक्यार्धे शशिन्यपि\Dn{}\\ दोःखण्डापक्रमस्तत्र तच्चापवलने कलाः\DDn{}}
\VerseQ{So Bhāskara took the word \emph{utkrama} in a different sense in the two deflections, just as he did in the correction for the observer from the solstices.}{तस्मादुत्क्रमशब्दार्थं भास्करो वलनद्वये\Dn{}\\ तथैवायनदृक्कर्मण्यन्यथा प्रत्यपद्यत\DDn{}’}
\HeadD{Which way the deflection turns}
\Row{\PrEn{L105}{105}At the top of the disk, the deflection from geographical latitude is toward the south. That is because the geographical latitude always lies to the south. For the direction of the deflection from the solstices, he says “at the touch” and “from the solstice.” Since it is the Moon that is under discussion, at its touch the deflection from the solstices is north if the planet is on its northward course. On the southward course it is south. This is for the eastern half of the disk. For the Moon is seen to touch with its eastern half. Moving faster itself, it enters the western side of the Earth’s shadow with the eastern side of its own disk. So in both cases, on the eastern half, the direction agrees with the course. That is precisely why it is reversed on the western half. That gives the direction of the deflection from the solstices. For the deflection from geographical latitude too, the direction on the eastern half is north.}{इति\Dn{} अक्षवलनस्य बिम्बोर्ध्वभागे दक्षिणतो दिक्\Dn{} नित्यदक्षिणत्वादक्षस्य\Dn{} आयनवलनदिक्स्पर्शेऽयनात् चन्द्रस्य प्रकृतत्वात् तत्स्पर्शे उत्तरायणस्थे ग्रहे उत्तरमायनं वलनम्\Dn{} दक्षिणायने याम्यम्; एवं पूर्वार्धे\Dn{} चन्द्रस्य हि पूर्वार्धे स्पर्शोपलब्धिः, यतः स्वयं शीघ्रगतिः सन् भूच्छायायाः प्रत्यग्भागे स्वबिम्बप्राग्भागेन तां प्रविशति\Dn{} तस्मादुभयोरपि पूर्वार्धेऽयनवद् दिक्\Dn{} तत एवापरार्धे व्यत्ययेन चेति सिद्धम्\Dn{} \PrSa{L105}{105}एवमायनवलनदिक्\Dn{} आक्षस्यापि पूर्वार्धे सौम्यैव दिक्\Dn{}}
\Row{What, then, is the deflection from the solstices? It follows from “of the Sun and the Moon, from the solstice with three signs added”: the arc of declination of the Sun or Moon with 3 signs added is precisely the deflection from the solstices. Having given the deflection at mid-eclipse, he gives it for the touch and the release as well when he says “with half the duration.” By “half the duration” he means the touch and the release. For the time of the touch and the time of the release, use the Sine of the breaths from noon to find the deflection from geographical latitude in the same way. The deflection from geographical latitude differs a great deal between the touch and the release. That is why it is there in particular that he says “with half the duration.” The deflection from the solstices too must be found for the actual time. And when he speaks of the Sun and Moon with three signs added, the mention of “at the touch” shows that at mid-eclipse the deflection at the side of the disk is reckoned from just the north and south directions.}{किं पुनरायनं वलनम्\Dn{} अर्केन्द्वोस्त्रिराशिसहितायनात् सिद्धं त्रिराशिसहितस्यार्कस्येन्दोर्वा यदपक्रमचापं तदेवायनं वलनम्\Dn{} एवं मध्यग्रहणवलनमुक्त्वा स्पर्शमोक्षयोरप्याह— ‘स्थित्यर्धाच्च’ इति\Dn{} स्थित्यर्धशब्देन स्पर्शमोक्षौ विवक्ष्येते\Dn{} स्पर्शकालान्मोक्षकालाच्चैवं नतासुज्यया आक्षवलनं नयेत्\Dn{} आक्षवलनस्य हि स्पर्शमोक्षयोर्महान् भेद इति तत्रैव स्थित्यर्धाच्चेत्युक्तम्\Dn{} आयनमपि तात्कालिकमानेयम्\Dn{} ‘अर्केन्द्वोस्त्रिराशिसहितायनात् स्पर्श’ इत्यत्रापि स्पर्शग्रहणाद् मध्यग्रहणे दक्षिणोत्तरदिग्भ्यामेव बिम्बपार्श्वभागस्य वलनम्\Dn{}}
\HeadD{Drawing an eclipse or meeting}
\Row{\Mk{mL44.63}{701}{704}{0}{0}On the northward course, face the rim of the disk. Starting from the direction line, lay the deflection off on your left, either on the rim of the disk that is eclipsed, the Sun’s or the Moon’s, or on the circle whose radius is half the sum of the diameters. Use the rule of three to get it from the arc of deflection. On the southward course, though, that deflection from geographical latitude is on the right. At mid-eclipse, lay off the latitude or the true parallax in latitude along the deflected line, just to the left of that direction, and draw the Moon’s disk at its tip. Draw the Sun’s disk or the disk of the Earth’s shadow at the center of the deflection circle. In the \emph{Sūryasiddhānta}, by contrast, the two deflections are scaled from the circle of the Radius to a circle with \Fr{1}{70} of that radius. Bhāskara scales them to the circle of half the sum of the diameters. In the \emph{Mānasa} they are scaled to the tooth circle. The verse leaves that unspecified so you can take whichever choice you like. A rule like this faces every way.}{उत्तरायणे तद्बिम्बपरिध्यभिमुखस्य दिक्सूत्राद् इडाभागे वलनचापात् त्रैराशिकानीतं रव्यादिपरिधौ वा सम्पर्कार्धपरिधौ वा आनेयम्\Dn{} दक्षिणायने तु पिङ्गलाभागे आक्षं तत्\Dn{} तद्दिश इडाभाग एव मध्यग्रहणे वलितसूत्रेण विक्षेपं स्फुटनतिं वा नीत्वा तदग्रे चन्द्रबिम्बमालेखनीयम्\Dn{} रविबिम्बं भूच्छायाबिम्बं वा वलनवृत्तमध्ये\Dn{} सूर्यसिद्धान्ते पुनस्त्रिज्यावृत्तात् सप्तत्यंशवृत्ते परिणमितं वलनद्वयम्\Dn{} सम्पर्कार्धे भास्करेण\Dn{} मानसे पुना रदमण्डले परिणमितम्\Dn{} यथेष्टपक्षाङ्गीकाराय सूत्रे न विशेषः कृतः, विश्वतोमुखत्वात्सूत्रस्य\Dn{}}
\Row{At any chosen time, too, lay off the upright line to the east or west along the deflection line. Then draw the latitude line through the head and tail of the fish, and draw the Moon’s disk at the tip of that line. At the touch, run the upright line westward, because that is where the Moon then lies in relation to the Sun or the Earth’s shadow. At the release, do the same to the east. At a chosen time you can also lay off the deflection on the circle whose radius is the distance between the disks. In every case, “deflection” means either the sum or the difference of the two arcs of deflection.}{इष्टकालेऽपि दिग्वलनसूत्रेण पूर्वतोऽपरतो वा कोटिसूत्रं नयेत्\Dn{} ततो मत्स्यमुखपुच्छानुसारि विक्षेपसूत्रं च नीत्वा तदग्रे चन्द्रबिम्बमालिखेत्\Dn{} स्पर्शकाले प्रत्यग्दिशि कोटिसूत्रं नयेत्\Dn{} तदा रविभूच्छायापेक्षया तद्दिग्गतत्वात् तस्य\Dn{} एवं मोक्षेऽपि प्राच्याम्\Dn{} इष्टकाले बिम्बान्तरवृत्ते वा वलनं नेयम्\Dn{} द्वयोः वलनचापयोर्योगो वियोगो वा सर्वत्र वलनं विवक्षितम्\Dn{}}
\Row{\PrEn{L106}{106}\Mk{mL44.78}{705}{708}{0}{0}In a meeting of planets, too, lay off the two latitudes along the deflection line from the center of the deflection circle, each in its own direction, and draw the disks of the two planets at the ends. That lets you determine all the cases: one covering the other, grazing, passing on the wrong side, the rays mingling, and the rest. In a solar eclipse, if the Moon’s disk is smaller than the Sun’s, half the time of darkness in the middle takes the place of half the totality. From the deflection and the latitude you can tell all the forms an eclipse may take: a breach at the jaw, a breach at the flank, a breach at the anus, and the rest. For the Saṃhitā sets out the particular predictions that depend on these things.}{ग्रहयोगेऽपि दिग्वलनसूत्रे वलनवृत्तमध्याद् यथादिशं द्वयोर्विक्षेपं नीत्वा तदग्रे ग्रहयोर्बिम्बे आलिखेत्\Dn{} भेदोल्लेखापसव्यांशुविमर्दादिकं सर्वं ज्ञेयम्\Dn{} सूर्यग्रहणस्य विमर्दस्थाने सूर्यबिम्बात् चन्द्रबिम्बस्याल्पत्वे मध्यतमस्कार्धमेव विमर्दार्धम्\Dn{} दिग्वलनवशात् क्षेपवशाच्च ग्रहणे हनुभेदपार्श्वभेदपायुभेदादिकं सर्वं ज्ञेयम्\Dn{} \PrSa{L106}{106}यतः संहितायां तद्वशात् फलविशेषाः प्रदर्शिताः\DDn\,४५\DDn{}}
\ifSan\else\par\needspace{258pt}\fi
\HeadC{pL45}{46. The colors of the eclipsed Moon}{Verse 46}{The colors of the eclipsed Moon}{आर्या ४६}{ग्रहणवर्णाः}
\Row{Since the Moon is still within our sight even in an eclipse, he describes how the color we see in the seized part varies with its nearness to or distance from the Sun’s rays:}{ग्रहणेऽपि शशिनोऽस्मद्दृग्गोचरगतत्वाद् ग्रस्तभागस्यादित्यरश्मिसन्निधानविप्रकर्षानुरूपं प्रतीयमानो वर्णविशेषः प्रदर्श्यते—}
\VerseA{\Lat{pragrahaṇānte dhūmraḥ khaṇḍagrahaṇe śaśī bhavati kṛṣṇaḥ\\\relax sarvagrāse kapilaḥ sakṛṣṇatāmras tamomadhye}At the beginning and at the end of an eclipse the Moon is smoky. In a partial eclipse it is black. When it is swallowed whole it is tawny, and in the middle of the darkness it is a dark copper red.}{प्रग्रहणान्ते धूम्रः, खण्डग्रहणे शशी भवति कृष्णः\Dn{}\\ सर्वग्रासे कपिलः, स कृष्णताम्रस्तमोमध्ये\DDn\,४६\DDn{}}
\Row{“Beginning” means the start of the eclipse. Then, and at the end of the eclipse, the part that is seized is “smoky.” In a “partial eclipse,” once the bite has grown enough since the touch for the Moon’s disk to be visibly split in two, the Moon is “black” in the part that is seized. “When it is swallowed whole it is tawny”: when the Moon’s disk has entered the Earth’s shadow in its entirety, the Moon looks tawny. Even then, the part near the rim of the Earth’s shadow is slightly whitish because the Sun’s rays are near. The rest is tawny. “In the middle of the darkness it is a dark copper red”: when the Moon is at the heart of the Earth’s shadow, there is a tinge of black even in its copper color.}{इति\Dn{} प्रग्रहणं ग्रहणप्रारम्भः\Dn{} तस्मिन् ग्रहणान्ते च ग्रस्तभागो धूम्रः\Dn{} खण्डग्रहणे स्पर्शकालाद् ग्रासमहत्त्वेन चन्द्रबिम्बस्य द्वेधा खण्डितत्वे स्पष्टे ग्रस्तभागे कृष्णो भवति शशी\Dn{} सर्वग्रासे कपिलः चन्द्रबिम्बे कार्त्स्न्येन भूच्छायां प्रविष्टे कपिलवर्णो दृश्यते शशी\Dn{} तत्रापि आदित्यरश्मिसन्निधानाद् भूच्छायापरिधिसमीपगतस्येषच्छौक्ल्यं स्यात्\Dn{} इतरभागस्य कपिलत्वम्\Dn{} तमोमध्ये स कृष्णताम्रः, यदा भूच्छायानाभिगतः तदा ताम्रवर्णत्वेऽपीषत्कार्ष्ण्यं स्यात्\Dn{}}
\Row{But in a lunar eclipse with no latitude at mid-eclipse, how can the whole of half the sum of the diameters fail to be the distance for half the duration? For the Moon then passes straight along a diameter of the Earth’s shadow. The touch and the release should occur precisely when the difference between the true positions of the Earth’s shadow and the Moon is equal to the sum of their radii. Then the entire half sum of the diameters would count as the distance for half the duration. So it is only the latitude at mid-eclipse that you should use to find half the duration. Not the latitudes at the touch and the release.}{कथं पुनर्मध्यकाले विक्षेपाभावे सति सोमग्रहणे सम्पर्कार्धं कृत्स्नं स्थित्यर्धक्षेत्रं न स्यात्\Dn{} यतो भूच्छायाबिम्बव्यासमार्गेणैव तदा चन्द्रो गच्छति\Dn{} तदा तद्व्यासार्धयोगतुल्यं भूच्छायाचन्द्रस्फुटविवरं यदा तदैव स्पर्शो मोक्षश्च स्याताम्\Dn{} तदा सम्पर्कार्धेन सकलेन स्थित्यर्धक्षेत्रत्वेन भूयेत\Dn{} तस्मान्मध्यविक्षेपेणैव स्थित्यर्धमानेयम्\Dn{} न पुनः स्पर्शमोक्षभवाभ्यां विक्षेपाभ्याम्\Dn{}}
\Row{\Mk{mL45.17}{0}{0}{202}{202}That is why some people start with the difference between the square of half the sum of the diameters and the square of the latitude. If the latitude at mid-eclipse and the latitude at the time in question are in the same direction, they add the square of the difference between the two latitudes. If the directions differ, they add the square of their sum. Then they take the root to find half the duration. And that makes sense. After all, the distance for half the duration is the space between where the Moon stands on the inclined circle at the touch and where it stands at mid-eclipse. So even by this method the result is the same.}{अत एव केचिद् विक्षेपसम्पर्कार्धवर्गविश्लेषे मध्यविक्षेपस्येष्टविक्षेपस्य च दिशोः साम्ये मध्येष्टविक्षेपान्तरवर्गं, भेदे च तद्विक्षेपयोगवर्गं च प्रक्षिप्य मूलीकृत्य स्थित्यर्धमानयन्ति\Dn{} युज्यते चैतत्\Dn{} विक्षेपमण्डले यत्र स्पर्शकाले चन्द्रस्तिष्ठति, यत्र च मध्यकाले, तदन्तरालं हि स्थित्यर्धक्षेत्रम्\Dn{} एवमानीयमानमपि तत् तुल्यमिति\Dn{}}
\HeadD{The path of the Moon}
\Row{\PrEn{L107}{107}\Mk{mL45.21}{709}{709}{0}{0}No. It is not right to construct an inclined circle like that. Who came up with this inclined circle, anyway? But all the commentators, you may say, show how to set up an inclined circle that meets the ecliptic at both nodes, with its circumference and the ecliptic’s separated at their farthest by the greatest latitude. That construction goes straight against the verse. Āryabhaṭa described latitude quite differently:}{मैवं विक्षेपमण्डलकल्पनं युक्तम्\Dn{} केन पुनरिदं विक्षेपमण्डलं कल्पितम्\Dn{} ननु सर्वैरपि व्याख्यातृभिरपक्रममण्डलगतपातद्वयस्पृक्, ततः परिधिभागयोः परमविक्षेपान्तरालं च विक्षेपमण्डलबन्धः प्रदर्शितः\Dn{} \PrSa{L107}{107}उत्सूत्रमेवेदं कल्पनम्\Dn{} आर्यभटेन त्वन्यथैव विक्षेपः प्रदर्शितः\Dn{}}
\Row{“From its node on the Moon goes to the north of the ecliptic, and to the south.”}{‘अपमण्डलस्य चन्द्रः पाताद्यात्युत्तरेण दक्षिणतः’ इति\Dn{}}
\Row{What this says is this: the true position we have calculated for the Moon gives a certain number of minutes along the ecliptic from the beginning of Aries. It is from that point that the planets are displaced as they go, along a circle at right angles to the ecliptic, straight toward the pole of the ecliptic. So the minutes in the Moon’s true position less its node reach only from the node to the foot of the Moon’s latitude. They are not minutes along that supposed inclined circle, running along a hypotenuse from the node to the center of the Moon’s globe. So it is the motion on the ecliptic that is the true motion, not motion along the inclined circle. The minutes in the difference between the motions over the duration of the eclipse are therefore not equal to the piece of that supposed inclined circle that lies within the circle of half the sum of the diameters. So do not add the square of the difference or of the sum of the two latitudes, at the middle and at the chosen time, to the difference between the square of half the sum of the diameters and the square of the latitude at the chosen time. And this is perfectly clear where he shows how to find the bite at a chosen time:}{एतदुक्तं भवति— इहानीता चन्द्रस्फुटसङ्ख्या अपक्रममण्डलमेषादितः प्रभृति यत्कलावधिका ततोऽपक्रममण्डलविपरीतमण्डलेनैव राशिकूटाभिमुखमेव विक्षिप्यमाणा ग्रहा यान्ति\Dn{} तस्मात् पातोनचन्द्रस्फुटकलाश्च पातात् प्रभृति चन्द्रविक्षेपमूलावधिका एव\Dn{} न पुनः पातात् प्रभृति कर्णरूपेण चन्द्रबिम्बघनमध्यावधिकाः कलाः तत्कल्पितविक्षेपमण्डलगताः\Dn{} तस्माद् अपक्रममण्डलगतिरेव स्फुटगतिः, न विक्षेपमण्डलगता\Dn{} तस्मात् तत्कल्पितविक्षेपमण्डलस्य सम्पर्कार्धान्तर्गतो यः खण्डः न तत्तुल्या ग्रहणस्थितिकालगत्यन्तरकलाः\Dn{} तस्मात् तन्मध्येष्टविक्षेपान्तरवर्गो वा तद्योगवर्गो वा सम्पर्कार्धेष्टविक्षेपवर्गविश्लेषे न क्षेप्यः\Dn{} एतच्च इष्टग्रासप्रदर्शने विस्पष्टम्\Dn{}}
\Row{“Subtract what you want from half the duration, square it, add the square of the latitude, and take the root. Subtract this from half the sum of the diameters.”}{‘विक्षेपवर्गसहितात् स्थित्यर्धादिष्टवर्जितान्मूलम्\Dn{} सम्पर्कार्धाच्छोध्यम्’ इति\Dn{}}
\Row{For the half duration at the touch, “what you want” means what has elapsed. For the half duration at the release, it means what is yet to come. With that subtracted, “half the duration” gives the difference between the motions over the interval between mid-eclipse and the time you want. Add the square of the latitude to its square and take the root. That is the distance between the centers of the disks of the one seized and the one that seizes it. Subtract that from half the sum of the diameters. What is left is “the bite at that moment.” So the difference between the motions follows the ecliptic. The Moon’s motion, then, follows the ecliptic too, not the inclined circle.}{अत्रेष्टशब्देन स्पर्शस्थित्यर्धे गतं विवक्षितम्\Dn{} मोक्षस्थित्यर्धे च गन्तव्यम्\Dn{} तद्वर्जितं स्थित्यर्धं मध्येष्टकालान्तरगत्यन्तरम्\Dn{} तद्वर्गाद् विक्षेपवर्गसहितान्मूलं ग्राह्यग्राहकबिम्बमध्यान्तरम्\Dn{} तस्मिन् सम्पर्कार्धाच्छुद्धे शिष्टस्तात्कालिको ग्रास इति\Dn{} तस्माद् अपक्रममण्डलानुसार्येव गत्यन्तरम्\Dn{} तस्मात् चन्द्रगतिरप्यपक्रममण्डलानुसारिण्येव; न पुनर्विक्षेपमण्डलानुसारिणी\Dn{}}
\Row{\Mk{mL45.43}{710}{710}{0}{0}If the true motion did follow the inclined circle, then to get the motion on the ecliptic you would have to work out how far the Moon had gone on the ecliptic by the principle for finding risings at Laṅkā, and take that as the true position. There would then be a difference in the true position, just like the difference between breaths and minutes. The only distinction is that the latitude is smaller than the declination, so the discrepancy would not be as large. You would still have to do something further to establish the Moon’s true position after you had already corrected it to the true position. And none of the earlier masters has shown any such operation.}{यदि विक्षेपमण्डलानुसारिणी स्फुटगतिः, तर्ह्यपक्रममण्डलगतिसिद्धये लङ्कोदयानयनन्यायेनानीतोऽपक्रममण्डलभोग एव स्फुटत्वेन ग्राह्य इति स्फुटेऽपि प्राणकलान्तरवद् विशेषः स्यात्\Dn{} विक्षेपस्यापक्रमादल्पत्वान्न तावान् भेद इत्येव विशेषः इति चन्द्रस्फुटसिद्धये स्फुटीकरणात्परमपि यत्नान्तरं कार्यम्\Dn{} तच्च पूर्वाचार्येषु केनचिदपि न प्रदर्शितम्\Dn{}}
\Row{\PrEn{L108}{108}So if you do suppose an inclined circle, to make the reasoning about true positions clearer, the greatest gap between it and the ecliptic is exactly the planet’s latitude at that time. It is precisely at the place occupied by the planet that it stands that far off from the ecliptic. The ecliptic and the inclined circle cross at the two points a quarter of a revolution away from there, not where the node stands. When the planet is at its node, the circles coincide all the way around, and at that moment the two are one. Then, as the planets pull them away from alignment with the ecliptic again in accordance with their latitude, the two circles open apart by just as much as the latitude at that time. When the planet stands a quarter of a revolution from the node, the gap between the circles can be as great as the greatest latitude. At every other time their greatest gap is just the latitude at the chosen time.}{तस्माद् यदि विक्षेपमण्डलं कल्प्येत स्फुटयुक्तिवैशद्याय, तदापि ग्रहस्य तात्कालिकविक्षेपतुल्यमेवापक्रमविक्षेपमण्डलयोः परममन्तरालम्\Dn{} \PrSa{L108}{108}ग्रहाक्रान्तप्रदेश एव चापक्रमात् तावदन्तरितम्\Dn{} ततः चक्रपादान्तरितयोरेवापक्रमविक्षेपमण्डलयोः सम्पातश्च, न पातस्थितप्रदेशे\Dn{} ग्रहे पातस्थे तु मण्डलयोः कार्त्स्न्येनैव सम्पात इत्येकतां गतमेव मण्डलद्वयं तदा ततः पुनर्ग्रहैर्विक्षेपवशात् तदपक्रममण्डलवशान्निष्कृष्यमाणं तत्कालविक्षेपतुल्यमेव विव्रियते\Dn{} पाताच्चक्रपादान्तरिते ग्रहे तु मण्डलयोर्विवरं परमविक्षेपतुल्यमपि स्यात्\Dn{} अन्यदा सदैवेष्टविक्षेपतुल्यमेव तयोः परमं विवरम्\Dn{}}
\HeadD{The calculation of true declination}
\Row{On either view, adding or subtracting the arcs of declination and latitude would not give the true arc of declination. That is exactly why Mādhava, who knew the sphere, set out a special calculation for finding the true declination of planets that have latitude:}{अत्र पक्षद्वयेऽपि अपक्रमचापविक्षेपचापयोर्योगो वियोगो वा न स्फुटापक्रमचापं स्यात्\Dn{} अत एव गोलविदा माधवेन विक्षेपवतां स्फुटापक्रमानयने गणितविशेषः प्रदर्शितः—}
\VerseQ{Multiply the Sine of the latitude by the Cosine of the greatest declination. Multiply the declination at the point you want by the Cosine of the latitude. Divide both by the Radius; the results are ready to be added or subtracted.}{‘परमापक्रमकोट्या विक्षेपज्यां निहत्य तत्कोट्या\Dn{}\\ इष्टक्रान्तिं चोभे त्रिज्याप्ते योगविरहयोग्ये स्तः\DDn{}}
\VerseQ{\Mk{mL45.55}{0}{0}{203}{203}If the two are in the same direction, add them; if they are in different directions, subtract one from the other. That is the true declination. The Cosine of the true declination is the day radius of planets staying on the inclined circle. \Src{\emph{Tantrasaṅgraha}}}{सदिशोः संयुतिरनयोर्वियुतिर्विदिशोरपक्रमः स्पष्टः\Dn{}\\ स्पष्टापक्रमकोटिर्द्युज्या विक्षेपमण्डले वसताम्\DDn{}’}
\Row{\Mk{mL45.56}{711}{711}{0}{0}Multiply the Sine of the chosen latitude by the Cosine of the greatest declination, 3,141, with or without the fractional part. Multiply the declination for the displaced planet at the chosen point, in its Sine form, by the Cosine of the chosen latitude, found with the radius as hypotenuse. When you divide both by the Radius, you have the two quantities that can be added or subtracted. You can also divide by the Radius after taking the sum or difference.}{इति\Dn{} इष्टविक्षेपज्यां परमापक्रमकोट्या ‘शशिकृतशशिराम’सङ्ख्यया सावयवया निरवयवया वा निहत्य तत्कोट्येष्टविक्षेपकोट्या व्यासार्धकर्णभवया विक्षिप्तग्रहसम्बन्धिनीं इष्टक्रान्तिं जीवारूपां निहत्य ते उभे त्रिज्याप्ते ये ते योगविरहयोग्ये स्तः\Dn{} अत्रापि योगो वियोगो वा त्रिज्यया हार्यः\Dn{}}
\Row{But when do you add, and when do you subtract? “If the two are in the same direction, add them.” Two quantities are “in the same direction” when their directions agree, and those are the ones you add. But “if they are in different directions, subtract one from the other.” They are in different directions when their directions are distinct, not of the same kind. When one is south and the other north, subtract one from the other. Added or subtracted in this way, the result is the “true declination.” The Sine of the sum or difference of the two arcs is not the true declination.}{कदा पुनस्तत्संयोगः, कदा वा वियोगः\Dn{} सदिशोरनयोः संयुतिः\Dn{} समाने दिशौ ययोः ते सदिशौ, तयोः संयुतिः संयोग एव कार्यः\Dn{} विदिशोस्तु वियुतिः\Dn{} विविधे नानारूपे दिशौ ययोः\Dn{} यदैकस्या याम्या दिगन्यस्या सौम्या तदा तयोर्वियुतिः कार्या\Dn{} एवं युक्तो वियुक्तो वा अपक्रमः स्पष्टः\Dn{} न पुनः चापद्वयसंयोगस्य वियोगस्य वा गुणः स्पष्टः\Dn{}}
\Row{\PrEn{L109}{109}\Mk{mL45.67}{712}{712}{0}{0}That is all that is different for planets with latitude. For them too the radius of their own day circle is precisely the Cosine of the true declination. This is for planets “staying” on the inclined circle, not traveling along it. Even when displaced, they go with their own motion on the ecliptic alone. It is precisely from the place where it stays on the ecliptic that the planet is displaced in latitude. So the ecliptic itself is not displaced. Each planet is displaced only along the line of its own minute.}{एतावानेव विक्षेपवतां विशेषः\Dn{} तेषामपि स्वाहोरात्रव्यासार्धं स्पष्टापक्रमकोटिरेव विक्षेपमण्डले वसतां, न पुनर्गच्छताम्\Dn{} अपक्रममण्डल एव विक्षिप्ता अपि स्वगत्या गच्छन्ति\Dn{} \PrSa{L109}{109}अपक्रममण्डले पुनर्यत्र ग्रहो वसति तद्वसतेरेव विक्षेपः\Dn{} तस्माद् अपक्रममण्डलस्यापि न विक्षेपः स्यात्\Dn{} स्वस्वकलामार्गेणैव विक्षेपः\Dn{}}
\Row{For the ecliptic is right in the middle of the sphere of the stars. That midline is very fine, but the signs are not confined to it. They extend to either side, all the way to a quarter of a circle. The two points a quarter of a circle away from the points on the ecliptic’s circumference are precisely what we call the poles of the ecliptic. So because each planet is displaced along its own line, there is no change in the minutes of its true position. Even when it is displaced, its true position is still the same amount. Its latitude does not make its true position any greater or smaller, so even when displaced it stays at the same point. It is displaced while staying right there. It does not move from that point on account of the latitude. That is what “staying” shows.}{भगोलस्य मध्यभागगतमेव ह्यपक्रममण्डलम्\Dn{} मध्यभागश्च सूक्ष्म एव, न पुनस्तत्रैव राशयस्सन्ति\Dn{} तत्पार्श्वयोरपि चक्रपादान्तं सन्त्येव हि राशयः\Dn{} अपक्रममण्डलपरिध्यवयवेभ्यश्चक्रपादान्तरितौ प्रदेशावेव राशिकूटाख्यौ\Dn{} तस्मात् स्वेनैव मार्गेण विक्षिप्तत्वाद् ग्रहाणां स्फुटकलासु न भेदः स्यात्\Dn{} विक्षिप्तेऽपि तावदेव स्फुटम्\Dn{} न पुनः स्फुटस्याल्पत्वमधिकत्वं वा विक्षेपवशाज्जायत इति विक्षिप्तोऽपि तत्रैव वसति\Dn{} तत्र वसन्नेव विक्षिप्यते\Dn{} न पुनर्विक्षेपवशात् ततश्चलनमिति ‘वसता’मित्यनेन प्रदर्शितम्\Dn{}}
\HeadD{How latitude is laid off}
\Row{But suppose the true motion really is the motion on the inclined circle imagined by the commentators. With the planet 100 minutes from the crossing of the ecliptic and the inclined circle, take that crossing as center and draw a circle with the distance from the node to the planet as radius. Pivot a rod 100 minutes long about the center at that crossing. At first the rod lies along the ecliptic. Then draw it away in a circular sweep: the Sine from its end meets the ecliptic at right angles, close to the point of the true position. For its end lies on the circle whose radius is that rod. The point on the ecliptic nearest the planet is therefore closer to the node than the true position, so the true position would come out smaller. In that case the planet is not displaced along the line of the minute of its true position. The line of displacement runs straight across from a minute on the ecliptic. The circle through the poles of the ecliptic follows that very line. The ecliptic zenith circle, too, runs straight across the ecliptic.}{यदि पुनर्व्याख्यातृकल्पितविक्षेपमण्डलगतिरेव स्फुटा, तदा तु अपक्रममण्डलविक्षेपमण्डलयोः सम्पातात् कलाशतकान्तरिते ग्रहे मण्डलसम्पातं केन्द्रं कृत्वा पातग्रहान्तरव्यासार्धं वृत्तं लिखेत्\Dn{} तत्र तत्सम्पातकेन्द्रात् कलाशतकशलाकायां भ्राम्यमाणायां पूर्वमपक्रममण्डलज्यारूपेण स्थिता शलाका\Dn{} ततो वृत्ताकारेण विकृष्यमाणा अपक्रममण्डलस्य स्फुटप्रदेशासन्नसमतिरश्चीना तज्ज्या\Dn{} तच्छलाकाव्यासार्धवृत्तगतत्वात्\Dn{} स्फुटात् पातासन्नप्रदेश एव तद्ग्रहस्यातिसन्निकृष्टोऽपक्रममण्डलप्रदेश इति स्फुटस्य अल्पत्वं स्यात्\Dn{} तदा न च स्फुटकलामार्गेण विक्षिप्यते\Dn{} अपक्रममण्डलकलायाः समतिरश्चीन एव स मार्गः\Dn{} तन्मार्गगमेव राशिकूटमण्डलम्\Dn{} दृक्क्षेपमण्डलमपि अपक्रममण्डलसमतिरश्चीनमेव\Dn{}}
\Row{So, depending on the place of observation, every point on the ecliptic can at one and the same time be the rising point, the setting point, the highest point of the ecliptic, or the point of the ecliptic on the meridian. At a single place these happen only one after the other. It is only across different places of observation that every point can have every kind of ascendant. So here we show the reasoning from the viewpoint of someone standing where, at the time in question, the highest point of the ecliptic coincides with the planet’s true position. Here we use just the sphere for a place on the equator. Since true declination and latitude do not vary from place to place, the declination and the rest as found for any one observer hold for everyone. Working them out separately makes no difference.}{तस्माद् देशविशेषापेक्षया अपक्रममण्डलस्य कृत्स्नस्यापि भागस्य एकदैवोदयलग्नत्वं अस्तलग्नत्वं दृक्क्षेपलग्नत्वं, मध्यलग्नत्वमपि सम्भवति\Dn{} एकस्मिन् देशे तु क्रमेणैव ते भवन्ति\Dn{} देशभेदेष्वेव हि सर्वदेशानां सर्वलग्नत्वं सम्भवति\Dn{} इति यत्राभीष्टकाले ग्रहस्फुटतुल्यं दृक्क्षेपलग्नं तत्स्थदृष्ट्यात्र युक्तिः प्रदर्श्यते\Dn{} तत्र च निरक्षगोल एव स्फुटापक्रमस्य विक्षेपस्य च देशवशाद्विशेषाभावाद्यं कञ्चिद् द्रष्टारमपेक्ष्य ज्ञातोऽपक्रमादिकः सर्वसाधारण एवेति प्रातिस्विके निरूपणेऽपि न भेदः\Dn{}}
\Row{\PrEn{L110}{110}So if the latitude from the highest point of the ecliptic runs toward the equator, the difference between the two is the true declination. If the planet is displaced outward from the ecliptic, their sum is the true declination, so the case of addition is taken up first. When the planet lies below the ecliptic along the ecliptic zenith circle from the highest point of the ecliptic, it is the ecliptic zenith distance and the latitude that can be added, not the declination and the latitude. Then what is the difference between the declination of the highest point of the ecliptic and the Sine of the ecliptic zenith distance? The Sine of the ecliptic zenith distance runs at right angles to the ecliptic, because the ecliptic zenith circle and the ecliptic are at right angles to each other. The declination of the highest point of the ecliptic, on the other hand, runs at right angles to the equator. So the Sine of the declination is just the upright whose hypotenuse is the Sine of the ecliptic zenith distance. Use that upright to find its hypotenuse, the Sine of the ecliptic zenith distance. Since it and the Sine of the latitude both lie on the ecliptic zenith circle, it is to or from the Sine of the ecliptic zenith distance along that very line that the latitude is to be added or subtracted. Do that with Mādhava’s Vasantatilakā verse.}{तस्माद् दृक्क्षेपलग्नाद् यदि घटिकामण्डलानुसारी विक्षेपः तदा तयोर्वियोगः स्फुटापक्रमः\Dn{} \PrSa{L110}{110}अपक्रममण्डलाद्बहिर्विक्षिप्ते सति संयोग एव स्फुटापक्रम इति तत्संयोगः प्रथमम् उदाह्रियते\Dn{} तत्र दृक्क्षेपलग्नाद् दृक्क्षेपमण्डलानुसारेणापक्रममण्डलादधोगते ग्रहे दृक्क्षेपविक्षेपयोरेव योगयोग्यत्वं, न पुनरपक्रमविक्षेपयोः\Dn{} कः पुनः दृक्क्षेपलग्नापक्रमस्य दृक्क्षेपजीवायाश्च विशेषः दृक्क्षेपज्या अपक्रममण्डलविपरीतदिक्का, दृक्क्षेपापक्रममण्डलयोः परस्परं विपरीतदिक्कत्वात्\Dn{} दृक्क्षेपलग्नापक्रमस्तु घटिकामण्डलविपरीतदिक्क एव; तस्माद् दृक्क्षेपज्याकर्णस्य कोटिरूपैव अपक्रमज्या\Dn{} तया स्वकर्णरूपां दृक्क्षेपज्यामानीय तस्या विक्षेपज्यायाश्च दृक्क्षेपमण्डलगतत्वात् स्वमार्गगतया दृक्क्षेपज्ययैव, विक्षेपस्य योगो वियोगो वा कार्यः\Dn{} स च माधवोक्तवसन्ततिलकेनैव क्रियताम्\Dn{}}
\Row{So a planet’s distance from the equator in a direction at right angles to the ecliptic is not its declination. Only its distance in a direction at right angles to the equator is its declination. That is why the upright of the hypotenuse given by the sum or difference of the ecliptic zenith distance and the latitude is the Sine of the true declination of the displaced planet. Now the calculation set out here takes on another form when you work through it. It is the very operation given in the words “by the Cosine of the greatest declination.”}{एवं घटिकामण्डलादपक्रममण्डलविपरीतदिशा ज्ञातस्य ग्रहविप्रकर्षस्यापक्रमत्वाभावाद्, घटिकामण्डलविपरीतदिक्कस्यैव अपक्रमत्वात् दृक्क्षेपविक्षेपयोगस्य वियोगस्य वा कर्णात्मकस्य कोटिरेव विक्षिप्तस्य ग्रहस्य स्फुटापक्रमज्या\Dn{} एवं यदानयनमिह प्रदर्शितं, तदेव निरूप्यमाणमन्याकारतां भजते\Dn{} तदेव कर्म ‘परमापक्रमकोट्ये’त्युक्तम्\Dn{}}
\HeadD{Two uses of one figure}
\Row{Here is how it works. First find the Sine of the ecliptic zenith distance for a place on the equator, using the declination derived from the planet’s true position and taking that position to be the highest point of the ecliptic. Do it like this: if the day radius of the planet with 3 signs added is the upright that gives a hypotenuse equal to the radius, what hypotenuse does the upright equal to the Sine of the declination at the chosen point give? That gives the ecliptic zenith distance. Here too, you cut the figure exactly as shown for the ecliptic zenith distance. Since we are taking the planet to be at the highest point of the ecliptic, its true position with 3 signs added is itself the eastern ascendant. The Sine of its declination is also the rising Sine, since we are working with a place on the equator. In the rule beginning “Multiply the middle Sine by the rising Sine,” the base is found from the hypotenuse. Here, in the very same figure, we find the hypotenuse from the upright. What we want to know is different, so the operation alone is different. Not the figure itself. The same figure serves both cases.}{तद् यथा— इह ग्रहस्फुटादानीतेनापक्रमेण ग्रहस्फुटस्य दृक्क्षेपलग्नत्वे या दृक्क्षेपज्या निरक्षदेशजा, सा प्रथममानेया\Dn{} तच्च एवं— सत्रिभग्रहद्युज्यया कोटिभूतया व्यासार्धतुल्यः कर्णो लभ्यते, तदेष्टापक्रमज्यया कोट्या कियानिति दृक्क्षेपो लभ्यते\Dn{} अत्रापि दृक्क्षेपप्रदर्शित एव क्षेत्रच्छेदः\Dn{} तत्र ग्रहस्य दृक्क्षेपलग्नत्वकल्पनायां सत्रिभग्रहस्फुटमेव प्राग्लग्नम्\Dn{} तदपक्रमज्यैवोदयज्यापि, निरक्षदेशविषयत्वान्निरूपणस्य\Dn{} तत्र ‘मध्यज्योदयजीवासंवर्ग’ इत्यस्य कर्णेन भुजानयनं क्रियते\Dn{} इहापि तस्मिन्नेव क्षेत्रे कोट्या कर्णानयनं क्रियत इति जिज्ञास्यभेदात् क्रियामात्रस्यैव भेदः\Dn{} न तु क्षेत्रस्यापि\Dn{} एकमेव हि उभयत्रापि क्षेत्रम्\Dn{}}
\Row{\PrEn{L111}{111}There, though, the Sine of the gap to the ecliptic zenith circle is drawn on the horizon with its tip at the southern cross, because the middle Sine, which is the hypotenuse there, lies on the meridian. Its upright is the ecliptic zenith distance of the point of the ecliptic on the meridian. Here, by contrast, the hypotenuse is the diameter of the ecliptic zenith circle itself, not that of the meridian. So here the Sine of the gap, measured from the southern cross to the point where the ecliptic zenith circle meets the horizon, equals the rising Sine. The circle of its upright therefore also runs due south and north. Its distance from the meridian is everywhere equal to the rising Sine.}{किन्तु, तत्र क्षितिजे दृक्क्षेपमण्डलान्तरालज्या दक्षिणस्वस्तिकाग्रा कल्प्यते, तत्र मध्यज्याकर्णस्य दक्षिणोत्तरमण्डलगतत्वात्\Dn{} यतः तत्कोटिर्मध्यलग्नदृक्क्षेपः\Dn{} \PrSa{L111}{111}इह तु दृक्क्षेपमण्डलव्यासस्यैव कर्णत्वं, न दक्षिणोत्तरमण्डलस्य\Dn{} अतोऽत्र दृक्क्षेपमण्डलक्षितिजमण्डलयोर्योगान्ता दक्षिणस्वस्तिकादारब्धा इहोदयज्यातुल्या तदन्तरालज्या\Dn{} ततः तत् कोटिमण्डलमपि समदक्षिणोत्तरमेव\Dn{} दक्षिणोत्तरमण्डलत उदयज्यातुल्यमेव सर्वत्र तद्विवरम्\Dn{}}
\Row{\Mk{mL45.121}{713}{713}{0}{0}When the planet is in the three signs beginning with Capricorn, that circle is east of the meridian, since the planet with 3 signs added is then the eastern ascendant in the signs beginning with Aries. The tip of the rising Sine is to the left of the boundary of the quadrant, so this base too points leftward from the southern cross. And for someone facing south, left is east. So when the ascendant is in the signs beginning with Aries, the circle of the upright of the ecliptic zenith distance lies east of the meridian at a distance equal to that base. When the planet is in the signs beginning with Cancer, the circle of the upright of the ecliptic zenith distance again lies to the east, because the ascendant is in the signs beginning with Libra. Only with the planet in an odd quadrant is it to the west. That is because the planet and the planet with 3 signs added have the same direction. Here the rising Sine equals the declination for the point a quarter circle from the planet, so its upright is exactly the Cosine of that declination.}{तच्च मकरादित्रिकस्थे ग्रहे दक्षिणोत्तरमण्डलात् प्राग्गतमेव, तदा सत्रिभग्रहस्य प्राग्लग्नस्य मेषादित्वात्\Dn{} उदयज्यायाः पदसन्धितः सव्याग्रत्वाद् इयमपि दक्षिणस्वस्तिकात् सव्याग्रैव भुजा\Dn{} सव्यभागश्च दक्षिणाभिमुखस्य प्राग्भाग एवेति मेषादावुदयलग्ने दृक्क्षेपमण्डलकोटिः दक्षिणोत्तरमण्डलात् प्रागेव भुजान्तरितप्रदेशे वर्तते\Dn{} कर्क्यादिस्थेऽपि ग्रहे लग्नस्य जूकादित्वात् प्राग्गतमेव दृक्क्षेपकोटिमण्डलम्\Dn{} ओजपदस्थे ग्रहे प्रत्यगेव केवलम्\Dn{} सत्रिभग्रहयोर्दिक्साम्यात्\Dn{} तत्रोदयज्याया ग्रहस्य कोट्यपक्रमतुल्यत्वात् तत्कोटिर्ग्रहकोटिद्युज्यातुल्यैव\Dn{}}
\Row{\Mk{mL45.128}{714}{714}{0}{0}The rules of three before and after the addition of latitude and declination are exactly the reverse of one another. In the first you find the hypotenuse from the upright. To get back again, you find the upright from the hypotenuse. The reasoning for the second is easy: it works just like declination. Since the first is the reverse of it, that is not hard to see either. The hypotenuse from the crossing of the equator and the planet’s ecliptic zenith circle to the highest point of the ecliptic is equal to the Sine of the ecliptic zenith distance. Its upright is precisely the distance from the equator to the chosen point on the ecliptic, also called declination. Use that upright in the rule of three. From the upper cross to the horizon is the radius of the ecliptic zenith circle. If that is the hypotenuse with the complementary day radius as its upright, what is the hypotenuse for an upright equal to the planet’s declination? That gives the ecliptic zenith distance.}{इह विक्षेपापक्रमयोगतः प्राक् पश्चाच्च त्रैराशिकं परस्परं वैपरीत्येनैव\Dn{} तयोः प्रथमत्रैराशिके कोट्या कर्ण आनीयते\Dn{} तत्प्रत्यापत्त्यर्थं पुनः कर्णेन कोटिश्च\Dn{} तत्र द्वितीययुक्तिः सुगमा अपक्रमवदेवेति\Dn{} तद्विपरीतत्वात् प्रथमस्यापि न दुरवबोधा\Dn{} तत्र घटिकामण्डलस्य ग्रहदृक्क्षेपमण्डलस्य च योगात् प्रभृति दृक्क्षेपलग्नान्तस्य कर्णस्य दृक्क्षेपज्यातुल्यस्य कोटिरेव\Dn{} घटिकामण्डलादपमण्डलाभीष्टप्रदेशविप्रकर्षोऽप्यपक्रमाख्यः\Dn{} तया त्रैराशिकम्— ऊर्ध्वस्वस्तिकात् प्रभृति क्षितिजान्तं यद् दृक्क्षेपमण्डलव्यासार्धं तद् यदि कोटिस्वाहोरात्रार्धस्य कोटिरूपस्य कर्णः, तदा ग्रहापक्रमतुल्यायाः कोट्याः कियान् कर्ण इति दृक्क्षेपो लभ्यते\Dn{}}
\Row{\PrEn{L112}{112}Here again we illustrate only the addition of that and the latitude. The same reasoning establishes the case of subtraction. Multiply the ecliptic zenith distance by the Cosine of the latitude, and the latitude by the Cosine of the ecliptic zenith distance. Then divide the sum by the Radius. To find the upright from this hypotenuse, use the rule of three like this: if a Sine equal to the radius, measured along the ecliptic zenith circle from the zenith, gives the complementary day radius as upright, what upright do you get from the Sine of the sum with the arc of the ecliptic zenith distance as hypotenuse? That is precisely the Sine of the true declination.}{पुनः तस्य विक्षेपस्य च योग एवात्रोदाह्रियते\Dn{} तेनैव वियोगकल्पोऽपि सिद्ध्यतीति\Dn{} तत्र विक्षेपकोट्या दृक्क्षेपो हन्तव्यः\Dn{} दृक्क्षेपकोट्या च विक्षेपः\Dn{} पुनस्तद्योगः त्रिज्यया हर्तव्यः\Dn{} तेन कर्णेन तत्कोट्यानयने त्रैराशिकमेवं— यदि खमध्यात् प्रभृति दृक्क्षेपमण्डलगतया व्यासार्धतुल्यया जीवया ग्रहकोटिस्वाहोरात्रतुल्या कोटिर्लभ्यते, तदा दृक्क्षेपचापयोगज्यया कर्णभूतया कियतीति\Dn{} \PrSa{L112}{112}सैव स्फुटापक्रमज्या\Dn{}}
\HeadD{Combining the rules of three}
\Row{You can make the three operations one by folding the first and the last into the middle one. In the first rule of three the Radius is the multiplier and the complementary day radius is the divisor. In the second, for the hypotenuse of the true declination, the complementary day radius is the multiplier and the radius is the divisor. For the ecliptic zenith distance found by the first rule of three, the Cosine of the latitude is the multiplier, the radius is the divisor, and the result is to be added to the latitude. Then the operation is applied to both together. Or add the two after doing that operation to each. Since there is no squaring involved, the result is no different.}{तत्र त्रयाणां कर्मणामेकीकरणं, प्रथमचरमयोर्मध्यमकर्मण्येव निलापनेन\Dn{} तत्र प्रथमत्रैराशिके त्रिज्या गुणकारः, कोटिस्वाहोरात्रार्धं भागहारः\Dn{} द्वितीये पुनः स्फुटापक्रमकर्णस्य कोटिस्वाहोरात्रार्धं गुणकारः, व्यासार्धं भागहारः\Dn{} तत्र प्रथमत्रैराशिकसिद्धस्य दृक्क्षेपस्य विक्षेपकोटिः गुणकारः, व्यासार्धं भागहारः, फलं विक्षेपेण संयोज्यम्\Dn{} पुनरपि तत्कर्मोभयविषयं क्रियते\Dn{} तदपि कृत्वा वा संयोगः\Dn{} तत्र वर्गसम्बन्धाभावात् फलविशेषाभावात्\Dn{}}
\Row{Of the three rules of three for the declination term, the first has the radius as multiplier and the complementary day radius as divisor. In the last it is the other way around. So there is no need to do either of those two. You need only the middle rule of three there. The Cosine of the latitude is the multiplier and the radius is the divisor.}{तत्र यदपक्रमविषयं त्रैराशिकत्रयं तत्राद्ये व्यासार्धं गुणकारः, कोटिस्वाहोरात्रार्धं भागहारः\Dn{} अन्त्ये व्यत्ययेन च\Dn{} ततः तदुभयं न कर्तव्यम्\Dn{} ततो मध्यमत्रैराशिकमेव तत्र कार्यम्\Dn{} तत्र विक्षेपकोटिः गुणकारः, व्यासार्धं च भागहारः\Dn{}}
\Row{\Mk{mL45.155}{715}{715}{204}{204}As for the two rules of three for the latitude, in the first the Cosine of the ecliptic zenith distance is the multiplier and the radius is the divisor. Changing the order of the rules of three does not change the result, so you can do either of them first. There, as said, the Cosine of the ecliptic zenith distance is the multiplier and the radius the divisor, and the result is ready to be added to the ecliptic zenith distance, the hypotenuse of the declination. To make it ready to add to the declination alone, you still have to multiply by the complementary day radius and divide by the radius. That is the order if you take the first option. With the radius as divisor, the Cosine of the ecliptic zenith distance is the multiplier. What multiplier goes with the complementary day radius as divisor? Take the product of the Cosine of the ecliptic zenith distance and the day radius for the declination of the planet’s complementary point, and divide by the radius. That gives the multiplier. And it equals the Cosine of the greatest declination.}{यत् पुनर्विक्षेपविषयं त्रैराशिकद्वयं तत्राद्ये दृक्क्षेपकोटिः गुणकारः, व्यासार्धं भागहारः\Dn{} तत्र त्रैराशिकक्रमभेदात् फलभेदाभावाद् द्वितीयं वा प्रथमं क्रियताम्\Dn{} तत्र दृक्क्षेपकोटिः गुणकारः, व्यासार्धं भागहारः, फलम् अपक्रमकर्णेन दृक्क्षेपेण योगार्हम्\Dn{} अस्य केवलापक्रमेण योगार्हत्वाय पुनः कोटिस्वाहोरात्रगुणनं व्यासार्धहरणं च कार्यमिति प्रथमपक्षे क्रमः\Dn{} तत्र व्यासार्धे भागहारे दृक्क्षेपकोटिः गुणकारः, कोटिस्वाहोरात्रे भागहारे को गुणकारः, इति दृक्क्षेपकोट्या ग्रहकोट्यपक्रमस्वाहोरात्रस्य च घाताद् द्युव्यासार्धेन हृतं फलं गुणकारः\Dn{} तच्च परमापक्रमकोटितुल्यम्\Dn{}}
\Row{Why? Here is the answer. In either case the upright is the multiplier and the hypotenuse is the divisor. When the radius is the divisor, the ecliptic zenith distance is the base, and the upright to those two is the multiplier. When the complementary day radius is the divisor, the declination itself is the base. To find that base, use the rule of three like this: if the hypotenuse of full radius has the ecliptic zenith distance for its base, what base does the complementary day radius have as hypotenuse? We found the ecliptic zenith distance from the declination itself before. This is exactly the reverse operation. Of the three rules of three, it is the first that gives the ecliptic zenith distance.}{कुतः? उच्यते— सर्वथापि कोटिः गुणकारः, कर्णो भागहारः, तत्र व्यासार्धस्य भागहारत्वे दृक्क्षेपो भुजा, तयोः कोटिर्गुणकारः, कोटिस्वाहोरात्रस्य भागहारत्वे अपक्रम एव भुजा\Dn{} तद्भुजानयने एवं त्रैराशिकम्\Dn{} व्यासार्धकर्णस्य दृक्क्षेपो भुजा; तदा कोटिस्वाहोरात्रकर्णस्य का भुजेति\Dn{} पूर्वमपक्रमादेव दृक्क्षेप आनीतः; एतद्विपरीतमेव तत्कर्म\Dn{} तत्र त्रैराशिकत्रये प्रथमत्रैराशिकेन दृक्क्षेप आनीयते\Dn{}}
\Row{\PrEn{L113}{113}Here the multiplier for the declination is the Radius. The divisor is the complementary day radius. To get the declination back from the ecliptic zenith distance, reverse the two. So when the complementary day radius is the divisor, the base in the circle of that radius, corresponding to the ecliptic zenith distance, is just the declination. Subtract the square of the declination from the square of the complementary day radius and take the square root: that is the upright here. And that very upright is the multiplier.}{तत्रापक्रमस्य व्यासार्धं गुणकारः\Dn{} \PrSa{L113}{113}कोटिस्वाहोरात्रार्धं भागहारः\Dn{} तद्व्यत्ययेन दृक्क्षेपादपक्रमानयने\Dn{} तस्मात् कोटिस्वाहोरात्रस्य भागहारत्वे तद्व्यासार्धवृत्तगता भुजा दृक्क्षेपस्थानीया अपक्रम एव\Dn{} तस्माद् अपक्रमवर्गं कोटिस्वाहोरात्रवर्गाद् विशोध्यापि मूलीकृतं यत् सैवेह कोटिः\Dn{} तस्या एव गुणकारत्वमपि\Dn{}}
\Row{\Mk{mL45.172}{716}{716}{0}{0}Now when the complementary day radius is the divisor, that radius itself is just the square root of the square of the Radius less the square of the planet’s complementary declination. So the square of the complementary day radius is the square of the Radius less the square of the planet’s complementary declination. The square of the base declination has to be subtracted from that too. The squares of the complementary declination and the base declination add up to exactly the square of the greatest declination, since both lie on the circle whose radius is the Sine of the greatest declination. So the multiplier is just the square root of the difference between the squares of the Radius and the greatest declination. For that is the upright when the complementary day radius is the hypotenuse and the planet’s declination is the base.}{कोटिस्वाहोरात्रस्य भागहारत्वे, कोटिस्वाहोरात्रं च ग्रहकोट्यपक्रमवर्गं व्यासार्धवर्गाद् विशोध्य मूलीकृतमेव\Dn{} तस्मात् कोटिस्वाहोरात्रार्धस्य वर्गो, व्यासार्धवर्गाद् ग्रहकोट्यपक्रमवर्गरहितः\Dn{} तस्माद् भुजापक्रमवर्गश्च शोध्यः\Dn{} कोट्यपक्रमवर्गस्य भुजापक्रमवर्गस्य च योगः परमापक्रमवर्ग एव, परमापक्रमज्यावृत्तगतत्वात् तयोः\Dn{} तस्माद् व्यासार्धपरमापक्रमयोर्वर्गविश्लेषमूलमेव गुणकारः\Dn{} तस्यैव कोटिस्वाहोरात्रकर्णस्य ग्रहापक्रमभुजायाश्च कोटित्वात्\Dn{}}
\Row{So multiply the Sine of the latitude by the Cosine of the greatest declination and divide by the complementary day radius. Then, in the second rule of three, multiply by the complementary day radius and divide by the Radius. So there is no need either to multiply or to divide by the complementary day radius. The Cosine of the greatest declination is the multiplier, and the Radius is the divisor. That is why it says, “Multiply the Sine of the latitude by the Cosine of the greatest declination. Multiply the declination at the point you want by the Cosine of the latitude. Divide both by the Radius.” If you reverse the order of the rules of three, first multiply the latitude by the complementary day radius and divide by the Radius; then multiply by the Cosine of the greatest declination and divide by the day radius. There too the same complementary day radius is both multiplier and divisor, so the multiplier for the latitude is the Cosine of the greatest declination, and the divisor is the Radius. For the declination, though, there is only one rule of three to do. Its multiplier and divisor are the Cosine of the latitude and the Radius.}{तस्माद् विक्षेपज्यां परमापक्रमकोट्या निहत्य, कोटिस्वाहोरात्रेण हृत्वा, पुनर्द्वितीयत्रैराशिके कोटिस्वाहोरात्रेण गुणनं, त्रिज्यया हरणं च कार्यम्\Dn{} तस्मात् कोटिस्वाहोरात्रेण गुणनं, हरणं चोभयमपि न कर्तव्यम्\Dn{} तस्मात् परमापक्रमकोटिः गुणकारः, व्यासार्धं भागहारः\Dn{} अत उक्तम्— ‘परमापक्रमकोट्या विक्षेपज्यां निहत्य तत्कोट्या इष्टक्रान्तिं चोभे त्रिज्याप्ते’ इति\Dn{} त्रैराशिकक्रमव्यत्ययेऽपि प्रथमं विक्षेपं कोटिस्वाहोरात्रेण हत्वा त्रिज्यया हृत्वा पुनः परमापक्रमकोट्या हत्वा स्वाहोरात्रेण हरणं च कार्यम्\Dn{} तत्रापि कोटिस्वाहोरात्रस्यैव गुणकारत्वं भागहारत्वं चेति विक्षेपस्य परमापक्रमकोटिः गुणकारः, व्यासार्धं भागहार इति\Dn{} अपक्रमे पुनरेकमेव त्रैराशिकं कार्यम्\Dn{} तत्र विक्षेपकोटिस्त्रिज्या च गुणकारभागहारौ\Dn{}}
\Row{\PrEn{L114}{114}\Mk{mL45.186}{0}{0}{205}{205}So when a planet is displaced from the ecliptic along an ecliptic zenith circle, a path fixed at the two poles of the ecliptic, its latitude runs at a slant and has to be straightened with respect to the equator, just as we have done here. To straighten it, multiply by the complementary day radius and divide by the Radius. Now that declination lies in the circle of the complementary day radius. So when you add or subtract by the procedure beginning “The two Sines, each by the other’s,” find their respective uprights by subtracting the square of each from the square of the complementary day radius and taking the square root of what is left. Multiply each base by the upright of the other, divide both by that same complementary day radius, and add or subtract the results. This is exactly the operation that we arrived at in the beginning. All we have shown here is how to combine the two rules of three that straighten the latitude and make it fit to be added to or subtracted from the declination.}{तस्माद् एवमेव दृक्क्षेपमण्डलेन राशिकूटद्वयबद्धेन मार्गेणापक्रममण्डलाद्विक्षिप्तस्य ग्रहस्य तद्विक्षेपस्य तिर्यक्त्वाद् घटिकामण्डलापेक्षया ऋजुत्वमानेयम्\Dn{} ऋजुत्वं च कोटिस्वाहोरात्रगुणनत्रिज्याहरणाभ्यां स्यात्\Dn{} \PrSa{L114}{114}पुनस्तस्यापक्रमस्य कोटिस्वाहोरात्रवृत्तगतत्वात् तद्योगवियोगयोः ‘जीवे परस्परे’त्याद्युक्तकर्मणा क्रियमाणयोः स्ववृत्तकोट्यानयने स्वस्ववर्गं कोटिस्वाहोरात्रवर्गाद्विशोध्य शेषस्य मूलीकरणं कार्यम्\Dn{} तयोरितरस्य कोट्या द्वौ भुजौ गुणयित्वा कोटिस्वाहोरात्रेणैव हृत्वा योगो वियोगो वा कार्यः\Dn{} एतदेव प्रथमतः प्राप्तं कर्म\Dn{} तत्र विक्षेपस्य ऋजूकरणायापक्रमयोगवियोगयोग्यत्वाय च ये त्रैराशिके तयोरेकीकरणमेवेह प्रदर्शितम्\Dn{}}
\Row{Since this procedure follows from the reasoning, simply adding or subtracting the two arcs and taking the Sine can give only a rough result: the two run in different directions. The Sine of the declination is at right angles to the equator. The Sine of the latitude is at right angles to the ecliptic. And declination is distance from the equator, after all. That is why we apply the first rule of three here: to put the latitude too in the direction at right angles to the equator. All this is hinted at simply by showing what latitude is, in the words “From its node on the Moon goes to the north of the ecliptic, and to the south.”}{एवमस्य युक्तियुक्तत्वात् केवलयोश्चापयोर्योगाद् वियोगाद् वा गृहीताया ज्यायाः स्थूलत्वमेव, भिन्नदिक्कत्वाद् उभयोः\Dn{} घटिकामण्डलविपरीतदिगेवापक्रमज्या\Dn{} अपक्रममण्डलविपरीतदिगेव विक्षेपज्या\Dn{} घटिकामण्डलविप्रकर्ष एवापक्रमश्च\Dn{} तस्माद्विक्षेपस्यापि घटिकामण्डलविपरीतदिक्कत्वायेह प्रथमं त्रैराशिकं क्रियते\Dn{} एतत् सर्वमपमण्डलस्य ‘चन्द्रः पाताद् यात्युत्तरेण दक्षिणत’ इति\Dn{} विक्षेपस्वरूपदर्शनादेव सूचितम्\Dn{}}
\Row{The correction for the observer from the solstices follows from the same reasoning. The words “multiplied by the latitude and the declination” just spell it out. That is the deflection on the latitude circle itself. Multiplying the complementary declination, which is the deflection on the circle of the Radius, by the latitude and dividing by the Radius serves only to put it on the latitude circle. Precisely because the deflection has already been established, he says only “from the solstice with three signs added.”}{आयनदर्शनसंस्कारोऽपि तत एव सिद्धः\Dn{} तद्विवरणमेव ‘विक्षेपापक्रमगुण’मित्येतत्\Dn{} तदेव विक्षेपवृत्तगतं वलनम्\Dn{} तत्र कोट्यपक्रमस्य व्यासार्धमण्डलवलनस्य विक्षेपगुणनं व्यासार्धहरणं च विक्षेपमण्डलगतत्वायैव\Dn{} अत एव वलनस्य सिद्धत्वात् त्रिराशिसहितायनादित्येतावदेवोक्तम्\Dn{}}
\HeadD{The Moon’s position and changing declination}
\Row{\Mk{mL45.204}{717}{717}{0}{0}Everything said here about eclipses applies equally to meetings of planets and to meetings of a planet and a star. There too, use only the Moon’s second true position. In an eclipse, too, use the Moon’s motion corresponding to that position. When finding the hypotenuse in yojanas, use only the hypotenuse in minutes that you get by applying the second upright result to the slow hypotenuse found by repeating until nothing changes, adding the square of that to the square of the corresponding base, and taking the square root. The true hypotenuse in yojanas obtained this way is also the one to use for finding the parallax in longitude, the size of the disk, and so on.}{यदुक्तमिह ग्रहणे तत् सर्वं ग्रहयोगे ग्रहनक्षत्रयोगे च समानम्\Dn{} तत्रापि द्वितीयस्फुटचन्द्र एव ग्राह्यः\Dn{} ग्रहणेऽपि तद्गतिरेव चन्द्रस्य ग्राह्या\Dn{} योजनकर्णानयने कलाकर्णश्चाविशिष्टमन्दकर्णे द्वितीयकोटिफलं संस्कृत्य तद्भुजावर्गयोगाद् सिद्ध एव ग्राह्यः\Dn{} तत्सिद्धेन स्फुटयोजनकर्णेनैव लम्बनबिम्बमानाद्यानयनमपीष्यते\Dn{}}
\Row{\PrEn{L115}{115}\Mk{mL45.209}{718}{718}{0}{0}The second true position makes no difference when finding a vyatīpāta. And use the latitude only after dividing it by the Radius. The size of the disk, too, is to be found using only the true hypotenuse in yojanas derived from the slow hypotenuse. The middle of a vyatīpāta comes only when the Sun’s and Moon’s declinations are equal, one decreasing and the other increasing. For only those two equalities come from the sum of the Moon and Sun. The other two come from the lunar days alone, since they fall near the ends of the half months. The touch and release follow by the very same principle as half the duration.}{व्यतीपातानयने द्वितीयस्फुटमकिञ्चित्करम्\Dn{} विक्षेपश्च व्यासार्धहृत एव ग्राह्यः\Dn{} बिम्बमानमपि मन्दकर्णसिद्धस्फुटयोजनकर्णेनैव नेयम्\Dn{} सूर्येन्द्वोर्ह्रसद्वर्धमानापक्रमयोः साम्य एव व्यतीपातमध्यम्\Dn{} यतस्तयोरेव साम्ययोः चन्द्रार्कयोगजत्वम्\Dn{} इतरयोस्तिथिजत्वमेव, पक्षान्तसामीप्यात् तयोः\Dn{} \PrSa{L115}{115}तत्स्पर्शमोक्षौ च स्थित्यर्धन्यायेनैव सिद्धौ\Dn{}}
\Row{\Mk{mL45.216}{719}{719}{0}{0}The Moon’s greatest declination changes from moment to moment, but we can first find its value at the given moment from the node reckoned from the equinox, and then find the Sine of the true declination by a single rule of three. To show why, let us also accept the inclined circle as the earlier writers described it: it passes through the two nodes on the ecliptic and stands apart from the ecliptic by the greatest latitude at a quarter revolution from them. It is the degrees traversed on the ecliptic that give the true position. Not the degrees traversed on an inclined circle constructed this way. The two are different. The other way I have described of constructing the inclined circle was precisely to make the degrees traversed the same on both. The inclined circle can cross the ecliptic anywhere in this construction; it is not like that for its crossings with the equator. That crossing moves no farther than 10 degrees and a few minutes from the equinox. And according to the Cosine of the node, the greatest declination increases or decreases by about 250 minutes, in the halves beginning with Capricorn and Cancer, respectively.}{चन्द्रस्य प्रतिक्षणं परमापक्रमभेदेऽपि सायनपातात् तात्कालिकं परमापक्रमं प्रथमं नीत्वा पुनरेकेनैव त्रैराशिकेन स्फुटापक्रमज्या ज्ञातुं शक्या\Dn{} तद्युक्तिप्रदर्शनाय अपक्रममण्डलस्थपातद्वयस्पृष्टं ततश्चक्रपादे परमविक्षेपान्तरितं पूर्वैरुक्तं विक्षेपमण्डलमप्यङ्गीक्रियताम्\Dn{} अपक्रममण्डलभुक्तभाग एव स्फुटः\Dn{} न त्वेवं कल्पितविक्षेपमण्डलभुक्तभागः\Dn{} उभयोर्भेदात्\Dn{} यत् पुनरन्यादृशविक्षेपमण्डलकल्पनमस्माभिरुक्तं, तद् उभयोर्भुक्तभागसाम्यायैव\Dn{} यथेहापक्रमविक्षेपमण्डलयोः सम्पातः सर्वत्र स्यात् न तथा घटिकाविक्षेपमण्डलयोः\Dn{} तत्सम्पातस्तु विषुवतः कतिपयकलाधिकभागदशकान्तमेव चलति\Dn{} परमापक्रमस्य च पातकोटिवशात् प्रायेण सार्धशतद्वयकलाभिर्मृगकर्क्याद्योर्वृद्धिर्ह्रासश्च स्यात्\Dn{}}
\Row{Show this on a sphere set up for zero geographical latitude. To begin with, when the first and second nodes are at the eastern and western equinoxes, respectively, the Sine of the greatest declination is just the Sine of the sum of the arcs of greatest latitude and greatest declination. And the equinox of the inclined circle is at the very equinox of the ecliptic. When those same nodes stand at the southern and northern equinoxes, respectively, it is the Sine of the difference of those arcs. That is easy to see.}{एतच्च निरक्षगोले प्रदर्श्यम्\Dn{} तत्र तावत् प्रथमद्वितीयपातयोः प्राक्पश्चिमविषुवत्स्थयोः परमविक्षेपापक्रमचापयोगज्यैव परमापक्रमज्या\Dn{} अपक्रममण्डलविषुवत्येव विक्षेपमण्डलविषुवच्च\Dn{} तयोरेव पातयोर्याम्योदग्विषुवत्स्थयोस्तच्चापवियोगज्या च, इत्येतत् सुगममेव\Dn{}}
\Row{\PrEn{L116}{116}\Mk{mL45.229}{720}{720}{0}{0}Even for bodies with latitude, the greatest declination at any given moment is always just the distance from each pole of the sphere to the corresponding pole of the inclined circle. To show why, turn the inclined circle backward along the ecliptic, starting from the equinox, the way the node moves. Then the two poles of the inclined circle turn too, with the two sides of the ecliptic, called its poles, serving as the stakes they turn around. Just as the two poles of the ecliptic turn around the poles of the sphere as their stakes when Pravaha turns the ecliptic, so the poles of the inclined circle follow that circle as the node turns it, taking as their stake the pole of the ecliptic on the Moon’s true orbital sphere at that moment. The circle they turn on has the Sine of the greatest latitude as its radius and the pole of the ecliptic as its center. This is just as the radius of the day circle of the pole of the ecliptic equals the Sine of the greatest declination. The distance from the pole that is turning to the pole of the sphere is precisely the greatest distance at that moment between the equator and the inclined circle. For the greatest declination is just the greatest distance between the equator and the circle on which the planet moves. In the Moon’s case it changes from moment to moment as the inclined circle turns.}{विक्षेपवतामपि तात्कालिकपरमापक्रमो ध्रुवद्वयस्य गोलस्थस्य विक्षेपमण्डलपार्श्वद्वयस्य च विवरमेव सर्वदापि\Dn{} तद्युक्तिप्रदर्शनार्थमपक्रममण्डले विषुवतः प्रभृति विक्षेपमण्डलं पातवद्वामं भ्रामयेत्\Dn{} तदापक्रममण्डलपार्श्वद्वयं राशिकूटाख्यं मेथीकृत्य विक्षेपमण्डलपार्श्वद्वयमपि भ्रमति\Dn{} यथा प्रवहेण भ्राम्यमाणेऽपक्रममण्डले ध्रुवद्वयं मेथीकृत्य राशिकूटद्वयमपि भ्रमति, तथा चन्द्रस्य तात्कालिकस्फुटकक्ष्यागोलस्थं राशिकूटं मेथीकृत्य विक्षेपमण्डलपार्श्वद्वयं, पातेन भ्राम्यमाणं विक्षेपमण्डलमनु भ्रमति\Dn{} तद्भ्रमणवृत्तमपि परमविक्षेपव्यासार्धं राशिकूटनाभिकम्\Dn{} यथा राशिकूटद्युवृत्तव्यासार्धं परमापक्रमतुल्यम्\Dn{} एवं भ्रमतस्तस्य ध्रुवस्य चान्तरालं यावत् तावदेव हि घटिकामण्डलस्य विक्षेपमण्डलस्य च तात्कालिकं परमं विवरम्\Dn{} घटिकामण्डलस्य ग्रहभ्रमणवृत्तस्य च परममन्तरालमेव हि परमापक्रमः\Dn{} \PrSa{L116}{116}स च चन्द्रस्य विक्षेपमण्डलभ्रमणवशात् प्रतिक्षणं भिन्नः\Dn{}}
\HeadD{A rule for greatest declination}
\Row{Here is how to find it:}{तदानयनं चैवम्—}
\VerseQ{\Mk{mL45.239}{721}{721}{0}{0}Multiply the Sine of 24 degrees by the Cosine of the greatest latitude and divide by the Radius. This gives the height of the center of the latitude circle.}{‘परमक्षेपकोटिघ्नं जिनभागगुणं हरेत्\Dn{}\\ त्रिज्यया क्षेपवृत्तस्य नाभ्युच्छ्रय इहाप्यते\DDn{}}
\VerseQ{Next multiply the Sine and Cosine of the node reckoned from the equinox by the Sine of the greatest latitude and divide both by the Radius. This gives their two results. \Src{\emph{Tantrasaṅgraha}}}{पातस्य सायनस्याथ दोःकोटिज्ये उभे हते\Dn{}\\ क्षिप्त्या परमया त्रिज्याभक्ते स्यातां च तत्फले\DDn{}}
\VerseQ{Multiply the upright result by the day radius at the solstice and divide by the Radius. Add it to the height of the center when the node is in the signs beginning with Capricorn, and subtract it when the node is in those beginning with Cancer.}{अन्त्यद्युज्याहतं तत्र कोटिजं त्रिज्यया हरेत्\Dn{}\\ नाभ्युत्सेधे च तत्स्वर्णं मृगकर्क्यादिपातजम्\DDn{}}
\VerseQ{\Mk{mL45.242}{0}{0}{206}{206}The square root of the sum of the squares of this corrected height and the base result is the Moon’s greatest declination. Multiply the base result by the Radius and divide by that declination: this is the shift of the solstices.}{तद्बाहुफलवर्गैक्यमूलं क्रान्तिः परा विधोः\Dn{}\\ त्रिज्याघ्नं दोःफलं भक्तं तया चलनमायनम्\DDn{}}
\VerseQ{Add this shift to the Moon’s longitude reckoned from the equinox when the node is in the signs beginning with Libra, and subtract it when the node is in those beginning with Aries. Multiply the Sine of the resulting longitude by the Moon’s own greatest declination at that moment.}{जूकक्रियादिगे पाते स्वर्णं तत्सायने विधौ\Dn{}\\ तद्बाहुज्या हता क्रान्त्या तदा परमया स्वया\DDn{}}
\VerseQ{Divide by the Radius, and you have the true Sine of the Moon’s declination at that moment. \Src{\emph{Tantrasaṅgraha}}}{त्रिज्याप्तापक्रमज्येन्दोः स्फुटा तात्कालिकी भवेत्\DDn{}’}
\Row{The reasoning for finding the height of the center of the circle on which the pole of the inclined circle turns is already contained in the reasoning for adding and subtracting two Sines. When the node stands at an equinox, the operation here is just the same. In that case the two Sines to be added or subtracted are the Sine of the greatest declination and the Sine of the greatest latitude. Multiply each by the Cosine of the other, divide by the Radius, and add or subtract the results. That is exactly what is given here too. For the first rule of three goes like this:}{इति\Dn{} इह विक्षेपमण्डलपार्श्वभ्रमणवृत्तनाभ्युच्छ्रयानयनयुक्तिज्याद्वयसंयोगवियोगयुक्त्यन्तर्भूतैव\Dn{} इह विषुवत्स्थे पाते कर्म च तदेव\Dn{} तदा योगवियोगयोग्यायोर्गुणयोरेकः परमापक्रमः, इतरश्च परमविक्षेप एव\Dn{} तत्र तयोः परस्परकोटिगुणनं, त्रिज्यया हरणं, फलयोः संयोजनं वियोजनं, वा कर्म\Dn{} इहोक्तमपि तदेव, एवं ह्यत्र प्रथमत्रैराशिकम्\Dn{}}
\Row{\PrEn{L117}{117}If the hypotenuse from the center of the sphere of the stars to the tip of the ecliptic pole is one Radius and its base, the height of that pole, equals the Sine of the greatest declination, what is the base for the portion of that same radius equal to the Cosine of the greatest latitude? And the second goes like this: if the radius of the ecliptic out to the solstice has an upright equal to the day radius at the solstice, what upright does the radius of the circle on which the inclined circle’s pole turns, equal to the Sine of the greatest latitude, give? So here too you multiply the Sines of the greatest declination and greatest latitude each by the Cosine of the other and divide by the Radius. Add the results when the node is at the northern equinox and subtract them when it is at the other. Otherwise the operation is the same in both cases. The first of these rules of three is always the same when finding the Moon’s greatest declination at a given moment. When the node has a base, there is something more to do after adding or subtracting the results of the two rules of three: add the square of the base result to the square of what you got and take the square root. Here is what changes in the second rule of three: if the radius out to the ecliptic’s solstice gives an upright equal to the day radius at the solstice, what upright does the portion of the radius of the circle of greatest latitude give, the portion picked out in that same direction by the base and upright results?}{यदि भगोलमध्याद् राशिकूटान्तस्य व्यासार्धकर्णस्य परमापक्रमज्यातुल्या राशिकूटोन्नतिर्भुजा तदा तस्मिन्नेव व्यासार्धे परमविक्षेपकोटितुल्यस्यांशस्य कियतीति\Dn{} यद्ययनाग्रस्यापक्रममण्डलव्यासार्धकर्णस्यान्त्यद्युज्यातुल्या कोटिः, तदा विक्षेपमण्डलपार्श्वभ्रमणवृत्तस्य व्यासार्धस्य परमविक्षेपतुल्यस्य कियतीति द्वितीयम्\Dn{} तेनात्रापि परयोः क्रान्तिविक्षेपयोः परस्परकोटिगुणनं, त्रिज्याहरणं च क्रियते\Dn{} उदग्विषुवत्स्थे पाते फलयोः संयोजनमितरस्थे वियोजनं चेत्युभयत्राभिन्नमेव कर्म\Dn{} अनयोः प्रथमत्रैराशिकं तात्कालिकेन्दुपरमापक्रमानयने सर्वदापि समानम्\Dn{} \PrSa{L117}{117}पातभुजायां सत्यां त्रैराशिकद्वयफलसंयोगवियोगतोऽतिरिक्तं कर्म तद्भुजावर्गयोगमूलीकरणमपि स्यात्\Dn{} द्वितीयत्रैराशिके चायं विशेषः— यद्यपमण्डलानयनान्तस्य व्यासार्धस्यान्त्यद्युज्यातुल्या कोटिः, तदा तत्समानदिशः परमविक्षेपवृत्तव्यासार्धस्य भुजाकोटिफलतुल्यांशस्य कियतीति\Dn{}}
\Row{In the first rule of three it is the Cosine of the greatest latitude alone that multiplies the greatest declination. Not the corresponding upright of the other quantity to be added, the upright result. So the fruit of the wish in the first rule of three is always the same. Find it once and keep it. Or learn it from your teacher.}{प्रथमत्रैराशिके परमापक्रमस्य परमविक्षेपकोटिरेव गुणकारः\Dn{} न पुनः योगयोग्ययोरितरस्य कोटिफलस्य कोटिः\Dn{} अतः प्रथमत्रैराशिकेच्छाफलमपि तुल्यमेव सदा इति सकृदानीयावधार्यमेव\Dn{} तच्छ्रोतव्यं वा गुरोः\Dn{}}
\Row{But just what are the base and upright results here? Here is the answer. We showed a circle earlier whose radius equals the Sine of the greatest latitude and whose center lies on the string tied to the two poles of the ecliptic. The two results are just the Sine and Cosine of the pole of the inclined circle as it goes around on that circle. Its distance from the crossing of the circle of greatest latitude with the circle through the ecliptic pole and the solstice is the base. Its distance from the circle through the ecliptic pole and the equinox is the upright. That is precisely why, to get the two quantities on that circle, we multiply the Sine and Cosine of the node reckoned from the equinox by the Sine of the greatest latitude and divide by the Radius.}{कथंभूते पुनरिह दोः कोटिफले?\Dn{} उच्यते— यदिह प्रागेव प्रदर्शितं परमविक्षेपतुल्यव्यासार्धवृत्तं राशिकूटद्वयबद्धसूत्रस्थनाभिकं, तत्र भ्रमतो विक्षेपमण्डलपार्श्वस्य भुजाकोटिज्ये एव ते\Dn{} तस्य राशिकूटायनस्पृष्टमण्डलपरमविक्षेपवृत्तसम्पाताद्विप्रकर्षो भुजा, राशिकूटविषुवत्स्पृष्टमण्डलविप्रकर्षः कोटिः\Dn{} तत एव तद्वृत्तनिष्पादनाय सायनपातदोःकोटिज्ययोः परमविक्षेपगुणनं त्रिज्यया हरणं च क्रियते\Dn{}}
\Row{It is the same here as when working out the true position: the radius of the circle of high and low and the Radius serve as multiplier and divisor to give the base and upright results on the circle to which they belong. The hypotenuse is found the same way in both cases too. But the upright result here is slanting, so it becomes smaller when the second rule of three straightens it. There, the upright result is always applied to a gap of one Radius between the orbit circle and the circle of high and low. Here it is applied to the gap between the axle of the sphere and the center of the latitude circle, which is what the first rule of three gives us. That is always the same. The hypotenuse is the square root of the sum of the squares of that quantity, corrected by the upright result, and of the base result.}{तथैवेदम्\Dn{} यथा स्फुटकर्मण्युच्चनीचवृत्तव्यासार्धत्रिज्याभ्यां गुणहाराभ्यां स्वपरिधिगतदोःकोटिफलनिष्पादनं कर्णानयनमप्युभयत्र समानम्\Dn{} किन्तु अत्र कोटिफलस्य तिर्यक्त्वाद् द्वितीयत्रैराशिकेन तदृजूकरणे तस्याल्पत्वं स्यात्\Dn{} तत्र कक्ष्यामण्डलोच्चनीचवृत्तान्तरे व्यासार्धतुल्य एव सदा कोटिफलं संस्क्रियते\Dn{} अत्र गोलाक्षदण्डविक्षेपवृत्तकेन्द्रान्तरे तदिह प्रथमत्रैराशिकानीतम्\Dn{} तत् सदा तुल्यमेव\Dn{} कोटिफलसंस्कृतस्य तस्य दोःफलस्य च वर्गयोगमूलं कर्णः\Dn{}}
\Row{\PrEn{L118}{118}This equals the Sine drawn from the pole on the side of the equator to the tip of the pole of the inclined circle. And that equals the greatest distance between the equator and the inclined circle. For two circles on the same sphere, both centered at the center of the solid sphere, the greatest distance between them equals the distance between their poles. To show this, set up a wooden sphere divided into eight sections by three lines, one east–west, one south–north, and one level across. Set a hoop of the same size, made out of bamboo rods or the like, along one of the lines. Brace the hoop and sphere at one pair of opposite crosses, take hold at the other pair, and turn the hoop. As the parts you are holding move farther and farther from their original crosses, the poles of the hoop move just that much farther from the crossings of the two lines at right angles to the original line. You can establish this by reasoning out the measurements too. The two poles of a circle must always be a quarter turn away from it on the sphere.}{तत्तुल्या हि घटिकामण्डलपार्श्वस्थध्रुवात् प्रवृत्ता विक्षेपमण्डलपार्श्वाग्रज्या\Dn{} सा च घटिकामण्डलविक्षेपमण्डलपरमान्तरालतुल्या\Dn{} समानगोलगयोः गोलघनमध्यनाभिकयोर्मण्डलयोः परमान्तरालतुल्यत्वात् पार्श्वान्तरस्य तत्प्रदर्शनाय दारुमयं गोलं पूर्वापरदक्षिणोत्तरसमतिरश्चीनरेखात्रयविभक्ताष्टखण्डं विन्यस्यैकस्यां रेखायां वंशशलाकादिकृतं तत्तुल्यं मण्डलं विन्यस्य उभयोः प्रतिस्वस्तिकयोरवष्टभ्यान्ययोः प्रतिस्वस्तिकयोर्गृहीत्वा भ्रामयेत्\Dn{} \PrSa{L118}{118}भ्राम्यमाणस्य तस्य गृहीतभागयोः तत्स्वस्तिकाभ्यां विप्रकर्षो यथा यथा वर्धते तथा तथैव तद्रेखाविपरीतरेखयोः सम्पाताभ्यां मण्डलपार्श्वयोरपि विप्रकर्षो वर्धते इत्येतद् युक्त्या परिमायापि निर्णेतुं शक्यम्\Dn{} मण्डलात् तत्पार्श्वाभ्यां सदापि गोलपादान्तरिताभ्यां भाव्यम्\Dn{}}
\HeadD{The shift of the solstices}
\Row{As the node moves, the two solstices and the two equinoxes of the inclined circle will also shift away from those of the ecliptic. And so the verse says:}{यतः अपक्रममण्डलायनाभ्यां विषुवद्भ्यां च विक्षेपमण्डलायनयोः विषुवतोरपि पातवशाच्चलनं स्यात्\Dn{} तदुक्तम्—}
\VerseQ{Multiply the base result by the Radius and divide by that declination: this is the shift of the solstices. \Src{\emph{Tantrasaṅgraha}}}{‘त्रिज्याघ्नं दोःफलं भक्तं तया चलनमायनम्’}
\Row{Multiply the base result just mentioned by the Radius and divide by the greatest declination at that moment, the quantity we found as the hypotenuse here. What comes out is the shift of the solstices of the inclined circle. Add it to the Moon’s longitude reckoned from the equinox when the node, also reckoned from the equinox, is in the signs beginning with Libra. When the node is in the signs beginning with Aries, subtract it from the Moon’s longitude reckoned from the equinox.}{इति\Dn{} अत्रोक्तं भुजाफलं त्रिज्यया हत्वा अत्र कर्णतयानीतया तात्कालिकपरमक्रान्त्या हरेत्\Dn{} तत्र लब्धं विक्षेपमण्डलस्य अयनचलनम्\Dn{} तच्च सायने पाते जूकादिगे सायने विधौ धनं कुर्यात्\Dn{} मेषादिगे पाते सायनचन्द्राद् विशोधयेत्\Dn{}}
\Row{\Mk{mL45.286}{722}{722}{0}{0}Here is the rule of three: take the two circles on the surface of the sphere that meet at the pole, one reaching the pole of the inclined circle and the other the pole of the ecliptic. If the gap between them equals the base result on a circle whose radius is the greatest declination at that moment, how much is it on the equator, whose radius is the Radius? The shift of the equinoxes is exactly the same as the shift of the solstices. For each equinox stands three signs away from its own solstice. But if there is no shift of the solstices, use the Sine of the Moon’s longitude corrected by this shift and the greatest declination at that moment to find the true Sine of the declination by a rule of three. The divisions into hemispheres, solstitial halves, and quadrants depend entirely on the two prescribed shifts of the solstices. All of this follows by the very same principles as the reasoning for the true positions in the chapter on the reckoning of time.}{अत्रेदं त्रैराशिकं— यदि ध्रुवसंश्लिष्टयोः विक्षेपापक्रममण्डलपार्श्वप्रापिणोर्गोलपृष्ठगतयोर्मण्डलयोर्विवरं तात्कालिकपरमक्रान्तिव्यासार्धमण्डले भुजाफलतुल्यं, तदा त्रिज्यातुल्यव्यासार्धे घटिकामण्डले कियतीति\Dn{} अयनचलनमेव विषुवच्चलनमपि\Dn{} स्वस्वायनाद् राशित्रयान्तरितत्वात् स्वस्वविषुवतः\Dn{} अयनचलनाभावे तु एतत्संस्कृतचन्द्रबाहुज्यायाः तात्कालिकपरमक्रान्त्या त्रैराशिकेन स्फुटापक्रमज्यानेया\Dn{} गोलायनपदविभागश्च विहितोभयायनचलनवशादेव\Dn{} एतत् सर्वं कालक्रियापादोक्तस्फुटयुक्तिन्यायेनैव सिद्धम्\Dn{}}
\Row{We gave this rule for finding the ecliptic zenith distance in our work on the Moon’s shadow:}{यद् दृक्क्षेपानयनमुक्तमस्माभिश्चन्द्रच्छायाविषये प्रबन्धे—}
\VerseQ{\Mk{mL45.293}{723}{724}{0}{0}Multiply the Sine of the geographical latitude by the day radius at the solstice and divide by the Radius. Multiply the Sine of the colatitude by the Cosine of the time ascendant and divide by 8,452. \Src{\emph{Tantrasaṅgraha}}}{‘अन्त्यद्युज्याहताक्षाद्यं त्रिज्याप्तं यश्च लम्बकः\Dn{}\\ काललग्नोत्थकोटिघ्नः करार्थाब्ध्युरगैर्हृतः\DDn{}}
\VerseQ{\PrEn{L119}{119}The ecliptic zenith distance is the difference of these results when the time ascendant is in the signs beginning with Cancer, and their sum when it is in those beginning with Capricorn. When taking the difference, if the result from the colatitude is greater, the ecliptic zenith distance is north. Otherwise it is always south.}{\PrSa{L119}{119}दृक्क्षेपस्तद्भिदैक्यं च काले कर्किमृगादिगे\Dn{}\\ विश्लेषे लम्बजाधिक्ये सौम्यो याम्योऽन्यदा सदा\DDn{}’}
\Row{\Mk{mL45.295}{0}{0}{207}{207}The same principle is to be applied there too. What we are finding here is the elevation of the ecliptic pole, since the ecliptic zenith distance equals it. There too, “Multiply the Sine of the geographical latitude by the day radius at the solstice and divide by the Radius” gives precisely the height of the center of the day circle of the ecliptic pole. That is one piece. The other is the product of the Sines of the greatest declination and the local colatitude and the Cosine of the time ascendant, divided by the square of the Radius. When the time ascendant is in the signs beginning with Capricorn, their sum is the Sine of the altitude of the ecliptic pole. In the signs beginning with Cancer, take their difference. When taking the difference, if the second piece is greater, the remainder is the Sine of the altitude of the southern ecliptic pole. The highest point of the ecliptic is in the opposite direction. The altitude Sine of the pole above the horizon and that of the other pole below the horizon are always equal.}{इति तत्राप्ययमेव न्यायो योज्यः\Dn{} अत्र राशिकूटोन्नतिरेवानीयते, तत्तुल्यत्वाद् दृक्क्षेपस्य\Dn{} तत्रापि राशिकूटद्युज्यावृत्तनाभ्युच्छ्रय एव ‘अन्त्यद्युज्याहताक्षाद्यं त्रिज्याप्तम्’ इत्यनेनानीयते\Dn{} स एकः खण्डः\Dn{} परमापक्रमस्वदेशलम्बककाललग्नकोटिघातात् त्रिज्यावर्गाप्तः इतरः खण्डः\Dn{} मृगादिगे काललग्ने तयोर्योगो राशिकूटशङ्कुः\Dn{} कर्क्यादिगे तु वियोगः\Dn{} वियोगे द्वितीयखण्डाधिक्ये शिष्टो याम्यराशिकूटशङ्कुः\Dn{} तद्वैपरीत्येन दृक्क्षेपलग्नदिग्\Dn{} एकस्य क्षितिजादूर्ध्वगतः शङ्कुरितरस्य क्षितिजादधोगतश्च सदापि तुल्यावेव\Dn{}}
\Row{Why do we not square the declination from the base of the time ascendant, and so on? Because we can get the ecliptic zenith distance without it. The ecliptic zenith distance equals the Sine of the altitude of the pole of the ecliptic, not the Sine of the distance from the southern or northern cross to that pole. The ecliptic zenith circle runs down and up relative to the observer, and its crossing with the ecliptic is the highest point of the ecliptic. So the Sine of the altitude of the ecliptic pole equals the shadow at that highest point. For the gap between the zenith and the horizon along the ecliptic zenith circle and the gap between the highest point of the ecliptic and the ecliptic pole are both a quarter circle. And the hypotenuse, being slanting, is not a gnomon. So there is no need to add the square of this gnomon and the square of the declination from the base of the time ascendant, and so on.}{कुतोऽत्र काललग्नभुजापक्रमवर्गीकरणादिकं न क्रियते\Dn{} तद्विनैव दृक्क्षेपसिद्धेः\Dn{} यतो राशिकूटशङ्कुतुल्य एव दृक्क्षेपः, न पुनर्याम्योदग्स्वस्तिकराशिकूटान्तरज्यातुल्यः\Dn{} दृक्क्षेपमण्डलस्य द्रष्ट्रपेक्षया अधऊर्ध्वत्वात् तस्यापक्रममण्डलसम्पातस्य दृक्क्षेपलग्नत्वाद् राशिकूटशङ्कुरेव तच्छायातुल्यः, यतो दृक्क्षेपमण्डलगतं खमध्यक्षितिजान्तरालं, दृक्क्षेपलग्नराशिकूटान्तरालं च मण्डलचतुर्भागतुल्यं, कर्णस्य च तिर्यक्त्वान्न शङ्कुत्वम्, अतोऽस्य शङ्कोः काललग्नभुजापक्रमस्य च वर्गयोगादिकं न कार्यम्\Dn{}}
\Row{Or else this is just the procedure for finding the gnomon given in “Multiply the Sine you want on its own day circle” and the rest. Here the piece of the gnomon that corresponds to the Earth Sine is found first. That is because the Sine of the declination of the ecliptic pole equals the day radius at the solstice. Multiply the Sine of the geographical latitude by that and divide by the Sine of the colatitude to get the Earth Sine on the day circle. Multiply this in turn by the Sine of the colatitude and divide by the radius. That gives the piece of the gnomon corresponding to the Sine on the day circle between the horizon and the six o’clock circle. Leave out both the multiplication and the division by the Sine of the colatitude, and the multiplier for the Sine of the geographical latitude is just the day radius at the solstice, and the divisor is just the Radius. The result is the height of the center of the day circle of the pole of the ecliptic. By the reasoning already given, this is just one rule of three.}{यद्वा स्वाहोरात्रेष्टज्यामित्याद्युक्तशङ्क्वानयनमेवेदम्\Dn{} अत्र क्षितिज्यासम्बन्धी शङ्कुखण्डः प्रथममानीयते\Dn{} राशिकूटापक्रमस्यान्त्यस्वाहोरात्रतुल्यत्वात्\Dn{} तेन गुणितामक्षज्यां लम्बकेन हृत्वा हि स्वाहोरात्रगता क्षितिज्यावाप्यते\Dn{} तस्या अप्यवलम्बकहताया विष्कम्भार्धेन लब्धः क्षितिजोन्मण्डलान्तरालस्वाहोरात्रेष्टज्यासम्बन्धी शङ्कुः\Dn{} तत्र लम्बकगुणनहरणयोः अकरणेऽन्त्यद्युज्यैवाक्षज्याया गुणकारः, त्रिज्यैव भागहारः\Dn{} फलं राशिकूटद्युज्यावृत्तनाभ्युच्छ्रयः\Dn{} पूर्वोक्तयुक्त्यैकमेवेदं त्रैराशिकम्\Dn{}}
\Row{\PrEn{L120}{120}For the other piece, the breaths between the time you want and the time when the ecliptic pole meets the six o’clock circle are exactly the minutes in the arc of the Cosine of the time ascendant. So multiply its Sine by the day radius, which equals the Sine of the greatest declination, and divide by the Radius. This gives the Sine you want on the day circle, taken from the six o’clock circle. That too is to be multiplied by the Sine of the colatitude and divided by the radius. So the Sines of the colatitude and the declination are the multipliers, and the square of the Radius is the divisor. Since the colatitude varies, you must actually do the multiplication by its Sine. But reduce the multiplier, the Sine of the greatest declination, and the divisor, the square of the Radius, by the principle used in abridged treatises. Here is the rule of three: if the square of the Radius is the divisor when the Sine of the greatest declination is the multiplier, what is the divisor when the multiplier is 1? The divisor that comes out is 8,452. That is why we said, “Multiply the Sine of the colatitude by the Cosine of the time ascendant and divide by 8,452.”}{खण्डान्तरानयने तु इष्टकालराशिकूटोन्मण्डलसंयोगकालयोरन्तरालासव एव काललग्नकोटिचापकलाः\Dn{} \PrSa{L120}{120}ततस्तज्ज्यां परमापक्रमतुल्येन स्वाहोरात्रेण हत्वा त्रिज्यया हृत्वा उन्मण्डलात् प्रवृत्ता स्वाहोरात्रेष्टज्या लभ्यते\Dn{} साप्यवलम्बकाहता विष्कम्भार्धेन भाज्या\Dn{} तत्र लम्बकापक्रमौ गुणकारौ, त्रिज्यावर्गश्च भागहारः\Dn{} तत्र लम्बकस्य अनित्यत्वात् तद्धननं कार्यमेव\Dn{} परमापक्रमस्य गुणकारस्य त्रिज्यावर्गस्य भागहारस्य च लघुतन्त्रन्यायेनाल्पीकरणं कार्यम्\Dn{} तत्रेदं त्रैराशिकं— यदि परमापक्रमगुणकारे त्रिज्यावर्गो भागहारः तदा रूपे गुणकारे कियानिति\Dn{} लब्धो हारः करार्थाब्ध्युरगसङ्ख्यः, अत उक्तं— ‘यश्च लम्बकः काललग्नोत्थकोटिघ्नः करार्थाब्ध्युरगैर्हृत’ इति\Dn{}}
\HeadD{The bright part of the Moon}
\Row{The sum or difference of the two results is the Sine of the altitude of the pole of the ecliptic. The elevation of the Moon’s horn, too, follows the deflection. When there is latitude, there is also a third deflection, in the direction opposite to it. The \emph{Mānasa} puts it this way:}{फलयोः संयोगो वियोगो वा राशिकूटशङ्कुरिति, चन्द्रस्य शृङ्गोन्नतिरपि वलनानुसारिणी\Dn{} विक्षेपे सति तद्विपरीतदिक्कं तृतीयमपि वलनं स्यात्\Dn{} तदुक्तं मानसे—}
\VerseQ{\Mk{mL45.328}{725}{725}{0}{0}The true deflection is the deflection corrected by \Fr{1}{180} of the latitude.}{‘विक्षेपव्योमधृत्यंशसंस्कृतं वलनं स्फुटम्\Dn{}’}
\Row{That is rough, because the master was aiming for a shortcut. Besides, the elevation of the horn as given by Bhāskara, Muñjāla, and the others agrees with what you see only when the Moon is on the prime vertical, nowhere else. For what it tells you is how far east and west the horns lie from the north–south line through the center of the Moon’s disk. But the elevation of the horn is the distance of the horns from the line straight across the vertical circle. A horn can be elevated even when the bases of the Sun’s and Moon’s shadows are equal. In their drawing the tips of the horns would then be level. For when the two bases run in the same direction, their difference is what is taken as the base in the drawing, and that difference is zero. So the elevation of the horn measured with respect to the vertical circle is something different. The \emph{Tantrasaṅgraha} shows how to find it:}{इति\Dn{} तत् स्थूलं लाघविकत्वाद् आचार्यस्य\Dn{} किञ्च भास्करमुञ्जालाद्युक्ता शृङ्गोन्नतिः सममण्डलस्थ एव शशिनि संवदते, नान्यत्र\Dn{} यतश्चन्द्रबिम्बमध्यदक्षिणोत्तरसूत्रात् तच्छृङ्गयोः प्राक् पश्चाच्च विप्रकर्ष एव तत्र ज्ञायते\Dn{} दृङ्मण्डलसमतिरश्चीनसूत्राच्छृङ्गयोर्विप्रकर्ष एव हि शृङ्गोन्नतिः\Dn{} सा च रवीन्द्वोः छाया भुजासाम्येऽपि स्यात्\Dn{} तदुक्तपरिलेखने तदा समे एव शृङ्गाग्रे\Dn{} समदिक्कयोर्भुजयोर्विश्लेष एव परिलेखने बाहुत्वेनेष्टत्वात् तस्य शून्यत्वात्\Dn{} तस्माद् दृङ्मण्डलानुसारिणी शृङ्गोन्नतिरन्यादृशी\Dn{} तदानयनं च तन्त्रसङ्ग्रहे प्रदर्शितम्—}
\VerseQ{From the difference between the Moon and Sun after correction for parallax in longitude, find the Sine and arrow. Multiply that Sine by the arrow for the Moon’s parallax in latitude, divide by the Radius, and subtract the result from the Sine.}{‘कृतलम्बनचन्द्रार्कविवराज्ज्याशरौ नयेत्\Dn{}\\ तज्ज्यामिन्दुनतीषुघ्नां त्रिज्याप्तां गुणतस्त्यजेत्\DDn{}}
\VerseQ{Take the square root of the difference between the square of the arrow for the parallax in latitude and the square of the result just found, and add it to the arrow. The Sine and arrow after these corrections are said to be derived from the separation.}{नतीषुफलकृत्योश्च भेदान्मूलमिषौ क्षिपेत्\Dn{}\\ गुणबाणौ तथाभूतावुच्येते विवरोद्भवौ\DDn{}}
\VerseQ{\PrEn{L121}{121}Take three quantities: the difference between the arrow derived from the separation and the arrow for the Sun’s parallax in latitude, the Sine derived from the separation, and the difference between the Sines of their parallaxes in latitude.}{\PrSa{L121}{121}विवरोत्थशरस्यार्कनतिबाणस्य चान्तरम्\Dn{}\\ अन्तरज्या च या यच्च नतिज्याविवरं तयोः\DDn{}}
\VerseQ{\Mk{mL45.342}{0}{0}{208}{208}When the parallaxes in latitude of the Moon and Sun run in different directions, take their sum instead. The square root of the sum of the squares of the three quantities is the true distance between the disks.}{योग एव दिशोर्भेदे नत्योस्तत्र शशीनयोः\Dn{}\\ त्रयाणां वर्गयोगस्य मूलं बिम्बान्तरं स्फुटम्\DDn{}}
\VerseQ{When the difference between the Moon and Sun after correction for parallax in longitude exceeds three signs, take only the Sine of half the difference, not its arrow.}{कृतलम्बनचन्द्रार्कविवरे भत्रयाधिके\Dn{}\\ तदन्तरदलस्यैव ज्या ग्राह्या न शरस्तदा\DDn{}}
\VerseQ{Set down the Sine twice. Multiply the two copies separately by the arrows for the Sun’s and Moon’s parallaxes in latitude and divide each by the Radius. Subtract each result from its own copy and add the remainders. This is the Sine derived from the separation here.}{रवीन्दुनतबाणघ्ना द्विष्ठा त्रिज्याहृता पृथक्\Dn{}\\ योज्ये स्वस्वफलोने ते जीवा सैवान्तरोद्भवा\DDn{}}
\VerseQ{Take the square roots of the differences between the squares of the parallax arrows and the squares of their respective results. The difference of these roots is the second quantity. The last, as before, is the sum or difference of the parallaxes in latitude.}{नतीषुफलकृत्योर्ये भेदमूले तदन्तरम्\Dn{}\\ द्वितीयं चरमः प्राग्वन्नतियोगो भिदापि वा\DDn{}}
\VerseQ{\Mk{mL45.346}{0}{0}{209}{209}Here too, the square root of the sum of the three squares is the distance between the disks. In every case, twice the arc of half that distance is the angular separation.}{त्रयाणामपि वर्गैक्यमूलं बिम्बान्तरं तदा\Dn{}\\ सदा बिम्बान्तरार्धस्य चापं द्विगुणमन्तरम्\DDn{}}
\VerseQ{\Mk{mL45.347}{726}{726}{0}{0}In the circle of the Sun and Moon through the observer and the two centers, multiply the Sine and Cosine of that separation by the observer’s hypotenuse for the Moon.}{रवीन्द्वोर्वलये तत्र द्रष्टृमध्योभयस्पृशि\Dn{}\\ तद्बाहुज्या च कोटिज्या चन्द्रदृक्कर्णताडिता\DDn{}}
\VerseQ{Divide the base and upright results by the observer’s hypotenuse for the Sun in yojanas. With those two results and the Radius, find the hypotenuse and use it to get the base result by the principle of the fast correction.}{भुजाकोटिफले भक्ते रविदृक्कर्णयोजनैः\Dn{}\\ ताभ्यां त्रिभज्यया कर्णाच्छीघ्रन्यायेन दोःफलम्\DDn{}}
\VerseQ{\Mk{mL45.349}{0}{0}{210}{210}Turn that result into its arc and always add it to the arc between the disks here. As for the upright result, add it to the Radius in the half beginning with Cancer and subtract it in the half beginning with Capricorn. \Src{\emph{Tantrasaṅgraha}}}{चापितं धनमेवात्र बिम्बान्तरधनुष्यदः\Dn{}\\ कर्क्येणादौ त्रिभज्यायां स्वर्णं कोटिफलन्त्विह\DDn{}}
\VerseQ{It is only to find the size of the bright part that we take the separation of the Sun and Moon this way. Then take the Versed Sine, but in an even quadrant take the ordinary Sine.}{सितमानार्थमेवैवं रवीन्द्वन्तरमिष्यते\Dn{}\\ उत्क्रमज्या ततो ग्राह्या क्रमज्या च समे पदे\DDn{}}
\VerseQ{\Mk{mL45.351}{0}{0}{211}{211}Multiply the arrow by the measure of the disk, or, if the separation exceeds a quadrant, multiply the Sine with the Radius added by that measure. Divide by the full diameter. That is the bright part.}{बिम्बमानाहताद्बाणात् त्रिज्याढ्याच्च पदाधिके\Dn{}\\ तद्गुणात् कृत्स्नविष्कम्भभक्तमेव सितं तदा\DDn{}}
\HeadD{The horns and the drawing}
\VerseQ{Find the base of the Sun’s shadow as before, and the Moon’s from its own Sine of the amplitude and base of the gnomon. The base of the gnomon is northward when the planet is in the unseen half of the sphere.}{प्राग्वच्छायाभुजां भानोः स्वाग्राभ्यां च विधोर्नयेत्\Dn{}\\ शङ्क्वग्रं सौम्यदिक्कं स्याद् अदृश्यार्धगते ग्रहे\DDn{}}
\VerseQ{\PrEn{L122}{122}In finding the observer’s hypotenuse, include the result from the gnomon here too. Multiply the Radius by each shadow base and divide by the corresponding shadow. This gives the two quantities on the horizon.}{\PrSa{L122}{122}दृक्कर्णानयने शङ्कोः फलमप्यत्र योजयेत्\Dn{}\\ व्यासार्धात् तद्धताच्छायाभक्ते क्षितिजगे उभे\DDn{}}
\VerseQ{Add the arcs of the two, or take their difference, as the reasoning requires. Add when the shadow bases point in different directions; take the difference when they point in the same direction.}{योगस्तद्धनुषोः कार्यो यथा युक्त्यन्तरं तथा\Dn{}\\ छायाबाह्वोर्दिशोर्भेदे योगः साम्येऽन्तरं तथा\DDn{}}
\VerseQ{If the Moon’s base is the one left after subtraction, reverse the direction. In all other cases of addition or subtraction, take the Sun’s own direction.}{विश्लेषे चन्द्रबाहुश्चेत् शिष्टः स्याद् व्यत्ययेन दिक्\Dn{}\\ सूर्यस्यैव ततोऽन्यत्र ग्राह्या दिग् योगभेदयोः\DDn{}}
\VerseQ{Multiply the Sine of the zenith distance of each by its distance from the center of the Earth and divide by the observer’s hypotenuse for it. This gives the accurate Sines of the zenith distances of the Sun and Moon for an observer on the Earth’s surface.}{स्वभूम्यन्तरनिघ्ना स्वा दृग्ज्या दृक्कर्णभाजिता\Dn{}\\ अर्केन्द्वोः सुस्फुटा दृग्ज्या द्रष्टुर्भूपृष्ठगस्य हि\DDn{}}
\VerseQ{Multiply the Sun’s Sine of the zenith distance by the Sine of the difference of the arcs of the bases and divide by the Radius. Then multiply by the radius of the Moon’s disk and divide by the base for the distance between the disks.}{बाहुचापान्तरज्याघ्ना दृग्ज्या त्रिज्याहृता रवेः\Dn{}\\ चन्द्रबिम्बार्धनिघ्नाथ बिम्बान्तरभुजा हृता\DDn{}}
\VerseQ{\Mk{mL45.358}{0}{0}{212}{212}The result is the elevation or depression of the Moon’s horn, expressed as a Sine. Take twice the arc of half the square root of the sum of the three squares.}{उन्नतिश्चन्द्रशृङ्गस्य नतिर्वार्धगुणात्मिका\Dn{}\\ वर्गत्रयैक्यमूलस्य दलस्य द्विगुणं धनुः\DDn{}}
\VerseQ{The Sine of that arc is what we call the base for the distance between the disks here.}{यत्तस्य बाहुजीवात्र बिम्बान्तरभुजोदिता\DDn{}}
\VerseQ{Draw a circle with the radius of the Moon’s disk, and draw two lines in it to mark the directions. Then from the western end of the east–west line lay off the elevation of the horn, expressed as a Sine as before.}{चन्द्रबिम्बार्धमानेन लिखेद् वृत्तं तु तद्गते\Dn{}\\ रेखे द्वे दिग्विभागार्थं प्रत्यग्रेखाग्रतः पुनः\Dn{}\\ नीत्वा शृङ्गोन्नतेर्मानं प्राग्वदर्धगुणात्मकम्\DDn{}}
\VerseQ{Lay it off toward the Sun as seen from the Moon, reversing the direction at the eastern end. Mark a point on the Moon’s circumference and draw a line. Lay off the bright part along that line.}{चन्द्रादर्कदिशीन्दोस्तु परिधौ प्राग्विपर्ययात्\Dn{}\\ बिन्दुं कृत्वा लिखेद्रेखां तन्मार्गेण सितं नयेत्\DDn{}}
\VerseQ{Start from the western end in the bright half of the month and from the eastern end in the dark half. Mark a point where the bright part ends. \Src{\emph{Tantrasaṅgraha}}}{प्रत्यगग्रात् सिते पक्षे प्रागग्रादसितेऽपि च\Dn{}\\ सितान्ते बिन्दुमाधाय तिर्यग्रेखाग्रयोस्ततः\DDn{}}
\VerseQ{Then mark points at the two ends of the line across, and draw a circle with the points on its rim. Show the Moon, with the elevation of its horn, as the figure between the circles.}{बिन्दू कृत्वा लिखेद् वृत्तं बिन्दवो नेमिगा यथा\Dn{}\\ वृत्तान्तराकृतिश्चन्द्रः शृङ्गोन्नत्या प्रदर्श्यताम्\DDn{}}
\VerseQ{When the two are in different halves of the sky, reverse the direction of the Sun’s base. Here too, lay off the bright part inward from the side nearer the Sun.}{व्यस्तदिक्कोऽर्कबाहुः स्यात् तयोर्नानाकपालयोः\Dn{}\\ प्रत्यासन्नरवेर्भागाद् इहाप्यन्तर्नयेत्सितम्\DDn{}}
\VerseQ{\PrEn{L123}{123}Or lay off the dark part from the other side. Everything else is as stated. \Src{\emph{Tantrasaṅgraha}}}{\PrSa{L123}{123}अन्यस्मादसितं वापि सर्वमन्यद्यथोदितम्\DDn{}’}
\HeadD{Why the disk separation rule works}
\Row{The first eight and a half anuṣṭubh verses show how to find the distance between the disks, since that is the basis both for finding the size of the bright part and for finding the deflection of the circle through both bodies from the vertical circle. The first four verses give the general rule; the rest give the special rule. When the observer is at the center of the solid Earth and the Moon has no latitude, the true difference between the two longitudes is itself the arc between the disks. Its full chord is the distance between the disks. Even when there is latitude, the distance can be found by the same reasoning about the gap between two circles as for the ecliptic zenith distance.}{इति\Dn{} अत्र प्रथमं सार्धेनानुष्टुबष्टकेन बिम्बान्तरानयनं प्रदर्श्यते, तन्मूलत्वात् सितमानस्य, दृङ्मण्डाद् द्विस्पृग्वृत्तवलनस्य च\Dn{} तत्र पद्यचतुष्के सामान्यविधिः; शेषे विशेषविधिः\Dn{} द्रष्टरि घनभूमध्यस्थे चन्द्रे चाविक्षिप्ते द्वयोः स्फुटान्तरमेव बिम्बान्तरधनुः\Dn{} तत्समस्तज्या च बिम्बान्तरम्\Dn{} विक्षेपे सत्यपि दृक्क्षेपवन्मण्डलद्वयान्तरालयुक्त्यैव सिद्धम्\Dn{}}
\Row{What we have in mind here are two circles, one through the line to the true Sun on the ecliptic and one through the line to the true Moon on the ecliptic. They run straight across the ecliptic, are centered at the center of the solid Earth, and cross at the two poles of the ecliptic. They are like the prime vertical of the ascendant and the ecliptic. Here the circle through the Sun’s line and the ecliptic poles corresponds to the prime vertical of the ascendant. The circle through the Moon’s line and the ecliptic poles corresponds to the ecliptic. And the ecliptic here corresponds to the ecliptic zenith circle. Imagine the Sun at the zenith and set out the gaps between the circles, their radii, and the strings or lines for the bases and uprights as before. All the reasoning for the ecliptic zenith distance and the rest can then be carried over to this case.}{अत्रापक्रममण्डलगतार्केन्दुस्फुटसूत्रगम् अपक्रममण्डलसमतिरश्चीनं घनभूमध्यनाभिकं राशिकूटगतसम्पातद्वयं मण्डलद्वयं विवक्षितम्\Dn{} यथा लग्नसममण्डलमपक्रममण्डलं च\Dn{} तत्रादित्यसूत्रगं राशिकूटमण्डलं लग्नसममण्डलवत्\Dn{} चन्द्रराशिकूटमण्डलमपक्रममण्डलवत्\Dn{} अपक्रममण्डलं च दृक्क्षेपमण्डलवत्\Dn{} खमध्यस्थमिव सूर्यं प्रकल्प्य तत्र मण्डलान्तराणि तद्व्यासार्धानि भुजाकोटिसूत्राणि रेखा वा प्राग्वत् प्रकल्प्य दृक्क्षेपादियुक्तयोऽखिला अत्रातिदेश्याः\Dn{}}
\Row{\Mk{mL45.378}{727}{727}{0}{0}Here is how. First find the Sine of the separation between the disks by working backward from the procedure for finding the ecliptic zenith distance. Then find the full chord from it by the principle for dividing up Sines. Take the circle through the Moon and the poles of the ecliptic to stand for the ecliptic. The center of the Moon’s solid disk then stands for the point of the ecliptic on the meridian. The circle through both bodies stands for the meridian. The Sine of the separation between the disks takes the place of the middle Sine. And the Sine of the true difference in longitude takes the place of the ecliptic zenith distance. This last quantity is known here.}{तद्यथा— अत्र प्रथमं बिम्बान्तरालार्धज्या दृक्क्षेपानयनविपरीतकर्मणानीयते\Dn{} तत्समस्तज्या च पुनर्ज्याच्छेदविधानन्यायेन\Dn{} अत्र चन्द्रराशिकूटमण्डले अपक्रममण्डलवत् कल्पिते चन्द्रबिम्बघनमध्यं मध्यलग्नस्थानीयम्\Dn{} द्विस्पृग्वृत्तं दक्षिणोत्तरवत्\Dn{} मध्यज्यास्थाने बिम्बान्तरालार्धज्या\Dn{} दृक्क्षेपस्थाने स्फुटान्तरालार्धज्या च\Dn{} सेह ज्ञाता\Dn{}}
\Row{The latitude here corresponds to the Sine of the distance there between the point of the ecliptic on the meridian and the highest point of the ecliptic. It too is known. The Sine of the separation between the disks is its hypotenuse. That is what we need to find. For that, first find its upright. It corresponds to the ecliptic zenith distance of the point of the ecliptic on the meridian. So find that upright by working backward from the procedure for finding the greatest ecliptic zenith distance from the ecliptic zenith distance of the point of the ecliptic on the meridian.}{तत्र मध्यलग्नदृक्क्षेपलग्नान्तरालगुणवदत्र दृक्क्षेपः\Dn{} स च ज्ञातः\Dn{} बिम्बान्तरालार्धज्या च तत्कर्णः\Dn{} स इह ज्ञेयः\Dn{} तदर्थं तत्कोटिः प्रथममानीयते\Dn{} सा च मध्यलग्नदृक्क्षेपवत् स्थिता\Dn{} ततो मध्यलग्नदृक्क्षेपात् परमदृक्क्षेपानयनविपरीतकर्मणैव तत्कोटिरानेया\Dn{}}
\Row{\PrEn{L124}{124}Here is how. Subtract the square of the latitude from the square of the Radius and take the square root. Multiply the Sine of the true difference in longitude by this, the radius of the circle of the latitude upright, and divide by the Radius. What comes out is the upright we want. It is just the Sine of the true difference in longitude on the circle of the latitude upright. This is like the Sine of the distance between the horizon and the point of the ecliptic on the meridian there: taken on the inclined circle, that Sine is the upright, namely the ecliptic zenith distance of the point of the ecliptic on the meridian. There the Sine is multiplied by the Radius and divided by the radius of the upright. Here it is the reverse: multiply by the radius of the upright and divide by the Radius.}{तच्चैवं— विक्षेपवर्गं त्रिज्याकृतेर्विशोध्य, पदीकृतेन विक्षेपकोटिमण्डलव्यासार्धेन स्फुटान्तरालज्यां हत्वा त्रिज्यया हरेत्\Dn{} तत्रेयं कोटिराप्यते\Dn{} विक्षेपकोटिमण्डलगता स्फुटान्तरालज्यैव सा\Dn{} यथा तत्र क्षितिजमध्यलग्नान्तरालज्या विमण्डलगता मध्यलग्नदृक्क्षेपात्मिका कोटिः\Dn{} \PrSa{L124}{124}सा तत्र त्रिज्याहता कोटिव्यासार्धेन ह्रियते\Dn{} इह तु तद्वैपरीत्येन कोटिव्यासार्धहता त्रिज्यया ह्रियते\Dn{}}
\Row{But for an easier calculation, subtract the multiplier from the divisor. Multiply a copy of the multiplicand by what is left and divide by the divisor. Subtract what comes out from the multiplicand you set down separately. Here the difference between the multiplier and divisor is exactly the arrow for the Moon’s parallax in latitude. The square root of the sum of the squares of this upright and the base, which is the Sine of the latitude, is the Sine of the separation between the disks. The square root of the sum of its square and the square of its own arrow is the full chord between the disks. Here you find the arrow for the separation between the disks by adding to the arrow for the true difference in longitude the amount by which the former exceeds the latter. Not by the rule for dividing up Sines.}{अत्र पुनर्गणितलाघवाय हारकाद् गुणकारं विशोध्य शिष्टेन प्रतिराशि तं गुण्यं सङ्गुणय्य हारकेण हृत्वाप्तं पृथक्स्थाद्\Dn{} गुण्याद् विशोध्यते\Dn{} अत्रेन्दुनतीषु तुल्यं हि गुणहारान्तरम्\Dn{} अस्याः कोट्या बाहोर्विक्षेपज्यायाश्च वर्गयोगमूलं बिम्बान्तरालार्धज्या\Dn{} तत्स्वशरवर्गयोगमूलं बिम्बान्तरसमस्तज्या\Dn{} अत्र स्फुटान्तरशरे ततो बिम्बान्तरशरस्याधिकं भागं प्रक्षिप्य बिम्बान्तरशर आनीयते\Dn{} न पुनर्ज्याच्छेदविधानवत्\Dn{}}
\Row{Just as the circle of the middle Sine lies below the circle of the Sine of the ecliptic zenith distance, here the circle of the Sine of the separation between the disks lies nearer the center of the sphere of the stars than the circle of the Sine of the true difference in longitude. The difference of the arrows is the vertical gap between the two circles. And that is just the upright of the latitude arrow. Add it to the arrow for the true difference in longitude and you have the arrow for the separation between the disks.}{यथा दृक्क्षेपज्यामण्डलादधोगतं मध्यज्यामण्डलं तथात्रापि स्फुटान्तरालार्धज्यामण्डलाद् बिम्बान्तरालार्धज्यामण्डलं भगोलमध्यासन्नम्\Dn{} शरान्तरं च तयोरधऊर्ध्वविवरम्\Dn{} तच्च विक्षेपशरस्य कोटिरेव\Dn{} ततस्तद्युक्तस्फुटान्तरशरो बिम्बान्तरशरः स्यात्\Dn{}}
\HeadD{Other ways to find the chord}
\Row{The upright in the inclined circle is not taken on the circle of the upright that passes through the Moon either. Instead, take it as the separation of the true Sun from the crossing of the line to the true Moon on the ecliptic and the latitude line. Then the square root of the sum of the squares of the upright so taken and its base, the latitude, can be seen to be the hypotenuse, namely the Sine of the separation between the disks. It is also easy to find that upright by subtracting the base of the latitude arrow. For the upright is a little smaller than the Sine of the true difference in longitude. The square root of the difference between the squares of the latitude arrow and its base is the vertical gap between the two. Add just that to the arrow for the true difference in longitude to get the arrow for the separation between the disks. Here is the rule of three: if the line to the true Moon has the Sine of the true difference in longitude as its base, what base does the latitude arrow have? Since what we want is the full chord between the disks, add the three squares and take the square root.}{अत्र विक्षेपमण्डलगता कोटिरपि न चन्द्रस्पृष्टकोटिमण्डले कल्प्यते\Dn{} किन्तु अपक्रममण्डलगतचन्द्रस्फुटसूत्रस्य विक्षेपसूत्रस्य च सम्पाताद् रविस्फुटान्तरालतया, यतस्तत्र कल्प्यमानायाः कोट्यास्तद्बाहुभूतविक्षेपस्य च वर्गयोगपदं बिम्बान्तरालार्धज्याकर्णतया प्रतीयेत\Dn{} तस्या विक्षेपशरबाहुत्यागेनानयनमपि सुगमम्\Dn{} स्फुटान्तरालज्याया ईषन्न्यूनत्वात् तस्याः\Dn{} विक्षेपशरतद्बाहुवर्गान्तरमूलं तयोरूर्ध्वाधोविवरम्\Dn{} ततस्तदेव स्फुटान्तरालशरे क्षेप्यं, बिम्बान्तरशरसिद्ध्यर्थम्\Dn{} यदि चन्द्रस्फुटसूत्रस्य स्फुटान्तरालज्या भुजा, तदा विक्षेपशरस्य कियतीति इह त्रैराशिकम्\Dn{} बिम्बान्तरसमस्तज्यायाः साध्यत्वात् त्रयाणां वर्गयोगः पदीक्रियते\Dn{}}
\Row{If you picture the line to the true Moon as running down and up, the square root of the sum of the square of the Sine of the true difference in longitude and the square of the difference between its arrow and the latitude arrow gives the distance between two crossings: where the line to the true Sun meets the ecliptic in the Moon’s orbit, and where the line to the true Moon meets the latitude line. The square root of the sum of the square of this distance and the square of the latitude is the full chord between the disks, since the center of the Moon’s solid disk is at the tip of the latitude line. For it is the full chord of the minutes of arc between the two lines that extend from the center of the sphere of the stars through the centers of the Moon’s and Sun’s disks.}{चन्द्रस्फुटसूत्रस्याधऊर्ध्वत्वकल्पनायां स्फुटविवरज्यायाः तद्बाणविक्षेपशरान्तरस्य च वर्गयोगमूलम् आदित्यस्फुटसूत्रचन्द्रकक्ष्यापक्रममण्डलसम्पातस्य चन्द्रस्फुटसूत्रविक्षेपसूत्रयोः सम्पातस्य चान्तरालं स्यात्\Dn{} तद्विक्षेपवर्गयोगमूलं च बिम्बान्तरसमस्तज्या स्यात्, विक्षेपाग्रगतत्वाच्चन्द्रबिम्बघनमध्यस्य\Dn{} सा हि भगोलमध्यात् प्रवृत्तयोः चन्द्रार्कबिम्बघनमध्यप्रोतयोः सूत्रयोरन्तरालकलानां समस्तज्या\Dn{}}
\Row{\PrEn{L125}{125}But when the Sun and Moon are more than three signs apart, to show the reasoning, put the midpoint between the two places where the lines to their true positions meet the ecliptic at the zenith. Here too, when there is no latitude, the distance between the disks is just twice the Sine of half the separation. When there is latitude, multiply the Sine of half the separation by the latitude arrow and divide by the Radius. That is the base of the arrow. Find the upright of the arrow from that base too. Subtract the base from twice the Sine of half the separation, then take the square root of the sum of the squares of what is left, the upright of the arrow, and the latitude. That is the distance between the disks. This very same operation also works when the true difference in longitude is less than three signs.}{\PrSa{L125}{125}अर्केन्द्वन्तरे राशित्रयाधिके तु तत्स्फुटसूत्रस्पृष्टयोः अपक्रममण्डलप्रदेशयोर्मध्यं खमध्ये कल्पयित्वा बिम्बान्तरानयनयुक्तिः प्रदर्श्या\Dn{} तत्रापि विक्षेपाभावेऽन्तरालार्धज्याद्विगुणैव बिम्बान्तरम्\Dn{} सति विक्षेपेऽर्धज्यां विक्षेपशरेण हत्वा त्रिज्ययाप्तं तच्छरभुजा\Dn{} तेन शरकोटिं चानीय तद्भुजां द्विगुणाया अर्धज्याया विशोध्य शिष्टस्य शरकोट्याश्च विक्षेपस्य च वर्गयोगमूलं बिम्बान्तरम्\Dn{} स्फुटान्तरे राशित्रयोनेऽपि समानमेवैतत् कर्म\Dn{}}
\Row{For observers on the surface of the Earth, the distance between the disks on their respective spheres of the observer differs from the distance for an observer at the center of the solid Earth only because of parallax in longitude and parallax in latitude. That is just what is said in the \emph{Tantrasaṅgraha}: “The quantity for the center of the Earth is of no use in itself; it was given first here only to make the reasoning easier to explain.” But here both operations are needed, the one given for taking the Moon to be at the highest point of the ecliptic and the one given for taking it to be at the zenith. For both the Sun and the Moon can have parallax in latitude. Only, it is the sum or difference of their two parallaxes that is to be taken as the parallax in latitude here.}{यदिदं घनभूमध्यगतद्रष्टृबिम्बान्तरं, ततो लम्बननतिभ्यामेव भूपृष्ठवर्तिनां स्वस्वदृग्गोलगतबिम्बान्तरस्य विशेषः\Dn{} तदेवाह तन्त्रसङ्ग्रहे— ‘भूमध्यसम्बन्धिनो व्यर्थत्वाद् युक्तिप्रतिपादनलाघवायैव हीह प्रथमं तदुक्तिः’\Dn{} अत्र तु चन्द्रस्य दृक्क्षेपलग्नस्थकल्पनायां खमध्यस्थकल्पनायां च यो विशेष उक्तः तत् कर्मोभयमपि कार्यम्\Dn{} उभयोरपि नतिसम्भवात्\Dn{} किन्तु उभयोर्नतियोगो वियोगो वेह नतित्वेन ग्राह्यः\Dn{}}
\HeadD{Why a horn rises}
\Row{The reasoning for finding the size of the bright part was already shown. Only the reasoning for the elevation of the horn remains. When the Sun and Moon have the same vertical circle, there is not the slightest elevation of the horn. For the two horns are right on the sides of the rim where the visible and invisible halves of the Moon meet. When the Sun’s vertical circle lies to one side of the Moon’s, the horn on that side is raised and the other is lowered.}{अत्र सितमानानयनयुक्तिः पूर्वमेव प्रदर्शिता\Dn{} शृङ्गोन्नतियुक्तिरेव पुनरवशिष्टा\Dn{} तत्र यदा रवीन्द्वोर्दृङ्मण्डलमेकमेव स्यात् तदा न मनागपि शृङ्गोन्नतिः\Dn{} चन्द्रबिम्बदृश्यादृश्यार्धसन्धिगतवलयपार्श्वगतत्वादेव उभयोः शृङ्गयोः\Dn{} अन्यदेन्दुदृङ्मण्डलाद् यद्दिशि रविदृङ्मण्डलं तद्दिक्स्थं शृङ्गमुन्नतम् अन्यद् अवनतं च\Dn{}}
\Row{\Mk{mL45.435}{728}{728}{0}{0}Take the circle centered on the observer that meets the lines of sight to the Sun and Moon. The chord between the disks in that circle pierces the Moon’s surface on its way to the line to the Sun, taken only as far as the Moon’s orbit. Where it pierces the surface is the midpoint of the measured bright part of the Moon. Just as far as this point goes sideways from the vertical circle, the horn is raised or lowered. So that is just what we take as the deflection here. Since it depends on the gap between the vertical circles, we first find that gap on the horizon. Here too, find separately the gap between the prime vertical and each vertical circle, then add or subtract the two to find the two intervals between the vertical circles.}{तत्रापि रवीन्दुदृक्कर्णस्पृष्टं द्रष्टृमध्यं यद्वृत्तं, तद्गतं बिम्बान्तरालसूत्रं चन्द्रपृष्ठे यं प्रदेशमुद्भिद्य चन्द्रकक्ष्यावधिकं रविसूत्रं गच्छति, तत्र हि चन्द्रकलामानार्धमध्यम्\Dn{} तस्य दृङ्मण्डलाद् यावत् तिर्यग्गमनं तावत्येव हि शृङ्गस्योन्नतिरवनतिर्वा\Dn{} अतस्तदेवेह वलनत्वेन ग्राह्यम्\Dn{} तच्च दृङ्मण्डलान्तरालाधीनमिति क्षितिजगतदृङ्मण्डलान्तरालमिह प्रथममानीयते\Dn{} तत्रापि सममण्डलाद् दृङ्मण्डलान्तरालं पृथक् पृथगानीय तत्संयोगं वियोगं वा कृत्वा दृङ्मण्डलद्वयान्तरालद्वयमिह साध्यते\Dn{}}
\Row{\PrEn{L126}{126}The rule of three is this: if this much Sine of the zenith distance gives this much base, what base does a Sine of the zenith distance equal to the Radius give? Their sum or difference measures the greatest separation of the Sun’s vertical circle from the Moon’s. Then by the rule of three, if the Radius gives this separation, how much does the Sun’s Sine of the zenith distance give? That gives the deflection belonging to the separation of the disks. Then use this rule of three: if the Sine of the separation between the disks has this deflection, how much does the radius of the Moon’s disk have? The drawing for it is quite clear.}{\PrSa{L126}{126}तत्रेदं त्रैराशिकं— यद्येतावत्या दृग्ज्यया एतावान् बाहुर्लभ्यते, तदा त्रिज्यातुल्यया कियानिति\Dn{} तद्योगो वियोगो वा यावान् तावान् हि चन्द्रदृङ्मण्डलाद् रविदृङ्मण्डलस्य परमो विप्रकर्षः\Dn{} तेन त्रैराशिकं— यदि त्रिज्यया इयान् विप्रकर्षः, तदा रविदृग्ज्यया कियानिति बिम्बान्तरालसम्बन्धिवलनं लभ्यते\Dn{} ततश्चेदं त्रैराशिकं— यदि बिम्बान्तरालज्याया वलनमेतावत् तदा चन्द्रबिम्बव्यासार्धस्य कियदिति\Dn{} तत्परिलेखनं तु विस्पष्टम्\Dn{}}
\Row{Whenever it is a matter of the sphere of the stars, use only the first true position. Whenever it is a matter of what the observer sees, use only the second true position. That is why Śrīpati too says, “by those who want to bring true calculation into agreement with what they see here.” So in finding the shadow and the like, take the declination only from the Moon’s second true longitude reckoned from the equinox. Only in a vyatīpāta is it taken from the first true position. In shadow calculations and the like, use the latitude only after dividing it by the final hypotenuse. Then find the true declination by the rule that says “by the Cosine of the greatest declination” and the rest.}{भगोलविषये सर्वत्र प्रथमस्फुटमेव ग्राह्यम्\Dn{} दृग्विषये सर्वत्र द्वितीयस्फुटमेव\Dn{} अत एव श्रीपतिनापि ‘स्फुटगणितदृगैक्यं कर्तुमिच्छद्भिरत्र’ इत्युक्तम्\Dn{} तस्माच्छायाद्यानयने द्वितीयस्फुटचन्द्रादेव सायनादपक्रमो ग्राह्यः\Dn{} व्यतीपात एव प्रथमस्फुटात्\Dn{} छायादौ विक्षेपश्चान्त्यकर्णहृत एव ग्राह्यः\Dn{} पुनः ‘परमापक्रमकोट्या’ इत्यादिना स्फुटापक्रमश्च कार्यः\Dn{}}
\Row{\Mk{mL45.452}{729}{730}{0}{0}When finding shadows and the like for the stars, or their times of rising and setting, work out the declination and the correction for the observer from the solstices only from each star’s longitude of conjunction reckoned from the equinox. With the declination obtained this way and each star’s own fixed latitude from the tables, find its true declination by the rule that says “by the Cosine of the greatest declination” or the one that says “by the Cosine of the greatest latitude,” and then work out the gnomon and shadow too. The whole sphere of the stars moves at a slant relative to the sphere of the wind as the solstices shift, and this motion can change the stars’ declinations over time. Their latitude is always fixed. The longitudes of conjunction and the latitudes of all of them are to be found by the procedure given later under “by the meeting of the Earth and the Sun.” For those close to the Sun, the degrees of rising and setting can be known only by testing. For the familiar ones, Aśvinī and the others, and for Agastya and the others, the longitudes of conjunction, latitudes, and degrees of rising and setting are given in tables. So too in the \emph{Sūryasiddhānta}.}{ताराणां छायाद्यानयने उदयास्तमयकालानयने च सायनांशेभ्यः स्वयोगभागेभ्य एवापक्रमानयनमायनदर्शनसंस्कारश्चेष्यते\Dn{} एवमानीतापक्रमेण नियतेन स्वस्वपठितविक्षेपेण च ‘परमापक्रमकोट्ये’त्यादिना ‘परमक्षेपकोटिघ्न’मित्यादिना वा स्फुटापक्रममानीय शङ्कुच्छायानयनमपि कार्यम्\Dn{} भगोलस्य अयनचलनवशाद् वायुगोलापेक्षया कृत्स्नस्यापि तिर्यक्त्वात् चलनान्नक्षत्राणां कालवशादपक्रमभेदश्च स्यात्\Dn{} विक्षेपः सर्वदापि नियत एव\Dn{} तेषां सर्वेषामपि योगभागाः स्वस्वविक्षेपाश्च ‘क्षितिरवियोगाद्’ इति वक्ष्यमाणप्रकारेणैवानेयाः\Dn{} तेषामादित्यासन्नानामुदयास्तमयभागाश्च परीक्ष्यैव ज्ञेयाः\Dn{} तत्राश्विन्यादीनां प्रसिद्धानामगस्त्यादीनां च योगभागविक्षेपोदयास्तमयभागाश्च पठिताः\Dn{} तथा च सूर्यसिद्धान्ते\DDn\,४६\DDn{}}
\ifSan\else\par\needspace{307pt}\fi
\HeadC{pL46}{47. The eclipse that is not announced}{Verse 47}{The eclipse that is not announced}{आर्या ४७}{अनादेश्यग्रहणम्}
\Row{\Mk{mL46.1}{731}{731}{0}{0}Having set out all the principles for calculating the planets, he wants to show that since the fruit of astronomical knowledge is what one announces, anyone who announces eclipses, battles of planets, and the like must take care about what should not be announced. Even those who know how to calculate the true figures can make themselves a laughingstock if, when the bite in a solar eclipse is slight, they announce its size just as it comes out of the calculation. So to show the limit below which no announcement should be made, he says:}{एवमशेषं ग्रहगणितन्यायं प्रदर्श्य ज्योतिर्ज्ञानस्यादेशफलत्वादनादेशग्रहणग्रहयुद्धाद्यादेशे प्रणिहितेन भाव्यमादेष्ट्रेति बोधयितुं सूर्यग्रहणे स्फुटगणितविदामपीषद्ग्रासे यथागतग्रासमानादेशे लोके हास्यता स्यादिति तस्यानादेश्यावधिप्रदर्शनायाह—}
\VerseA{\Lat{sūryenduparidhiyoge 'rkāṣṭamabhāgo bhavaty anādeśyaḥ\\\relax bhānor bhāsurabhāvāt svacchatamatvāc ca śaśiparidheḥ}\PrEn{L127}{127}When the rims of the Sun and the Moon meet, an eighth of the Sun is not to be announced, because the Sun is so bright and the rim of the Moon so clear.}{\PrSa{L127}{127}सूर्येन्दुपरिधियोगेऽर्काष्टमभागो भवत्यनादेश्यः\Dn{}\\ भानोर्भासुरभावात् स्वच्छतमत्वाच्च शशिपरिधेः\DDn\,४७\DDn{}}
\Row{An eighth of the Sun’s diameter in minutes is not to be announced, even if it is covered. Why? Because it cannot be seen. It cannot be seen “because the Sun is so bright and the rim of the Moon so clear.” So two reasons are given for its being invisible.}{इति\Dn{} अर्कलिप्ताव्यासाष्टमभागो ग्रस्तोऽप्यनादेश्यो भवति\Dn{} कुतः? अदृश्यत्वात्\Dn{} अदृश्यत्वे कारणं भानोर्भासुरभावात् शशिपरिधेः स्वच्छतमत्वाच्च\Dn{} इत्यदृश्यत्वे कारणद्वयमुक्तम्\Dn{}}
\Row{\Mk{mL46.8}{732}{734}{0}{0}So announce the touch only once an eighth is covered. And announce the release when an eighth is still covered. But when even the greatest bite is less than an eighth, do not announce the eclipse at all. For in the rites of the Veda the rule for putting things right applies only when an eclipse is seen, and the wording of the mantra too shows that things have to be put right only for an eclipse that has been seen. So if it cannot be seen, do not even say there is an eclipse.}{ततोऽष्टमांशे ग्रस्त एव स्पर्शो वाच्यः\Dn{} अष्टमांशेऽवशिष्टे मोक्षश्च\Dn{} यदा पुनः परमग्रासोऽप्यष्टमांशादल्पः, तदा ग्रहणमेवानादेश्यम्\Dn{} यतः श्रौतकर्मणि ग्रहणदर्शन एव प्रायश्चित्तविधिर्विधीयते, मन्त्रलिङ्गाच्च दृष्ट एव ग्रहणे प्रायश्चित्तस्य कर्तव्यतावगमात्\Dn{} तस्माददृश्यत्वे ग्रहसद्भाव एव न वाच्यः\Dn{}}
\Row{The words “When the rims of the Sun and the Moon meet” do not show why the exceptional clearness of the Moon’s rim makes the covered part invisible. Even when some small part of the Moon’s disk has entered the Sun’s disk, the covered portion can also be invisible because the Sun’s rays alongside the Moon fill it in. The partly covered Sun is so bright, the rays streaming out of its disk are so densely packed, and they appear to move so much like waves, that they do indeed fill in the indentation in the rim. But this particular effect occurs only where the rims are in contact. Even if in a partial eclipse the covered part looks smaller and the visible part larger just because of the Sun’s brightness, by looking with an instrument you can still distinguish exactly what is covered and what is not. When the rims are in contact, though, you cannot make out the covered part even by some other means. That is what he wants us to understand by “When the rims of the Sun and the Moon meet.”}{‘सूर्येन्दुपरिधियोग’ इत्यनेन शशिपरिधेः स्वच्छतमत्वस्य नादृश्यत्वोपपत्तिः प्रदर्शिता\Dn{} चन्द्रमण्डलस्य कियतिचिदंशे सूर्यमण्डलं प्रविष्टेऽपि चन्द्रपार्श्वसंलग्नैः सूर्यरश्मिभिः ग्रस्तांशस्य परिपूरणादपि अदृश्यत्वं स्याद्\Dn{} ग्रस्तभागस्य सूर्यस्यातिभासुरत्वात् सूर्यमण्डलान्निर्गच्छतां रश्मीनां निबिडत्वात्तरङ्गवच्चलत्वप्रतीतेश्च परिधेर्निम्नभागं पूरयन्त्येव ते\Dn{} परिधिसंश्लेष एव पुनरियान् विशेषः\Dn{} यदि खण्डग्रहणेऽपि ग्रस्तभागस्याल्पत्वं दृश्यभागस्याधिक्यं च प्रतीयेत, भानोर्भासुरत्वादेव, तथापि यन्त्रेण निरीक्ष्यमाणे ग्रस्ताग्रस्तविभागस्तत्त्वतः परिच्छेत्तुं शक्यत एव\Dn{} परिधिसंयोगे पुनरुपायान्तरेणापि नोपलब्धुं शक्यो ग्रस्तभाग इति ज्ञापनार्थं सूर्येन्दुपरिधियोग इत्युक्तम्\Dn{}}
\Row{So announce an eclipse only if the covered part is greater than an eighth. An eighth is generally about four minutes of arc. In the \emph{Sūryasiddhānta}, though, only three minutes are said not to be announced:}{तस्माद् ग्रस्तस्याष्टमभागाधिक्य एव ग्रहणमादेश्यम्\Dn{} अष्टमभागश्च प्रायेण कलाचतुष्टयमितः\Dn{} सूर्यसिद्धान्ते तु लिप्तात्रयस्यैवानादेश्यत्वमुक्तम्—}
\VerseQ{Even when three minutes of the Sun are covered, they cannot be seen because of its glare. \Src{\emph{Sūryasiddhānta} 6.13}}{‘लिप्तात्रयमपि ग्रस्तं तीक्ष्णत्वान्न विवस्वतः\Dn{}’}
\Row{\PrEn{L128}{128}So we think that at noon even a bite of four minutes should not be announced. Near the horizon, though, the glare is weaker, and it is possible to see a bite of more than three minutes. That is the distinction.}{इति\Dn{} ततो मन्यामहे मध्याह्ने लिप्ताचतुष्टयमपि ग्रस्तमनादेश्यं स्यात्\Dn{} \PrSa{L128}{128}क्षितिजासन्नत्वे तु तैक्ष्ण्यस्य न्यूनत्वाल्लिप्तात्रयादधिकमपि ग्रहणं द्रष्टुं शक्यमिति विभाग इति\DDn\,४७\DDn{}}
\HeadC{pL47}{48. How the planets were established}{Verse 48}{How the planets were established}{आर्या ४८}{ग्रहाणां साधनम्}
\Row{So the reasoning behind the mathematical astronomy of the \emph{Brahmasiddhānta} and the other systems has been set out here in full, in three chapters: mathematics, the reckoning of time, and the sphere. There is no room for disagreement about this, because the reasoning is something each of us can see for ourselves. But here and there some masters give different numbers of revolutions and the like. This is because the measures have something left over, the parts can be divided without end, and as the cycles recur over a long time those fractional parts are multiplied by the number of recurrences. The roughness that builds up in this way must be removed by the very means of knowledge on which the numbers rest, perception and the rest. So he shows how to test them by perception and the other means of knowledge, by telling us how he did his own testing:}{एवमिह ब्रह्मसिद्धान्तादिगणितस्कन्धगतयुक्तिकलापो गणितकालक्रियागोलभेदेन त्रेधा विभज्य पादत्रयेण कार्त्स्न्येन प्रदर्शितः\Dn{} अयं न विप्रतिपत्तियोग्यः, स्वसंवेद्यत्वाद् युक्तीनाम्\Dn{} यत् पुनर्भगणादीनां क्वचित् केषाञ्चिदाचार्यैर्नानाप्रतिपादनं, तत् परिमाणानां सावयवत्वाद्, अवयवानां चानन्त्यात्, कालदैर्घ्यात्तदावृत्तौ, तदवयवानां तावद्गुणितत्वात्\Dn{} यद् वर्धमानं स्थौल्यं तदपि तन्मूलप्रमाणैः प्रत्यक्षादिभिरेव निराकार्यम्\Dn{} ततस्तेषां प्रत्यक्षादिभिः परीक्षणं स्वपरीक्षाप्रदर्शनच्छलेन प्रदर्शयति—}
\VerseA{\Lat{kṣitiraviyogād dinakṛd ravīnduyogāt prasādhitaś cenduḥ\\\relax śaśitārāgrahayogāt tathaiva tārāgrahāḥ sarve}The Sun was established by the meeting of the Earth and the Sun, and the Moon by the meeting of the Sun and the Moon, and in the same way all the star-planets by the meetings of the Moon and the star-planets.}{क्षितिरवियोगाद् दिनकृद्रवीन्दुयोगात् प्रसाधितश्चेन्दुः\Dn{}\\ शशिताराग्रहयोगात् तथैव ताराग्रहाः सर्वे\DDn\,४८\DDn{}}
\Row{\Mk{mL47.7}{735}{735}{0}{0}“The Sun was established by the meeting of the Earth and the Sun.” By their “meeting” he means that the surface of the Earth and the center of the Sun’s disk lie on one and the same line. That is how the Sun is established. Once the Sun’s motion is settled, the Moon in turn can be established “by the meeting of the Sun and the Moon.” That is, it can be settled by observing eclipses. And once the Moon is known, all the star-planets can be settled in just the same way, “by the meetings of the Moon and the star-planets.”}{इति\Dn{} क्षितिरवियोगाद् दिनकृत् प्रसाधितः\Dn{} भूतलस्य रविबिम्बमध्यस्य च एकसूत्रमध्यगतत्वं तद्योगेन विवक्ष्यते\Dn{} एवं दिनकृतः प्रसाधनम्\Dn{} एवं रविगतौ निर्णीतायां रवीन्दुयोगादिन्दुश्च प्रसाद्ध्यः; ग्रहणदर्शनान्निर्णेय इत्यर्थः\Dn{} एवं शशिनि ज्ञाते शशिताराग्रहयोगात् सर्व एव ताराग्रहास्तथैव निर्णेयाः\Dn{}}
\Row{Now, in the year 3,600 of the Kali age, it is quite right for you to say that “the Sun was established by the meeting of the Earth and the Sun,” because the solstices are now in their original position. But after this, as the shift of the solstices that has to be added grows, how will the pupils of your pupils and those who come after them settle the Sun by its meeting with the Earth? They will have no way of telling how much of the discrepancy belongs to the shift of the solstices and how much to the true Sun. But hasn’t he also said that the calculation of the shift of the solstices is rough and that this too must be settled by testing? Even then, planets can be settled by their meetings with stars, using the minutes of conjunction and latitude that we and the earlier masters have given for the stars. And once the Moon is settled in this way, the Sun too can be settled from what we see in eclipses:}{एवमिदानीं कल्यब्दे षष्टिषष्टिमिते भवता क्षितिरवियोगाद् दिनकृत् प्रसाधित इत्येतद् युज्यत एव, अयनस्य प्रकृति स्थत्वादिदानीम्\Dn{} इतः परन्तु क्षेप्येऽयनचलने वर्धमाने भवच्छिष्यप्रशिष्यादिभिः भवद्व्यंश्यैरियदन्तरमयनचलने इयद् रविस्फुटे इति विभज्य ज्ञातुमशक्यत्वात् कथं क्षितिरवियोगाद् दिनकृन्निर्णेयः\Dn{} अयनचलनानयनस्यापि स्थौल्यात् परीक्ष्यैव तन्निर्णयस्याप्युक्तत्वादितिचेत् ; तदाप्यस्माभिः पूर्वाचार्यैश्च प्रदर्शिताभिः नक्षत्रयोगकलाभिः तद्विक्षेपलिप्ताभिश्च ग्रहनक्षत्रयोगेन ग्रहा निर्णेतुं शक्याः\Dn{} एवं शशिनि निर्णीते ग्रहणदर्शनाद् रविश्च निर्णेयः—}
\HeadD{How we know the time}
\VerseQ{\PrEn{L129}{129}\Mk{mL47.17}{736}{736}{0}{0}The motion of the heavenly bodies is already recognized in the Veda, the remembered teachings, the Purāṇas, the books on the rites, and Mīmāṃsā. What we establish here is that it can be inferred.}{\PrSa{L129}{129}श्रुतौ स्मृतौ पुराणेषु कल्पमीमांसयोरपि\Dn{}\\ ज्योतिर्गतेः प्रसिद्धापि साद्ध्यतेऽत्रानुमेयता\DDn{}}
\Row{Take the Veda first:}{तत्र तावच्छ्रुतौ—}
\VerseQ{\Mk{mL47.19}{737}{738}{0}{0}What is remembered, what is seen, what is handed down, and what is inferred are the four. By all four together the disk of the Sun is to be determined.}{स्मृतिः प्रत्यक्षमैतिह्यमनुमानश्चतुष्टयम्\Dn{}\\ एतैरादित्यमण्डलं सर्वैरेव विधास्यते\DDn{}}
\Row{The means of knowing the time are given in the section that begins with these words. The following verses make it clear that “the disk of the Sun” here means time itself, since the disk of the Sun is what keeps time going. So this is what it says: time is to be determined by all four together, the remembered teachings, perception, what has been handed down, and inference. For some rites the time is known by perception alone.}{इत्याद्यनुवाके कालप्रमाणं प्रदर्श्यते\Dn{} अत्रादित्यमण्डलस्य कालनिर्वाहकत्वात् तच्छब्देन काल एव विवक्ष्यत इत्युत्तरमन्त्रैर्निर्णीयते\Dn{} तदयमर्थः— एतैः स्मृतिप्रत्यक्षैतिह्यानुमानैश्चतुर्भिः सर्वैरेव कालो विधास्यत इति\Dn{} तत्र केषाञ्चित् कर्मणां कालः प्रत्यक्षेणैवावगम्यते\Dn{}}
\Row{\Mk{mL47.24}{739}{740}{0}{0}The Veda says, “That is why a Brahmin keeps the twilight where day and night meet: from when there is still light until light is seen again.”}{‘तस्माद् ब्राह्मणोऽहोरात्रस्य संयोगे सन्ध्यामुपास्ते\Dn{} सज्योतिष्या ज्योतिषो दर्शनाद्’ इति श्रुतेः\Dn{}}
\VerseQ{The meeting of day and night when neither Sun nor stars are visible is what the sages who see things as they are call twilight.}{‘अहोरात्रस्य यः सन्धिः सूर्यनक्षत्रवर्जितः\Dn{}\\ सा तु सन्ध्या समाख्याता मुनिभिस्तत्त्वदर्शिभिः\DDn{}}
\VerseQ{\Mk{mL47.27}{741}{741}{0}{0}At morning twilight one should stand reciting the Sāvitrī until the Sun comes into sight. At evening twilight one should sit until the stars are clearly visible. \Src{\emph{Manusmṛti} 2.101}}{पूर्वां सन्ध्यां जपंस्तिष्ठेत् सावित्रीमार्कदर्शनात्\Dn{}\\ पश्चिमां तु समासीत सम्यगृक्षविभावनात्\DDn{}’}
\Row{\Mk{mL47.28}{742}{742}{0}{0}So too say the remembered teachings in these and similar verses. The Veda and the remembered teachings also say that the time of rites prompted by particular events, such as the offering for the risen Moon, or rites prompted by the sight of an eclipse and the like, is known by perception. But even the time for keeping the twilight and the like may sometimes, in some places, have to be inferred when there is cloud cover or something of the kind. The remembered teachings, perception, and what has been handed down still help in making the inference. That is why the honored Veda says “by all four.”}{इत्यादिस्मृतिभ्यश्च\Dn{} यानि पुनर्नैमित्तिकान्यभ्युदितेष्ट्यादीनि ग्रहणादिदर्शननिमित्तं वा तेषां च कालावगतिः प्रत्यक्षेणापि श्रूयते, स्मर्यते च\Dn{} सन्ध्योपासनादिकालस्यापि क्वचित् कदाचिद् मेघाच्छादनादिना अनुमेयतैव स्यात्\Dn{} अनुमानेऽपि स्मृतिप्रत्यक्षैतिह्यानां सहकारिता स्यादेव\Dn{} अत एव भगवती श्रुतिः सर्वैरित्याह\Dn{}}
\Row{It is easy enough to see that Aśvinī and the other asterisms are fixed in the circle of the stars and that the planets move. And we learn that the name Kṛttikā goes with those particular stars in just the way we learn what a pot is called: from the way our elders speak and act.}{तत्र अश्विन्यादीनां ज्योतिश्चक्रे स्थिरत्वं ग्रहाणां गतिमत्त्वं च सुगममेव\Dn{} तत्र घटादिवदेव कृत्तिकादीनामपि वृद्धव्यवहारेण संज्ञासंज्ञिसम्बन्धोऽवगम्यते\Dn{}}
\Row{\PrEn{L130}{130}\Mk{mL47.35}{743}{744}{0}{0}But don’t we learn what the asterisms are called from the words of the Veda itself, handed down in its different branches, such as “the asterism of the six Kṛttikās” and “those two lucky stars up there in the sky, called Vicṛtau”? No. It has been established in the treatises that the connection between a word and its meaning is learned from the way people live:}{ननु ‘षट्कृत्तिकानक्षत्रम्’ ‘अमी ये सुभगे दिवि विचृतौ नाम तारके’ इत्यादिभिः नानाशाखास्वाम्नातैः वेदवाक्यैरेव नक्षत्राणां संज्ञासंज्ञिसम्बन्धोऽवगम्यते\Dn{} \PrSa{L130}{130}मैवम्\Dn{} लोकत एव शब्दार्थसम्बन्धावगतिरिति शास्त्रेषु स्थापितत्वात्\Dn{}}
\VerseQ{\Mk{mL47.38}{745}{745}{0}{0}It is called \emph{loka} because that is where words and their meanings are seen.}{‘लोक्येते यत्र शब्दार्थौ लोकस्तेन स उच्यते\Dn{}’}
\Row{\Mk{mL47.39}{746}{746}{0}{0}By \emph{loka}, “the way people live,” we mean precisely the way our elders speak and act. The Veda cannot point a finger and show us, “Those two stars there are called Vicṛtau.” But among people going about their lives, children can hear someone say, “Bring the cow,” and then see a pupil or someone else bring the cow. That is enough for them to learn what the words mean. So Aśvinī and the other asterisms, the stars such as Agastya, and the Seven Seers and the rest are already known. Or take the Horse asterism and others like it. If the shape of a horse’s head and the other shapes have been remembered, the descriptions given in astronomy itself will do for identifying them.}{इति वृद्धव्यवहार एव लोकशब्देनोच्यते\Dn{}’ अमी विचृतौ नाम तारके इत्यङ्गुल्यादिभिर्निर्देश्य बोधयितुमशक्यत्वाच्छ्रुतेः\Dn{} वृद्धव्यवहारे तु गामानयेत्यादिवाक्यप्रयोगानन्तरं शिष्यादिभिः क्रियमाणं गवानयनादिकं दृष्ट्वैव बालैः शब्दार्थसम्बन्धोऽवगन्तुं शक्यः\Dn{} तस्मात् प्रसिद्धा एव अश्विन्यादयस्तारा अगस्त्यादयः सप्तर्ष्यादयश्च\Dn{} अस्तु वा वाजिभादीनां वाजिमुखाद्याकृतिस्मरणाद् ज्योतिःशास्त्रोक्तलक्षणेनैव तन्निर्णयः\Dn{}}
\Row{\Mk{mL47.44}{747}{747}{0}{0}And Brahmā, Garga, Maya, and others, in the astronomical treatises they composed, do give the particular places on the circle of the stars occupied by the 27 asterisms and by Agastya and the other stars. So someone who knows the reasoning of the sphere can identify them by testing them directly, using their latitudes and minutes of conjunction, with a gnomon, a sighting staff, an arc instrument, a circle instrument, and the like. With the arc instrument, find the separation of the disks as before. With the gnomon, settle the matter by checking that the bases and uprights of the shadows agree for the two bodies. Find the positions of the other heavenly bodies in the same way, as far as needed.}{स्मर्यन्ते च ब्रह्मगर्गमयादिभिः स्वप्रणीतेषु ज्योतिःशास्त्रेषु सप्तविंशतिनक्षत्रारूढ\Dn{} ज्योतिश्चक्रप्रदेशविशेषाः, अगस्त्याद्यारूढाश्च\Dn{} तेन गोलयुक्त्यभिज्ञानां तत्तद्विक्षेपयोगकलाद्वारेण शङ्कुयष्टिधनुश्चक्रादिभिर्यन्त्रैः प्रत्यक्षपरीक्षणेनैव तन्निर्णयः स्यात्\Dn{} तत्र धनुर्यन्त्रपरीक्षणेन प्राग्वद् बिम्बान्तरमानेयम्\Dn{} शङ्कुयन्त्रेणोभयोः छायाभुजाकोटिसंवादात् निर्णयः\Dn{} एवमवशिष्टानामपि ज्योतिषां यावदपेक्षं प्रदेशा ज्ञेयाः\Dn{}}
\Row{Even for the Sun and Moon, familiar as they are, the connection between the names and the things named could be settled from the Veda and the remembered teachings. The Veda says, “The Sun goes alone,” “The Moon is born again,” and “New and ever new it becomes as it is born.” It also says, “It is Āditya there that shines as that disk.” And there are other passages like these.}{अतिप्रसिद्धयोः सूर्याचन्द्रमसोरपि श्रुतिस्मृतिभ्यां संज्ञासंज्ञिसम्बन्धनिर्णयः स्यात्\Dn{} तत्र श्रुतिः— ‘सूर्य एकाकी चरति’ ‘चन्द्रमा जायते पुनः’ ‘नवो नवो भवति जायमानः\Dn{}’ ‘आदित्यो वा एष एतन्मण्डलं तपति\Dn{}’ एवमादिका\Dn{}}
\VerseQ{\Mk{mL47.54}{748}{750}{0}{0}The digits pass away, not the Moon. What seems to be its death is Kuhū. \Src{\emph{Bhāgavatapurāṇa} 10.54.47}}{‘कलानामपि नैवेन्दोर्मृतिर्ह्यस्य कुहूरिव\Dn{}’}
\Row{So too say the remembered teachings in verses like this. The disks of Mars and the other planets can be identified first by their rough motions, as given in the \emph{Bhāgavata} and other such works, and then by the more exact motions given in astronomy.}{इत्याद्या स्मृतिरपि\Dn{} भौमादीनां बिम्बा अपि स्थूलया भागवताद्युक्तगत्या, ततः सूक्ष्मया ज्योतिःशास्त्रोक्तगत्यापि निर्णेतुं शक्याः\Dn{}}
\HeadD{Orbits, speeds, and the Sun}
\Row{\PrEn{L131}{131}The order of the orbits can be learned from which body covers which in eclipses and the like. It can also be learned when a planet meets a star at the beginning or end of retrograde motion, by observing its parallax in longitude east or west of the star in the eastern or western half of the sky. Or one can work out the orbits in yojanas from the differing numbers of civil days and revolutions in the five systems and in the treatises of Garga and the others, following their own procedure, and settle the order that way. They do not disagree about the order of the orbits, only about their lengths in yojanas. The difference is not enough to reverse the order.}{कक्ष्याक्रमश्च ग्रहणादौ छाद्यछादकभावेन, वक्रारम्भनिवृत्योर्ग्रहनक्षत्रयोगे प्राक्प्रतीच्योः कपालयोर्नक्षत्रात् प्राक्प्रतीच्योर्लम्बनदर्शनेन च ज्ञेयः\Dn{} पञ्चसिद्धान्तेषु गर्गादिप्रणीतेषु तन्त्रेषु च नानापठितैः भूदिनभगणैस्तदुक्तप्रकारेण कक्ष्यायोजनमानीयापि क्रमो निर्णेतुं शक्यः\Dn{} \PrSa{L131}{131}तेष्वविसंवादात् कक्ष्याक्रमस्य तद्योजनसङ्ख्यास्वेव विसंवादात्\Dn{} यतस्तदनन्तरं क्रमोल्लङ्घनाय नालम्\Dn{}}
\Row{We can suppose that the Moon and the other planets move farther from and closer to the Earth in keeping with the growth and shrinkage of their disks in minutes, as measured by instruments. For their motions in minutes and their sizes in minutes increase and decrease in the same way. We can also suppose that the Sun and Moon have the same speed in yojanas at all times. Now, in about nine solar years less two sidereal months, the Moon is seen to carry its slowest, middle, and fastest speeds in turn through all 12 signs. So we can suppose that the circle on which it goes around itself goes around relative to the Earth. That turning is the motion of its slow apogee. The \emph{Mānasa} gives the calculation like this:}{ऊर्ध्वाधोगतिसद्भावश्च यन्त्रैः परिच्छिद्यमानानां चन्द्रादिबिम्बकलानां वृद्धिह्रासानुरूपं कल्प्यः\Dn{} गतिकलानां मानकलानां च वृद्धिह्रासयोरैकरूप्यात्\Dn{} सार्वकालीनं योजनगतिसाम्यमपि शक्यं कल्पयितुं सूर्येन्द्वोः\Dn{} तत्र चन्द्रस्य प्रायेण नाक्षत्रमासद्वयोनेन सौराब्दनवकेन द्वादशराशिषु क्रमेणाल्पतममध्यमशीघ्रतमानां गतीनां सञ्चारावगमात् तद्भ्रमणवृत्तस्यापि भूम्यपेक्षया परिभ्रमणं शक्यं कल्पयितुम्\Dn{} तद्भ्रमणमेव तस्य मन्दोच्चगतिः\Dn{} तदानयनमेवमाह मानसे—}
\VerseQ{\Mk{mL47.67}{751}{752}{0}{0}Subtract twice the number of years from the number of days elapsed and divide by 9 to get degrees of the Moon’s apogee. Add 40 times the number of years and subtract 1\,\Fr{1}{8} minutes for each year.}{‘द्युगणाद् द्विगुणाब्दोनाच्चन्द्रोच्चांशा नवोद्धृताः\Dn{}\\ खवेदघ्नाब्दसंयुक्ताः साष्टांशाब्दकलोनिताः\DDn{}’}
\Row{The six months beginning with Libra are a little more than 8\,\Fr{1}{2} days shorter than the six beginning with Aries. So we know that at present the Sun moves slowly in the northern half of the sphere and quickly in the southern half. And Bhāskara gives this way of finding the true positions of the planets:}{इति\Dn{} मेषादिमासषट्कात् तुलादिमासषट्कस्य ईषदधिकेन दिनानां सार्धाष्टकेनोनत्वाद् इदानीं रवेरुत्तरगोले गतेर्मान्द्यं, दक्षिणगोले शैघ्र्यं च ज्ञेयम्\Dn{} ग्रहस्फुटज्ञानोपायश्च भास्करेणैवमुक्तः—}
\VerseQ{\Mk{mL47.71}{753}{753}{0}{0}Make a level platform at neck height, mark the directions, and divide its circle into the degrees of a revolution. On the west side, look through the center of the circle and sight the Sun where it meets the rim. Take care to keep steady.}{‘ग्रीवासमां भगणभागविभक्तवृत्तां\\ कुर्यात् स्थलीं समतलां कृतदिग्विभागाम्\Dn{}\\ तस्यां जलेशदिशि मण्डलमध्यदृष्टि-\\ र्विध्याद्रविं परिधिलग्नमनाकुलात्मा\DDn{}}
\VerseQ{The distance between the sighting at the end of the east line and the sighting of the Sun is the arc of the Sun’s amplitude on the graduated rim.}{पूर्वरेखाग्रवेधस्य रविवेधस्य चान्तरम्\Dn{}\\ अर्काग्रा चापनिर्माणं परिधौ भागलक्षिते\DDn{}}
\VerseQ{The Sine of that arc is the Sine of the Sun’s amplitude. The difference between it and the Sine of the zenith distance gives the minutes of the Sine of the gnomon’s base on the south; on the north it is the other way around.}{अर्काग्रा ज्या भवेत् तस्य तन्नतिज्याविशेषजा\Dn{}\\ लिप्ता शङ्क्वग्रजीवाया दक्षिणे चोत्तरेऽन्यथा\DDn{}}
\VerseQ{When the Sun’s shadow points south, the Sine of the Sun’s amplitude less the Sine of the zenith distance is what we call the base of the gnomon.}{दक्षिणाभिमुखी छाया यदा भवति भास्वतः\Dn{}\\ नतिज्यारहितार्काग्रा शङ्क्वग्रं कथ्यते तदा\DDn{}}
\VerseQ{\PrEn{L132}{132}Use it to find the equinoctial shadow, then find the geographical latitude and colatitude as before. Find exactly how many nāḍikās separate the planet you want to locate from one whose position you know.}{\PrSa{L132}{132}विद्धि तेन विषुवत्प्रभां सतीं\\ पूर्ववच्चपललम्बकौ पुनः\Dn{}\\ वेदितव्यविदितग्रहान्तरं\\ नाडिकाभिरवगम्य तत्त्वतः\DDn{}}
\VerseQ{\Mk{mL47.76}{0}{0}{213}{213}Multiply the number of nāḍikās by 6 to get degrees. Subtract that many when the planet lies to the east, and add them when it lies to the west. That is what those who know the courses of the planets always say.}{षड्गुणाश्च घटिका लवास्तु तैः\\ पूर्वपश्चिमदिशि स्थिते क्षयः\Dn{}\\ उच्यते धनमथ क्रमेण तु\\ ज्ञातचारनिचयैः सदा बुधैः\DDn{}}
\VerseQ{This is how the figure for locating the stars of the asterisms by the planets, and the planets by the stars, is worked out by reasoning for any place or time. \Src{\emph{Mahābhāskarīya} 3.56–62}}{एवं नक्षत्रताराणां ग्रहैस्ताराभिरेव च\Dn{}\\ साधितं क्षेत्रनिर्माणं युक्त्या सर्वत्र सर्वदा\DDn{}’}
\HeadD{Finding positions from the stars}
\Row{Here is how to find the mean positions and the rest:}{इति\Dn{} अनेन मध्यमादीनां ज्ञानोपायः प्रदर्श्यते—}
\VerseQ{Find the point of the ecliptic on the meridian from the latitude and minutes of conjunction that Garga and the others give for the star. Set this point down as the Sun. Then take the time when the planet crosses the meridian:}{‘गर्गादिस्मृतनक्षत्रक्षेपयोगकलागतम्\Dn{}\\ मध्यलग्नं प्रकल्प्यार्कं ग्रहमध्याह्नकालजम्\DDn{}}
\VerseQ{Use the breaths from the star’s transit and the rising times at Laṅkā to get the point of the ecliptic on the meridian at that time. Find its middle Sine and the planet’s meridian shadow.}{मध्यलग्नं नतप्राणैर्भस्य लङ्कोदयासुभिः\Dn{}\\ नीत्वा तन्मध्यजीवां च मध्यच्छायां ग्रहस्य च\DDn{}}
\VerseQ{If the two agree, that point is the true planet. Otherwise the difference between the arcs is the latitude. Apply the correction for the observer in reverse and you have the planet.}{ग्रहस्फुटं तदेव स्यात् तयोः साम्येऽन्यथान्तरम्\Dn{}\\ क्षेपः स्यात् चापयोर्व्यस्तं कुर्याद् दृक्कर्म तद्ग्रहः\DDn{}}
\VerseQ{\Mk{mL47.83}{754}{754}{0}{0}The Moon’s meridian shadow, increased by 16 and reduced by \Fr{1}{71} of itself, is the corrected shadow. If there are more than 30 nāḍikās from the star’s transit to noon:}{मध्यच्छाया नृपाढ्येन्दोः स्वैकाश्वांशोनिता स्फुटा\Dn{}\\ भमध्याह्नाद् दिनार्धान्तनाड्यश्चेत् त्रिंशतोऽधिकाः\DDn{}}
\VerseQ{\Mk{mL47.84}{755}{756}{0}{0}Subtract the corresponding breaths from 21,600. The breaths left belong to the eastern half of the sky. A breath here is \Fr{1}{360} of a sidereal nāḍikā.}{खखाष्ट्यश्विविशुद्धास्तत्प्राणाः स्युः प्राक्कपालगाः\Dn{}\\ आर्क्षनाडीखषड्वर्गभागा अत्रासवः स्मृताः\DDn{}}
\VerseQ{\Mk{mL47.85}{757}{757}{0}{0}To get the minutes of longitude occupied by a planet on the meridian from the ascendant for a star, use Citrā. It stands at the boundary of Virgo and Libra, so use the interval from it.}{ऋक्षलग्नात् खमध्यस्थग्रहाक्रान्तकलाप्तये\Dn{}\\ कन्यातुलाभसन्धिस्था चित्रा यस्मात् तदन्तरात्\DDn{}}
\VerseQ{\PrEn{L133}{133}\Mk{mL47.86}{758}{758}{0}{0}You can also find a planet from Tiṣya, which has no latitude and stands in the middle of Cancer. Determine the bounds in minutes of the half of the circle in which the Sun moves slowly and the other half in which it moves quickly.}{\PrSa{L133}{133}ज्ञेयो ग्रहोऽप्यविक्षिप्ततिष्यभात् कर्किमध्यगात्\Dn{}\\ यत्कलावधिचक्रार्धे मान्द्यमन्यदले जवः\DDn{}}
\VerseQ{Take the Sun’s apogee and perigee to be at the midpoints of those halves, respectively. The Sun takes the same time to traverse each half bounded by the apogee and perigee.}{भानोरुच्चं च नीचं च कल्प्यं तन्मध्यगं क्रमात्\Dn{}\\ उच्चनीचविभक्तार्धे तुल्यकालेन गच्छति\DDn{}}
\VerseQ{There is also a shortcut when testing the apogee handed down by the masters. Set the Sun at 3 signs short of the apogee, add the shift of the solstices to it, and set that value down separately.}{स्याच्च लाघवमाचार्यस्मृतोच्चस्य परीक्षणे\Dn{}\\ त्रिभोनोच्चं प्रकल्प्यार्कं सायनं तं पृथङ् न्यसेत्\DDn{}}
\VerseQ{Apply the correction for the observer from the solstices to the star and add the shift to it as well. Take the difference between the two positions in their respective minutes, in the proper way.}{संस्कृतायनदृक्कर्म नक्षत्रमपि सायनम्\Dn{}\\ उभयोः स्वस्वलिप्तासु भेदं कृत्वा यथाविधि\DDn{}}
\VerseQ{The minutes of difference are the breaths between their meridian passages. They run from the meridian passage of the one that was subtracted to that of the other.}{तदन्तरकलाः प्राणा मध्याह्नविवरे तयोः\Dn{}\\ यत् त्यक्तं तस्य मध्याह्नाद् अन्याहर्दलकालजाः\DDn{}}
\VerseQ{If you want to know the distance between the Sun and a star that has set, you can use any star far from the Sun.}{सूर्यास्तमितभस्यापि सूर्यस्याप्यन्तरं यदा\Dn{}\\ जिज्ञास्यते तदा सूर्याद् दूरस्थ यापि कस्यचित्\DDn{}}
\VerseQ{From the known positions of that star and the star that has set, find the interval in breaths between the Sun and the star that has set, using the intervals in breaths described before.}{भस्य चास्तमितस्यापि ज्ञानैः प्राग्विवरासुभिः\Dn{}\\ ज्ञेयास्तदन्तरप्राणाः सूर्यस्यास्तमितस्य च\DDn{}}
\VerseQ{Test also the interval in breaths between the Sun and the distant star. If the two intervals lie on the same side of the visible star:}{परीक्ष्याप्यन्तरप्राणान् अर्कदूरस्थतारयोः\Dn{}\\ दृश्यभादेकभागस्थं विवरासुद्वयं यदि\DDn{}}
\VerseQ{Their difference is the interval in breaths between the Sun and the star that has set. If both bodies are above the visible star, the lower one has the smaller interval.}{तद्भेदो विवरप्राणः सूर्यस्यास्तङ्गतस्य च\Dn{}\\ दृश्यादूर्ध्वगतत्वे तु द्वयोरल्पमधोगतम्\DDn{}}
\VerseQ{If both are below it, the lower one has the larger interval in breaths. This also tells you which one has set. Otherwise, add the breaths on the two sides of the visible star and take the difference between this sum and the minutes of the circle.}{अधस्थत्वेऽधिकासु स्याद् अतोऽप्यस्तमितोऽन्यथा\Dn{}\\ दृश्यपार्श्वद्वयप्राणयोगचक्रकलान्तरम्\DDn{}}
\VerseQ{For the Sun at 3 signs short of the apogee, and again at 6 signs beyond that, you can use one and the same star and the breaths between its transit and noon.}{त्रिभोनोच्चसमार्कस्य ततः षड्भाधिकस्य च\Dn{}\\ एकस्यैव तु भस्यापि मध्याह्नविवरासुभिः\DDn{}}
\VerseQ{Find the day on which the Sun is 3 signs away from the apogee. Test the interval between the nearest noon and the star’s transit.}{यस्मिन्नह्नि रवेर्विद्याद् उच्चाद् भत्रयमन्तरम्\Dn{}\\ तदासन्नदिनार्धस्य भमध्याह्नस्य चान्तरम्\DDn{}}
\VerseQ{\PrEn{L134}{134}\Mk{mL47.98}{759}{759}{0}{0}Find the difference between the breaths found by this test and the calculated ones. The turning point of the half-year reckoned by the true anomaly is that far from noon.}{\PrSa{L134}{134}परीक्ष्य तद्गतासूनामानीतानां यदन्तरम्\Dn{}\\ स्फुटकेन्द्रायनान्तस्तन्मध्याह्नात् तावदन्तरे\DDn{}}
\VerseQ{\Mk{mL47.99}{0}{0}{214}{214}Subtract half a year from the interval between those two turning points. Half the minutes traveled by the mean Sun in the civil time left is the greatest result.}{तदन्तरालकालात्तु वत्सरार्धं विशोधयेत्\Dn{}\\ शिष्टसावनमध्यार्ककलार्धं परमं फलम्\DDn{}}
\HeadD{Measuring Mercury and Venus}
\VerseQ{By testing in the same way, find when the Sun coincides with its apogee. Once the mean Sun is known, Mercury’s apogee can be found, and so can the true Mercury.}{एवमेवोच्चसाम्यस्य कालो ज्ञेयः परीक्षकैः\Dn{}\\ ज्ञातेऽर्कमध्यमे ज्ञेयं बुधोच्चं तत्स्फुटेऽपि च\DDn{}}
\VerseQ{You can also find the true Mercury by measuring the difference between its disk and the Sun’s with instruments. If Mercury is seen in the east, take its gnomon and its shadow and find the nāḍikās reckoned from the eastern half of the sky:}{अर्कतद्बिम्बयोर्भेदं यन्त्रैर्ज्ञात्वापि तत्स्फुटम्\Dn{}\\ प्राच्यां दृष्टस्य नृच्छाये ज्ञात्वा नाडीः कपालतः\DDn{}}
\VerseQ{Count up to the observation of the Sun’s shadow. In the west count from that observation to the observation of Mercury’s gnomon. Subtract the Sun’s time:}{भास्वच्छायावगत्यन्ताः प्रतीच्यां तु तदादिकाः\Dn{}\\ बुधशङ्क्ववगत्यन्ता रवेः कालं विशोध्य तु\DDn{}}
\VerseQ{And add Mercury’s time to get the breaths between them. Subtract these from the ascendant for the time at rising, and add them at setting.}{युक्त्वा बुधस्य कालं च ज्ञेयास्तद्विवरासवः\Dn{}\\ शोध्याश्चौदयिकात् काललग्नादास्तमये धनम्\DDn{}}
\VerseQ{Reverse the ascensional difference and the difference between breaths and minutes, then correct accordingly. This gives the eastern ascendant and the descendant for Mercury’s rising and setting, respectively.}{चरं चासुकलाभेदं व्यस्तं कृत्वा विशेषयेत्\Dn{}\\ प्राग्लग्नं चास्तलग्नं स्यात् क्रमाद् ज्ञस्योदयास्तयोः\DDn{}}
\VerseQ{From the base of the shadow find the greater base, the Sine of the altitude, and the base of the gnomon. Use their sum or difference to find the Sine of the amplitude, and work out the declination by reasoning.}{छायाबाहोर्महाबाहुं शङ्कुं शङ्क्वग्रमानयेत्\Dn{}\\ तदैक्यभेदतोऽग्रज्यां युक्त्या क्रान्तिं समानयेत्\DDn{}}
\VerseQ{If the directions differ, add the arcs of the declinations of that ascendant and of the planet; otherwise take their difference. This is the latitude. Work out its direction by reasoning and then find the two corrections for the observer.}{तल्लग्नक्रान्तिचापैक्यं दिशोर्भेदेऽन्यथान्तरम्\Dn{}\\ क्षेपो, युक्त्या च दिग् ज्ञेया दृक्कर्मयुगलं ततः\DDn{}}
\VerseQ{\Mk{mL47.107}{760}{760}{0}{0}Apply both to that ascendant in reverse, in one step, and you have the true planet. Mercury can go as much as 27° above the Sun:}{व्यस्तं संस्कृत्य तल्लग्ने सकृन् ज्ञेयस्फुटो ग्रहः\Dn{}\\ सप्तविंशतिभागान्तं गच्छेदुपरि भास्वतः\DDn{}}
\VerseQ{\Mk{mL47.108}{761}{761}{0}{0}In Virgo, but it goes no more than \Fr{5}{9} of a sign below it. In Pisces the separations in degrees between the Sun and Mercury are reversed above and below.}{स्त्रियां, ज्ञोऽधो नवांशानां पञ्चकं याति नाधिकम्\Dn{}\\ मीने तूपर्यधो व्यस्तमर्कज्ञविवरांशकाः\DDn{}}
\VerseQ{\Mk{mL47.109}{762}{762}{0}{0}In Leo the true planet’s distances above and below the mean are 25° and 18°. In Aquarius they are reversed. So the slow correction is positive in one and negative in the other.}{तत्त्वधृत्यंशका मध्यात् स्फुटान्तरमुपर्यधः\Dn{}\\ सिंहे कुम्भे ततो व्यस्तं स्वर्णं मान्दं तयोरतः\DDn{}}
\VerseQ{\PrEn{L135}{135}\Mk{mL47.110}{0}{0}{215}{215}Half their difference is what is handed down as the greatest slow result. Half their sum is the greatest fast result.}{\PrSa{L135}{135}तदन्तरदलं मान्दं फलं तु परमं स्मृतम्\Dn{}\\ तद्योगदलमेवापि शैघ्रं स्यात् परमं फलम्\DDn{}}
\VerseQ{\Mk{mL47.111}{763}{763}{0}{0}Between Maitra and Kṛttikā the distance from the mean to the true position is never seen to exceed the greatest result of the fast correction.}{मैत्रकृत्तिकयोर्मध्ये कदाचिदपि नाधिकम्\Dn{}\\ शैघ्रादन्त्यफलान्मध्यस्फुटयोर्लक्ष्यतेऽन्तरम्\DDn{}}
\VerseQ{And it is sometimes seen to be just that much below or above. From that, Mercury’s slow apogee is somewhere in the first third of Scorpio.}{दृश्यते चान्तरं तावदधश्चोर्ध्वं कदाचन\Dn{}\\ आद्यत्र्यंशे ततः क्वापि मन्दोच्चं वृश्चिके विदः\DDn{}}
\VerseQ{\Mk{mL47.113}{764}{764}{0}{0}When such things are already known from what is remembered, testing is easier. This explains Venus too. In Virgo it goes as far as 14 ninths of a sign above the Sun:}{इत्यादौ विदिते स्मृत्या लाघवं स्यात् परीक्षणे\Dn{}\\ व्याख्यातः शुक्र एतेन स्त्रियां शक्रनवांशकान्\DDn{}}
\VerseQ{And only 1\,\Fr{1}{2} signs below. In Pisces it is the other way around. The slow result for Venus is smaller than the Sun’s and has the same sign.}{ऊर्ध्वं गच्छेदधोऽध्यर्धराशिमेव झषेऽन्यथा\Dn{}\\ अर्कान्मन्दफलस्यास्य स्वर्णसाम्यात् कनीयसः\DDn{}}
\VerseQ{\Mk{mL47.115}{765}{765}{0}{0}When the Sun is at the end of Ārdrā, it goes equally far from it on both sides, and its apogee lies there. In Virgo it goes above its mean by 201 nāḍikās of an asterism:}{आर्द्रान्तार्कं समं गच्छेद् अभितोऽत्रोच्चमस्य तु\Dn{}\\ कन्यायां मध्यमादूर्ध्वं किन्नरा भस्य नाडिकाः\DDn{}}
\VerseQ{\Mk{mL47.116}{766}{766}{0}{0}And it goes below by 13 more; in Pisces the reverse applies. Half of that, given as 86, is the greatest slow result.}{अधो लोकाधिका गच्छेन्मीनगाद् व्यत्ययादपि\Dn{}\\ स्तुहीति पठितं मान्दं तद्दलं परमं फलम्\DDn{}}
\HeadD{Separating the two planetary corrections}
\VerseQ{\Mk{mL47.117}{767}{767}{0}{0}Half their sum is the greatest fast result, given as 2,767. Now suppose the slow and fast anomalies reach the end of the first quadrant at the same time:}{तद्योगार्धं फलं शैघ्रमन्त्यं सूतसुरोदितम्\Dn{}\\ यदैवाद्यपदान्तः स्याद् युगपन्मन्दशीघ्रयोः\DDn{}}
\VerseQ{Or the fast reaches the end of its third when the slow reaches the end of its first, or the slow reaches the end of its third when the fast is at the end of either odd quadrant:}{मन्दाद्यान्ते तृतीयान्तः शीघ्रस्यापि यदा तदा\Dn{}\\ तृतीयान्तेऽपि मन्दस्य शैघ्रस्यौजपदान्तयोः\DDn{}}
\VerseQ{Then even if the apogees differ by five or six degrees, the result does not differ, because the results change slowly at the ends of quadrants. Alternatively, let the difference for the slow apogee be half a circle.}{उच्चयोः पञ्चषैर्भागैर्भेदेऽपि न फले भिदा\Dn{}\\ पदान्ते फलयोर्मान्द्याद् मान्दे भार्धं भिदास्तु वा\DDn{}}
\VerseQ{Then find the slow and fast results separately, as before. If a difference in the apogees does produce a difference in the results, remove it:}{ततः प्राग्वत् पृथक्कार्ये फले द्वे मन्दशीघ्रयोः\Dn{}\\ उच्चयोर्भेदतो भेदो निराकार्यः फलेऽपि सन्\DDn{}}
\VerseQ{By testing them against each other again until there is no difference in the quadrants of the anomalies. When the fast anomaly is at the end of its second quadrant and the slow anomaly at the end of an odd quadrant:}{मिथः परीक्षया भूयः केन्द्रांघ्रिष्वविशेषतः\Dn{}\\ मन्दौजान्ते द्वितीयान्तः शैघ्रस्य स्याद् यदा तदा\DDn{}}
\VerseQ{\PrEn{L136}{136}Anyone who wants an exact value should test the fast apogee. Starting at the beginning of retrograde motion, or at the greatest fast result, and continuing up to disappearance:}{\PrSa{L136}{136}शीघ्रोच्चं तु परीक्ष्यं स्याद्धीमता सूक्ष्मताप्तये\Dn{}\\ वक्रारम्भात् प्रभृत्यस्ते शैघ्राद्वा परमात् फलात्\DDn{}}
\VerseQ{Test Venus’s distance from the true Sun and write it down daily. Likewise at rising, beginning with its first appearance, for as many as 70 days.}{परीक्ष्यानुदिनं लेख्यं स्फुटार्कादन्तरं भृगोः\Dn{}\\ उदयादुदये तद्वद् अह्नामासप्ततेरपि\DDn{}}
\VerseQ{Correct the interval between the Sun and Venus by the difference in their slow results for that day. Before disappearance the difference between the slow results of Venus and the Sun is added; afterward it is subtracted.}{अर्कशुक्रान्तरे तत्तु दिनमान्दफलान्तरम्\Dn{}\\ मौढ्यात् प्राग्धनमच्छार्कमान्दान्तरमृणं पुनः\DDn{}}
\VerseQ{This gives the differences between mean and true Venus in the two quadrants, day by day. In Pisces reverse the difference between the slow results. Find the time of equality by proportion.}{मध्यस्फुटाच्छयोर्भेदाः पदयोः स्युर्दिने दिने\Dn{}\\ मीने मान्दान्तरं व्यस्तं साम्यकालोऽनुपाततः\DDn{}}
\VerseQ{Whenever the differences between the mean and true positions are equal in the two quadrants, take the true mean Venus for the time halfway between them and add 6 signs:}{मध्यस्फुटान्तरे तुल्ये पदयोर्द्वे यदा यदा\Dn{}\\ तन्मध्यकालजं शुक्रस्फुटमध्यं तु षड्भयुग्\DDn{}}
\VerseQ{\Mk{mL47.127}{0}{0}{216}{216}That is the fast apogee. Or test it when that position agrees with the mean. In the last quadrant, test from the greatest result to the last day of visibility:}{शीघ्रोच्चमत्र तन्मध्यसाम्ये वापि परीक्ष्यताम्\Dn{}\\ अन्त्ये पदे फलादन्त्यादास्वदृष्टिदिनावधेः\DDn{}}
\VerseQ{\Mk{mL47.128}{768}{768}{0}{0}And in the first, after rising, for the days of visibility. When the Sun or the apogee is at the end of Scorpio, and Venus is retrograde, old or young:}{आद्येऽप्युदयतः पश्चात् स्वदृष्टिद्युगणावधेः\Dn{}\\ वृश्चिकान्ते रवौ वोच्चे वृद्धे वाले च वक्रिणि\DDn{}}
\VerseQ{Venus has the same latitude in both cases, which makes testing easier. The same holds at a meeting in forward motion, because the node and the fast apogee agree.}{तुल्यत्वात् सितविक्षिप्तेर्लाघवं स्यात् परीक्षणे\Dn{}\\ इहानुलोमयोगेऽपि पातशीघ्रसमत्वतः\DDn{}}
\VerseQ{When the Sun is at the end of Taurus or Scorpio, the latitude is equal in the two quadrants. When the Sun or the apogee is in the first part of Jyeṣṭhā, Venus when old and Venus when young are retrograde:}{वृषकीटान्तगे सूर्ये समः क्षेपः पदद्वये\Dn{}\\ ज्येष्ठाद्यांशे रवौ वोच्चे वक्रिणोर्वृद्धबालयोः\DDn{}}
\VerseQ{And the two slow base results of Venus are generally close to the Sun’s. So too at retrograde meetings in the 20th degree of Capricorn and Cancer.}{भृगोर्दोःफलयोर्मान्दे प्रायोऽर्कफलसाम्यतः\Dn{}\\ मृगकर्कटयोर्वक्रयोगे विंशांशके तथा\DDn{}}
\VerseQ{\Mk{mL47.132}{769}{769}{0}{0}The meetings of Venus and the Sun go right around the circle in 20 revolutions of Jupiter. This is in year 237, at the end of the first quadrant of the anomaly.}{चक्रे शुक्रार्कयोर्योगो विंशत्या गुरुपर्ययैः\Dn{}\\ कृत्स्ने चरति केन्द्राद्यपदान्तेऽब्देऽत्र सद्गुरौ\DDn{}}
\VerseQ{\Mk{mL47.133}{770}{770}{0}{0}In 235 years plus a day there are 147 revolutions of the anomaly; in 8 years less 148 nāḍikās there are 5.}{शबरैर्वत्सरैरेकदिनाढ्यैः केन्द्रपर्ययाः\Dn{}\\ सेवकाः स्युः शरादानैर्देवकीघटिकोनितैः\DDn{}}
\VerseQ{\PrEn{L137}{137}\Mk{mL47.134}{771}{771}{0}{0}There are five meeting places in each period of eight years. They are at the end of Pisces, at 18° Capricorn, at 6° Scorpio, at 24° Leo:}{\PrSa{L137}{137}योगस्थानानि पञ्च स्युरब्दानामष्टकेऽष्टके\Dn{}\\ मीनान्ते मृगधृत्यंशे कीटे षट्के हरौ जिने\DDn{}}
\VerseQ{And at 12° Gemini. Those are the five places in order at the start of the cycle. They move backward, in order, by 3° in ten years.}{यमे भानौ युगादौ स्युः क्रमात् स्थानानि पञ्च वै\Dn{}\\ क्रमाच्चलन्त्यधस्तानि त्रीनंशान् दशवत्सरैः\DDn{}}
\VerseQ{At each of the five places in the eight-year period each kind of meeting occurs once. Venus disappears ten times and comes into view ten times.}{सकृत्सकृदुभौ योगौ पञ्चस्वब्दाष्टके ततः\Dn{}\\ दशकृत्वोऽस्तमेत्यच्छो दशकृत्व उदेति च\DDn{}}
\VerseQ{\Mk{mL47.137}{772}{773}{0}{0}Where one meeting occurs, the other occurs four years later, with the Sun 73′ short, in the adjoining fifth of the same place.}{एको यत्र यदा योगस्तत्रान्योऽब्दचतुष्टये\Dn{}\\ गाथालिप्तोनिते भानौ तत्पञ्चांशे निरन्तरे\DDn{}}
\VerseQ{When a meeting occurs at one of the places specified for testing, or comes close to doing so within the eight years, test as described before.}{उक्तेषु तु परीक्षायाः स्थाने यत्र युतिस्तदा\Dn{}\\ अब्दाष्टके समीपे वा परीक्षेतोक्तवत् पुरा\DDn{}}
\HeadD{Keeping observations for later generations}
\VerseQ{The motions of the planets and their apogees are to be found by bringing together what one sees and what has been handed down. For the mean positions given in the treatises disagree and settle nothing,}{प्रत्यक्षैतिह्ययोगाभ्यां ज्ञेया खेटोच्चयोर्गतिः\Dn{}\\ मध्यमानां विरोधात्तु शास्त्रोक्तानामनिर्णयात्\DDn{}}
\VerseQ{\Mk{mL47.140}{774}{774}{0}{0}since they contradict one another, or what can be seen. To remove that, an astronomer who has the qualities told in the Saṃhitā, and able pupils,}{मिथः प्रत्यक्षतो वापि विरोधात् तन्निराकृतेः\Dn{}\\ संहितोक्तगुणैर्युक्तदक्षशिष्यगुणान्वितः\DDn{}}
\VerseQ{and who is well supported by a king who does good and seeks victory, should tell his pupils the times of eclipses, meetings of planets, disappearances, retrograde motion, and meetings of stars and planets,}{दैवज्ञः सुभृतो राज्ञा धार्मिकेण जयैषिणा\Dn{}\\ ग्रहणग्रहयोगास्तवक्रोडुग्रहयोगजान्\DDn{}}
\VerseQ{so that the knowledge is kept safe from one pupil to the next. This is the means of knowledge that the Upaniṣad calls “what is handed down.”}{कालान् ब्रूयात् स शिष्येभ्यो गुप्तये शिष्यसन्ततौ\Dn{}\\ ऐतिह्याख्यं प्रमाणं तत् प्राहेहोपनिषच्छ्रुतिः\DDn{}}
\VerseQ{Let the pupils write it in a book, in verse or in prose, in Sanskrit or Prakrit or in their own local language.}{लेख्यं तत् पुस्तके शिष्यैः पद्यं वा गद्यमेव वा\Dn{}\\ संस्कृतैः प्राकृतैर्वापि स्वीयया देशभाषया\DDn{}}
\VerseQ{Be alert to every instance, whether one body covers or grazes the other, whether they are two planets or a planet and a star. Make a point of recording them all.}{भेदोल्लेखाविशेषेण ग्रहयोर्ग्रहतारयोः\Dn{}\\ अप्रमत्तेन विज्ञेयाः सर्वे लेख्याः प्रयत्नतः\DDn{}}
\VerseQ{Record even the minutes of separation between the disks when their latitudes are close. Later, when the revolutions of the Sun and a planet end together, let the following be tested:}{आसन्नक्षेपयोर्वापि बिम्बान्तरकला अपि\Dn{}\\ युगपत् पर्ययान्तेऽस्मात् परीक्ष्या रविखेटयोः\DDn{}}
\VerseQ{\PrEn{L138}{138}Those in the observer’s line should test this. If the meeting or the end of the revolution falls in daylight, let them test the separation of the disks during the two nights on either side.}{\PrSa{L138}{138}स्ववंशजैर्युतिर्वाह्नि भगणान्तो यदा तदा\Dn{}\\ बिम्बान्तरं परीक्ष्यं स्यादभितो निशयोर्द्वयोः\DDn{}}
\VerseQ{They too should write all of this in the book of planetary meetings. I gave the number of years near the end of a revolution earlier.}{लेख्यं तैरपि तत् सर्वं ग्रहयोगस्य पुस्तके\Dn{}\\ आसन्नभगणान्तोऽब्दगणः पूर्वमुदीरितः\DDn{}}
\VerseQ{\Mk{mL47.148}{775}{776}{0}{0}For the Sun and Venus’s fast apogee there is an exact one too: 948 years. The Sun and Mercury’s fast apogee come into conjunction in about 263 years.}{रव्यच्छशीघ्रयोः सूक्ष्मो दैवाधीनोऽपि वा स च\Dn{}\\ रविज्ञशीघ्रयोर्योगः प्रायो गोचरवत्सरैः\DDn{}}
\VerseQ{\Mk{mL47.149}{777}{777}{0}{0}There is a close return after 46 years, then short of the solar and lunar reckoning. After 13 years the excess is 3° less 36′:}{तत्त्वाब्दादूर्ध्वमासन्ने सौराच्चान्द्रादधस्तदा\Dn{}\\ षट्त्रिंशल्लिप्तिकोनांशत्रिकोणोर्ध्वं त्रयोदशात्\DDn{}}
\VerseQ{\Mk{mL47.150}{778}{778}{0}{0}The revolutions of Mercury’s anomaly are 41, 145, and 829, in order. The 41 revolutions of its anomaly take 4,751 days.}{कविः शिवाय धात्रीजो ज्ञकेन्द्रभगणाः क्रमात्\Dn{}\\ कृष्णोत्सवदिनैस्तस्य कविकेन्द्रस्य पर्ययाः\DDn{}}
\VerseQ{\Mk{mL47.151}{779}{779}{0}{0}In 605 years Jupiter completes a whole number of revolutions, and very nearly so in 83. In 261 or 344 years too, the meeting on the circle is close.}{मनीषाब्दे गुरोः पूर्णा भगणाः प्रायशो गजैः\Dn{}\\ यतीन्द्रे विह्वले वापि योगश्चक्रे समीपगः\DDn{}}
\VerseQ{\Mk{mL47.152}{780}{780}{0}{0}During one revolution of Jupiter’s anomaly the Sun makes one revolution and one sign, plus 3° and \Fr{1}{7} of a degree.}{स राशिभगणो भानोरंशत्रयसमन्वितः\Dn{}\\ अंशस्वरांशसंयुक्तो मन्त्रिणः केन्द्रपर्यये\DDn{}}
\VerseQ{Half that motion of the mean Sun takes you from the meeting to the middle of retrograde motion. When the 11th revolution of the anomaly is complete, in Jupiter’s second revolution:}{योगाद् वक्रगतेर्मध्ये तदर्धं रविमध्यमम्\Dn{}\\ केन्द्रस्यैकादशे पूर्णे द्वितीये भगणे गुरोः\DDn{}}
\VerseQ{\Mk{mL47.154}{781}{781}{0}{0}The mean Sun is ahead by 4° and 33′. When the fast anomaly comes to the junction of two quadrants just where the first quadrant of the slow anomaly ends:}{देवलिप्ताधिकाब्ध्यंशैरधिके रविमध्यमे\Dn{}\\ मान्दकेन्द्रपदाद्यन्ते पदसन्धिश्चले यदा\DDn{}}
\VerseQ{As before, find the circles at the ends of the odd quadrants from the sum and the difference of the two results. When the true and true mean positions are 6 signs from the mean Sun:}{प्राग्वदोजान्तयोर्वृत्ते फलयुग्भेदसङ्क्रमात्\Dn{}\\ स्फुटस्य स्फुटमध्यस्याप्यर्कमध्याद् भषट्कगे\DDn{}}
\VerseQ{They agree, so the true mean planet is the mean Sun plus 6 signs. For Jupiter this can be tested in every sign over 12 years.}{साम्याद् षड्भाधिकं भानुमध्यं स्यात् स्फुटमध्यमम्\Dn{}\\ प्रतिराशि परीक्ष्यं स्याद् द्वादशाब्दैर्गुरोश्च तत्\DDn{}}
\VerseQ{It can be found for every seventh part by using seven revolutions as well. For the true mean planet travels equal arcs in the two halves of the circle.}{प्रतिसप्तांशकं ज्ञेयं सप्तभिर्भगणैरपि\Dn{}\\ चक्रार्धयोर्यतः साम्यं स्फुटमध्यस्य भोगयोः\DDn{}}
\VerseQ{\PrEn{L139}{139}But when a planet’s apogee and perigee lie in the places in question, the half beginning with Capricorn takes longer and the half beginning with Cancer takes less time.}{\PrSa{L139}{139}कालस्य तत्प्रदेशस्थे ह्युच्चनीचे ग्रहस्य तु\Dn{}\\ आधिक्यं मकरादेः स्यात् कर्क्यादेरल्पकालता\DDn{}}
\VerseQ{\Mk{mL47.159}{0}{0}{217}{217}A quarter of the mean motion in the difference between those times is the planet’s greatest slow result.}{कालद्वयान्तरे भुक्तिर्मध्यमा यावती ततः\Dn{}\\ चतुरंशफलं मान्दं परमं स्याद् द्युचारिणाम्\DDn{}}
\VerseQ{At the end of the first quadrant of the slow anomaly, let the mean Sun be below the mean Jupiter by the greatest slow result; at the end of the third, let it be above by that amount.}{मान्दस्याद्यपदान्तेऽर्कमध्यमं गुरुमध्यमात्\Dn{}\\ अधऊर्ध्वं तृतीयान्ते तन्मन्दान्त्यफलान्तरे\DDn{}}
\VerseQ{At those times the mean and the true mean meet. Just before disappearance and just after reappearance, find the difference as before:}{यदा तदा तयोर्योगो मध्यमस्फुटमध्ययोः\Dn{}\\ प्रागस्तमयतः पश्चादुदयात् प्राग्वदन्तरम्\DDn{}}
\VerseQ{Between the true planet and the true Sun. The difference between the true mean planet and the mean Sun is the arc of the base of the anomaly. Take the result from the circle for the end of an odd quadrant:}{ग्रहार्कस्फुटयोर्ज्ञेयं स्फुटमध्यार्कमध्ययोः\Dn{}\\ विवरं केन्द्रदोश्चापं फलमोजान्तवृत्तजम्\DDn{}}
\VerseQ{And use the base Sine. What has been found is the difference between the true mean and the true planet. The Sines of the two are the divisor and the multiplier for the circumference at the end of the odd quadrant.}{आनीय दोर्गुणाल्लब्धं स्फुटमध्यस्फुटान्तरम्\Dn{}\\ हारो गुणश्च तज्जीवे ह्योजान्तपरिधेस्ततः\DDn{}}
\VerseQ{\Mk{mL47.164}{0}{0}{218}{218}This gives the circumference at that time. Multiply the difference between it and the circumference at the end of the odd quadrant by the Radius and divide by the Versed Sine of the upright arc.}{तत्कालपरिधेर्लाभस्तस्य चौजान्तजस्य च\Dn{}\\ अन्तरं त्रिज्यया हत्वा कोटिबाणहृतं ततः\DDn{}}
\VerseQ{\Mk{mL47.165}{782}{782}{0}{0}Add this to the circle at the turning points or subtract it, whichever brings it nearer to the circle for that time. That gives the circle at the junctions of the two halves. So now you have both slow circles.}{तत्कालवृत्तसामीप्यं यथा स्वर्णं तथायने\Dn{}\\ वृत्ते तद्गोलसन्ध्योः स्याद् मान्दे वृत्ते उभे तया\DDn{}}
\HeadD{Comparing the handed-down apogees}
\VerseQ{The midnight system first gives Mars’s slow apogee as 4 signs less a third of a sign. Later the value is 8° greater.}{त्र्यंशोनं भचतुष्कं प्रागार्धरात्रिकमीरितम्\Dn{}\\ मन्दोच्चमसृजः पश्चादष्टभागाधिकं ततः\DDn{}}
\VerseQ{\Mk{mL47.167}{783}{783}{0}{0}In the chapter in gītikā verses, Āryabhaṭa gives 118° in his own notation. The first part of the \emph{Khaṇḍakhādyaka} gives the midnight value itself.}{गीतिकायां भटेनोक्तं द्हेति स्वपरिभाषया\Dn{}\\ आर्धरात्रिकमेवोक्तं प्रथमं खण्डखाद्यके\DDn{}}
\VerseQ{\Mk{mL47.168}{784}{784}{0}{0}The latter part of that same work adds 17° to it. Śrīpati, Muñjāla, Sūryadeva, and others accept that value.}{तस्यैवोत्तरभागे तदत्यष्ट्यंशसमन्वितम्\Dn{}\\ तच्च श्रीपतिमुञ्जालसूर्यदेवादिसम्मतम्\DDn{}}
\VerseQ{\Mk{mL47.169}{785}{785}{0}{0}It is the very value my teacher’s teacher Parameśvara gives. After 55 years of testing he gave an exact handbook:}{तदेव परमाचार्यो ममाह परमेश्वरः\Dn{}\\ पञ्च पञ्चाशदब्दान् यः परीक्ष्य करणं स्फुटम्\DDn{}}
\VerseQ{\PrEn{L140}{140}Called \emph{Dṛggaṇita}. There he gives the slow apogees of the star-planets stated by Muñjāla, and for the Sun the slow apogee stated by Śrīpati.}{\PrSa{L140}{140}आह दृग्गणिताख्यं यत् तत्र मुञ्जालकोदितम्\Dn{}\\ ताराग्रहाणां मन्दोच्चमार्के श्रीपतिनोदितम्\DDn{}}
\VerseQ{\Mk{mL47.171}{786}{787}{0}{0}His son told me that this was his own view too. The degrees of the slow apogees, starting with the Sun, are 78° and 7\,\Fr{1}{3}°:}{मन्दोच्चं तत्सुतः प्राह तन्मतं मह्यमेव च\Dn{}\\ सूर्यान्मन्दोच्चांशा वसुतुरगाः पर्वताश्च सत्र्यंशाः\DDn{}}
\VerseQ{\Mk{mL47.172}{788}{789}{0}{0}Then 127°, 220°, 172°, 80°, and 240°. This is the one given in the \emph{Mānasa} among the five āryā verses of epoch constants.}{स्वररवयः खाकृतयो द्विनगभुवोऽशीतिरभ्रजिनाः\Dn{}\\ ध्रुवार्यापञ्चके त्वेका मानसे कथिता त्वियम्\DDn{}}
\VerseQ{\Mk{mL47.173}{790}{790}{0}{0}The revolutions in the \emph{Sūryasiddhānta} give 4 signs and a third of a sign. For Mercury the value is 7 signs 10° 19′, and for Jupiter the counsellor it is 5 signs 21° 0′.}{सत्र्यंशं भचतुष्कं स्यात् सूर्यसिद्धान्तपर्ययैः\Dn{}\\ धन्यो ज्ञोऽपि स सौम्यस्य ज्ञानिन् पुत्रेशमन्त्रिणः\DDn{}}
\VerseQ{\Mk{mL47.174}{791}{793}{219}{219}For bright Venus it is 2 signs 19° 39′, and for Saturn 7 signs 26° 37′. Multiply the elapsed Kali years by the count of revolutions and divide by 200,000: the minutes you get are to be added. Or multiply the count of revolutions by the time you want, counted from the beginning of the day of Brahmā, and divide by 4,000. What comes out is the slow apogee in revolutions and smaller units. Here are the counts of the revolutions of the slow apogees:}{धिगन्धकारमच्छस्य स्थूलोच्चं खस्थमार्किजम्\Dn{}\\ कल्यब्दाद् भगणघ्नात् स्वं लक्षद्वयहृतात् कलाः\\ कल्पादिष्टघ्नभगणान्नानानिभहृतं फलम्\Dn{}\\ मन्दोच्चं भगणादि स्यान्मन्दोच्चभगणा अमी\DDn{}}
\VerseQ{\Mk{mL47.175}{794}{795}{0}{0}Starting with the Sun, the revolutions are 387, 204, 368, 900, 535, and 39. Starting with Mars, the revolutions of the nodes are 214, 488, 174, 903, and 662.}{सज्जलं वानरो दत्तिलं ज्ञानधी-\\ र्मार्गणो धीगनुद्भास्करात् पर्ययाः\Dn{}\\ भास्करो देहवान् वासुकिर्गानधी\\ रक्षितो भूमिजात् पातजाः पर्ययाः\DDn{}}
\VerseQ{\Mk{mL47.176}{796}{796}{0}{0}Bhāskara gives the values stated by Āryabhaṭa in the midnight system: 16, 8, 24, 11, and 22, in order:}{आर्धरात्रिकसिद्धान्ते भटोक्तान्याह भास्करः\Dn{}\\ अष्टिरष्टौ जिना रुद्रा विंशतिर्द्व्यधिकाः क्रमात्\DDn{}}
\VerseQ{Multiplied by 10, these are the degrees of the slow apogees of Jupiter, Venus, Saturn, Mars, and Mercury. Only for Jupiter and Mars are the values very rough here.}{दशघ्ना गुरुशुक्रार्किभौमज्ञांशाः स्वमन्दजाः\Dn{}\\ गुरुभूमिजयोरेव स्थूलता महतीह तु\DDn{}}
\VerseQ{In the sunrise system all the values are rough; Saturn’s alone differs only a little. This is what is accepted, because many observers agree.}{स्थूलान्यौदयिके सर्वाण्यार्केरेवाल्पमन्तरम्\Dn{}\\ परीक्षकाणां संवादाद् बहूनामेवमिष्यते\DDn{}}
\VerseQ{\Mk{mL47.179}{797}{797}{0}{0}Āryabhaṭa himself gave two versions precisely to encourage testing. One revolution of the anomaly takes 780 civil days.}{परीक्षा चोदनार्थं हि द्वेधाहार्यभटः स्वयम्\Dn{}\\ नहसैर्दिवसैरेकः सावनैः केन्द्रपर्ययः\DDn{}}
\VerseQ{\PrEn{L141}{141}\Mk{mL47.180}{798}{798}{0}{0}In 79 revolutions of the Sun plus two days, Mars completes 37 revolutions of its anomaly. Likewise in 363 solar revolutions there are 170 revolutions of the anomaly.}{\PrSa{L141}{141}दिनद्वयाधिकैर्धीस्थैरसृजोऽर्कस्य पर्ययैः\Dn{}\\ केन्द्रजा भगणा स्थूला असङ्ख्या गोतलैस्तथा\DDn{}}
\VerseQ{\Mk{mL47.181}{799}{799}{0}{0}In 943 solar revolutions and a quarter of a degree Saturn makes 32 revolutions. In 59 years it makes two and another 47′.}{अंशपादाधिकश्चार्कैर्गोवधैः फलपर्ययाः\Dn{}\\ एकोनषष्टिवर्षैर्द्वौ सुम्भलिप्ताधिकाः शनेः\DDn{}}
\VerseQ{Whenever any star is covered, or there is an occultation or a grazing, a knowledgeable astronomer must be alert and report it.}{यत्किञ्चिद्भं यदा छन्नं ग्रहणोल्लेख एव वा\Dn{}\\ अप्रमत्तेन तद्वाच्यं दैवज्ञेन विपश्चिता\DDn{}}
\VerseQ{The time and the marks by which the star can be identified from the stars close to it should all be written in books, in verse or in prose.}{कालश्च लक्षणं भस्य समीपस्थैस्तु तारकैः\Dn{}\\ सकलं लिखितं पद्यैर्गद्यैर्वा पुस्तकेषु तत्\DDn{}}
\VerseQ{Some of those who come after him in his line may see or study the record, test the event again and again in the 363rd year, and settle:}{दृष्ट्वाप्यधीत्य वा केचिद् भविष्यन्तः स्ववंशजाः\Dn{}\\ गोतलाब्दे परीक्ष्यैव निर्णयेयुर्मुहुर्मुहुः\DDn{}}
\VerseQ{The exact mean motion from a meeting with the very same star. Then, when the mean Sun again matches the mean Sun given in the received report:}{तेनैव भेन संयोगे सुसूक्ष्मां मध्यमां गतिम्\Dn{}\\ ऐतिह्योक्तार्कमध्येन पुनरप्यर्कमध्यमे\DDn{}}
\VerseQ{\Mk{mL47.186}{800}{801}{0}{0}The interval between such meetings of Sun and planet is a cycle. After 79, 47, 32, or 15 years the mean Sun at the planet’s return to the same star will in fact differ from the mean Sun at the first meeting, now below it and now above.}{तुल्ये योगे युगं सूर्यग्रहयोः समयोऽन्तरे\Dn{}\\ धीस्थसर्वफलमान्यवत्सरेष्वाद्ययोगरविमध्यतः पुनः\Dn{}\\ तद्भखेटसमतार्कमध्यमं भिन्नमेव खलु चाधऊर्ध्वयोः\DDn{}}
\VerseQ{The star is fixed, and the true planet is in the same place as the star. So set down the true planet established from the received report.}{तारकायाः स्थिरत्वात् तद्ग्रहस्फुटसमत्वतः\Dn{}\\ ऐतिह्यवाक्यसिद्धं तत्प्रतिराश्य ग्रहस्फुटम्\DDn{}}
\VerseQ{With the two mean positions of the Sun, work backward from the true planet to its mean, repeating until nothing changes. The difference between the two settled mean positions:}{उभाभ्यां रविमध्याभ्यां तन्मध्ये चाविशेषयेत्\Dn{}\\ कर्मणा विपरीतेन निश्चलग्रहमध्ययोः\DDn{}}
\VerseQ{Is the amount by which the revolutions for the intervening time are greater or less.}{अन्तरेणाधिका वोना भगणाः कालभेदजाः\Dn{}}
\HeadD{Finding the node from eclipses}
\Row{Now let me explain the quarter of the verse, “and the Moon by the meeting of the Sun and the Moon.” First settle the Moon’s node from lunar eclipses:}{अथ विव्रियते पादो ‘रवीन्दुयोगात् प्रसाधितश्चेन्दुः’ इति\Dn{} तत्र शशिग्रहणैः प्रथमं तत्पातस्य निर्णयः कार्यः\Dn{}}
\VerseQ{Solar eclipses also let us determine the disks and the parallax in longitude. When the Moon is dark copper red at mid-eclipse:}{सूर्योपरागतश्चापि बिम्बलम्बननिर्णयः\Dn{}\\ सकृष्णताम्रतामध्ये ग्रहणस्य यदा विधोः\DDn{}}
\VerseQ{\PrEn{L142}{142}The true Moon is exactly the true Sun plus 6 signs. The node is there too, and the sum of the diameters of the disks at that time:}{\PrSa{L142}{142}तदा सषड्भमर्कस्य स्फुटमेव विधोः स्फुटम्\Dn{}\\ तदा पातश्च तत्तुल्यबिम्बयोगोऽपि तत्र तु\DDn{}}
\VerseQ{\Mk{mL47.194}{0}{0}{220}{220}Is equal to the motion of one relative to the other over the duration of the eclipse.}{ग्रहणस्थितिकालोत्थगत्यन्तरसमं भवेत्\DDn{}}
\VerseQ{\Mk{mL47.195}{802}{802}{0}{0}In an eclipse belonging to Brahmā, if only a smoky appearance is seen and there is doubt, the latitude is about half the sum of the diameters at contact. The same generally holds in an eclipse belonging to Yama.}{संशये धूम्रतामात्रे ग्रहणे ब्रह्मदैवते\Dn{}\\ सम्पर्कार्धसमः क्षेपः प्रायोऽपि यमदैवते\DDn{}}
\VerseQ{\Mk{mL47.196}{803}{803}{0}{0}For each of the seven gods beginning with Brahmā, the same eclipse comes back time and again at the 358th full moon, after eight of its cycles have passed.}{ब्राह्मादिभ्यस्तु सप्तभ्यो हिमगौ पर्वणि ग्रहः\Dn{}\\ मुहुर्मुहुः स एव स्यात् गते तत्पर्ययाष्टके\DDn{}}
\VerseQ{\Mk{mL47.197}{804}{804}{0}{0}The number of days is 10,572 less three nāḍikās. Test the latitude at these eclipses to find the revolutions of the node.}{द्युगणः प्रथमं ज्ञेयो नाडिकात्रितयोनितः\Dn{}\\ एषु क्षेपं परीक्ष्यैव विज्ञेयाः पातपर्ययाः\DDn{}}
\VerseQ{At the full moon after 223 months, much the same eclipse comes back time and again. The Moon’s anomaly, too, comes close to the same value after 223 lunar months.}{गिरीन्द्रे पर्वणि प्रायस्तदेव ग्रहणं मुहुः\Dn{}\\ चन्द्रकेन्द्रस्य चासत्तिर्गिरीन्द्रे मासि चैन्दवे\DDn{}}
\VerseQ{\Mk{mL47.199}{805}{806}{0}{0}Likewise after 3 times 358 lunar months, when the days elapsed number 31,716. Add five periods of 223 months to six periods of 358 months:}{गानघ्नहिमगौ तद्वद् द्युगणे तोयसङ्कुले\Dn{}\\ गिरीन्द्रैः पञ्चभिर्युक्तैः षड्घ्नैर्हिमगुसङ्ख्यकैः\DDn{}}
\VerseQ{\Mk{mL47.200}{807}{808}{0}{0}The anomaly completes a whole number of revolutions in those 3,263 months. The elapsed time in days and nāḍikās is 36,358 days and 19 nāḍikās.}{मासैस्तैर्गीतरागज्ञैः पूर्यन्ते केन्द्रपर्ययाः\Dn{}\\ धन्या हि मूलतालज्ञा नाड्यादिर्द्युगणस्तथा\DDn{}}
\VerseQ{\Mk{mL47.201}{809}{809}{0}{0}In 251 months there are 269 revolutions of the anomaly. But they agree with none of the months that open a series of six-month steps.}{मासैः कुमारसङ्ख्यैः स्युर्धर्तारः केन्द्रपर्ययाः\Dn{}\\ षट्चयेषु मुखैर्मासैः सर्वैर्न्न समता यतः\DDn{}}
\VerseQ{\Mk{mL47.202}{810}{810}{0}{0}So the 251 months are of no use for eclipses. The 3,263 months, multiplied by 13, do bring the full moon to the node.}{ततः कुमारमासाः स्युर्ग्रहणेऽनुपयोगिनः\Dn{}\\ गोपघ्ना गीतरागास्ते पातपर्वत्वमागताः\DDn{}}
\VerseQ{The node gains more than 2\,\Fr{1}{8}° with each return here. If you start from the eclipse of Brahmā you will lose the full moons at the node.}{साष्टांशांशद्वयाधिक्यात् पातस्येह पुनः पुनः\Dn{}\\ आरभेत यदि ब्राह्मादुत्सृजेत् पातपर्वताः\DDn{}}
\VerseQ{So begin testing from an eclipse belonging to Yama. Afterward those belonging to Agni, Varuṇa, and the others will come in reverse order.}{परीक्षामारभेतातो ग्रहणाद् यमदैवतात्\Dn{}\\ आग्नेयवारुणादीनि भविष्यन्त्युत्क्रमात्ततः\DDn{}}
\VerseQ{\PrEn{L143}{143}\Mk{mL47.205}{811}{811}{0}{0}In 13 cycles six of the eclipses occur twice and one of them once. In the 14th cycle, or even in the 15th, there may be no eclipse.}{\PrSa{L143}{143}त्रयोदशसु षट् च द्विः सकृदन्यतमो ग्रहः\Dn{}\\ चतुर्दशे युगे न स्याद् ग्रहः पञ्चदशेऽपि वा\DDn{}}
\VerseQ{\Mk{mL47.206}{812}{812}{0}{0}If you take the 358 lunar months as a cycle and begin with Brahmā, each of the seven beginning with Brahmā can occur about 100 times, in order.}{युगं हिमगुमासं चेद् ब्राह्मादारभ्य तु क्रमात्\Dn{}\\ एकैकं शतकृत्वः स्यात् प्रायो ब्राह्मादिसप्तसु\DDn{}}
\VerseQ{\Mk{mL47.207}{813}{813}{0}{0}The seven gods are to be identified in order, at intervals of six months: Brahmā, the Moon, Indra, Kubera, Varuṇa, Agni, and Yama. \Src{\emph{Bṛhatsaṃhitā} 5.19}}{षण्मासोत्तरवृद्ध्या विज्ञेयाः सप्त देवताः क्रमशः\Dn{}\\ ब्रह्मशशीन्द्रकुबेरा वरुणाग्नियमाश्च विज्ञेयाः\DDn{}}
\VerseQ{That is what the Saṃhitā says, and it also gives the different effects in order. In periods of 18 years, too, starting from the last and proceeding in reverse over and over:}{संहितायामिति प्रोक्ता फलभेदा अपि क्रमात्\Dn{}\\ अब्दाष्टादशकेऽप्यन्त्यादुत्क्रमेण मुहुर्मुहुः\DDn{}}
\VerseQ{Each eclipse can occur eight times in its cycle here. If the Moon is in the visible half of the sky, the eclipse is seen; if it is in the invisible half, it is not.}{एकैकमष्टकृत्वः स्याद् ग्रहणं तद्युगेष्विह\Dn{}\\ दृश्ये चन्द्रे ग्रहो दृश्यो ह्यदृश्यार्धगते न च\DDn{}}
\HeadD{What successive eclipses can reveal}
\VerseQ{Test at intervals of six months, beginning with Brahmā and going in order. The time that separates one eclipse from the next, in days, nāḍikās, and the rest:}{मासषट्के परीक्षेत ब्राह्मादारभ्य तु क्रमात्\Dn{}\\ दिननाड्यादिकाः काला विवरे तु द्वयोर्द्वयोः\DDn{}}
\VerseQ{Can differ from one pair to the next. From that difference, settle the base result. In the first eclipse let the Sun’s anomaly be 3 signs and the Moon’s:}{भिन्नाः स्युर्ग्रहयोस्तस्माद् भुजाफलविनिर्णयः\Dn{}\\ आद्यग्रहे रवेः केन्द्रं भत्रयं शशिनः पुनः\DDn{}}
\VerseQ{\Mk{mL47.212}{814}{814}{0}{0}Be 9 signs 12° 33′. In that case the interval is the greatest. In the other case the Sun’s anomaly is 9 signs and the Moon’s is 3 signs 12° 33′.}{बिम्बश्रियेद्ध इत्येवं यदि तद्विवरं परम्\Dn{}\\ यदा भनवकं भानोरिन्दोर्बाला प्रियाङ्गना\DDn{}}
\VerseQ{\Mk{mL47.213}{815}{815}{0}{0}In the first interval the time exceeds the mean by 71 nāḍikās. In the other interval the time falls short of the mean by that much.}{पार्थनाड्यधिकः कालो मध्यात् पूर्वोदितेऽन्तरे\Dn{}\\ अन्ययोर्विवरे कालः तावतोनस्तु मध्यमात्\DDn{}}
\VerseQ{\Mk{mL47.214}{816}{816}{0}{0}From the mean Sun and Moon, the time for six months is 177 days, 11 nāḍikās, and 1 vināḍikā. The difference from that comes from the base results.}{मासषट्के विनाड्यादीन्यहान्यर्केन्दुमध्यमात्\Dn{}\\ ध्यानध्येयस्थसङ्ख्यानि भेदो दोःफलतस्ततः\DDn{}}
\VerseQ{\Mk{mL47.215}{817}{817}{0}{0}From the positive and negative base results of the Sun come 21\,\Fr{1}{2} nāḍikās. From the positive and negative base results of the Moon come 49\,\Fr{1}{2} nāḍikās.}{स्वर्णदोःफलतो भानोर्नाड्यः स्युः सार्धमूर्छनाः\Dn{}\\ पञ्चाशन्नाडिका व्यर्धा स्वर्णदोःफलतो विधोः\DDn{}}
\VerseQ{\Mk{mL47.216}{818}{818}{0}{0}On day 178, if the night is longer, the touch and the release may now and then fall at moonrise and moonset. If that happens with the eclipses of Indra and Kubera:}{हंसाढ्येऽह्न्यधिके रात्रौ स्यातामिन्दूदयास्तयोः\Dn{}\\ स्पर्शमोक्षौ कदाचित्तदैन्द्रकौवेरयोर्यदि\DDn{}}
\VerseQ{\PrEn{L144}{144}\Mk{mL47.217}{819}{819}{0}{0}Find the times when totality begins in both eclipses, or when it ends in both, and work out the times of the greatest bite in each.}{\PrSa{L144}{144}निमीलनद्वये कालं ज्ञात्वा वोन्मीलनद्वये\Dn{}\\ परमग्रासकालौ च यथायुक्त्यवगम्य च\DDn{}}
\VerseQ{From the Sun’s base result, find the two results for the Moon. Settle the apogee from the positive and negative results, or from a pair of equal results.}{अर्कदोःफलविज्ञानाज्ज्ञेये चेन्दोः फले द्वयोः\Dn{}\\ स्वर्णाभ्यां वा समाभ्यां वा फलाभ्यामुच्चनिर्णयः\DDn{}}
\VerseQ{\Mk{mL47.219}{820}{820}{0}{0}In the closest pair of eclipses, 176 days are complete. At the mean interval in months, turn the Sun’s result into a time using the difference between the daily motions.}{तच्छायादिवसाः पूर्णा ह्यत्यासन्नग्रहान्तरे\Dn{}\\ मध्यमे मासकालेऽर्कफलाद् भुक्त्यन्तरागतः\DDn{}}
\VerseQ{Give that time the sign of the base result, but reverse it at the first of the two eclipses. At the first of a pair six months apart, the sign for the Sun is the sign of its base result.}{कालो दोःफलवत्स्वर्णं व्यस्तमाद्यग्रहे द्वयोः\Dn{}\\ षण्मासान्तरयोराद्ये स्वर्णं दोःफलवद्रवेः\DDn{}}
\VerseQ{At the first eclipse the time from the difference in motions has opposite signs for the Sun and the Moon. If this time and the observed time agree, the results for the Moon are equal.}{प्रथमे व्यस्तमर्केन्द्वोः कालो गत्यन्तरोद्भवः\Dn{}\\ दृष्टकालस्य तस्यापि साम्ये तुल्ये फले विधोः\DDn{}}
\VerseQ{\Mk{mL47.222}{821}{821}{0}{0}At the first eclipse the anomaly is 12° 33′ and at the second 5 signs 17° 27′. Or both anomalies may be 6 signs greater. In six months the anomaly grows by 5 signs 4° 54′.}{आद्ये बालप्रियं केन्द्रं द्वितीये सुखसर्पणम्\Dn{}\\ षड्भाढ्यं वोभयोः केन्द्रं षण्मासे वैष्णवं नुमः\DDn{}}
\VerseQ{If the difference between the two times is greater than 11\,\Fr{1}{2} nāḍikās, the anomalies are in different halves of the circle. If it is smaller, they are in the same half.}{सार्धैकादशनाडीभ्यः कालभेदेऽधिके द्वयोः\Dn{}\\ केन्द्रं स्याद्भिन्नगोलस्थं स्वल्पे स्यादेकगोलगम्\DDn{}}
\VerseQ{If the observed time is greater, the result at the later eclipse is the greater when both are negative; when both are positive, the result at the first eclipse is greater. If the observed time is smaller, both cases are reversed.}{दृष्टकालाधिके तूर्ध्वफलाधिक्यमृणे द्वये\Dn{}\\ आद्यग्रहफलाधिक्यं धने स्वल्पेऽन्यथा द्वयम्\DDn{}}
\VerseQ{If the anomalies are in different halves and the observed time is greater, the first result is positive and the second negative. If it is smaller, reverse the signs. If the results are equal, the difference in times comes from the difference in motions.}{गोलभेदेऽधिके दृष्टे धनं पूर्वमृणं परम्\Dn{}\\ व्यस्तमूने गतेर्भेदात् कालभेदः फले समे\DDn{}}
\VerseQ{When both results are negative, the disk is smaller in the first eclipse and larger in the last. When both are positive, it is the other way around. In each case the smaller is a quarter less than the larger.}{ऋणे फलद्वये बिम्बमाद्येऽल्पं महदन्तिमे\Dn{}\\ धने व्यस्तं द्वयोरल्पं पादोनं महतस्ततः\DDn{}}
\VerseQ{\Mk{mL47.227}{822}{822}{0}{0}When the results are equal, the difference in the anomalies has to be found with an instrument. At a distance of 47, a disk of \Fr{1}{2} matches the large one; at a distance of 63, the small one.}{यन्त्रेण केन्द्रभेदस्तु विज्ञेयोऽत्र फले समे\Dn{}\\ सर्वव्यासे लताव्यासे चार्धं बिम्बं महल्लघु\DDn{}}
\HeadD{Measuring disks, latitude, and parallax}
\VerseQ{In an eclipse belonging to Kubera, the disks of the one covered and the one covering can be found separately. Carefully determine half the duration and half the totality:}{कौबेरे ग्रहणे बिम्बे छाद्यच्छादकयोः पृथक्\Dn{}\\ ज्ञेये स्थितिविमर्दार्धे कालं ज्ञात्वेह धीमता\DDn{}}
\VerseQ{\PrEn{L145}{145}Multiply the times of totality and of the whole eclipse by the difference in daily motions and divide by 60. The results are the difference and the sum of the diameters, respectively.}{\PrSa{L145}{145}विमर्दस्थितिकालौ द्वौ गत्यन्तरहतौ हरेत्\Dn{}\\ षष्ट्या बिम्बवियोगश्च योगश्च क्रमशो भवेत्\DDn{}}
\VerseQ{Then take half the sum and half the difference to find the two disks separately. Or multiply the sum of the diameters by the time of totality and divide:}{ततः सङ्क्रमणेनैव ज्ञेयं बिम्बं पृथक् पृथक्\Dn{}\\ यद्वा विमर्दकालेन हत्वा बिम्बयुतिं हरेत्\DDn{}}
\VerseQ{\Mk{mL47.231}{0}{0}{221}{221}By the duration of the eclipse. The quotient is the difference of the two diameters. Take the time from yesterday’s lunar transit to the Moon’s transit at full moon:}{स्थितिकालेन तत्राप्तं वियोगो बिम्बयोर्द्वयोः\Dn{}\\ ह्यस्तनादिन्दुमध्याह्नादा पर्वेन्दुदिनार्धतः\DDn{}}
\VerseQ{And from then to tomorrow’s transit. Find how much each interval differs from 60 nāḍikās. Multiply the differences in breaths by the minutes in the corresponding arcs of the stars and divide by their rising times in breaths at the equator.}{आ च श्वस्तनमध्याह्नात् तत्षष्ठिघटिकान्तरम्\Dn{}\\ यत् तत्प्राणान् भलिप्ताघ्नान् निरक्षासुभिराहरेत्\DDn{}}
\VerseQ{This gives the differences in motion in minutes. Use half their sum here. Now take the eclipses that occur at intervals of six months over seven six-month periods:}{गत्यन्तरकला लब्धास्तद्योगार्धमिहेष्यते\Dn{}\\ षण्मासोत्तरवृद्ध्या यानि ग्रहणानि सप्तषण्मासैः\DDn{}}
\VerseQ{The first and last eclipses are small. In the three beginning with the third the eclipse is total, and in the other two it is generally total too. In the middle set of three:}{आद्येऽन्त्येऽपि च तेषु ग्रहणं स्वल्पं त्रिके तृतीयादौ\Dn{}\\ सकलग्रहणं प्रायो द्वयोः सकलमेव मध्यमे त्रितये\DDn{}}
\VerseQ{If totality is equal on either side, there is no latitude in the middle eclipse.}{अभितः समे विमर्दे क्षेपाभावस्तु मध्यमे ज्ञेयः\DDn{}}
\VerseQ{Multiply the duration or the time of totality by the difference in daily motions and divide by 60. Square the result and subtract it from the square of the sum or the difference of the diameters, respectively.}{स्थितिकालं विमर्दं वा गत्यन्तरहतं हरेत्\Dn{}\\ षष्ट्याप्तकृतिहीनाभ्यां वर्गाभ्यां योगभेदयोः\DDn{}}
\VerseQ{\Mk{mL47.237}{823}{823}{222}{222}Half the square root is the latitude at mid-eclipse. It will be different at the touch and release. For the last three eclipses, divide the minutes the Moon travels in half the duration by 13:}{मूलार्धं मध्यविक्षेपो भेदः स्यात् स्पर्शमोक्षयोः\Dn{}\\ स्थित्यर्धेन्दुगतेर्लिप्ता लोकाप्तास्तूत्तरत्रिके\DDn{}}
\VerseQ{Add and subtract in order, reversing the order for the three through the one belonging to Indra, and repeat the procedure. And when the one covered, the one covering, and the observer are on one and the same line:}{स्वर्णं क्रमात् त्रिषु व्यस्तमैन्द्रान्तेष्वसकृत् तथा\Dn{}\\ छाद्यच्छादकयोर्द्रष्टर्येकसूत्रगतेषु च\DDn{}}
\VerseQ{The disk of the Sun can also be found exactly from half the duration. The orbit of the Moon can also be found from parallax in longitude.}{सूर्यबिम्बं च विज्ञेयं सूक्ष्मं स्थित्यर्धतोऽपि च\Dn{}\\ लम्बनेनापि विज्ञेया कक्ष्या च हिमदीधितेः\DDn{}}
\VerseQ{From the difference between the times of the eclipse on the meridian and on the horizon, find the nāḍikās of parallax in longitude and then the minutes from them.}{खमध्ये क्षितिजे चापि ग्रहणे कालभेदतः\Dn{}\\ ज्ञेया लम्बननाड्यः स्युस्ताभिस्तल्लिप्तिका अपि\DDn{}}
\VerseQ{Once the end of the half month has been settled from lunar eclipses, the end of the month can likewise be settled by reasoning from the declination and the degrees of geographical latitude.}{पक्षान्तनिर्णये जाते ग्रहणैस्तु विधोस्तथा\Dn{}\\ मासान्तोऽपि विनिर्णेयः क्रान्त्यक्षांशैश्च युक्तितः\DDn{}}
\HeadD{Declination and the size of Earth}
\VerseQ{\PrEn{L146}{146}The ancients say that the greatest declination is half the difference you find for the Sun between the time it turns back from the south and the time it turns back from the north.}{\PrSa{L146}{146}याम्यतः प्रतिनिवृत्तिकालतः सौम्यतश्च विदितं यदन्तरम्\Dn{}\\ भास्करस्य दलितं तदेव हि क्रान्तिमाहुरधिकां पुरातनाः\DDn{}}
\VerseQ{That is how Varāhamihira gives the test for declination. Where the Sun reaches noon both to the south and to the north:}{वराहमिहिरेणोक्तमेवं क्रान्तिपरीक्षणम्\Dn{}\\ याम्योत्तरदिशोर्यत्र मध्याह्नं कुरुते रविः\DDn{}}
\VerseQ{Half the sum of the zenith distances in degrees is the declination, and half their difference is the geographical latitude. Where the Sun at noon is only to the south:}{नतांशयोर्युतेरर्धं क्रान्तिरक्षोन्तरस्य च\Dn{}\\ याम्यदिश्येव यत्रार्को मध्याह्नं याति तत्र तु\DDn{}}
\VerseQ{\Mk{mL47.245}{0}{0}{223}{223}Half the difference is the declination, and half the sum of the zenith distances is the geographical latitude. The upright for the Sun at the solstice gives the shift of the solstices, to be subtracted.}{भेदार्धं क्रान्तिरक्षस्तु नतयोगार्धमेव च\Dn{}\\ अयनान्तार्कयुक्कोटिरुणं चलनमायनम्\DDn{}}
\VerseQ{When the Sun is in an odd quadrant, the arc of the upright is added, for planets and for stars. And when the Moon’s node stands at the equinox, its greatest true declination is the larger value.}{धनमोजपदस्थार्ककोटिचापं ग्रहे च भे\Dn{}\\ पाते विषुवतीन्दोश्च स्फुटक्रान्तिः परा तथा\DDn{}}
\VerseQ{\Mk{mL47.247}{0}{0}{224}{224}When the node stands at the other equinox, the greatest declination is the smaller value. Half their difference is the Moon’s greatest latitude.}{पातेऽन्यविषुवत्स्थेऽल्पा परमक्रान्तिरिष्यते\Dn{}\\ अन्तरार्धं तयोः क्षेपः परमश्च विधोर्भवेत्\DDn{}}
\VerseQ{Subtract the Moon’s parallax from its noon arcs of zenith distance. From the difference in a star’s zenith distance between two places, find the circumference of the Earth.}{मध्याह्ननतचापाभ्यां शोध्यं तल्लम्बनं विधोः\Dn{}\\ तारानतान्तराद्भूमेः परिधिर्देशयोर्द्वयोः\DDn{}}
\VerseQ{Suppose a star is at the zenith at one place and 1° away from it at the other. The distance between those places is 14 yojanas in the \emph{Sūryasiddhānta}.}{यत्र यद्भं खमध्यस्थं यत्र चैकांशको नतः\Dn{}\\ चतुर्दशान्तरालेऽर्कसिद्धान्ते योजनानि तु\DDn{}}
\VerseQ{In Āryabhaṭa’s system that number is reduced by a third of itself. Multiply the distance by the degrees in a circle to get the Earth’s whole circumference.}{देशयोर्भटसिद्धान्ते स्वत्र्यंशोनानि तानि हि\Dn{}\\ चक्रांशघ्नानि तानि स्युः कृत्स्नस्य परिधेर्भुवः\DDn{}}
\VerseQ{\Mk{mL47.251}{824}{824}{225}{225}Or measure the interval along the north–south line in bamboo lengths. Multiply by the degrees in a circle, and you have the Earth’s circumference in bamboo lengths.}{याम्योदक्सूत्रगं वंशैरन्तरालं प्रमाय वा\Dn{}\\ चक्रभागहते वंशा भुवः स्युः परिधेस्तदा\DDn{}}
\VerseQ{Once these things are known, anyone who knows the reasoning of the sphere as taught in the treatise can find the ascendant and everything else. Let him then calculate without parallax in longitude:}{ज्ञातेष्वेतेषु शास्त्रोक्तगोलयुक्तिविदाखिलम्\Dn{}\\ ज्ञेयं लग्नादिकं सोऽथ गणयेल्लम्बनं विना\DDn{}}
\VerseQ{Take the discrepancies in nāḍikās at the observed touch and release, multiply by the Radius, and divide by the Sine of the zenith distance in longitude. This gives the greatest parallax in longitude in nāḍikās.}{स्पर्शमोक्षौ च यौ दृष्टौ याः स्युर्नाड्योऽन्तरे तयोः\Dn{}\\ त्रिज्याघ्ना दृग्गतिज्याप्तास्ताः स्युर्लम्बनजाः पराः\DDn{}}
\VerseQ{\PrEn{L147}{147}\Mk{mL47.254}{0}{0}{226}{226}Multiply by the mean daily motions of the Sun and Moon and divide by 60 to get the minutes of the two. Multiply the Earth’s circumference by the Radius and divide by those values to get the orbits of the two bodies.}{\PrSa{L147}{147}अर्केन्दुमध्यभुक्तिघ्ना षष्ट्याप्ता लिप्तिकास्तयोः\Dn{}\\ त्रिज्याघ्नं तद्धृतं वृत्तं भुवः कक्ष्या द्वयोरपि\DDn{}}
\VerseQ{\Mk{mL47.255}{825}{825}{0}{0}Or take the Moon’s orbit as 10 times the minutes in a circle. In the \emph{Sūryasiddhānta} it is 15 times that number of minutes. Multiply the greatest minutes of parallax in longitude by this orbit:}{दशघ्नाश्चक्रलिप्ता वा कक्ष्या कल्प्या विधोरिह\Dn{}\\ तिथिघ्ना सूर्यसिद्धान्ते तद्घ्नलम्बनलिप्तिकाः\DDn{}}
\VerseQ{And divide by the Radius. That gives the Earth’s circumference in yojanas. Multiply the Moon’s orbit by its number of revolutions and divide by the Sun’s number of revolutions:}{परास्त्रिज्याहृता भूमेर्वृत्तं तद्योजनैर्मितम्\Dn{}\\ इन्दोः स्वभगणाभ्यस्ता कक्ष्यार्कभगणैर्हृता\DDn{}}
\VerseQ{\Mk{mL47.257}{0}{0}{227}{227}To get the Sun’s orbit. The difference in parallax in longitude comes from the difference in motion, and parallax in latitude from the ecliptic zenith distance. At the equator with the equinoctial point at the zenith, the day is shorter by eight breaths:}{अर्ककक्ष्या यतो भुक्तिभेदाद् दृक्क्षेपतो नतिः\Dn{}\\ खमध्ये विषुवे यस्माद् दिनं प्राणाष्टकोनितम्\DDn{}}
\VerseQ{Than 30 nāḍikās, or the night is longer by eight breaths. Multiply the minutes of the disks by the true distance in yojanas and divide by the Radius.}{नाडीभ्यस्त्रिंशतो रात्रिर्यद्वा प्राणाष्टकाधिका\Dn{}\\ स्फुटयोजनकर्णघ्नास्त्रिज्याप्ता बिम्बलिप्तिकाः\DDn{}}
\VerseQ{That gives the diameters of the Sun’s and Moon’s disks in yojanas, each the same at all times. Here is a test for the Moon’s second correction to the true position:}{रवीन्दुबिम्बविष्कम्भयोजनानि सदैकधा\Dn{}\\ परीक्षेन्दोर्द्वितीयस्याप्युच्यते स्फुटकर्मणः\DDn{}}
\HeadD{Further tests of the Moon}
\VerseQ{Make the test time and again with any one asterism, or with two far apart, or with several:}{येन केनचिदेवापि नक्षत्रेण मुहुर्मुहुः\Dn{}\\ मिथो दूरगताभ्यां वा द्वाभ्यां कतिपयैरपि\DDn{}}
\VerseQ{Be diligent about testing the Moon’s meetings with stars of small latitude. And whenever the Moon covers or touches a star:}{अल्पविक्षेपकैर्योगेष्विन्दोः कार्याप्यतन्द्रितैः\Dn{}\\ छन्नानि यानि वा स्पृष्टानीन्दुना तानि तान्यपि\DDn{}}
\VerseQ{Write down which star it was, with its identifying marks, and the true Moon at the time. When the difference between the Sun and the Moon’s apogee is 3 signs:}{लेख्यानि लक्षणैर्भानि तत्तदिन्दुस्फुटान्यपि\Dn{}\\ भत्रयं विवरं भानोरिन्दूच्चस्य यदा तदा\DDn{}}
\VerseQ{The stars it meets have the same positions as those true Moons. Then, when the Sun and the Moon’s apogee coincide or stand 6 signs apart, likewise take the meeting with a star midway between.}{तत्तत्स्फुटसमास्तेषां योगभानां यदा पुनः\Dn{}\\ समौ षड्भान्तरौ तद्वत् तन्मध्यस्थभसंयुतिः\DDn{}}
\VerseQ{Half the difference between the two true positions of the Moon is then the greatest result. When the day is over, the Moon meets its apogee two nāḍikās into the night:}{तदेन्दुस्फुटयोर्भेददलं तु परमं फलम्\Dn{}\\ तदा मुक्तेऽहनीन्दूच्चयोगो निशि घटीद्वये\DDn{}}
\VerseQ{\Mk{mL47.265}{826}{826}{0}{0}The Sun in the 20th nāḍikā, and the node in the 22nd: it meets them both. The Sun and the Moon’s apogee, too, meet again after 6,588 days.}{विंश्यामर्केण पातेन द्वाविंश्यां ह्युभसंयुतिः\Dn{}\\ अर्केन्दूच्चयुतिश्चाह्नां देहमोक्षगणेऽपि च\DDn{}}
\VerseQ{\PrEn{L148}{148}After 18 years the meetings occur again in the same order. If the first new or full moon is at the beginning of the day or night, the other is at its end.}{\PrSa{L148}{148}अब्दाष्टादशके भूयः प्राग्वदेव क्रमाद् युतिः\Dn{}\\ आदौ दिवानिशोः पर्व यद्याद्येऽन्यत्तदन्तगम्\DDn{}}
\VerseQ{\Mk{mL47.267}{827}{827}{0}{0}Another 18 years on, with 6,585 days added, the other new or full moon passes from the visible western half into the invisible half in the two returns.}{ऊर्ध्वाष्टादशके तस्मान्महीमातृयुतेऽहनि\Dn{}\\ प्रत्यग्दृश्याददृश्येऽन्यत् पर्व पर्याययोर्द्वयोः\DDn{}}
\VerseQ{When three periods of 18 years are complete, the elapsed nāḍikās are as before. Near the junction of the halves of the sphere the difference between the anomalies of the Sun and Moon is large.}{प्राग्वदेव गता नाड्यः पूर्णेऽष्टादशकत्रये\Dn{}\\ गोलसन्धिसमीपेऽर्कचन्द्रकेन्द्रेऽन्तरं महत्\DDn{}}
\VerseQ{\Mk{mL47.269}{828}{828}{0}{0}With the Sun’s parallax in longitude it can also occur at an interval of 14 nāḍikās. The meeting with the star is earlier and earlier, and the base result of the lunar day grows.}{लम्बनेनापि सूर्यस्य मनुनाड्यन्तरे भवेत्\Dn{}\\ प्राक् प्राङ्नक्षत्रयोगश्च वर्धते तिथिदोःफलम्\DDn{}}
\VerseQ{When either the Sun or the Moon has its full base and the other has no base, test the circle of the one with the full base on both of its courses, northward and southward.}{पूर्णबाहुर्यदा कश्चित् अर्केन्द्वोर्न्निर्भुजः परः\Dn{}\\ पूर्णबाहोस्तदा वृत्तं परीक्षेतायनद्वये\DDn{}}
\VerseQ{Use the differences in the onset of totality and the other times, at the meridian and the two horizons, in eastern, central, and western places, or in places whose differences in longitude are known.}{निमीलनादिभेदेन खमध्ये क्षितिजद्वये\Dn{}\\ प्राङ्मध्यापरदेशेषु ज्ञातदेशान्तरेषु वा\DDn{}}
\VerseQ{Those who know the sphere and are present in the three places can find the circle at the time in each. Or, in a single eclipse on one day, take noon or the middle of the bite:}{गोलज्ञैस्तद्गतैर्ज्ञेयं वृत्तं तात्कालिकं त्रिषु\Dn{}\\ मध्याह्ने ग्रासमध्ये वाप्येकस्मिन् ग्रहणे दिने\DDn{}}
\VerseQ{If the touch and release are in the same half of the sky, use the touch, release, and onset of totality. Three circles can be found for either of the two bodies in an eclipse, as follows:}{स्पर्शमोक्षकपालैक्ये स्पर्शमोक्षनिमीलनैः\Dn{}\\ द्वयोर्वृत्तत्रयं ज्ञेयं ग्रहे कस्यापि तद्यथा\DDn{}}
\VerseQ{Use Āryabhaṭa’s circle or Maya’s circle for the end of an odd quadrant to find the true position of the body with the full base. Then calculate the true eclipse.}{भटवृत्तेन वौजान्तमयवृत्तेन वा स्फुटम्\Dn{}\\ आनीय पूर्णबाहोस्तु गणयेद् ग्रहणं स्फुटम्\DDn{}}
\VerseQ{\Mk{mL47.275}{0}{0}{228}{228}Multiply the greatest Sine by the difference in motion obtained from the observed and calculated onsets of totality. Divide by the Sine of the zenith distance at that time. Multiply by the body’s circumference as stated for noon and divide by the greatest result at noon. Add or subtract this from the noon circumference. For the other horizon the circumference differs from the noon value in the opposite direction.}{दृष्टानीतनिमीलनोत्थगतिभेदाभ्यस्तमन्त्यं गुणं\\ भङ्क्त्वा तन्नतजीवया दिनदलप्रोक्तस्ववृत्ताहतम्\Dn{}\\ मध्याह्नान्त्यफलोद्धृतं दिनदले वृत्ते धनर्णं तथा\\ मध्योक्तादितरद् यथा क्षितिजगं वृत्तं परं व्यत्ययात्\DDn{}}
\VerseQ{\Mk{mL47.276}{829}{831}{0}{0}The Sun’s subtractive and additive circumferences at noon are both 14° less 20′. At 15 nāḍikās from noon, in the east and in the west respectively, increase and decrease the first by 20′, and decrease and increase the other by the same amount. At midnight the values are as at noon.}{ऋणस्वपरिधी रवेर्दिनदले मनूनां द्वयं\\ नभोऽश्विकलितोनितं तिथिघटी नतस्य क्रमात्\Dn{}\\ सुरेशवरुणाशयोः नखकलाभिराढ्योनितं\\ विवर्जितसमन्वितं द्युदलवत् त्रियामादले\DDn{}}
\VerseQ{\PrEn{L149}{149}\Mk{mL47.277}{832}{832}{0}{0}At noon both of the Moon’s values are 32° less 24′. Toward the east, subtract and add 52′; toward the west, add and subtract. These are the two circumferences called subtractive and additive, for the distance from the zenith, just as with the Sun.}{\PrSa{L149}{149}रदद्वयं सिद्धकलोनमिन्दोर्मध्यं दिने द्व्यक्षकलोनयुक् प्राक्\Dn{}\\ पश्चाद्युतोनं रविवन्नतस्य ऋणस्वसंज्ञं परिधिद्वयं स्यात्\DDn{}}
\VerseQ{\Mk{mL47.278}{0}{0}{229}{229}Multiply the Sine of its zenith distance by the difference between the two circumferences for noon and divide by the Radius. The correction to the true circumference is positive when the noon value is the smaller and negative when it is the larger. \Src{\emph{Siddhāntaśekhara}}}{तद्दिनार्धपरिधिद्वयान्तरेणाहता स्वनतशिञ्जिनीहृता\Dn{}\\ त्रिज्ययाथ परिधिर्दिनार्धजे हीनके स्वमधिके त्वृणं स्फुटम्\DDn{}}
\VerseQ{That is what Śrīpati says about the greatest results for the Sun and the Moon. In a meeting of the Moon with a star, there is a great difference between the eastern and western sides.}{इत्याह श्रीपतिर्भानुचन्द्रयोः परमे फले\Dn{}\\ प्राक् पश्चाच्च महान् भेदस्ताराचन्द्रसमागमे\DDn{}}
\VerseQ{That is a brief account of how we test the heavenly bodies. It explains the four means of knowing time taught in the Veda. \Src{\emph{Siddhāntadarpaṇa}}}{इति संक्षेपतः प्रोक्ता परीक्षा ज्योतिषामिह\Dn{}\\ कालमानचतुष्कस्य श्रुतस्य विवृतिस्त्वियम्\DDn{}}
\Row{Here the rites cannot ever cease, so the particular works that tell us the time on which they depend will not cease to be handed down either. All that observers who know the spherical reasoning and calculations in them need to do is refine one handbook or another. That too makes the work easier. In this connection, consider also what I said in my reply to Sundararāja’s question.}{इह तु कदाचिदपि कर्मणां विच्छेदासम्भवात् तदाधारभूतकालबोधकानां प्रबन्धविशेषाणामप्यविच्छेदात् तदुक्तगोलगणितयुक्तिविद्भिः परीक्षकैः तत्तत्करणेषु विशेषाधानमेव कार्यमित्यतोऽपि लाघवं स्यात्\Dn{} सुन्दरराजप्रश्नोत्तरे मयोक्तमप्यत्रानुसन्धेयम्\Dn{}}
\Row{\Mk{mL47.283}{833}{833}{0}{0}Now we use the planetary motions tested by Āryabhaṭa, Brahmagupta, Bhaṭṭotpala, Muñjāla, Parameśvara, and the other masters to calculate eclipses and the like and do some testing ourselves. It goes like this. We can conclude from the authority of Āryabhaṭa’s work that in the Kali year equal to the square of 60, the mean positions and the other values calculated from his revolution counts generally agreed with what one sees. But since the revolution counts and other numbers he gives are set out in different ways, the calculated motions will have grown progressively rougher from then on. To remedy that, other authors have set out corrections:}{तत्रेदानीमार्यभटजिष्णु नन्दनभट्टोत्पलमुञ्जालकपरमेश्वराद्याचार्यैः परीक्षितग्रहगत्या ग्रहणादिकमानीय परीक्षा क्रियतेऽस्माभिः\Dn{} तद्यथा— कल्यब्दे तावद् षष्टिवर्गपरिमिते आर्यभटोक्तभगणाद्यानीतमध्यमादिकं प्रायशो दृक्सममभूदिति तत्प्रामाण्यादवसीयते\Dn{} तदुक्तभगणादीनां नानाप्रतिपादनात् तत्प्रभृति ग्रहगतेः क्रमेण स्थूलता स्यात्\Dn{} ततस्तत्परिहारार्थमन्यैरपि संस्काराः प्रदर्शिताः—}
\VerseQ{\Mk{mL47.287}{834}{838}{0}{0}The seeds are 25 for the Moon, 114 for the Moon’s apogee, 50 for Mars, and 430 for Mercury.}{चन्द्रे बाणकरा बीजाश्चन्द्रोच्चे मनुभूमयः\Dn{}\\ कुजे शून्यशरा ज्ञेयाः खाग्निवेदा बुधस्य तु\DDn{}}
\VerseQ{\Mk{mL47.288}{839}{842}{0}{0}For Jupiter the seed is 50, for Venus 180, and for Saturn 21. The number handed down for Rāhu is 96.}{गुरोः खपञ्च विज्ञेयाः शुक्रे खाष्टनिशाकराः\Dn{}\\ शनेः शशिकराः प्रोक्ता राहोः षण्णवतिः स्मृताः\DDn{}}
\VerseQ{\Mk{mL47.289}{843}{845}{230}{230}Subtract 444 from the Śaka year, multiply by the seed, and divide by 235. The result is in minutes and seconds. Add it for Mercury, Mars, and Saturn.}{भवभानूनिते शाके बीजघ्ने शबरोद्धृते\Dn{}\\ फलं लिप्ता विलिप्ताश्च ज्ञारार्कीणां धनं भवेत्\DDn{}}
\VerseQ{\PrEn{L150}{150}Subtract it for Rāhu, the Moon’s apogee, and Jupiter, and for Venus too.}{\PrSa{L150}{150}राहुचन्द्रोच्चजीवानामृणं कार्यं भृगोरपि\DDn{}}
\Row{Another author gives the same rule in more detail:}{अन्यस्तमेव सविशेषमाह—}
\VerseQ{\Mk{mL47.292}{846}{859}{0}{0}Subtract 444 from the Śaka year. Multiply by 9, 65, and 13, and divide respectively by 85, 134, and 32. Subtract the resulting minutes from the Moon, its apogee, and its node. For Mars and the planets after it, multiply by 45, 420, 47, 153, and 20 respectively and divide by 235. Add the results for Mercury, Mars, and Saturn, and subtract them for Jupiter and Venus. Leave the Sun out.}{वाग्भावोनाच्छकाब्दाद्धनशतलयहान्मन्दवैलक्ष्यरागैः\\ प्राप्ताभिर्लिप्तिकाभिर्विरहिततनवश्चन्द्रतत्तुङ्गपाताः\Dn{}\\ शोभानीरूढसंविद्गणकनरहतामागराप्ताः कुजाद्याः\\ संयुक्ता ज्ञारसौराः सुरगुरुभृगुजौ वर्जितौ भानुवर्जम्\DDn{}}
\Row{Lalla, on the other hand, says:}{इति\Dn{} लल्लस्त्वाह—}
\VerseQ{\Mk{mL47.295}{860}{867}{0}{0}Subtract 420 from the Śaka year. Multiply the remainder by 25 for the Moon, 114 for its apogee, 96 for the darkness, 47 for Jupiter, and 153 for Venus’s apogee. Divide by 250 and subtract the results.}{‘शाके नखाब्धिरहिते शशिनोऽक्षदस्रै-\\ स्तत्तुङ्गतः कृतशिवैस्तमसः षडङ्कैः\Dn{}\\ शैलाब्धिभिः सुरगुरोर्गुणिते सितोच्चात्\\ शोध्यं त्रिपञ्चकहतेऽभ्रशराक्षिभक्ते\DDn{}}
\VerseQ{\Mk{mL47.296}{868}{871}{0}{0}Multiply the same remainder by 48 for Mars, 20 for Saturn, and 430 for Mercury. Add the quotients to their positions, in minutes, using the moving apogee for Mercury.}{स्तम्बेरमाम्बुधिहते क्षितिनन्दनस्य\\ सूर्यात्मजस्य गुणितेऽम्बरलोचनैश्च\Dn{}\\ व्योमाग्निवेदनिहते विदधीत लब्धं\\ शीतांशुसूनुचलतुङ्गकलासु वृद्धिम्\DDn{}’}
\Row{Here is what he meant. The author who said “Subtract 444 from the Śaka year” also took “60 times 60 years” in a different sense. So all we should take from his statement is that in the Śaka year given by the sum of 444 and 235, corrections of 25 minutes and so on are to be made to the mean positions of the Moon and the other planets calculated from Āryabhaṭa. We should not take the wish and the measure as he gave them. But we can work those out from the statement too. How? The wish is the number of years since Āryabhaṭa, and the measure is that number in the Śaka year given by the sum of 444 and 235.}{इति\Dn{} अस्यायमभिप्रायः— भवभानूनिते शाक इति वदता ‘षष्ट्यब्दानां षष्टि’रित्यस्यार्थोऽप्यन्यथा गृहीतः\Dn{} तस्मादेतद्वाक्याद् भवभानुशबरयोगमिते शाके बाणकरादिलिप्ता आर्यभटोक्तचन्द्रादिमध्यमेषु संस्कार्या इत्येतावदेव ग्राह्यम्\Dn{} न पुनस्तदुक्तेच्छाप्रमाणे\Dn{} किन्तु ते अप्येतद्वाक्यादवगम्येते\Dn{} कथं भटाब्द इच्छाराशिः, भवभानुशबरयोगमिते शाके यो भटाब्दः स प्रमाणराशिरिति\Dn{}}
\Row{\PrEn{L151}{151}\Mk{mL47.303}{872}{873}{0}{0}That is why the wording is “divide by 258.” Lalla says “subtract 420” where he should have said “subtract 421.” His wish is therefore greater by 1, and the difference it makes in the fruit is always the same. It is small enough to do no harm. In fact, it helps, because even at the time Āryabhaṭa made his handbook, something has to be subtracted from the Moon he calculated to make it agree with what one sees. The idea is that only by seeing eclipses and the like at a later time can we settle that. And Āryabhaṭa or someone else gave a correction for that time:}{अत उक्तम् ‘अष्टशराक्षिभक्त’ इति\Dn{} मूर्च्छनाब्धिरहित इति वक्तव्ये ‘नखाब्धिरहित’ इति वदतो लल्लस्येच्छाया एकाधिक्यात् तत्फलस्य यदन्तरं तत् सर्वदा सममेव\Dn{} तच्च स्वल्पमिति न दोषाय भवति, प्रत्युत गुण एवासौ, यस्मादार्यभटानीतचन्द्रात् तत्करणकालेऽपि दृक्संवादाय किञ्चिच्छोद्ध्यम्\Dn{} \PrSa{L151}{151}इत्युत्तरकालग्रहणादिदर्शनादेव निर्णीयत इत्यभिप्रायः\Dn{} प्रदर्शितश्चार्यभटेनान्येन वा तदानीं संस्कारः—}
\VerseQ{\Mk{mL47.308}{874}{875}{0}{0}Multiply the cycles of the Manu by 8, 1, 5, and 4. For the four mean positions beginning with the Sun, this is to be added, subtracted, subtracted, and then …}{‘वस्वेकेषुयुगघ्नं मनुयुगमर्कादिमध्यमचतुर्णाम्\Dn{}\\ धनमृणमृणमथ देयम्’\DDn{}}
\Row{\Mk{mL47.309}{876}{877}{0}{0}Āryabhaṭa’s own two systems give different revolution counts for Mercury and the other planets. So it makes sense that their mean positions were rough even when the books were written. That makes the corrections of 430 minutes and so on rough, and those of 25 minutes and so on too. By the same principle, the results Lalla and the others give are rough as well. So we have to look for the most exact correction.}{इति\Dn{} बुधादीनामप्यार्यभटसिद्धान्तयोरेव भगणभेदाद् ग्रन्थकरणकालेऽपि तन्मध्यमानां स्थूलता युज्यते\Dn{} इति खाग्निवेदादीनां बाणकरादिकलानामपि स्थूलता\Dn{} अनेनैव न्यायेन लल्लाद्युक्तानां फलानामपि स्थूलता\Dn{} तस्मात् सूक्ष्मतमः संस्कारोऽन्वेष्यः\Dn{}}
\HeadD{Muñjāla and Parameśvara as benchmarks}
\Row{\Mk{mL47.314}{878}{878}{0}{0}Likewise, in Śaka 854 the mean positions and other values given by Muñjāla generally agree with what one sees. He puts it this way:}{तथा कृतशरवसुमितशाके मुञ्जालकोक्तमपि ग्रहमध्यमादिकं प्रायशो दृक्समम्\Dn{} स चैवमाह—}
\VerseQ{\Mk{mL47.316}{879}{880}{0}{0}In Śaka 854, at noon on Saturday at the beginning of Caitra, the Sun is at 11 signs, 16 degrees, and 12 minutes, and the Moon at 11 signs, 18 degrees, and 22 minutes.}{‘कृतशरवसुमितशाके चैत्रादौ सौरिवारमध्याह्ने\Dn{}\\ राश्यादिरजनृपार्का रविरिन्दुर्भवधृतिद्वियमाः\DDn{}}
\VerseQ{\Mk{mL47.317}{881}{884}{0}{0}At the end of the Sun’s revolution, the positions of the planets from Mars onward, in signs, degrees, and minutes, are 2, 26, and 30; 4, 26, and 42; 0, 8, and 9; 8, 2, and 2; and 9, 28, and 49.}{द्व्युत्कृतिखाग्नियुगोत्कृतिकराब्धयः खाष्टनववसुद्वियमाः\Dn{}\\ गोष्टाविंशतितानाः कुजादयः सूर्यभगणान्ते\DDn{}}
\VerseQ{\Mk{mL47.318}{885}{890}{0}{0}The slow apogees, in degrees, from the Sun onward, are 78, 7\,\Fr{1}{3}, 127, 220, 172, 80, and 247.}{सूर्यान्मन्दोच्चांशा वसुतुरगाः पर्वतास्तु सत्र्यंशाः\Dn{}\\ स्वररवयः खाकृतयो द्विनगभुवोऽशीतिरद्रिजिनाः\DDn{}}
\VerseQ{\Mk{mL47.319}{891}{893}{0}{0}The epoch constant for the lunar day on which the Sun enters a sign is 14. Rāhu is at 8 signs, 9 degrees, and 56 minutes. Multiply 4, 2, 8, 6, and 10 by 10 to get the positions of the remaining nodes in degrees.}{सङ्क्रान्तितिथिध्रुवकाः शक्रा वसुनवरसेषवो राहोः\Dn{}\\ कृतयमवसुरसदशका दशाहताः शेषपातांशाः\DDn{}}
\VerseQ{\Mk{mL47.320}{0}{0}{231}{231}The shift of the solstices is 6 degrees and 50 minutes, with another minute for every year. Add it to the Sun to get its position reckoned from the vernal equinox.}{अयनचलनाः षडंशाः पञ्चाशल्लिप्तिकास्तथैकैका\Dn{}\\ प्रत्यब्दं तत्सहितो रविरुत्तरविषुवदादिः स्यात्\DDn{}’}
\Row{\Mk{mL47.321}{894}{894}{0}{0}Likewise, in Śaka 1353 the mean positions and other values calculated from Parameśvara’s \emph{Dṛggaṇita} generally agree with what one sees. Here is what the work says:}{इति\Dn{} तथा त्रीषुविश्वमिते शाके परमेश्वराचार्यप्रणीतदृग्गणितानीतमध्यमादिकं प्रायशो दृक्समम्\Dn{} तथा च तद्वाक्यम्—}
\VerseQ{So this \emph{Dṛggaṇita} was made by Parameśvara in Śaka 1353. It generally agrees with what one sees.}{‘एवं दृग्गणितं शाके त्रीषुविश्वमिते कृतम्\Dn{}\\ परमादीश्वरेणैतत् प्रायो भवति दृक्समम्\DDn{}}
\Row{\PrEn{L152}{152}\Mk{mL47.325}{0}{0}{232}{232}Now calculate a mean position by Āryabhaṭa’s method for the Śaka year given by the sum of 444 and 235, and correct it by the rule beginning “Subtract 444 from the Śaka year.” Calculate it again for Śaka 1353 by Parameśvara’s method. Take the difference between the two as the fruit, the time between those two dates as the measure, and the time between the writing of Āryabhaṭa’s and Parameśvara’s books as the wish. Use the rule of three to find the motion, and subtract it from the position calculated for Śaka 1353. The mean position this gives for the date of Āryabhaṭa’s book differs from the mean position Āryabhaṭa gives for that date. So we must conclude that at least one of them was out of agreement with what one sees in his own time, or suppose that all of them were. And in the case of the \emph{Āryabhaṭīya} itself, that makes sense. It is a full system of astronomy, it is bound by the requirement that the revolutions in a cycle leave no remainder, and its author was young:}{\PrSa{L152}{152}इति\Dn{} तत्रार्यभटोक्तप्रकारेण भवभानुशबरयोगमिते शाके मध्यममानीय भवभानूनिते शाक इत्यादिना संस्कृत्य, त्रीषुविश्वमिते पुनः परमेश्वरोक्तप्रकारेणाप्यानीय, तयोर्विश्लेषं कृत्वा, तत्फलत्वेनाङ्गीकृत्य, तदन्तरकालं प्रमाणतया परिगृह्य, आर्यभटपरमेश्वरग्रन्थकरणकालान्तरमिच्छाराशिं कृत्वा, त्रैराशिकेनानीतां ग्रहगतिं त्रीषुविश्वमितशाकानीताद् विशोध्य, आनीतमार्यभटग्रन्थकरणकालमध्यममार्यभटानीततत्कालमध्यमाद् भिन्नम्\Dn{} तस्माद् एकतमस्यचित् स्वकाले दृग्वैषम्यं निर्णेयं, तत्सर्वेषां वा कल्प्यम्\Dn{} तच्च आर्यभटीयस्यैव सिद्धान्तत्वाद् युगभगणनिःशेषतापारतन्त्र्यादल्पवयःकर्तृकत्वाच्च युज्यते—}
\VerseQ{Āryabhaṭa knew this himself and spoke of what he knew firsthand: “23 years had passed since my birth.”}{‘ज्ञात्वैवैतत् स्वसंवेद्यमेवमार्यभटोऽब्रवीत्\Dn{}\\ त्र्यधिका विंशतिश्चाब्दा जन्मनो मे गता इति\DDn{}’}
\Row{\Mk{mL47.330}{895}{897}{0}{0}It makes sense, then, to apply the correction beginning “Multiply the cycles of the Manu by 8, 1, 5, and 4” to the Sun, the Moon, its apogee, and its node, on which eclipses depend. True, to bring the lunar days into agreement, you would have to add 8 to the civil-day count. But the idea is that you should put up with that much difference so as to keep the civil-day count Garga accepts. Now even when 10 years of the gods had gone by in the Kali age, at the time the book was written, 4 minutes have to be dropped for the lunar days to agree. Or you can drop those minutes from the Moon calculated by the sunrise system alone. The lunar days come out the same either way. So only what remains after subtracting 4 minutes from 25 should be taken as the fruit for the measure of 258 years. That is about 21 minutes. So the reading should be “For the Moon the seed is 21.” On that reading, even now eclipses and the like mostly agree.}{तत्र ग्रहणहेतुरविचन्द्रतुङ्गपातानां ‘वस्वेकेषु युगघ्नम्’ इत्याद्युक्तसंस्कारकरणमुपपन्नम्\Dn{} यद्यपि भूदिनेऽष्टकं क्षिप्त्वा तिथौ समीकरणं कार्यं, तथापि गर्गाभिमतभूदिनपरिग्रहाय तावानेव भेदः सोढव्य इति भावः\Dn{} तत्र यद् ग्रन्थकरणकाले कलेर्दिव्याब्ददशके गतेऽपि तिथिसंवादाय लिप्ताचतुष्कं त्याज्यं, तदौदयिकाच्चन्द्रादेव वा त्याज्यम्\Dn{} उभयथापि तिथिसाम्यात्\Dn{} ततो बाणकरेभ्यो लिप्ताचतुष्के शुद्धे यच्छिष्यते, तदेवाष्टशराक्षिसम्मिताब्दस्य प्रमाणस्य फलत्वेन ग्राह्यम्\Dn{} तत्कलाश्च प्रायो मूर्च्छनासमाः\Dn{} ततश्चन्द्रे शशिकरा बीजा इति पाठः कार्यः, तथाचेदानीमपि प्रायेण ग्रहणादिकं संवदते\Dn{}}
\HeadD{How exact were Āryabhaṭa’s numbers?}
\Row{But at Āryabhaṭa’s epoch the mean fast apogee of Mercury found here by the rule of three is 6 degrees greater than the one calculated from the \emph{Āryabhaṭīya}. That cannot be right. The master himself gives 20 fewer revolutions for it in his other treatise, that of the midnight system. What these give for that time is 6 degrees less than what the \emph{Āryabhaṭīya} gives. So we can be sure that Mercury’s fast apogee was no greater than the value calculated from Āryabhaṭa’s second system, the \emph{Āryabhaṭīya}. The only question is whether it was smaller. So it is reasonable to think that either the man who made the correction or Parameśvara slipped, not Āryabhaṭa.}{नन्वार्यभटीयानीतबुधशीघ्रोच्चमध्यमाद् अत्रोक्तत्रैराशिकोन्नीतम् आर्यभटकाले भागषट्काधिकम्\Dn{} तच्च अयुक्तम्\Dn{} यस्मादाचार्येणैव तन्त्रान्तरे विंशत्योनाः तद्भगणाः पठिताः\Dn{} तैरानीतं च तदानीमन्यस्माद् भागषट्कोनम्\Dn{} तस्माद् आर्यभटोक्तद्वितीयसिद्धान्तानीतान्नाधिकं बुधशीघ्रोच्चमिति निर्णीतम्\Dn{} न्यूनतायामेव पुनः सन्देहः\Dn{} तस्मात् तत्संस्कारकर्तुर्वा परमेश्वरस्य वा स्खलनं युक्तं, नत्वार्यभटस्येति\Dn{}}
\Row{\PrEn{L153}{153}No, slow-witted one. Here is the verse:}{\PrSa{L153}{153}मन्द मैवम्—}
\VerseQ{\Mk{mL47.345}{898}{898}{0}{0}Add 300 to the civil days and subtract that many from the omitted lunar days. And from the revolutions of Mercury and Jupiter, 20 and then 4. \Src{\emph{Mahābhāskarīya} 7.22}}{‘त्रिशती भूदिने क्षेप्या ह्यवमेभ्यो विशोध्यते\Dn{}\\ ज्ञगुर्वोर्भगणेभ्योऽपि विंशतिश्च ततोऽब्धयः’\DDn{}}
\Row{\Mk{mL47.346}{899}{899}{0}{0}Or you can read it this way. Take 20 and 4 with the revolutions of Mercury and Jupiter, and take “add” and “subtract” in that order too. Add 20 to Mercury’s revolutions. Subtract 4 from Venus’s revolutions. So the fast apogee of Mercury from Āryabhaṭa’s earlier treatise, that of the midnight system, is more exact than either of the other two. It has been properly tested and is the one to keep. For Venus, the value calculated from the earlier treatise is 72 minutes less than the other. The result of the rule of three lies between them.}{इत्यत्रैवं वा योजना\Dn{} ज्ञगुर्वोर्भगणेभ्यो विंशतिरब्धयश्च, तथा क्षेप्याः शोध्याश्च क्रमेण\Dn{} ज्ञभगणेषु विंशतिः क्षेप्याः\Dn{} भृगुभगणेषु चाब्धयः शोध्यन्त इति\Dn{} तस्माद् आर्यभटोक्तपूर्वतन्त्रानीतबुधशीघ्रोच्चं सूक्ष्मतरमन्याभ्यामपि सम्यक् परीक्षितमिति सारभूतम्\Dn{} शुक्रस्य च पूर्वतन्त्रानीतमन्यस्माद् द्वासप्ततिकलान्यूनम्\Dn{} उक्तत्रैराशिकानीतं च तयोर्मध्येऽवतिष्ठते\Dn{}}
\Row{Besides, the earlier treatise gives the slow apogee of Mars as three signs and 20 degrees. The second gives four signs less 2 degrees. But Brahmagupta, Muñjāla, Parameśvara, and others settled on four signs and 7 degrees. So there is no rule that the actual value has to lie between the values calculated from Āryabhaṭa’s two works. For Saturn, though, the slow apogee of eight signs given in the earlier treatise is exact even now. So the master gave the revolution counts and the rest just to show the way. That is why he put the numbers outside the part of the work that sets out the principles: they were there to work out parallax in longitude and the like by way of orbital dimensions, disk diameters in yojanas, daily motions, and so on. There is nothing wrong in any of this.}{अपि च भौममन्दोच्चमपि पूर्वतन्त्रे विंशतिभागाधिकं राशित्रयं पठितम्\Dn{} द्वितीये पुनर्भागद्वयोनं राशिचतुष्टयम्\Dn{} श्रीजैष्णवमुञ्जालकपरमेश्वरादिभिः पुनर्भागसप्ताधिकं राशिचतुष्टयं निर्णीतम्\Dn{} तस्माद् आर्यभटीयानीतमध्यवर्तिनैव भाव्यं तात्त्विकेनेति न नियमः\Dn{} मन्दमन्दोच्चं तु पूर्वतन्त्रोक्तं, राश्यष्टकमिदानीमपि सूक्ष्मम्\Dn{} तस्माद् आचार्येण दिङ्मात्रप्रदर्शनार्थमेव भगणादिकमभिहितम्\Dn{} अत एव हि न्यायमार्गप्रतिपादकात् प्रबन्धाद्बहिरेव सङ्ख्याभिधानं कृतं, ग्रहकक्ष्याबिम्बयोजनदिनगत्यादिद्वारा लम्बनादिनिरूपणार्थमिति सर्वमनवद्यम्\Dn{}}
\Row{So too the epoch constants Muñjāla gives for Śaka 854 mostly agree with the values found by this same rule of three. So what the author of the \emph{Mānasa} did was to test the values already given, discard the rough ones, and keep the exact ones. He did not increase or decrease them. So even his epoch constants were approximate at the time. When he gives a shortcut for calculating mean positions and the like, that too is only approximate. That is why he says:}{एवं कृतशरवसुमितशाकध्रुवकाश्च मुञ्जालकपठिता अनेनैव त्रैराशिकेनानीतैः प्रायशः समाः\Dn{} तेन मानसकारेण पूर्वोक्तेष्वेव परीक्षापूर्वकं स्थूलपरित्यागः सूक्ष्मग्रहणं चैव कृतम्\Dn{} न पुनरावापोद्वापौ\Dn{} ततः तद्ध्रुवका अपि तदानीं प्रायिकाः\Dn{} मध्यमाद्यानयनमपि लाघविकेन प्रायिकमेव प्रदर्शितम्\Dn{} अत एवोक्तम्—}
\VerseQ{Once you know the epoch constants for the weekday, ingress, lunar day, Sun, Moon, and apogee at the beginning of Caitra, and the others at the beginning of the solar year, use them to calculate for the rest of your life.}{‘चैत्रादौ वारसङ्क्रान्तितिथ्यर्केन्दूच्चसध्रुवान्\Dn{}\\ ज्ञात्वान्यांश्चार्कवर्षादावाजन्म गणयेत्ततः\DDn{}’}
\Row{And as for testing, all he gives is an outline:}{इति\Dn{} तत् परीक्षा दिङ्मात्रं च—}
\VerseQ{\Mk{mL47.369}{900}{900}{0}{0}At the tip of a rod 56 fingerbreadths long, one fingerbreadth from the center of the line of sight is 1 degree.}{‘षडक्षाङ्गुलयष्ट्यग्रे दृङ्मध्यादंशकोऽङ्गुलम्\Dn{}’}
\HeadD{Parameśvara’s tests and their use}
\Row{\PrEn{L154}{154}\Mk{mL47.370}{901}{901}{0}{0}Parameśvara, though, tested eclipses, meetings of planets, and the like closely with instruments for 55 years. He says so himself, in the passage beginning “I watched the great planets for 55 years.” The \emph{Goladīpikā} and the other works he wrote show how well he knew the sphere. It makes sense, then, that his handbook, the \emph{Dṛggaṇita}, should be more exact than the other handbooks were even at their own epochs.}{\PrSa{L154}{154}इति प्रदर्शितम्\Dn{} परमेश्वराचार्येण पुनर्ग्रहणग्रहयोगादिकं यन्त्रैः पञ्चपञ्चाशद्वर्षकालं सम्यक् परीक्षितम्\Dn{} आह चैवम्—‘ग्रहेन्द्रा पञ्चपञ्चाशद्वर्षकालषड्तन्तर’ इत्यादि\Dn{} तस्य गोलवित्तमत्वं च गोलदीपिकादिभिः तत्कृतैः प्रबन्धविशेषैर्ज्ञायते\Dn{} अतोऽन्येषां करणानां स्वस्वकाले यावत् सूक्ष्मत्वं ततोऽप्येतत्कृतस्य दृग्गणिताख्यस्य सूक्ष्मतमत्वमुपपद्यते\Dn{}}
\Row{Besides, even now at meetings of planets and the like, we find that Parameśvara’s slow apogees, circumferences, and the other values are more exact than Āryabhaṭa’s. With mean positions, roughness in the multiplier and divisor makes the roughness grow with time. It does not work that way for the circles and the like. Now the slow apogees move east, so you would not expect their positions today to be smaller than those given by Āryabhaṭa and the others. Yet many other authors too accept smaller positions for the slow apogees of Jupiter and Venus. So it is only to be expected that the true positions calculated from the \emph{Āryabhaṭīya} are rough. And if the true positions are rough, there is likewise roughness in the mean positions, apogees, circumferences, and the like. Bhāskara and the others, meanwhile, went wrong even in things you can work out by reasoning, such as the deflection, the latitude, and the corrections for the observer. So they did not test properly either.}{अपि च परमेश्वरोक्तमन्दोच्चपरिध्यादीनामार्यभटोक्तेभ्यः सूक्ष्मत्वमिदानीमपि ग्रहयोगादिष्वस्माभिर्ज्ञायते\Dn{} मध्यमानां हि गुणहारयोः स्थूलत्वात् कालदैर्घ्यात् स्थूलत्वं वर्धते, न पुनर्वृत्तादीनाम्\Dn{} मन्दोच्चानां तु प्राग्गतित्वाद् आर्यभटाद्युक्तेभ्यो न्यूनत्वमिदानीं नोपपद्यते\Dn{} न्यूनत्वं च गुरुशुक्रमन्दोच्चयोरन्यैर्बहुभिरप्यङ्गीकृतम्\Dn{} तस्माद् आर्यभटीयानीतग्रहस्फुटस्य स्थूलतैव युक्ता\Dn{} स्फुटस्य स्थूलत्वे मध्यमोच्चपरिध्यादीनां स्थूलता स्यात्\Dn{} भास्करादीनां पुनर्युक्तिगम्येऽपि वलनविक्षेपदर्शनसंस्कारादौ भ्रान्तिरभूत्\Dn{} तस्मात् तैरपि न सम्यक् परीक्षितम्\Dn{}}
\Row{\Mk{mL47.383}{902}{902}{0}{0}Parameśvara, by contrast, thoroughly learned the reasoning of calculation and of the sphere while still a boy, from people who knew the sphere: Rudra, Nārāyaṇa the son of Parameśvara, Mādhava, and others. He found that the calculations these teachers themselves made disagreed with what one sees, and he determined why. He studied many treatises too, watched for 55 years, and tested the calculations by eclipses, meetings of planets, and the like. Then he made a handbook of calculation that agreed with what one sees. He says so himself right at the beginning:}{परमेश्वरस्तु रुद्रपरमेश्वरात्मजनारायणमाधवादिभ्यो गोलविद्भ्यो गणितगोलयुक्तीरपि बाल्य एव सम्यग् गृहीत्वा तेभ्य एव क्रियमाणप्रयोगस्य दृग्विसंवादं तत्कारणं चावधार्य शास्त्राण्यपि बहून्यालोच्य पञ्चपञ्चाशद्वर्षकालं निरीक्ष्य, ग्रहणग्रहयोगादिषु परीक्ष्य, समदृग्गणितं करणं चकार\Dn{} तस्यादावेव स्वयमेवोक्तम्—}
\VerseQ{\Mk{mL47.385}{903}{903}{0}{0}The planets as given by the Parahita are all found to differ from what one sees. The treatises say that the true planets are the ones seen directly.}{‘सर्वं दृश्यन्ते विहगा दृष्ट्या भिन्नाः परहितोदिताः\Dn{}\\ प्रत्यक्षदृष्टाः स्पष्टाः स्युर्ग्रहाः शास्त्रेष्वितीरितम्\DDn{}}
\VerseQ{The planets are what let us know the times laid down for the proper rites. A time worked out from planets that are not true is not the right time for the rite.}{सत्कर्मोदितकालस्य ग्रहा हि ज्ञानसाधनम्\Dn{}\\ अस्पष्टविहगैः सिद्धः शुद्धः कालो न कर्मणि\DDn{}}
\VerseQ{So twice-born people who know the science and also know the reasoning of the sphere must make an effort to find the true planets.}{ये तु शास्त्रविदस्तद्वद् गोलयुक्तिविदश्च तैः\Dn{}\\ स्फुटखेचरविज्ञाने यत्नः कार्यो द्विजैरतः\DDn{}}
\VerseQ{With that in mind, I carefully examined the earlier treatises and looked into the reasoning for finding the true planets from the sphere.}{सञ्चिन्त्येति समालोच्य पूर्वतन्त्राणि यत्नतः\Dn{}\\ स्फुटयुक्तिं खेचराणां गोलदृष्ट्या समीक्ष्य च\DDn{}}
\VerseQ{\PrEn{L155}{155}For the twice-born pupils who asked me how to find the true planets, I am making this work of calculation called the \emph{Dṛggaṇita}.}{\PrSa{L155}{155}स्फुटखेचरविज्ञानं शिष्यैर्यैः प्रार्थितं द्विजैः\Dn{}\\ तेभ्यो दृग्गणितं नाम गणितं क्रियते मया\DDn{}’}
\Row{From now on, too, as pupils and their pupils go on testing, generation after generation, even the mean motions can be known with great exactness. That is why he gives the date at the end of the handbook: “made in Śaka 1353.” To make the rule of three work, we have to use this same principle to make a further exact correction to the mean positions from the \emph{Āryabhaṭīya}, even after applying the corrections that begin “Subtract 444.”}{इति\Dn{} अतःपरमपि शिष्यप्रशिष्यसन्तानपरम्परया परीक्ष्यमाणा मध्यमगतिरपि सुसूक्ष्मा ज्ञातुं शक्या\Dn{} तदर्थं करणान्ते तत्कालश्च प्रदर्शितः, ‘शाके त्रीषुविश्वमिते कृतम्’ इति\Dn{} त्रैराशिकसिद्ध्यर्थं वाग्भावेत्याद्युक्तसंस्कारसहितार्यभटीयानीतमध्यमानामपि सूक्ष्मं संस्कारान्तरमप्यनेनैव न्यायेन कर्तव्यम्\Dn{}}
\Row{\Mk{mL47.394}{0}{0}{233}{233}Take the difference in Śaka 1353 between the mean position from the \emph{Āryabhaṭīya}, corrected by the rule beginning “Subtract 444,” and the one found by the \emph{Dṛggaṇita}. That is the fruit. The measure is 700 less 26. The wish is the Śaka year less the sum of 444 and 235. Use these in the rule of three and apply the result as another correction to that same position. The position calculated this way will agree with what one sees even after a long time. But even there you should make further refinements to get it as exact as possible.}{तत्र ‘त्रीषुविश्वमिते शाके’ वाग्भावादिसंस्कृतस्यार्यभटीयमध्यमस्य, दृग्गणितसिद्धस्य च यावदन्तरं तत्फलत्वेन ग्राह्यम्\Dn{} षड्विंशत्यूना सप्तशती प्रमाणम्\Dn{} वाग्भावमागरयोगहीनश्शकाब्द इच्छाराशिः\Dn{} एभिस्त्रैराशिकानीतं फलं पुनरपि तत्रैव संस्कार्यम्\Dn{} एवमानीतं चिरमप्यविसंवादि\Dn{} किन्तु तत्रापि विशेषाधानेन सुसूक्ष्मत्वं सम्पादनीयम्\Dn{}}
\Row{So everyone should test what they teach before passing it on to their pupils. Then there will never be a disagreement that goes uncorrected. For even if one arises, it can be put right.}{अतः परीक्ष्यैव सर्वैरपि शिष्येभ्य उपदेष्टव्यम्\Dn{} तथा सति न विसंवादः कदाचिदपि भविष्यति\Dn{} जायमानस्यापि परिहार्यत्वात्\Dn{}}
\HeadD{A record of observed eclipses}
\Row{\Mk{mL47.403}{904}{904}{0}{0}Parameśvara of the Bhṛgu line, born in Aśvatthagrāma, cites some of the eclipses he saw in his \emph{Siddhāntadīpikā}. He also gives the mean positions of the Sun, the Moon, its apogee, and its node that he worked out from those eclipses, as epoch constants for a particular number of days elapsed:}{अश्वत्थग्रामजो भार्गवः परमेश्वरः सिद्धान्तदीपिकायां स्वदृष्टेषु कानिचिद् ग्रहणान्युदाहृत्य तैः कल्पितानि अर्केन्दुतुङ्गपातमध्यमान्यपि कस्मिंश्चिद्द्युगणे ध्रुवकत्वेन प्राह—}
\VerseQ{\Mk{mL47.404}{905}{906}{0}{0}On day 1,653,387 a solar eclipse was seen at Gokarṇa, but not here on the bank of the Nilā.}{‘द्युगणे सप्तनागाग्निगुणेषुरसभूमिते\Dn{}\\ गोकर्णे ग्रहणं भानोर्दृष्टं नात्र निलातटे\DDn{}}
\VerseQ{\Mk{mL47.405}{907}{907}{0}{0}On day 1,655,130 a solar eclipse was seen at Gokarṇa, but not here where the Nilā meets the sea.}{शून्याग्निभूशरेष्वङ्गभूतुल्ये द्युगणे रवेः\Dn{}\\ गोकर्णे ग्रहणं दृष्टं निलाब्ध्योः सङ्गमेऽत्र न\DDn{}}
\VerseQ{On that day some boys here on the bank of the Nilā may have imagined that the color changed at the edge of the disk.}{प्रोक्ते दिनेऽपि बिम्बस्य पार्श्वे वर्णस्य भेदनम्\Dn{}\\ कैश्चित्कुमारैरत्रापि कल्पितं वा निलातटे\DDn{}}
\VerseQ{\Mk{mL47.407}{908}{908}{0}{0}On day 1,652,000 a solar eclipse was seen quite clearly here at the shrine of Nāvā.}{द्युगणे खखशून्याक्षिबाणाङ्गशशिसम्मिते\Dn{}\\ सुव्यक्तं ग्रहणं दृष्टं नावाक्षेत्रेऽत्र तीक्ष्णगोः\DDn{}}
\VerseQ{\PrEn{L156}{156}\Mk{mL47.408}{909}{909}{0}{0}When the touch was seen here, the shadow measured 40 foot-lengths. Some say it measured 35, because it became clear to different people at different times.}{\PrSa{L156}{156}स्पर्शोपलब्धौ पदभा चत्वारिंशन्मितात्र तु\Dn{}\\ पञ्चत्रिंशन्मितेत्येके वदन्ति व्यक्तिभेदतः\DDn{}}
\VerseQ{\Mk{mL47.409}{910}{910}{0}{0}On day 1,655,662 people with keen eyes saw the Sun slightly eclipsed on the Nilā.}{द्विषड्रसेषुपञ्चाङ्गविधुभिर्द्युगणे मिते\Dn{}\\ ईषद्ग्रस्तो रविर्दृष्टो निलायां तु सुदृष्टिभिः\DDn{}}
\VerseQ{At the touch the shadow there measured 15 foot-lengths. At the release it measured about 10, or half a foot-length less.}{स्पर्शकाले तु पदभा तत्र पञ्चदशोन्मिता\Dn{}\\ प्रायशो मोक्षकाले तु दशभिर्वा दलोनितैः\DDn{}}
\VerseQ{People looking at the Sun’s disk during the eclipse that day did not feel much heat in their eyes. So they reckoned that its glare had dimmed.}{अस्मिन् दिने ग्रहेर्कस्य मण्डलं पश्यतां नृणाम्\Dn{}\\ नातितप्ते दृशौ मान्द्यं तैक्ष्ण्यस्यातोऽत्र कल्पितम्\DDn{}}
\VerseQ{\Mk{mL47.412}{911}{911}{0}{0}On day 1,643,524 the shadow measured 11 foot-lengths at the beginning, and the release was seen in the afternoon.}{कृताद्विबाणरामाब्धिषट्चन्द्रैर्द्युगणे समे\Dn{}\\ पदभैकादशारम्भे मोक्षो दृष्टोऽपराह्नजः\DDn{}}
\VerseQ{The eclipse lasted more than 9 nāḍikās here. So a knowledgeable calculator must go through the repetitions until nothing changes and do the other operations, for the Sun too.}{स्थितिकालोऽधिकोऽह्यत्र नाडिकानवकादतः\Dn{}\\ कार्यमेवाविशेषादि धीमता द्युमणेरपि\DDn{}}
\VerseQ{\Mk{mL47.414}{912}{913}{0}{0}On day 1,647,156 sunset was seen after the Sun’s release, with perhaps a quarter of a nāḍikā between them.}{द्युगणे रसतिथ्यद्रिवेदषड्भूमिसम्मिते\Dn{}\\ मुक्तेऽर्केऽस्तमयो दृष्टो नाडीपादोऽस्तिवान्तरे\DDn{}}
\VerseQ{\Mk{mL47.415}{914}{914}{0}{0}On day 1,648,722 the Sun’s shadow at the touch measured 24 foot-lengths.}{द्व्यक्ष्यद्र्यष्टाब्धिषट्चन्द्रसम्मिते द्युगणे पुनः\Dn{}\\ स्पर्शे तु पदभार्कस्य चतुर्विंशतिसम्मिता\DDn{}}
\VerseQ{\Mk{mL47.416}{915}{915}{0}{0}On day 1,655,484 the shadow at the Sun’s release measured 5\,\Fr{1}{2} foot-lengths.}{अह्नां गणेऽब्धिनागाब्धिपञ्चेष्वङ्गैकसम्मिते\Dn{}\\ मोक्षकाले रवेः सार्धैः पञ्चभिः पदभा मिता\DDn{}}
\VerseQ{\Mk{mL47.417}{916}{917}{0}{0}On day 1,655,647 the shadow measured 15 foot-lengths at the Moon’s touch and 2 at its release.}{दिनौघेऽद्र्यब्धिषट्पञ्चबाणाङ्गैकमिते विधोः\Dn{}\\ संस्पर्शे तिथिभिर्द्वाभ्यां मोक्षे च पदभा मिता\DDn{}}
\VerseQ{\Mk{mL47.418}{918}{918}{0}{0}On day 1,655,293 no eclipse of the Moon was seen in the sky at all.}{रामरन्ध्रयमप्राणबाणषट्च्छशिसम्मिते\Dn{}\\ द्युगणे नैव दृष्टं खे ग्रहणं शीतदीधितेः\DDn{}}
\VerseQ{\Mk{mL47.419}{919}{919}{0}{0}On day 1,652,694 people saw the Moon slightly eclipsed in the sky.}{वेदरन्ध्ररसाक्षीषुरसशीतांशुभिर्मिते\Dn{}\\ द्युगणे शीतगुर्दृष्टः ईषद्ग्रस्तोऽम्बरे नृभिः\DDn{}}
\VerseQ{\PrEn{L157}{157}\Mk{mL47.420}{920}{921}{0}{0}On day 1,654,614 the Moon was seen in totality, and so it was on day 1,653,403.}{\PrSa{L157}{157}मन्वङ्गाब्धीषुषट्चन्द्रैः सम्मिते द्युगणे विधोः\Dn{}\\ दृष्टो विमर्दस्तद्वत् त्रिखाब्धित्रीषुरसेन्दुभिः\DDn{}}
\VerseQ{I saw other eclipses of the Sun besides those I have given, and I saw many eclipses of the Moon. I have not cited them here.}{उक्तेभ्योऽन्ये चोपरागा मया दृष्टा विवस्वतः\Dn{}\\ इन्दोश्च बहवो दृष्टाः ते तु नोदाहृता इह\DDn{}}
\VerseQ{After working through these past eclipses, I determined the positions of the Sun, the Moon, its apogee, and Rāhu. I write them down here.}{एतानतीतोपरागान् सञ्चिन्त्य परिकल्पिताः\Dn{}\\ विलिख्यन्ते मया भानुचन्द्रचन्द्रोच्चराहवः\DDn{}}
\HeadD{Epoch positions and observed meetings}
\VerseQ{\Mk{mL47.423}{922}{926}{0}{0}On day 1,651,700 the Sun was at 15 minutes in Aries, the Moon at 4 degrees and 6 minutes in Aquarius, and the apogee at 9 degrees and 57 minutes in Cancer.}{द्युगणे व्योमशून्याद्रिचन्द्रेषुरसभूमिते\Dn{}\\ सूर्यस्य मेषसंस्थस्य तिथिभिः सम्मिताः कलाः\\ घटस्थस्य विधोर्भागा वेदा लिप्ता रसैर्मिताः\Dn{}\\ तुङ्गस्य कर्कटे भागा नव लिप्ताः स्वरेषवः\DDn{}}
\VerseQ{\Mk{mL47.424}{927}{928}{0}{0}The node was at 23 degrees and 55 minutes in Leo. For the Sun, the Moon, and Rāhu, I took half a minute more than the values given.}{पातस्य सिंहे त्रियमा भागाः प्राणशराः कलाः\Dn{}\\ अर्धाधिकं गृहीतं वै प्रोक्तेष्वर्केन्दुराहुषु\DDn{}}
\VerseQ{\Mk{mL47.425}{929}{929}{0}{0}That is where the Sun, the Moon, its apogee, and its node stood at that time. After my teachers had gone to the world of the gods, there was a total eclipse of the Sun here.}{अस्मिन् काले रवीन्दूच्चपातानां स्थितिरीदृशी\Dn{}\\ गुरुषु स्वर्गतेष्वत्र सर्वग्रासो मया रवेः\DDn{}}
\VerseQ{\Mk{mL47.426}{930}{932}{0}{0}I told the people at the shrine of Nāvā beforehand and showed them the time. Our number of days elapsed was 1,668,478, and the year was 4,568.}{नावाक्षेत्रगतेभ्यः प्रागुक्त्वा कालश्च दर्शितः\Dn{}\\ हंसो विहततापोनो द्युगणोऽब्दो हितः शिवः\DDn{}}
\VerseQ{\Mk{mL47.427}{933}{935}{0}{0}The southern part was seen at a place where the equinoctial shadow was a little less than 3 fingerbreadths. The time was 18 vināḍikās short, with a positive correction for longitude.}{दृष्टो याम्यांशको देशे त्रिपुराल्पपलाङ्गुले\Dn{}\\ अष्टादशविनाड्यल्पे काले देशान्तरे धने\DDn{}}
\VerseQ{\Mk{mL47.428}{936}{936}{0}{0}People at Gokarṇa are said to have seen the northern part quite clearly. The release here was right at noon. At the touch the shadow was as long as the gnomon.}{गोकर्णस्थैरुदग्भागः सम्यग्दृष्टो जनैः किल\Dn{}\\ मोक्षो मध्याह्न एवात्र स्पर्शे शङ्कुसमा प्रभा\DDn{}}
\VerseQ{I watched the great planets for 55 years. I saw with my own eyes that they differed from the positions given by the Parahita.}{ग्रहेन्द्राः पञ्चपञ्चाशद्वर्षकालं निरीक्षिताः\Dn{}\\ मया तदा दृशा भिन्ना दृष्टाः परहितोदिताः\DDn{}}
\VerseQ{\Mk{mL47.430}{937}{937}{0}{0}Here I set down a few examples. On day 1,655,380, at dawn after Wednesday night,}{उदाहरणमप्यत्र किञ्चित्तेषां विलिख्यते\Dn{}\\ अजो गणेशतुल्येऽह्नि बुधवारनिशोषसि\DDn{}}
\VerseQ{\PrEn{L158}{158}\Mk{mL47.431}{938}{939}{0}{0}Mars was in the same place as the Moon, though the calculated distance between them was 6 degrees. On day 1,657,771, at dawn after Sunday night,}{\PrSa{L158}{158}आरे चन्द्रसमे भागा गणिते षट् तदन्तरे\Dn{}\\ पार्थोऽसौ सोमतुल्येऽह्नि सूर्यवारनिशोषसि\DDn{}}
\VerseQ{\Mk{mL47.432}{940}{941}{0}{0}Saturn was in the same place as the Moon, though the distance between them came out to 5 degrees. On day 1,654,143, at sunrise on Saturday,}{मन्दे चन्द्रसमे भागाः पञ्च तद्विवरोद्भवाः\Dn{}\\ गर्भे स्याद्विष्णुतुल्येऽह्नि सूर्यपुत्रदिनोदये\DDn{}}
\VerseQ{\Mk{mL47.433}{942}{943}{0}{0}Venus and Mercury were together, though the calculated distance between them was 5 degrees. On day 1,638,204 Mercury was seen in the east.}{समौ सितज्ञौ विवरे पञ्चांशा गणिते तयोः\Dn{}\\ वने राजगताढ्येऽह्नि प्राच्यां दृष्टो बुधस्तथा\DDn{}}
\VerseQ{\Mk{mL47.434}{944}{945}{0}{0}The distance between the Sun and Mercury then came out to 7\,\Fr{1}{2} degrees. On day 1,652,783, at the end of the night on Wednesday,}{अर्कज्ञयोरन्तरांशास्तदाष्टौ दलवर्जिताः\Dn{}\\ गजोऽसौ रामतुल्येऽह्नि निशान्ते बुधवारगे\DDn{}}
\VerseQ{the Moon and Jupiter set at the same time. The calculated distance between them then was 1\,\Fr{1}{2} degrees.}{समकालावस्तमयौ शशिनश्च गिरां पतेः\Dn{}\\ तयोस्तदानीं विवरे गणितेऽर्धयुतोंऽशकः\DDn{}}
\VerseQ{\Mk{mL47.436}{946}{947}{0}{0}On day 1,653,168, one nāḍikā before sunrise on Thursday, Saturn was seen covered by the Moon’s disk.}{दाता योगशताढ्येऽह्नि गिरां पतिदिनोदयान्\Dn{}\\ प्राङ्नाड्यां चन्द्रबिम्बेन छन्नो दृष्टः सुतो रवेः\DDn{}}
\VerseQ{\Mk{mL47.437}{948}{949}{0}{0}The distance between the two then was 4 degrees. On day 1,657,023, on Monday night,}{विवरे तु तयोर्भागास्तदानीं वेदसम्मिताः\Dn{}\\ गोत्रज्ञः समतुल्येऽह्नि रात्रौ वारे तु शीतगोः\DDn{}}
\VerseQ{\Mk{mL47.438}{950}{950}{0}{0}many people clearly saw the disks of Saturn and Mars touch, though the calculated distance between the two was more than 10 degrees.}{शन्यारबिम्बसंस्पर्शः सम्यग्दृष्टो महाजनैः\Dn{}\\ गणिते तु तयोर्भागाः विवरे तु दशाधिकाः\DDn{}}
\Row{\Mk{mL47.439}{951}{955}{0}{0}On day 1,677,546, Saturn and Mars met. On day 1,680,002, the Moon covered Jupiter. On day 1,667,324, the two planets that met were Jupiter and Venus. On day 1,678,851, Saturn and Venus met.}{तावेणे सत्सु तुल्यौ, शन्यारसंयोगः\Dn{} राज्ञा नुन्नो हन्त ज्योक्, चन्द्रेण छन्नो गुरुः\Dn{} द्वौ खगौ सक्तौ चेड्यौ\Dn{} गुरुशुक्रयोगः\Dn{} द्यौः मन्दहासिताढ्या, शनिशुक्रयोगः\DDn\,४८\DDn{}}
\HeadC{pL48}{49. The jewel of true knowledge}{Verse 49}{The jewel of true knowledge}{आर्या ४९}{सज्ज्ञानोत्तमरत्नम्}
\Row{Some of the particular numbers used to calculate the planets do not give their actual values. So he separated out the numerical material and put it in the chapter in gītikā verses. To give that chapter weight of its own, he also set out there, in brief, the whole body of reasoning for mathematics, the reckoning of time, and the sphere. In the preceding verse, whose purpose is to show the means of knowledge on which the numbers rest, he has dealt with the fault of roughness in the numbers and so completed the teaching without leaving a fault in it. Now, as he brings the work to a close, he praises it in the next verse and shows what sets it apart from the earlier treatises:}{इह ग्रहगणितसाधनेषु सङ्ख्याविशेषेषु केषाञ्चिदतात्त्विकत्वात् सङ्ख्यापादं पृथक्कृत्य गीतिकापादे निक्षिप्य, तस्यापि गौरवमापादयितुं तत्रापि गणितकालक्रियागोलयुक्तिकलापं संक्षेपेण प्रदर्श्य, सङ्ख्यामूलप्रमाणप्रदर्शनपरेणानेन सूत्रेण तद्गतं स्थौल्यदोषं परिहरन् शास्त्रार्थं निरवद्यं परिपूर्योपसंहरन्नुपरितनेन सूत्रेण स्वशास्त्रं स्तुवन् पूर्वशास्त्रेभ्योऽस्य विशेषं दर्शयति~—}
\VerseA{\Lat{sadasajjñānasamudrāt samuddhṛtaṃ devatāprasādena\\\relax sajjñānottamaratnaṃ mayā nimagnaṃ svamatināvā}\PrEn{L159}{159}\Mk{mL48.2}{956}{956}{0}{0}From the sea of true and false knowledge I have brought up, by the kindness of the deity, in the boat of my own understanding, the finest jewel of true knowledge, which had sunk in it.}{\PrSa{L159}{159}सदसज्ज्ञानसमुद्रात् समुद्धृतं देवताप्रसादेन\Dn{}\\ सज्ज्ञानोत्तमरत्नं मया निमग्नं स्वमतिनावा\DDn\,४९\DDn{}}
\Row{\Mk{mL48.3}{957}{957}{0}{0}Think of the sea, a store of jewels. Fishermen and traders cross it in boats and the like, but they do not find the jewels sunk to the bottom, because beds of lotuses and water lilies and the like cover them from above. With fish, conches, crocodiles, giant fish, and the rest making it hard to dive in, they know nothing of the jewels sunk there. They turn back content with the fish and conches and the like that they have found. So too mathematics is pictured as a sea, wide with all its different works, the systems, the great treatises, and the rest, and deep. I saw some people of slow understanding venture into it by studying and listening and the like. Even so, they did not find the finest jewel of true knowledge sunk there, because false knowledge covered it over. They turned back content with nothing but the false knowledge they had found. By the kindness of the Self-existent, I went far in the boat of my own understanding and dived in. I left behind the worthless things that were like those sea creatures, reached the bottom, and searched for the finest jewel of true knowledge, the reasoning itself. I gathered it up, brought it out, and showed it. Let those who want jewels take them.}{इति\Dn{} यथा समुद्रे रत्नाकरेऽपि नौकादिभिर्यानैर्यान्तो दाशादयो वणिजश्च तदुपरिगतैः पद्मकुमुदाकरादिभिराछन्नत्वात् तत्तलनिमग्नं रत्नजातमनुपलभमाना मत्स्यशङ्खनक्रतिमिङ्गिलादिभिर्दुरवगाहत्वात् च तत्र निमग्नं रत्नमजानाना, लब्धैर्मत्स्यशङ्खादिभिरेव कृतार्था निवर्तन्ते\Dn{} एवं गणितस्कन्धेऽपि सिद्धान्तमहातन्त्रादिभिर्नानाविधैः प्रबन्धैर्विस्तृतत्वाद् गाम्भीर्याच्च समुद्रत्वेन रूप्ये अध्ययनश्रवणादिभिरवगाहमाना अपि तत्र निमग्नं सज्ज्ञानोत्तमरत्नमसज्ज्ञानैरावृतत्वादनुपलभमाना एवासज्ज्ञानैरेव लब्धैः कृतार्थान् निवर्तमानानेव कांश्चिन्मन्दमतीन् दृष्ट्वा मया स्वयंभुवः प्रसादेन स्वमत्याख्यया नावा दूरं गत्वा तत्रावगाह्य तत्रासारान् यादस्थानीयान् पदार्थानुत्सृज्य तत्तलं प्राप्य युक्त्यात्मकं सज्ज्ञानोत्तमरत्नमाचिन्वता समुच्चित्योद्धृत्य प्रदर्शितम्\Dn{} रत्नगृध्नुभिः गृह्यन्तां रत्नानीति\Dn{}}
\Row{\Mk{mL48.7}{958}{958}{0}{0}What this says is that there are ten kinds of planetary calculation, beginning with finding mean and true positions. The numbers used in them are rough. Operations like finding a Sine and turning a Sine into its arc have to be established by reasoning, and some operations that give only small results are passed over in silence. All of this hides the reasoning, and no one can just work it out on their own. So what we see are people who never dive into it at all: they are satisfied with just performing the operations and set up as astronomers. Śrīpati has a rebuke for those very people:}{एतदुक्तं भवति— मध्यमस्फुटानयनादिकं दश भेदं ग्रहगणितं तत्साधनसङ्ख्यास्थौल्याद् ज्याग्रहणचापीकरणादिकर्मणां च युक्तिभिस्साद्ध्यत्वादल्पफलानां केषाञ्चित् कर्मणामुपेक्षयानुक्तत्वाच्च तद्युक्तीनां तैस्तिरोहितत्वात् कस्यचिदपि स्वयमुत्प्रेक्ष्य ज्ञातुमशक्यत्वाच्च तत्रानवगाहमानाः क्रियामात्रेणैव कृतार्था दैवज्ञत्वं प्रपद्यमाना एव दृश्यन्ते इति\Dn{} तान्प्रत्येव श्रीपतिरपि सदण्डमाह—}
\VerseQ{A chatterbox who has no idea what makes a word correct makes himself a laughingstock when he comes before a gathering of discerning scholars. So does a man who can calculate the planets but does not know how the sphere really works: in a gathering of calculators, he has none of the learned company’s wit.}{अविदितपदलक्ष्मा वावदूकोऽभियात-\\ श्चतुरबुधसभायां यद्वदायाति हास्यम्\Dn{}\\ ग्रहगणितविदेवं गोलतत्त्वानभिज्ञो\\ गणकसदसि विद्वच्चक्रवक्रोक्तिहीनः\DDn{}}
\VerseQ{\PrEn{L160}{160}The night does not shine without the Moon, nor a woman without good character, nor a Brahmin without good conduct. No more does a calculator who does not know the sphere.}{\PrSa{L160}{160}यद्वदिन्दुरहिता न शर्वरीभाति शीलरहिता न चाङ्गना\Dn{}\\ ब्राह्मणश्च न चरित्रवर्जितस्तद्वदेव गणकोऽप्यगोलविद्\DDn{}’}
\Row{Only the particular pieces of reasoning that are the heart of the matter give us the operations passed over because they yield so little. The measure, the fruit, and the like are not the actual values, so the difference grows in proportion to the length of time taken as the wish. Even as it grows, only people who know the reasoning can pin it down from what they see with the aid of an instrument. And Garga says so too:}{इति\Dn{} तत्र सारभूतैर्युक्तिविशेषैरेवाल्पफलानामुपेक्षितानां कर्मणामुपलब्धिः\Dn{} प्रमाणफलादीनामतात्त्विकत्वेन इच्छाकालमहत्त्वानुरूपं वर्धमानमपि तदन्तरं युक्तिविद्भिरेव यन्त्रसहकृतया दृष्ट्या परिछेत्तुं शक्यम्\Dn{} तथाचाह गर्गश्च—}
\VerseQ{It is by that very way of seeing that an astronomer can be recognized, from the greater knowledge it gives.}{‘तयैव ज्ञानभूयस्त्वाद् दैवज्ञस्यावधारणा\Dn{}’}
\HeadD{Why accurate reckoning matters}
\Row{\Mk{mL48.16}{959}{959}{0}{0}So people who do not know the reasoning and care only about performing the operations lack that greater knowledge. They cannot even determine the beginnings and ends of the lunar days and the like. There must therefore always be some people who know the reasoning. Otherwise the rites laid down in the Veda and the remembered teachings would be performed at precisely the wrong time. There would be no one to determine when each period begins and ends. Garga says that too:}{इति\Dn{} तस्मादयुक्तिविदां कर्ममात्रपराणां ज्ञानभूयस्त्वाभावात् तिथ्यादिप्रतिपत्तिछेदादयोऽपि न निर्णेतुं शक्या इति, सर्वदापि कैश्चिद्युक्तिविद्भिः भाव्यम्\Dn{} इतरथा श्रौतस्मार्तकर्माण्यकाल एव क्रियेरन्\Dn{} कस्यचिदपि प्रतिपत्तिछेदनिर्णयाभावात्\Dn{} तदप्याह गर्गः—}
\VerseQ{\Mk{mL48.21}{960}{960}{0}{0}If there were no astronomer, the muhūrtas, lunar days, asterisms, seasons, and the two halves of the year would all be in confusion.}{‘मुहूर्ततिथिनक्षत्रमृतवश्चायने तथा\Dn{}\\ सर्वाण्येवाकुलानि स्युः न स्यात् सांवत्सरो यदि\DDn{}}
\VerseQ{\Mk{mL48.22}{961}{961}{0}{0}A pronouncement from people who do not know is like a wish put to a clod of earth at the city gate: there is no telling whether it comes true.}{नगरद्वारि लोष्ठस्य यद्वत्स्यादुपयाचितम्\Dn{}\\ आदेशस्तद्वदज्ञानां यत्सत्यं न विभाव्यते\DDn{}}
\VerseQ{\Mk{mL48.23}{962}{963}{0}{0}Anyone who fasts on the word of one who only points at the stars goes to Blind Darkness along with those who make a sham of the asterisms.}{नक्षत्रसूचकोद्दिष्टमुपवासं करोति यः\Dn{}\\ स याति चान्धतामिस्रं सार्धमृक्षविडम्बकैः\DDn{}}
\VerseQ{Anyone who wants to prosper should not live in a place with no astronomer. Where an astronomer serves as the eye, nothing bad is found. \Src{\emph{Bṛhatsaṃhitā} 2.9, 17, 16, 11}}{न सांवत्सरिके देशे वस्तव्यं भूतिमिच्छता\Dn{}\\ चक्षुर्भूतो हि यत्रैष पापं तत्र न विद्यते\DDn{}’}
\Row{And so on. He also tells us how to recognize one who only points at the stars:}{इत्यादि\Dn{} नक्षत्रसूचकलक्षणं च स एवमाह—}
\VerseQ{\Mk{mL48.27}{964}{964}{0}{0}Someone who sets up as an astronomer without having learned the science is a bad man and spoils the row at the meal. That is whom you should call one who only points at the stars. \Src{\emph{Bṛhatsaṃhitā} 2.16}}{‘अविदित्वैव यः शास्त्रं दैवज्ञत्वं प्रपद्यते\Dn{}\\ स पङ्क्तिदूषकः पापो ज्ञेयो नक्षत्रसूचकः\DDn{}’}
\Row{\Mk{mL48.28}{965}{965}{0}{0}So without knowledge of the reasoning, the rites go wrong, and that would be a serious fault. That is why in every region, at all times, there must be a few astronomers who know the reasoning of the sphere. In this Kali age especially, people have no trust, are slow to understand, and are harried by bandits, kings, and the like. They cannot disentangle and learn the general principles of mathematics embedded in the great systems and other works. How, then, are they to know when the lunar days and the like actually begin and end? Let them use the principles I have sorted out and set before them, which extend to all of mathematics, to work out and learn as much of each particular operation as the case calls for, and then calculate that way. That is why I have set down the whole body of mathematical principles in rules of a few words, in a short work suited to the age. That is what it means.}{इति एवं युक्तिज्ञानाभावे कर्मणां वैकल्यान्महान् दोषः स्यात्\Dn{} इति सर्वेष्वपि जनपदेषु सर्वदापि कतिपयैर्दैवविद्भिर्गोलयुक्तिविद्भिर्भाव्यम्\Dn{} तत्र विशेषेण कलावश्रद्दधानत्वाद् मन्दमतित्वाच्च दस्युराजाद्युपद्रुतत्वाच्च, सिद्धान्तादिप्रबन्धनिरूढं गणितसामान्यन्यायं विविच्य ज्ञातुमशक्यत्वात् मया विवच्यार्पितैरेवाशेषगणितव्यापिभिर्न्यायैः यावदपेक्षं विषयविशेषानुरूपं कर्मविशेषं निरूप्य ज्ञात्वा तेन मार्गेण गणयित्वा तिथ्यादिप्रतिपत्तिछेदौ कथं तत्वतो ज्ञेयौ स्यातामिति युगानुरूपेणाल्पेनैव प्रबन्धेन सूत्ररूपेण गणितन्यायकलापः कार्त्स्न्येन निबद्ध इत्यर्थः\DDn\,४९\DDn{}}
\ifSan\else\par\needspace{307pt}\fi
\HeadC{pL49}{50. The name of the book}{Verse 50}{The name of the book}{आर्या ५०}{आर्यभटीयं नाम}
\Row{\PrEn{L161}{161}\Mk{mL49.1}{966}{968}{0}{0}Now for the last verse. It has been said, “Treatises that end with a good promise spread widely, their people are brave, and those who hear them live long.” And this treatise is great beyond measure. So he turns to those who would make a travesty of it, sows in them the fear of consequences they cannot see, brings them into his power in this way, and turns them back from it. And for his pupils, for those who study it, those who hear it, and those who teach it, he utters a good wish:}{\PrSa{L161}{161}अथान्त्येन सूत्रेण ‘मङ्गलान्तानि हि शास्त्राणि प्रथन्ते वीरपुरुषाणि च भवन्त्यायुष्मन्तश्च श्रोतार’ इत्युक्तेरेवमस्य शास्त्रस्य माहात्म्यातिशयोऽपि, तस्य प्रतिकञ्चुकं चिकीर्षूनदृष्टशङ्काजनकेन भेदेन वशमानीय ततो व्यावर्तयिष्यान् शिष्यानस्याध्येतॄञ्छ्रोतॄन् वक्तॄंश्च प्रत्याशिषमाशास्ते—}
\VerseA{\Lat{āryabhaṭīyaṃ nāmnā pūrvaṃ svāyambhuvaṃ sadā satyam\\\relax sukṛtāyuṣoḥ praṇāśaḥ kurute pratikañcukaṃ yo 'sya}Its name is \emph{Āryabhaṭīya}. Before, it was named after the Self-existent. It is always true. Whoever makes a travesty of it loses the good they have done, and their life.}{आर्यभटीयं नाम्ना पूर्वं स्वायम्भुवं सदा सत्यम्\Dn{}\\ सुकृतायुषोः प्रणाशः कुरुते प्रतिकञ्चुकं योऽस्य\DDn\,५०\DDn{}}
\Row{\Mk{mL49.3}{969}{969}{0}{0}When the world was brought forth, this teaching was named after the Self-existent, because it came from Brahmā’s mouth. That very teaching now goes by the name “\emph{Āryabhaṭīya},” because it came from my mouth. The words are the only difference between the two. The whole body of meaning is the same, without the slightest difference. That is why it is always true in what it means: the principles can never be overturned. And they cannot be overturned precisely because they are knowledge.}{इति\Dn{} यदेतच्छास्त्रं पूर्वं जगत्सृष्टौ ब्रह्ममुखविनिस्सृतत्वात् नाम्ना स्वायम्भुवमासीत्\Dn{} तदेवेदमिदानीं नाम्नार्यभटीयमभूद्, अस्मन्मुखविनिःसृतत्वात केवलं शब्दमात्रस्यैवोभयोर्भेदः\Dn{} अर्थजातं तदेव कृत्स्नं, न मनागपि भेदः\Dn{} अतोऽर्थात्मना सदा सत्यमेवेदं न्यायानां कदाचिदप्यबाध्यत्वात्\Dn{} ज्ञानात्मकत्वादेवाबाध्यत्वमपि\Dn{}}
\Row{\Mk{mL49.9}{970}{972}{0}{0}For only what is not itself knowledge is always something that has merely been read into things. It is overturned as soon as one knows, in each case, that the thing is different. That is the idea. In the same way, all the branches of knowledge are eternal in what they mean. It is only the words that convey them, in the limbs such as phonetics and in the subsidiary limbs, that are not eternal, because they are the work of human beings. That is why Kumārila says:}{जडस्यैव हि नित्यारोपितत्वात् तत्तद्भेदज्ञानेन बाध्यत्वमिति भावः, एवमेव सर्वविद्यास्थानानामप्यर्थात्मना नित्यमेव\Dn{} तत् प्रतिपादकशब्दानामेव\Dn{} शिक्षाद्यङ्गानामुपाङ्गानां च पौरुषेयत्वादनित्यत्वम्\Dn{} अत एवाहुः वार्तिकारः—}
\VerseQ{\Mk{mL49.13}{973}{973}{0}{0}True, Mīmāṃsā is held to be eternal, in that it is a body of principles. But it is set out in books, short and long, that are made by human beings.}{‘सत्यं नित्यैव मीमांसा न्यायपिण्डात्मिकेष्यते\Dn{}\\ संक्षेपविस्तरग्रन्थैः कृत्रिमैस्तु निबद्ध्यते\DDn{}’}
\Row{Padmapāda says the same thing more generally in the \emph{Niruktavārttika}:}{इति\Dn{} निरुक्तवार्तिके सामान्येनाप्युक्त पद्मपादाचार्येण~—}
\VerseQ{The branches of knowledge are eternal. The books that set them out have authors.}{‘विद्यास्थानानि नित्यानि तेषां ग्रन्थाः सकर्तृकाः\Dn{}’}
\Row{\PrEn{L162}{162}And the \emph{Bṛhaṭṭīkā} shows that knowledge is eternal by explaining the word \emph{vidyāsthāna}, “branch of knowledge”:}{\PrSa{L162}{162}इति\Dn{} विद्यास्थानशब्दनिरुक्त्या च बृहट्टीकायां विद्यानां नित्यत्वं प्रदर्शितम्—}
\VerseQ{\Mk{mL49.19}{974}{974}{0}{0}Be clear about this: only the foundations of knowledge are eternal. A book is one thing and a foundation another. That is why they are called \emph{vidyāsthānas}.}{‘स्थानान्येव हि विद्यानां नित्यानीत्यवधार्यताम्\Dn{}\\ ग्रन्थोऽन्योन्यश्च तेनैव विद्यास्थानाभिधेयता\DDn{}’}
\Row{\Mk{mL49.20}{975}{975}{0}{0}So even though it has now come from my mouth, this is the limb of the Veda that is always true. It is the limb praised as the eye, when the Veda is pictured as a man:}{इति\Dn{} तस्माद् इदमिदानीम् अस्मन्मुखविनिस्सृतमपि सदा सत्यमेव वेदाङ्गम्\Dn{} वेदपुरुषस्य चक्षुष्ट्वेन स्तुतमङ्गम्—}
\VerseQ{\Mk{mL49.23}{976}{976}{0}{0}After that he should recite the Veda in the bright halves of the months, keeping to the rules, and in the dark halves the limbs of the Veda and the Upaniṣads. \Src{\emph{Manusmṛti} 4.98}}{‘अत ऊर्ध्वं तु छन्दांसि शुक्लेषु नियतः पठेत्\Dn{}\\ वेदाङ्गानि रहस्यं च कृष्णपक्षेषु सम्पठेत्\DDn{}’}
\Row{\Mk{mL49.24}{977}{977}{0}{0}The twice-born must study it and hear it at the time that the remembered teachings give for it, to avoid the harm that comes from leaving it undone. For the instruction to study one’s own Veda already tells one to study it with its limbs. That is why Garga too says:}{इति\Dn{} स्मर्यमाणे स्वकालेऽध्येयं श्रोतव्यं च द्विजातिभिः तदकरणाज्जायमानं प्रत्यवायं परिहर्तुं स्वाध्यायविधिनैव विहितत्वात् साङ्गवेदाध्ययनस्य\Dn{} अत एवाह गर्गोऽपि—}
\VerseQ{Listen to what leads to the world of the gods, gives long life, wealth, good, and a good name, is full of knowledge and understanding, and makes the twice-born pure as nothing else does.}{‘श्रूयतां स्वर्ग्यमायुष्यं धन्यं पुण्यं यशस्करम्\Dn{}\\ ज्ञानविज्ञानसम्पन्नं द्विजानां पावनं परम्\DDn{}}
\VerseQ{This knowledge of time brings good. It is the first and finest knowledge. The Self-existent saw it long ago, about to bring forth the Vedas.}{कालज्ञानमिदं पुण्यं आद्यं हि ज्ञानमुत्तमम्\Dn{}\\ सिसृक्षुणा पुरा वेदानेतद् दृष्टं स्वयम्भुवा\DDn{}}
\VerseQ{\Mk{mL49.29}{978}{978}{0}{0}It is the first limb of the Vedas and makes their rites possible. That is why the wise say that the foremost of the twice-born should learn the knowledge of the stars.}{वेदाङ्गमाद्यं वेदानां क्रियाणां च प्रसाधकम्\Dn{}\\ ज्योतिर्ज्ञानं द्विजेन्द्राणामतो वेद्यं विदुर्बुधाः\DDn{}}
\VerseQ{What is good and what is bad for the whole world is told from the circle of the stars. Whoever knows the stars knows the highest goal.}{ज्योतिश्चक्रात्तु लोकस्य सर्वस्योक्तं शुभाशुभम्\Dn{}\\ ज्योतिर्ज्ञानं तु यो वेत्ति स वेत्ति परमां गतिम्\DDn{}}
\VerseQ{If a man is disciplined and gives himself wholly to it, the gods know him as a Brahmin. So the best of the twice-born should study the knowledge of the stars first,}{तद्भावभाविनं युक्तं तं देवा ब्राह्मणं विदुः\Dn{}\\ तस्मात् पूर्वमधीयीत ज्योतिर्ज्ञानं द्विजोत्तमाः\DDn{}}
\VerseQ{\Mk{mL49.32}{979}{979}{0}{0}and only then the rules on what does good, and how the instructions for offerings are carried out. This knowledge, equal to the Vedas in the good it does and the eternal eye of the offering,}{धर्मसूत्रं ततः पश्चात् यज्ञधर्मविधिक्रियाम्\Dn{}\\ तस्मात् पुण्यसमं वेदैर्यज्ञचक्षुः सनातनम्\DDn{}}
\VerseQ{leads to the world of the gods. Brahmins should study it with an undivided mind, strict in what they have resolved.}{स्वर्ग्यमध्येयमव्यग्रैः ब्राह्मणैः संशितव्रतैः\DDn{}’}
\HeadD{A punishment and a good wish}
\Row{\PrEn{L163}{163}And now he uses a punishment: whoever makes a travesty of such a treatise as this is to lose the good they have done, and their life. How is that a punishment? As follows:}{\PrSa{L163}{163}इति\Dn{} तस्माद् एवम्भूतस्यास्य शास्त्रस्य यः प्रतिकञ्चुकं कुरुते तस्य सुकृतायुषोः प्रणाशः स्यादिति सम्प्रति दण्डः प्रयोगः क्रियते\Dn{} कथमस्य दण्डात्मकत्वम्~—}
\VerseQ{\Mk{mL49.37}{980}{980}{0}{0}At first there was only a “shame on you.” Then came punishment by words. There was also loss of property, and now there is punishment by death.}{‘पूर्वं धिग्दण्ड एवासीद् वाग्दण्डस्तदनन्तरम्\Dn{}\\ आसीदादानदण्डोऽपि वधदण्डोऽद्य वर्तते\DDn{}’}
\Row{There are four kinds of punishment, and this one is called punishment by words. Of the four, only kings may use loss of property and death. Brahmins may use only the “shame on you” and words. That is why Manu says:}{इति\Dn{} दण्डानां चतुर्विधत्वाद्वाग्दण्डाख्योऽयम्\Dn{} तत्रादानवधदण्डौ राजभिरेव कार्यौ\Dn{} धिग्वाग्दण्डावेव ब्राह्मणैः\Dn{} अत एवाह मनुः—}
\VerseQ{\Mk{mL49.43}{981}{982}{0}{0}The Brahmins’ punishment is in their speech; the Kṣatriyas’ is placed in their arms.}{‘वाचि दण्डो ब्राह्मणानां क्षत्रियाणां भुजार्पितः\Dn{}’}
\Row{Even from an ordinary Brahmin, punishment by words is frightening. How much more so from the honored, all-knowing Āryabhaṭa! Who, then, would not be afraid of it? Everyone would be. So the very thing that is a punishment for his rivals turns into a good wish for those on his side, his own pupils. That is how the verse holds a good promise.}{इति\Dn{} ब्राह्मणमात्रस्यापि— भयङ्कर एव वाग्दण्डः\Dn{} किमुत सर्वज्ञस्य भगवत आर्यभटस्य\Dn{} अतः क एव तस्मान्न बिभेति\Dn{} सर्वेऽपि बिभ्युरेवेति स्वप्रतिभटेषु दण्डप्रयोग एवायं स्वानुकूलेषु स्वशिष्येष्वाशिष्ट्वेन पर्यवत्स्यति\Dn{} अतोऽस्य मङ्गलात्मकत्वम्\Dn{}}
\Row{\Mk{mL49.50}{983}{983}{0}{0}This very intention is brought out in the \emph{Mahābhāskarīya}, in the verse beginning “Gained by hard discipline.” That is also why Govindasvāmin introduces that very verse this way: “Here in turn the expositor shows the greatness of the \emph{Āryabhaṭīya} and the good wishes for it and for those who study and hear it.” The choice of the verb “shows” hints that Bhāskara only points out the good wishes that the master himself has uttered here. He does not utter them on his own account. It also shows that he points them out precisely so that this verse will be read as a good wish. Otherwise there would be no way to explain it as something of good promise. That is why he uses the word “expositor.” By “expositor” he means the one who teaches the \emph{Āryabhaṭīya}.}{अतोऽस्य तात्पर्यमेव महाभास्करीये ‘तपोभिराप्तम्’ इत्यादिनाविष्क्रियते\Dn{} अत एव गोविन्दस्वामिनाप्येतत्पद्यमेवमवतारितम्— ‘अनेन पुनरार्यभटीयस्य माहात्म्यं, तस्य चतदध्येतृश्रोतॄणां चाशिषो वक्ता दर्शयति’ इति\Dn{} आचार्येणैवात्र कृता आशिषो दर्शयत्येव परं भास्करः, न पुनः स्वयमाशिष आशास्त इति दृशिग्रहणात् सूचितम्\Dn{} तेनास्याशीःपरत्वेन योजनायैव तद्दर्शनमपीति च द्योत्यते\Dn{} इतरथा मङ्गलपरत्वेनाव्याख्येयत्वप्रसङ्गात्\Dn{} अत एव वक्तृग्रहणं कृतम्\Dn{} वक्ता आर्यभटीयस्य प्रवक्तेत्यर्थः\Dn{}}
\Row{\PrEn{L164}{164}It is the commentators’ job to resolve the difficulties readers of slow understanding run into when they take the original text the wrong way. The word “pupils” includes both those who study the text and those who hear it. For some people must devote themselves to study alone. That is to keep the wording correct, since those skilled at explanation devote themselves solely to explaining it. Those good at keeping the words exact must preserve the text, and those good at explanation must explain it. It takes those two sorts of people to safeguard a treatise in its entirety. That is exactly why Vyāsa says:}{व्याख्यातृभिः मन्दमतीनां मूलग्रन्थे जायमानान्यथानुपपत्तिः निवारणीयैव\Dn{} शिष्यशब्देनाध्येतारः, श्रोतारश्च गृहीताः\Dn{} यतः कैश्चिद् अध्ययनपरैरेव भाव्यम्\Dn{} तत् पाठशुद्ध्यर्थं, व्याख्यानकुशलानां व्याख्यानमात्रपरत्वाद् इति\Dn{} शब्दावधारणकुशलैर्ग्रन्थोऽवधार्यः, व्याख्यानकुशलैर्व्याख्यातव्यश्च इति\Dn{} द्विविधैरेव पुरुषैः शास्त्रं कार्त्स्न्येन रक्ष्यते इति\Dn{} \PrSa{L164}{164}तदर्थमेवाह व्यासोऽपि—}
\VerseQ{The learned keep knowledge of the collected text alive in two ways. Some are skilled at explaining it and others at holding the text in memory.}{‘द्विविधं संहिताज्ञानं दीपयन्ति मनीषिणः\Dn{}\\ व्याख्याने कुशलाः केचित् केचिद्ग्रन्थस्य धारणे\DDn{}’}
\Row{\Mk{mL49.65}{984}{984}{0}{0}The remembered teachings, too, tell what comes of studying, in the passage beginning “One who studies this treatise.” So for those who safeguard this very treatise by studying it and explaining it, and do not make a travesty of it, may the good they have done increase, and may the length of their lives increase. May they do good and live long. That is what the verse comes down to. This is how we have explained the work to the best of our understanding.}{इति\Dn{} स्मर्यते चाध्ययनस्यापि फलम्— ‘इदं शास्त्रमधीयान इत्यादौ’\Dn{} तस्माद् ये पुनरिदमेव शास्त्रमधीयाना व्याचक्षाणाश्च रक्षन्ति, तेषां प्रतिकञ्चुकमकुर्वतां सुकृतायुषी वर्धेताम्\Dn{} ते सुकृतिनो दीर्घायुषश्च भूयासुरित्यस्मिन्नर्थेऽस्य पर्यवसानमित्यर्थः\Dn{} एवमिदमस्माभिर्यथामति व्याख्यातम्\DDn\,५०\DDn{}}
\HeadC{pL50}{The end of the commentary}{}{The end of the commentary}{}{भाष्यसमाप्तिः}
\VerseQ{I bow to the Self-existent, by whose kindness this was made. I bow also to the honored Āryabhaṭa.}{नमः स्वयंभुवे तस्मै यत्प्रसादादिदं कृतम्\Dn{}\\ नमो भगवते तस्मै श्रीमदार्यभटाय च\DDn{}}
\VerseQ{\Mk{mL50.2}{985}{985}{0}{0}Śaṅkara, consider what the pupil is really like. If he seeks this commentary on the rules of our teacher Bhaṭa in the proper way, you must give it to him. \Src{\emph{Siddhāntadarpaṇa}}}{शिष्यं तत्त्वेन विचार्याचार्यभटसूत्रभाष्यमिदम्\Dn{}\\ यदि स न्यायाल्लिप्सेदस्मै दातव्यमेव शङ्कर ते\DDn{}}
\Row{This ends the commentary on the chapter on the sphere.}{\DDn{} इति गोलपादव्याख्यानं समाप्तम्\DDn{}}
\Row{This ends the commentary on the honored \emph{Āryabhaṭīya},}{इति श्रीमदार्यभटीयभाष्यं}
\Row{composed by Nīlakaṇṭha of the house of Kelallur, of the line of Garga, who pressed the soma.}{गार्ग्यकेरलनीलकण्ठसुत्वविरचितं समाप्तम्\DDn{}}
\VerseQ{\Mk{mL50.6}{986}{986}{0}{0}The wanderers in the sky turn east by their own motion and west by the Pravaha, each in its circle and for its reason. How high or low the lights in the sky stand depends on the place. All the way around the sphere of the stars, their latitude is how far their motion carries them from its middle. For the Sun and the Moon the center is the middle of the circle of the stars and of the Earth. For the others the center lies higher than that.}{प्राचां खेचरतां स्वतः प्रवहतश्चैव प्रतीचां भ्रमो\\ वृत्ते यत्र यतस्तदुन्नतिनती स्तो देशतो ज्योतिषाम्\Dn{}\\ विक्षेपोऽस्य समन्ततो गतिवशान्मध्याद्भगोलस्य स\\ ज्योतिश्चक्रकुमध्यमर्कशशिनोरूर्ध्वं परेषां ततः\DDn{}}
\VerseQ{\Mk{mL50.7}{987}{987}{0}{0}I bow to the maker of the rules, whose teaching gives the true positions even over great distances and long times. I bow to the maker of the commentary too.}{देशे महति काले वा स्फुटार्थं यस्य दर्शनम्\Dn{}\\ सूत्रकाराय तस्मै स्तान्नमो भाष्यकृतेऽपि च\DDn{}}
\Row{End of the \emph{Āryabhaṭīya}.}{\DDn{} आर्यभटीयं समाप्तम्\DDn{}}
\Row{May all go well.}{\DDn{} शुभं भूयात्\DDn{}}

\Ptitle{notes}{Notes}{AFTER THE TEXT}{Notes}{परिशिष्टम्}{टिप्पण्यः}
\Full{The number at the left leads back to the paragraph, and so does the page at the end. The words in bold are those of the English text to which the note belongs.}
\NtHead{pG01}{Mathematics, verse 1}{Bowing to brahman, and what the chapter is about}
\Nt{1}{mG01.1}{Good fortune!}{\emph{śrīḥ}: Good fortune, and its goddess. “Treatises that begin with a good promise spread, and those who learn them are strong and live long,” says Patañjali on Pāṇini 1.1.1.}
\Nt{2}{mG01.4}{of the house of Kelallur}{\emph{kerala}: Here the name of his house, Kelallur, “and not the state, as is sometimes taken,” says K. V. Sarma. The house did stand in what is now the state of Kerala, on the southwest coast of India, in Trikkandiyur near Tirur.}
\Nt{3}{mG01.4}{of the line of Garga}{\emph{gārgya}: The families of the Brahmins trace themselves back to seers of the Veda. The seer of his family was Garga.}
\Nt{4}{mG01.4}{who pressed the soma}{\emph{somasutvan}: “\emph{Sutvan} is one who has carried out the pressing,” says Amara (2.6.832). What is pressed is soma, a plant whose juice is offered to the gods. He carried out this great offering himself, and so he is called Somayāji, too.}
\Nt{5}{mG01.7}{brahman}{\emph{brahma}: A neuter word, an “it” and not a “he.” “That from which these beings are born, by which they live once they are born, and into which they go when they pass away” (\emph{Taittirīya Upaniṣad} 3.1). “All this is brahman” (\emph{Chāndogya Upaniṣad} 3.14.1). It does not stand outside the world, as a potter stands beside the pot. It is the clay as well as the potter, says Śaṅkara on the \emph{Brahmasūtra} (1.4.23). Nor is it only the world: “A quarter of it is all beings, and three quarters of it, in the sky, do not die” (\emph{Chāndogya Upaniṣad} 3.12.6, from the \emph{Ṛgveda}). The same word can also mean the four-faced Brahmā, who is a “he.” Here it means both, says Nīlakaṇṭha (\ToPr{G002}{I\,2}).}
\Nt{6}{mG01.7}{Kusumapura}{\emph{kusumapura}: “The city of flowers.” “Kusumapura is Pāṭaliputra,” says Bhāskara, today’s Patna. “One hears that it was the system of the Self-existent [Brahmā] that the learned people living in Kusumapura held in honor, although there were also those of Pauliśa, Romaka, Vasiṣṭha, and the Sun.” These are five old systems of astronomy.}
\Nt{7}{mG01.8}{Speech}{\emph{vāk}: Amara (1.6.353) puts Sarasvatī, the goddess, in one line with the words for speech and language.}
\Nt{8}{mG01.8}{the Unborn}{\emph{aja}: In Āryabhaṭa’s verse \emph{brahman} stands in this place. “Not born, not arising,” the \emph{Śabdakalpadruma} explains (1, p. 17), and gives the word as a name of Brahmā, of Viṣṇu, and of Śiva. Where one does read of a beginning, the \emph{Viṣṇupurāṇa} says how it is meant (1.3.3 to 4): “Brahmā, the grandfather of the world, is said to have arisen, wise one, but only in a manner of speaking. He always is.” Kṛṣṇa, who is Viṣṇu come down to the Earth, says: “I was not born, I am not born, and I shall never be born” (\emph{Mahābhārata} 12.330.9).}
\Nt{9}{mG01.8}{the maker of night}{\emph{kṣapākṛt}: The Moon.}
\Nt{10}{mG01.9}{on its first day}{\emph{prathamakalpe}: A \emph{kalpa} is a day of Brahmā. He lives a hundred years of such days (\ToPr{K008}{II\,8}).}
\Nt{11}{mG01.9}{in the time of the seventh Manu, called Vaivasvata}{\emph{manvantara}: There are 14 Manus in a day of Brahmā, one after the other (\ToPr{K008}{II\,8}). Manu Vaivasvata, the son of the Sun, is the one of our time.}
\Nt{12}{mG01.9}{the one whose Vyāsa is Kṛṣṇa Dvaipāyana}{\emph{vyāsa}: In every cycle a Vyāsa, “one who divides,” makes several Vedas out of the one, so that people can still learn them. Kṛṣṇa Dvaipāyana was the 28th (\emph{Viṣṇupurāṇa} 3.3). The \emph{Mahābhārata} is said to be his work too.}
\Nt{13}{mG01.9}{ten years of the gods}{\emph{divyābda}: The gods live on Meru, at the pole, where the Sun rises once a year and sets once a year. So a year of ours is a day and night for them, and 360 of our years are one of theirs. Nīlakaṇṭha explains it so in his \emph{Siddhāntadarpaṇa}. Ten of them are 3,600 years, which brings us to the year 499 CE.}
\Nt{14}{mG01.9}{since the Kali age began}{\emph{kali}: The last of the four ages. It began in 3102 BCE.}
\Nt{15}{mG01.9}{the land of Aśmaka}{\emph{aśmaka}: A land in the south, on the Godāvarī. Bhāskara calls Āryabhaṭa’s book “that of the man from Aśmaka.”}
\Nt{16}{mG01.9}{his system of astronomy}{\emph{siddhānta}: A book that tells the reckoning of time from the smallest part to the end of the world, the courses of the planets, mathematics, the place of the Earth and the stars, and the instruments. So the younger Bhāskara says. Nīlakaṇṭha writes elsewhere that Āryabhaṭa composed his system “only to show how to test” the numbers against the sky, “and the reasoning one needs for it.”}
\Nt{17}{mG01.10}{āryā verse}{\emph{āryā}: A meter that counts not the syllables but their length: a short syllable counts one, a long one two.}
\Nt{18}{mG01.10}{the chapter in gītikā verses}{\emph{gītikāpāda}: The first part, the short one. Ten of its thirteen verses are in the meter \emph{gītikā}, “little song,” a kind of āryā. They hold the definitions and all the numbers for the planets.}
\Nt{19}{mG01.17}{With this verse}{\emph{sūtra}: This is what Nīlakaṇṭha calls the verses of Āryabhaṭa. A sūtra is “of few syllables, not doubtful, full of substance, facing every way,” says an old verse. We call it a rule where it states one, and otherwise a verse.}
\Nt{20}{mG01.17}{he first makes a good beginning}{\emph{maṅgala}: “Treatises that begin with something of good promise spread widely,” says Patañjali. And Bhāskara, on this verse, in 629: bowing with devotion to the god one holds dear removes what stands in the way of the work.}
\Nt{21}{mG01.20}{Ka}{\emph{kam}: Brahmā, as he says himself at \ToPr{G002}{I\,2}. \emph{Ka} is also the question “who?”. “Because what Prajāpati is in himself is not known for certain,” says Sāyaṇa.}
\Nt{22}{mG01.20}{one and many}{\emph{ekam anekam}: One as the cause, many as what has come of it (Sūryadeva, Parameśvara). Bhāskara compares a tree: it is one thing, and as root, trunk, and branches it is many.}
\Nt{23}{mG01.20}{the deity that is real}{\emph{satyāṃ devatām}: “Real in the full sense,” says Sūryadeva; the other gods are not, because they have been brought forth. The older Bhāskara asks at this verse why Ka is masculine, the deity feminine, and brahman neuter, and answers: “With these words of different gender one thing is named.” It can be one and many at once, he says, because everything is its form.}
\Nt{24}{mG01.20}{the highest brahman}{\emph{paraṃ brahma}: “The root of the world,” says Sūryadeva, that out of which it comes; “beyond the three forms, pervading everything,” adds Parameśvara. The three forms are Brahmā, Viṣṇu, and Śiva.}
\Nt{25}{mG01.25}{like the moon in water}{\emph{jalacandravat}: The verse is in the \emph{Brahmabindu Upaniṣad} (12). Śaṅkara quotes it on the \emph{Brahmasūtra} (3.2.18), and before it another: “The Sun, whose self is light, is one and goes into many different waters, and only what holds it makes its forms differ. So does this god, the unborn self, in the bodies.”}
\Nt{26}{mG01.26}{that out of which things come and what has come of it}{\emph{kāryakāraṇabheda}: The \emph{Chāndogya Upaniṣad} (6.1.4) compares a lump of clay and the things made of it. Śaṅkara quotes this on the \emph{Brahmasūtra} (2.1.14): so the world “is not there apart from” brahman. The relation goes one way: “What has come about has the cause as its self, and the cause does not have what has come about as its self” (2.1.9). The four-faced Brahmā is one of those that have come about. Where Kṛṣṇa says in the \emph{Bhagavadgītā} (9.4), “All beings are in me, and I am not in them,” Śaṅkara explains, “from Brahmā down to a tuft of grass.”}
\Nt{27}{mG01.26}{the four-faced one}{\emph{caturmukha}: Brahmā. When he thought about how to bring forth the world, the four Vedas came out of his four mouths.}
\Nt{28}{mG01.26}{without his kindness}{\emph{prasāda}: The word means both kindness and clearness. What Nīlakaṇṭha means by it he says in his \emph{Jyotirmīmāṃsā}: “The deity’s \emph{prasāda} is only the cause of the clearness of the mind. Nor would Brahmā or the Sun come himself and teach.”}
\Nt{29}{mG01.26}{The remembered teachings}{\emph{smaryate}, “it is remembered”: the books that teachers such as Manu have written down from memory, the Purāṇas among them. They rest on the Veda, which is “heard” and which nobody has made.}
\Nt{30}{mG01.31}{the old account, the Purāṇa}{\emph{purāṇa}: “Why \emph{purāṇa}? Because it was new long ago,” says Yāska. The Purāṇas tell how the world comes forth, how it sinks back and comes forth again, and of the times of the Manus.}
\Nt{31}{mG01.31}{the Vedas}{\emph{veda}: “The body of syllables called Veda, taken in by the ear and not made by anybody,” says Mādhava, the brother of Sāyaṇa. (He is not the mathematician of that name.) The four Vedas are learned by hearing them from a teacher.}
\Nt{32}{mG01.35}{The Self-existent}{\emph{svayambhū}: “Brahman is self-existent,” the \emph{Bṛhadāraṇyaka Upaniṣad} says (2.6.3), and there the word is neuter. Here it is masculine, a name of Brahmā (Amara 1.1.33). “Needing nothing else in order to be, and without beginning,” Rāghavānanda explains on the \emph{Laws of Manu} (1.6), and Nandana: “always there by itself alone.” Medhātithi and Kullūka speak there of the body that Brahmā takes on after the great night, “by his own wish,” and not because of earlier deeds, as others do who are born again and again.}
\Nt{33}{mG01.35}{of the twice-born}{\emph{dvijanman}: “First he is born from his mother, the second time when the girdle is tied on,” say the \emph{Laws of Manu} (2.169): that is, when he goes to a teacher to learn the Veda. So the men of the first three classes are called, the Brahmins, the Kṣatriyas, and the Vaiśyas (10.4).}
\Nt{34}{mG01.35}{a limb of the Veda}{\emph{vedāṅga}: The Veda is pictured as a person. The six sciences that one needs for it are its limbs, and the science of the stars is its eyes (\ToPr{L162}{III\,162}).}
\Nt{35}{mG01.35}{it is Veda itself}{\emph{brahma}: The word can also mean the Veda: “Brahman there is the Veda,” says Śaṅkara on the \emph{Bhagavadgītā} (3.15). Sūryadeva quotes this verse with another reading, “equal to brahman.”}
\Nt{36}{mG01.36}{to other seers}{\emph{ṛṣi}: “From seeing,” says Yāska. The seers saw for themselves, and handed on what they saw by teaching it.}
\Nt{37}{mG01.43}{This is the very work I am now setting out to write}{\emph{kriyamāṇakam}: The opening of the \emph{Bṛhatsaṃhitā} (1.5). Varāhamihira goes on: “… in brief; hence my effort.”}
\Nt{38}{mG01.47}{a travesty}{\emph{pratikañcuka}, literally “counter-jacket.” “A mirror image,” explains Someśvara; “putting it down by finding faults in it,” says Parameśvara.}
\Nt{39}{mG01.53}{the cage of the stars}{\emph{bhapañjara}: The stars, thought of as fixed to a round cage, which turns as a whole with the planets inside it.}
\Nt{40}{mG01.63}{the suffix \emph{lyuṭ}}{\emph{bhāve vā lyuṭ}: \emph{Lyuṭ} is Pāṇini’s name for the suffix in the word \emph{jñāna}, “knowledge.” The word can mean that by which one knows, and the knowing itself.}
\NtHead{pG02}{Mathematics, verse 2}{The places of the numbers}
\Nt{41}{mG02.5}{ten thousand, a hundred thousand, a million, ten million, a hundred million, a thousand million}{\emph{ayuta}, \emph{niyuta}, \emph{prayuta}, \emph{koṭi}, \emph{arbuda}, \emph{vṛnda}: Sanskrit has a word of its own for each place.}
\NtHead{pG03}{Mathematics, verse 3}{Square and cube}
\Nt{42}{mG03.1}{the four operations}{\emph{parikarmacatuṣṭayam}: Addition, subtraction, multiplication, and division.}
\Nt{43}{mG03.4}{a figure with four equal sides}{\emph{samacaturaśra}: The word says no more than this, and Bhāskara explains it so in 629. But he adds that only a figure whose diagonals are equal too is meant, for nobody calls a slanting one by this name.}
\Nt{44}{mG03.4}{a yojana}{\emph{yojana}: The measure for long roads: 8,000 times the height of a man (\ToPr{L033}{III\,33}). The Earth is 1,050 of them across (\ToPr{K022}{II\,22}).}
\NtHead{pG04}{Mathematics, verse 4}{The square root}
\Nt{45}{mG04.3}{leading digit}{\emph{antyāṅkaḥ}: The highest-place digit is the last when places are counted from the units.}
\Nt{46}{mG04.35}{ungrouped letters}{\emph{vargākṣarāṇi; avargākṣarāṇi}: The grouped consonants are the five sets of five stops and nasals, from ka to ma; the ungrouped consonants here run from ya to ha.}
\Nt{47}{mG04.35}{30 is 5 plus 25}{In Āryabhaṭa’s syllables: \emph{ṅa} has value 5, \emph{ma} has value 25, and \emph{ya} has their combined value, 30.}
\Nt{48}{mG04.36}{kaṭapayādi values}{\emph{kaṭapayādi}: Another way to write numbers with letters, named after \emph{ka}, \emph{ṭa}, \emph{pa}, and \emph{ya}, which all stand for 1 in it.}
\Nt{49}{mG04.43}{even some numbers above 25 can be expressed with grouped letters alone}{The example does not quite fit, for its \emph{y} is not one of the grouped letters. The 30 can be written with \emph{ṅ} and \emph{m} as well, 5 and 25.}
\Nt{50}{mG04.43}{4,320,000}{In Āryabhaṭa’s syllables: In \emph{khyu}, \emph{kh} is 2 and \emph{y} is 30 in units of 10,000; in \emph{ghṛ}, \emph{gh} is 4 in units of 1,000,000. The two syllables give 320,000 and 4,000,000.}
\Nt{51}{mG04.46}{extra-long vowels}{\emph{plutāḥ}: Vowels pronounced with three units of duration.}
\Nt{52}{mG04.52}{in terms of the non-square place it stands for 10}{In Āryabhaṭa’s syllables: \emph{ha} is 10 in non-square-place units, or 100 in the units of the paired square place.}
\Nt{53}{mG04.57}{parārdha}{\emph{parārdha}: $10^{17}$, a 1 with 17 zeros behind it, the name of the 18th place. The list at \ToPr{G003}{I\,3} goes only as far as the tenth.}
\Nt{54}{mG04.83}{the principle of the meeting of two door leaves}{\emph{kavāṭadvayasandhinyāyaḥ}: A name for a written multiplication procedure; the preceding sentence gives the alignment rule for its partial products.}
\Nt{55}{mG04.106}{splitting the multiplier by value}{\emph{rūpavibhāgaḥ}: Splitting it into addends or factors, as distinct from taking its digits place by place.}
\Nt{56}{mG04.212}{by that multiplier}{By the square root of the multiplier, as the verse says and he himself two sentences later.}
\Nt{57}{mG04.239}{multiplication by factors}{\emph{khaṇḍaguṇana}: Here the multiplier is split into factors, not into parts to be added.}
\Nt{58}{mG04.282}{the surd is given as a fraction}{\emph{aṃśībhūtā karaṇī}: The fraction is the square from which the root is sought.}
\Nt{59}{mG04.288}{adding and taking away fractional parts}{\emph{bhāgānubandhabhāgāpavāhayoḥ}: Here the fraction attached or removed is a fraction of the unit.}
\Nt{60}{mG04.303}{for work like laying out a hall at a great offering}{\emph{kratu}: “An offering,” says Śaṅkara, “is giving up what is one’s own, with a god in mind.” The halls and the brick altars for the great ones have exact measures, and the oldest Indian rules of geometry, Baudhāyana’s among them, were made for them.}
\Nt{61}{mG04.310}{with a square of side 12 in mind}{George Thibaut asked in 1875 how this value had been found, and “supposed” the same: 12 × 12 × 2 = 288 is one less than 17 × 17, so \Fr{1}{34} has to go from the 17 (\emph{On the Śulvasūtras}, pp. 239–241). Nīlakaṇṭha’s answer, more than three hundred years older, was printed in 1930.}
\Nt{62}{mG04.335}{rate of change of the square}{\emph{vargagatiḥ}: Motion here means the change in the square per unit change in its root.}
\Nt{63}{mG04.340}{from the tens place}{\emph{daśamasthānāt}: The tens digit within a sexagesimal place, not the tenth sexagesimal place.}
\Nt{64}{mG04.349}{cubit}{\emph{hasta}: The measure divided here into 24 fingerbreadths.}
\Nt{65}{mG04.367}{bring them down to the place below}{\emph{avaropaṇam}: Exchange the parts for smaller parts in the next place.}
\Nt{66}{mG04.386}{Divide by that side doubled and diminished by the quotient you are to find}{Taken word by word, these steps do not give the other side. The verse only hints at how to work backward.}
\Nt{67}{mG04.388}{figures for the series}{\emph{śreḍhīkṣetra}: Each row of the figure is one term of the series. The figure is older than Nīlakaṇṭha: Pṛthūdaka names it about 860 in his commentary on Brahmagupta 12.17.}
\Nt{68}{mG04.427}{face every way}{\emph{viśvatomukhatvam}: So that it serves in every case, whichever way one turns.}
\NtHead{pG05}{Mathematics, verse 5}{The cube root}
\Nt{69}{mG05.2}{non-cube place}{\emph{aghanāt; ghanāt}: Counting from the units place, every third place starting there is a cube place.}
\Nt{70}{mG05.27}{a zero sign}{\emph{śūnyacihnam}: The sign marking a skipped place in the root.}
\Nt{71}{mG05.64}{with one place between}{\emph{ekāntarite; ekāntaritatvam}: The first counts the intervening place; the second measures the shift between successive terms.}
\Nt{72}{mG05.173}{from the north}{\emph{saumyāt; yāmyācca}: “From Soma’s side” and “from Yama’s side.” In the \emph{Bṛhadāraṇyaka Upaniṣad} (3.9.21 to 23) Yama is the god of the south and Soma the god of the north.}
\Nt{73}{mG05.175}{in the northwest}{\emph{vāyau}: “In the Wind’s quarter.” Each quarter has its master. From the east on they are Indra, Fire, the ruler of the ancestors, Nirṛti, Varuṇa, the Wind, Kubera, and Īśa (Amara 1.3.178 to 179).}
\Nt{74}{mG05.177}{at the upper southeast corner}{\emph{agnikoṇe}: “At Fire’s corner.” Fire is the master of the southeast (\ToPr{G025}{I\,25}). That it is above he says with \emph{ūrdhvabhāge}.}
\NtHead{pG06}{Mathematics, verse 6}{The area of a triangle and the volume of a pyramid}
\Nt{75}{mG06.2}{the upright that its two halves share}{\emph{samadalakoṭī}: The altitude common to the two right triangles into which the equilateral triangle is cut.}
\Nt{76}{mG06.2}{Half the product of this and the upright that rises from it}{The volume of a pyramid is a third of base times height, not half.}
\Nt{77}{mG06.2}{the upright that rises from it}{\emph{ūrdhvabhujā}: The perpendicular height of the solid, not the upright in its base triangle.}
\Nt{78}{mG06.32}{ground segments}{\emph{ābādhātmakayoḥ}: The two lengths cut off on the ground by the perpendicular.}
\Nt{79}{mG06.85}{its lines to the crossing}{\emph{pātarekhā}: The two pieces of the line that runs through the crossing of the diagonals, at right angles to the two parallel sides.}
\Nt{80}{mG06.92}{irregular quadrilateral}{\emph{viṣamacaturaśra}: The third class of quadrilateral in \ToPr{G039}{I\,39}, distinguished from the square and the rectangle. The one constructed here is a trapezoid.}
\Nt{81}{mG06.107}{serve as spokes}{\emph{arasthānīyāni}: A spoke is a line from the center to the circumference, as on a wheel.}
\Nt{82}{mG06.201}{as long as the upright for a hypotenuse of 1 unit}{It is not clear how he measures the interval. From string to string, sideways, it is the other leg that repeats; the upright repeats when one goes up or down.}
\Nt{83}{mG06.288}{the square of the hypotenuse less \Fr{1}{3}}{The calculation that follows takes \Fr{3}{4} of the square of the hypotenuse, not \Fr{2}{3}.}
\Nt{84}{mG06.301}{figure with nine edges}{\emph{navāśrakṣetram}: A triangular prism.}
\NtHead{pG07}{Mathematics, verse 7}{The area of a circle and the volume of a sphere}
\Nt{85}{mG07.2}{Multiplied by its own root, this is the volume of the solid sphere}{For the radius 1 this gives about 5.57. The volume is $\frac43\pi r^3$, about 4.19.}
\Nt{86}{mG07.18}{every pair will make a rectangle}{With finitely many pieces the outer edges stay curved. The rectangle comes out only in the limit.}
\Nt{87}{mG07.18}{in stages beginning with pairs of atoms}{\emph{dvyaṇukādikrameṇa}: “When two atoms join, a pair arises; out of three pairs, a triad,” and so on up to the great Earth, says Annambhaṭṭa in his \emph{Dīpikā} on the \emph{Tarkasaṅgraha}.}
\NtHead{pG08}{Mathematics, verse 8}{The figure with two parallel sides}
\Nt{88}{mG08.3}{not fixed}{\emph{niyatam; aniyatam}: Whether the lengths of the sides fix the diagonals. The names of the three kinds, \emph{samacaturaśra}, \emph{āyatacaturaśra}, \emph{viṣamacaturaśra}, speak of the sides only. With fixed diagonals the first two are the square and the rectangle; with diagonals that are not fixed they are what is now called a rhombus and an oblique parallelogram.}
\Nt{89}{mG08.3}{with unequal perpendiculars}{\emph{samalambam; viṣamalambam}: The perpendiculars are dropped from the ends of the face to the ground. When they are equal the face and ground are parallel.}
\NtHead{pG10}{Mathematics, verse 10}{The circumference of a circle}
\Nt{90}{mG10.18}{3,927}{Said in words, the last digits first: \emph{bha} = 27 asterisms, \emph{nanda} = 9 Nandas, \emph{agni} = 3 fires.}
\Nt{91}{mG10.18}{1,250}{Said in words, the last digits first: \emph{kha} = 0, \emph{bāṇa} = 5 arrows of Kāma, the god of love, \emph{sūrya} = 12 Suns.}
\Nt{92}{mG10.31}{900,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000}{\emph{navanikharva}: Nine nikharvas. \emph{Nikharva} is the name of $10^{11}$ here.}
\Nt{93}{mG10.31}{2,\allowbreak{}827,\allowbreak{}433,\allowbreak{}388,\allowbreak{}233}{Said in words, the last digits first: \emph{vibudha} = 33 gods, \emph{netra} = 2 eyes, \emph{gaja} = 8 elephants, \emph{ahi} = 8 serpents, \emph{hutāśana} = 3 fires, \emph{tri} = 3, \emph{guṇa} = 3 qualities, \emph{veda} = 4 Vedas, \emph{bha} = 27 asterisms, \emph{vāraṇa} = 8 elephants, \emph{bāhu} = 2 arms.}
\Nt{94}{mG10.32}{what entails and the other what is entailed}{\emph{vyāpya}, \emph{vyāpaka}: “What is pervaded” and “what pervades.” “Wherever there is smoke there is fire: this rule that they go together is what pervading means,” says Annambhaṭṭa in his \emph{Tarkasaṅgraha}.}
\NtHead{pG11}{Mathematics, verse 11}{The Sines from triangles and quadrilaterals}
\Nt{95}{mG11.1}{21,600}{Said in words, the last digits first: \emph{kha} = 0 twice, \emph{ṣaḍghana} = 216, the cube of 6.}
\Nt{96}{mG11.1}{the Sine and the arrow}{\emph{jyā}, \emph{śara}: “Bowstring” and “arrow.” An arc and its chord look like a bow and its string, and the arrow is the piece between the middle of the string and the bow. The Sine, with a capital letter, is half the string of twice the arc. It is a length; today’s sine is this length divided by the radius.}
\Nt{97}{mG11.7}{Sine differences in minutes}{\emph{kalārdhajyāḥ}: These lengths are counted in minutes: the radius has 3,438 of them, for so many minutes of arc are as long as the radius. The gītikā chapter gives the differences of the Sines, not the Sines themselves (\ToPr{G044}{I\,44}).}
\Nt{98}{mG11.15}{a Sine whose own arc is equal to it}{In this second reading a Sine is equal to its own arc, and not one arc to the next.}
\Nt{99}{mG11.63}{225}{In Āryabhaṭa’s syllables: \emph{ma} = 25, \emph{khi} = 200.}
\Nt{100}{mG11.63}{between the uprights of the second and third Sines}{224 is the difference between the first upright and the second. Between the second and the third it is 222.}
\Nt{101}{mG11.63}{224}{In Āryabhaṭa’s syllables: \emph{bha} = 24, \emph{khi} = 200.}
\Nt{102}{mG11.72}{7}{In Āryabhaṭa’s syllables: \emph{cha} = 7.}
\NtHead{pG12}{Mathematics, verse 12}{The Sines from their differences}
\Nt{103}{mG12.4}{by a certain number}{\emph{yaiḥ}: Nīlakaṇṭha takes the verse as a rule of three and explains it below: divide a Sine by the first Sine, multiply by the difference between the first two Sine differences, and you have what the next difference falls short of the last. W. E. Clark (1930, p. 29) and K. S. Shukla with K. V. Sarma (1976, pp. 51–52) follow other commentators: divide all the preceding Sines by the first and take the quotients away from the first Sine. When the first two differences lie 1 apart, both rules give the same numbers.}
\Nt{104}{mG12.5}{the Sine that is as long as its arc}{\emph{cāpajyārdham}: The Sine is treated as equal to its arc at the working precision; see \ToPr{G045}{I\,45}.}
\Nt{105}{mG12.12}{distributively}{\emph{vīpsā}: The Sanskrit says the word twice, and so it holds of each one by itself.}
\Nt{106}{mG12.26}{222}{In Āryabhaṭa’s syllables: \emph{pha} = 22, \emph{khi} = 200.}
\Nt{107}{mG12.26}{219}{In Āryabhaṭa’s syllables: \emph{dha} = 19, \emph{khi} = 200.}
\Nt{108}{mG12.65}{the mother and father lines}{\emph{mātṛpitṛrekhe}: The names of the two perpendicular diameters, east–west and south–north.}
\Nt{109}{mG12.115}{hidden in their respective arrows}{\emph{sveṣugūḍhayoḥ}: We divide \emph{sva-iṣu-gūḍhayoḥ}. \emph{Sveṣu gūḍhayoḥ} is possible too, “hidden in their own.”}
\Nt{110}{mG12.135}{Earlier, because it was the difference between the midpoint Cosines that was being found}{The earlier calculation took the Cosines at the two ends of one arc, not at the midpoints of two.}
\Nt{111}{mG12.153}{the principle of multiplication by parts}{\emph{khaṇḍaguṇananyāyena}: Here the difference of two products is found by multiplying the difference by their common factor.}
\Nt{112}{mG12.170}{growth of the Sine differences}{What grows is the difference between one Sine difference and the next. The Sine differences themselves get smaller.}
\Nt{113}{mG12.204}{The number thought of}{\emph{mati}: “A thought”: a number that one is free to choose, so that the next division comes out even.}
\Nt{114}{mG12.226}{the passage from}{He quotes only the beginning and the end. What the passage shows, it seems, is that a sign can point to something in another place or at another time: the Sun in the sky to the shadow on the ground, and its place at noon to the shadow 15\,\Fr{1}{2} nāḍikās away.}
\Nt{115}{mG12.226}{nāḍikās}{\emph{ghaṭikā}: Another word for \emph{nāḍikā}, 24 of our minutes. More about it is at \ToPr{K001}{II\,1}.}
\Nt{116}{mG12.245}{13,751}{Said in words, the last digits first: Unit 1, arrows 5, mountains 7, fires 3, Moon 1.}
\Nt{117}{mG12.250}{224′ 50″ 22‴}{In letters, the last digits first: \emph{śre} 2, \emph{ṣṭhaṃ} 2, \emph{nā} 0, \emph{ma} 5, \emph{va} 4, \emph{ri} 2, \emph{ṣṭhā} 2, \emph{nāṃ} 0.}
\Nt{118}{mG12.250}{448′ 42″ 58‴}{In letters, the last digits first: \emph{hi} 8, \emph{mā} 5, \emph{dri} 2, \emph{ve} 4, \emph{da} 8, \emph{bhā} 4, \emph{va} 4, \emph{naḥ} 0.}
\Nt{119}{mG12.250}{670′ 40″ 16‴}{In letters, the last digits first: \emph{ta} 6, \emph{pa} 1, \emph{no} 0, \emph{bhā} 4, \emph{nu} 0, \emph{sū} 7, \emph{kta} 6, \emph{jño} 0.}
\Nt{120}{mG12.250}{889′ 45″ 15‴}{In letters, the last digits first: \emph{ma} 5, \emph{dhya} 1, \emph{maṃ} 5, \emph{vi} 4, \emph{ddhi} 9, \emph{do} 8, \emph{ha} 8, \emph{nam} 0.}
\Nt{121}{mG12.251}{1,105′ 1″ 39‴}{In letters, the last digits first: \emph{dhi} 9, \emph{gā} 3, \emph{jyo} 1, \emph{nā} 0, \emph{śa} 5, \emph{naṃ} 0, \emph{ka} 1, \emph{ṣṭaṃ} 1.}
\Nt{122}{mG12.251}{1,315′ 34″ 7‴}{In letters, the last digits first: \emph{cha} 7, \emph{nna} 0, \emph{bho} 4, \emph{gā} 3, \emph{śa} 5, \emph{yā} 1, \emph{mbi} 3, \emph{kā} 1.}
\Nt{123}{mG12.251}{1,520′ 28″ 35‴}{In letters, the last digits first: \emph{mṛ} 5, \emph{gā} 3, \emph{hā} 8, \emph{ro} 2, \emph{na} 0, \emph{re} 2, \emph{śo} 5, \emph{yaṃ} 1.}
\Nt{124}{mG12.251}{1,718′ 52″ 24‴}{In letters, the last digits first: \emph{vī} 4, \emph{ro} 2, \emph{ra} 2, \emph{ṇa} 5, \emph{ja} 8, \emph{yo} 1, \emph{tsu} 7, \emph{kaḥ} 1.}
\Nt{125}{mG12.252}{1,909′ 54″ 35‴}{In letters, the last digits first: \emph{mū} 5, \emph{laṃ} 3, \emph{vi} 4, \emph{śu} 5, \emph{ddhaṃ} 9, \emph{nā} 0, \emph{ḷa} 9, \emph{sya} 1.}
\Nt{126}{mG12.252}{2,092′ 46″ 3‴}{In letters, the last digits first: \emph{gā} 3, \emph{ne} 0, \emph{ṣu} 6, \emph{vi} 4, \emph{ra} 2, \emph{ḷā} 9, \emph{na} 0, \emph{rāḥ} 2.}
\Nt{127}{mG12.252}{2,266′ 39″ 50‴}{In letters, the last digits first: \emph{a} 0, \emph{śu} 5, \emph{ddhi} 9, \emph{gu} 3, \emph{ptā} 6, \emph{co} 6, \emph{ra} 2, \emph{śrīḥ} 2.}
\Nt{128}{mG12.252}{2,430′ 51″ 15‴}{In letters, the last digits first: \emph{śa} 5, \emph{ṅku} 1, \emph{ka} 1, \emph{rṇo} 5, \emph{na} 0, \emph{ge} 3, \emph{śva} 4, \emph{raḥ} 2.}
\Nt{129}{mG12.253}{2,584′ 38″ 6‴}{In letters, the last digits first: \emph{ta} 6, \emph{nū} 0, \emph{jo} 8, \emph{ga} 3, \emph{rbha} 4, \emph{jo} 8, \emph{mi} 5, \emph{traṃ} 2.}
\Nt{130}{mG12.253}{2,727′ 20″ 52‴}{In letters, the last digits first: \emph{śrī} 2, \emph{mā} 5, \emph{na} 0, \emph{tra} 2, \emph{su} 7, \emph{khī} 2, \emph{sa} 7, \emph{khe} 2.}
\Nt{131}{mG12.253}{2,858′ 22″ 55‴}{In letters, the last digits first: \emph{śa} 5, \emph{śī} 5, \emph{rā} 2, \emph{trau} 2, \emph{hi} 8, \emph{mā} 5, \emph{hā} 8, \emph{ro} 2.}
\Nt{132}{mG12.253}{2,977′ 10″ 34‴}{In letters, the last digits first: \emph{ve} 4, \emph{ga} 3, \emph{jñaḥ} 0, \emph{pa} 1, \emph{thi} 7, \emph{si} 7, \emph{ndhu} 9, \emph{raḥ} 2.}
\Nt{133}{mG12.254}{3,083′ 13″ 17‴}{In letters, the last digits first: \emph{chā} 7, \emph{yā} 1, \emph{la} 3, \emph{yo} 1, \emph{ga} 3, \emph{jo} 8, \emph{nī} 0, \emph{lo} 3.}
\Nt{134}{mG12.254}{3,176′ 3″ 50‴}{In letters, the last digits first: \emph{ni} 0, \emph{rma} 5, \emph{lo} 3, \emph{nā} 0, \emph{sti} 6, \emph{sa} 7, \emph{tku} 1, \emph{le} 3.}
\Nt{135}{mG12.254}{3,255′ 18″ 22‴}{In letters, the last digits first: \emph{rā} 2, \emph{trau} 2, \emph{da} 8, \emph{rpa} 1, \emph{ṇa} 5, \emph{ma} 5, \emph{bhrā} 2, \emph{ṅgaṃ} 3.}
\Nt{136}{mG12.254}{3,320′ 36″ 30‴}{In letters, the last digits first: \emph{nā} 0, \emph{ga} 3, \emph{stu} 6, \emph{ṅga} 3, \emph{na} 0, \emph{kho} 2, \emph{ba} 3, \emph{lī} 3.}
\Nt{137}{mG12.255}{3,371′ 41″ 29‴}{In letters, the last digits first: \emph{dhī} 9, \emph{ro} 2, \emph{yu} 1, \emph{vā} 4, \emph{ka} 1, \emph{thā} 7, \emph{lo} 3, \emph{laḥ} 3.}
\Nt{138}{mG12.255}{3,408′ 20″ 11‴}{In letters, the last digits first: \emph{pū} 1, \emph{jyo} 1, \emph{nā} 0, \emph{rī} 2, \emph{ja} 8, \emph{nai} 0, \emph{rbha} 4, \emph{gaḥ} 3.}
\Nt{139}{mG12.255}{3,430′ 23″ 11‴}{In letters, the last digits first: \emph{ka} 1, \emph{nyā} 1, \emph{gā} 3, \emph{re} 2, \emph{nā} 0, \emph{ga} 3, \emph{va} 4, \emph{llī} 3.}
\Nt{140}{mG12.255}{3,437′ 44″ 48‴}{In letters, the last digits first: \emph{de} 8, \emph{vo} 4, \emph{vi} 4, \emph{śva} 4, \emph{stha} 7, \emph{lī} 3, \emph{bhṛ} 4, \emph{guḥ} 3.}
\Nt{141}{mG12.256}{great Sines}{\emph{mahājyā}: The full tabular Sine lengths, as distinct from the Sine differences.}
\Nt{142}{mG12.312}{3,438}{In letters, the last digits first: \emph{ja} 8, \emph{le} 3, \emph{va} 4, \emph{laṃ} 3.}
\Nt{143}{mG12.368}{northwest corner}{\emph{vāyukoṇa}, \emph{agnikoṇa}: “The Wind’s corner,” the northwest, and “Fire’s corner,” the southeast (Amara 1.3.178).}
\Nt{144}{mG12.374}{the second chord}{\emph{dvitīyajyā}: In the drawing the whole chord consists of two equal halves, each the length called the second Sine.}
\Nt{145}{mG12.399}{the diameter less the arrow}{The proof takes the radius less the arrow, as he says in \ToPr{G061}{I\,59} and \ToPr{G062}{I\,60}.}
\Nt{146}{mG12.421}{In the figure for the sum}{\emph{yoge}: What the word refers to is not certain. The piece is as long as the Sine of the difference.}
\Nt{147}{mG12.482}{mṛdaṅga drum}{\emph{mṛdaṅga}: A drum with a bulging body and a flat skin at each end.}
\Nt{148}{mG12.585}{by the Sine complementary to the other}{\emph{parasparanijetarābhyāṃ}: Each Sine is multiplied by its partner’s complementary Sine, not its own.}
\Nt{149}{mG12.597}{Mādhava and Bhāskara}{\emph{bhāskara}: The younger Bhāskara. The rule stands in his \emph{Līlāvatī} (\ToPr{G072}{I\,70}).}
\Nt{150}{mG12.606}{the difference of like Sines}{The two Sines are unequal; “unlike” would be right.}
\Nt{151}{mG12.668}{Sines of a circle whose diameter is the square of the previous one}{The radius is squared each time, not the diameter.}
\Nt{152}{mG12.701}{the eastward Sine of 20}{At first this Sine was drawn from south to north. Perhaps an equal one is meant that runs the other way.}
\Nt{153}{mG12.701}{in the quadrant at the Wind’s corner}{\emph{vāyukoṇapadagatā}: The Wind is the master of the northwest (Amara 1.3.178).}
\Nt{154}{mG12.760}{counterpart}{\emph{pratiyoginī}: Here the Sine paired with a given Sine by complementation, not its partner in the operation.}
\Nt{155}{mG12.789}{by the radius}{\emph{vistṛtiguṇa}: “The Sine of the width,” that is, the Radius.}
\Nt{156}{mG12.806}{When the base and upright are to be added}{“Subtracted” must be meant, as the sentence before and the difference of the squares show.}
\Nt{157}{mG12.813}{25}{Said in words: \emph{tattva}, the principles, = 25.}
\Nt{158}{mG12.818}{168}{Said in words, the last digits first: \emph{aṣṭa} = 8; \emph{nṛpa}, kings, = 16.}
\Nt{159}{mG12.818}{336}{Said in words, the last digits first: \emph{ṣaṭ} = 6; \emph{deva}, the gods, = 33.}
\Nt{160}{mG12.818}{527}{Said in words, the last digits first: \emph{bha}, asterisms, = 27; \emph{iṣu}, arrows, = 5.}
\Nt{161}{mG12.836}{1,441,200}{Said in words, the last digits first: \emph{kha}-\emph{dvaya} = two zeros; \emph{dvādaśaka} = 12; \emph{abdhi}, oceans, = 4; \emph{manu} = 14.}
\Nt{162}{mG12.836}{2,882,400}{Said in words, the last digits first: \emph{kha}-\emph{dvaya} = two zeros; \emph{jina} = 24; \emph{ahi}, serpents, = 8; \emph{manu}-\emph{yuk}, a pair of Manus, = 28.}
\Nt{163}{mG12.836}{2,401}{Said in words, the last digits first: \emph{bhū}, earth, = 1; \emph{vyoma}, sky, = 0; \emph{jina} = 24.}
\Nt{164}{mG12.846}{144}{Said in words, the last digits first: \emph{abdhi}, oceans, = 4; \emph{manu} = 14.}
\Nt{165}{mG12.846}{Twice that plus 1 is the sum of the squares}{Twice the product is meant, 1,441,200, not twice the square just named.}
\Nt{166}{mG12.846}{2,882,401}{Said in words, the last digits first: \emph{rūpa}, unit, = 1; \emph{ākāśa}, space, = 0; \emph{jina} = 24; \emph{aṣṭa} = 8; \emph{aṣṭa} = 8; \emph{yama}, the twins, = 2.}
\Nt{167}{mG12.863}{1,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000}{\emph{parārdhadaśaka}: Ten times $10^{17}$, and so the 1 stands in the 19th place.}
\Nt{168}{mG12.897}{Maya}{\emph{maya}: One of the asuras, the rivals of the gods. Near the end of the Kṛta age, the first of the four, says the \emph{Sūryasiddhānta} (1.2 to 7), he won the favor of the Sun by hard discipline, and a man who was a part of the Sun taught him this knowledge.}
\Nt{169}{mG12.949}{half-rectangle}{\emph{ardhāyatacaturaśraṃ}: A right triangle regarded as half of a rectangle cut along its diagonal.}
\Nt{170}{mG12.990}{7}{In Āryabhaṭa’s syllables: \emph{cha} = 7; the ending marks “from”.}
\Nt{171}{mG12.990}{106}{In Āryabhaṭa’s syllables: \emph{sta} combines \emph{s} = 90 and \emph{ta} = 16.}
\Nt{172}{mG12.990}{119}{In Āryabhaṭa’s syllables: \emph{dhā} = 19 and \emph{ha} = 100.}
\Nt{173}{mG12.990}{the Sine difference for the pair of arc intervals, the eighth and ninth}{The difference of the two arrows is meant. The Sine difference belongs to intervals 16 and 17, as the next sentence says.}
\Nt{174}{mG12.1000}{225 plus 224}{In Āryabhaṭa’s syllables: \emph{ma} = 25, \emph{bha} = 24, and \emph{khi} = 200 in both numbers.}
\Nt{175}{mG12.1030}{one of which is the arrow difference}{The difference of the two arrows is the base of the triangle on the chord.}
\Nt{176}{mG12.1036}{the eccentric circle}{\emph{pratimaṇḍala}, \emph{uccanīcavṛtta}: The circles on which the planets go around, the eccentric circle and the circle of high and low, are explained in the chapter on the reckoning of time (\ToPr{K031}{II\,31} to \ToPr{K032}{II\,32}).}
\Nt{177}{mG12.1066}{the base that runs south–north}{One expects “east–west”: in the second circle the base runs so, as he says at \ToPr{G084}{I\,82} and \ToPr{G085}{I\,83}.}
\Nt{178}{mG12.1066}{in the northeast quarter}{\emph{īśapādasthā}: Īśa, “the ruler,” who is Śiva, is the master of the northeast (Amara 1.3.179).}
\Nt{179}{mG12.1073}{the base segment}{\emph{bhujākhaṇḍa}: Here the short side of the triangle on the full chord, that is, the difference of two arrows. Earlier the word stands for the difference of two base Sines.}
\Nt{180}{mG12.1077}{prastha}{\emph{prastha}: A measure for grain.}
\Nt{181}{mG12.1077}{kuḍuba}{\emph{kuḍuba}: A smaller measure of capacity, traditionally a quarter of a prastha.}
\Nt{182}{mG12.1077}{khārī}{\emph{khārī}: A large measure of capacity containing many prasthas.}
\Nt{183}{mG12.1100}{So multiply by 4}{He does not say which Sine he is looking for. The first Sine must go into it 4 times.}
\Nt{184}{mG12.1114}{222}{In Āryabhaṭa’s syllables: \emph{pha} = 22 and \emph{khi} = 200.}
\Nt{185}{mG12.1127}{reasoning}{\emph{tarka}: “Reasoning is not counted among the means of knowledge, nor is it one more of them. It supports the means of knowledge,” says Vātsyāyana on the \emph{Nyāyasūtra} (1.1.1). The means of knowledge are ways to come to know something: seeing, inference, the word of somebody who can be relied on.}
\Nt{186}{mG12.1142}{in the Vasantatilakā meter}{\emph{vasantatilakena}: A Sanskrit meter with 14 syllables in each quarter.}
\Nt{187}{mG12.1181}{is to be subtracted from the first Sine}{From the square of the first Sine, as at \ToPr{G091}{I\,87}.}
\Nt{188}{mG12.1181}{the result obtained in this way}{This holds of the first Sine after it has been cut down, not of the perpendicular that was just found.}
\Nt{189}{mG12.1190}{the Cosine of the second Sine}{The Cosine of the first Sine is meant, as at \ToPr{G091}{I\,87}.}
\NtHead{pG13}{Mathematics, verse 13}{Circle, triangle, quadrilateral, level, and plumb line}
\Nt{190}{mG13.10}{irregular quadrilateral}{\emph{viṣamacaturaśra}: Here the opposite sides are equal but the angles are not right angles. At \ToPr{G039}{I\,39} such a figure still goes by the name of its sides.}
\Nt{191}{mG13.30}{depending on what you take as a reference}{\emph{upādhibhiḥ}: By conditions that come from outside. What divides “across” into east, south, and the rest is the turning of the lights in the sky, as he explains below.}
\Nt{192}{mG13.30}{the egg of the world}{\emph{jagadaṇḍa}: The world is closed like an egg. “It became an egg of gold, bright as the Sun, and in it Brahmā himself was born,” say the \emph{Laws of Manu} (1.9), and so it is also called the egg of Brahmā. “How then is he born, if he is self-existent?” asks Medhātithi at this verse. Kullūka answers: “The highest self itself came to light there in the form of the golden embryo.”}
\Nt{193}{mG13.47}{at Meru}{\emph{merau}: The mountain of the gods, at the north pole (\ToPr{L025}{III\,25}).}
\Nt{194}{mG13.47}{comes out on the other side}{\emph{vinirgata}: Meru runs through the middle of the globe and comes out on both sides, says the \emph{Sūryasiddhānta} (12.34).}
\Nt{195}{mG13.61}{the power that holds}{\emph{dhāraṇātmikā śaktiḥ}: “But how can the globe of the Earth stay there,” asks Raṅganātha at this verse, “since a thing without support cannot stay in the sky?” It bears this power, he answers, and this power is to stand without support.}
\Nt{196}{mG13.70}{kadamba}{\emph{kadamba}: A tree with round flower heads. The small flowers stand out from the middle on every side, like pins from a pincushion.}
\Nt{197}{mG13.71}{In Bhīmasena’s speech in the Haravāda discussion}{Bhīmasena and Arjuna are two of the five brothers of the \emph{Mahābhārata}, which is said to be Vyāsa’s work. We have not found such a speech of Bhīmasena there, and we do not know what the Haravāda is. But Arjuna says to his eldest brother (12.15.26): “There are creatures born so small that only reasoning tells us of them. Even the falling of an eyelash would break their bodies.”}
\NtHead{pG15}{Mathematics, verse 15}{The shadow in lamplight}
\Nt{198}{mG15.7}{great gnomon}{\emph{mahāśaṅku}: The vertical side of the large astronomical figure, not the physical gnomon.}
\NtHead{pG16}{Mathematics, verse 16}{Two shadows, and the square of the hypotenuse}
\Nt{199}{mG16.18}{a fifth quantity}{With the hypotenuse, which is drawn already, there are six, as at \ToPr{G097}{I\,93}.}
\Nt{200}{mG16.45}{equal to the sum of the squares of the shorter shadow and the gnomon}{The square root of this sum is meant.}
\Nt{201}{mG16.78}{the one beginning “If a thing of a given kind.”}{\emph{yo yathā niyataḥ}: The verse is by Pārthasārathi Miśra, a teacher of Mīmāṃsā. It stands whole at \ToPr{G054}{I\,54}.}
\Nt{202}{mG16.118}{The ends of the lines will meet}{They meet only if the upright is at least as long as the base.}
\Nt{203}{mG16.177}{Use a fish between the two points}{\emph{matsya}: Draw two equal circles, one around each point. Where they overlap they make the shape of a fish. The line from its mouth to its tail stands at right angles to the line between the points, in the middle (\ToPr{K037}{II\,37}).}
\Nt{204}{mG16.181}{it has five sides}{Counted along its edge it has six.}
\Nt{205}{mG16.197}{not too narrow}{\emph{nāvyāptiḥ … nāpyativyāptiḥ}: “Too narrow is what leaves out a part of the thing meant, as when one says that cows are brown. Too wide is what takes in something else, as when one says that they have horns” (Annambhaṭṭa, \emph{Dīpikā} on the \emph{Tarkasaṅgraha}).}
\Nt{206}{mG16.219}{half the side of the quadrilateral,}{This word does not stand in the rules for areas. He must be thinking of “half the side,” by which a triangle is turned into a rectangle (\ToPr{G027}{I\,27}).}
\NtHead{pG17}{Mathematics, verse 17}{The arrows of a circle}
\Nt{207}{mG17.9}{the product of the arrows of the two arcs}{\emph{śarasaṃvarga}: A chord cuts the circle into two arcs, a small one and a large one, and cuts the diameter that crosses it in the middle into two arrows, a short one and a long one.}
\Nt{208}{mG17.20}{the arrow square}{Short for the square of the arrow, as “Sine square” is short for the square of the Sine.}
\Nt{209}{mG17.44}{the mean planet}{\emph{madhyama}: The planet as it would stand if it always moved at the same pace. The “true” planet is the one that one sees.}
\Nt{210}{mG17.50}{is its height}{He calls the chord itself a height, though he has just told it apart from the height straight up.}
\Nt{211}{mG17.72}{the square of each full chord}{The two quarters give the square of the Sine of the halved arc, not of its full chord.}
\Nt{212}{mG17.86}{by half the diameter}{The divisor is the whole diameter.}
\Nt{213}{mG17.86}{The excess comes from dividing by the diameter}{He says it briefly. What the arrow has over a quarter of the arrow before is the square of the new arrow divided by the diameter.}
\Nt{214}{mG17.95}{1,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000,\allowbreak{}000}{\emph{parārdhadaśakatvam}: A parārdha is $10^{17}$, the 18th decimal place counting the units as the first. The larger arrow is ten of these.}
\Nt{215}{mG17.161}{not merely because the shortfall keeps getting exceedingly small}{\emph{na kevalam}: K. Ramasubramanian and M. D. Srinivas translate the sentence differently (“Development of Calculus in India,” 2010, p. 39 of the version online): because the process never ends and a very small difference remains, the sum cannot simply be taken to be a third. The conclusion is the same in both: with the whole endless row of parts taken together, the third is filled.}
\Nt{216}{mG17.180}{the result of the multiplying and squaring}{\emph{guṇavargajaṃ phalam}: The power obtained by recording halving and subtraction steps and reversing them as squarings and multiplications.}
\Nt{217}{mG17.196}{that we say “less 1.”}{It is not clear which “less 1” he means, that of the denominator, or the 1 that has to be taken away when the series comes to an end.}
\Nt{218}{mG17.257}{multiplying by a large square}{\emph{mahāvargaguṇana}: Before one takes a root, one multiplies the number by a large square, such as 1,000,000, and afterward divides the root by 1,000. That gives three more places.}
\Nt{219}{mG17.276}{fourth power}{\emph{vargavarga}: Literally, the square of the square.}
\Nt{220}{mG17.283}{the dividend}{A divisor is meant, not a dividend.}
\Nt{221}{mG17.283}{by the square of the Sine and the arc}{By their sum, as the sentence before says.}
\Nt{222}{mG17.313}{that is a little larger than the cube}{What is a little larger than the cube is the numerator of the rule that follows, $n(n+1)(n+2)$. The sum is a sixth of it.}
\Nt{223}{mG17.328}{210}{In Āryabhaṭa’s syllables: ñ(a) = 10; kh(\emph{i}) = 200.}
\Nt{224}{mG17.328}{215}{In Āryabhaṭa’s syllables: ṇ(\emph{ā}) = 15; kh(\emph{i}) = 200.}
\Nt{225}{mG17.328}{205}{In Āryabhaṭa’s syllables: ṅ(a) = 5; kh(\emph{i}) = 200.}
\Nt{226}{mG17.328}{22}{In Āryabhaṭa’s syllables: ph(a) = 22.}
\Nt{227}{mG17.328}{7}{In Āryabhaṭa’s syllables: ch(a) = 7.}
\Nt{228}{mG17.335}{44 thirds}{In letters, the last digits first: \emph{vi} = 4; \emph{dvāṃ} = 4. The digits are read in reverse order and grouped into minutes, seconds, and thirds.}
\Nt{229}{mG17.335}{33 seconds and 6 thirds}{In letters, the last digits first: \emph{tu} = 6; \emph{nna} = 0; \emph{ba} = 3; \emph{laḥ} = 3.}
\Nt{230}{mG17.335}{41 thirds}{In letters, the last digits first: \emph{ka} 1, \emph{vī} 4, \emph{śa} 5, \emph{ni} 0, \emph{ca} 6, \emph{yaḥ} 1.}
\Nt{231}{mG17.335}{273 minutes, 57 seconds, and 47 thirds}{In letters, the last digits first: \emph{sa} = 7; \emph{rvā} = 4; \emph{rtha} = 7; \emph{śī} = 5; \emph{la} = 3; \emph{sthi} = 7; \emph{ro} = 2.}
\Nt{232}{mG17.335}{2,220 minutes, 39 seconds, and 40 thirds}{In letters, the last digits first: \emph{ni} = 0; \emph{rvi} = 4; \emph{ddhā} = 9; \emph{ṅga} = 3; \emph{na} = 0; \emph{re} = 2; \emph{ndra} = 2; \emph{ruṅ} = 2.}
\Nt{233}{mG17.344}{take the sum or difference of the products}{It still has to be divided by the Radius.}
\Nt{234}{mG17.344}{a wealthy Kauṣītaki named Nārāyaṇa}{\emph{āḍhya}: “The rich one,” a title of eight great houses of the Nambudiris, the Brahmins of Kerala. The Kauṣītakis are a school of the \emph{Ṛgveda}. Nīlakaṇṭha also calls this man Netranārāyaṇa (\ToPr{K063}{II\,63}). From here to \ToPr{G159}{I\,155} it is his commentary.}
\Nt{235}{mG17.373}{the ratio of base to upright}{\emph{bhujākoṭyorvibhāgaḥ}: How much of the upright the base makes up.}
\Nt{236}{mG17.431}{inner hypotenuse}{\emph{avāntarakarṇa}: A line inside the figure that serves as the hypotenuse of a smaller right triangle.}
\Nt{237}{mG17.454}{Draw those two lines}{Something is lost here in both manuscripts: the end of what is said on verse 16, and the beginning of the proof that follows. The text goes on in the middle of a drawing, squares of 5, 20, and 100 inside one square of 125.}
\Nt{238}{mG17.457}{northeast corner}{\emph{īśakoṇa}, \emph{nirṛtikoṇa}: Īśa, “the ruler,” who is Śiva, is the master of the northeast, and Nirṛti of the southwest (Amara 1.3.178 to 179).}
\Nt{239}{mG17.510}{multiplied by the whole multiplier and doubled}{Once, not twice: the next sentence accounts for the other copies of the cross products.}
\Nt{240}{mG17.541}{with lac or the like}{\emph{lākṣā}: Lac, a red resin that insects make. Here it serves as glue.}
\Nt{241}{mG17.549}{For they were cut along the diagonals}{Some words are lost here.}
\NtHead{pG18}{Mathematics, verse 18}{Two circles that overlap}
\Nt{242}{mG18.1}{arrows at the crossing}{\emph{sampātaśarayoḥ}: The two sagittas, one from the common chord to the middle of each arc.}
\Nt{243}{mG18.1}{the bite}{\emph{grāsa}: “A mouthful”: how far one disk goes into the other. It is the word for eclipses, in which Rāhu has the Sun or the Moon in his mouth (\ToPr{L004}{III\,4}).}
\Nt{244}{mG18.9}{chord at the crossing}{\emph{sampātajīvā}: The full chord common to the two circles, not a tabular Sine.}
\Nt{245}{mG18.24}{in exactly the same ratio as the arrows}{\emph{śarasamānayogakṣemāveva}: The comparison is smaller to larger within each pair; the smaller circle has the longer arrow.}
\Nt{246}{mG18.53}{diameters less the bite}{\emph{grāsonavyāsau}: The same bite, the sum of both arrows, is subtracted from each diameter.}
\Nt{247}{mG18.125}{how much is seized}{\emph{grasta}: “Swallowed,” that is, eclipsed. The one that covers is said to seize the other.}
\Nt{248}{mG18.201}{both equal to half the ground}{The base is half the ground, but the upright is the perpendicular, as at \ToPr{G135}{I\,131} and \ToPr{G135}{I\,131}.}
\Nt{249}{mG18.225}{a minute on the Moon’s orbit}{\emph{candrakakṣyāgatāḥ kalā}: The minutes are compared as lengths at the respective orbits, not as angles.}
\Nt{250}{mG18.231}{could be used to find these quantities}{After this something is lost in the manuscripts: the end of the commentary on verse 18, verse 19, and the beginning of its commentary. The editor put in the verse.}
\NtHead{pG19}{Mathematics, verse 19}{The sum of a series}
\Nt{251}{mG19.2}{is the sum you want}{The beginning of the sentence is lost.}
\Nt{252}{mG19.60}{count the second and third terms and half a term, and multiply that count by the common difference to get its value}{This is the part that comes from the increments alone, 10. With the first term, 2, the middle value is 12, as at \ToPr{G138}{I\,134}.}
\NtHead{pG20}{Mathematics, verse 20}{The number of terms}
\Nt{253}{mG20.38}{So either way}{He names two of the three cases here. The third, in which the product is larger, stands at \ToPr{G140}{I\,136}.}
\NtHead{pG21}{Mathematics, verse 21}{The pile}
\Nt{254}{mG21.3}{pile}{\emph{upacitiḥ}: The terms piled together as a series figure, distinct from the pile of partial sums defined in \ToPr{G142}{I\,138}.}
\NtHead{pG22}{Mathematics, verse 22}{The piles of squares and of cubes}
\Nt{255}{mG22.3}{the square of the sum of the terms}{\emph{saṅkalitavargaḥ}: What is squared here is 1 + 2 + … + n, not the pile of partial sums in G21.}
\NtHead{pG23}{Mathematics, verse 23}{A product from squares}
\Nt{256}{mG23.2}{sum}{\emph{samparka}: Āryabhaṭa’s word for the sum. Nārāyaṇa explains it with the common word, \emph{yoga}.}
\NtHead{pG24}{Mathematics, verse 24}{Two factors from their product and their difference}
\Nt{257}{mG24.31}{plus the difference}{The square of the difference is meant, as in \ToPr{G154}{I\,150}.}
\NtHead{pG25}{Mathematics, verse 25}{Interest on interest}
\Nt{258}{mG25.2}{together with the interest on this interest}{\emph{saphalam}: Literally “with its fruit”: the original interest lent out again, together with what it earns.}
\Nt{259}{mG25.3}{paṇa}{\emph{paṇa}: A coin.}
\Nt{260}{mG25.72}{second interest}{\emph{praphala}: The verse’s name for the interest earned by lending out the interest on the capital.}
\NtHead{pG26}{Mathematics, verse 26}{The rule of three}
\Nt{261}{mG26.3}{576}{In letters, the last digits first: \emph{ta} 6, \emph{tsa} 7, \emph{ma} 5.}
\Nt{262}{mG26.3}{210,389}{In letters, the last digits first: \emph{dhī} 9, \emph{ja} 8, \emph{ga} 3, \emph{nnū} 0, \emph{pu} 1, \emph{ra} 2.}
\Nt{263}{mG26.43}{inverse rule of three}{\emph{vyastatrairāśika}: The rule for inverse proportion, in which the product of the wish and its fruit stays constant.}
\Nt{264}{mG26.64}{either proof can be applied in either case}{Here Nārāyaṇa’s commentary ends.}
\Nt{265}{mG26.69}{All this I had a wealthy man of the Kauṣītakis write}{\emph{kāritam}: The man is Nārāyaṇa (\ToPr{G117}{I\,113}). K. V. Sarma takes it that he prompted Nīlakaṇṭha to write. But the reasons were explained to him, verses 15 to 17 are explained twice in this book, once by each of the two, and after his death Nīlakaṇṭha “began” himself.}
\Nt{266}{mG26.69}{My younger brother Śaṅkara}{He is not the philosopher Śaṅkara, whom these notes quote and who lived some seven hundred years earlier.}
\NtHead{pG27}{Mathematics, verse 27}{Fractions}
\Nt{267}{mG27.22}{subordinate}{\emph{śeṣatvam}: The denominator serves the numerator by specifying what kind of part it counts.}
\Nt{268}{mG27.28}{kind}{\emph{varṇa}: Here a kind of parts, such as fifths or sevenths. The word also means “letter.”}
\Nt{269}{mG27.34}{parṇa}{\emph{luptarepheṇa parṇaśabdena}: The local form described here is paṇa, without the r of parṇa.}
\NtHead{pG28}{Mathematics, verse 28}{Working backward}
\Nt{270}{mG28.4}{in Mīmāṃsā}{\emph{mīmāṃsāyām}: The inquiry into what the sentences of the Veda tell people to do, and why they can be relied on.}
\Nt{271}{mG28.4}{Kumārila’s Vārttika}{\emph{vārttika}: A book that takes an older commentary further. This one takes up Śabara’s commentary on Mīmāṃsā.}
\Nt{272}{mG28.4}{the lunar days and asterisms}{\emph{tithi}, \emph{nakṣatra}: A lunar day is the time in which the Moon moves 12 degrees farther from the Sun; 30 of them are a month. The asterisms are 27 groups of stars along the Moon’s path, and also the 27 equal parts of the path that are named after them.}
\Nt{273}{mG28.17}{disappearances in the Sun’s glare}{\emph{mauḍhye}: Loss of a planet’s visibility near the Sun, distinct from an eclipse.}
\NtHead{pG29}{Mathematics, verse 29}{Sums with one part missing}
\Nt{274}{mG29.3}{the total divided by the number of terms less 1}{“The total” is here the sum of the sums that are given, not the total one is looking for (\ToPr{G163}{I\,159}).}
\NtHead{pG30}{Mathematics, verse 30}{Beads and coins}
\Nt{275}{mG30.1}{niṣka}{\emph{niṣka}: A gold coin, here the larger of the two kinds of money.}
\Nt{276}{mG30.6}{bead}{\emph{gulikā}: In the verse the things whose worth one does not know are beads. The commentary takes two kinds of money.}
\NtHead{pG31}{Mathematics, verse 31}{When two bodies meet}
\Nt{277}{mG31.1}{speed}{\emph{javaḥ}: Speed along the orbit, as distinct from angular motion in minutes; compare \ToPr{K019}{II\,19}.}
\Nt{278}{mG31.9}{the \emph{Mānasa}}{\emph{mānasa}: The \emph{Laghumānasa} of Muñjāla, a small handbook of the year 932.}
\NtHead{pG32}{Mathematics, verses 32–33}{The grinding}
\Nt{279}{mG32.1}{the grinding}{\emph{kuṭṭākāra}: A way to find whole numbers that fit given remainders. The numbers are ground small by dividing them by each other in turn. H. T. Colebrooke called it the pulverizer in 1817, and that name is still common.}
\Nt{280}{mG32.8}{11}{Said in words: Īśa stands for the 11 Rudras.}
\Nt{281}{mG32.8}{8}{Said in words: The Vasus are a group of eight.}
\Nt{282}{mG32.28}{the creeper}{\emph{vallī}: The column of quotients, written one below the other, like a climbing plant that hangs down.}
\Nt{283}{mG32.43}{14}{Said in words: There are 14 Manus in a day of Brahmā.}
\Nt{284}{mG32.50}{grinding with remainders}{\emph{sāgrakuṭṭākāra}: The problem gives two divisors and their respective remainders.}
\Nt{285}{mG32.54}{grinding without remainders}{\emph{niragrakuṭṭākāra}: The multiplied dividend is made exactly divisible by adding or subtracting the stated amount.}
\Nt{286}{mG32.74}{shortfall}{\emph{gantavyaśeṣaḥ}: What is still to go before the next multiple of the divisor is reached.}
\Nt{287}{mG32.74}{excess}{\emph{gataśeṣaḥ}: What has already gone past the last multiple of the divisor.}
\Nt{288}{mG32.93}{less}{For subtraction the multiple of the dividend has to be greater; compare \ToPr{G168}{I\,164}.}
\Nt{289}{mG32.121}{So do 30,000, and again 40,000}{\emph{ayuta}: Ten thousand. The word is carried over from before. He could also mean plain 4, 6, 8, and 9.}
\Nt{290}{mG32.125}{1,\allowbreak{}577,\allowbreak{}917,\allowbreak{}500}{Said in words, the last digits first: Sky 0, void 0, Kāma’s arrows 5, mountains 7, Moon 1, bodily openings 9, mountains 7, mountains 7, arrows 5, Moon 1.}
\Nt{291}{mG32.126}{3,449}{Said in words, the last digits first: Nine 9, oceans 4, Vedas 4, fires 3.}
\Nt{292}{mG32.126}{210,389}{Said in words, the last digits first: Nine 9, eight 8, fires 3, sky 0, unit 1, pair 2.}
\Nt{293}{mG32.126}{7,500}{Said in words, the last digits first: Sky 0, space 0, Kāma’s arrows 5, mountains 7.}
\Nt{294}{mG32.181}{Only a number greater than the divisor is not to be specified.}{A remainder equal to the divisor is excluded too: \ToPr{G172}{I\,168}, \ToPr{G174}{I\,170}.}
\Nt{295}{mG32.186}{576}{Said in words, the last digits first: \emph{ṣaṭ} 6, \emph{sapta} 7, \emph{pañca} 5.}
\Nt{296}{mG32.186}{that period is called a cycle}{\emph{yuga}: “That in which the planets are joined,” says Bhāskara, who wrote in 629: the time after which a planet is back at the same place, at the same sunrise of the year. Nīlakaṇṭha says the same at \ToPr{K007}{II\,7}.}
\Nt{297}{mG32.192}{210,389}{In letters, the last digits first: \emph{dhī} 9, \emph{ja} 8, \emph{ga} 3, \emph{nnū} 0, \emph{pu} 1, \emph{ra} 2.}
\Nt{298}{mG32.204}{just as in laying out a table}{\emph{prastāra}: “Spreading out”: a table in which all the cases stand one below the other, as in the science of meters.}
\Nt{299}{mG32.219}{149}{Said in words, the last digits first: \emph{nava} gives 9 units; the 14 Manus give 14 tens.}
\Nt{300}{mG32.219}{365}{Said in words, the last digits first: Five 5, six 6, fires 3.}
\Nt{301}{mG32.227}{427}{In words, the last digits first: \emph{bha}, the asterisms, 27; \emph{veda}, the Vedas, 4. And 576 less 149 is 427.}
\Nt{302}{mG32.233}{730}{Said in words: Thirty in the last two places, and the seven musical notes for the hundreds.}
\Nt{303}{mG32.233}{298}{Said in words, the last digits first: \emph{nava} gives 9 units, Manu 14 tens, and \emph{yuga} makes a pair of the resulting 149.}
\Nt{304}{mG32.233}{278}{Said in words, the last digits first: \emph{aṣṭa} 8; \emph{bha}, the asterisms, 27.}
\Nt{305}{mG32.233}{731}{Said in words, the last digits first: Unit 1, fires 3, musical notes 7.}
\Nt{306}{mG32.250}{the slow apogees}{\emph{mandocca}: An apogee is the place where a planet is farthest from us. The “slow” one hardly moves, and the first correction of the planet is reckoned from it. The second correction is reckoned from the “fast” one (\ToPr{K003}{II\,3}).}
\Nt{307}{mG32.257}{watch}{\emph{yāma}: A traditional division of the day or night.}
\Nt{308}{mG32.263}{the fixed grinding}{\emph{sthirakuṭṭākāra}: The calculation is done once for a unit remainder and its results are kept for reuse.}
\Nt{309}{mG32.266}{94,602}{Said in words, the last digits first: \emph{dasra}, the Aśvins, 2; \emph{kha}, the sky, 0; \emph{aṅga}, the limbs, 6; \emph{abdhi}, the oceans, 4; \emph{randhra}, the openings of the body, 9.}
\Nt{310}{mG32.266}{259}{Said in words, the last digits first: \emph{randhra}, openings, 9; \emph{iṣu}, arrows, 5; \emph{netra}, eyes, 2.}
\Nt{311}{mG32.267}{149}{Said in words, the last digits first: \emph{nava}, 9; \emph{manu}, the Manus, 14.}
\Nt{312}{mG32.267}{129}{Said in words, the last digits first: \emph{nava}, 9; \emph{arka}, the forms of the Sun, 12.}
\Nt{313}{mG32.272}{576}{Said in words, the last digits first: \emph{ṣaṭ}, 6; \emph{sapta}, 7; \emph{pañca}, 5.}
\Nt{314}{mG32.281}{trim off}{\emph{takṣaṇa}: “Planing down”: taking the divisor away as many times as it will go.}
\Nt{315}{mG32.306}{the multiplier is the divisor itself}{The divisor is the smallest such multiplier; multiples of it leave no remainder either.}
\Nt{316}{mG32.366}{the remainder still to go}{At \ToPr{G180}{I\,176} he has shown this of an elapsed remainder.}
\Nt{317}{mG32.389}{The sum of these products is the multiplier we are looking for here.}{The number thought of itself is still missing in this sum. In the finished calculation it is added: \ToPr{G182}{I\,178}.}
\Nt{318}{mG32.417}{129 is left}{149 is left: twice 129 less 109. The same slip comes again two sentences later.}
\Nt{319}{mG32.417}{109}{Said in words, the last digits first: \emph{nava}, 9; \emph{āśā}, directions, 10.}
\Nt{320}{mG32.441}{grinding without remainders}{\emph{niragrakuṭṭākāra}: One stops here at the multiplier. The last step, which gives the number with the two remainders, is not needed.}
\Nt{321}{mG32.446}{Its denominator then takes the place of the dividend}{What “its” and “those” stand for is not certain here.}
\Nt{322}{mG32.447}{for Śaṅkara}{\emph{śaṅkarāya}: Our print has \emph{śaṅkarādyanirmite}, “not made by Śaṅkara and the others.” We follow K. V. Sarma, who reads \emph{śaṅkarāya nirmite}, “made for Śaṅkara.” He is Nīlakaṇṭha’s younger brother, to whom the book is given at its end (\ToPr{L164}{III\,164}).}
\Nt{323}{mG32.447}{the village of Śrīkuṇḍa}{\emph{śrīkuṇḍagrāma}: The Sanskrit name of Trikkandiyur, near Tirur.}
\Nt{324}{mG32.447}{of the line of Garga}{\emph{gotra}: The families of the Brahmins trace themselves back to seers of the Veda. His seer was Garga.}
\Nt{325}{mG32.447}{followed Āśvalāyana}{\emph{āśvalāyana}: His family carried out its rites by the rules of Āśvalāyana, who belongs to the \emph{Ṛgveda}.}
\Nt{326}{mG32.447}{a Bhāṭṭa}{\emph{bhāṭṭa}: One who follows Bhaṭṭa, that is, Kumārila, the great teacher of Mīmāṃsā. Nīlakaṇṭha quotes Kumārila at \ToPr{L161}{III\,161}.}
\Nt{327}{mG32.447}{the house of Kelallur}{\emph{keralasadgrāma}: The name of his house, put into Sanskrit.}
\Nt{328}{mG32.447}{Parameśvara, the god of Śvetāraṇya}{\emph{śvetāraṇyanāthaparameśvara}: “The highest ruler,” Śiva, in the temple of Triprangode near his village, says K. V. Sarma. The Parameśvara named further on is the astronomer.}
\Nt{329}{mG32.447}{his mother’s brother was called Jātavedas too}{\emph{jātavedomātula}: So K. V. Sarma. The word can also mean “the mother’s brother of Jātavedas,” as the two before it mean “the son of” and “the elder brother of.”}
\Nt{330}{mG32.447}{the science of Vedānta}{\emph{vedānta}: “The end of the Veda”: the Upaniṣads, and the inquiry into brahman that starts from them.}
\NtHead{pK01}{The Reckoning of Time, verses 1–2}{The parts of time and of the circle}
\Nt{331}{mK01.9}{the mantras}{\emph{mantra}: A verse or sentence of the Veda that is spoken while a rite is carried out. “From thinking,” says Yāska of the word.}
\Nt{332}{mK01.9}{the words of praise}{\emph{arthavāda}: Sentences of the Veda that do not tell what is to be done but praise it.}
\Nt{333}{mK01.9}{the accounts of what happened}{\emph{itihāsa}: “So it was.” What happened long ago, and the books that tell it, above all the \emph{Mahābhārata}.}
\Nt{334}{mK01.11}{60 nāḍikās}{\emph{nāḍikā}, \emph{vināḍikā}: 24 of our minutes, and 24 of our seconds. The \emph{Viṣṇupurāṇa} (6.3) tells how a nāḍikā was measured: with water running through a hole made by a golden pin. The book also calls it \emph{ghaṭikā}, “little pot.” Here it always has the first name.}
\Nt{335}{mK01.12}{heavy syllables}{\emph{gurvakṣara}: A long syllable, read aloud at a normal pace. It lasts \Fr{2}{5} of our seconds.}
\Nt{336}{mK01.12}{breaths}{\emph{prāṇa}: A breath counts four of our seconds. A day and night has 21,600 breaths, as a circle has 21,600 minutes.}
\NtHead{pK02}{The Reckoning of Time, verse 3}{Meetings and vyatīpātas}
\Nt{337}{mK02.11}{yogas beginning with Viṣkambha}{\emph{viṣkambhādiyoga}: Yoga is adding together. The places of Sun and Moon are added, and the circle is divided into 27 parts, each with a name; Viṣkambha is the first.}
\Nt{338}{mK02.12}{vyatīpāta}{\emph{vyatīpāta}: A moment when the places of Sun and Moon add up to half a circle or to a whole one, and a third moment, all explained below. The word names all three, and also, alone, the first of them. “They are to be avoided in all undertakings,” says the \emph{Sūryasiddhānta} (11.22).}
\Nt{339}{mK02.13}{the Serpent’s Head}{\emph{sārpamastaka}: The moment when the sum has come to the end of the 17th asterism, 226° 40′ (\ToPr{K003}{II\,3}).}
\Nt{340}{mK02.21}{Maitra}{\emph{maitra}: “Mitra’s,” the 17th asterism, Anurādhā, at the head of the Scorpion. Varāhamihira names the master of each asterism (\emph{Bṛhatsaṃhitā} 97.4 to 5); of this one it is Mitra.}
\Nt{341}{mK02.23}{gaṇḍānta}{\emph{gaṇḍānta}: The three places where an asterism and a sign of the zodiac end together: after the 9th, the 18th, and the 27th asterism, Āśleṣā, Jyeṣṭhā, and Revatī. They too are to be avoided, says the same verse.}
\NtHead{pK03}{The Reckoning of Time, verse 4}{High and low, and the years of Jupiter}
\Nt{342}{mK03.5}{its fast apogee}{\emph{śīghrocca}: From it the second correction of a planet is reckoned, the one that comes, as we say today, from the motion of the Earth around the Sun. For Mars, Jupiter, and Saturn it is the mean Sun. For Mercury and Venus it goes around as fast as the planet itself goes around the Sun. The Sun and the Moon have none.}
\Nt{343}{mK03.17}{begin with Āśvayuja}{\emph{āśvayuja}: The month of September and October. The twelve years of Jupiter are named after the twelve months.}
\NtHead{pK04}{The Reckoning of Time, verse 5}{Years, months, and days}
\Nt{344}{mK04.2}{the turns of the stars}{\emph{bhāvartāḥ}: K. S. Shukla and K. V. Sarma (1976, p. 91) print \emph{kvāvartāḥ}, “the turns of the Earth,” a reading that Bhāskara I and Raghunātharāja mention, and hold it to be Āryabhaṭa’s own word. Nīlakaṇṭha says below that the number is the same (\ToPr{K005}{II\,5}).}
\Nt{345}{mK04.3}{Laṅkā}{\emph{laṅkā}: In the \emph{Rāmāyaṇa} the island city of Rāvaṇa, the king of the rākṣasas. For the astronomers it is a place on the equator, due south of Ujjayinī, today’s Ujjain, and the time is reckoned from there (\ToPr{L028}{III\,28}). The island that is called Sri Lanka today lies farther north.}
\Nt{346}{mK04.15}{4,320,000}{In Āryabhaṭa’s syllables: \emph{khyu} = 320,000; \emph{ghṛ} = 4,000,000.}
\Nt{347}{mK04.15}{57,753,336}{In Āryabhaṭa’s syllables: \emph{ca} = 6; \emph{ya} = 30; \emph{gi} = 300; \emph{yi} = 3,000; \emph{ṅu} = 50,000; \emph{śu} = 700,000; \emph{chlṛ} = 57,000,000.}
\Nt{348}{mK04.15}{1,\allowbreak{}582,\allowbreak{}237,\allowbreak{}500}{In Āryabhaṭa’s syllables: \emph{ṅi} = 500; \emph{śi} = 7,000; \emph{bu} = 230,000; \emph{ṇḷ} = 1,\allowbreak{}500,\allowbreak{}000,\allowbreak{}000; \emph{khṣṛ} = 82,000,000. The printed \emph{ṇlṛ} is read here with the vowel \emph{ḷ}.}
\Nt{349}{mK04.20}{to tell what will come to be and what will not for people}{\emph{bhāvābhāvāya lokānām}: “So that one may know their rise and decline,” says Parameśvara on this verse in the \emph{Sūryasiddhānta} (7.24). Raṅganātha: the good and the bad that comes to them.}
\Nt{350}{mK04.21}{by extension}{\emph{lakṣaṇā}: When a word is used for something that goes with what it means, as when one says “the village on the Ganges” and means the village on its bank.}
\Nt{351}{mK04.25}{through Pūṣan’s asterism}{\emph{pauṣṇāntānām}: Revatī, the last of the 27. Its master is Pūṣan (\emph{Bṛhatsaṃhitā} 97.5).}
\Nt{352}{mK04.33}{the ancestors and Soma}{\emph{indrāgnī … agnīṣomau … pitṛsomakau}: Offerings are made to them in these pairs, and so the offerings tell how far the month has gone. Indra is the king of the gods, Agni the fire, and Soma here the Moon. The ancestors live on the Moon (\ToPr{K007}{II\,7}).}
\Nt{353}{mK04.38}{a passage of Jupiter through a sign}{\emph{bṛhaspaticāraḥ}: In the Jupiter reckoning discussed here, a revolution gives 12 years, one for each sign.}
\NtHead{pK05}{The Reckoning of Time, verse 6}{Intercalary months and omitted days}
\Nt{354}{mK05.3}{the Moon’s revolutions in a day of Brahmā}{\emph{kalpa}: So the editors read. The print has \emph{kali}. He must mean “in a cycle,” for the revolutions of the Sun that he sets against them are those of a cycle.}
\NtHead{pK06}{The Reckoning of Time, verses 7–8}{The years of people, of the ancestors, and of the gods}
\Nt{355}{mK06.1}{the gods}{\emph{deva}: “From giving, or from kindling, or from shining, or because his place is the bright sky,” says Yāska of the word. In this book the gods are above all those who live on Meru, at the north pole, and have a day of half a year.}
\Nt{356}{mK06.1}{Prajāpati}{\emph{prājāpatya}: Prajāpati, “the master of all that lives.” “Of Brahmā, that is, of Prajāpati,” says Śaṅkara on the \emph{Bhagavadgītā} (8.17), where the day of Brahmā is given.}
\Nt{357}{mK06.3}{a day of Brahmā}{\emph{brāhmo divasaḥ}: When it ends and Brahmā falls asleep, everything that had shown itself sinks back, and when he wakes up it comes out again. So Śaṅkara explains a verse of the \emph{Bhagavadgītā} (8.18).}
\Nt{358}{mK06.33}{times two sixes}{\emph{dviṣaṭkaguṇam}: The six of the rising half and the six of the declining half, of which the next verse tells (\ToPr{K008}{II\,8}).}
\Nt{359}{mK06.36}{when everything has sunk back}{\emph{pralaya}: When Brahmā’s life is over, the egg of the world itself goes back into the stuff it came from, says the \emph{Viṣṇupurāṇa} (1.7.38).}
\Nt{360}{mK06.45}{14}{In Āryabhaṭa’s syllables: \emph{ḍha} = 14.}
\Nt{361}{mK06.45}{72}{In Āryabhaṭa’s syllables: \emph{śa} = 70; \emph{kha} = 2; both share the a place.}
\Nt{362}{mK06.45}{6}{In Āryabhaṭa’s syllables: \emph{ca} = 6 in \emph{gatāste ca}.}
\Nt{363}{mK06.45}{27}{In Āryabhaṭa’s syllables: \emph{cha} = 7; \emph{na} = 20; the long \emph{ā} serves the meter.}
\Nt{364}{mK06.45}{3}{In Āryabhaṭa’s syllables: \emph{ga} = 3.}
\Nt{365}{mK06.45}{the Bhārata Thursday}{\emph{gurudivasāt … bhāratāt}: The last day of Dvāpara, the third age. The next morning, in February of the year 3102 BCE, Kali began, our own age. Thursday is the day of Jupiter, who is called Guru, the teacher. \emph{Bhārata} reminds of the great war of the Bhāratas, which the \emph{Mahābhārata} tells and which is put at the end of that age.}
\Nt{366}{mK06.49}{at the end of Dvāpara}{\emph{dvāparānte}: Dvāpara is the third age, immediately before Kali.}
\NtHead{pK07}{The Reckoning of Time, verse 9}{The rise and the decline of a cycle}
\Nt{367}{mK07.2}{up to the Moon’s apogee}{\emph{indūccāt}: Hard words. Nīlakaṇṭha reads the verse in three ways: of the state of living beings (\ToPr{K008}{II\,8}), of the sphere of the stars, which rises until it reaches the Moon’s apogee and then declines (\ToPr{K009}{II\,9}), and of the motion of the Moon, where he takes them as “on account of the Moon’s apogee” (\ToPr{L020}{III\,20}).}
\Nt{368}{mK07.3}{a growth in the strength of animals and people and in the good that they do}{\emph{dharma}: “Just what brings about the better is called dharma,” says Śabara, and Amara counts the word among those for what is good. The \emph{Laws of Manu} (1.81–82) tell it differently from this verse: in the first age, Kṛta, it stands whole, on four feet, and in each of the later ages it loses one.}
\Nt{369}{mK07.8}{Jambudvīpa}{\emph{jambūdvīpa}: The land we live on, with Meru in its middle. Six other lands lie around it like rings, with seas between them (\emph{Viṣṇupurāṇa} 2.2).}
\Nt{370}{mK07.8}{like the Tretā age}{\emph{plakṣādiṣu … tretāyugasamaḥ}: So the \emph{Viṣṇupurāṇa} says (2.4.14): “In the lands from Plakṣa to Śāka time is always like the Tretā age.” Plakṣa is the land next to ours, and Tretā is the second of the four ages.}
\Nt{371}{mK07.26}{includes the endpoint}{\emph{abhividhau}: The range expressed by the ablative is read as extending right up to and including its limit.}
\Nt{372}{mK07.32}{there is a rise}{Some words are lost in this sentence and in the next.}
\Nt{373}{mK07.37}{Pravaha}{\emph{āvaha … pravaha}: The inner wind brings things down; the outer one carries the stars and the planets around, always westward. He explains both names at \ToPr{K009}{II\,9}.}
\Nt{374}{mK07.37}{the sphere of the wind}{\emph{vāyugola}: The sphere as the wind Pravaha turns it once a day, with the equator and its two poles. The sphere of the stars, with the ecliptic and its poles, is carried around by it.}
\Nt{375}{mK07.37}{the Earth, the bearer of all}{\emph{viśvambharā}: “The one who bears all,” one of Amara’s names for the Earth (2.1.3). He uses it here on purpose: the next sentence speaks of what she bears.}
\Nt{376}{mK07.55}{3,375}{In Āryabhaṭa’s syllables: \emph{gi} = 300; \emph{yi} = 3,000; \emph{ṅa} = 5; \emph{śa} = 70.}
\Nt{377}{mK07.59}{an ascensional difference}{\emph{cara}: The time that a body needs from the horizon to the six o’clock circle, or back. By so much half its day is longer or shorter than a quarter of a day and night (\ToPr{L034}{III\,34}).}
\Nt{378}{mK07.65}{the circle swings eastward}{The solstices and the equinoxes shift against the stars. For us they go slowly all the way around. Here they swing to and fro, 27 degrees to either side, and take 7,200 years to go there and back (\ToPr{K013}{II\,13}).}
\Nt{379}{mK07.65}{30 times 20 times}{\emph{triṃśatkṛtyaḥ}, “thirty twenties,” that is, 600: so Nīlakaṇṭha reads the verse at \ToPr{K013}{II\,13}. Our print has \emph{triṃśatkṛtvaḥ}, “thirty times.”}
\Nt{380}{mK07.65}{27 degrees}{\emph{bhāṃśa}: “Degrees of the stars.” \emph{Bha}, “star,” stands for the 27 asterisms, says Parameśvara on the \emph{Sūryasiddhānta} (3.9), from which the verse is taken.}
\Nt{381}{mK07.67}{Dhaniṣṭhā}{\emph{dhaniṣṭhā … śraviṣṭhā}: Two names of the same asterism (Amara 1.3.219 to 220).}
\Nt{382}{mK07.68}{the beginning of Śraviṣṭhā}{\emph{śraviṣṭhā}: The 23rd asterism. It is also called Dhaniṣṭhā, and its gods are the Vasus. So “the Vasus’ asterism” at \ToPr{K010}{II\,10} is the same.}
\Nt{383}{mK07.68}{the middle of the Serpent’s asterism}{\emph{sārpārdha}: Āśleṣā. Its master is the Serpent (\emph{Bṛhatsaṃhitā} 97.4).}
\Nt{384}{mK07.69}{Prabhākara}{\emph{prabhākara}: Perhaps the old commentator on Āryabhaṭa of whom Bhāskara says, where he disagrees with him: “He is our teacher, and so we do not blame him.” The Prabhākara of \ToPr{L027}{III\,27} is another man, a teacher of Mīmāṃsā.}
\Nt{385}{mK07.71}{the beginning of the Vasus’ asterism}{\emph{vasudevādi}: Dhaniṣṭhā. Its masters are the Vasus (\emph{Bṛhatsaṃhitā} 97.5).}
\Nt{386}{mK07.75}{27 degrees}{\emph{bhāṃśa}: As at \ToPr{K010}{II\,10}. In Varāhamihira’s \emph{Bṛhatsaṃhitā} (3.2), as Utpala explains it, the words are others: \emph{uktābhāve vikṛtiḥ}, “where it is not as told, it is out of order.”}
\Nt{387}{mK07.79}{through accounts handed down from such sightings}{\emph{tanmūlaitihyena}: \emph{Aitihya} is “a report handed down whose first teller is not named,” says Vātsyāyana on the \emph{Nyāyasūtra} (2.2.1). This one goes back to what people had seen.}
\Nt{388}{mK07.88}{160}{Said in words, the last digits first: \emph{gagana}, “sky,” gives 0 in the units place; \emph{nṛpa}, “king,” gives 16 in the tens place.}
\Nt{389}{mK07.93}{5}{\emph{Vi-bhavāḥ} is “less 11”: \emph{bhava}, the Rudras, 11. \emph{Rūpa}, 1, divides the Sine and \emph{pañca}, 5, the Cosine.}
\NtHead{pK08}{The Reckoning of Time, verse 10}{When Āryabhaṭa was twenty-three}
\Nt{390}{mK08.1}{the sunrise and midnight systems}{\emph{audayika … ārdharātrika}: Āryabhaṭa wrote two systems. In this book the day begins at sunrise. In the other, which is lost, it begins at midnight. The verse at \ToPr{K030}{II\,30} speaks of both.}
\Nt{391}{mK08.8}{the epoch constant}{\emph{dhruva}: What has to be added to the calculated place of a planet, because it did not stand at the beginning of Aries when the count of days began.}
\Nt{392}{mK08.14}{the years in which the world was brought forth}{\emph{sṛṣṭyabda}: At the start of his day, says the \emph{Sūryasiddhānta} (1.24), Brahmā took 47,400 years of the gods to bring forth the planets, the stars, the gods, and all the rest. Only then did the planets begin to move.}
\Nt{393}{mK08.21}{beginning with Prabhava}{\emph{prabhavādīnām}: Prabhava is the first of the sixty years (\emph{Bṛhatsaṃhitā} 8.28).}
\Nt{394}{mK08.28}{the base of the arc}{\emph{bhujā}: How far the end of an arc is from the nearer of the two points where the Sine is zero. It is never more than a quarter of the circle.}
\Nt{395}{mK08.40}{those born under configurations that grant immeasurably long lives}{\emph{amitāyuryogajātānām}: Yoga here is an astrological configuration at birth.}
\Nt{396}{mK08.60}{Kumārila}{\emph{bhaṭṭapādaiḥ}: Bhaṭṭapāda is an honorific for Kumārila here.}
\Nt{397}{mK08.86}{Brahmagupta}{\emph{śrījaiṣṇava}: The Sanskrit calls him Jaiṣṇava, “the son of Jiṣṇu.”}
\Nt{398}{mK08.91}{36, 12, 16, 9, 16, and 16}{Said in words, the last digits first: \emph{ṣaṭkṛti} is read as the square of 6; \emph{sūrya} = 12; \emph{aṣṭi} = 16, from the meter of 16 syllables per quarter; \emph{nava} = 9; \emph{aṣṭi} = 16 twice more.}
\Nt{399}{mK08.98}{Viṣṇu comes down as Vyāsa}{\emph{avatāra}: Coming down. Vyāsa divided the one Veda, because he saw how little courage, fire, and strength people had left (\emph{Viṣṇupurāṇa} 3.3.6).}
\Nt{400}{mK08.106}{birth charts}{\emph{jātaka}: Telling from the sky at somebody’s birth what the life will bring.}
\Nt{401}{mK08.107}{When the god Kṛṣṇa had gone to the world of the gods}{\emph{deve kṛṣṇe divaṃ yāte}: “On the very day on which Kṛṣṇa went to the world of the gods, the Kali age began,” says the \emph{Viṣṇupurāṇa} (4.24).}
\Nt{402}{mK08.107}{Nanda the cowherd}{\emph{nandagopa}: The cowherd in whose house Kṛṣṇa grew up. He says it to Garga, who has come to carry out the rites for Kṛṣṇa and his brother (\emph{Bhāgavatapurāṇa} 10.8.5 and 6).}
\Nt{403}{mK08.111}{And so Āryabhaṭa could say}{The Sanskrit does not mark it, but here and as far as \ToPr{K017}{II\,17} the “I” is Āryabhaṭa.}
\Nt{404}{mK08.118}{20, 60, 40, 80, and 100}{In Āryabhaṭa’s syllables: \emph{na} = 20; \emph{va} = 60; \emph{ra} = 40; \emph{ṣa} = 80; \emph{ha} = 100. The last vowel is long for the meter.}
\Nt{405}{mK08.118}{78, 210, 90, 118, 180, and 236}{In Āryabhaṭa’s syllables: \emph{d} and \emph{v} = 18 + 60; \emph{ña} and \emph{khi} = 10 + 200; \emph{sa} = 90; \emph{h} and \emph{d} = 100 + 18; \emph{h}, \emph{l}, and \emph{y} = 100 + 50 + 30; \emph{khi}, \emph{c}, and \emph{y} = 200 + 6 + 30.}
\Nt{406}{mK08.129}{in the midnight system exceeds}{\emph{āstamayika}: Our print has “sunset” here and in the sentence before. The midnight system is meant, as the rest of the passage shows.}
\Nt{407}{mK08.136}{the author of the Vārttika}{\emph{vārttikakāra}: Kumārila. The sentence itself stands in Śabara’s commentary on the \emph{Mīmāṃsāsūtra} (2.4.20), which Kumārila explains.}
\NtHead{pK09}{The Reckoning of Time, verse 11}{The beginning of time}
\Nt{408}{mK09.2}{the bright half of Caitra}{\emph{caitraśukla}: Caitra, in March and April, is the first month of the year. The bright half of a month is the half in which the Moon grows.}
\Nt{409}{mK09.12}{to that Bhāskara}{\emph{bhāskara}: “Maker of light,” the Sun. The author of the verse has the same name.}
\NtHead{pK10}{The Reckoning of Time, verses 12–15}{The orbits and their order}
\Nt{410}{mK10.5}{stake on a threshing floor}{\emph{medhī}: The central wooden post to which the threshing animals are tethered.}
\Nt{411}{mK10.8}{12}{In Āryabhaṭa’s syllables: \emph{ṭha} = 12.}
\Nt{412}{mK10.8}{30, 60, and 10}{In Āryabhaṭa’s syllables: \emph{ya} = 30, \emph{va} = 60, \emph{ña} = 10; successive multipliers, not a sum.}
\Nt{413}{mK10.8}{a 60th of the circumference of the stars}{In Āryabhaṭa’s syllables: \emph{bha} = the stars here; \emph{va} = 60.}
\Nt{414}{mK10.18}{the whole stretch traversed}{\emph{atyantasaṃyoga}: Pāṇini’s rule 2.3.5: the accusative tells over what whole stretch of space or time something goes on.}
\Nt{415}{mK10.18}{the time in which the motion is completed}{\emph{apavarga}: Pāṇini’s rule 2.3.6: the instrumental tells in what time something is brought to its end.}
\Nt{416}{mK10.23}{means 60}{In Āryabhaṭa’s way of writing numbers (\ToPr{G006}{I\,6}) the syllable \emph{va} is 60. \emph{Bha} is the stars, \emph{aṃśa} a part.}
\Nt{417}{mK10.29}{the shell of Brahmā’s egg}{\emph{brahmāṇḍakaṭāha}: The world is an egg (\ToPr{G093}{I\,89}), and this is its shell.}
\Nt{418}{mK10.39}{the slow mover}{\emph{śanaiścara}: Saturn’s Sanskrit name refers here to the long time it takes to complete its orbit.}
\Nt{419}{mK10.57}{216,000}{The number is told in words: \emph{kha}, \emph{kha}, \emph{viyat} are three words for the sky, which is empty, 0, 0, 0; \emph{rasavṛnda} is “the cube of the tastes,” of which there are six, 216.}
\Nt{420}{mK10.76}{Divide by 15}{Said in words: \emph{tithi}, the 15 lunar days of a half month.}
\Nt{421}{mK10.82}{1,050}{In Āryabhaṭa’s syllables: \emph{ñi} = 1,000, \emph{lā} = 50.}
\Nt{422}{mK10.82}{16 yojanas}{Exactly 16\,\Fr{2}{3} of Āryabhaṭa’s yojanas. They are the 25 of the \emph{Sūryasiddhānta}.}
\Nt{423}{mK10.82}{only a minute less a ninth}{\emph{navāṃśena}: “With a ninth,” says the Sanskrit. It must be less: \Fr{1}{64} of the greatest parallax, 49 minutes for the Moon against the Sun, is about \Fr{3}{4} of a minute.}
\Nt{424}{mK10.82}{in the land of Bhārata}{\emph{bhārate varṣe}: India, the southernmost part of the great land in the middle of the Earth (\ToPr{L025}{III\,25}).}
\Nt{425}{mK10.88}{4,410 and 315}{In Āryabhaṭa’s syllables: \emph{ghri} = (4 + 40) × 100, \emph{ñā} = 10; \emph{gi} = 300, \emph{ṇa} = 15.}
\Nt{426}{mK10.88}{the distance between the centers at contact}{\emph{samparkārdham}: Half the sum of the apparent diameters, the angular separation at external contact.}
\Nt{427}{mK10.93}{annular eclipse}{\emph{madhyatamaska}: Literally “dark in the middle”: the Moon covers the center but leaves the Sun’s rim visible.}
\Nt{428}{mK10.98}{16 times 100}{Said in words, the last digits first: \emph{aṣṭi} = 16, from the name of the metrical class; \emph{śata} = 100, an explicit multiplier.}
\Nt{429}{mK10.98}{6,480}{Said in words, the last digits first: \emph{kha} = 0, \emph{aṣṭa} = 8, \emph{abdhi} = 4, \emph{aṅga} = 6.}
\Nt{430}{mK10.98}{480}{Said in words, the last digits first: \emph{śūnya} = 0, \emph{vasu} = 8, \emph{abdhi} = 4.}
\Nt{431}{mK10.105}{1,668,478}{In letters, the last digits first: \emph{haṃ} = 8, \emph{so} = 7, \emph{vi} = 4, \emph{ha} = 8, \emph{taṃ} = 6, \emph{tā} = 6, \emph{pa} = 1.}
\Nt{432}{mK10.105}{1,681,472}{In letters, the last digits first: \emph{grā} = 2, \emph{sa} = 7, \emph{vṛ} = 4, \emph{ddhya} = 1, \emph{rdi} = 8, \emph{to} = 6, ’rka = 1; only the consonant carrying the vowel counts in a cluster.}
\Nt{433}{mK10.112}{324}{Said in words, the last digits first: \emph{veda} = 4, \emph{aśvin} = 2, \emph{rāma} = 3.}
\Nt{434}{mK10.116}{146,564}{In Āryabhaṭa’s syllables: \emph{ḍhu} = 140,000, \emph{ṅvi} = (5 + 60) × 100, \emph{ghva} = 4 + 60.}
\Nt{435}{mK10.116}{568}{Said in words, the last digits first: \emph{bhujaga} = 8, \emph{ṣaṭ} = 6, \emph{pañca} = 5, the quoted low-order digits.}
\Nt{436}{mK10.116}{364,224}{In Āryabhaṭa’s syllables: \emph{khri} = (2 + 40) × 100, \emph{cyu} = (6 + 30) × 10,000, \emph{bha} = 24.}
\Nt{437}{mK10.116}{220}{Said in words, the last digits first: \emph{kha} = 0, \emph{dasra} = 2, \emph{aśvin} = 2.}
\Nt{438}{mK10.116}{2,296,824}{In Āryabhaṭa’s syllables: \emph{bha} = 24, \emph{dli} = (18 + 50) × 100, \emph{jhnu} = (9 + 20) × 10,000, \emph{khṛ} = 2,000,000.}
\Nt{439}{mK10.116}{832}{Said in words, the last digits first: \emph{dasra} = 2, \emph{tri} = 3, \emph{aṣṭa} = 8.}
\Nt{440}{mK10.116}{488,219}{In Āryabhaṭa’s syllables: \emph{jru} = (8 + 40) × 10,000, \emph{ṣkhi} = (80 + 2) × 100, \emph{dha} = 19.}
\Nt{441}{mK10.116}{211}{Said in words, the last digits first: \emph{rudra} = 11, occupying the last two places; \emph{aśvin} = 2 in the hundreds place.}
\Nt{442}{mK10.121}{17,937,020}{In Āryabhaṭa’s syllables: \emph{su} = 900,000, \emph{gu} = 30,000, \emph{śi} = 7,000, \emph{thṛ} = 17,000,000, \emph{na} = 20.}
\Nt{443}{mK10.121}{60}{Said in words, the last digits first: \emph{śūnya} = 0, \emph{ṛtu} = 6.}
\Nt{444}{mK10.121}{7,022,388}{In Āryabhaṭa’s syllables: \emph{ja} = 8, \emph{ṣa} = 80, \emph{bi} = 2,300, \emph{khu} = 20,000, \emph{chṛ} = 7,000,000.}
\Nt{445}{mK10.121}{76}{Said in words, the last digits first: \emph{ṣaṭ} = 6, \emph{sapta} = 7.}
\Nt{446}{mK10.121}{232,226}{In Āryabhaṭa’s syllables: \emph{bu} = 230,000, \emph{phi} = 2,200, \emph{na} = 20, \emph{ca} = 6.}
\Nt{447}{mK10.121}{34}{Said in words, the last digits first: \emph{arṇava} = 4, \emph{agni} = 3; the comparison is with \emph{naca} = 26.}
\Nt{448}{mK10.125}{24 degrees}{In Āryabhaṭa’s syllables \emph{bha} is 24.}
\Nt{449}{mK10.125}{4\,\Fr{1}{2}}{In Āryabhaṭa’s syllables: Āryabhaṭa’s \emph{jha} = 9; \emph{ardha} halves it.}
\Nt{450}{mK10.125}{2, 1, and 1\,\Fr{1}{2}}{In Āryabhaṭa’s syllables: \emph{kha} = 2, \emph{ka} = 1, \emph{ga} = 3; \emph{ardha} halves the last.}
\Nt{451}{mK10.125}{four cubits}{In Āryabhaṭa’s syllables \emph{kha} 2 for Venus and for Mercury, \emph{sca} 90 + 6, \emph{gha} 4.}
\Nt{452}{mK10.126}{27, 9, 12, 6, 12, and 12}{Said in words, the last digits first: \emph{tri}-\emph{ghana} = 3 cubed, \emph{randhra} = 9, \emph{arka} = 12, \emph{rasa} = 6, \emph{arka} = 12, \emph{arka} = 12; the order is Moon, Mars, Mercury, Jupiter, Venus, Saturn.}
\Nt{453}{mK10.134}{12 degrees}{Said in words: \emph{arka} = 12, the number of Suns.}
\Nt{454}{mK10.144}{then 3}{In Āryabhaṭa’s syllables \emph{cha} 7, \emph{ga} 3, \emph{cha} 7, \emph{gha} 4, \emph{ḍha} 14, \emph{cha} 7, \emph{jha} 9, for the Moon, the Sun, Mercury, Venus, Mars, Jupiter, and Saturn.}
\Nt{455}{mK10.144}{9, 16, 53, 59, and 31}{In Āryabhaṭa’s syllables: \emph{jha} = 9, \emph{gḍa} = 3 + 13, \emph{gla} = 3 + 50, \emph{jhla} = 9 + 50, \emph{dḍa} = 18 + 13.}
\Nt{456}{mK10.145}{5, 2, 18, 8, and 13}{In Āryabhaṭa’s syllables: \emph{ṅa} = 5, \emph{kha} = 2, \emph{da} = 18, \emph{ja} = 8, \emph{ḍā} = 13.}
\Nt{457}{mK10.145}{8, 15, 51, 57, and 29}{In Āryabhaṭa’s syllables: \emph{jā} = 8, \emph{ṇa} = 15, \emph{kla} = 1 + 50, \emph{chla} = 7 + 50, \emph{jhna} = 9 + 20.}
\Nt{458}{mK10.148}{14 degrees and the Moon’s is 32}{Said in words: \emph{manu}, the 14 Manus; \emph{rada}, the 32 teeth. For the 20 minutes the word is \emph{nakha}, the 20 nails.}
\Nt{459}{mK10.149}{75, 30, 33, 12, and 49}{Said in words, the last digits first: \emph{artha} = 5, \emph{adri} = 7; \emph{kha} = 0, \emph{agni} = 3; \emph{sura} = 33; \emph{sūrya} = 12; \emph{nava} = 9, \emph{arṇava} = 4. The planetary order is Mars, Mercury, Jupiter, Venus, Saturn.}
\Nt{460}{mK10.149}{72, 28, 32, 11, and 48}{Said in words, the last digits first: \emph{dvi} = 2, \emph{aga} = 7; \emph{vasu} = 8, \emph{yama} = 2; \emph{rada} = 32; \emph{rudra} = 11; \emph{gaja} = 8, \emph{abdhi} = 4.}
\Nt{461}{mK10.150}{235, 133, 70, 262, and 39}{Said in words, the last digits first: \emph{artha} = 5, \emph{agni} = 3, \emph{dasra} = 2; \emph{guṇa} = 3, \emph{agni} = 3, \emph{candra} = 1; \emph{kha} = 0, \emph{aga} = 7; \emph{dvi} = 2, \emph{rasa} = 6, \emph{akṣi} = 2; go = 9, \emph{agni} = 3.}
\Nt{462}{mK10.151}{232, 132, 72, 260, and 40}{Said in words, the last digits first: \emph{dvi} = 2, \emph{trika} = 3, \emph{yama} = 2; \emph{dvi} = 2, \emph{viśva} = 13; \emph{yama} = 2, \emph{parvata} = 7; \emph{kha} = 0, \emph{ṛtu} = 6, \emph{dasra} = 2; \emph{viyad} = 0, \emph{veda} = 4.}
\Nt{463}{mK10.181}{Brahmā}{\emph{vidhi}: Brahmā, “the one who arranges.”}
\Nt{464}{mK10.181}{between Pūṣan’s star and that of the Aśvins}{\emph{āśvinapauṣṇamadhyagaiḥ}: Between Revatī, the last of the asterisms, and Aśvinī, the first: that is where the planets set out together. So the old commentator Makkibhaṭṭa explains the verse in Śrīpati’s own book (1.9). For \emph{āśvina} our print has \emph{anala}, “fire,” and so has one manuscript of Śrīpati.}
\Nt{465}{mK10.186}{what the facts compel us to suppose}{\emph{arthāpatti}: “When something seen or heard cannot be so in any other way, one supposes a thing,” says Śabara on \emph{Mīmāṃsāsūtra} 1.1.5. Devadatta is alive and is not at home. So he is out.}
\NtHead{pK11}{The Reckoning of Time, verse 16}{The rulers of the hours and of the days}
\Nt{466}{mK11.1}{planetary hour}{\emph{kālahorā}: One of the 24 hours of a day and night. The seven planets rule them in turn.}
\Nt{467}{mK11.1}{the part of the science that deals with predictions}{\emph{phalabhāga}: The part that interprets planetary effects, as distinct from computing planetary positions.}
\Nt{468}{mK11.23}{459}{Said in words, the last digits first: \emph{nava} = 9, \emph{iṣu} = 5, \emph{abdhi} = 4.}
\Nt{469}{mK11.23}{the years counted from his epoch}{\emph{bhaṭābda}: Āryabhaṭa dates his own reckoning at 3,600 elapsed Kali years in \ToPr{K012}{II\,12}.}
\Nt{470}{mK11.29}{Phālguna}{\emph{phālguna}: The last month of the year, in February and March.}
\Nt{471}{mK11.53}{\emph{bha}}{\emph{bha}: “Star.” Here it stands for a number. We do not know which.}
\Nt{472}{mK11.53}{7,500}{Said in words, the last digits first: \emph{khadvaya} = two zeroes, \emph{iṣu} = 5, \emph{śaila} = 7; \emph{aṅka} is taken as “digit,” not a further numeral.}
\Nt{473}{mK11.53}{divide its day count by 7}{1,\allowbreak{}577,\allowbreak{}917,\allowbreak{}500 divided by 7,500 is 210,389 days, and that divided by 7 leaves 4.}
\Nt{474}{mK11.53}{750,000 Sun–Earth periods}{\emph{pañcaśailāyuta}, 5, 7, and ten thousand. This cannot be right: a quarter of 7,500 is 1,875. Perhaps the word was \emph{pañcaśailadhṛti}, 5, 7, and 18, which is 1,875. Both numbers leave the remainder of 6 that he gives.}
\Nt{475}{mK11.58}{their junctions}{\emph{sandhi}: The \emph{Sūryasiddhānta} (1.18 and 19) puts a twilight as long as a Kṛta age before the first Manu and after each of the fourteen. Āryabhaṭa has none (\ToPr{K008}{II\,8}).}
\Nt{476}{mK11.59}{27}{Said in words: \emph{tri} = 3; \emph{ghana} takes its cube.}
\Nt{477}{mK11.60}{1,\allowbreak{}953,\allowbreak{}720,\allowbreak{}000}{Said in words, the last digits first: \emph{khacatuṣka} = four zeroes, \emph{yama} = 2, \emph{adri} = 7, \emph{agni} = 3, \emph{śara} = 5, \emph{nanda} = 9, \emph{niśākara} = 1.}
\Nt{478}{mK11.61}{Caitra}{\emph{madhu}: “Honey,” a name of the month Caitra (Amara 1.4.283).}
\Nt{479}{mK11.84}{The Yavana king}{\emph{yavana}: The Greeks. “The Yavanas are foreigners,” says Varāhamihira, “but this science is well at home among them, and so even they are honored like seers” (\emph{Bṛhatsaṃhitā} 2.14).}
\Nt{480}{mK11.84}{10 muhūrtas}{Said in words: \emph{diś} = 10 directions.}
\Nt{481}{mK11.84}{muhūrta}{\emph{muhūrta}: “Thirty of them are a day and night,” says Amara (1.4.274). One lasts 48 minutes.}
\NtHead{pK12}{The Reckoning of Time, verses 17–21}{Eccentric circles and circles of high and low}
\Nt{482}{mK12.15}{line of high and low}{\emph{uccanīcarekhā}: The line through the apogee, the high point, and the perigee, the low one.}
\Nt{483}{mK12.42}{78}{In Āryabhaṭa’s syllables: \emph{d} = 18 and \emph{v} = 60; \emph{ā} puts both in the units place.}
\Nt{484}{mK12.42}{210}{In Āryabhaṭa’s syllables: \emph{ña} = 10; \emph{khi} = 2 × 100.}
\Nt{485}{mK12.42}{90}{In Āryabhaṭa’s syllables: \emph{s} = 90; \emph{ā} puts it in the units place.}
\Nt{486}{mK12.42}{118}{In Āryabhaṭa’s syllables: \emph{h} = 100 and \emph{d} = 18; \emph{ā} puts both in the units place.}
\Nt{487}{mK12.42}{180}{In Āryabhaṭa’s syllables: \emph{h} = 100, \emph{l} = 50, and \emph{ya} = 30, all in the units place.}
\Nt{488}{mK12.42}{236}{In Āryabhaṭa’s syllables: \emph{khi} = 2 × 100; \emph{c} = 6 and \emph{ya} = 30 in the units place.}
\Nt{489}{mK12.57}{21,600}{Said in words, the last digits first: \emph{kha} = 0, \emph{kha} = 0, \emph{ṣaḍghana} = 6³ = 216, read from the units end. The same expression recurs at \ToPr{K041}{II\,41}.}
\Nt{490}{mK12.86}{true circumference}{\emph{sphuṭaparidhi}: Here the circumference in degrees used to get the starting radius of the circle of high and low, before scaling by the hypotenuse.}
\Nt{491}{mK12.94}{in the half beginning with Cancer}{\emph{makarādau ... karkyādau}: Here the halves are for the anomaly: 270° through 0° to 90°, and 90° through 180° to 270°.}
\Nt{492}{mK12.170}{base-result Sine}{\emph{bhujāphala}: “The result of the base.” It tells how far the true planet stands from the mean one. The “upright result” belongs to it as the other side of the same triangle, and the “greatest result” is the radius of the circle of high and low.}
\Nt{493}{mK12.358}{avoids making each depend on the other}{\emph{itaretarāśrayaparihārārtham}: Each quantity would have to be known before the other could be found.}
\Nt{494}{mK12.358}{1/21,600}{Said in words: Each \emph{kha} is 0; \emph{ṣaḍghana} is the cube of 6, or 216, placed before the two zeros; \emph{aṃśa} marks a fractional part.}
\Nt{495}{mK12.358}{final hypotenuse}{\emph{aviśeṣakarṇa}: The value that no longer changes when the calculation is repeated, also when it is found in one step.}
\Nt{496}{mK12.375}{into an anuṣṭubh verse}{\emph{anuṣṭubhā}: A meter with four eight-syllable quarters.}
\Nt{497}{mK12.396}{the equinoctial shadow}{\emph{palabhā}: The noon shadow of a gnomon of 12 fingerbreadths on the day of the equinox. It tells how far north a place lies.}
\Nt{498}{mK12.396}{less 10}{Said in words: \emph{diś}, direction, stands for the 10 directions.}
\Nt{499}{mK12.400}{upajāti verses}{\emph{upajātibhiḥ}: Upajāti combines two patterns of eleven-syllable quarters.}
\Nt{500}{mK12.456}{14}{Said in words: \emph{manu} refers to the 14 Manus.}
\Nt{501}{mK12.456}{32}{Said in words: \emph{rada} refers to the 32 teeth.}
\Nt{502}{mK12.456}{20 minutes smaller}{Said in words: \emph{nakha} refers to the 20 nails on the fingers and toes.}
\Nt{503}{mK12.477}{something we have been taught requires us to}{\emph{dṛṣṭārthāpattiḥ; śrutārthāpattiḥ}: “Something seen or heard,” says Śabara in the sentence quoted at \ToPr{K026}{II\,26}. When one has seen the thing, it is the first kind. When one has been taught it, it is the second.}
\Nt{504}{mK12.493}{counterclockwise}{\emph{apasavyam}: A circuit in the reverse of the customary rightward direction.}
\Nt{505}{mK12.505}{\emph{eva}, “indeed,”}{In the verse (\ToPr{K032}{II\,32}) the word stands with “go around.” He takes it as a hint at the second way of drawing.}
\NtHead{pK13}{The Reckoning of Time, verses 22–25}{From the mean planet to the true one}
\Nt{506}{mK13.16}{daily motion from the hypotenuse}{\emph{karṇabhukti}: The name of a particular scaled daily motion, not of every true daily motion.}
\Nt{507}{mK13.20}{daily motion from the Sine}{\emph{jīvābhukti}: A daily motion obtained from the change of the Sine, not by rescaling the mean motion by distance.}
\Nt{508}{mK13.39}{434}{In letters, the last digits first: \emph{vi} = 4, \emph{lo} = 3, \emph{bha} = 4, \emph{na} = 0.}
\Nt{509}{mK13.39}{Parahita}{\emph{parahita}: The Kerala handbook tradition of planetary calculation, not the title of a single handbook here.}
\Nt{510}{mK13.39}{2,404}{In letters, the last digits first: \emph{vi} = 4, \emph{nī} = 0, \emph{śva} = 4 from \emph{v}, \emph{ra} = 2.}
\Nt{511}{mK13.39}{6,398}{In letters, the last digits first: \emph{du} = 8, \emph{gdha} = 9 from \emph{dh}, \emph{ga} = 3, \emph{ti} = 6.}
\Nt{512}{mK13.109}{225}{In Āryabhaṭa’s syllables: \emph{ma} = 25, \emph{khi} = 2 × 100.}
\Nt{513}{mK13.113}{224}{In Āryabhaṭa’s syllables: \emph{bha} = 24 and \emph{khi} = 2 × 100.}
\Nt{514}{mK13.174}{motion of the moment}{\emph{velābhukti}: A rate at one instant expressed in units of motion per day.}
\Nt{515}{mK13.180}{in the mnemonic sentences for the true Moon}{\emph{candrasphuṭavākyeṣu}: Sentences encoding numerical values for the Moon’s true motion.}
\Nt{516}{mK13.180}{only when the Moon meets its apogee at sunset}{This does not fit \ToPr{K061}{II\,61}, where the motion over the day around the apogee is greater than the motion of the moment. Which day and night he means here is not clear.}
\Nt{517}{mK13.213}{the mean motion and the motion of the anomaly}{\emph{vegayoḥ}, “of the two motions.” Our print has \emph{yogayoḥ}, “of the two sums.” The Moon’s apogee moves too, and so its two motions differ.}
\Nt{518}{mK13.220}{The lord Netranārāyaṇa}{\emph{netranārāyaṇa}: The wealthy man who wrote the explanation of verses 15 to 26 of the chapter on mathematics for him (\ToPr{G117}{I\,113}, \ToPr{G160}{I\,156}). He was the lord of Azhvancheri, the head of the Nambudiri Brahmins (K. V. Sarma).}
\Nt{519}{mK13.221}{down to the last step}{\emph{āpadam}: So we take the word. How these lines hang together is not certain.}
\Nt{520}{mK13.233}{\Fr{1}{25} of the Moon’s}{Our print has \emph{vedhasya}, which makes no sense here. The rule for the two disks asks for the Moon’s motion.}
\Nt{521}{mK13.233}{25}{Said in words: \emph{bhūta}, the elements, gives 5; \emph{varga} squares it.}
\NtHead{pL01}{The Sphere, verse 1}{The ecliptic}
\Nt{522}{mL01.9}{Bhaṭa}{\emph{bhaṭāya}: The name used in the verse for Āryabhaṭa.}
\Nt{523}{mL01.9}{the two spheres}{\emph{bhagolayoḥ}: As we take it, the sphere of the stars and the globe of the Earth.}
\Nt{524}{mL01.15}{bowl instrument}{\emph{kapālayantra}: A time-measuring instrument named for its bowl or shell.}
\Nt{525}{mL01.41}{are seen in use}{\emph{lokyete ... lokaḥ}: The verse connects loka, a world of shared usage, with lokyete, “are seen.”}
\Nt{526}{mL01.42}{24}{In Āryabhaṭa’s syllables: \emph{bha} is the 24th consonant in the numbered class.}
\NtHead{pL03}{The Sphere, verse 3}{The latitudes of the Moon and the planets}
\Nt{527}{mL03.9}{Svarbhānu}{\emph{svarbhānu}: Another name of Rāhu, an asura. In the disguise of a god he sat down among the gods to drink what keeps them from dying. The Sun and the Moon gave him away, and Viṣṇu cut off his head as he drank. The head could not die any more, and it still goes after the two of them at full and new moon (\emph{Bhāgavatapurāṇa} 8.9). Here it is the place where the Moon crosses the Sun’s path going north.}
\Nt{528}{mL03.9}{Ketu}{\emph{ketu}: “Rāhu’s body,” says the great Sanskrit dictionary Śabdakalpadruma. Here it is the crossing on the other side.}
\Nt{529}{mL03.21}{true mean longitude}{\emph{mandasphuṭa}: The planet’s longitude after the slow correction alone.}
\Nt{530}{mL03.21}{slow hypotenuse}{\emph{mandakarṇa}: The distance measured from the center used for the slow correction.}
\Nt{531}{mL03.50}{fast hypotenuse}{\emph{śīghrakarṇa}: The hypotenuse found in the fast correction, distinguished here from the full Earth-to-planet distance when there is latitude.}
\Nt{532}{mL03.53}{latitude upright}{\emph{vikṣepakoṭiḥ}: The projection of the slow hypotenuse into the plane of the ecliptic.}
\Nt{533}{mL03.81}{final slow hypotenuse}{\emph{aviśiṣṭamandakarṇa}: The value that no longer changes when the calculation is repeated.}
\Nt{534}{mL03.99}{17,937,020}{In Āryabhaṭa’s syllables: \emph{su} = 900,000, \emph{gu} = 30,000, \emph{śi} = 7,000, \emph{thṛ} = 17,000,000, and \emph{na} = 20.}
\Nt{535}{mL03.99}{4,320,000}{In Āryabhaṭa’s syllables: \emph{khyu} = 320,000 and \emph{ghṛ} = 4,000,000.}
\Nt{536}{mL03.137}{string of high and low}{\emph{uccanīcasūtram}: The string through the apogee and the diametrically opposite point.}
\Nt{537}{mL03.158}{270}{Said in words, the last digits first: \emph{kha}, “sky,” gives 0 in the units place; \emph{trighana}, “the cube of 3,” gives 27 in the places above it.}
\Nt{538}{mL03.214}{battles and meetings of planets}{\emph{grahayuddha}: When two planets come so close that they seem to touch, one says that they fight (\ToPr{L126}{III\,126}).}
\Nt{539}{mL03.218}{the Paitāmaha}{\emph{paitāmaha}: The system of astronomy that goes back to Pitāmaha, “the grandfather,” Brahmā. It is one of the five that Varāhamihira compares in his \emph{Pañcasiddhāntikā}.}
\NtHead{pL04}{The Sphere, verse 4}{When a planet can be seen}
\Nt{540}{mL04.3}{the lost Moon}{\emph{naṣṭacandraḥ}: The time when the Moon is ordinarily out of sight around new moon.}
\Nt{541}{mL04.15}{\Fr{1}{5}}{In Āryabhaṭa’s syllables: \emph{ṅa} = 5, the denominator of the first fraction.}
\Nt{542}{mL04.15}{\Fr{1}{10}}{In Āryabhaṭa’s syllables: \emph{ña} = 10, the denominator of the second fraction.}
\Nt{543}{mL04.15}{\Fr{1}{15}}{In Āryabhaṭa’s syllables: \emph{ṇa} = 15, the denominator of the third fraction.}
\Nt{544}{mL04.15}{\Fr{1}{20}}{In Āryabhaṭa’s syllables: \emph{na} = 20, the denominator of the fourth fraction.}
\Nt{545}{mL04.15}{\Fr{1}{25}}{In Āryabhaṭa’s syllables: \emph{ma} = 25, the denominator of the fifth fraction.}
\NtHead{pL05}{The Sphere, verse 5}{Light and shadow on the globes}
\Nt{546}{mL05.4}{each according to what it is made of}{\emph{yathāsāram}: K. S. Shukla and K. V. Sarma (1976, p. 117) translate “in proportion to their sizes,” and W. E. Clark (1930, p. 64) also thinks of the size. Nīlakaṇṭha explains the word by the matter of which each globe is made (\ToPr{L016}{III\,16}).}
\Nt{547}{mL05.23}{there is no other way to account for}{\emph{anyathānupapatti}: The reasoning of \ToPr{K026}{II\,26}: what one sees could not be so in any other way.}
\Nt{548}{mL05.61}{rim circle}{\emph{pārśvavalaya}: The circle around the side of the lunar globe, used here to mark off the half toward the observer.}
\Nt{549}{mL05.76}{principle of the fast correction}{\emph{śīghrasphuṭanyāya}: The construction for finding the true position by the fast circle is carried over to a change of viewpoint.}
\Nt{550}{mL05.104}{Add it to the true Sun if the anomaly is in the half beginning with Aries}{By the subtraction at \ToPr{L019}{III\,19} the signs would have to be the other way around. They are right if the anomaly is counted from the planet to the apogee, as in the fast correction.}
\Nt{551}{mL05.107}{add it to the Radius}{In the waning fortnight one has to subtract it, by \ToPr{L019}{III\,19}, unless the Sine is then counted as negative.}
\Nt{552}{mL05.119}{from the Moon’s apogee}{\emph{indūccāt}: The ablative is taken here as pointing to the apogee as the cause of the correction.}
\Nt{553}{mL05.124}{160}{Said in words, the last digits first: \emph{gagana}, sky, is 0; \emph{nṛpa}, kings, is 16.}
\Nt{554}{mL05.134}{the motion is even}{\emph{suṣamā, duṣṣamā}: This is the verse of \ToPr{K008}{II\,8}, which says there that things are good in the middle of a cycle and bad at its ends. The two words can also mean “even” and “uneven,” and here he takes them so, of the motion of the Moon.}
\NtHead{pL06}{The Sphere, verse 6}{The globe of the Earth}
\Nt{555}{mL06.10}{space}{\emph{ākāśa}: “Space has sound for its quality and gives room to the things that have a shape,” says Śaṅkara on the \emph{Taittirīya Upaniṣad} (2.1). It is the fifth element beside earth, water, fire, and wind.}
\NtHead{pL07}{The Sphere, verse 7}{Living things all around}
\Nt{556}{mL07.9}{the shell of Brahmā’s egg}{\emph{brahmāṇḍakaṭāha}: The world is an egg (\ToPr{G093}{I\,89}), and this is the shell around it. He means the middle of the space inside.}
\Nt{557}{mL07.9}{restates}{\emph{anuvāda}: One of three kinds of words of praise. The verse at \ToPr{L022}{III\,22} says what each of them is.}
\Nt{558}{mL07.9}{words of praise state a fact}{\emph{bhūtārthavāda}: Words of praise (\ToPr{K001}{II\,1}) “that state what is so.” Nothing else confirms them and nothing contradicts them, and they are taken as true (\ToPr{L022}{III\,22}).}
\Nt{559}{mL07.14}{figures of speech}{\emph{guṇavāda}: Words of praise that some other knowledge contradicts (\ToPr{L022}{III\,22}).}
\Nt{560}{mL07.14}{instructions}{\emph{vidhi}: “A sentence that makes one act,” says Śabara of it. For Mīmāṃsā nobody gives the instruction, because the Veda was made by no person. The words of praise stand beside it so that one may want to do what it says.}
\NtHead{pL09}{The Sphere, verse 9}{The boat}
\Nt{561}{mL09.1}{1,\allowbreak{}582,\allowbreak{}237,\allowbreak{}500}{In Āryabhaṭa’s syllables: \emph{ku} means Earth and is not a digit; \emph{ṅi} = 500, \emph{śi} = 7,000, \emph{bu} = 230,000, \emph{ṇḷ} = 1,\allowbreak{}500,\allowbreak{}000,\allowbreak{}000, and \emph{ṣkhṛ} = 82,000,000.}
\Nt{562}{mL09.2}{see what does not move}{W. E. Clark (1930, pp. 64–67) and K. S. Shukla with K. V. Sarma (1976, pp. 119–120) translate the other way around: just so the stars, which do not move, are seen at Laṅkā going due west. Then it is the Earth that turns. Shukla and Sarma hold that Āryabhaṭa meant this, that Varāhamihira and Brahmagupta blamed him for it, and that his followers, unable to refute them, gave the verse the opposite sense. Nīlakaṇṭha knows this understanding (\ToPr{L024}{III\,24}) and rejects it; our English says what he understands.}
\Nt{563}{mL09.7}{the wind Pravaha}{\emph{pravaha}: The wind above the winds that we feel. It always blows westward and carries the stars and the planets around with it (\ToPr{K009}{II\,9}).}
\NtHead{pL10}{The Sphere, verse 10}{The wind that turns the stars}
\Nt{564}{mL10.3}{the power of what living beings have done}{\emph{karmaśakti}: What living beings have done goes on working. The turning of the sky brings them the good and the bad that come of it, as the verse says.}
\Nt{565}{mL10.8}{the highest ruler}{\emph{parameśvara}: He means the \emph{Taittirīya Upaniṣad} (2.8). Wind and Sun are masters themselves, Śaṅkara explains, and yet they go about their hard work without fail. So there is something that commands them, before which they are like servants before a king: brahman. (The word is neuter there.)}
\NtHead{pL11}{The Sphere, verse 11}{Meru}
\Nt{566}{mL11.2}{measures only 1 yojana}{\emph{yojanamātra}: “One yojana high and just as wide” (Sūryadeva). In the Purāṇas it is 84,000 yojanas high (\ToPr{L025}{III\,25}).}
\Nt{567}{mL11.2}{Himavat}{\emph{himavat}: “The snowy one,” the Himalayas. How they can lie around Meru, at the pole, he explains at \ToPr{L026}{III\,26}.}
\Nt{568}{mL11.2}{the Nandana grove}{\emph{nandanavana}: “The one that gives joy,” the grove of Indra, the king of the gods (Amara 1.1.109).}
\Nt{569}{mL11.3}{Bhārata}{\emph{bhāratavarṣa}: “The land north of the sea and south of the Himālaya is called Bhārata. There the children of Bharata live” (\emph{Viṣṇupurāṇa} 2.3.1). It is the name India has for itself.}
\Nt{570}{mL11.7}{chief mountain ranges}{\emph{kulaparvata}: Each of the great lands has seven of them, say the Purāṇas. In Bhārata they are Mahendra, Malaya, Sahya, Śuktimat, Ṛkṣa, Vindhya, and Pāriyātra (\emph{Viṣṇupurāṇa} 2.3.3). The Himavat is counted among such ranges too (\emph{Matsyapurāṇa} 162.6).}
\Nt{571}{mL11.14}{the bearer of all}{\emph{viśvaṃbharā}: A name of the Earth. \ToPr{L026}{III\,26} takes it at its word.}
\Nt{572}{mL11.14}{twin of a mirror’s face}{The same verse of Śrīpati stands at \ToPr{K026}{II\,26}, there with a few other words.}
\Nt{573}{mL11.21}{Ananta or the elephants of the quarters or anything of the kind}{\emph{anantadiggajādiḥ}: Some say that the Earth rests on the serpent Ananta, “the endless one,” or on the elephants who stand in the eight quarters of the sky.}
\Nt{574}{mL11.24}{the absence of something that ought to be there to be seen}{\emph{pratyakṣapratiyogyabhāva}: The absent thing would fall within the reach of perception if it were present.}
\Nt{575}{mL11.24}{the fact that we do not see what we ought to be able to see}{\emph{yogyānupalabdhi}: Nonperception counts as evidence when the thing would be perceptible under the conditions.}
\Nt{576}{mL11.27}{Hemakūṭa}{\emph{hemakūṭa}: “Golden peak.” In the Purāṇas it and Niṣadha are the two ranges between Himavat and Meru (\emph{Viṣṇupurāṇa} 2.2.11).}
\Nt{577}{mL11.27}{the world of the gods}{\emph{svarga}: “Happiness with no pain mixed in,” and the place where the gods live, says the great Sanskrit dictionary Vācaspatya.}
\Nt{578}{mL11.33}{forms one sentence with an instruction}{\emph{vidhinaikavākyatva}: So Mīmāṃsā reads the words of praise in the Veda: they belong to the instruction they stand beside, and what they are there for is what it tells one to do.}
\Nt{579}{mL11.39}{the contemplation}{\emph{upāsana}: “An unbroken flow of one and the same thought, as the teaching gives it, with no other thought mixed in,” says Śaṅkara.}
\Nt{580}{mL11.39}{our master}{\emph{asmadācārya}: Parameśvara, the father of his teacher.}
\NtHead{pL12}{The Sphere, verse 12}{The two poles}
\Nt{581}{mL12.2}{the world below}{\emph{naraka}: “Going down,” says Yāska: the place where one undergoes what one’s wrong deeds bring. It lies at the end of the Earth opposite the world of the gods.}
\Nt{582}{mL12.2}{the Mare’s Mouth}{\emph{baḍavāmukha}: “The son of angry Fire, the terrible one, who rolls up the world, dwells in the sea, in the Mare’s Mouth, drinking the waters” (\emph{Matsyapurāṇa} 51.29 to 30). For the astronomers the same place is the south pole.}
\Nt{583}{mL12.2}{Those who do not die and those who do}{\emph{amaramarāḥ}: The gods, “who live in svarga,” and the others, “who live in naraka,” explains Parameśvara. The gods do not die, because they last so long. At \ToPr{L027}{III\,27} the others are the asuras, at \ToPr{L031}{III\,31} the departed.}
\Nt{584}{mL12.6}{the asuras}{\emph{asura}: The rivals of the gods. “Thrown out of their places,” says Yāska of the word; “the former gods, who hate the gods,” says Amara.}
\NtHead{pL13}{The Sphere, verse 13}{Sunrise in four cities}
\Nt{585}{mL13.3}{Siddhapura}{\emph{siddhapura}, \emph{yavakoṭi}: The \emph{Sūryasiddhānta} (12.38 to 41) puts four cities on the equator, each a quarter of the way around the Earth from the next: Yamakoṭi in the east, Laṅkā in Bhārata, Romaka in the west, and Siddhapurī, where “the great \emph{siddhas} live free from pain.”}
\Nt{586}{mL13.3}{the land of Romaka}{\emph{romaka}: The land of the Romans, far in the west.}
\Nt{587}{mL13.8}{the system that starts at sunrise}{\emph{audayikaḥ siddhāntaḥ, āstamayikaḥ siddhāntaḥ}: The names tell at what time of day the reckoning begins.}
\NtHead{pL14}{The Sphere, verse 14}{Laṅkā and Ujjayinī}
\Nt{588}{mL14.7}{at a fifteenth}{\emph{pañcadaśāṃśe}: a fifteenth of the way around the Earth is 24 degrees. W. E. Clark (1930, p. 68) and K. S. Shukla with K. V. Sarma (1976, pp. 123–126) have the other reading, “at a quarter of that,” which Nīlakaṇṭha discusses below (\ToPr{L029}{III\,29}); they take it as a quarter of the quarter circle from Laṅkā to the pole, 22½ degrees. Shukla and Sarma think that commentators changed the word to agree with Brahmagupta.}
\Nt{589}{mL14.8}{reference meridian}{\emph{samarekhā}: The line from Laṅkā through Ujjayinī to Meru, from which east-west distance is reckoned.}
\Nt{590}{mL14.14}{the honored son of Jiṣṇu}{\emph{śrījaiṣṇava}: Brahmagupta, who wrote in 628.}
\Nt{591}{mL14.36}{Kumārila’s Vārttika}{\emph{vārtika}: See \ToPr{G162}{I\,158}.}
\Nt{592}{mL14.43}{when the Moon darkens and reappears}{\emph{candranimīlanonmīlana}: The beginning and the end of the time in which the Moon is wholly dark. The Sanskrit says that it closes and opens, like an eye.}
\NtHead{pL16}{The Sphere, verse 16}{The sky at the poles}
\Nt{593}{mL16.2}{The departed}{\emph{preta}: “Gone away.” Those who live in naraka, says Parameśvara.}
\NtHead{pL17}{The Sphere, verse 17}{Day and night at the poles and on the Moon}
\Nt{594}{mL17.2}{The ancestors}{\emph{pitṛ}: “Father,” and then all the dead of a family to whom offerings are made. They live on the Moon, and so their day is as long as the Moon’s (\ToPr{K006}{II\,6}).}
\NtHead{pL18}{The Sphere, verse 18}{The circles of the observer}
\Nt{595}{mL18.3}{descent and elevation}{\emph{nata}, \emph{unnata}: How far a body is from the meridian, and how far it has risen from the horizon.}
\Nt{596}{mL18.21}{8,000}{In Āryabhaṭa’s syllables: \emph{ṣ} is 80, and \emph{i} places it in the hundreds.}
\Nt{597}{mL18.27}{roughly equal to the radius of the Earth}{How near it comes depends on how far away the stars are. He gives no number for that here.}
\Nt{598}{mL18.33}{the ascendant}{\emph{lagna}: The point of the ecliptic that is just rising on the eastern horizon. The point opposite, on the western horizon, is the descendant, \emph{astalagna}.}
\NtHead{pL19}{The Sphere, verse 19}{The six o'clock circle}
\Nt{599}{mL19.1}{fixed at the two tips of the latitude}{They are as far above and below the horizon as the latitude of the place is large (\ToPr{L034}{III\,34}): they are the two poles of the sky.}
\Nt{600}{mL19.1}{the six o’clock circle}{\emph{unmaṇḍala}: The circle through the two poles and the east and west points, which is the horizon of a place on the equator. The Sun stands on it at six in the morning and at six in the evening.}
\Nt{601}{mL19.11}{lowered circle}{\emph{apamaṇḍala}: Here a proposed name with the opposite sense to “raised circle,” not the usual name for the ecliptic.}
\Nt{602}{mL19.17}{the daily change in the ascensional difference}{What the ascensional difference is, is said at \ToPr{K010}{II\,10}.}
\NtHead{pL21}{The Sphere, verse 21}{The circles through the zenith}
\Nt{603}{mL21.2}{the ecliptic zenith circle}{\emph{dṛkkṣepamaṇḍala}: The great circle through the zenith and the highest point of the ecliptic, which it cuts at right angles. On it one measures how far the ecliptic passes from the zenith: \emph{dṛkkṣepa}, the “ecliptic zenith-distance,” as Burgess and Whitney put it in 1860. The observer is not at its center (\ToPr{L037}{III\,37}).}
\Nt{604}{mL21.29}{the middle Sine}{\emph{madhyajyā}: The Sine of the distance from the zenith to the point where the ecliptic crosses the meridian.}
\Nt{605}{mL21.29}{the rising Sine}{\emph{udayajyā}: The Sine of the arc of the horizon from due east to the ascendant.}
\NtHead{pL22}{The Sphere, verse 22}{A sphere that turns by itself}
\Nt{606}{mL22.1}{fitting the mechanism}{\emph{bījayoga}: The bīja is the concealed working part of the instrument.}
\Nt{607}{mL22.4}{gourd}{\emph{alābu}: The gourd carries the mercury and pulls the string as the water level falls.}
\NtHead{pL23}{The Sphere, verse 23}{The half shell of the sphere}
\Nt{608}{mL23.8}{the principle of the fast correction}{\emph{śīghrasphuṭanyāya}: The two spheres have different centers, as the orbit circle and the eccentric circle have in the fast correction of a planet. So the same calculation leads from the one to the other.}
\Nt{609}{mL23.8}{great gnomon}{\emph{mahāśaṅku}: The Sine of the altitude on the scale of the celestial sphere, not the physical shadow stick.}
\Nt{610}{mL23.36}{each locality has a different circle of its own}{\emph{svasvadeśabhūvṛttaṃ}: The locality’s parallel of latitude.}
\Nt{611}{mL23.36}{reaching Meru and the Mare’s Mouth}{\emph{merubaḍavāmukhaprāpi}: Meru and the Mare’s Mouth mark the northern and southern poles of the Earth.}
\NtHead{pL24}{The Sphere, verse 24}{The day circle}
\Nt{612}{mL24.12}{on the colure that passes through the solstices}{\emph{ayanaspṛgviṣuvanmaṇḍale}: The colures are two circles through the poles. One passes through the solstices, the other through the equinoxes (\ToPr{L045}{III\,45}).}
\NtHead{pL25}{The Sphere, verse 25}{The rising of the signs at Laṅkā}
\Nt{613}{mL25.1}{three equinoctial circles}{\emph{trīṇi viṣuvanmaṇḍalāni}: Here the name covers the equator and both colures. The colures pass through the celestial poles and either the two solstices or the two equinoxes.}
\Nt{614}{mL25.21}{21,600}{Said in words: Each \emph{kha} is 0; \emph{ṣaḍghana} is the cube of 6, or 216.}
\NtHead{pL26}{The Sphere, verse 26}{The Earth Sine}
\Nt{615}{mL26.13}{cross}{\emph{svastika}: A crossing of great circles; here, of the horizon and the meridian.}
\Nt{616}{mL26.56}{21,600}{Said in words, the last digits first: \emph{kha} is 0, \emph{kha} is 0, and \emph{ṣaḍghana} is the cube of 6, or 216.}
\Nt{617}{mL26.61}{cara}{\emph{cara}: From \emph{car}, “move.” What it measures is said at \ToPr{K010}{II\,10}. Often the word stands for half of it, \emph{caradala}.}
\Nt{618}{mL26.61}{The \emph{Mahābhāṣya}}{\emph{mahābhāṣya}: Patañjali’s great commentary on Pāṇini’s grammar. He says it about rule 2.1.29.}
\Nt{619}{mL26.61}{muhūrta}{\emph{muhūrta}: One thirtieth of a full day, or two nāḍikās.}
\NtHead{pL27}{The Sphere, verse 27}{The rising of the signs elsewhere}
\Nt{620}{mL27.2}{The first and the last quarter of the circle}{The Sanskrit adds a little word, \emph{hi}, “for.” \ToPr{L054}{III\,54} takes it as a hint at the proof.}
\Nt{621}{mL27.2}{the ascensional difference}{\emph{caradala}, literally half of the \emph{cara}: the time between rising at the horizon and rising at the six o’clock circle, as he says himself at \ToPr{L054}{III\,54}. That is what astronomers now call the ascensional difference. The whole day is longer or shorter by twice as much.}
\Nt{622}{mL27.21}{Earth day}{\emph{bhūdina}: The Sun’s civil day, as distinct from a civil day counted by the risings of another body.}
\Nt{623}{mL27.56}{longitude-corrected}{\emph{deśāntarasaṃskṛta}: Adjusted for the observer’s terrestrial longitude relative to the reference meridian.}
\Nt{624}{mL27.93}{225}{Said in words, the last digits first: \emph{ma} is 25 and \emph{khi} is 200, since \emph{kha} is 2 in the hundreds place. The number also gives the tabular interval in minutes of arc.}
\Nt{625}{mL27.102}{breaths from meridian passage}{\emph{natāsu}: An interval counted from the crossing of the meridian, whether before or after it.}
\Nt{626}{mL27.102}{point of the ecliptic on the lower meridian}{\emph{pātālalagna}: Literally the ascendant of the world below, opposite the ecliptic point on the upper meridian.}
\NtHead{pL28}{The Sphere, verse 28}{The height of the Sun from the time of day}
\Nt{627}{mL28.4}{Devadatta}{\emph{devadatta}: The name that stands for anybody in Sanskrit examples, like John Smith.}
\Nt{628}{mL28.4}{initiation}{\emph{upanayana}: The day when a boy is taken to a teacher and receives the girdle, his second birth (\ToPr{G002}{I\,2}). It has to fall on a good moment, and so one calculates it beforehand.}
\Nt{629}{mL28.29}{in the circle corresponding to the vertical circle}{\emph{dṛṅmaṇḍalapratimaṇḍala}: What he means by this word is not quite certain. The length is the Sine of the altitude.}
\Nt{630}{mL28.44}{of half the day circle}{Of the whole day circle, as the next sentence says.}
\NtHead{pL30}{The Sphere, verse 30}{Where the Sun rises and sets}
\Nt{631}{mL30.44}{pointing in the opposite direction}{\emph{vyastadikkam}: Each shadow component reverses the corresponding component of the Sun’s projection.}
\Nt{632}{mL30.59}{equinoctial shadow}{\emph{viṣuvacchāyā}: The noon shadow of a 12-fingerbreadth gnomon at the equinox.}
\Nt{633}{mL30.110}{depends on another condition}{\emph{aupādhikatvāt}: “Where there is fire there is smoke” holds only if the wood is wet, and that is the \emph{upādhi}, the condition (Annambhaṭṭa, \emph{Tarkasaṅgraha}). So here the shadow can stand in for its hypotenuse only at a fixed instant.}
\Nt{634}{mL30.115}{principle of equal gnomons}{\emph{samaśaṅkunyāya}: The construction compares two equal solar altitudes, at which the physical gnomon casts shadows of equal length.}
\NtHead{pL31}{The Sphere, verse 31}{The Sun due east or due west}
\Nt{635}{mL31.35}{shadow hypotenuse}{\emph{chāyākarṇa}: The length from the top of a physical gnomon to the tip of its shadow.}
\Nt{636}{mL31.49}{equinoctial Sine times the Sine of the colatitude}{The equinoctial shadow is meant, the base of the small triangle.}
\Nt{637}{mL31.57}{amplitude in fingerbreadths}{\emph{agrāṅgulam}: Here the difference between the equinoctial noon shadow and the noon shadow of the day, measured with a physical gnomon.}
\Nt{638}{mL31.68}{desired base Sine}{\emph{iṣṭabhujajyā}: For the Sun here, the Radius-scaled Sine of its longitude taken as an angle in the appropriate quadrant.}
\Nt{639}{mL31.68}{divided by the radius, can also give the Sun’s base Sine}{The divisor for the base Sine is the Sine of the greatest declination, as at \ToPr{L066}{III\,66}. Division by the radius gives the Sine of the declination.}
\Nt{640}{mL31.77}{Earth Sine}{The divisor has to be the Sine of the latitude, as at \ToPr{L066}{III\,66}.}
\Nt{641}{mL31.77}{great shadow}{\emph{mahāchāyā}: The shadow on the scale of the celestial sphere rather than in fingerbreadths; at the prime vertical it is entirely east–west.}
\Nt{642}{mL31.89}{time Sine}{\emph{kālajyā}: A Sine on the scale of the Radius used to reckon the time of the sphere’s turning.}
\Nt{643}{mL31.89}{breaths from noon}{\emph{natāsavaḥ}: The hour angle expressed in breaths, one breath to a minute of diurnal rotation.}
\NtHead{pL32}{The Sphere, verse 32}{The Sun at noon}
\Nt{644}{mL32.14}{final Sine}{\emph{antyā}: The time Sine at noon, the Radius adjusted by the Sine of the ascensional difference.}
\Nt{645}{mL32.39}{shadow at an intermediate compass point}{\emph{vidikchāyā}: A shadow in one of the four diagonal compass directions.}
\Nt{646}{mL32.54}{The gnomon comes from the sum or difference}{The sum or difference has to be taken of the arcs, not of the Sines, as \ToPr{L069}{III\,69} and \ToPr{L070}{III\,70} show.}
\Nt{647}{mL32.88}{the greatest gnomon}{\emph{śaṅku}: The stick that throws a shadow. In this chapter the word often stands for the perpendicular from a body down to the plane of the horizon, that is, for the Sine of its altitude. Its “shadow” is then the Sine of the zenith distance.}
\Nt{648}{mL32.92}{middle colatitude established for that moment}{\emph{tatkālamadhya\-pariniṣṭhita\-lambaka}: Bhāskara’s name here for the altitude Sine of the highest point of the ecliptic.}
\Nt{649}{mL32.96}{middle ascendant}{\emph{madhyalagna}: Here, exceptionally, the highest point of the ecliptic, not its crossing with the meridian.}
\Nt{650}{mL32.99}{parallax in longitude}{\emph{harija}: Literally “produced by the horizon.” Nīlakaṇṭha identifies it as \emph{lambana}.}
\NtHead{pL33}{The Sphere, verse 33}{The ecliptic zenith distance}
\Nt{651}{mL33.3}{prime vertical of the ecliptic zenith distance}{\emph{dṛkkṣepasamamaṇḍala}: The circle that goes up from the ascendant through the zenith and down to the descendant. Further on it is called the vertical circle through the ascendant. It is not the due east–west circle, unless the ascendant stands due east.}
\Nt{652}{mL33.3}{Sine of the distance from the horizon to the meridian point}{\emph{kṣitijamadhyalagnāntaraguṇa}: The distance here is taken along the ecliptic, not along the meridian.}
\Nt{653}{mL33.25}{upright circle}{\emph{koṭimaṇḍala}: A circle that runs beside the ecliptic zenith circle at the same distance everywhere, as a day circle runs beside the equator.}
\Nt{654}{mL33.37}{middle-Sine circle}{\emph{madhyajyāmaṇḍala}: The horizontal section through the meridian point of the ecliptic, with the middle Sine as radius.}
\Nt{655}{mL33.48}{Use a fish at its middle}{\emph{matsya}: Two circles that cross make the shape of a fish. The line from its mouth to its tail stands at right angles to the line between their centers (\ToPr{G102}{I\,98}).}
\Nt{656}{mL33.53}{circle of the zenith distance in longitude}{\emph{dṛggatimaṇḍala}: The circle through the highest point of the ecliptic that runs parallel to the vertical circle through the ascendant. \emph{Dṛggati} is the part of the zenith distance that lies along the ecliptic; it gives the parallax in longitude (\ToPr{L081}{III\,81}). The radius of this circle is the greatest it can be.}
\Nt{657}{mL33.104}{always greater}{They are equal when the highest point of the ecliptic is on the meridian, and when the greatest ecliptic zenith distance is zero.}
\Nt{658}{mL33.148}{the inclined circle}{\emph{vikṣepamaṇḍala}: The path of the Moon, which is inclined to the ecliptic and crosses it at the two nodes (\ToPr{L106}{III\,106}).}
\Nt{659}{mL33.152}{adaptation}{\emph{prakṛti … vikṛti}: Words from the science of the offerings. The model is a rite that is told in full. An adaptation is one of which only the differences are told, and the rest is taken over from the model.}
\Nt{660}{mL33.182}{225 and the tabular Sines that follow it}{In Āryabhaṭa’s syllables: \emph{makhyādi} begins with \emph{makhi}: \emph{ma} gives 25 units, and \emph{khi} gives 2 hundreds.}
\Nt{661}{mL33.182}{details taught in different places are brought together}{\emph{guṇopasaṃhāra-nyāya}: A principle from the interpretation of the Veda: details taught in one place are to be supplied in the other places that treat the same thing. Here \emph{guṇa} is a detail, not a multiplier.}
\NtHead{pL34}{The Sphere, verse 34}{The zenith distance in longitude, and the shift of sight}
\Nt{662}{mL34.2}{shift of sight}{\emph{dṛkchāyā}: “The shadow of sight,” the parallax: how far a body is shifted because we look at it from the surface of the Earth and not from its center.}
\Nt{663}{mL34.6}{of the radius}{\emph{vyāsasya}: Literally “of the diameter”; the construction takes the complement of the ecliptic zenith distance in a circle of radius equal to half the diameter.}
\Nt{664}{mL34.6}{863}{Said in words, the last digits first: \emph{tri} = 3, \emph{ṣaḍ} = 6, \emph{dantin} = 8 elephants.}
\Nt{665}{mL34.76}{the observer’s hypotenuse}{\emph{dṛkkarṇaḥ}: The distance from the observer on the Earth’s surface to the planet, on the scale used for the construction.}
\Nt{666}{mL34.92}{the true separation in latitude}{\emph{sphuṭanatiḥ}: The net apparent separation across the ecliptic, after latitude and parallax have both been taken into account.}
\NtHead{pL35}{The Sphere, verse 35}{The correction for the latitude of the place}
\Nt{667}{mL35.25}{multiply the uncorrected Earth Sine by the difference between the day radii and divide by the true day radius}{What has to be multiplied is the Sine of the uncorrected ascensional difference, not the uncorrected Earth Sine. Then the two parts add up exactly.}
\Nt{668}{mL35.45}{\emph{pathyāvaktra} meter}{\emph{pathyāvaktra}: The regular form of the śloka, the common meter of four times eight syllables.}
\Nt{669}{mL35.54}{The quotient is 17}{Rounded: the Sine at the last interval is nearly 3,438, and 3,438 divided by 200 is 17.2.}
\Nt{670}{mL35.54}{would be off by that much}{This is far too much. If the smaller Sine is 5 and the larger one is taken \Fr{1}{2} too small, the root is off by about 54.}
\Nt{671}{mL35.65}{15}{Said in words: \emph{tithi} = 15 lunar days in a half month.}
\Nt{672}{mL35.66}{20}{Said in words: \emph{nakha} = 20 finger- and toenails.}
\NtHead{pL36}{The Sphere, verse 36}{The correction for the solstices}
\Nt{673}{mL36.2}{the reversed Sine}{\emph{utkramaṇa}: Not the Versed Sine, but the Sine of what is left of the quadrant; and by the declination the greatest one is meant. So he explains it himself (\ToPr{L090}{III\,90} to \ToPr{L091}{III\,91}).}
\Nt{674}{mL36.3}{there may still be some correction for the observer from the solstices}{At the solstice itself there is none, as he has just said and says again at \ToPr{L090}{III\,90}. He means a star near it, such as Agastya.}
\Nt{675}{mL36.29}{the wind Pravaha}{\emph{pravahavāyu}: The wind that carries the stars around without stopping.}
\Nt{676}{mL36.37}{has reached the meridian below}{\emph{niśītha}: The Sanskrit says that the one pole has reached noon and the other midnight.}
\Nt{677}{mL36.66}{the latitude-Cosine circle}{\emph{vikṣepakoṭimaṇḍala}: A circle parallel to the ecliptic, with radius equal to the Cosine of the planet’s latitude.}
\Nt{678}{mL36.88}{21,600}{Said in words, the last digits first: \emph{kha} = 0, \emph{kha} = 0, \emph{ṣaḍghana} = the cube of 6, or 216; the two zeros go in the units and tens places.}
\Nt{679}{mL36.109}{900}{Said in words, the last digits first: \emph{kha} = 0, \emph{kha} = 0, \emph{aṅka} = 9.}
\Nt{680}{mL36.109}{setting Sun}{\emph{astārkaḥ}: One of two solar longitudes displaced from the actual Sun to mark the limits of invisibility for a particular planet.}
\Nt{681}{mL36.114}{300}{Said in words, the last digits first: \emph{kha} = 0, \emph{kha} = 0, \emph{agni} = 3 fires.}
\Nt{682}{mL36.114}{12, 16, 13, 11, 8, and 15}{Said in words: \emph{sūrya} = 12, \emph{aṣṭi} = 16, \emph{viśva} = 13, \emph{rudra} = 11, \emph{aṣṭa} = 8, \emph{tithi} = 15; here these are six separate numbers.}
\Nt{683}{mL36.128}{tooth circle}{\emph{radamaṇḍalam}: The drawing circle of diameter 32, the number of teeth, and radius 16 fingerbreadths.}
\Nt{684}{mL36.140}{12}{Said in words: \emph{bhānu}, the Sun, = 12, the number of the Ādityas.}
\NtHead{pL37}{The Sphere, verse 37}{What covers what}
\Nt{685}{mL37.10}{Venus}{\emph{sitasya}: Here Sita, “the bright one,” is a name for Venus.}
\Nt{686}{mL37.10}{blending of the five elements}{\emph{pañcīkaraṇa}: “Divide each in two, and the first half again in four; join these to the second halves of the others, and each of the five is five,” says a verse that the \emph{Śabdakalpadruma} quotes (3, p. 17). So every solid thing is one half one element and an eighth part each of the four others.}
\NtHead{pL38}{The Sphere, verse 38}{The middle of an eclipse}
\Nt{687}{mL38.4}{watch}{\emph{yāmayoḥ}: Here one of the four divisions of daylight.}
\NtHead{pL39}{The Sphere, verses 39–40}{The shadow of the Earth}
\Nt{688}{mL39.5}{1,050}{In Āryabhaṭa’s syllables: \emph{ñi} = $10\times100$, \emph{la} = 50.}
\Nt{689}{mL39.5}{4,410}{In Āryabhaṭa’s syllables: \emph{ghri} = $(4+40)\times100$, \emph{ña} = 10.}
\Nt{690}{mL39.5}{the remaining 3,300}{4,410 less 1,050 is 3,360. The word for sixty is missing.}
\Nt{691}{mL39.19}{by the square root of the sum of the squares of the Sun’s true hypotenuse in yojanas and half that difference of diameters}{For a line that touches both globes the divisor is exactly the distance between the centers. His divisor is the slanting line through the ends of the two diameters.}
\Nt{692}{mL39.19}{from the Earth’s radius}{From the diameter: twice the arrow is as much as the distance falls short of it.}
\NtHead{pL41}{The Sphere, verse 42}{Half the totality}
\Nt{693}{mL41.1}{closing and opening}{\emph{nimīlanonmīlana}: The two inner contacts, marking the beginning and end of totality.}
\Nt{694}{mL41.11}{that is precisely when the bite is greatest}{The comparison shows that the bite is greater then than at the end of the half month. It does not give the exact moment of the greatest bite.}
\NtHead{pL43}{The Sphere, verse 44}{The bite at a given moment}
\Nt{695}{mL43.3}{by implication}{\emph{lakṣaṇayā}: The wording conveys the square indirectly, without naming it.}
\Nt{696}{mL43.11}{circle of the latitude upright}{\emph{vikṣepakoṭimaṇḍala}: Here “upright” is relative to the direction of the latitude, not to the observer’s vertical.}
\Nt{697}{mL43.16}{the base Sine of the Sun less the node}{\emph{pātonārkabhujāguṇaḥ}: The base arc is the arc reduced to a quadrant, reckoned here from the nearer node.}
\NtHead{pL44}{The Sphere, verse 45}{The deflection}
\Nt{698}{mL44.4}{the Sine counted from noon}{Nīlakaṇṭha reads \emph{madhyāhnāt krama-}, the Sine. Govindasvāmin (ninth century) and Someśvara (eleventh century) have \emph{madhyāhnotkrama-}, the reversed Sine, and Bhāskara I gives the rule with it in his two own books. Michio Yano (1978) takes this for what Āryabhaṭa wrote.}
\Nt{699}{mL44.32}{utkrama}{\emph{utkrama}: The word can also mean “in reverse,” and \emph{utkrama}-Sine is the Versed Sine. Our print has \emph{krama} in the verse, the word for the ordinary Sine.}
\Nt{700}{mL44.40}{225}{In Āryabhaṭa’s syllables: \emph{ma} is 25; \emph{khi} is 2 in the hundreds place.}
\Nt{701}{mL44.63}{on your left}{\emph{iḍābhāga}: The Sanskrit calls left and right by the names of two veins of the body, Iḍā and Piṅgalā.}
\Nt{702}{mL44.63}{that deflection from geographical latitude}{“From the solstices” must be meant, for that is the deflection that changes sides with the two halves of the year.}
\Nt{703}{mL44.63}{circle with \Fr{1}{70} of that radius}{\emph{saptatyaṃśavṛtta}: A seventieth of the standard radius gives the Sūryasiddhānta’s projection radius of about 49 fingerbreadths.}
\Nt{704}{mL44.63}{the tooth circle}{Said in words: there are 32 teeth.}
\Nt{705}{mL44.78}{passing on the wrong side}{\emph{ullekha; apasavya; aṃśuvimarda}: Types of planetary meeting. Passing on the wrong side means passing to the south of the other planet.}
\Nt{706}{mL44.78}{half the time of darkness in the middle}{\emph{madhyatamaskārdha}: Half the duration of the annular phase, between the two inner contacts.}
\Nt{707}{mL44.78}{a breach at the jaw, a breach at the flank, a breach at the anus}{\emph{hanubheda}, \emph{pārśvabheda}, \emph{pāyubheda}: Names for the end of an eclipse, after the side where Rāhu lets go of the disk. Varāhamihira lists ten such ways and tells what each means for people (\emph{Bṛhatsaṃhitā} 5.81).}
\Nt{708}{mL44.78}{the Saṃhitā}{\emph{saṃhitā}: The branch of the science that tells what the signs in the sky mean for people, above all Varāhamihira’s \emph{Bṛhatsaṃhitā}.}
\NtHead{pL45}{The Sphere, verse 46}{The colors of the eclipsed Moon}
\Nt{709}{mL45.21}{an inclined circle}{\emph{vikṣepamaṇḍala}: A circle for the path of the Moon or of a planet, which is inclined to the ecliptic and crosses it at the two nodes.}
\Nt{710}{mL45.43}{difference between breaths and minutes}{\emph{prāṇakalāntara}: Breaths of rising time measure rotation at the equator; the corresponding minutes along the ecliptic need not be equal in number.}
\Nt{711}{mL45.56}{3,141}{Said in words, the last digits first: the Moon is 1, Kṛta is 4, the Moon is 1, and the Rāmas are 3.}
\Nt{712}{mL45.67}{the line of its own minute}{\emph{svasvakalāmārga}: The line of latitude through the minute marking the planet’s longitude.}
\Nt{713}{mL45.121}{declination for the point a quarter circle from the planet}{\emph{koṭyapakrama}: The declination at the planet’s longitude with three signs added.}
\Nt{714}{mL45.128}{complementary day radius}{\emph{koṭisvāhorātrārdha}: The radius of the day circle that belongs to the point of the ecliptic a quarter circle away.}
\Nt{715}{mL45.155}{That gives the multiplier.}{\emph{vyāsārdhena}: Our print has \emph{dyuvyāsārdhena}, “by the day radius.” The calculation asks for the radius.}
\Nt{716}{mL45.172}{base declination}{\emph{bhujāpakrama}: The declination obtained from the Sine, rather than the Cosine, of the ecliptic longitude.}
\Nt{717}{mL45.204}{the Moon’s second true position}{\emph{dvitīyasphuṭacandraḥ}: The second of the two computed true positions; their separate uses are given at \ToPr{L126}{III\,126}.}
\Nt{718}{mL45.209}{vyatīpāta}{\emph{vyatīpāta}: The configuration defined here by a match in the Sun’s and Moon’s declinations, one increasing and the other decreasing.}
\Nt{719}{mL45.216}{from the node reckoned from the equinox}{\emph{sāyanapātāt}: The node’s longitude with the shift of the solstices taken into account.}
\Nt{720}{mL45.229}{the two poles of the inclined circle}{\emph{vikṣepamaṇḍalapārśvadvayam}: Literally its two sides; each pole is a quarter turn from the circle, as \ToPr{L118}{III\,118} specifies.}
\Nt{721}{mL45.239}{24 degrees}{Said in words: Jina stands for the 24 Jain Tīrthaṅkaras.}
\Nt{722}{mL45.286}{But if there is no shift of the solstices}{\emph{abhāve}: So the print. But the sentence goes on to use the shift. Perhaps \emph{lābhe} is meant, “once the shift has been found,” as at \ToPr{L116}{III\,116}.}
\Nt{723}{mL45.293}{time ascendant}{\emph{kālalagna}: The point of the equator that is rising at the moment. It is a measure of time, for the equator turns evenly.}
\Nt{724}{mL45.293}{8,452}{Said in words, the last digits first: Hands 2, objects of sense 5, oceans 4, great serpents 8.}
\Nt{725}{mL45.328}{\Fr{1}{180}}{Said in words, the last digits first: \emph{vyoma}, “sky,” is 0; \emph{dhṛti}, the meter, is 18.}
\Nt{726}{mL45.347}{observer’s hypotenuse}{\emph{dṛkkarṇa}: The distance from the observer to the center of the body, in contrast to its distance from the center of the Earth.}
\Nt{727}{mL45.378}{Sine of the separation between the disks}{\emph{bimbāntarālārdhajyā}: The Sine of the arc itself, not the full chord (\ToPr{L124}{III\,124}).}
\Nt{728}{mL45.435}{the two intervals between the vertical circles}{The rule that follows works with only one of them at a time, the sum or the difference.}
\Nt{729}{mL45.452}{longitude of conjunction}{\emph{yogabhāga}: The longitude assigned to a star for calculating meetings with it.}
\Nt{730}{mL45.452}{degrees of rising and setting}{\emph{udayāstamayabhāga}: For stars close to the Sun, the angular separations at which they become visible or disappear.}
\NtHead{pL46}{The Sphere, verse 47}{The eclipse that is not announced}
\Nt{731}{mL46.1}{battles of planets}{\emph{grahayuddha}: When two of the five planets, Mercury, Venus, Mars, Jupiter, and Saturn, come very close, they are said to fight. The loser stands in the south, rough, pale, and dim; the winner in the north, bright and large. “As a rule Venus wins,” says the \emph{Sūryasiddhānta} (7.21 to 23).}
\Nt{732}{mL46.8}{in the rites of the Veda}{\emph{śrautakarman}: The great offerings, which rest on the Veda itself.}
\Nt{733}{mL46.8}{putting things right}{\emph{prāyaścitta}: A rite that is added when something has gone wrong, here when an eclipse falls into an offering. “\emph{Prāyas} is the wrong and \emph{citta} its clearing away,” says an old verse.}
\Nt{734}{mL46.8}{the wording of the mantra}{\emph{mantraliṅga}: What the words of a mantra say shows what it is to be used for.}
\NtHead{pL47}{The Sphere, verse 48}{How the planets were established}
\Nt{735}{mL47.7}{lie on one and the same line}{\emph{ekasūtramadhyagatatvam}: The word for the line is literally a string; this is an alignment, not a meeting of the two bodies in space.}
\Nt{736}{mL47.17}{the books on the rites}{\emph{kalpa}: Here the books that tell how the rites are carried out, one of the limbs of the Veda. It is not the \emph{kalpa} that is a day of Brahmā.}
\Nt{737}{mL47.19}{What is remembered}{\emph{smṛti}: “Here particular works, the \emph{Sūryasiddhānta} and the others,” he says in the \emph{Jyotirmīmāṃsā}. In general it is what teachers such as Manu have written down from memory, resting on the Veda.}
\Nt{738}{mL47.19}{what is handed down}{\emph{aitihya}: “Learning, by being taught, of an eclipse, a meeting of planets, and the like that a good teacher or somebody else has seen.” So Nīlakaṇṭha explains it in his \emph{Jyotirmīmāṃsā}. That one infers, he says there, comes from seeing again and again what goes with what.}
\Nt{739}{mL47.24}{keeps the twilight}{\emph{sandhyām upāste}: He gives his whole mind to it. “In ordinary speech too,” says Śaṅkara of this word, “somebody who constantly attends on a teacher or a king is said to do this.” The next verses tell how it is done.}
\Nt{740}{mL47.24}{until light is seen again}{\emph{sajyotiṣi}: In the morning from the light of the stars until one sees the Sun, in the evening from the light of the Sun until one sees the stars, says Haradatta on Gautama’s \emph{Dharmasūtra} (2.17).}
\Nt{741}{mL47.27}{Sāvitrī}{\emph{sāvitrī}: The verse of the \emph{Ṛgveda} (3.62.10) to the Sun as Savitṛ, “the one who sets everything going” (Yāska). When a boy receives the girdle, says Manu (2.170), he is born a second time: “there the Sāvitrī is his mother, and the teacher is called his father.”}
\Nt{742}{mL47.28}{the offering for the risen Moon}{\emph{abhyuditeṣṭi}: For the case that “the offering has been measured out, and then the Moon rises in the east” (Śabara on \emph{Mīmāṃsāsūtra} 6.5.1). The new-moon offering has been begun too early, and this one puts it right.}
\Nt{743}{mL47.35}{the six Kṛttikās}{\emph{kṛttikā}: The Pleiades, the third asterism.}
\Nt{744}{mL47.35}{Vicṛtau}{\emph{vicṛtau}: “The two that untie,” two stars close together in the sting of the Scorpion.}
\Nt{745}{mL47.38}{where words and their meanings are seen}{\emph{lokyete … lokaḥ}: The explanation links the word for the ordinary world of human dealings with the verb “to see.”}
\Nt{746}{mL47.39}{the Seven Seers}{\emph{agastya}, \emph{saptarṣi}: Canopus and the Big Dipper. Agastya and the Seven Seers are the forefathers of the old families: “What descends from the seven seers, with Agastya as the eighth, is called a \emph{gotra},” says Baudhāyana.}
\Nt{747}{mL47.44}{minutes of conjunction}{\emph{yogakalā}: The longitude assigned to the star for reckoning its meetings with planets.}
\Nt{748}{mL47.54}{The digits}{\emph{kalā}: A digit is “a sixteenth part” of the Moon (Amara). From lunar day to lunar day it gains one, and in the other half of the month it loses one.}
\Nt{749}{mL47.54}{The digits pass away, not the Moon.}{In the \emph{Bhāgavatapurāṇa} (10.54.47) this is said of a person: birth and death belong to the body and not to the self, as with the digits and the Moon.}
\Nt{750}{mL47.54}{Kuhū}{\emph{kuhū}: The day of the new moon on which even the last digit is gone. When one can still see it, the day is called Sinīvālī. So says the old dictionary of Amara.}
\Nt{751}{mL47.67}{Add 40 times the number of years}{Muñjāla’s day count leaves out 357 days, 51 weeks, for every year that has passed. The 40 degrees a year put their motion back.}
\Nt{752}{mL47.67}{40}{Said in words, the last digits first: Sky = 0; Vedas = 4.}
\Nt{753}{mL47.71}{On the west side}{\emph{jaleśadiś}: The Sanskrit says: on the side of the ruler of the waters, that is, of Varuṇa.}
\Nt{754}{mL47.83}{increased by 16 and reduced by \Fr{1}{71}}{Said in words, the last digits first: \emph{nṛpa}, the 16 kings of old; \emph{eka}, 1, and \emph{aśva}, horses, 7.}
\Nt{755}{mL47.84}{21,600}{Said in words, the last digits first: \emph{kha}, \emph{kha}, the sky, 0 and 0; \emph{aṣṭi}, the meter of 16 syllables; \emph{aśvin}, the pair of Aśvins, 2.}
\Nt{756}{mL47.84}{\Fr{1}{360}}{Said in words, the last digits first: \emph{kha}, the sky, 0; \emph{ṣaḍvarga}, the square of 6, 36.}
\Nt{757}{mL47.85}{Citrā}{\emph{citrā}: The star Spica, used here to mark the Virgo–Libra boundary.}
\Nt{758}{mL47.86}{Tiṣya}{\emph{tiṣya}: Another name of the asterism Puṣya (Amara 1.3.219).}
\Nt{759}{mL47.98}{The turning point of the half-year}{The next rule uses two such points, one on either side of the apogee.}
\Nt{760}{mL47.107}{above the Sun}{\emph{upari}, \emph{adhaḥ}: “Above” the Sun is ahead of it in the order of the signs, “below” it is behind.}
\Nt{761}{mL47.108}{\Fr{5}{9} of a sign}{\emph{navāṃśa}: A ninth of a sign is 3° 20′, and five of them are 16° 40′.}
\Nt{762}{mL47.109}{25° and 18°}{Said in words: Principles = 25; the meter \emph{dhṛti} = 18. The readings are two separate quantities.}
\Nt{763}{mL47.111}{Maitra}{\emph{maitra}, \emph{kṛttikā}: The 17th asterism, Anurādhā, in the Scorpion, and the third, the Pleiades.}
\Nt{764}{mL47.113}{14 ninths of a sign}{Said in words: Śakra is Indra; the count is the 14 Indras of a day of Brahmā.}
\Nt{765}{mL47.115}{201}{In letters, the last digits first: \emph{ki} = 1, \emph{nna} = 0, \emph{rā} = 2.}
\Nt{766}{mL47.116}{13 more}{In letters, the last digits first: \emph{lo} 3, \emph{kā} 1; \emph{stu} 6, \emph{hi} 8. A nāḍikā is here a sixtieth of an asterism, 13′ 20″. So 201 and 214 of them are 2,680′ and 2,853′; half the difference is 86′ and half the sum 2,767′, the two results that he gives.}
\Nt{767}{mL47.117}{2,767}{In letters, the last digits first: \emph{sū} = 7, \emph{ta} = 6, \emph{su} = 7, \emph{ra} = 2.}
\Nt{768}{mL47.128}{old or young}{\emph{vṛddhe bāle}: These are phases of Venus’s period of visibility, not ages of the body itself.}
\Nt{769}{mL47.132}{year 237}{In letters, the last digits first: \emph{sa} 7, \emph{dgu} 3, \emph{rau} 2. In 237 years Jupiter goes around 20 times.}
\Nt{770}{mL47.133}{there are 5}{In letters, the last digits first: \emph{śa} 5, \emph{ba} 3, \emph{rai} 2; \emph{se} 7, \emph{va} 4, \emph{kā} 1; \emph{dā} 8, \emph{nai} 0; \emph{de} 8, \emph{va} 4, \emph{kī} 1. \emph{Śarāḥ}, arrows, are 5. Five times 583.92 days are 8 years less 148 nāḍikās.}
\Nt{771}{mL47.134}{24° Leo}{Said in words: \emph{jina}, the 24 Jinas of the Jains.}
\Nt{772}{mL47.137}{73′ short}{In letters, the last digits first: \emph{gā} = 3, \emph{thā} = 7.}
\Nt{773}{mL47.137}{the adjoining fifth}{A fifth of the circle, 72 degrees: that is how far the five places lie from one another.}
\Nt{774}{mL47.140}{the qualities told in the Saṃhitā}{\emph{saṃhitoktaguṇa}: Such as those that Varāhamihira tells in his \emph{Bṛhatsaṃhitā} (\ToPr{L014}{III\,14}). After this verse the print has a question mark.}
\Nt{775}{mL47.148}{948 years}{In letters, the last digits first: \emph{dai} 8, \emph{vā} 4, \emph{dhī} 9, \emph{naḥ} 0. In this time Venus’s fast apogee meets the Sun 593 times.}
\Nt{776}{mL47.148}{263 years}{In letters, the last digits first: \emph{go} = 3, \emph{ca} = 6, \emph{ra} = 2.}
\Nt{777}{mL47.149}{46 years}{In letters, the last digits first: \emph{ta} 6, \emph{ttva} 4. In 46 years Mercury makes 145 revolutions of its anomaly.}
\Nt{778}{mL47.150}{829}{In letters, the last digits first: \emph{ka} 1, \emph{viḥ} 4; \emph{śi} 5, \emph{vā} 4, \emph{ya} 1; \emph{dhā} 9, \emph{trī} 2, \emph{jaḥ} 8; \emph{kṛ} 1, \emph{ṣṇo} 5, \emph{tsa} 7, \emph{va} 4. The revolutions belong to 13, 46, and 263 years.}
\Nt{779}{mL47.151}{in 83}{In letters, the last digits first: \emph{ma} 5, \emph{nī} 0, \emph{ṣā} 6; \emph{ga} 3, \emph{jai} 8; \emph{ya} 1, \emph{tī} 6, \emph{ndre} 2; \emph{vi} 4, \emph{hva} 4, \emph{le} 3. In 605, 83, 261, and 344 years Jupiter goes around 51, 7, 22, and 29 times.}
\Nt{780}{mL47.152}{\Fr{1}{7}}{Said in words: There are 7 musical notes; here that number is the denominator.}
\Nt{781}{mL47.154}{4° and 33′}{Said in words: \emph{deva}, the 33 gods; \emph{abdhi}, the 4 oceans.}
\Nt{782}{mL47.165}{the turning points}{The turning points of the anomaly, at 90 and 270 degrees, are the ends of the odd quadrants. The junctions of its two halves, at 0 and 180 degrees, are the ends of the even ones.}
\Nt{783}{mL47.167}{118°}{In Āryabhaṭa’s syllables: \emph{d} = 18 and \emph{h} = 100, both in the units place.}
\Nt{784}{mL47.168}{17°}{Said in words: The meter \emph{atyaṣṭi} has 17 syllables.}
\Nt{785}{mL47.169}{my teacher’s teacher}{\emph{paramācārya}: Parameśvara taught his son Dāmodara, Nīlakaṇṭha’s teacher.}
\Nt{786}{mL47.171}{78°}{Said in words, the last digits first: \emph{vasu}, the Vasus, 8; \emph{turaga}, horses, 7. For the other 7 the word is \emph{parvata}, mountains.}
\Nt{787}{mL47.171}{7\,\Fr{1}{3}°}{They follow the days of the week: Sun, Moon, Mars, Mercury, Jupiter, Venus, Saturn. For the Moon it is the place of its apogee at Muñjāla’s epoch, 10 March 932. By today’s elements it stood at 7.4° then, on his own scale.}
\Nt{788}{mL47.172}{127°}{Said in words, the last digits first: Notes = 7, Suns = 12; sky = 0, the meter \emph{ākṛti} = 22; two = 2, mountains = 7, Earth = 1; clouded sky = 0, Jinas = 24.}
\Nt{789}{mL47.172}{240°}{When he quotes the verse again at \ToPr{L151}{III\,151}, Saturn has 247: \emph{adri}, mountain, 7, in place of \emph{abhra}, cloud, 0.}
\Nt{790}{mL47.173}{7 signs 10° 19′}{In letters, the last digits first: \emph{dha} = 9, \emph{nyo} = 1, \emph{jño} = 0, \emph{pi} = 1, \emph{sa} = 7; \emph{jñā} = 0, \emph{ni} = 0, \emph{pu} = 1, \emph{tre} = 2, \emph{śa} = 5. The places are minutes, degrees, and signs.}
\Nt{791}{mL47.174}{2 signs 19° 39′}{In letters, the last digits first: \emph{dhi} 9, \emph{ga} 3, \emph{ndha} 9, \emph{kā} 1, \emph{ra} 2. The words also say: “Fie on the darkness!”}
\Nt{792}{mL47.174}{7 signs 26° 37′}{In letters, the last digits first: \emph{sthū} 7, \emph{lo} 3, \emph{cca} 6, \emph{kha} 2, \emph{stha} 7. The words also say: “the rough apogee that stands in the sky.”}
\Nt{793}{mL47.174}{4,000}{In letters, the last digits first: \emph{nā} 0, \emph{nā} 0, \emph{ni} 0, \emph{bha} 4. He counts the time in quarters of a cycle: a day of Brahmā of 1,000 cycles has 4,000 of them. (Āryabhaṭa’s has 1,008 cycles, \ToPr{K006}{II\,6}.)}
\Nt{794}{mL47.175}{387, 204, 368, 900, 535, and 39}{In letters, the last digits first: \emph{sa} = 7, \emph{jja} = 8, \emph{la} = 3; \emph{vā} = 4, \emph{na} = 0, \emph{ro} = 2; \emph{da} = 8, \emph{tti} = 6, \emph{la} = 3; \emph{jñā} = 0, \emph{na} = 0, \emph{dhī} = 9; \emph{mā} = 5, \emph{rga} = 3, \emph{ṇo} = 5; \emph{dhī} = 9, \emph{ga} = 3, \emph{nu} = 0.}
\Nt{795}{mL47.175}{214, 488, 174, 903, and 662}{In letters, the last digits first: \emph{bhā} = 4, \emph{ska} = 1, \emph{ro} = 2; \emph{de} = 8, \emph{ha} = 8, \emph{vā} = 4; \emph{vā} = 4, \emph{su} = 7, \emph{ki} = 1; \emph{gā} = 3, \emph{na} = 0, \emph{dhī} = 9; \emph{ra} = 2, \emph{kṣi} = 6, \emph{to} = 6.}
\Nt{796}{mL47.176}{16, 8, 24, 11, and 22}{Said in words: \emph{aṣṭi}, the meter of 16 syllables; \emph{jina}, the 24 Jinas of the Jains; \emph{rudra}, the 11 Rudras.}
\Nt{797}{mL47.179}{780}{In letters, the last digits first: \emph{na} = 0, \emph{ha} = 8, \emph{sai} = 7.}
\Nt{798}{mL47.180}{37 revolutions}{In letters, the last digits first: \emph{dhī} 9, \emph{sthai} 7; \emph{sthū} 7, \emph{lā} 3; \emph{a} 0, \emph{sa} 7, \emph{ṅkhyā} 1; \emph{go} 3, \emph{ta} 6, \emph{lai} 3.}
\Nt{799}{mL47.181}{32 revolutions}{In letters, the last digits first: \emph{go} 3, \emph{va} 4, \emph{dhai} 9; \emph{pha} 2, \emph{la} 3; \emph{su} 7, \emph{mbha} 4.}
\Nt{800}{mL47.186}{79, 47, 32, or 15}{In letters, the last digits first: \emph{dhī} = 9, \emph{stha} = 7; \emph{sa} = 7, \emph{rva} = 4; \emph{pha} = 2, \emph{la} = 3; \emph{mā} = 5, \emph{nya} = 1.}
\Nt{801}{mL47.186}{now below it and now above}{\emph{adhaūrdhvayoḥ}: These are the years of Mars. By Āryabhaṭa’s numbers the mean Sun falls 1.4° short after 79 years, goes 7.7° beyond after 47, falls 9.1° short after 32, and goes 16.9° beyond after 15.}
\Nt{802}{mL47.195}{belonging to Brahmā}{\emph{brahmadaivata}: Seven gods take turns as rulers of the eclipses, each for six months (\ToPr{L143}{III\,143}).}
\Nt{803}{mL47.196}{the 358th full moon}{In letters, the last digits first: \emph{hi} 8, \emph{ma} 5, \emph{gau} 3. Today these 358 months, nearly 29 years, are called the inex.}
\Nt{804}{mL47.197}{10,572}{In letters, the last digits first: \emph{pra} 2, \emph{tha} 7, \emph{maṃ} 5, \emph{jñe} 0, \emph{yo} 1. By today’s values the 358 months have 10,571.95 days: just 3 nāḍikās less.}
\Nt{805}{mL47.199}{3 times 358}{In letters, the last digits first: \emph{gā} = 3, \emph{na} = 0; \emph{hi} = 8, \emph{ma} = 5, \emph{gu} = 3; \emph{to} = 6, \emph{ya} = 1, \emph{sa} = 7, \emph{ṅku} = 1, \emph{le} = 3. The numeral \emph{himagu} recurs at \ToPr{L143}{III\,143}.}
\Nt{806}{mL47.199}{223 months}{In letters, the last digits first: \emph{gi} 3, \emph{rī} 2, \emph{ndre} 2. The 223 months, 18 years and 11 days, are called the saros today.}
\Nt{807}{mL47.200}{3,263 months}{In letters, the last digits first: \emph{gī} 3, \emph{ta} 6, \emph{rā} 2, \emph{ga} 3, \emph{jña} 0.}
\Nt{808}{mL47.200}{36,358 days}{In letters, the last digits first: \emph{dha} 9, \emph{nyā} 1, the nāḍikās; \emph{hi} 8, \emph{mū} 5, \emph{la} 3, \emph{tā} 6, \emph{la} 3, \emph{jña} 0. But 3,263 lunar months are 96,358 days and 19 nāḍikās.}
\Nt{809}{mL47.201}{251 months}{In letters, the last digits first: \emph{ku} 1, \emph{mā} 5, \emph{ra} 2. For 269 they are \emph{dha} 9, \emph{rtā} 6, \emph{ra} 2.}
\Nt{810}{mL47.202}{multiplied by 13}{In letters, the last digits first: \emph{go} = 3, \emph{pa} = 1.}
\Nt{811}{mL47.205}{one of them once}{In a cycle of 3,263 months the full moon moves 2\,\Fr{1}{8}° away from the node, and each of the seven kinds is about 4° wide. So six come twice and one once, 13 in all.}
\Nt{812}{mL47.206}{about 100 times}{In 358 months the full moon moves 0.04° away from the node, and each of the seven kinds is about 4° wide.}
\Nt{813}{mL47.207}{Kubera, Varuṇa, Agni, and Yama}{Kubera is the god of riches, Varuṇa of the waters, Agni of the fire, and Yama of the dead.}
\Nt{814}{mL47.212}{9 signs 12° 33′}{In letters, the last digits first: \emph{bi} = 3, \emph{mba} = 3, \emph{śri} = 2, \emph{ye} = 1, \emph{ddha} = 9; \emph{bā} = 3, \emph{lā} = 3, \emph{pri} = 2, \emph{yā} = 1, \emph{ṅga} = 3, \emph{nā} = 0.}
\Nt{815}{mL47.213}{by 71 nāḍikās}{In letters, the last digits first: \emph{pā} = 1, \emph{rtha} = 7.}
\Nt{816}{mL47.214}{177 days, 11 nāḍikās, and 1 vināḍikā}{In letters, the last digits first: \emph{dhyā} = 1, \emph{na} = 0, \emph{dhye} = 1, \emph{ya} = 1, \emph{stha} = 7, \emph{saṃ} = 7, \emph{khyā} = 1, \emph{ni} = 0.}
\Nt{817}{mL47.215}{21\,\Fr{1}{2}}{Said in words: the half is stated directly.}
\Nt{818}{mL47.216}{day 178}{In letters, the last digits first: \emph{haṃ} 8, \emph{sā} 7, \emph{ḍhye} 1.}
\Nt{819}{mL47.217}{totality begins}{\emph{nimīlana; unmīlana}: Literally the closing and opening; these are the inner contacts, distinct from the touch and release.}
\Nt{820}{mL47.219}{176}{In letters, the last digits first: \emph{ta} = 6, \emph{cchā} = 7, \emph{yā} = 1.}
\Nt{821}{mL47.222}{5 signs 4° 54′}{In letters, the last digits first: \emph{bā} 3, \emph{la} 3, \emph{pri} 2, \emph{yaṃ} 1; \emph{su} 7, \emph{kha} 2, \emph{sa} 7, \emph{rpa} 1, \emph{ṇaṃ} 5; \emph{vai} 4, \emph{ṣṇa} 5, \emph{vaṃ} 4, \emph{nu} 0, \emph{maḥ} 5. The third angle is the difference of the first two.}
\Nt{822}{mL47.227}{of 63}{In letters, the last digits first: \emph{sa} 7, \emph{rva} 4; \emph{la} 3, \emph{tā} 6. Half a unit at a distance of 47 is seen under 37 minutes of arc, at a distance of 63 under 27: again nearly as 4 to 3.}
\Nt{823}{mL47.237}{13:}{In letters, the last digits first: \emph{lo} 3, \emph{kā} 1.}
\Nt{824}{mL47.251}{bamboo length}{\emph{vaṃśa}: A bamboo rod used as a unit for surveying the distance.}
\Nt{825}{mL47.255}{15 times}{Said in words: A half month has 15 lunar days.}
\Nt{826}{mL47.265}{6,588}{In letters, the last digits first: \emph{de} = 8, \emph{ha} = 8, \emph{mo} = 5, \emph{kṣa} = 6.}
\Nt{827}{mL47.267}{6,585}{In letters, the last digits first: \emph{ma} = 5, \emph{hī} = 8, \emph{mā} = 5, \emph{tṛ} = 6.}
\Nt{828}{mL47.269}{at an interval of 14 nāḍikās}{Said in words: Manus = 14.}
\Nt{829}{mL47.276}{circumferences}{\emph{paridhi}: The size of the Sun’s circle of high and low, counted in degrees of its orbit.}
\Nt{830}{mL47.276}{both 14° less 20′}{Said in words: \emph{manu}, the 14 Manus; \emph{nabhas}, the sky, 0, and \emph{aśvin}, the pair of Aśvins, 2. Further on \emph{tithi}, the 15 lunar days, and \emph{nakha}, the 20 nails.}
\Nt{831}{mL47.276}{in the east and in the west}{\emph{sureśavaruṇāśayoḥ}: The Sanskrit says: in the quarters of Indra and of Varuṇa.}
\Nt{832}{mL47.277}{32° less 24′}{The teeth are 32, the siddhas 24, the senses 5. So the values are 31° 36′, and 30° 44′ and 32° 28′.}
\Nt{833}{mL47.283}{Kali year}{\emph{kalyabda}: A year of Kali, the last age of the cycle. The epoch intended here is the one in Āryabhaṭīya \ToPr{K012}{II\,12}.}
\Nt{834}{mL47.287}{seed}{\emph{bīja}: A small correction that grows with the years. It is put to the old numbers, so that they agree again with what one sees.}
\Nt{835}{mL47.287}{25}{Said in words, the last digits first: \emph{bāṇa}, arrows, 5; \emph{kara}, hands, 2.}
\Nt{836}{mL47.287}{114}{Said in words, the last digits first: Manu, 14; \emph{bhūmi}, Earth, 1.}
\Nt{837}{mL47.287}{50}{Said in words, the last digits first: \emph{śūnya}, void, 0; \emph{śara}, arrows, 5.}
\Nt{838}{mL47.287}{430}{Said in words, the last digits first: \emph{kha}, space, 0; \emph{agni}, fires, 3; \emph{veda}, Vedas, 4.}
\Nt{839}{mL47.288}{50}{Said in words, the last digits first: \emph{kha}, space, 0; \emph{pañca}, 5.}
\Nt{840}{mL47.288}{180}{Said in words, the last digits first: \emph{kha}, space, 0; \emph{aṣṭa}, 8; \emph{niśākara}, Moon, 1.}
\Nt{841}{mL47.288}{21}{Said in words, the last digits first: \emph{śaśi}, Moon, 1; \emph{kara}, hands, 2.}
\Nt{842}{mL47.288}{Rāhu}{\emph{rāhu}: The place where the Moon crosses the Sun’s path going north. Rāhu’s story is at \ToPr{L004}{III\,4}. “Rāhu is not the cause of it,” says Varāhamihira of eclipses, “this is the truth of the science” (\emph{Bṛhatsaṃhitā} 5.13).}
\Nt{843}{mL47.289}{444}{In letters, the last digits first: \emph{bha} 4, \emph{va} 4, \emph{bhā} 4, \emph{nu} 0.}
\Nt{844}{mL47.289}{the Śaka year}{\emph{śaka}: These years are counted from 78 CE.}
\Nt{845}{mL47.289}{235}{In letters, the last digits first: \emph{śa} 5, \emph{ba} 3, \emph{ra} 2.}
\Nt{846}{mL47.292}{444}{In letters, the last digits first: \emph{vā} 4, \emph{bhā} 4, \emph{va} 4; \emph{g} closes the preceding syllable and is not counted.}
\Nt{847}{mL47.292}{Multiply by 9, 65, and 13}{\Fr{9}{85}, \Fr{65}{134}, and \Fr{13}{32} are nearly the same as \Fr{25}{235}, \Fr{114}{235}, and \Fr{96}{235}, by the numbers of the rule before.}
\Nt{848}{mL47.292}{9}{In letters, the last digits first: \emph{dha} 9, \emph{na} 0.}
\Nt{849}{mL47.292}{65}{In letters, the last digits first: \emph{śa} 5, \emph{ta} 6.}
\Nt{850}{mL47.292}{13}{In letters, the last digits first: \emph{la} 3, \emph{ya} 1.}
\Nt{851}{mL47.292}{85}{In letters, the last digits first: \emph{ma} 5, \emph{da} 8.}
\Nt{852}{mL47.292}{134}{In letters, the last digits first: \emph{vai} 4, \emph{la} 3, \emph{ya} 1.}
\Nt{853}{mL47.292}{32}{In letters, the last digits first: \emph{rā} 2, \emph{ga} 3.}
\Nt{854}{mL47.292}{45}{In letters, the last digits first: \emph{śo} 5, \emph{bhā} 4.}
\Nt{855}{mL47.292}{420}{In letters, the last digits first: \emph{nī} 0, \emph{rū} 2, \emph{ḍha} 4.}
\Nt{856}{mL47.292}{20}{In letters, the last digits first: \emph{na} 0, \emph{ra} 2.}
\Nt{857}{mL47.292}{47}{In letters, the last digits first: \emph{saṃ} 7, \emph{vi} 4.}
\Nt{858}{mL47.292}{153}{In letters, the last digits first: \emph{ga} 3, \emph{ṇa} 5, \emph{ka} 1.}
\Nt{859}{mL47.292}{235}{In letters, the last digits first: \emph{mā} 5, \emph{ga} 3, \emph{ra} 2.}
\Nt{860}{mL47.295}{420}{Said in words, the last digits first: \emph{nakha}, fingernails and toenails, 20; \emph{abdhi}, oceans, 4.}
\Nt{861}{mL47.295}{25}{Said in words, the last digits first: \emph{akṣa}, senses, 5; \emph{dasra}, the pair of Aśvins, 2.}
\Nt{862}{mL47.295}{114}{Said in words, the last digits first: Kṛta, the four-marked throw or age, 4; \emph{śiva}, Rudras, 11.}
\Nt{863}{mL47.295}{96}{Said in words, the last digits first: \emph{ṣaṭ}, 6; \emph{aṅka}, the nonzero digits, 9.}
\Nt{864}{mL47.295}{47}{Said in words, the last digits first: \emph{śaila}, mountains, 7; \emph{abdhi}, oceans, 4.}
\Nt{865}{mL47.295}{153}{Said in words, the last digits first: \emph{tri}, 3; \emph{pañca}, 5; \emph{ka}, Brahmā, 1.}
\Nt{866}{mL47.295}{Divide by 250}{\ToPr{L150}{III\,150} quotes other words, which give 258.}
\Nt{867}{mL47.295}{250}{Said in words, the last digits first: \emph{abhra}, empty sky, 0; \emph{śara}, arrows, 5; \emph{akṣi}, eyes, 2.}
\Nt{868}{mL47.296}{48}{Said in words, the last digits first: Stamberama, elephants of the directions, 8; \emph{ambudhi}, oceans, 4.}
\Nt{869}{mL47.296}{20}{Said in words, the last digits first: \emph{ambara}, sky, 0; \emph{locana}, eyes, 2.}
\Nt{870}{mL47.296}{430}{Said in words, the last digits first: Vyoman, sky, 0; \emph{agni}, fires, 3; \emph{veda}, Vedas, 4.}
\Nt{871}{mL47.296}{moving apogee}{\emph{calatuṅga}: Lalla’s name here for Mercury’s fast apogee.}
\Nt{872}{mL47.303}{258}{Said in words, the last digits first: \emph{aṣṭa}, 8; \emph{śara}, arrows, 5; \emph{akṣi}, eyes, 2.}
\Nt{873}{mL47.303}{421}{Said in words, the last digits first: \emph{mūrchanā}, musical modes, 21; \emph{abdhi}, oceans, 4.}
\Nt{874}{mL47.308}{the cycles of the Manu}{\emph{manuyuga}: 27\,\Fr{3}{4}, the cycles gone since the present Manu began. So Śaṅkaranārāyaṇa explains it in his commentary on the \emph{Laghubhāskarīya} (2.22), where both verses stand whole. Here only the beginning is quoted.}
\Nt{875}{mL47.308}{8, 1, 5, and 4}{Said in words: \emph{vasu} 8, \emph{eka} 1, \emph{iṣu} 5, \emph{yuga} 4.}
\Nt{876}{mL47.309}{430 minutes}{The number for Mercury (\ToPr{L150}{III\,150}).}
\Nt{877}{mL47.309}{25 minutes}{The number for the Moon (\ToPr{L150}{III\,150}).}
\Nt{878}{mL47.314}{854}{Said in words, the last digits first: Kṛta, 4; \emph{śara}, arrows, 5; \emph{vasu}, the Vasus, 8.}
\Nt{879}{mL47.316}{11 signs, 16 degrees, and 12 minutes}{Said in words, the last digits first: \emph{aja}, Rudra, 11; \emph{nṛpa}, kings, 16; \emph{arka}, Suns, 12.}
\Nt{880}{mL47.316}{11 signs, 18 degrees, and 22 minutes}{Said in words, the last digits first: \emph{bhava}, Rudra, 11; \emph{dhṛti}, the meter of 18 syllables; \emph{dvi}, 2, and \emph{yama}, twins, 2, give 22.}
\Nt{881}{mL47.317}{2, 26, and 30}{Said in words, the last digits first: \emph{dvi}, 2; \emph{utkṛti}, the meter of 26 syllables; \emph{kha}, space, 0, and \emph{agni}, fires, 3, give 30.}
\Nt{882}{mL47.317}{4, 26, and 42}{Said in words, the last digits first: Yuga, the four ages, 4; \emph{utkṛti}, 26; \emph{kara}, hands, 2, and \emph{abdhi}, oceans, 4, give 42.}
\Nt{883}{mL47.317}{0, 8, and 9}{Said in words, the last digits first: \emph{kha}, space, 0; \emph{aṣṭa}, 8; \emph{nava}, 9.}
\Nt{884}{mL47.317}{9, 28, and 49}{Said in words, the last digits first: Go, cows, 9; \emph{aṣṭāviṃśati}, 28; \emph{tāna}, musical patterns, 49.}
\Nt{885}{mL47.318}{78}{Said in words, the last digits first: \emph{vasu}, the Vasus, 8; \emph{turaga}, the Sun’s horses, 7.}
\Nt{886}{mL47.318}{7\,\Fr{1}{3}}{Said in words: Parvata, mountains, 7; \emph{satryaṃśa}, with a third.}
\Nt{887}{mL47.318}{127}{Said in words, the last digits first: \emph{svara}, notes, 7; \emph{ravi}, Suns, 12.}
\Nt{888}{mL47.318}{220}{Said in words, the last digits first: \emph{kha}, space, 0; \emph{ākṛti}, the meter of 22 syllables.}
\Nt{889}{mL47.318}{172}{Said in words, the last digits first: \emph{dvi}, 2; \emph{naga}, mountains, 7; \emph{bhū}, Earth, 1.}
\Nt{890}{mL47.318}{247}{Said in words, the last digits first: \emph{adri}, mountains, 7; \emph{jina}, Jinas, 24.}
\Nt{891}{mL47.319}{14}{Said in words: Śakra, Indra, one for each of the times of the 14 Manus.}
\Nt{892}{mL47.319}{8 signs, 9 degrees, and 56 minutes}{Said in words, the last digits first: \emph{vasu}, the Vasus, 8; \emph{nava}, 9; \emph{rasa}, tastes, 6, and \emph{iṣu}, arrows, 5, give 56.}
\Nt{893}{mL47.319}{4, 2, 8, 6, and 10}{Said in words, the last digits first: Kṛta, 4; \emph{yama}, twins, 2; \emph{vasu}, the Vasus, 8; \emph{rasa}, tastes, 6; \emph{daśaka}, 10.}
\Nt{894}{mL47.321}{1353}{Said in words, the last digits first: \emph{tri}, 3; \emph{iṣu}, arrows, 5; \emph{viśva}, the Viśve Devāḥ, “all the gods,” 13.}
\Nt{895}{mL47.330}{10 years of the gods}{\emph{divyābda}: 3,600 of our years (\ToPr{K007}{II\,7}).}
\Nt{896}{mL47.330}{sunrise system}{\emph{audayika}: The system of planetary reckoning with a sunrise epoch, as opposed to the midnight system.}
\Nt{897}{mL47.330}{21}{Said in words: \emph{mūrchanā}, the 21 musical modes.}
\Nt{898}{mL47.345}{4}{Said in words: \emph{abdhi}, oceans, 4.}
\Nt{899}{mL47.346}{Subtract 4 from Venus’s revolutions}{Jupiter is meant, as the verse says. The midnight system counts 364,220 revolutions of Jupiter in a cycle, the sunrise system 364,224.}
\Nt{900}{mL47.369}{56}{Said in words, the last digits first: \emph{ṣaṭ}, 6; \emph{akṣa}, senses, 5.}
\Nt{901}{mL47.370}{I watched the great planets for 55 years}{The end of the quotation is damaged in the print. At \ToPr{L157}{III\,157} the whole verse stands.}
\Nt{902}{mL47.383}{Nārāyaṇa the son of Parameśvara}{\emph{parameśvarātmajanārāyaṇa}: So we divide the long word. This Parameśvara, the father of his teacher, is another man of the same name.}
\Nt{903}{mL47.385}{Parahita}{\emph{parahita}: A system of astronomical calculation used in Kerala, here contrasted with calculation tested against the sky.}
\Nt{904}{mL47.403}{of the Bhṛgu line}{\emph{bhārgava}: His family traced itself back to the seer Bhṛgu.}
\Nt{905}{mL47.404}{1,653,387}{Said in words, the last digits first: \emph{sapta} 7, \emph{nāga} elephants 8, \emph{agni} fires 3, \emph{guṇa} qualities 3, \emph{iṣu} arrows 5, \emph{rasa} tastes 6, \emph{bhūmi} Earth 1.}
\Nt{906}{mL47.404}{on the bank of the Nilā}{All the days from here to the end of this verse are calculated again in \Go{sky}{the list of what they saw}.}
\Nt{907}{mL47.405}{1,655,130}{Said in words, the last digits first: \emph{śūnya} 0, \emph{agni} fires 3, \emph{bhū} Earth 1, \emph{śara} arrows 5, \emph{iṣu} arrows 5, \emph{aṅga} limbs 6, \emph{bhū} Earth 1.}
\Nt{908}{mL47.407}{On day 1,652,000}{The print has \emph{śaśi}, 1, where Parameśvara’s own book has \emph{khakha}, 0 and 0 (\emph{Siddhāntadīpikā}, Madras 1957, p. 330); with it the number has only six digits. On that morning, 23 January 1422, the Sun was partly eclipsed, by today’s calculation from 7:07 on, when it stood 9 degrees high.}
\Nt{909}{mL47.408}{40 foot-lengths}{\emph{padabhā}: The shadow of a person, measured with one’s own feet. From it one knows the time of day.}
\Nt{910}{mL47.409}{1,655,662}{Said in words, the last digits first: \emph{dvi} 2, \emph{ṣaṭ} 6, \emph{rasa} tastes 6, \emph{iṣu} arrows 5, \emph{pañca} 5, \emph{aṅga} limbs 6, \emph{vidhu} Moon 1.}
\Nt{911}{mL47.412}{1,643,524}{Said in words, the last digits first: Kṛta 4, \emph{dvi} 2, \emph{bāṇa} arrows 5, \emph{rāma} the three Rāmas 3, \emph{abdhi} oceans 4, \emph{ṣaṭ} 6, \emph{candra} Moon 1.}
\Nt{912}{mL47.414}{1,647,156}{Said in words, the last digits first: \emph{rasa} tastes 6, \emph{tithi} lunar days in a fortnight 15, \emph{adri} mountains 7, \emph{veda} Vedas 4, \emph{ṣaṭ} 6, \emph{bhūmi} Earth 1.}
\Nt{913}{mL47.414}{perhaps a quarter of a nāḍikā between them}{6 minutes. By today’s calculation the Sun was free at 17:33, and its upper edge set five minutes later.}
\Nt{914}{mL47.415}{1,648,722}{Said in words, the last digits first: \emph{dvi} 2, \emph{akṣi} eyes 2, \emph{adri} mountains 7, \emph{aṣṭa} 8, \emph{abdhi} oceans 4, \emph{ṣaṭ} 6, \emph{candra} Moon 1.}
\Nt{915}{mL47.416}{1,655,484}{Said in words, the last digits first: \emph{abdhi} oceans 4, \emph{nāga} elephants 8, \emph{abdhi} oceans 4, \emph{pañca} 5, \emph{iṣu} arrows 5, \emph{aṅga} limbs 6, \emph{eka} 1.}
\Nt{916}{mL47.417}{1,655,647}{Said in words, the last digits first: \emph{adri} mountains 7, \emph{abdhi} oceans 4, \emph{ṣaṭ} 6, \emph{pañca} 5, \emph{bāṇa} arrows 5, \emph{aṅga} limbs 6, \emph{eka} 1.}
\Nt{917}{mL47.417}{15}{Said in words: \emph{tithi}, the 15 lunar days in a fortnight.}
\Nt{918}{mL47.418}{1,655,293}{Said in words, the last digits first: \emph{rāma} the three Rāmas 3, \emph{randhra} bodily openings 9, \emph{yama} twins 2, \emph{prāṇa} vital breaths 5, \emph{bāṇa} arrows 5, \emph{ṣaṭ} 6, \emph{śaśi} Moon 1.}
\Nt{919}{mL47.419}{1,652,694}{Said in words, the last digits first: \emph{veda} Vedas 4, \emph{randhra} bodily openings 9, \emph{rasa} tastes 6, \emph{akṣi} eyes 2, \emph{iṣu} arrows 5, \emph{rasa} tastes 6, \emph{śītāṃśu} Moon 1.}
\Nt{920}{mL47.420}{1,654,614}{Said in words, the last digits first: Manu 14, \emph{aṅga} limbs 6, \emph{abdhi} oceans 4, \emph{iṣu} arrows 5, \emph{ṣaṭ} 6, \emph{candra} Moon 1.}
\Nt{921}{mL47.420}{1,653,403}{Said in words, the last digits first: \emph{tri} 3, \emph{kha} space 0, \emph{abdhi} oceans 4, \emph{tri} 3, \emph{iṣu} arrows 5, \emph{rasa} tastes 6, \emph{indu} Moon 1.}
\Nt{922}{mL47.423}{1,651,700}{Said in words, the last digits first: Vyoman sky 0, \emph{śūnya} void 0, \emph{adri} mountains 7, \emph{candra} Moon 1, \emph{iṣu} arrows 5, \emph{rasa} tastes 6, \emph{bhūmi} Earth 1.}
\Nt{923}{mL47.423}{6}{Said in words: \emph{rasa}, the six tastes.}
\Nt{924}{mL47.423}{4}{Said in words: \emph{veda}, the four Vedas.}
\Nt{925}{mL47.423}{57}{Said in words, the last digits first: \emph{svara}, musical notes, 7; \emph{iṣu}, arrows, 5.}
\Nt{926}{mL47.423}{in Cancer}{Parameśvara’s own book has \emph{karkaṭe}, in Cancer, too (Madras 1957, p. 331). By today’s values the apogee stood half a circle away that day, 10 degrees in Capricorn on his scale. K. V. Sarma (1985) and K. Chandra Hari (2003) put Capricorn.}
\Nt{927}{mL47.424}{23}{Said in words, the last digits first: \emph{tri}, 3; \emph{yama}, twins, 2.}
\Nt{928}{mL47.424}{55}{Said in words, the last digits first: \emph{prāṇa}, vital breaths, 5; \emph{śara}, arrows, 5.}
\Nt{929}{mL47.425}{After my teachers had gone to the world of the gods}{The eclipse is that of 6 March 1467 (\ToPr{L157}{III\,157}). Parameśvara had watched the sky since the end of the 14th century, so we take it that Nīlakaṇṭha speaks here himself. He was 22 then.}
\Nt{930}{mL47.426}{the shrine of Nāvā}{\emph{nāvākṣetra}: Probably Tirunavaya on the river Nilā, not far from his village.}
\Nt{931}{mL47.426}{1,668,478}{In letters, the last digits first: \emph{haṃ} 8, \emph{so} 7, \emph{vi} 4, \emph{ha} 8, \emph{ta} 6, \emph{tā} 6, \emph{po} 1. The words also say that the Sun’s heat was checked; the following no means “our”.}
\Nt{932}{mL47.426}{4,568}{Counted from the beginning of Kali; it is the year 1467 CE. In letters, the last digits first: \emph{hi} 8, \emph{taḥ} 6, \emph{śi} 5, \emph{vaḥ} 4. The words also say that the year was a kind and good one.}
\Nt{933}{mL47.427}{The southern part was seen}{By today’s calculation a rim in the south stayed bright only where the equinoctial shadow is less than 2.2 fingerbreadths. Farther north it was the southern part that was covered; perhaps that is meant.}
\Nt{934}{mL47.427}{the equinoctial shadow}{\emph{palāṅgula}: The noon shadow of a gnomon of 12 fingerbreadths on the day of the equinox, which tells how far north a place lies.}
\Nt{935}{mL47.427}{3}{Said in words: \emph{tripura}, the three cities.}
\Nt{936}{mL47.428}{the northern part}{By today’s calculation the eclipse was total on this coast from about 10\,\Fr{1}{2} to 12 degrees of latitude, at the mouth of the Nilā too. At Gokarṇa, at 14\,\Fr{1}{2} degrees, a rim in the north stayed in sight.}
\Nt{937}{mL47.430}{1,655,380}{In letters, the last digits first: \emph{a} 0, \emph{jo} 8, \emph{ga} 3, \emph{ṇe} 5, \emph{śa} 5, \emph{tu} 6, \emph{lye} 1.}
\Nt{938}{mL47.431}{in the same place as the Moon}{\emph{candrasama}, “equal to the Moon”: in longitude. By today’s calculation the two had the same longitude at 3:34 that night. In latitude they were 5.6 degrees apart.}
\Nt{939}{mL47.431}{1,657,771}{In letters, the last digits first: \emph{pā} 1, \emph{rtho} 7, \emph{sau} 7, \emph{so} 7, \emph{ma} 5, \emph{tu} 6, \emph{lye} 1. The elided a is not counted.}
\Nt{940}{mL47.432}{Saturn}{By today’s calculation it was Mars that stood beside the Moon that morning, 1.8 degrees away. Saturn was 33 degrees off. The weekday fits the number of the day.}
\Nt{941}{mL47.432}{1,654,143}{In letters, the last digits first: \emph{ga} 3, \emph{rbhe} 4, \emph{syād} 1, \emph{vi} 4, \emph{ṣṇu} 5, \emph{tu} 6, \emph{lye} 1.}
\Nt{942}{mL47.433}{1,638,204}{In letters, the last digits first: \emph{va} 4, \emph{ne} 0, \emph{rā} 2, \emph{ja} 8, \emph{ga} 3, \emph{tā} 6, \emph{ḍhye} 1.}
\Nt{943}{mL47.433}{seen in the east}{By today’s calculation Mercury stood 21 degrees east of the Sun, and it could be seen in the evening, in the west. Either “in the east” means on the east side of the Sun, or a word of the verse is wrong.}
\Nt{944}{mL47.434}{On day 1,652,783}{The print has \emph{soma}, 57, the word of \ToPr{L158}{III\,158}, where we read \emph{rāma}, 52. Day 1,657,783 was a Saturday, and the Moon stood 60 degrees from Jupiter. Day 1,652,783 was a Thursday, 16 March 1424, and its dawn ends the night after Wednesday, as he says. By today’s calculation the Moon and Jupiter set within two minutes of each other, 40 minutes after sunrise.}
\Nt{945}{mL47.434}{1,652,783}{In letters, the last digits first: \emph{ga} 3, \emph{jo} 8, \emph{sau} 7, \emph{rā} 2, \emph{ma} 5, \emph{tu} 6, \emph{lye} 1.}
\Nt{946}{mL47.436}{1,653,168}{In letters, the last digits first: \emph{dā} 8, \emph{tā} 6, \emph{yo} 1, \emph{ga} 3, \emph{śa} 5, \emph{tā} 6, \emph{ḍhye} 1.}
\Nt{947}{mL47.436}{Saturn was seen covered by the Moon’s disk}{By today’s calculation Saturn still stood 0.4 degrees outside the edge of the Moon at that time. The Moon covered it from 6:33 to 7:10, and the Sun had risen at 5:50.}
\Nt{948}{mL47.437}{4}{Said in words: \emph{veda}, the four Vedas.}
\Nt{949}{mL47.437}{1,657,023}{In letters, the last digits first: \emph{go} 3, \emph{tra} 2, \emph{jñaḥ} 0, \emph{sa} 7, \emph{ma} 5, \emph{tu} 6, \emph{lye} 1.}
\Nt{950}{mL47.438}{the disks of Saturn and Mars touch}{By today’s calculation 0.12 degrees lay between them that evening, a quarter of the Moon’s width.}
\Nt{951}{mL47.439}{1,677,546}{In letters, the last digits first: \emph{tā} 6, \emph{ve} 4, \emph{ṇe} 5, \emph{sa} 7, \emph{tsu} 7, \emph{tu} 6, \emph{lyau} 1.}
\Nt{952}{mL47.439}{1,680,002}{In letters, the last digits first: \emph{rā} 2, \emph{jñā} 0, \emph{nu} 0, \emph{nno} 0, \emph{ha} 8, \emph{nta} 6, \emph{jyok} 1.}
\Nt{953}{mL47.439}{1,667,324}{In letters, the last digits first: \emph{dvau} 4, \emph{kha} 2, \emph{gau} 3, \emph{sa} 7, \emph{ktau} 6, \emph{ce} 6, \emph{ḍyau} 1. The words describe two laudable sky-goers joined together.}
\Nt{954}{mL47.439}{1,678,851}{In letters, the last digits first: \emph{dyauḥ} 1, \emph{ma} 5, \emph{nda} 8, \emph{hā} 8, \emph{si} 7, \emph{tā} 6, \emph{ḍhyā} 1. The words picture the sky smiling gently.}
\Nt{955}{mL47.439}{Saturn and Venus met}{On day 1,678,851 they stood on opposite sides of the sky. Michio Yano (2019) reads 3 for 8, day 1,673,851: before sunrise on 20 November 1481 the two were 0.1 degrees apart. The number is told in a word whose letters stand for digits, and one letter would do it: \emph{lāsita}, “dancing,” for \emph{hāsita}, “smiling.”}
\NtHead{pL48}{The Sphere, verse 49}{The jewel of true knowledge}
\Nt{956}{mL48.2}{the deity}{\emph{devatā}: “The Self-existent,” say Sūryadeva and Parameśvara, and Nīlakaṇṭha below (\ToPr{L159}{III\,159}). But they differ. For Sūryadeva and Parameśvara the science was taught from there, and Āryabhaṭa only made it known. Nīlakaṇṭha, in his \emph{Jyotirmīmāṃsā}, on this very verse: “The deity’s kindness is only the cause of the clearness of the mind. Nor would Brahmā or the Sun come himself and teach.”}
\Nt{957}{mL48.3}{giant fish}{\emph{timiṅgila}: “It swallows the \emph{timi},” says the \emph{Śabdakalpadruma} (2, p. 618), and the \emph{timi} is itself “a fish of the sea with a huge body.”}
\Nt{958}{mL48.7}{astronomer}{\emph{daivajña}: “One who knows what is to come,” one of Amara’s four words for the astronomer (2.7.959). He tells the right times for the rites, and that takes more than doing the sums.}
\Nt{959}{mL48.16}{rites laid down in the Veda and the remembered teachings}{\emph{śrautasmārtakarmāṇi}: The great offerings rest on the Veda; the rites of the house, the twilight, and the rest on the remembered teachings.}
\Nt{960}{mL48.21}{astronomer}{\emph{sāṃvatsara}: “The man of the year,” another of Amara’s words for him (2.7.959). He makes the calendar.}
\Nt{961}{mL48.22}{a clod of earth at the city gate}{\emph{loṣṭa}: Now and then such a wish comes true by chance, explains Utpala, and so does what ignorant people say (on \emph{Bṛhatsaṃhitā} 2).}
\Nt{962}{mL48.23}{one who only points at the stars}{\emph{nakṣatrasūcaka}: \ToPr{L160}{III\,160} tells who is meant.}
\Nt{963}{mL48.23}{Blind Darkness}{\emph{andhatāmisra}: One of the 21 places in the world below that Manu lists (4.88).}
\Nt{964}{mL48.27}{spoils the row at the meal}{\emph{paṅktidūṣaka}: When Brahmins are invited to a meal for the ancestors, one man in the row who should not be there spoils it for all. The opposite is one whose presence makes the whole row good, and of him Garga says: “who knows mathematics, birth charts, and signs well.”}
\Nt{965}{mL48.28}{have no trust}{\emph{aśraddadhāna}: Without \emph{śraddhā}, the clear and quiet mind (Vyāsa on \emph{Yogasūtra} 1.20) with which one takes up a teaching. Sūryadeva says that Āryabhaṭa names Kusumapura in his first verse to show that people there who know mathematics trust this knowledge, so that others may trust it too.}
\NtHead{pL49}{The Sphere, verse 50}{The name of the book}
\Nt{966}{mL49.1}{end with a good promise}{\emph{maṅgala}: So Patañjali says on Pāṇini 1.3.1 of treatises that have a good promise at the beginning, in the middle, and at the end. The verse that follows looks like a threat, and Nīlakaṇṭha has to show how it can be a good promise (\ToPr{L163}{III\,163}).}
\Nt{967}{mL49.1}{sows in them the fear}{\emph{bheda}: The third of the four ways to get the better of an enemy: kind words, gifts, sowing fear and discord, and punishment. The fourth follows at \ToPr{L163}{III\,163}.}
\Nt{968}{mL49.1}{consequences they cannot see}{\emph{adṛṣṭa}: Here the loss of the good they have done, and of their life.}
\Nt{969}{mL49.3}{because it came from my mouth}{Here and at \ToPr{L162}{III\,162} Nīlakaṇṭha lets Āryabhaṭa speak.}
\Nt{970}{mL49.9}{read into things}{\emph{āropita}: As when a rope that is not made out in the dark is taken for a snake, or for a trickle of water. Once it is made out, says Gauḍapāda, that idea is gone, and only the rope is there.}
\Nt{971}{mL49.9}{phonetics}{\emph{śikṣā}: How the sounds of the Veda are to be spoken.}
\Nt{972}{mL49.9}{the subsidiary limbs}{\emph{upāṅga}: The four sciences that are counted beside the Vedas and their six limbs: the Purāṇas, reasoning, Mīmāṃsā, and the books of dharma (\emph{Yājñavalkyasmṛti} 1.3).}
\Nt{973}{mL49.13}{Mīmāṃsā}{\emph{mīmāṃsā}: The study that finds out by argument what the Veda tells one to do.}
\Nt{974}{mL49.19}{\emph{vidyāsthānas}}{\emph{sthāna}: “A place, a foundation.” What the knowledge stands on is not the book that sets it out.}
\Nt{975}{mL49.20}{pictured as a man}{\emph{vedapuruṣa}: The \emph{Pāṇinīyaśikṣā} (41 to 42) gives him limb by limb: meter is his feet, the books on the rites his hands, astronomy his eyes, the explaining of words his ears, phonetics his nose, and grammar his mouth. Sūryadeva quotes it at the beginning of his commentary.}
\Nt{976}{mL49.23}{the Upaniṣads}{\emph{rahasya}: “What is taught in private.” Medhātithi and Kullūka explain the word in Manu (2.140) as the Upaniṣads.}
\Nt{977}{mL49.24}{the instruction to study one’s own Veda}{\emph{svādhyāyavidhi}: “A Brahmin is to study and to know the Veda with its six limbs, and to ask for no further reason,” says Patañjali, as something handed down.}
\Nt{978}{mL49.29}{knowledge of the stars}{\emph{jyotirjñāna}: It tells the times for the rites, and also what the signs in the sky mean.}
\Nt{979}{mL49.32}{the rules on what does good}{\emph{dharmasūtra}: Books in short rules on how to live, such as those of Gautama and Āpastamba. \emph{Dharma} is “just what brings about the better,” says Śabara.}
\Nt{980}{mL49.37}{a “shame on you.”}{\emph{dhigdaṇḍa}: From the \emph{Mahābhārata} (12.259.19 to 20). King Dyumatsena says it to his son, who wants nobody put to death. Long ago, says the king, people were gentle and mostly truthful, did little harm, and were seldom angry.}
\Nt{981}{mL49.43}{The Brahmins’ punishment is in their speech}{The line is not in our text of Manu. In the \emph{Mahābhārata} (12.15.9) Arjuna says it to his brother, who no longer wants to be king.}
\Nt{982}{mL49.43}{Kṣatriya}{\emph{kṣatriya}: “To protect the people, to give, to make offerings, to study, and not to cling to the things of the senses: that, in short, is for the Kṣatriya” (\emph{Laws of Manu} 1.89).}
\Nt{983}{mL49.50}{Gained by hard discipline}{\emph{tapobhir āptam}: “May the exact system of the man from Aśmaka, gained by hard discipline, last long in the world for its good qualities. And may Bhaṭa’s pupils live long, free from stain, with their enemies, the passions, overcome” (\emph{Mahābhāskarīya} 1.3). Discipline here is bearing hunger and thirst, cold and heat, and the like.}
\Nt{984}{mL49.65}{One who studies this treatise}{\emph{idaṃ śāstram adhīyānaḥ}: Manu says of his own book (1.104) that a Brahmin who studies it and is strict in what he has resolved “is never stained by wrongs of mind, speech, or body.”}
\NtHead{pL50}{The Sphere}{The end of the commentary}
\Nt{985}{mL50.2}{Śaṅkara}{\emph{śaṅkara}: His younger brother, who taught too (\ToPr{G160}{I\,156}). Nīlakaṇṭha puts the book into his hands, so that it may live on, says K. V. Sarma.}
\Nt{986}{mL50.6}{the center lies higher than that}{The Sanskrit does not say what lies higher. We take it to be the center from which the motion is reckoned: for the other planets that is not the center of the Earth.}
\Nt{987}{mL50.7}{the maker of the commentary too}{\emph{bhāṣyakṛt}: If this verse is Nīlakaṇṭha’s own, he bows to an older commentator. It can also be the verse of somebody who copied the book.}

\Ptitle{formulas}{His rules in today’s notation}{AFTER THE TEXT}{His rules in today’s notation}{परिशिष्टम्}{सूत्राणि}
\Full{What Nīlakaṇṭha says in words, written as one would write it today. The formulas are ours, and so are the letters in them. The Sine, the Versed Sine, and the Cosine with a capital are lengths in a circle with the Radius \(R\); \(\sin\) and \(\cos\) are those of today.}
\NtHead{pG04}{Mathematics, verse 4}{The square root}
\Ft{1}{mG04.17}{$d=\max\{j\in\{0,\ldots,9\}:j(20p+j)\le 100r+b\}$}{Next root digit given the root already obtained $p$, the remainder $r$, and the next pair of digits $b$.}{}
\Ft{2}{mG04.83}{$(a\,10^{i-1})(b\,10^{j-1})=ab\,10^{i+j-2}$}{The partial product starts at place $i+j-1$, counting the units as place 1.}{}
\Ft{3}{mG04.126}{$(a+b)^2=a^2+2ab+b^2$}{Squaring a number split into two parts.}{}
\Ft{4}{mG04.198}{$(n+1)^2-n^2=2n+1$, $n=0,1,2,\ldots$}{Successive differences of squares form the series of odd numbers.}{}
\Ft{5}{mG04.211}{$\sqrt{a/b}\approx\frac{\lfloor\sqrt{m^2ab}\rfloor}{mb}$}{Approximation for numerator $a$ and denominator $b$, using the whole-number root after scaling by the chosen square $m^2$.}{}
\Ft{6}{mG04.281}{$\frac{m_2}{d_2}\left(\frac{m_1}{d_1}x\right)=\frac{m_1m_2}{d_1d_2}x$}{Combining two applications of the rule of three.}{}
\Ft{7}{mG04.303}{$d_{\mathrm{approx}}=s\left(1+\frac13+\frac1{3\cdot4}-\frac1{3\cdot4\cdot34}\right)=\frac{577}{408}s$}{Baudhāyana’s approximate diagonal for a square of side $s$.}{}
\Ft{8}{mG04.317}{$q=\frac{u^2-N}{2u}$, $(u-q)^2=N+q^2$}{Refining an overestimate $u$ of the root; the square of the correction is the new excess.}{}
\Ft{9}{mG04.325}{$a_n=a_1+(n-1)d$}{Last term of an arithmetic series with common difference $d$.}{}
\Ft{10}{mG04.335}{$\frac{b^2-a^2}{b-a}=a+b=2\left(\frac{a+b}{2}\right)$ $(a\ne b)$}{The rate over an interval is twice the root at its midpoint.}{}
\Ft{11}{mG04.372}{$p'=60p+q$, $r'=60^2r-2(60p)q-q^2$}{One step in sexagesimal root extraction, with current root $p$, remainder $r$, and next digit $q$.}{}
\Ft{12}{mG04.382}{$\sqrt{a^2+b^2}=a+q$, $b^2=q(2a+q)$}{Start with the known larger root $a$ instead of squaring both quantities.}{}
\Ft{13}{mG04.388}{$\sum_{k=1}^{n}(2k-1)=n^2$}{The first $n$ odd numbers make a square of side $n$.}{}
\NtHead{pG05}{Mathematics, verse 5}{The cube root}
\Ft{14}{mG05.54}{$(a+b)^3=a^3+3a^2b+3ab^2+b^3$}{The four terms of the cube of a number split in two.}{}
\Ft{15}{mG05.70}{$p_{\mathrm{cube}}=3p-2$}{With units numbered 1, this gives the starting place for cubing a digit in place $p$; it does not count digits carried into higher places.}{}
\Ft{16}{mG05.189}{$(a+b)^3=a^3+b^3+3ab(a+b)$}{The six pieces outside the two cubes are joined into three equal pairs.}{}
\Ft{17}{mG05.193}{$n^3=n(n-h)(n+h)+nh^2$}{The two volumes after cutting off and repositioning a slice of width $h$.}{}
\NtHead{pG06}{Mathematics, verse 6}{The area of a triangle and the volume of a pyramid}
\Ft{18}{mG06.47}{$x^2-y^2=(x+y)(x-y)$}{Difference of two squares.}{}
\Ft{19}{mG06.50}{$x^2+y^2=2xy+(x-y)^2$}{Sum of two squares in terms of the product and difference.}{}
\Ft{20}{mG06.69}{$(p,q)=\left(\frac{g^2+a^2-b^2}{2g},\frac{g^2-a^2+b^2}{2g}\right)$}{The two ground segments in \ToPr{G029}{I\,29}, for ground $g$ and sides $a\ge b$, when the foot lies on the ground.}{}
\Ft{21}{mG06.76}{$h=\sqrt{s^2-(s/2)^2}=\frac{\sqrt{3}}{2}s$}{Altitude of an equilateral triangle of side $s$.}{}
\Ft{22}{mG06.230}{$VO:OM=2:1$}{The crossing $O$ divides the median from the corner $V$ to the midpoint $M$ in the ratio $2:1$.}{}
\Ft{23}{mG06.278}{$H^2=\frac{2}{3}a^2$, $H=a\sqrt{\frac{2}{3}}$}{Height $H$ of the regular pyramid with six edges of length $a$.}{}
\NtHead{pG10}{Mathematics, verse 10}{The circumference of a circle}
\Ft{24}{mG10.8}{$C/D\notin\mathbb Q$}{Incommensurability of the circumference and diameter.}{}
\NtHead{pG11}{Mathematics, verse 11}{The Sines from triangles and quadrilaterals}
\Ft{25}{mG11.58}{$S(\theta/2)=\tfrac12\sqrt{S(\theta)^2+(R-C(\theta))^2}=\sqrt{R(R-C(\theta))/2}$}{Halving the arc using the Sine $S$ and Cosine $C$.}{}
\Ft{26}{mG11.72}{$V_n=R-S_{24-n}$, $V_n-V_{n-1}=S_{25-n}-S_{24-n}$ $(1\le n\le24)$}{Versed Sines $V_n$ accumulate the tabular Sine differences in reverse order.}{}
\Ft{27}{mG11.86}{$C\approx384R\sin(\pi/192)$}{The circumference is approximated by the perimeter of the inscribed 192-gon.}{}
\NtHead{pG12}{Mathematics, verse 12}{The Sines from their differences}
\Ft{28}{mG12.64}{$\bigl(S(m+\delta/2)-S(m-\delta/2),\,C(m-\delta/2)-C(m+\delta/2)\bigr)=\frac{F}{R}\bigl(C(m),S(m)\bigr)$}{The two projections of the full chord $F$ of a step $\delta$ with midpoint $m$.}{}
\Ft{29}{mG12.170}{$D_n-D_{n+1}=\frac{F^2}{R^2}S_n$, $\frac{F^2}{R^2}=4\sin^2(\delta/2)=\frac{D_1-D_2}{S_1}$}{The difference of successive Sine differences $D_n=S_n-S_{n-1}$, for step $\delta$ and its full chord $F$.}{}
\Ft{30}{mG12.194}{$S_{n-1}=S_n-\left(D_{n+1}+\frac{2D_N}{R}S_n\right)$, $D_N=R-S_{N-1}$}{The reverse recurrence using the last Sine difference, at $S_N=R$.}{}
\Ft{31}{mG12.203}{$(m',d')=(k,kd/m)\ \text{or}\ (km/d,k)$}{Either the new multiplier or the new divisor can be set to the chosen value $k$.}{}
\Ft{32}{mG12.209}{$S_{i-1}=2S_i-S_{i+1}-(2h/R)S_i$}{Backward recurrence for equal arc steps; $h$ is the first arrow, or the Versed Sine of one step.}{}
\Ft{33}{mG12.247}{$(S',C')\approx\bigl(S+x(C-xS/2),\,C-x(S+xC/2)\bigr)$, $x=d/R$}{Mādhava’s two-step interpolation; $S,C$ are the tabular Sine and Cosine and $d$ is the signed arc length from the tabular division.}{}
\Ft{34}{mG12.337}{$S'\approx S+x\bigl(C-\tfrac{x}{2}(S+\tfrac{x}{4}(C-\tfrac{x}{8}S))\bigr)$, $x=d/R$}{Four successive applications of the rule of three, at an eighth, a quarter, a half, and the whole of the signed interval $d$.}{}
\Ft{35}{mG12.347}{$\Delta_\delta^k S(t)=(2\sin(\delta/2))^k S(t+k\delta/2+k\pi/2)$, $S(t)=R\sin t$, $\Delta_\delta S(t)=S(t+\delta)-S(t)$}{Successive differences on an equally spaced grid alternate between Cosines and Sines, with the appropriate signs.}{}
\Ft{36}{mG12.354}{$S(a\pm b)=\bigl(S(a)C(b)\pm C(a)S(b)\bigr)/R$}{The Sines of the sum and difference of two arcs.}{}
\Ft{37}{mG12.510}{$\ell\approx\sqrt{S^2+\tfrac43h^2}$, $S=R\sin(\ell/R)$, $h=R(1-\cos(\ell/R))$}{Short-arc approximation from the Sine and its arrow; $\ell$ is the length of the half arc subtended by the full chord.}{}
\Ft{38}{mG12.546}{$(\text{base},\text{upright},\text{hypotenuse})=(|a^2-b^2|,2ab,a^2+b^2)$}{Construction of a right triangle from two chosen numbers without extracting a square root.}{}
\Ft{39}{mG12.606}{$(a',b',R')=(2ab,b^2-a^2,a^2+b^2)$, $0<a\le b$, $R'=R^2$}{The doubled-arc Sine and Cosine after rescaling; $a,b$ are the original base and upright.}{}
\Ft{40}{mG12.789}{$S(\alpha\pm\beta)=\dfrac{S(\alpha)C(\beta)\pm S(\beta)C(\alpha)}{R}$}{Mādhava’s rule for Sines of the sum and difference of two arcs.}{}
\Ft{41}{mG12.852}{$(b,R)=(n,n+1)\ \Longrightarrow\ (a',b',R')=(2n+1,\,2n(n+1),\,2n(n+1)+1)$}{Choosing the upright and hypotenuse keeps their difference equal to 1 at every step.}{}
\Ft{42}{mG12.896}{$S_0=0$, $d_n=S_n-S_{n-1}$, $d_{n+1}=d_n-q_n$, $S_{n+1}=S_n+d_{n+1}$, $q_n=S_n/S_1$}{The tabular recurrence, with $q_n$ the quotient used in the computation.}{}
\Ft{43}{mG12.915}{$E(\theta)=R(\theta-\sin\theta)\sim R\theta^3/6$, $E(\theta/2)\sim E(\theta)/8$ $(\theta\to0)$}{The small-arc error is cubic to leading order, so doubling the half-arc error gives one quarter of the original error to that order.}{}
\Ft{44}{mG12.920}{$S(\theta\pm\theta/2)=\dfrac{(R-h)S(\theta)\pm(c/2)C(\theta)}{R}$, $c=2S(\theta/2)$, $h=R-C(\theta/2)$}{The two midpoint Sines from the first Sine and the full chord $c$ with arrow $h$.}{}
\Ft{45}{mG12.929}{$C(h/2)\approx R-\frac{S(h)^2}{8R}$}{The starting value for the midpoint Cosine when the first Sine is taken equal to its arc; $S$ and $C$ denote Sine and Cosine.}{}
\Ft{46}{mG12.940}{$S(b)-S(a)=\frac{2S((b-a)/2)\,C((a+b)/2)}{R}$, $V(b)-V(a)=\frac{2S((b-a)/2)\,S((a+b)/2)}{R}$}{Sine and arrow differences from the full chord and the Sines at the midpoint; $V(x)=R-C(x)$ is the Versed Sine.}{}
\Ft{47}{mG12.1017}{$V(30^\circ+h)-V(30^\circ-h)=S(h)=S(60^\circ+h)-S(60^\circ-h)$, $0\le h\le30^\circ$}{The arrow difference across the end of the first sign, and the equivalent rule for extending the Sine table into the third sign.}{}
\Ft{48}{mG12.1028}{$y=x(1\pm a/b)\ \Longrightarrow\ x=y\bigl(1\mp a/(b\pm a)\bigr)$}{Reversing the addition or subtraction of a fraction of a quantity.}{}
\Ft{49}{mG12.1137}{$s_0=0$, $s_{n+1}=\frac{S^2}{2R-s_n}$}{Successive values of the arrow $s$ for a given Sine $S$.}{}
\Ft{50}{mG12.1137}{$2S(h/2)=\sqrt{S(h)^2+s^2}$, $s=R-C(h)$}{The full chord of $h$ from its base Sine and arrow; $h$ is half the arc subtended by that Sine taken as a half-chord.}{}
\Ft{51}{mG12.1190}{$S(\alpha\pm\beta)=\sqrt{S(\alpha)^2-H^2}\ \pm\sqrt{S(\beta)^2-H^2}$, $H=\frac{S(\alpha)S(\beta)}{R}$, $0\le\beta\le\alpha\le90^\circ$}{Mādhava’s sum and difference rule using the same perpendicular $H$ for both Sines.}{}
\NtHead{pG16}{Mathematics, verse 16}{Two shadows, and the square of the hypotenuse}
\Ft{52}{mG16.39}{$\frac{T}{s_2-s_1}=\frac{u_i}{s_i}=\frac{H}{g}=\frac{\ell_i}{\sqrt{g^2+s_i^2}}$, $i=1,2$}{Common scale factor: T is the gap between the shadow tips, s the shadow lengths, g the gnomon, and u, H, and $\ell$ the large uprights, base, and hypotenuses.}{}
\Ft{53}{mG16.90}{$d_i=\frac{D\,s_i}{s_2-s_1}$, $i=1,2$}{Distances d from the lampstand to the gnomons, from their separation D and their shadow lengths.}{}
\NtHead{pG17}{Mathematics, verse 17}{The arrows of a circle}
\Ft{54}{mG17.16}{$2R=h+y^2/h$}{Diameter from the Sine $y$ and either nonzero arrow $h$.}{}
\Ft{55}{mG17.20}{$a(\theta)=c(\theta)^2/(2R)$, $c(\theta)=2R\sin(\theta/2)$, $a(\theta)=R(1-\cos\theta)$}{The full chord spans the arc of angle $\theta$; the arrow at that arc is the sagitta of the arc of angle $2\theta$.}{}
\Ft{56}{mG17.27}{$y(\theta/2)=\sqrt{(R/2)a(\theta)}$, $y(\theta)=R\sin\theta$}{Sine of a half arc from the arrow at the original arc.}{}
\Ft{57}{mG17.44}{$y(\theta/2)^2=\bigl(y(\theta)^2+a(\theta)^2\bigr)/4$}{Halving an arc by using both its Sine and its arrow.}{}
\Ft{58}{mG17.86}{$a(\theta/2)^2/a(\theta)^2>1/16$,}{and the ratio goes to $1/16$ when $\theta$ goes to 0. The arrow squares approach successive sixteenths from above.}{}
\Ft{59}{mG17.148}{$\sum_{k=1}^{\infty}A/d^k=A/(d-1)$, $d>1$}{Sum of the infinite succession of parts, excluding the original whole.}{}
\Ft{60}{mG17.161}{$A/3-\sum_{k=1}^{n}A/4^k=A/(12\cdot4^{n-1})$, $n\ge1$}{Shortfall from a third after finitely many successive quarters.}{}
\Ft{61}{mG17.180}{$2^n$}{Number of patterns of heavy and light syllables in a line of $n$ syllables.}{}
\Ft{62}{mG17.196}{$\sum_{k=0}^{n-1}q^k=(q^n-1)/(q-1)$, $q>1$}{Sum of a finite geometric progression starting at 1.}{}
\Ft{63}{mG17.244}{$\ell\approx\sqrt{y^2+\tfrac43a^2}$, $y=R\sin(\ell/R)$, $a=R(1-\cos(\ell/R))$}{Small-arc length from its Sine and arrow; the approximation falls short.}{}
\Ft{64}{mG17.268}{$\ell-y=(\ell^2-y^2)/(\ell+y)$}{Exact conversion of a difference of squares into the arc–Sine difference.}{}
\Ft{65}{mG17.293}{$\ell-y\approx c^3/(6R^2)$}{Small-arc correction using the cube of the full chord.}{}
\Ft{66}{mG17.305}{$y\approx\ell-\ell^3/(6R^2)$}{Cubic Sine approximation using the remaining arc itself.}{}
\Ft{67}{mG17.335}{$u=\frac{2a}{\pi R}$, $S(a)\approx a-u^3\bigl(c_0-u^2(c_1-u^2(c_2-u^2(c_3-u^2c_4)))\bigr)$}{Mādhava’s nested Sine approximation. The last arc is a quadrant, and the coefficients $c_0$ through $c_4$ are the five numbers in reverse order.}{}
\Ft{68}{mG17.495}{$(a+b+c)^2=a^2+b^2+c^2+2ab+2ac+2bc$}{The nine pieces of the square, with $a,b,c$ the values of the three places.}{}
\NtHead{pG18}{Mathematics, verse 18}{Two circles that overlap}
\Ft{69}{mG18.64}{$\frac{s_L}{s_S}=\frac{D_S-s_S}{D_L-s_L}=\frac{D_S-g}{D_L-g}$, $g=s_L+s_S$}{The two proportionalities, with $L$ and $S$ labeling the larger and smaller circles, $s$ their arrows, and $g$ the bite.}{}
\Ft{70}{mG18.153}{$J_i=Rh/r_i$, $a_i=(r_i/R)\operatorname{arc}_R(J_i)$}{Scale the common half-chord $h$ to the Radius, then scale the corresponding half arc back to the disk of radius $r_i$.}{}
\Ft{71}{mG18.178}{$A_{\mathrm{sector}}=ra$}{Sector area, with $a$ the half arc length.}{}
\Ft{72}{mG18.216}{$A_{\mathrm{seized}}=\sum_{i=1}^{2}\bigl[r_i a_i-h(r_i-s_i)\bigr]$}{The sum of the two segment areas, with half arcs $a_i$, common half-chord $h$, and signed distances $r_i-s_i$.}{}
\NtHead{pG20}{Mathematics, verse 20}{The number of terms}
\Ft{73}{mG20.63}{$4xy+(x-y)^2=(x+y)^2$}{Area identity for the square made from four rectangles of sides $x$ and $y$ and the central square.}{}
\NtHead{pG21}{Mathematics, verse 21}{The pile}
\Ft{74}{mG21.10}{$P_n=\sum_{k=1}^{n}\sum_{j=1}^{k}j$}{The pile is the sum of the successive partial sums.}{}
\NtHead{pG22}{Mathematics, verse 22}{The piles of squares and of cubes}
\Ft{75}{mG22.154}{$T_n^2-T_{n-1}^2=n^3$, $T_n=\sum_{j=1}^{n}j$}{The pieces outside the smaller square make one cube.}{}
\NtHead{pG25}{Mathematics, verse 25}{Interest on interest}
\Ft{76}{mG25.44}{$J=tI^2/C$}{Interest $J$ earned by one period’s interest $I$, over $t$ periods at the same simple rate $I/C$ on capital $C$.}{}
\Ft{77}{mG25.62}{$I=(\sqrt{tJS+J^2/4}-J/2)/t$, $S=C+I$}{Finding the first interest $I$ when the capital with its interest $S$, the second interest $J$, and the time $t$ are known.}{}
\NtHead{pG26}{Mathematics, verse 26}{The rule of three}
\Ft{78}{mG26.48}{$F_w=MF/w$}{Inverse rule of three: the measure $M$ gives fruit $F$, and the wish $w$ gives fruit $F_w$.}{}
\NtHead{pG27}{Mathematics, verse 27}{Fractions}
\Ft{79}{mG27.11}{$\frac{(a/b)(c/d)}{e/f}=\frac{acf}{bde}$}{The commentary specifies which factors go into the new dividend and which into the new divisor.}{}
\NtHead{pG32}{Mathematics, verses 32–33}{The grinding}
\Ft{80}{mG32.22}{$a m+(r_+-r_-)\equiv0\pmod b$}{The condition for choosing $m$, where $a,b$ are what is left of the divisors with the greater and smaller remainders.}{}
\Ft{81}{mG32.74}{$a x\pm c=b y$}{The remainder $c$ is the difference between the products; the plus sign is for a shortfall, the minus for an excess.}{}
\Ft{82}{mG32.98}{$N=a x+r_a=b y+r_b$}{The same two counts $x,y$ give the quotients for the number $N$ with the two prescribed remainders.}{}
\Ft{83}{mG32.147}{$\gcd(a,b)=\gcd(b,a\bmod b)=r_{\mathrm{last\ nonzero}}$}{Each division preserves the common divisors, so the last nonzero remainder is the greatest common divisor.}{}
\Ft{84}{mG32.173}{$a x+c=b y\ \text{has integer solutions}\ \Longleftrightarrow\ \gcd(a,b)\mid c$}{The additive must be a multiple of the greatest common divisor.}{}
\Ft{85}{mG32.193}{$r_n=Bn\bmod H$, $r_{n+H}=r_n$, $\{r_1,\ldots,r_H\}=\{0,\ldots,H-1\}$}{With reduced revolution and day counts $B,H$, one cycle runs through every remainder.}{}
\Ft{86}{mG32.198}{$(n,q)\mapsto(n+kH,q+kB)$}{The same remainder returns after $k$ more cycles, with $B$ more revolutions for each cycle.}{}
\Ft{87}{mG32.238}{$r_k=(-1)^k(Bn_k-Hq_k)$}{For the paired counts of days and revolutions $n_k,q_k$ at each division, an odd-step remainder is a shortfall and an even-step remainder an excess.}{}
\Ft{88}{mG32.256}{$A=kB+a$, $an=Bq+r\ \Longrightarrow\ An=B(q+kn)+r$}{Restoring the quotient after reducing the dividend.}{}
\Ft{89}{mG32.263}{$Au-Bv=\varepsilon,\ \varepsilon=\pm1\ \Longrightarrow\ A(su)-B(sv)=\varepsilon s$}{Scaling the solution for a unit remainder.}{}
\Ft{90}{mG32.306}{$B=a_1A+r_1$, $mr_1=tA+\delta\ \Longrightarrow\ A(ma_1+t)=mB-\delta$}{Reconstructing the multiplier after the first division; the sign of $\delta$ distinguishes a remainder still to go from an elapsed remainder.}{}
\Ft{91}{mG32.318}{$B=a_1A+r_1$, $mA=tr_1+\rho\ \Longrightarrow\ A(a_1t+m)=tB+\rho$}{The reconstruction when the dividend is multiplied before the second division.}{}
\Ft{92}{mG32.421}{$B=a_1A+r_1$, $A=a_2r_1+r_2$, $mr_2-s=tr_1\ \Longrightarrow\ n=m(a_1a_2+1)+ta_1$, $An-(ma_2+t)B=s$}{Reconstructing the multiplier for an elapsed remainder $s$ after the second division.}{}
\Ft{93}{mG32.430}{$An-Bq=s\ \Longrightarrow\ A(n-kB)-B(q-kA)=s$}{Removing whole cycles preserves the remainder.}{}
\NtHead{pK02}{The Reckoning of Time, verse 3}{Meetings and vyatīpātas}
\Ft{94}{mK02.1}{$T_{\mathrm{meet}}=T_{\mathrm{cycle}}/|N_1-N_2|$, $N_1\ne N_2$}{The interval between successive meetings from the number of meetings per cycle.}{}
\NtHead{pK03}{The Reckoning of Time, verse 4}{High and low, and the years of Jupiter}
\Ft{95}{mK03.24}{$Y=(12J+s)\bmod 60$,}{where $J$ counts completed Jovian revolutions and $s$ counts signs traversed in the current revolution. The index in the 60-year cycle beginning with Vijaya.}{}
\NtHead{pK04}{The Reckoning of Time, verse 5}{Years, months, and days}
\Ft{96}{mK04.21}{$D_{\mathrm{civil}}=N_{\mathrm{Earth}}-N_{\mathrm{Sun}}$}{Civil days counted by the returns of the Sun relative to the turning Earth.}{}
\NtHead{pK05}{The Reckoning of Time, verse 6}{Intercalary months and omitted days}
\Ft{97}{mK05.3}{$M_{\mathrm{intercalary}}=N_{\mathrm{Moon}}-13N_{\mathrm{Sun}}$}{With both counts taken over one cycle, each solar revolution accounts for one synodic month lost and 12 solar months.}{}
\Ft{98}{mK05.9}{$T=\Delta\lambda/12^\circ$}{Elapsed lunar days from the Moon’s eastward advance relative to the Sun.}{}
\NtHead{pK06}{The Reckoning of Time, verses 7–8}{The years of people, of the ancestors, and of the gods}
\Ft{99}{mK06.28}{$Y_{12}=Y/\gcd(|N_1|,|N_2|)$}{The first common completion for two bodies starting together and making $N_1,N_2$ revolutions in the full cycle $Y$.}{}
\NtHead{pK07}{The Reckoning of Time, verse 9}{The rise and the decline of a cycle}
\Ft{100}{mK07.19}{$t_k=kY/|N_1-N_2|$}{Times of the intervening meetings after an initial meeting, with signed revolution counts over $Y$.}{}
\Ft{101}{mK07.90}{$P_0=160'\,S_1/R$, $P=P_0(1+s/(R-H))$, $C=P\,S_2/R$}{$S_1,S_2$ are the two base Sines, $s$ the arrow, and $H$ the Moon’s hypotenuse. The final sign is assigned by the halves of the circle in \ToPr{K011}{II\,11}.}{}
\NtHead{pK08}{The Reckoning of Time, verse 10}{When Āryabhaṭa was twenty-three}
\Ft{102}{mK08.8}{$\lambda_{\mathrm{Kali}}=360^\circ\operatorname{frac}(3N/4)$, $\lambda_{\mathrm{unequal}}=360^\circ\operatorname{frac}(9N/10)$}{The two epoch constants retain only the fractional part of the revolutions $N$ accumulated over the respective elapsed fractions of a cycle.}{}
\Ft{103}{mK08.28}{$\theta=3't$, $b=\min_{k\in\mathbb Z}|\theta-180^\circ k|$, $|\Delta|=3b/10$}{For $t$ solar years from zero, fold the mean arc onto its base and take three tenths to obtain the magnitude of the shift.}{}
\Ft{104}{mK08.85}{$\epsilon=(\delta_{\mathrm{north}}-\delta_{\mathrm{south}})/2$}{The greatest declination is half the solstitial separation, with the southern declination taken as negative.}{}
\Ft{105}{mK08.129}{$M_{\mathrm{rise}}(t)-M_{\mathrm{midnight}}(t)=tL(1/D_{\mathrm{rise}}-1/D_{\mathrm{midnight}})$}{After agreement, the difference accumulates at the difference of the daily rates; $L$ is the common total of arcminutes in a cycle.}{}
\NtHead{pK10}{The Reckoning of Time, verses 12–15}{The orbits and their order}
\Ft{106}{mK10.57}{$C_{\rm sky}=216{,}000\,n_{\rm Moon}$, $C_p=C_{\rm sky}/n_p$}{The revolution counts $n$ are for a cycle; the circumferences $C$ are in yojanas.}{}
\Ft{107}{mK10.61}{$q_p=\dfrac{C_{\rm sky}}{D}\dfrac{A}{C_p}$}{The mean number of turns $q_p$ after $A$ civil days, with $D$ civil days in a cycle.}{}
\Ft{108}{mK10.152}{$p=p_{\rm even}+(p_{\rm odd}-p_{\rm even})J/R$}{Interpolation of the epicycle circumference using the Sine $J$ of the base.}{}
\NtHead{pK11}{The Reckoning of Time, verse 16}{The rulers of the hours and of the days}
\Ft{109}{mK11.11}{$r_m=(2\lfloor A/30\rfloor+1)\bmod 7$, $r_y=(3\lfloor A/360\rfloor+1)\bmod 7$}{Rulers of civil months and years from the elapsed civil-day count $A$; the Sun is counted first.}{}
\Ft{110}{mK11.29}{$M=S+\lfloor SI/S_y\rfloor$}{Whole lunar months $M$ from solar months $S$, with $I$ intercalary months and $S_y$ solar months per cycle.}{}
\Ft{111}{mK11.38}{$A=T-\lfloor TO/L\rfloor$}{Civil days $A$ from lunar days $T$, with $O$ omitted lunar days and $L$ lunar days per cycle.}{}
\NtHead{pK12}{The Reckoning of Time, verses 17–21}{Eccentric circles and circles of high and low}
\Ft{112}{mK12.80}{$H=\sqrt{(R\sin A)^2+(R\cos A+e)^2}$, $\lambda=\varpi+\operatorname{atan2}(R\sin A,R\cos A+e)$}{The eccentric construction gives the distance $H$ and true longitude $\lambda$ from anomaly $A$, apogee longitude $\varpi$, and offset $e$.}{}
\Ft{113}{mK12.86}{$e_0=Rp/360$, $e_{n+1}=e_0H(e_n)/R$}{Slow eccentric iteration, with $p$ the true circumference in degrees and $H(e_n)$ the hypotenuse for the current offset.}{}
\Ft{114}{mK12.133}{$\overrightarrow{MP}=\overrightarrow{OC}$, $|OC|=e$}{The vector from the mean planet $M$ to the true planet $P$ equals the offset from the orbit center $O$ to the eccentric center $C$.}{}
\Ft{115}{mK12.176}{$B=-e\sin A$, $U=R+e\cos A$, $\lambda=\bar\lambda+\operatorname{atan2}(B,U)$}{In the circle-of-high-and-low construction, the signed base $B$ and upright $U$ give the true longitude from the mean longitude $\bar\lambda$.}{}
\Ft{116}{mK12.264}{$\bigl(b_0H/R\bigr)R/H=b_0$}{The two scalings of the base result $b_0$ cancel in the slow correction.}{}
\Ft{117}{mK12.296}{$\frac{b}{B}=\frac{u}{U}=\frac{e}{R}=\frac{p}{360}$}{Similar triangles give the ratios of the base result $b$ and upright result $u$ to the anomaly base $B$ and upright $U$; $p$ is the circumference of the circle of high and low in degrees.}{}
\Ft{118}{mK12.333}{$(b,u)=\frac{p}{360^\circ}(R\sin a,R\cos a)$}{Base and upright results for circumference $p$ in degrees and anomaly $a$ reduced to its quadrant.}{}
\Ft{119}{mK12.365}{$H=R^2/H_{\mathrm{inv}}$}{Conversion from the inverse hypotenuse to the hypotenuse in mean-orbit units.}{}
\Ft{120}{mK12.373}{$H_{\mathrm{inv}}=\sqrt{R^2-b^2}\mp u$}{Mādhava’s inverse hypotenuse from the mean anomaly, with subtraction in the Capricorn half and addition in the Cancer half.}{}
\Ft{121}{mK12.377}{$H=R\,\frac{\sin M}{\sin T}$ $(\sin T\ne0)$}{Hypotenuse from the Sines of the mean and true anomalies $M$ and $T$; the same rule is given at \ToPr{K047}{II\,47}.}{}
\Ft{122}{mK12.388}{$H_{\mathrm{apogee}}=\frac{80}{73}R$, $H_{\mathrm{perigee}}=\frac{80}{87}R$}{Lunar hypotenuses at the two apses, retaining the factors of the common vanishing Sine.}{}
\Ft{123}{mK12.396}{$s_{\mathrm{noon}}=\frac{C_1\pm5c_{1/2}/s_{\mathrm{eq}}}{D-10}$}{Midday shadow from the first ascensional Sine $C_1$, the desired half difference $c_{1/2}$, the equinoctial shadow $s_{\mathrm{eq}}$, and the day length $D$.}{}
\Ft{124}{mK12.403}{$H_{\mathrm{inv}}=\sqrt{(R\sin T)^2+(R\cos T-e)^2}$, $M=\operatorname{atan2}(R\sin T,R\cos T-e)\pmod{2\pi}$}{Inverse hypotenuse and quadrant of the mean anomaly $M$, from the true anomaly $T$ and the greatest result $e$.}{}
\Ft{125}{mK12.410}{$M=T+\arcsin(e\sin T/H_{\mathrm{inv}})$}{Mādhava’s alternative recovery of the mean anomaly by adding the signed arc of the correction to the true anomaly.}{}
\Ft{126}{mK12.444}{$\lambda_{\mathrm{tm}}=\lambda_{\mathrm{true}}-\arcsin\!\left(\frac{p_f}{360^\circ}\sin(U_f-\lambda_{\mathrm{true}})\right)$}{Undoing the fast correction with fast circumference $p_f$ and fast apogee $U_f$, without a hypotenuse.}{}
\Ft{127}{mK12.526}{$d=\sqrt{(H_m+u_f)^2+b_f^2}$, $\lambda_{\mathrm{true}}=\lambda_{\mathrm{tm}}+\arcsin(b_f/d)$}{Fast correction with slow hypotenuse $H_m$ and signed fast results $u_f,b_f$, all in mean-orbit units.}{}
\NtHead{pK13}{The Reckoning of Time, verses 22–25}{From the mean planet to the true one}
\Ft{128}{mK13.15}{$v_h=R\bar v/h$}{Daily motion from the hypotenuse $h$, with $\bar v$ the mean daily motion.}{}
\Ft{129}{mK13.16}{$h=R\ \Longleftrightarrow\ (\bar M+M_{\mathrm{true}})/2\equiv90^\circ\pmod{180^\circ}$}{The crossings for a nonzero offset of equal-radius circles; the two anomalies are measured from the same apogee and taken on the same turn.}{}
\Ft{130}{mK13.25}{$v_J=\bar v\pm\bar v\,(d_j/\Delta)(C/80)$}{The tabular Sine rule, with current Sine difference $d_j$, arc interval $\Delta$, and circumference $C$ on the 80-part scale.}{}
\Ft{131}{mK13.39}{$b=(F/R)J$, $h=J\ \Longrightarrow\ Rb/h=F$}{At the fast maximum the hypotenuse equals the Sine $J$, so the scaled base result equals the greatest result $F$.}{}
\Ft{132}{mK13.44}{$\lambda_{n+1}=\lambda_{\mathrm{tm}}+\arcsin\!\bigl((C/360)\sin(\lambda_{\mathrm a}-\lambda_n)\bigr)$}{Successive fast corrections to the same true mean position, with fast apogee $\lambda_{\mathrm a}$ and circumference $C$ in degrees.}{}
\Ft{133}{mK13.58}{$(b_h,k_h,F_h)=(h/R)(b_R,k_R,F_R)$}{The slow-circle results scale with the hypotenuse when measured in fixed orbit-circle minutes.}{}
\Ft{134}{mK13.70}{$h=R^2/r_{\mathrm{inv}}$}{Convert the orbit radius found by working backward into the slow hypotenuse.}{}
\Ft{135}{mK13.109}{$J(m\Delta+u)=\sum_{i=1}^{m}d_i+(u/\Delta)d_{m+1}$, $\Delta=225'$}{Linear interpolation with Sine differences; reversing their order gives the Versed Sine.}{}
\Ft{136}{mK13.167}{$dJ/ds=K/R$, $J=R\sin M$, $K=R\cos M$, $s=RM$}{The tangent projection gives the instantaneous change in Sine per change in arc, with $M$ in radians.}{}
\Ft{137}{mK13.174}{$v_{\mathrm{inst}}(t)=D\,d\lambda(t)/dt$}{The instantaneous rate expressed as the motion it would produce in one civil day $D$.}{}
\Ft{138}{mK13.198}{$v=\bar v\pm v_M\,k/\sqrt{R^2-b^2}$}{Instantaneous true motion from the base result $b$, upright result $k$, and daily anomaly motion $v_M$; plus in the Cancer half.}{}
\Ft{139}{mK13.218}{$h_P=R\pm k+k^2/R$, $v_P=R\bar v/h_P$}{Parameśvara’s adjusted hypotenuse, with $k$ the upright magnitude and the plus sign in the Capricorn half.}{}
\Ft{140}{mK13.233}{$d_\odot=\tfrac59\,v_\odot{\left(1+\tfrac1{240}\right)}$, $d_{\mathrm{Moon}}=\tfrac1{25}\,v_{\mathrm{Moon}}{\left(1-\tfrac1{240}\right)}$}{A shortcut for the size of the disks in minutes, from the daily motions found with the hypotenuse; the correction of a quarter is counted in seconds.}{}
\NtHead{pL02}{The Sphere, verse 2}{What moves on the ecliptic}
\Ft{141}{mL02.1}{$b=R\sin24^\circ$, $d=2R\sin12^\circ$}{The perpendicular projection and the tip-to-tip chord at greatest declination.}{}
\NtHead{pL03}{The Sphere, verse 3}{The latitudes of the Moon and the planets}
\Ft{142}{mL03.53}{$H=\sqrt{M^2-b^2}$, $K_f=\sqrt{(H+u_f)^2+s_f^2}$}{With latitude $b$ in mean-orbit minutes, use the projected slow hypotenuse $H$ in place of $M$ for the fast triangle; $u_f,s_f$ are the signed fast results.}{}
\Ft{143}{mL03.81}{$b_s=B\,S_R(\lambda_m-\Omega)/R$, $b=Mb_s/R$, $D=\sqrt{K_f^2+b^2}$, $b_{\rm true}=Mb_s/D$}{The two changes of scale for latitude: $B$ is greatest latitude, $S_R(x)=R\sin x$, and $\lambda_m,\Omega$ are true mean longitude and node.}{}
\Ft{144}{mL03.117}{$\lambda_m=\bar\lambda-\arcsin\!\bigl((c_m/360)\sin(\bar\lambda-A_m)\bigr)$}{The slow correction to the planet’s own mean longitude, with slow apogee $A_m$ and slow circumference $c_m$.}{}
\Ft{145}{mL03.127}{$r_f=360R/c_f$, $K_f=\sqrt{(r_f+u)^2+s^2}$, $\lambda=\bar\lambda_\odot+\arcsin(s/K_f)$}{The single fast correction to the mean Sun, with corrected circumference $c_f$ and signed results $s,u$ formed using the latitude upright, or the slow hypotenuse at a node.}{}
\Ft{146}{mL03.130}{$D_{\rm yojana}=(Q/R)\sqrt{K_f^2+b^2}$}{Conversion to yojanas, where $Q$ is the mean distance in yojanas.}{}
\Ft{147}{mL03.158}{$b_\mathrm{Moon}=B\,S_R(\lambda_\mathrm{Moon}-\Omega)/R$}{The accepted lunar rule uses the true longitude and the fixed Radius.}{}
\Ft{148}{mL03.168}{$b_\mathrm{alt}=B\,S_R(\bar\lambda_\mathrm{Moon}-\Omega)/M$}{The alternative lunar rule considered here and rejected by comparison with eclipses.}{}
\Ft{149}{mL03.200}{$K_4=\sqrt{(R+u_f)^2+s_f^2}$, $b_{\rm true}=B\,S_R(\lambda_m-\Omega)/K_4$}{The fourth-hypotenuse divisor in the method described here, as distinct from the full Earth-to-planet distance used earlier.}{}
\NtHead{pL05}{The Sphere, verse 5}{Light and shadow on the globes}
\Ft{150}{mL05.104}{$\lambda_{S,*}=\lambda_S+\arcsin\!\left(\frac{d_M\sin a}{\sqrt{d_S^2+d_M^2+2d_Sd_M\cos a}}\right)$}{Fast correction for the Sun referred to the Moon; $d_S,d_M$ are the true distances and $a$ is the anomaly used to set the sign.}{}
\Ft{151}{mL05.107}{$w=\frac{D}{2}\bigl[1-\cos(\lambda_M-\lambda_{S,*})\bigr]$}{Width of the bright part along the apparent diameter $D$, not the illuminated area.}{}
\Ft{152}{mL05.124}{$r_{\mathrm{hl}}=160\,\lvert\cos(\lambda_S-\lambda_A)\rvert$}{Radius of the circle of high and low as a function of the Sun’s distance from the Moon’s apogee $\lambda_A$; the cosine’s sign determines which apogee to use.}{}
\NtHead{pL14}{The Sphere, verse 14}{Laṅkā and Ujjayinī}
\Ft{153}{mL14.8}{$\lambda_{\mathrm{local}}=\lambda_{\mathrm{ref}}+\dot\lambda\,(t_{\mathrm{local}}-t_{\mathrm{ref}})$}{Correction from reference sunrise to local sunrise; the time difference is negative to the east.}{}
\NtHead{pL15}{The Sphere, verse 15}{How much of the sky is seen}
\Ft{154}{mL15.11}{$g=R\,r_{\oplus}/d$}{Altitude Sine at half-rising or half-setting; $r_{\oplus}$ is the Earth’s radius and $d$ the true orbital radius.}{}
\NtHead{pL18}{The Sphere, verse 18}{The circles of the observer}
\Ft{155}{mL18.27}{$\Delta z=h+\frac{r_{\oplus}h}{r_{\oplus}+h}$}{Vertical drop from eye height $h$ to the point of tangency on an Earth of radius $r_{\oplus}$.}{}
\NtHead{pL23}{The Sphere, verse 23}{The half shell of the sphere}
\Ft{156}{mL23.47}{$\Delta p=ms/C_\varphi$, $\Delta t=60s/C_\varphi$, $C_\varphi=2\pi r_{\oplus}\cos\varphi$}{Longitude corrections in position and in nāḍikās for a distance $s$ along the local parallel, with daily motion $m$.}{}
\NtHead{pL24}{The Sphere, verse 24}{The day circle}
\Ft{157}{mL24.3}{$S_\delta=S_\varepsilon S_\lambda/R$}{Sine of declination from the Sines of the obliquity and ecliptic longitude.}{}
\Ft{158}{mL24.25}{$d=S\sin\theta=S\,d_{\max}/R$, $d_{\max}=R\sin\theta$}{Distance to the other disk for equal concentric disks inclined by $\theta$, with $S$ measured from their common diameter.}{}
\NtHead{pL26}{The Sphere, verse 26}{The Earth Sine}
\Ft{159}{mL26.56}{$E_{\mathrm{day}}=RE/\rho$, $t=\dfrac{21{,}600}{2\pi}\arcsin(E/\rho)$}{Rescaling the Earth Sine $E$ to the day circle of radius $\rho$, then finding the interval $t$ in breaths.}{}
\NtHead{pL27}{The Sphere, verse 27}{The rising of the signs elsewhere}
\Ft{160}{mL27.34}{$t_{\mathrm{rise}}\equiv\alpha-\dfrac{21{,}600}{2\pi}\arcsin(\tan\phi\,\tan\delta)\pmod{21{,}600}$}{The four quadrant rules in one expression: $\alpha$ is right ascension in breaths, $\phi$ geographical latitude, and $\delta$ signed declination.}{}
\Ft{161}{mL27.42}{$m_{n+1}=m_0+\dfrac{v}{21{,}600}\bigl(t_{\mathrm{rise}}(\lambda(m_n))-t_0\bigr)$}{Iteration for the mean Sun at sunrise: $m_0,t_0$ are the mean position and sidereal time at the mean epoch, $v$ is daily motion, and $\lambda(m_n)$ is the true position from the current estimate.}{}
\Ft{162}{mL27.49}{$\dfrac{B}{C}=1+\dfrac{S}{C}$, $\operatorname{frac}(nB/C)=\operatorname{frac}(nS/C)$}{Sidereal days per mean civil day, and the elapsed fraction after $n$ days; $B,C,S$ count Earth revolutions, civil days, and Sun revolutions in the cycle.}{}
\Ft{163}{mL27.98}{$\Delta\lambda=225\,b/B$}{Linear interpolation within a tabular arc: $B$ is its rising time in breaths and $b$ the breaths spent traversing the fraction.}{}
\NtHead{pL28}{The Sphere, verse 28}{The height of the Sun from the time of day}
\Ft{164}{mL28.35}{$g=R(\cos\phi\cos\delta\cos H+\sin\phi\sin\delta)$}{The altitude Sine $g$ after adding or subtracting the horizon correction; $H$ is hour angle from the meridian.}{}
\NtHead{pL30}{The Sphere, verse 30}{Where the Sun rises and sets}
\Ft{165}{mL30.22}{$A=R\sin\delta/\cos\phi$}{The signed amplitude Sine for any body, using its true declination, including the effect of latitude.}{}
\Ft{166}{mL30.54}{$U=\rho\sin H$}{The east–west component on the sphere, with day radius $\rho$ and hour angle $H$ taken positive toward the east.}{}
\Ft{167}{mL30.85}{$y=12\tan\phi-kA/R$}{The shadow tip’s northward coordinate in fingerbreadths; $k$ is the shadow hypotenuse, and $A$ the signed amplitude Sine. At the equinox $A=0$.}{}
\Ft{168}{mL30.114}{$d=\dfrac{k}{R\cos\phi}\lvert D_2-D_1\rvert$}{The shift of the eastern point in fingerbreadths; $k$ is the shadow hypotenuse and $D_1,D_2$ are the earlier and later declination Sines.}{}
\NtHead{pL31}{The Sphere, verse 31}{The Sun due east or due west}
\Ft{169}{mL31.29}{$G_{\mathrm{pv}}=R\,d/a$, $d=R\sin\delta$, $a=R\sin\phi$, $0<\delta<\phi$}{The prime-vertical gnomon directly from the declination Sine.}{}
\Ft{170}{mL31.35}{$C_{\mathrm{pv}}=12R/G_{\mathrm{pv}}=12a/d=p\ell/d$, $p=12\tan\phi$, $\ell=R\cos\phi$}{Equivalent rules for the shadow hypotenuse, including the form in \ToPr{L065}{III\,65}.}{}
\Ft{171}{mL31.57}{$C_{\mathrm{pv}}=C_{\mathrm{noon}}\,p/(p-s_{\mathrm{noon}})$}{The prime-vertical hypotenuse from the measured noon shadow and its hypotenuse.}{}
\Ft{172}{mL31.67}{$B=G_{\mathrm{pv}}a/d_{\max}$, $\lambda=\arcsin(B/R)\ \text{or}\ \pi-\arcsin(B/R)$}{The Sun’s longitude from the observed gnomon, in the two possible quadrants.}{}
\Ft{173}{mL31.97}{$H=\arccos\!\left(Bd_{\max}\ell/(RDa)\right)$, $D=R\cos\delta$}{The hour angle at the crossing; its minutes of arc give the breaths from noon.}{}
\NtHead{pL32}{The Sphere, verse 32}{The Sun at noon}
\Ft{174}{mL32.3}{$G_{\mathrm{noon}}=(D\ell+ad)/R$, $d=R\sin\delta$}{The noon gnomon, with north declination positive and south declination negative.}{}
\Ft{175}{mL32.15}{$T_0=R+A_c$, $T=T_0-R(1-\cos H)$, $G=G_{\mathrm{noon}}T/T_0$}{The time Sine and the gnomon at hour angle $H$, with $A_c$ the signed Sine of the ascensional difference.}{}
\Ft{176}{mL32.15}{$C=C_{\mathrm{noon}}\,T_0/T$}{The shadow hypotenuse varies inversely with the time Sine.}{}
\Ft{177}{mL32.26}{$f_w=m f_m/w$}{The inverse rule of three, with measure $m$ and wish $w$.}{}
\Ft{178}{mL32.27}{$C_1J_1=C_2J_2=R C_{\mathrm{eq}}$, $C_{\mathrm{eq}}=12R/\ell$}{The product of the shadow hypotenuse and the Sine above the horizon on the day circle is constant at a given latitude.}{}
\Ft{179}{mL32.32}{$S_{\mathrm{noon}}=(aD-\ell d)/R$}{The signed noon shadow on the scale of the Radius.}{}
\Ft{180}{mL32.53}{$(S_0,G_0)=\dfrac{R}{\sqrt{2p^2+g^2}}(\sqrt{2}\,p,g)$, $g=12$}{The equinoctial diagonal shadow and gnomon scaled to the Radius.}{}
\Ft{181}{mL32.62}{$\eta=\arcsin(d S_0/(aR))$, $z=\arcsin(S_0/R)-\eta$, $(S,G)=R(\sin z,\cos z)$}{Adjusting the diagonal zenith distance for signed declination.}{}
\Ft{182}{mL32.80}{$u_0=p\tan\theta$, $s_0=\sqrt{p^2+u_0^2}$, $C_0=\sqrt{g^2+s_0^2}$}{The equinoctial shadow triangle for an arbitrary direction, with $\theta$ measured from the meridian.}{}
\Ft{183}{mL32.88}{$G=G_{\max}\sin\Delta\lambda$, $G_{\max}=\sqrt{R^2-d_*^2}$, $S=\sqrt{R^2-G^2}$}{Altitude Sine from the distance $\Delta\lambda$ along the ecliptic from the ascendant, with $d_*$ the greatest ecliptic zenith distance; $S$ is the shadow, the Sine of the zenith distance.}{}
\Ft{184}{mL32.108}{$\lambda_{\mathrm{asc}}=\lambda_\odot\pm\arcsin(G/G_{\max})$}{Finding the eastern ascendant from the gnomon, with addition by day and subtraction by night; the western case reverses the signs.}{}
\NtHead{pL33}{The Sphere, verse 33}{The ecliptic zenith distance}
\Ft{185}{mL33.70}{$d_*=R\,\dfrac{\sqrt{J^2-b^2}}{\sqrt{R^2-b^2}}$, $b=JU/R$}{Mādhava’s scaling from the meridian point’s own ecliptic zenith distance to the greatest one, with middle Sine $J$ and rising Sine $U$.}{}
\Ft{186}{mL33.182}{$S_{\alpha}=\dfrac{R\sqrt{(R\sin\lambda)^2-(R\sin\delta)^2}}{R\cos\delta}$}{The quadrant Sine for the rising at Laṅkā, found by taking the root first and then rescaling.}{}
\NtHead{pL34}{The Sphere, verse 34}{The zenith distance in longitude, and the shift of sight}
\Ft{187}{mL34.6}{$\ell=S_\Delta\sqrt{R^2-S_d^2}/(863R)$}{Parameśvara’s rule, with $S_d$ the Sine of the ecliptic zenith distance and $S_\Delta$ the Sine of the Sun’s distance in longitude from the highest point of the ecliptic.}{In nāḍikās: }
\Ft{188}{mL34.70}{$p_{\rm arcmin}\simeq (r_\oplus/D)R\sin z$}{Parallax from geocentric zenith distance $z$ and true distance $D$.}{}
\Ft{189}{mL34.76}{$D_o=\sqrt{(D-r_\oplus\cos z)^2+(r_\oplus\sin z)^2}$, $S_{\rm obs}=R D\sin z/D_o$}{Parallax by computing the topocentric distance $D_o$.}{}
\Ft{190}{mL34.81}{$z_{\rm center,geo}\simeq z_{\rm upper\,limb,obs}-p+s_\odot$}{Correction for parallax and the Sun’s apparent semidiameter when deriving time from a shadow.}{}
\NtHead{pL35}{The Sphere, verse 35}{The correction for the latitude of the place}
\Ft{191}{mL35.3}{$S(b)-S(a)=\operatorname{chord}(b-a)\,C((a+b)/2)/R$}{Exact Sine difference from the chord and the midpoint Cosine.}{}
\Ft{192}{mL35.25}{$\frac{R E_1}{D_1}-\frac{R E_0}{D_0}=\frac{R(E_1-E_0)}{D_1}+\frac{R E_0}{D_0}\frac{D_0-D_1}{D_1}$}{Separate effects of changing the Earth Sine $E$ and the day radius $D$; subscripts 0 and 1 mark the uncorrected and true quantities.}{}
\Ft{193}{mL35.37}{$\Delta\theta_{\rm arcmin}\simeq 2R(S_2-S_1)/(C_1+C_2)$}{Mādhava’s inverse rule for the arc interval between two close Sines.}{}
\Ft{194}{mL35.66}{$\Delta\lambda[^\circ]\simeq 30\,\Delta t/T_{\rm sign}$}{Converting a time correction to longitude using the local rising time of the sign.}{}
\NtHead{pL36}{The Sphere, verse 36}{The correction for the solstices}
\Ft{195}{mL36.87}{$S_{\lvert\Delta\lambda\rvert}=\frac{R\,|S_\beta S_d|}{C_\beta C_d}=R|\tan\beta\tan d|$}{Mādhava’s combined rising or setting correction, before turning the Sine into an arc.}{}
\Ft{196}{mL36.115}{$\lambda_-=\lambda_\odot-300a/V_\odot$, $\lambda_+=\lambda_\odot+300a/V_{\rm opp}$}{The two limits, with $a$ the planet’s assigned number of degrees and $V$ the rising times in vināḍikās.}{}
\Ft{197}{mL36.128}{$\lvert\Delta\lambda\rvert[^\circ]\simeq\frac{|\beta[']\,v|}{60\sqrt{16^2-v^2}}\simeq\frac{|\beta[']\,v|}{900}$}{The Mānasa approximation with deflection $v$ in fingerbreadths.}{}
\NtHead{pL39}{The Sphere, verses 39–40}{The shadow of the Earth}
\Ft{198}{mL39.19}{$a_\oplus=\frac{r_\oplus(r_\odot-r_\oplus)}{\sqrt{D^2+(r_\odot-r_\oplus)^2}}$}{The stated axial offset of the point of contact, with $D$ the distance between the centers.}{}
\NtHead{pL40}{The Sphere, verse 41}{Half the duration}
\Ft{199}{mL40.3}{$t=60s/\Delta v$}{Time in nāḍikās from the distance $s$ and the difference in daily motions $\Delta v$.}{}
\NtHead{pL43}{The Sphere, verse 44}{The bite at a given moment}
\Ft{200}{mL43.18}{$\Delta t=\pm\frac{60}{\Delta v}\,|w-u|$, $\sin^2w=(\sin u\cos i/\cos\beta)^2+\sin^2\beta$}{Here $u$ is the base arc of the Sun less the node, $i$ the greatest latitude, $\beta$ the latitude, $\Delta v$ the difference of the daily motions; the time is in nāḍikās.}{}
\NtHead{pL44}{The Sphere, verse 45}{The deflection}
\Ft{201}{mL44.41}{$v=\arcsin\bigl(\operatorname{Sin}H\,\operatorname{Sin}\phi/R^2\bigr)$}{The arc of deflection from geographical latitude $\phi$, for hour angle $H$ measured from noon.}{}
\NtHead{pL45}{The Sphere, verse 46}{The colors of the eclipsed Moon}
\Ft{202}{mL45.17}{$s=\sqrt{c^2-\beta_t^2+(\beta_0-\beta_t)^2}$}{The objector’s rule, with $c$ the half sum of the diameters and the middle and chosen latitudes given signs.}{}
\Ft{203}{mL45.55}{$\operatorname{Sin}\delta'=(\operatorname{Sin}\delta\,\operatorname{Cos}\beta+\operatorname{Sin}\beta\,\operatorname{Cos}\epsilon)/R$, $r_{\mathrm{day}}=\operatorname{Cos}\delta'$}{Mādhava’s correction for signed ecliptic latitude $\beta$, with obliquity $\epsilon$, and the resulting day radius.}{}
\Ft{204}{mL45.155}{$K\operatorname{Cos}d/R=\operatorname{Cos}\epsilon$}{The two projection factors reduce to the Cosine of the obliquity, with $K$ the complementary day radius and $d$ the ecliptic zenith distance.}{}
\Ft{205}{mL45.186}{$s_{\pm}=(a\sqrt{r^2-b^2}\pm b\sqrt{r^2-a^2})/r$}{Addition and subtraction of Sines $a,b$ on the circle of radius $r$ used here, with the uprights taken positive.}{}
\Ft{206}{mL45.242}{$H=R(\sin\varepsilon\cos i+\cos\varepsilon\sin i\cos\Omega)$, $B=R\sin i\sin\Omega$, $D=\sqrt{H^2+B^2}$, $R\sin\eta=RB/D$}{Instantaneous greatest declination Sine $D$ and signed solstitial shift $\eta$ for inclination $i$, obliquity $\varepsilon$, and node $\Omega$. The lunar longitude correction is $-\eta$.}{}
\Ft{207}{mL45.295}{$d=R\,|\sin\phi\cos\varepsilon+\cos\phi\sin\varepsilon\cos\tau|$}{The ecliptic zenith distance $d$ from the geographical latitude $\phi$, the obliquity $\varepsilon$, and the time ascendant $\tau$. Before the bars are set, the sum is positive toward the south.}{}
\Ft{208}{mL45.342}{$(C/R)^2=(\cos\beta_M\sin\Delta)^2$ $+\,(\cos\beta_S-\cos\beta_M\cos\Delta)^2$ $+\,(\sin\beta_M-\sin\beta_S)^2$}{$C$ is the chord between the two centers, $\Delta$ the corrected difference in longitude, $\beta_M$ and $\beta_S$ are the latitudes with their signs; the chord is taken apart in the direction of the Sun’s longitude.}{}
\Ft{209}{mL45.346}{$(C/R)^2=((\cos\beta_S+\cos\beta_M)\sin(\Delta/2))^2$ $+\,((\cos\beta_S-\cos\beta_M)\cos(\Delta/2))^2$ $+\,(\sin\beta_M-\sin\beta_S)^2$}{The same chord, taken apart in the direction halfway between the two longitudes.}{}
\Ft{210}{mL45.349}{$\theta'=\theta+\operatorname{atan2}(d_M\sin\theta,d_S-d_M\cos\theta)$}{The apparent separation $\theta$ adjusted for the illumination geometry, using the Moon’s and Sun’s distances $d_M,d_S$ from the observer.}{}
\Ft{211}{mL45.351}{$w=d_{\mathrm{disk}}(1-\cos\theta')/2$}{Width of the bright part along the diameter used in the drawing.}{}
\Ft{212}{mL45.358}{$h=r_M\cos a_S\sin(A_S-A_M)/\sin\theta$}{Signed height of the horn in the drawing, from the disk radius $r_M$, solar altitude $a_S$, azimuths $A_S,A_M$, and apparent separation $\theta$.}{}
\NtHead{pL47}{The Sphere, verse 48}{How the planets were established}
\Ft{213}{mL47.76}{$|\Delta\lambda|=6^\circ\,\Delta t$,}{with $\Delta t$ in nāḍikās. The sign depends on the direction.}{}
\Ft{214}{mL47.99}{$F_{\max}=\tfrac12\bar\omega_\odot(\Delta t-Y/2)$}{Solar greatest result from the excess over half a year between opposite true positions.}{}
\Ft{215}{mL47.110}{$F_{\mathrm{slow}}=(U-L)/2$, $F_{\mathrm{fast}}=(U+L)/2$}{Separating the greatest slow and fast results from the two extremes $U$ and $L$.}{}
\Ft{216}{mL47.127}{$\lambda_{\mathrm{fast}}=\lambda_{\mathrm{true\,mean}}\bigl((t_1+t_2)/2\bigr)+180^\circ\pmod{360^\circ}$}{Venus’s fast apogee from equal offsets on the two sides.}{}
\Ft{217}{mL47.159}{$F_{\mathrm{slow,max}}=\bar\omega(T_{\mathrm{long}}-T_{\mathrm{short}})/4$}{Greatest slow result from the times to traverse the two halves.}{}
\Ft{218}{mL47.164}{$\Delta P=R(P_t-P_{\mathrm{odd}})/\operatorname{Versine}_R(u)$}{Scaling the measured change in circumference by the Versed Sine of the upright arc $u$.}{}
\Ft{219}{mL47.174}{$\lambda_{\mathrm{slow}}[']=N_{\mathrm{kalpa}}Y_{\mathrm{Kali}}/200{,}000$}{The count of revolutions in a day of Brahmā gives motion in minutes since $4{,}320{,}000{,}000/21{,}600=200{,}000$.}{}
\Ft{220}{mL47.194}{$D_1+D_2=\lvert\omega_1-\omega_2\rvert\,T$}{Sum of the apparent diameters from the full duration of a central eclipse, with time and motion in matching units.}{}
\Ft{221}{mL47.231}{$D_1-D_2=vT_{\mathrm{tot}}/60$, $D_1+D_2=vT/60$, $(D_1-D_2)/(D_1+D_2)=T_{\mathrm{tot}}/T$}{Difference and sum of diameters at central totality; $v$ is the relative daily motion and the times are in nāḍikās.}{}
\Ft{222}{mL47.237}{$\lvert\beta\rvert=\tfrac12\sqrt{(D_1+D_2)^2-(vT/60)^2}=\tfrac12\sqrt{(D_1-D_2)^2-(vT_{\mathrm{tot}}/60)^2}$}{Mid-eclipse latitude from either the outer or the inner contacts.}{}
\Ft{223}{mL47.245}{$\varepsilon=(z_S+z_N)/2,\ \phi=(z_S-z_N)/2\ \text{for opposite sides}$; $\varepsilon=(z_1-z_2)/2,\ \phi=(z_1+z_2)/2\ \text{for the same southern side}$}{Obliquity and geographical latitude from solstitial noon zenith distances, with the larger distance first in the same-side case.}{}
\Ft{224}{mL47.247}{$\beta_{\max}=(\delta_{\max,+}-\delta_{\max,-})/2$}{Maximum lunar latitude from the two extreme values of maximum declination.}{}
\Ft{225}{mL47.251}{$C_\oplus=360^\circ d/\lvert z_1-z_2\rvert$}{Earth’s circumference from a meridian baseline and the difference in a star’s zenith distances. The example uses a difference of $1^\circ$.}{}
\Ft{226}{mL47.254}{$\tau=R\,\Delta t/J$, $p_i=\bar\omega_i\tau/60$, $C_i=RC_\oplus/p_i$}{$\tau$ is the greatest parallax in longitude as a time, $J$ the Sine of the zenith distance in longitude, $\bar\omega_i$ the mean daily motion, $C_i$ the circumference of the orbit.}{}
\Ft{227}{mL47.257}{$C_\odot=C_{\mathrm{Moon}}N_{\mathrm{Moon}}/N_\odot$}{The Sun’s orbit from the Moon’s and the numbers of revolutions, if both move equally fast in yojanas.}{}
\Ft{228}{mL47.275}{$\lvert\Delta P\rvert=(R\,\lvert\Delta s\rvert/J_z)(P_{\mathrm{noon}}/F_{\max,\mathrm{noon}})$}{Circumference correction from the motion discrepancy at the observed onset of totality.}{}
\Ft{229}{mL47.278}{$\lvert\Delta P\rvert=J_z\,\lvert P_2-P_1\rvert/R$}{Interpolation of the circumference correction by the Sine of zenith distance.}{}
\Ft{230}{mL47.289}{$C_i=s_i b_i\frac{Y-444}{235}\,\mathrm{arcmin}$}{Correction in Śaka year $Y$, with seed $b_i$ and the prescribed sign $s_i$.}{}
\Ft{231}{mL47.320}{$a(Y)=6^\circ50'+(Y-854)\,1'$, $\lambda_{\mathrm{eq}}=\lambda_\odot+a(Y)$}{Muñjāla’s linear shift, added to the Sun’s longitude to reckon from the vernal equinox.}{}
\Ft{232}{mL47.325}{$\lambda_{\mathrm A}^{*}=\lambda_{\mathrm P}-(Y_{\mathrm P}-Y_{\mathrm A})\frac{\lambda_{\mathrm P}-\lambda_{\mathrm B}}{Y_{\mathrm P}-Y_{\mathrm B}}$}{Extrapolate to Āryabhaṭa’s epoch from the corrected position at the baseline $Y_{\mathrm B}=679$ and Parameśvara’s at $Y_{\mathrm P}=1353$, counting complete turns in the longitude difference.}{}
\Ft{233}{mL47.394}{$\lambda^*(Y)=\lambda_c(Y)+\frac{Y-679}{674}\bigl(\lambda_{\mathrm D}(1353)-\lambda_c(1353)\bigr)$}{Add a linear correction to the already corrected Āryabhaṭīya mean $\lambda_c$, using its discrepancy with the Dṛggaṇita at Śaka 1353.}{}

\WideText
\Ptitle{words}{Glossary}{APPENDIX\quad /\quad 1}{Glossary}{परिशिष्टम् १}{शब्दसङ्ग्रहः}\Full{Here are the words of his world, with what he himself and others who wrote in Sanskrit say about them. The English of this edition was chosen after them. First comes Nīlakaṇṭha, from this book and from two others of his, the \emph{Jyotirmīmāṃsā} and the \emph{Siddhāntadarpaṇa}. Then come those who explained the \emph{Āryabhaṭīya} before him: Bhāskara, who wrote in 629, Sūryadeva, about 1200, and Parameśvara, the father of his teacher. Numbers such as 2.1 are its verses. After them come the commentators on the Veda, on the \emph{Laws of Manu}, and on the \emph{Bhagavadgītā}, and the two great dictionaries written in Sanskrit in the nineteenth century, the \emph{Śabdakalpadruma} and the \emph{Vācaspatya}. Where the old authors differ, both are given. The English of the quotations is ours.}
\Full{The technical words follow at the end. This glossary is one of several: the words in the books of Brahmagupta and others stand in \href{https://github.com/KokunoYumeto/modern-latex-manuscripts/tree/main/glossaries}{our glossaries}. People who know Sanskrit are invited to check them all.}
\GGroup{Brahman, the gods, and other beings}
\Wd{ब्रह्मन्, परं ब्रह्म}{brahman, paraṃ brahma}{brahman; the highest brahman}{what the world comes out of, and all that has come of it}
\Quo{जगत्कारणभूतं ब्रह्म कार्यजातं च नमस्क्रियते}{}{He bows to brahman, out of which the world comes, and to everything that has come of it.}{(Nīlakaṇṭha, on 2.1, \ToPr{G002}{I\,2})}
\Quo{ब्रह्मशब्देन परं ब्रह्म चतुर्मुखश्च विवक्ष्यते}{}{By the word brahman both the highest brahman and the four-faced one are meant.}{(Nīlakaṇṭha, on 2.1, \ToPr{G002}{I\,2})}
\Quo{परं ब्रह्म जगतो मूलकारणं त्रिमूर्त्यतीतं सर्वव्याप्तम्}{}{The highest brahman: the root out of which the world comes, beyond the three forms, pervading everything.}{(Parameśvara, on 1.1)}
\Quo{परं ब्रह्म जगतो मूलकारणम्}{}{The highest brahman: the root out of which the world comes.}{(Sūryadeva, on 1.1)}
\Quo{प्रकृष्टं ब्रह्म परं ब्रह्म, यत्सर्वैरपि मुक्तिवादिभिः प्रार्थ्यते, मोक्षदः परमात्मेत्यर्थः}{}{The highest brahman, which all who teach release long for: that is, the highest self, which gives release.}{(Bhāskara, on 1.1)}
\Quo{द्वे ब्रह्मणी वेदितव्ये शब्दब्रह्म परं च यत्}{}{Two brahmans are to be known: the brahman that is word, and the highest one.}{(a verse that Bhāskara quotes, on 1.1)}
\Quo{ब्रह्मशब्दस्य हि व्युत्पाद्यमानस्य नित्यशुद्धत्वादयोऽर्थाः प्रतीयन्ते, बृहतेर्धातोरर्थानुगमात्}{}{When the word brahman is taken apart, meanings such as “always pure” come out, because the sense of the root \emph{bṛh}, to be great, goes with it.}{(Śaṅkara, on the \emph{Brahmasūtra} 1.1.1)}
\Quo{सर्वं खल्विदं ब्रह्म}{}{All this is brahman.}{(\emph{Chāndogya Upaniṣad} 3.14.1)}
\Quo{बृहत्तमत्वाद्ब्रह्म}{}{Brahman, because it is the greatest.}{(Śaṅkara, on the \emph{Taittirīya Upaniṣad} 2.1)}
\Quo{प्रकृतिश्चोपादानकारणं च ब्रह्माभ्युपगन्तव्यं निमित्तकारणं च\Dn{} न केवलं निमित्तकारणमेव}{}{Brahman has to be taken as that of which the world is made, and also as the one who makes it, and not only as the one who makes it.}{(Śaṅkara, on the \emph{Brahmasūtra} 1.4.23)}
\Quo{स कारणं करणाधिपाधिपो न चास्य कश्चिज्जनिता न चाधिपः}{}{It is the cause, the master over the masters of the senses; nothing gave rise to it, and nothing is its master (the Upaniṣad says “he,” Śaṅkara quotes it for brahman, an “it”).}{(\emph{Śvetāśvatara Upaniṣad}, in Śaṅkara, on the \emph{Brahmasūtra} 2.3.9)}
\Quo{तस्मात्कारणात्परमार्थतोऽनन्यत्वं व्यतिरेकेणाभावः कार्यस्यावगम्यते}{}{What has come about is, in the full sense, not other than this cause, and is not there apart from it.}{(Śaṅkara, on the \emph{Brahmasūtra} 2.1.14)}
\Quo{अनन्यत्वेऽपि कार्यकारणयोः कार्यस्य कारणात्मत्वं नतु कारणस्य कार्यात्मत्वं}{}{Although the two are not different, what has come about has the cause as its self, and the cause does not have what has come about as its self.}{(Śaṅkara, on the \emph{Brahmasūtra} 2.1.9)}
\Quo{मत्-स्थानि सर्व-भूतानि न चाहं तेष्ववस्थितः}{}{All beings are in me, and I am not in them.}{(Kṛṣṇa, \emph{Bhagavadgītā} 9.4)}
\Quo{बृहत्त्वाद्बृंहणत्वाच्च यद्रूपं ब्रह्मसंज्ञितम्}{}{The form that is called brahman because it is great and because it makes great.}{(\emph{Viṣṇupurāṇa} 1.12.57)}
\Quo{जगत्कारणत्वं च ब्रह्मलक्षणम्}{}{That the world comes out of it is what defines brahman.}{(Kullūka, on the \emph{Laws of Manu} 1.5)}
\Quo{ब्रह्म वेदः}{}{Brahman there is the Veda.}{(Śaṅkara, on the \emph{Bhagavadgītā} 3.15)}
\Wnote{Brahman is neuter, an “it”; Brahmā is masculine, a “he,” the four-faced one. In the verse 2.1 the word can be either, and Nīlakaṇṭha says that both are meant.}
\Wnote{K. S. Shukla and K. V. Sarma (Āryabhaṭīya, New Delhi 1976, p. 2) keep the word and explain it, after Sūryadeva, as the root cause of the world.}
\Wd{ब्रह्मन्, चतुर्मुख, विधि, प्रजापति}{Brahmā}{Brahmā; the four-faced one}{the highest self in its first body}
\Quo{ब्रह्मा परिवृढो महान्धर्मज्ञानवैराग्यैश्वर्यैः सर्वानन्यानतिशेते}{}{Brahmā: the great one, who surpasses all others in dharma, knowledge, freedom from longing, and mastery.}{(Śaṅkara, on the \emph{Muṇḍaka Upaniṣad} 1.1.1)}
\Quo{विश्वस्य सर्वस्य जगतः कर्तोत्पादयिता}{}{The maker of everything: the one who makes the whole world arise.}{(Śaṅkara, on the \emph{Muṇḍaka Upaniṣad} 1.1.1)}
\Quo{प्रजापतिः प्रथमोऽण्डजः शरीर्यभिधीयते}{}{Prajāpati, the first one with a body, born from the egg.}{(Śaṅkara, on the \emph{Bṛhadāraṇyaka Upaniṣad} 1.4.1)}
\Quo{ब्रह्मा हिरण्यगर्भ एव}{}{Brahmā is the golden embryo.}{(Medhātithi, on the \emph{Laws of Manu} 1.9)}
\Quo{कथं तर्हि स्वयं जज्ञे स्वयंभूतश्च तत्र ब्रह्मोच्यते\Dn{} नैष दोषः\Dn{} पितृनाम्ना पुत्रो व्यपदिश्यते\Dn{} आत्मा जज्ञ आत्मन इति}{}{How then is he born, and yet called the Self-existent? There is nothing wrong with that. The son is called by the father’s name: “the self was born of the self”.}{(Medhātithi, on the \emph{Laws of Manu} 1.9)}
\Quo{स्वयं परमात्मैव हिरण्यगर्भरूपतया प्रादुर्भूतः}{}{The highest self itself came to light in the form of the golden embryo.}{(Kullūka, on the \emph{Laws of Manu} 1.9)}
\Quo{नारायणाख्यो भगवान्ब्रह्मा लोकपितामहः\Dn{}\Dn{} विप्\_१,३ ३ उत्पन्नः प्रोच्यते विद्वन्नित्य एवोपचारतः}{}{Brahmā, who is called Nārāyaṇa, the grandfather of the world, is said to have arisen, wise one, but only in a manner of speaking; he is eternal.}{(\emph{Viṣṇupurāṇa} 1.3.3-4)}
\Quo{निजेन तस्य मानेन आयुर्वर्षशतं स्मृतम्}{}{By his own measure his life is said to be a hundred years.}{(\emph{Viṣṇupurāṇa} 1.3.5)}
\Quo{ब्रह्मा नारायणो महेश्वर इत्येक एवार्थः}{}{Brahmā, Nārāyaṇa, Maheśvara: it is one and the same.}{(Medhātithi, on the \emph{Laws of Manu} 1.10)}
\Quo{सर्वासां देवतानां प्रधानतमो ब्रह्मा}{}{Brahmā is the first in rank of all the gods.}{(Bhāskara, on 2.1)}
\Quo{ब्रह्मा शास्त्रस्य कर्तोपदेष्टा च}{}{Brahmā is the one who made this science and taught it.}{(Sūryadeva, on 2.1)}
\Quo{ब्रह्मणः प्रजापतेर्विराजः}{}{Of Brahmā: of Prajāpati, Virāj.}{(Śaṅkara, on the \emph{Bhagavadgītā} 8.17)}
\Wd{स्वयम्भू, स्वायम्भुव}{svayambhū, svāyambhuva}{the Self-existent}{needing nothing else in order to be}
\Quo{परमेष्ठी ब्रह्मणः\Dn{} ब्रह्म स्वयंभु}{}{The one in the highest place had it from brahman; brahman is self-existent (a neuter word here).}{(\emph{Bṛhadāraṇyaka Upaniṣad} 2.6.3)}
\Quo{तस्या महारात्र्या अनन्तरं स्वयं भवतीति स्वयंभूः स्वेच्छया कृतशरीरपरिग्रहो न संसार्यात्मवत्कर्मपरतन्त्रं शरीरग्रहणमस्य}{}{After that great night he comes to be by himself, and so he is called \emph{svayambhū}: he takes on a body by his own wish; it does not depend on what he did before, as it does for a self in the round of births.}{(Medhātithi, on the \emph{Laws of Manu} 1.6)}
\Quo{स्वयं भवति स्वेच्छया शरीरपरिग्रहं करोति न त्वितरजीववत्कर्मायत्तदेहः}{}{He comes to be by himself, he takes on a body by his own wish; his body does not hang on deeds as that of other living beings does.}{(Kullūka, on the \emph{Laws of Manu} 1.6)}
\Quo{स्वयंभूः स्वभवनेऽन्यानपेक्षोऽनादिः}{}{\emph{Svayambhū}: needing nothing else in order to be, and without beginning.}{(Rāghavānanda, on the \emph{Laws of Manu} 1.6)}
\Quo{स्वयमेव सर्वदा भवतीति स्वयंभूः}{}{Always there by itself alone.}{(Nandana, on the \emph{Laws of Manu} 1.6)}
\Quo{अभिव्यक्तः सम्यक्स्वातन्त्र्येणेत्यभिप्रायः न तथा यथा धर्माधर्मवशात्संसारिणोऽन्ये जायन्ते}{}{He appeared wholly by his own freedom, not as others in the round of births are born, by force of the right and wrong they have done.}{(Śaṅkara, on the \emph{Muṇḍaka Upaniṣad} 1.1.1)}
\Quo{यदेतच्छास्त्रं पूर्वं जगत्सृष्टौ ब्रह्ममुखविनिस्सृतत्वात्नाम्ना स्वायम्भुवमासीत्}{}{This science was called \emph{svāyambhuva} before, when the world came forth, because it had come out of Brahmā’s mouth.}{(Nīlakaṇṭha, on 4.50, \ToPr{L161}{III\,161})}
\Quo{स्वयम्भुवा वेदादुद्धृत्य स्वग्रन्थेन लोके प्रकाशितत्वात्स्वायम्भुवम्}{}{\emph{Svāyambhuva}, because the Self-existent took it out of the Veda and made it known in the world by a book of his own.}{(Sūryadeva, on 4.50)}
\Wd{क, अज}{ka, aja}{Ka; the Unborn}{two names of Brahmā}
\Quo{कं ब्रह्माणं प्रणिपत्येति}{}{“Having bowed to Ka,” that is, to Brahmā.}{(Nīlakaṇṭha, on 2.1, \ToPr{G002}{I\,2})}
\Quo{क इति प्रजापतेराख्यानम्}{}{Ka is a name of Prajāpati.}{(Bhāskara, on 1.1)}
\Quo{कस्य ब्रह्मणः}{}{Of Ka: of Brahmā.}{(Parameśvara, on 1.5)}
\Quo{अत्र किंशब्दोऽनिर्ज्ञातस्वरूपत्वात्प्रजापतौ वर्तते}{}{Here the word “who?” is used of Prajāpati, because what he is in himself is not known for certain.}{(Sāyaṇa, on the \emph{Ṛgveda} 10.121.1)}
\Quo{कः कमनो वा क्रमनो वा सुखो वा}{}{Ka: the one who wishes, or the one who strides, or the happy one.}{(Yāska, \emph{Nirukta} 10.22)}
\Quo{न हि जातो न जायेऽहं न जनिष्ये कदाचन\Dn{} क्षेत्रज्ञः सर्वभूतानां तस्मादहमजः स्मृतः}{}{I was not born, I am not born, and I shall never be born. I am the one in all beings who knows the body; so I am called \emph{aja}.}{(Kṛṣṇa, of himself, \emph{Mahābhārata} 12.330.9, in the \emph{Vācaspatya}, p. 86)}
\Quo{न जायते नोत्पद्यते यः}{}{Not born, not arising.}{(\emph{Śabdakalpadruma} 1, p. 17, under \emph{aja})}
\Quo{न जायत इत्यजः}{}{He is not born, and so he is called \emph{aja}.}{(Rāmānuja, on the \emph{Bhagavadgītā} 10.3)}
\Wnote{Sāyaṇa gives three more explanations of ka: he wished to bring forth; ka is happiness; and the story of the Aitareyabrāhmaṇa (3.21), where he asks “who would I be then?” and is told “just that.”}
\Wd{सत्या देवता}{satyā devatā}{the deity that is real}{the deity that is real}
\Quo{देव एव देवता, सत्या च देवता च}{}{Devatā is nothing but deva; real, and a deity.}{(Bhāskara, on 1.1)}
\Quo{सत्यः पारमार्थिकः\Dn{} स्वयम्भूरेव पारमार्थिको देवः\Dn{} अन्ये देवास्तत्सृज्यत्वेन अपारमार्थिकाः}{}{True: in the full sense. Only the Self-existent is a god in the full sense; the other gods are not, since they are brought forth by him.}{(Sūryadeva, on 1.1)}
\Quo{स्वयम्भूरेव पारमार्थिको देव अन्ये तेन सृष्टा इत्यपारमार्थिकाः}{}{Only the Self-existent is a god in the full sense; the others were brought forth by him and so are not.}{(Parameśvara, on 1.1)}
\Quo{अतस्तां परमात्मनः कारणशक्तिं सत्यां देवताम्}{}{Or: the real deity is the power of the highest self to be a cause.}{(Bhāskara, on 1.1)}
\Quo{अथ कथं कः शब्दः पुल्लिङ्गः, सत्या देवता स्त्रीलिङ्गः, परं ब्रह्म नपुंसकलिङ्गः ? तैर्भिन्नलिङ्गैरेकं वस्त्वभिधीयते}{}{But why is the word Ka masculine, “the real deity” feminine, and “the highest brahman” neuter? With these words of different gender one thing is named.}{(Bhāskara, on 1.1)}
\Quo{अथवा असौ भगवान्प्रजापतिर्विश्वरूपः}{}{Or: Prajāpati has everything for its form; and so it can be one and many at once.}{(Bhāskara, on 1.1)}
\Wd{प्रसाद, देवताप्रसाद}{prasāda, de\-va\-tāpra\-sā\-da}{kindness}{a clear mind, and kindness}
\Quo{देवताप्रसादो मतिवैमल्यहेतुरेव\Dn{} न च पुनः ब्रह्मा आदित्यो वा स्वयमेवागत्य उपदिशेत्}{}{The \emph{prasāda} of the god is only the cause of the clearness of the mind. Nor would Brahmā or the Sun come himself and teach.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā}, on 4.49)}
\Quo{इतरथा तत्प्रसादमन्तरेण तदर्थाप्रतीतेः}{}{For without his \emph{prasāda} its meaning would not become clear.}{(Nīlakaṇṭha, on 2.1, \ToPr{G002}{I\,2})}
\Quo{तत्प्रसादान्मया लब्धं ज्योतिश्चरितमुच्यते}{}{What I got by their kindness (of his teachers Dāmodara and Ravi), the movement of the lights, is told here.}{(Nīlakaṇṭha, \emph{Siddhāntadarpaṇa} 1)}
\Quo{स्वयम्भूपदिष्टार्थप्रकाशनमेव मया कृतमित्यर्थः}{}{That is, I have only made known what the Self-existent taught.}{(Sūryadeva, on 4.49)}
\Quo{देवतायास्स्वयंभुवः प्रसादेन सम्यगुद्धृतम्}{}{Well brought up, by the kindness of the god, of the Self-existent.}{(Parameśvara, on 4.49)}
\Quo{प्रसन्नता\Dn{} नैर्मल्यम्\Dn{} अनुग्रहः}{}{Clearness, being free of dirt; favor.}{(\emph{Śabdakalpadruma} 3, p. 300, after Amara)}
\Wnote{Sūryadeva and Parameśvara: the god taught it, Āryabhaṭa made it known. Nīlakaṇṭha: nobody came and taught; the god’s kindness is that the mind becomes clear, and the numbers are to be tested.}
\Wnote{K. V. Sarma (Jyotirmīmāṃsā, 1977, p. xvi) stresses the same: no direct teaching is meant, only that the understanding is cleared.}
\Wd{देव, देवता, सुर, अमर, दिव्य}{deva, devatā, sura, amara, divya}{gods; those who do not die; of the gods}{gods}
\Quo{देवो दानाद्वा दीपनाद्वा द्योतनाद्वा द्युस्थानो भवतीति वा\Dn{} यो देवः सा देवता}{}{\emph{Deva}: from giving, or from kindling, or from shining, or because his place is the bright sky. What is a \emph{deva} is a \emph{devatā}.}{(Yāska, \emph{Nirukta} 7.15)}
\Quo{देवशब्दो दानदीपनद्योतनानामन्यतममर्थमाचष्टे}{}{The word \emph{deva} says one of these: giving, kindling, shining.}{(Sāyaṇa, on the \emph{Ṛgveda} 1.1.1, in the \emph{Śabdakalpadruma} 2, p. 741)}
\Quo{देवानां द्योतनवतामिन्द्रादीनाम्}{}{Of the gods, the shining ones, Indra and the others.}{(Śaṅkara, on the \emph{Muṇḍaka Upaniṣad} 1.1.1)}
\Quo{स्वःस्थाः सुरा नरकस्था असुराश्च परस्परमध एव स्थिताः}{}{The gods, who are in svar, and the asuras, who are in naraka, are below each other.}{(Nīlakaṇṭha, on 4.12, \ToPr{L027}{III\,27})}
\Quo{तेषां मेरुस्थत्वाद्ध्रुवस्य च समोपरिगतत्वात्}{}{Because they are on Meru and the pole is right above them.}{(Nīlakaṇṭha, on 4.16, \ToPr{L031}{III\,31})}
\Quo{अमरास्स्वर्गवासिनः}{}{The undying ones: those who live in svarga.}{(Parameśvara, on 4.12)}
\Quo{बहुकालस्थायितया मृत्युहीने देवे}{}{A god, free of death because he lasts so long.}{(\emph{Vācaspatya}, p. 319, under \emph{amara})}
\Quo{एवं रविभगणस्य दिव्याहोरात्रत्वाद्रविभगणानां षष्ट्युत्तरशतत्रयमेव दिव्यं वर्षम्}{}{So, since one revolution of the Sun is a day and night of the gods, just 360 revolutions of the Sun are a year of the gods.}{(Nīlakaṇṭha, \emph{Siddhāntadarpaṇa}, on verse 2)}
\Quo{दिव्यं देवकालभवमित्यर्थः}{}{\emph{Divya}: that is, belonging to the time of the gods.}{(Sūryadeva, on 3.8)}
\Wnote{Shukla and Sarma (pp. 92, 122, 127) say gods, and so do all the Sanskrit scholars we have read.}
\Wd{असुर, प्रेत, नरक, बडवामुख}{asura, preta, naraka, baḍavāmukha}{asuras; the departed; the world below; the Mare’s Mouth}{those who live at the other pole}
\Quo{नरकस्था असुराश्च}{}{The asuras, who are in \emph{naraka}.}{(Nīlakaṇṭha, on 4.12, \ToPr{L027}{III\,27})}
\Quo{मरा नरकवासिनः}{}{Those who die: those who live in \emph{naraka}.}{(Parameśvara, on 4.12)}
\Quo{दक्षिणभागगतवडवामुखे स्थिताः प्रेता नरकवासिनः}{}{The departed, who are at the Mare’s Mouth in the south: those who live in \emph{naraka}.}{(Parameśvara, on 4.16)}
\Quo{अतस्तेषां मेषादिषट्कं दिवसः, तुलादिषट्कं रात्रिः\Dn{} असुराणां विपरीतम्}{}{So for the gods the six signs from the Ram are day and the six from the Scales night; for the asuras the other way round.}{(Sūryadeva, on 4.16)}
\Quo{असुरा असुरताः स्थानेषु, अस्ताः स्थानेभ्य इति वा}{}{Asuras: not at ease in their places, or thrown out of their places.}{(Yāska, \emph{Nirukta} 3.8)}
\Quo{दितिसुताः पूर्वदेवाः सुरद्विषः}{}{Sons of Diti, the former gods, those who hate the gods.}{(Amara 1.1.12)}
\Quo{नरकं न्यरकं नीचैर्गमनम्}{}{\emph{Naraka}: going down.}{(Yāska, \emph{Nirukta} 1.11)}
\Quo{पापभोगस्थाने}{}{The place where one undergoes what one’s wrong deeds bring.}{(\emph{Vācaspatya}, p. 3970, under \emph{naraka})}
\Wnote{Nīlakaṇṭha puts the asuras in \emph{naraka} and Parameśvara the departed; the Vācaspatya calls it the place where wrong deeds are paid for. In the Viṣṇupurāṇa (2.5) the asuras have a world of their own below the Earth, “more beautiful than the world of the gods.” For the astronomers all that is below is at the south pole.}
\Wnote{Shukla and Sarma (pp. 122, 127) say demons. No commentator on these verses says anything bad of them.}
\Wd{पितृ, पित्र्य}{pitṛ, pitrya}{the ancestors}{the ancestors}
\Quo{पितॄणां शशिमण्डलगतत्वादमावास्यायां च शशिनः समोपरिष्टात्सूर्यावस्थितेस्तदैव तेषां मध्याह्नः}{}{The ancestors are on the disk of the Moon, and at new moon the Sun stands straight above it: so that is noon for them.}{(Nīlakaṇṭha, on 3.7, \ToPr{K006}{II\,6})}
\Quo{यस्मात्पित्र्यं वर्षं मासो देवानाम्}{}{For a year of the ancestors is a month of the gods.}{(Bhāskara, on 3.7)}
\Wnote{Shukla and Sarma (p. 92) say Manes, as the Romans called their dead.}
\Wd{मनु, मन्वन्तर}{Manu, manvantara}{Manu; the time of a Manu}{fourteen Manus in one day of Brahmā}
\Quo{द्वासप्ततियुगं मन्वन्तरं, मनवश्चैकस्मिन्नहनि चतुर्दश}{}{The time of a Manu is 72 yugas, and there are 14 Manus in one day.}{(Nīlakaṇṭha, on 3.8, \ToPr{K008}{II\,8})}
\Quo{ब्रह्मणः पुत्त्रः\Dn{} स च प्रजापतिर्धर्म्मशास्त्रवक्ता च}{}{A son of Brahmā; he too is a \emph{prajāpati}, a master of living beings, and taught the rules of dharma.}{(after Amara, in the \emph{Śabdakalpadruma} 3, p. 611, under \emph{manu})}
\Quo{मनूनामन्तरमवकाशस्तदुपलक्षितकालो वा}{}{The span of the Manus, or the time marked by it.}{(\emph{Vācaspatya}, p. 4736, under \emph{manvantara})}
\Wd{ऋषि, मुनि}{ṛṣi, muni}{seer; sage}{those who see, those who think}
\Quo{ऋषिर्दर्शनात्}{}{\emph{Ṛṣi}: from seeing.}{(Yāska, \emph{Nirukta} 2.11)}
\Quo{साक्षात्कृतधर्माण ऋषयो बभूवुः}{}{The \emph{ṛṣis} were people who saw dharma for themselves.}{(Yāska, \emph{Nirukta} 1.20)}
\Quo{स्थितधीः स्थितप्रज्ञो मुनिः संन्यासी तदा उच्यते}{}{A \emph{muni}: one whose thought stands firm, who has given everything up.}{(Śaṅkara, on the \emph{Bhagavadgītā} 2.56)}
\Quo{मुनिभिस्तत्त्वदर्शिभिः}{}{By the munis, who see things as they are.}{(Dakṣa, quoted by Nīlakaṇṭha, \ToPr{L129}{III\,129})}
\Wd{व्यास}{vyāsa}{Vyāsa}{the one who divides the Veda}
\Quo{द्वापरे द्वापरे विष्णुर्व्यासरूपी महामुने\Dn{} वेदमेकं स बहुधा कुरुते जगतो हितः\Dn{} वीर्यं तेजो बलं चाल्पं मनुष्याणामवेक्ष्य च}{}{In every Dvāpara, great sage, Viṣṇu takes the form of Vyāsa and makes many Vedas out of the one, for the good of the world, because he sees how small the courage, the fire, and the strength of people have become.}{(\emph{Viṣṇupurāṇa} 3.3.5)}
\Quo{जातुकर्णोऽभवन्मत्तः कृष्णद्वैपायनस्ततः\Dn{} अष्टाविंशतिरित्येते वेदव्यासाः पुरातनाः}{}{After me came Jātukarṇa, and then Kṛṣṇa Dvaipāyana: these are the 28 Vyāsas of old.}{(\emph{Viṣṇupurāṇa} 3.3.19)}
\Wd{ईश्वर, परमेश्वर}{īśvara, parameśvara}{the highest ruler}{the highest ruler}
\Quo{भीषास्माद्वातः पवते\Dn{} भीषोदेति सूर्यः}{}{From fear of him the wind blows, from fear the Sun rises.}{(\emph{Taittirīya Upaniṣad} 2.8.1, which Nīlakaṇṭha has in mind at \ToPr{L024}{III\,24})}
\Quo{तस्मादस्ति भयकारणं तेषां प्रशास्तृ ब्रह्म\Dn{} यतस्ते भृत्या इव राज्ञोऽस्माद्ब्रह्मणो भयेन प्रवर्तन्ते}{}{So there is something they fear, brahman, which commands them. For out of fear of this brahman they go about their work, like servants before a king.}{(Śaṅkara, on the \emph{Taittirīya Upaniṣad} 2.8)}
\Quo{क्लेशकर्मविपाकाशयैरपरामृष्टः पुरुषविशेष ईश्वरः}{}{The ruler is a person of a special kind, whom pain, deeds, their ripening, and what they leave behind do not touch.}{(Patañjali, \emph{Yogasūtra} 1.24)}
\Wd{भगवत्, श्रीमत्}{bhagavat, śrīmat}{honored}{words of respect}
\Quo{उत्पत्तिं प्रलयं चैव भूतानामागतिं गतिम्\Dn{} वेत्ति विद्यामविद्यां च स वाच्यो भगवानिति}{}{Who knows how beings arise and pass away, how they come and go, what is knowledge and what is not, is to be called \emph{bhagavat}.}{(\emph{Viṣṇupurāṇa} 6.5.78)}
\Quo{तत्र पूज्यपदार्थोक्तिपरिभाषासमन्वितः\Dn{} शब्दोऽयं नोपचारेण अन्यत्र ह्युपचारतः}{}{Of the highest it is said in the full sense, of others by transfer, to name somebody who is to be honored.}{(\emph{Viṣṇupurāṇa} 6.5.77)}
\Quo{भगवानैश्वर्यादिसंपन्नः}{}{\emph{Bhagavat}: who has mastery and the other powers.}{(Kullūka, on the \emph{Laws of Manu} 1.6)}
\Quo{भगवन्तं रविं तथा}{}{And to the honored Ravi.}{(Nīlakaṇṭha, \emph{Siddhāntadarpaṇa} 1, of his teacher Ravi)}
\GGroup{The world}
\Wd{सृज्, सृष्टि, सर्ग; प्रलय, संहार}{sṛj, sṛṣṭi, sarga; pralaya, saṃhāra}{to bring forth; the time when everything has sunk back}{coming forth and sinking back}
\Quo{अपः उदकमादौ प्रथमं ससर्जोत्पादितवान्\Dn{} शरीरात्स्वात्\Dn{} किं भौतिकेन व्यापारेण कुद्दालखननादिना ससर्ज\Dn{} नेत्याह\Dn{} कथं तर्हि\Dn{} अभिध्याय, आप उत्पद्यन्ताम्, एवमिच्छामात्रेण}{}{First he “brought forth,” that is, made arise, the waters, out of his own body. Did he do it by bodily work, such as digging with a spade? No. How then? By thinking “let the waters arise,” by nothing but the wish.}{(Medhātithi, on the \emph{Laws of Manu} 1.8)}
\Quo{यन्मया सृष्टं जगन्मदभेदत्वादहमेवास्मि न मत्तो व्यतिरिच्यते}{}{The world I have brought forth is not other than I: it is I myself, and nothing apart from me.}{(Śaṅkara, on the \emph{Bṛhadāraṇyaka Upaniṣad} 1.4.5)}
\Quo{स्वयमेव सृजते स्वशरीराव्यतिरिक्तानेव तन्तून्बहिः प्रसारयति पुनस्तानेव गृह्णाति}{}{The spider “brings forth” by itself: it spreads out threads that are nothing other than its own body, and takes them back.}{(Śaṅkara, on the \emph{Muṇḍaka Upaniṣad} 1.1.7)}
\Quo{निमित्तमात्रमेवासौ सृज्यानां सर्गकर्मणि\Dn{} प्रधानकारणीभूता यतो वै सृज्यशक्तयः}{}{He, the four-faced one, is only the occasion when things are brought forth; the powers in the things are the main cause.}{(\emph{Viṣṇupurāṇa} 1.4.51)}
\Quo{रात्र्यागमे ब्रह्मणः स्वापकाले प्रलीयन्ते सर्वा व्यक्तयः}{}{When night comes, when Brahmā sleeps, everything that had shown itself sinks back.}{(Śaṅkara, on the \emph{Bhagavadgītā} 8.18)}
\Quo{प्रयाति प्राकृते चैव ब्रह्माण्डं प्रकृतौ लयम्}{}{In the other one the egg of the world goes back into the stuff it came from.}{(\emph{Viṣṇupurāṇa} 1.7.38)}
\Wnote{“Only the occasion” is said of the four-faced Brahmā. Of the highest brahman Śaṅkara says that it is not only the one who makes the world, but also that of which the world is made (on Brahmasūtra 1.4.23).}
\Wd{ब्रह्माण्ड, जगदण्ड, कटाह}{brahmāṇḍa, jagadaṇḍa, kaṭāha}{the egg of the world; Brahmā’s egg; its shell}{the egg of the world}
\Quo{तदण्डमभवद्धैमं सहस्रांशुसमप्रभम्\Dn{} तस्मिञ्जज्ञे स्वयं ब्रह्मा सर्वलोकपितामहः}{}{It became an egg of gold, bright as the Sun, and in it Brahmā himself was born, the grandfather of all the world.}{(\emph{Laws of Manu} 1.9)}
\Quo{ब्रह्मण उत्पादके अण्डाकारे भुवनकोषे}{}{The case of the worlds, in the shape of an egg, in which Brahmā arose.}{(\emph{Vācaspatya}, p. 4603, under \emph{brahmāṇḍa})}
\Quo{ब्रह्माण्डकटाहावच्छिन्नस्याकाशस्य मध्यगतः}{}{In the middle of the space that the shell of Brahmā’s egg closes off.}{(Parameśvara, on 4.6)}
\Wd{धारणात्मिका शक्तिः}{the power that holds the Earth}{the power that holds}{how a globe can stay in the sky}
\Quo{मध्ये समन्तादण्डस्य भूगोलो व्योम्नि तिष्ठति\Dn{} बिभ्राणः परमां शक्तिं ब्रह्मणो धारणात्मिकाम्}{}{The globe of the Earth stands in the sky, in the very middle of the egg, bearing the highest power of brahman, the one that holds.}{(\emph{Sūryasiddhānta} 12.32, quoted at \ToPr{G094}{I\,90})}
\Quo{नन्वाकाशे निराधारवस्तुनोऽवस्थानासम्भवात्कथमवस्थितो भूमिगोल इत्यतो भूगोलविशेषणमाह\Dn{} ब्रह्मणः परमां शक्तिं धारणात्मिकां निराधारावस्थानरूपां बिभ्राणो धारयन्}{}{But how can the globe of the Earth stay there, since a thing without support cannot stay in the sky? That is why he adds: bearing the highest power of brahman, the one that holds, which is to stand without support.}{(Raṅganātha, on the \emph{Sūryasiddhānta} 12.32)}
\Quo{यतो जगदण्डमध्य एव सर्वेषां द्रव्याणां पिपतिषा ततो भूम्यवयवाश्च सर्वेऽप्यहमहमिकया तत्र पतन्तः परस्परं प्रतिबद्धत्वात्तामेव गोलाकारां पिण्डीकुर्वन्ति}{}{All things want to fall to the middle of the egg of the world and nowhere else. So the parts of the Earth all fall there too, each wanting to be first, and because they hold one another back they pack themselves together into just this Earth, round as a ball.}{(Nīlakaṇṭha, on 2.13, \ToPr{G094}{I\,90})}
\Wd{स्वर्ग, स्वर्, दिव्}{svarga, svar, div}{the world of the gods}{the world of the gods}
\Quo{स्थलमध्ये मेरुस्स्वर्गश्च भवति}{}{In the middle of the land are Meru and \emph{svarga}.}{(Parameśvara, on 4.12)}
\Quo{मेरुपृष्ठस्य स्वर्गत्वं तत्परितो नन्दनवनं च नास्माभिः निरस्यते}{}{That the top of Meru is \emph{svarga} and that the Nandana grove lies round it, we do not reject.}{(Nīlakaṇṭha, on 4.11, \ToPr{L026}{III\,26})}
\Quo{दुःखासम्भिन्ने सुखे\Dn{} देवानामावासस्थाने}{}{Happiness with no pain mixed in; the place where the gods live.}{(\emph{Vācaspatya}, p. 5383, under \emph{svarga})}
\Wd{मेरु, हिमवत्, हेमकूट, भारत}{meru, himavat, hemakūṭa, bhārata}{Meru; Himavat; Hemakūṭa; Bhārata}{the land we live on}
\Quo{हिमवान्हेमकूटश्च निषधश्चास्य दक्षिणे}{}{Himavat, Hemakūṭa, and Niṣadha are the ranges south of Meru.}{(\emph{Viṣṇupurāṇa} 2.2.11)}
\Quo{भारतं प्रथमं वर्षं ततः किंपुरुषं स्मृतम्\Dn{} हरिवर्षं तथैवान्यन्मेरोर्दक्षिणतो द्विज}{}{Bhārata is the first land, then comes Kiṃpuruṣa, and then another one, Harivarṣa, all of them south of Meru.}{(\emph{Viṣṇupurāṇa} 2.2.13)}
\Quo{मेरुपृष्ठस्य स्वर्गत्वं तत्परितो नन्दनवनं च नास्माभिः निरस्यते}{}{That the top of Meru is the world of the gods and that the Nandana grove lies round it, we do not reject.}{(Nīlakaṇṭha, on 4.11, \ToPr{L026}{III\,26})}
\Wnote{In the Purāṇas Meru is 84,000 yojanas high. Āryabhaṭa gives it one yojana, and Nīlakaṇṭha shows why: from India on it would hide stars that we see (L11.3).}
\Wd{कुसुमपुर}{kusumapura}{Kusumapura}{the City of Flowers}
\Quo{कुसुमपुरं पाटलिपुत्रम्}{}{Kusumapura is Pāṭaliputra.}{(Bhāskara, on 2.1)}
\Quo{एवमनुश्रूयते— अयं किल स्वायंभुवसिद्धान्तः कुसुमपुरनिवासिभिः कृतिभिः पूजितः, सत्स्वपि पौलिशरोमकवासिष्ठसौर्येषु}{}{One hears that it was the system of the Self-existent that the learned people living in Kusumapura held in honor, although there were also those of Pauliśa, Romaka, Vasiṣṭha, and the Sun.}{(Bhāskara, on 2.1)}
\GGroup{Time and measures}
\Wd{युग}{yuga}{cycle; age}{the time after which the planets are together again}
\Quo{यत्र द्वयोर्ग्रहयोरपि युगपद्भगणपरिपूर्तिः स्यात्तत्तयोरेव युगम्}{}{The time in which the revolutions even of two planets are completed together is the \emph{yuga} of just those two.}{(Nīlakaṇṭha, on 3.8, \ToPr{K007}{II\,7})}
\Quo{सर्वेषां साधारणं युगं यत्तद्द्विषट्कगुणं दिव्यं वर्षसहस्रम्}{}{The \emph{yuga} that is common to all of them is a thousand years of the gods, times twelve.}{(Nīlakaṇṭha, on 3.8, \ToPr{K007}{II\,7})}
\Quo{युज्यन्ते अस्मिन्ग्रहा इति युगम्}{}{\emph{Yuga}: that in which the planets are joined.}{(Bhāskara, on 3.9)}
\Quo{चैत्रशुक्लप्रतिपद्यर्धोदिते सवितरि लङ्कायां मीनमेषसन्धौ प्रवृत्तो ग्रहः पुनर्मीनमेषसन्धौ चैत्रशुक्लप्रतिपदि सवितुरर्धोदये लङ्कायां यावता कालेन प्राप्नोति तावत्कालो युगमिति}{}{A planet sets out where the Fishes and the Ram meet, at Laṅkā, on the first day of the bright half of Caitra, with the Sun half risen: the time it takes until it is there again, with the Sun half risen at Laṅkā on that day, is a \emph{yuga}.}{(Bhāskara, on 3.9)}
\Quo{यस्यादावन्ते च ग्रहास्सर्वे समलिप्तीभूताः}{}{The one at whose beginning and end all the planets stand at the same minute.}{(Sūryadeva, on 3.8)}
\Quo{अस्माकं तु युगपादाः सर्व एव च तुल्यकालाः\Dn{} पौराणिकैस्तु भिन्नकाला व्याख्याताः}{}{For us all the four parts of the \emph{yuga} are of equal length; the people of the Purāṇas give them different lengths.}{(Bhāskara, on 3.8)}
\Quo{चतुष्पात्सकलो धर्मः सत्यं चैव कृते युगे\Dn{} इतरेष्वागमाद्धर्मः पादशस्त्ववरोपितः}{}{In the Kṛta age dharma stood whole, on four feet, and truth too; in the others it was brought down by one foot after another.}{(\emph{Laws of Manu} 1.81-82)}
\Wd{कल्प, ब्राह्म दिवस, प्रलय}{kalpa, brāhma divasa, pralaya}{a day of Brahmā}{a day of Brahmā}
\Quo{युगसहस्रात्मकत्वात्कल्पाख्यस्य ब्रह्मदिवसस्य}{}{Since the day of Brahmā, which is called \emph{kalpa}, is made up of a thousand yugas.}{(Nīlakaṇṭha, \emph{Siddhāntadarpaṇa}, on verse 2)}
\Quo{तत्र दिवसशब्देनाहरेवोच्यते नाहोरात्रः\Dn{} तेन तावती रात्रिश्च}{}{The word “day” here means only the daytime, not the day and night; so the night is just as long again.}{(Nīlakaṇṭha, on 3.8, \ToPr{K007}{II\,7}-38)}
\Quo{प्रलयकालश्च तावान्}{}{And the time of \emph{pralaya} is just as long.}{(Nīlakaṇṭha, on 3.8, \ToPr{K008}{II\,8})}
\Quo{तस्य रात्रौ ग्रहाणामभावात्}{}{Because there are no planets in his night.}{(Nīlakaṇṭha, on 3.8, \ToPr{K008}{II\,8})}
\Quo{दिनरूपे जगतां चेष्टासम्पादके च कालभेदे}{}{The time that is his day, in which the worlds move.}{(\emph{Vācaspatya}, p. 1815, under \emph{kalpa})}
\Wnote{In the Purāṇas it is a thousand cycles of the four ages, and Nīlakaṇṭha has a thousand in his Siddhāntadarpaṇa too. For Āryabhaṭa, whom he explains here, it is 1,008, because 14 Manus of 72 cycles each make just that (Bhāskara I on 3.8).}
\Wd{नाडिका, घटिका; विनाडिका; प्राण}{nāḍikā, ghaṭikā; vināḍikā; prāṇa}{nāḍikā; vināḍikā; breath}{a sixtieth of a day, a sixtieth of that, one breath}
\Quo{षष्टिर्नाड्यो दिवसः षष्टिश्च विनाडिका नाडी}{}{Sixty \emph{nāḍīs} are a day, and sixty \emph{vināḍikās} a \emph{nāḍī}.}{(Āryabhaṭa 3.1, \ToPr{K001}{II\,1})}
\Quo{आर्क्ष्या विनाड्याः षष्ट्यंश एव मध्यमवृत्त्या गुर्वक्षरोच्चारणकालः}{}{A sixtieth of a \emph{vināḍī} of the stars is the time it takes to say one long syllable at an even pace.}{(Nīlakaṇṭha, on 3.2, \ToPr{K002}{II\,2})}
\Quo{स्वस्थस्य जन्तोर्निःश्वासश्च तस्या एव षडंशः}{}{And one breath of a creature at rest is a sixth of that same \emph{vināḍī}.}{(Nīlakaṇṭha, on 3.2, \ToPr{K002}{II\,2})}
\Wd{तिथि, नक्षत्र}{tithi, nakṣatra}{lunar day; asterism, star}{the lunar day, and the stars along the Moon's path}
\Quo{अर्काद्विनिःसृतः प्राचीं यद्यात्यहरहः शशी\Dn{} तच्चान्द्रमानमंशैस्तु ज्ञेया द्वादशभिस्तिथिः}{}{The Moon comes away from the Sun and goes east, day after day: that is the measure by the Moon, and every twelve degrees of it are a \emph{tithi}.}{(\emph{Sūryasiddhānta} 14.12)}
\Quo{नक्षत्रमृक्षं भं तारा}{}{\emph{Nakṣatra}, \emph{ṛkṣa}, \emph{bha}, \emph{tārā}: words for a star.}{(Amara 1.3)}
\Wd{योजन, मुहूर्त}{yojana, muhūrta}{yojana; muhūrta}{the measure for long roads; a thirtieth of a day and night}
\Quo{नृषि योजनम्}{}{A \emph{yojana} is 8,000 times the height of a man.}{(Āryabhaṭa 1.7, quoted at \ToPr{L033}{III\,33})}
\Quo{तावत्संख्यैरहोरात्रं मुहूर्तैर्मानुषं स्मृतम्}{}{As many \emph{muhūrtas}, thirty, make a day and night of human beings.}{(\emph{Viṣṇupurāṇa} 1.3.9)}
\GGroup{What is taught, and how one knows}
\Wd{वेद, श्रुति, शाखा}{Veda, śruti, śākhā}{the Veda}{what is heard}
\Quo{श्रुतिस्तु वेदो विज्ञेयो धर्मशास्त्रं तु वै स्मृतिः}{}{By “what is heard” is meant the Veda, by “what is remembered” the teaching about dharma.}{(\emph{Laws of Manu} 2.10)}
\Quo{प्रत्यक्षं श्रोत्रग्राह्योऽकृत्रिमो वेदाख्योऽक्षरराशिः}{}{The body of syllables called Veda, taken in by the ear and not made by anybody.}{(Mādhava, brother of Sāyaṇa, \emph{Kālanirṇaya}, the work Nīlakaṇṭha quotes)}
\Quo{धर्म्मब्रह्मप्रतिपादकमपौरुषेयवाक्यम्}{}{Speech that does not come from a person and sets out dharma and brahman.}{(\emph{Śabdakalpadruma} 4, p. 496, under \emph{veda}, after the Vedānta)}
\Quo{ब्रह्ममुखनिर्गतधर्म्मज्ञापकशास्त्रम्}{}{The teaching that came out of Brahmā’s mouth and makes dharma known.}{(\emph{Śabdakalpadruma} 4, p. 496, under \emph{veda}, after the Purāṇas)}
\Quo{नानाशाखास्वाम्नातैः वेदवाक्यैरेव}{}{By sentences of the Veda handed down in its different branches.}{(Nīlakaṇṭha, on 4.48, \ToPr{L129}{III\,129})}
\Quo{वेदापौरुषेयत्वपक्ष एव मनोरभिमतः\Dn{} पूर्वकल्पे ये वेदास्त एव परमात्ममूर्तेर्ब्रह्मणः सर्वज्ञस्य स्मृत्यारूढाः\Dn{} तानेव कल्पादौ अग्निवायुरविभ्य आचकर्ष}{}{Manu too holds that the Veda does not come from a person. The Vedas that were there in the day of Brahmā before came back to the memory of Brahmā, who is the highest self in a body and knows everything; and these same Vedas he drew out of fire, wind, and Sun at the beginning of the new day.}{(Kullūka, on the \emph{Laws of Manu} 1.23)}
\Quo{सुप्तप्रबुद्धस्येवाविर्भावाच्च}{}{And because it comes to light again as to one who has slept and wakes up.}{(Rāghavānanda, on the \emph{Laws of Manu} 1.23)}
\Wnote{Not made by anybody, and yet brought forth by Brahmā: Kullūka says how the two go together. He called the Veda to mind and brought it out again.}
\Wd{स्मृति; ऐतिह्य; प्रत्यक्ष; अनुमान}{smṛti; aitihya; pratyakṣa; anumāna}{the remembered teachings; what has been handed down; perception, what one sees; inference}{the four ways of knowing the time}
\Quo{अत्र स्मृतिः सूर्यसिद्धान्तादयः प्रबन्धविशेषाः}{}{“What is remembered” here is particular works, the Sūryasiddhānta and the others.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā}, on the \emph{Taittirīya Āraṇyaka} 1.2.1)}
\Quo{प्रत्यक्षं ग्रहणग्रहनक्षत्रयोगादिदर्शनम्}{}{Perception: seeing eclipses, meetings of planets and stars, and the like.}{(Nīlakaṇṭha, at the same place)}
\Quo{ऐतिह्यं सुगुर्वादिदृष्टस्य ग्रहणग्रहयोगादेः उपदेशादवगमनम्}{}{\emph{Aitihya}: learning, by being taught, of an eclipse, a meeting of planets, and so on, that a good teacher or somebody else has seen.}{(Nīlakaṇṭha, at the same place)}
\Quo{व्याप्तिग्रहणस्य भूयोदर्शनापेक्षत्वात्, एवं व्याप्तिं गृहीत्वा ग्रहगतिरनुमीयते}{}{One grasps what always goes together by seeing it again and again, and from that one infers the motion of the planets.}{(Nīlakaṇṭha, at the same place)}
\Quo{स्मृतिरनुमेयश्रुतिमूलं मन्वादिशास्त्रम्}{}{What is remembered: the teaching of Manu and others, whose root in the Veda is inferred.}{(Mādhava, \emph{Kālanirṇaya})}
\Wd{पुराण, इतिहास}{purāṇa, itihāsa}{the Purāṇas, the old accounts; accounts of what happened}{the old accounts}
\Quo{पुराणं कस्मात्, पुरा नवं भवति}{}{Why \emph{purāṇa}? Because it was new long ago.}{(Yāska, \emph{Nirukta} 3.19)}
\Quo{सर्गश्च प्रतिसर्गश्च वंशो मन्वन्तराणि च\Dn{} सर्वेष्वेतेषु कथ्यन्ते वंशानुचरितं च यत्}{}{How the world comes forth, how it comes forth again, the lines of descent, the times of the Manus, and the deeds of those lines: this is told in all of them.}{(\emph{Viṣṇupurāṇa} 3.6.24)}
\Quo{यद्यत्प्रमाणान्तरविरुद्धं तत्तदेवास्माभिर्गुणवादतया निरस्यते, न पुनरविरुद्धमपि}{}{Only what goes against another means of knowledge do we set aside, as a figure of speech, and not what does not.}{(Nīlakaṇṭha, on 4.11, \ToPr{L027}{III\,27})}
\Quo{तैरुच्यमान उपासनादिः अस्माभिरपि नापह्रियत इति}{}{And what they teach, holding a thing in the mind and the like, we do not take away from them.}{(Nīlakaṇṭha, on 4.11, \ToPr{L027}{III\,27})}
\Wd{मन्त्र, विधि, अर्थवाद}{mantra, vidhi, arthavāda}{mantra; instruction; words of praise}{three kinds of sentences in the Veda}
\Quo{मन्त्रा मननात्}{}{\emph{Mantra}: from thinking.}{(Yāska, \emph{Nirukta} 7.12)}
\Quo{चोदनेति क्रियायाः प्रवर्तकं वचनमाहुः}{}{That is what they call a sentence that makes one act.}{(Śabara, \emph{Mīmāṃsāsūtra} 1.1.2)}
\Quo{विधिना त्वेकवाक्यत्वात्स्तुत्यर्थेन विधीनां स्युः}{}{Since they form one sentence with an instruction, they are there to praise what it tells one to do.}{(Jaimini, \emph{Mīmāṃsāsūtra} 1.2.7)}
\Wd{सूत्र}{sūtra}{rule, verse}{a few words that point to much}
\Quo{स्वल्पाक्षरमसन्दिग्धं सारवद्विश्वतोमुखम्\Dn{} अस्तोभमनवद्यं च सूत्रं सूत्रविदो विदुः}{}{Of few syllables, not doubtful, full of substance, facing every way, with nothing idle, and without fault: that is a \emph{sūtra}, say those who know \emph{sūtras}.}{(an old verse, in the \emph{Vācaspatya}, p. 5326)}
\Quo{या काचित्कस्यचिद्युक्तिः कर्म वा सम्भवेत्, क्वचित्सर्वं सूचितं सूत्रेण सर्वयुक्तिनिधिना}{}{Whatever reasoning or operation may occur to anybody, somewhere it is all hinted at by the \emph{sūtra}, the treasury of all reasoning.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā}, on Āryabhaṭa)}
\Quo{युगानुरूपेणाल्पेनैव प्रबन्धेन सूत्ररूपेण गणितन्यायकलापः कार्त्स्न्येन निबद्धः}{}{The whole body of principles of mathematics is put into a quite small work, in the form of \emph{sūtras}, as suits our age.}{(Nīlakaṇṭha, on 4.49, \ToPr{L160}{III\,160})}
\Wd{शास्त्र; सिद्धान्त; तन्त्र; करण}{śāstra; siddhānta; tantra; karaṇa}{science, treatise; system of astronomy; treatise; handbook}{science; system; treatise; handbook}
\Quo{शिष्याणां ग्रहगतिपरीक्षासामर्थ्यापादनमेव शास्त्रप्रयोजनम्}{}{The only purpose of the science is to make the students able to test the motion of the planets.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā})}
\Quo{प्रवृत्तिर्वा निवृत्तिर्वा नित्येन कृतकेन वा\Dn{} पुंसां येनोपदिश्येत तच्छास्त्रमभिधीयते}{}{That by which people are taught to do something or to refrain from it, whether it has always been there or was made, is called \emph{śāstra}.}{(Kumārila, \emph{Ślokavārttika}, Śabda 4)}
\Quo{आर्यभटः परीक्षाप्रकारं तदुपयोगि युक्तिकलापं च प्रदर्शयितुमेव सिद्धान्तं चकार}{}{Āryabhaṭa made his \emph{siddhānta} only to show how to test, and the reasoning one needs for it.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā})}
\Quo{यः सिद्धान्तो दर्शनाविसंवादी भवति सोऽन्वेषणीयः}{}{One has to look for the \emph{siddhānta} that does not disagree with what is seen.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā})}
\Quo{अस्त्ययमित्यनुज्ञायमानोऽर्थः सिद्धान्तः}{}{A matter that is accepted, “so it is,” is a \emph{siddhānta}.}{(Vātsyāyana, \emph{Nyāyabhāṣya} 1.1.1)}
\Quo{त्रुट्यादिप्रलयान्तकालकलना मानप्रभेदः क्रमाच्चारश्च द्युसदां द्विधा च गणितं प्रश्नास्तथा सोत्तराः\Dn{} भूधिष्ण्यग्रहसंस्थितेश्च कथनं यन्त्रादि यत्रोच्यते सिद्धान्तः स उदाहृतोऽत्र गणितस्कन्धप्रबन्धे बुधैः}{}{The reckoning of time from the smallest part to the end of the world, the kinds of measures, the courses of the planets, both kinds of mathematics, questions with their answers, where the Earth, the stars, and the planets stand, and the instruments: a book in which these are told is called a \emph{siddhānta}.}{(the younger Bhāskara, \emph{Siddhāntaśiromaṇi}, quoted in the \emph{Vācaspatya}, p. 5295)}
\Quo{करणानामेव हि व्यावहारिकत्वं सूक्ष्मत्वं च स्यात्}{}{Only the handbooks are for daily use and exact.}{(Nīlakaṇṭha, \emph{Jyotirmīmāṃsā})}
\Wnote{K. V. Sarma (1977, pp. xvii, xxvi) says system for \emph{siddhānta} and astronomical manual for \emph{karaṇa}.}
\Wd{आप्त, आगम, उपदेश, सम्प्रदाय}{āpta, āgama, upadeśa, sampradāya}{a person whose word can be relied on; what has been handed down; teaching; handed on without a break}{teaching handed on by people who have seen}
\Quo{आप्तः खलु साक्षात्कृतधर्मा यथादृष्टस्यार्थस्य चिख्यापयिषया प्रयुक्त उपदेष्टा}{}{Somebody who can be relied on: a teacher who has seen the thing for himself and is moved by the wish to make it known just as he saw it.}{(Vātsyāyana, \emph{Nyāyabhāṣya} 1.1.7)}
\Quo{ऋष्यार्यम्लेच्छानां समानं लक्षणम्}{}{The mark is the same for seers, for Āryas, and for foreigners.}{(Vātsyāyana, at the same place)}
\Quo{ततो निश्चितान्वयस्य परस्मै गणितलिङ्गोपदेशः, ततस्तस्याप्तोपदेशावगतान्वयस्यानुमानं संवादः परस्मै चोपदेश इति सम्प्रदायाविच्छेदात्प्रामाण्यम्}{}{Then the one who has made sure of the connection teaches the calculation, from which one infers, to another. This one has learned the connection from somebody whose word can be relied on; he infers, sees that it agrees, and teaches it to the next. Because the handing on is not broken, it is a means of knowledge.}{(the Ajitā on Kumārila, quoted by Nīlakaṇṭha, \ToPr{G162}{I\,158})}
\Wd{आरोप}{āropa}{reading into things}{reading into a thing what is not there}
\Quo{अनिश्चिता यथा रज्जुरन्धकारे विकल्पिता\Dn{} सर्पधारादिभिर्भावैः}{}{As a rope that is not made out in the dark is taken for a snake, for a trickle of water, and the like.}{(Gauḍapāda, \emph{Āgamaśāstra} 2.17)}
\Quo{निश्चितायां यथा रज्ज्वां विकल्पो विनिवर्तते}{}{And when the rope is made out, the wrong idea goes.}{(Gauḍapāda, \emph{Āgamaśāstra} 2.18)}
\GGroup{Study, rites, and conduct}
\Wd{गुरु, आचार्य, शिष्य}{guru, ācārya, śiṣya}{teacher, the master; pupil}{teacher and pupil}
\Quo{आचार्यः कस्मात्, आचार्य आचारं ग्राहयति, आचिनोत्यर्थान्, आचिनोति बुद्धिमिति वा}{}{Why \emph{ācārya}? He makes one take up the way of life, or he heaps up meanings, or he builds up the understanding.}{(Yāska, \emph{Nirukta} 1.4)}
\Quo{उपनीय तु यः शिष्यं वेदमध्यापयेद्द्विजः\Dn{} सकल्पं सरहस्यं च तमाचार्यं प्रचक्षते}{}{The twice-born who takes a pupil in and teaches him the Veda, with its rites and with the Upaniṣads, is called an \emph{ācārya}.}{(\emph{Laws of Manu} 2.140)}
\Wd{द्विज, स्वाध्याय}{dvija, svādhyāya}{twice-born; studying one’s own Veda}{born a second time when study begins}
\Quo{मातुरग्रेऽधिजननं द्वितीयं मौञ्जिबन्धने}{}{First he is born from his mother, the second time when the girdle is tied on.}{(\emph{Laws of Manu} 2.169)}
\Quo{तदुपनयनं द्वितीयं जन्म\Dn{} तेन संस्कृतो द्विजो भवतीत्यर्थः}{}{Being taken to the teacher is the second birth: by it he becomes twice-born.}{(Haradatta, on Gautama 1.10)}
\Quo{स्वाध्यायविधिनैव विहितत्वात्साङ्गवेदाध्ययनस्य}{}{Because the rule to study one’s own Veda already prescribes studying it with its limbs.}{(Nīlakaṇṭha, on 4.50, \ToPr{L162}{III\,162})}
\Wd{स्वाध्याय, वेदाङ्ग, रहस्य}{svādhyāya, vedāṅga, rahasya}{studying one’s own Veda; limb of the Veda; the Upaniṣads}{what a pupil learns}
\Quo{ब्राह्मणेन निष्कारणो धर्मः षडङ्गो वेदोऽध्येयो ज्ञेय इति}{}{A Brahmin has to study and to know the Veda with its six limbs, as his dharma, and without asking for a further reason.}{(Patañjali, \emph{Mahābhāṣya}, Paspaśā)}
\Quo{छन्दः पादौ तु वेदस्य हस्तौ कल्पोऽथ पठ्यते\Dn{} ज्योतिषामयनं चक्षुर्निरुक्तं श्रोत्रमुच्यते\Dn{} शिक्षा घ्राणं तु वेदस्य मुखं व्याकरणं स्मृतम्}{}{Meter is the feet of the Veda, the books on the rites its hands, the science of the stars its eyes, the explaining of words its ears, phonetics its nose, and grammar its mouth.}{(the Śikṣā, quoted in the \emph{Vācaspatya}, p. 4967)}
\Quo{रहस्यमुपनिषदः}{}{“What is taught in private”: the Upaniṣads.}{(Medhātithi, on the \emph{Laws of Manu} 2.140)}
\Quo{छन्दांसि मन्त्रब्राह्मणसमुदायात्मकान्वेदान्पठेत्}{}{“The meters”: the Vedas, which are made up of the mantras and the Brāhmaṇas.}{(Medhātithi, on the \emph{Laws of Manu} 4.98)}
\Wnote{“Others explain \emph{rahasya} as the meaning of the Veda,” says Medhātithi at the same place.}
\Wd{सावित्री}{sāvitrī}{Sāvitrī}{the verse to the Sun}
\Quo{सविता सर्वस्य प्रसविता}{}{Savitṛ: the one who sets everything going.}{(Yāska, \emph{Nirukta} 10.31)}
\Quo{सवितुः सर्वस्य प्रसवितुः}{}{Of Savitṛ: of the one who sets everything going.}{(Śaṅkara, on the \emph{Chāndogya Upaniṣad} 5.2.7)}
\Quo{तत्रास्य माता सावित्री पिता त्वाचार्य उच्यते}{}{At this birth the Sāvitrī is his mother, and the teacher is called his father.}{(\emph{Laws of Manu} 2.170)}
\Wd{उपासन, सन्ध्या}{upāsana, sandhyā}{contemplation; to keep the twilight}{keeping the mind on something; where day and night meet}
\Quo{उपासनं च यथाशास्त्रं तुल्यप्रत्ययसन्ततिरसङ्कीर्णा चातत्प्रत्ययैः}{}{Upāsana is an unbroken flow of one and the same thought, as the teaching gives it, with no other thought mixed in.}{(Śaṅkara, on the \emph{Taittirīya Upaniṣad} 1.3)}
\Quo{लोके गुरुमुपास्ते, राजानमुपास्त इति\Dn{} यो हि गुर्वादीन्सन्ततमुपचरति स उपास्त इत्युच्यते}{}{In ordinary speech too one says “he does \emph{upāsana} of his teacher, of the king”: it is said of somebody who constantly attends on a teacher or the like.}{(Śaṅkara, at the same place)}
\Quo{अहोरात्रस्य यः सन्धिः सूर्यनक्षत्रवर्जितः\Dn{} सा तु सन्ध्या समाख्याता मुनिभिस्तत्त्वदर्शिभिः}{}{Where day and night meet, with neither Sun nor stars, is called \emph{sandhyā} by the sages who see things as they are.}{(Dakṣa, quoted by Nīlakaṇṭha, \ToPr{L129}{III\,129})}
\Wd{कर्मन्, यज्ञ, क्रतु, सोम}{karman, yajña, kratu, soma}{rite; offering; great offering; soma}{rites and offerings}
\Quo{यागो देवतामुद्दिश्य स्वत्वपरित्यागः, स एव परित्यागः, स एव आसेचनाधिको होमः}{}{An offering is giving up what is one’s own, with a god in mind; the same with pouring into the fire is a homa.}{(Śaṅkara, on the \emph{Bṛhadāraṇyaka Upaniṣad} 1.4.16)}
\Quo{इज्यते हविर्दीयतेऽत्र}{}{Where something is offered.}{(\emph{Śabdakalpadruma} 4, p. 6, under \emph{yajña})}
\Quo{सुत्वा त्वभिषवे कृते}{}{Sutvan: one who has done the pressing (of the \emph{soma}).}{(Amara 2.7)}
\Wd{प्रायश्चित्त}{prāyaścitta}{putting things right}{making good}
\Quo{प्रायः पापं समुद्दिष्टं चित्तं तस्य विशोधनम्}{}{\emph{Prāyas} is said to be the wrong, and \emph{citta} its clearing away.}{(an old verse, in the \emph{Śabdakalpadruma} 3, p. 319)}
\Wd{धर्म; सुकृत, पुण्य; पाप}{dharma; sukṛta, puṇya; pāpa}{what does good; the good one has done; bad}{what does good; the good and the bad one has done}
\Quo{य एव श्रेयस्करः, स एव धर्मशब्देनोच्यते}{}{Just what brings about the better is called by the word \emph{dharma}.}{(Śabara, \emph{Mīmāṃsāsūtra} 1.1.2)}
\Quo{स्याद्धर्ममस्त्रियां पुण्यश्रेयसी सुकृतं वृषः}{}{\emph{Dharma}, \emph{puṇya}, \emph{śreyas}, \emph{sukṛta}: one meaning.}{(Amara 1.4.24)}
\Quo{तिरश्चां मनुष्याणां च वीर्योत्कर्षो धर्मोत्कर्षश्च उत्सर्पिण्याख्यावस्था}{}{When the strength and the \emph{dharma} of animals and of people grow, that state is called the rise.}{(Nīlakaṇṭha, on 3.9, \ToPr{K008}{II\,8})}
\Wd{तपस्, व्रत, श्रद्धा, भक्ति, विरक्ति}{tapas, vrata, śraddhā, bhakti, virakti}{hard discipline; resolve; trust; devotion; losing the taste for it}{what people do with themselves}
\Quo{तच्च चित्तप्रसादनमबाधमानमनेनासेव्यमिति मन्यते}{}{And \emph{tapas}, which clears the mind, is to be practiced as long as it does no harm.}{(Vyāsa, on the \emph{Yogasūtra} 2.1)}
\Quo{क्षुत्पिपासाशीतोष्णादिद्वन्द्वसहने}{}{Bearing hunger and thirst, cold and heat, and the like.}{(\emph{Vācaspatya}, p. 3231, under \emph{tapas})}
\Quo{सम्यक्सङ्कल्पजनितानुष्ठेयक्रियाविशेषरूपम्}{}{Something one carries out because one has firmly resolved on it.}{(\emph{Vācaspatya}, p. 4995, under \emph{vrata})}
\Quo{श्रद्धा चेतसः संप्रसादः\Dn{} सा हि जननीव कल्याणी योगिनं पाति}{}{Śraddhā is a clear and quiet mind; like a good mother it protects him.}{(Vyāsa, on the \emph{Yogasūtra} 1.20)}
\Quo{श्रद्धेयत्वप्रदर्शनमन्येषामपि श्रद्धोत्पादनार्थम्}{}{To show that people who know mathematics trust it, so that others may come to trust it too.}{(Sūryadeva, on 2.1)}
\Wd{नमस्, प्रणाम, मङ्गल, आशिस्}{namas, praṇāma, maṅgala, āśis}{to bow to; something of good promise; a good wish}{bowing, a good beginning, a good wish}
\Quo{स्वापकर्षबोधकव्यापारे}{}{An act by which one shows that one stands lower.}{(\emph{Vācaspatya}, p. 3966, under \emph{namas})}
\Quo{प्रकर्षेण निपत्य प्रणिपत्य, प्रणामं कृत्वेत्यर्थः}{}{Bending all the way down: that is, having bowed.}{(Bhāskara, on 1.1)}
\Quo{इष्टदेवताप्रणामो हि भक्त्या प्रयुक्तः स्वाभिलषितेष्टकार्यविघातिनो विघ्नान्विनिहन्ति}{}{For bowing with devotion to the god one holds dear removes the hindrances to the work one wants to do.}{(Bhāskara, on 2.1)}
\Quo{मङ्गलादीनि हि शास्त्राणि प्रथन्ते वीरपुरुषकाणि च भवन्ति आयुष्मत्पुरुषकाणि च}{}{Treatises that begin with something of good promise spread widely, and their people become strong and live long.}{(Patañjali, \emph{Mahābhāṣya}, Paspaśā)}
\Quo{अभिप्रेतार्थसिद्धिः}{}{That what one has in mind succeeds.}{(\emph{Śabdakalpadruma} 3, p. 564, under \emph{maṅgala})}
\Quo{हितप्रार्थनं, अभीष्टवृद्धिप्रार्थनम्}{}{Asking for somebody’s good, asking that what he wishes for may grow.}{(\emph{Śabdakalpadruma} 1, p. 194, under \emph{āśis})}
\Wd{गोत्र, सप्तर्षि, अगस्त्य}{gotra, saptarṣi, agastya}{line; the Seven Seers; Agastya}{families, and the seers they come from}
\Quo{सप्तानामृषीणामगस्त्याष्टमानां यदपत्यं तद्गोत्रमिति}{}{What descends from the seven seers, with Agastya as the eighth, is a \emph{gotra}.}{(Baudhāyana, quoted in the \emph{Vācaspatya}, p. 2696)}
\Quo{विश्वामित्रो जमदग्निर्भरद्वाजो गौतमोऽत्रिर्वसिष्ठः कश्यप इत्येते सप्तर्षयः}{}{Viśvāmitra, Jamadagni, Bharadvāja, Gautama, Atri, Vasiṣṭha, Kaśyapa: these are the Seven Seers.}{(the commentary on Āpastamba’s rules for the house, on the seats laid out for the seers)}
\Quo{सप्तर्षयो मरीच्यत्रिमुखाश्चित्रशिखण्डिनः}{}{The Seven Seers: Marīci, Atri, and the others.}{(Amara 1.3.229)}
\Wnote{There are two lists of the seven. The one with Marīci names the sons of Brahmā, the other one the forefathers of the families.}
\Wd{दण्ड; भेद}{daṇḍa; bheda}{punishment; sowing fear}{the four punishments; the four ways to get the better of an enemy}
\Quo{पुरा धिग्दण्ड एवासीद्वाग्दण्डस्तदनन्तरम्\Dn{} आसीदादानदण्डोऽपि वधदण्डोऽद्य वर्तते}{}{Long ago there was only the punishment of a “shame on you”; after it came punishment by words. There was loss of property too, and today there is punishment by death.}{(King Dyumatsena to his son, \emph{Mahābhārata} 12.259.19 to 20, quoted at \ToPr{L163}{III\,163})}
\Quo{वाग्दण्डश्चैव धिग्दण्डो विप्राधीनौ तु तावुभौ\Dn{} अर्थदण्डवधावुक्तौ राजायत्तावुभावपि}{}{Punishment by words and the “shame on you” both belong to the Brahmins; loss of property and death both belong to the king.}{(Bṛhaspati 1.1.91)}
\Quo{धिगिति दण्डः\Dn{} निर्भर्त्सनरूपे दण्डे}{}{The punishment “dhik!”: a punishment that is a scolding.}{(\emph{Vācaspatya}, p. 3890, under \emph{dhigdaṇḍa})}
\Quo{शत्रुवशीकरणोपायचतुष्टयान्तर्गततृतीयोपायः}{}{The third of the four ways to get an enemy into one’s power.}{(\emph{Śabdakalpadruma} 3, p. 542, under \emph{bheda})}
\Quo{आत्मीयां दर्शयेदाशां परस्माद्दर्शयेद्भयम्\Dn{} एवं हि दर्शयेद्भिन्नान्यथावद्वशमानयेत्}{}{One should show them hope on one’s own side and fear on the other; when they are divided in this way, one can bring them into one’s power.}{(\emph{Matsyapurāṇa}, quoted there, chapter 222, in the \emph{Śabdakalpadruma} 3, p. 542)}
\Wd{दैवज्ञ, सांवत्सर; नक्षत्रसूचक; पङ्क्तिदूषक}{daivajña, sāṃvatsara; nakṣatra\-sū\-ca\-ka; paṅktidūṣaka}{astronomer; one who only points at the stars; one who spoils the row at the meal}{the astronomer, and the one who only pretends}
\Quo{सांवत्सरो ज्यौतिषिको दैवज्ञगणकावपि}{}{The man of the year, the man of the stars, the knower of what is to come, the calculator: one meaning.}{(Amara 2.8)}
\Quo{अविदित्वैव यः शास्त्रं दैवज्ञत्वं प्रपद्यते\Dn{} स पङ्क्तिदूषकः पापो ज्ञेयो नक्षत्रसूचकः}{}{Who sets up as one who knows, without having learned the science, is to be known as one who only points at the stars, a wrongdoer who spoils the row at the meal.}{(Garga, quoted by Nīlakaṇṭha, \ToPr{L160}{III\,160})}
\GGroup{The sky}
\Wd{प्रवह, आवह}{pravaha, āvaha}{Pravaha; Āvaha}{two of the seven winds}
\Quo{अवागावहतीत्यावह उच्यते}{}{It is called Āvaha because it brings things down.}{(Nīlakaṇṭha, on 3.9, \ToPr{K009}{II\,9})}
\Quo{कदाचिदपि न विश्रान्तिरिति तद्वहनस्य प्रकर्षात्प्रवहशब्दवाच्यत्वम्}{}{Since the things in it are carried around and never rest, its carrying is the strongest, and so it is called Pravaha.}{(Nīlakaṇṭha, on 3.9, \ToPr{K009}{II\,9})}
\Wd{व्यतीपात, वैधृत, गण्डान्त}{vyatīpāta, vaidhṛta, gaṇḍānta}{vyatīpāta; Vaidhṛta; gaṇḍānta}{three moments in the course of Sun and Moon}
\Quo{एकस्मिंश्चन्द्रार्कयोगपर्ययेऽत्र त्रयो व्यतीपाताः चक्रव्यतीपातश्चक्रार्धव्यतीपातः सार्पमस्तकश्च}{}{While Sun and Moon together go around once there are three of them: at the full circle, at the half circle, and the one called the head of the Serpent.}{(Nīlakaṇṭha, on 3.3, \ToPr{K003}{II\,3})}
\Quo{रविशशिनोर्योगे चक्रार्धे एका व्यतीपातस्स्यात्\Dn{} पुनस्तयोर्योगे चक्रे द्वितीयो व्यतीपातस्स्यात्}{}{When Sun and Moon added together make half a circle there is one, and when they make a whole circle the second.}{(Parameśvara, on 3.3)}
\Wd{स्वर्भानु, राहु, केतु}{svarbhānu, rāhu, ketu}{Svarbhānu, Rāhu; Ketu}{the two places where the Moon crosses the Sun's path}
\Quo{यत्त्वा सूर्य स्वर्भानुस्तमसाविध्यदासुरः}{}{When Svarbhānu, the asura, struck you with darkness, O Sun.}{(\emph{Ṛgveda} 5.40.5)}
\Quo{देवलिङ्गप्रतिच्छन्नः स्वर्भानुर्देवसंसदि\Dn{} प्रविष्टः सोममपिबच्चन्द्रार्काभ्यां च सूचितः\Dn{} चक्रेण क्षुरधारेण जहार पिबतः शिरः\Dn{} शिरस्त्वमरतां नीतमजो ग्रहमचीकॢपत्\Dn{} यस्तु पर्वणि चन्द्रार्कावभिधावति वैरधीः}{}{Hidden in the look of a god, Svarbhānu came into the company of the gods and drank, and the Moon and the Sun gave him away. With his discus, sharp as a razor, Viṣṇu took off his head as he drank. The head could no longer die, and Brahmā made it a planet; on the days of new and full moon it still runs at the Moon and the Sun, full of hate.}{(\emph{Bhāgavatapurāṇa} 8.9.24 to 26)}
\Quo{स तु राहोः शरीरम्}{}{Ketu is Rāhu’s body.}{(\emph{Śabdakalpadruma} 2, p. 186, under \emph{ketu})}
\Quo{प्रथमपातात्स्वर्भानोरुत्तरतः, द्वितीयपातात्केतोः दक्षिणतः}{}{From the first crossing, Svarbhānu, the Moon goes north, and from the second, Ketu, south.}{(Nīlakaṇṭha, on 4.3, \ToPr{L004}{III\,4})}
\Quo{छादयति शशी सूर्यं, शशिनं महती च भूच्छाया}{}{The Moon covers the Sun, and the great shadow of the Earth covers the Moon.}{(Āryabhaṭa 4.37, \ToPr{L095}{III\,95})}
\Quo{एवमुपरागकारणमुक्तमिदं दिव्यदृग्भिराचार्यैः\Dn{} राहुरकारणमस्मिन्नित्युक्तः शास्त्रसद्भावः}{}{So the teachers who see what others do not have told what causes an eclipse. Rāhu is not the cause of it: this is the truth of the science.}{(Varāhamihira, \emph{Bṛhatsaṃhitā} 5.13)}
\Wd{स्पर्श, मोक्ष; हनुभेद}{sparśa, mokṣa; hanubheda}{the touch; the release; a breach at the jaw}{how an eclipse begins and how it ends}
\Quo{हनुकुक्षिपायुभेदा द्विर्द्विः सञ्छर्दनं च जरणं च\Dn{} मध्यान्तयोश्च विदरणमिति दश शशिसूर्ययोर्मोक्षाः}{}{A breach at the jaw, at the belly, at the anus, each of them twice, vomiting, digesting, and tearing in the middle and at the ends: these are the ten releases of the Moon and the Sun.}{(Varāhamihira, \emph{Bṛhatsaṃhitā} 5.81)}
\Quo{आग्नेय्यां पूर्वदक्षिणस्यां दिशि यद्यपगमनं निवर्त्तनं तमः करोति तदा स मोक्षो दक्षिणहनुभेदसञ्ज्ञितः}{}{When the darkness goes away in the southeast, that release is called a breach at the right jaw.}{(Bhaṭṭotpala, on the \emph{Bṛhatsaṃhitā} 5.82)}
\Wd{ग्रहयुद्ध}{grahayuddha}{battles of planets}{battles of planets}
\Quo{ताराग्रहाणामन्योन्यं स्यातां युद्धसमागमौ}{}{The star-planets have battles and meetings with one another.}{(\emph{Sūryasiddhānta} 7.1)}
\Quo{रूक्षो विवर्णो विध्वस्तो विजितो दक्षिणाश्रितः}{}{Rough, pale, dim, and in the south: he is beaten.}{(\emph{Sūryasiddhānta} 7.21)}
\Quo{उदक्स्थो दक्षिणस्थो वा भार्गवः प्रायशो जयी}{}{Whether he stands in the north or in the south, Venus wins as a rule.}{(\emph{Sūryasiddhānta} 7.23)}
\Wd{कुहू}{kuhū}{Kuhū}{the day of the new moon when nothing is seen of it}
\Quo{सा दृष्टेन्दुः सिनीवाली सा नष्टेन्दुकला कुहूः}{}{When the Moon is still seen on the day of the new moon, the day is Sinīvālī; when its last digit is gone, Kuhū.}{(Amara 1.4.268)}
\Wd{दृक्क्षेप; दृग्गति}{dṛkkṣepa; dṛggati}{ecliptic zenith distance; zenith distance in longitude}{how far the ecliptic passes from the zenith; the part along the ecliptic}
\Quo{लग्नादध ऊर्ध्वमपि यद्वृत्तं तद्दृक्क्षेपसममण्डलसंज्ञम्, अपमण्डलतद्विवरं दृक्क्षेपाख्यम्}{}{The circle that goes straight down and up from the rising point is called the prime vertical of the \emph{dṛkkṣepa}, and the gap between it and the ecliptic is called \emph{dṛkkṣepa}.}{(Nīlakaṇṭha, on 4.33, \ToPr{L072}{III\,72})}
\Quo{दृग्दृक्क्षेपकृतिविशेषितस्य मूलं स्वदृग्गतिः}{}{The root of the difference of the squares of the zenith distance and the \emph{dṛkkṣepa} is the \emph{dṛggati}.}{(Āryabhaṭa 4.34, \ToPr{L081}{III\,81})}
\Quo{वित्रिभलग्नग्रहयोरन्तरालापमण्डलखण्डज्या दृग्गतिजीवा}{}{The Sine of the piece of the ecliptic between its highest point and the planet: that is the \emph{dṛggati}.}{(Sūryadeva, on 4.34)}
\GPart{The technical words}\Full{The words of mathematics and astronomy, and of the talk between Nīlakaṇṭha and his listener.}
\GGroup{The talk}
\GRow{ननु}{nanu}{But ...?}{An objection from somebody who listens.}
\GRow{सत्यम्; मैवम्; नैष दोषः}{satyam; maivam; naiṣa doṣaḥ}{True. No. There is nothing wrong with that.}{}
\GRow{उच्यते}{ucyate}{Here is the answer.}{Also: I will tell you.}
\GRow{कुतः; कथम्; कथं पुनः}{kutaḥ; katham; kathaṃ punaḥ}{Why? How? How then?}{}
\GRow{तद्यथा; तथाहि; किञ्च; यद्वा, अथवा; इतरथा, अन्यथा}{tadyathā; tathāhi; kiñca; yadvā, athavā; itarathā, anyathā}{like this; for, you see; besides; or else; otherwise}{}
\GRow{इत्यर्थः; इति भावः; एतदुक्तं भवति}{ityarthaḥ; iti bhāvaḥ; etaduktaṃ bhavati}{that is what it means; that is the idea; what this says is}{}
\GRow{अत आह; अतएवाह}{ata āha; ataevāha}{and so he says; that is why he says}{He is Āryabhaṭa, or whoever is quoted.}
\GRow{द्योत्यते; सूचितम्}{dyotyate; sūcitam}{shows; is hinted at}{}
\GGroup{The book}
\GRow{सूत्र}{sūtra}{rule, verse}{A teaching in its shortest form: rule where it states one, otherwise verse. In a figure \SA{सूत्र} is a string or a line.}
\GRow{पाद}{pāda}{chapter}{\SA{गणितपादः} the chapter on mathematics, \SA{कालक्रियापादः} the chapter on the reckoning of time, \SA{गोलपादः} the chapter on the sphere, \SA{गीतिकापादः} the chapter in gītikā verses. Otherwise \SA{पाद} is a quarter, of a verse or of a circle.}
\GRow{शास्त्र; सिद्धान्त; तन्त्र; करण}{śāstra; siddhānta; tantra; karaṇa}{science, treatise; system of astronomy; treatise; handbook}{\SA{करण} is also the half of a lunar day.}
\GRow{आचार्य}{ācārya}{the teacher, the master}{Without a name: Āryabhaṭa.}
\GRow{गणित; ग्रहगणित; लौकिकगणित}{gaṇita; grahagaṇita; lau\-ki\-ka\-ga\-ṇi\-ta}{mathematics, calculation; the calculation of the planets; everyday mathematics}{}
\GRow{गोलविद्; युक्तिविद्; न्यायविद्}{golavid; yuktivid; nyāyavid}{one who knows the sphere; one who knows the reasons; one who knows the principles}{}
\GRow{मीमांसा; विद्यास्थान}{mīmāṃsā; vidyāsthāna}{Mīmāṃsā; branch of knowledge}{\SA{मीमांसा} finds out by argument what the Veda tells one to do.}
\GRow{योजन; हस्त; अङ्गुल}{yojana; hasta; aṅgula}{yojana; cubit; fingerbreadth}{A yojana is 8,000 times the height of a man, a cubit is 24 fingerbreadths.}
\GGroup{Reasoning}
\GRow{युक्ति}{yukti}{reason, reasoning}{Why a rule is right.}
\GRow{उपपत्ति; वासना}{upapatti; vāsanā}{proof}{Two words for the same thing: what shows why a rule is right. \SA{वासना} is literally what stays behind in the mind, like a scent. It is mostly the word of Nārāyaṇa, who explains verses 15 to 26 (\ToPr{G139}{I\,135}).}
\GRow{प्रत्यय}{pratyaya}{check; being sure}{What makes one sure: the five checks of the size of the Earth.}
\GRow{न्याय}{nyāya}{principle}{\SA{त्रैराशिकन्याय} the principle of the rule of three, \SA{भुजाकोटिकर्णन्याय} the principle of base, upright and hypotenuse.}
\GRow{प्रमाण; प्रत्यक्ष; अनुमान; आप्त}{pramāṇa; pratyakṣa; anumāna; āpta}{means of knowledge; perception, what one sees; inference; a person whose word can be relied on}{In the rule of three \SA{प्रमाण} is the measure.}
\GRow{लिङ्ग; व्याप्ति}{liṅga; vyāpti}{sign; invariable connection}{}
\GRow{अर्थवाद; अन्यपर}{arthavāda; anyapara}{words of praise; meant for something else}{}
\GRow{अतिदेश; उपलक्षण}{atideśa; upalakṣaṇa}{is carried over; stands for others of its kind as well}{}
\GRow{अनवस्था; चक्रक}{anavasthā; cakraka}{a regress without end; going round in a circle}{}
\GRow{परीक्षा; परीक्ष्य}{parīkṣā; parīkṣya}{testing; by testing}{By looking at the sky, often with an instrument.}
\GRow{दृक्; दृक्संवाद, दृक्साम्य; संवाद}{dṛk; dṛksaṃvāda, dṛksāmya; saṃvāda}{seeing, the eye; agreement with what one sees; agreement}{}
\GRow{विप्रतिपत्ति, विसंवाद}{vipratipatti, visaṃvāda}{disagreement}{}
\GRow{छेद्यक}{chedyaka}{drawing}{A figure drawn to show something.}
\GGroup{Numbers}
\GRow{त्रैराशिक; प्रमाण, फल, इच्छा, इच्छाफल}{trairāśika; pramāṇa, phala, icchā, icchāphala}{rule of three; the measure, the fruit, the wish, the fruit of the wish}{If the measure gives this fruit, what does the wish give? Elsewhere \SA{फल} is the result.}
\GRow{गुण्य; गुणकार, गुणक; संवर्ग, घात, वध, हति, अभ्यास}{guṇya; guṇakāra, guṇaka; saṃvarga, ghāta, vadha, hati, abhyāsa}{multiplicand; multiplier; product}{}
\GRow{हार्य, भाज्य; हारक, हार, भागहार, भाजक; लब्ध, आप्त}{hārya, bhājya; hāraka, hāra, bhāgahāra, bhājaka; labdha, āpta}{dividend; divisor; quotient}{}
\GRow{वर्ग, कृति; मूल, पद; घन; घनमूल}{varga, kṛti; mūla, pada; ghana; ghanamūla}{square; square root; cube; cube root}{}
\GRow{ओज, विषम; युग्म, सम; वर्गस्थान, अवर्गस्थान}{oja, viṣama; yugma, sama; vargasthāna, avargasthāna}{odd; even; square place, non-square place}{Of the places of the digits.}
\GRow{करणी}{karaṇī}{surd}{A number given by its square, because the root does not come out.}
\GRow{निरवयव; सावयव; निःशेष}{niravayava; sāvayava; niḥśeṣa}{with nothing left over; with something left over; without remainder}{Literally without parts, with parts: whether a measure fits a whole number of times.}
\GRow{अंश; छेद; सवर्णन}{aṃśa; cheda; savarṇana}{part, numerator; denominator; bringing to one kind}{To one denominator.}
\GRow{योग; अन्तर, विश्लेष, विशेष}{yoga; antara, viśleṣa, viśeṣa}{sum; difference}{}
\GRow{धन; ऋण; क्षेप; संस्कार}{dhana; ṛṇa; kṣepa; saṃskāra}{positive, added; negative, subtracted; additive; correction}{}
\GRow{स्थूल, स्थौल्य; सूक्ष्म; आसन्न; प्रायः, प्रायिक; वास्तव}{sthūla, sthaulya; sūkṣma; āsanna; prāyaḥ, prāyika; vāstava}{rough, roughness; exact; close; approximately, approximate; actual}{\SA{आसन्न} is what Āryabhaṭa says of his number for the circle. Nīlakaṇṭha asks why the actual number is left aside and only one that is close is given.}
\GRow{विपरीतकर्म; परिकर्म}{vi\-pa\-rī\-ta\-karma; parikarma}{working backward; operation}{}
\GRow{मूल; मूलफल; फल}{mūla; mūlaphala; phala}{capital; interest on the capital; interest}{Only where he speaks of money.}
\GGroup{Figures}
\GRow{क्षेत्र; फल, क्षेत्रफल; घन; घनफल}{kṣetra; phala, kṣetraphala; ghana; ghanaphala}{figure; area; solid; volume}{\SA{क्षेत्र} beside \SA{काल}, time, is space.}
\GRow{समवृत्त}{samavṛtta}{evenly round circle}{}
\GRow{त्र्यश्र; जात्यत्र्यश्र; समचतुरश्र; आयतचतुरश्र; विषमचतुरश्र; चतुरश्र}{tryaśra; jātyatryaśra; sa\-ma\-ca\-tu\-raśra; ā\-ya\-ta\-ca\-tu\-raśra; vi\-ṣa\-ma\-ca\-tu\-raśra; caturaśra}{triangle; right triangle; square; rectangle; irregular quadrilateral; quadrilateral}{The names speak of the sides only: equal, long, unequal. That the angles are right is said by the diagonals (\ToPr{G039}{I\,39}). \SA{चतुरश्र} alone is often a square or a rectangle, as the place shows.}
\GRow{षडश्रि; द्वादशाश्रि}{ṣaḍaśri; dvādaśāśri}{pyramid with six edges; solid with twelve edges}{}
\GRow{भूमि, भू; मुख; बाहु, भुजा; पार्श्व}{bhūmi, bhū; mukha; bāhu, bhujā; pārśva}{ground; face; side; side}{A triangle or a quadrilateral stands on its ground; the face is the side opposite.}
\GRow{भुजा, दोः; कोटि; कर्ण, श्रुति}{bhujā, doḥ; koṭi; karṇa, śruti}{base; upright; hypotenuse}{Of a right triangle: base and upright are the two sides at the right angle, however they lie. \SA{कर्ण} in a quadrilateral is the diagonal.}
\GRow{लम्ब, अवलम्बक}{lamba, avalambaka}{perpendicular; plumb line}{Plumb line where a weight hangs on a string.}
\GRow{आयाम; विस्तार; उत्सेध}{āyāma; vistāra; utsedha}{length; width; height}{}
\GRow{केन्द्र; परिधि, परिणाह; व्यास, विष्कम्भ; व्यासार्ध}{kendra; paridhi, pariṇāha; vyāsa, viṣkambha; vyāsārdha}{center; circumference; diameter; radius}{}
\GRow{सम्पात, पात}{sampāta, pāta}{crossing}{Where lines or circles meet.}
\GRow{तुल्यस्वभाव; तुल्याकार}{tulyasva\-bhā\-va; tulyākāra}{of the same nature; of the same shape}{He explains himself what he means; today we say similar.}
\GRow{व्यस्तदिक्क; तिर्यक्, तिरश्चीन; समतिरश्चीन}{vyastadikka; tiryak, tiraścīna; sa\-ma\-ti\-raścī\-na}{at right angles; slanting, across; straight across}{}
\GRow{विप्रकर्ष; अन्तराल, विवर}{viprakarṣa; antarāla, vivara}{distance; the space between}{}
\GRow{अधः; ऊर्ध्वम्}{adhaḥ; ūrdhvam}{down, below; up, above}{}
\GRow{शलाका; बिन्दु; कर्कट; मत्स्य}{śalākā; bindu; karkaṭa; matsya}{rod; point; compasses; fish}{The fish is the lens between two circles.}
\GGroup{Bow and string}
\GRow{चाप, धनुः}{cāpa, dhanuḥ}{arc}{Bow where he explains the words.}
\GRow{ज्या, जीवा, गुण, मौर्वी, ज्यार्ध, अर्धज्या}{jyā, jīvā, guṇa, maurvī, jyārdha, ardhajyā}{Sine}{With a capital, because it is a length: half the string of the double arc. Where he explains the words: string and half string.}
\GRow{समस्तज्या}{samastajyā}{full chord}{}
\GRow{खण्डज्या, ज्याखण्ड; पिण्डज्या}{khaṇḍajyā, jyākhaṇḍa; piṇḍajyā}{Sine difference; tabular Sine}{}
\GRow{कोटिज्या; शर, बाण; उत्क्रमज्या}{koṭijyā; śara, bāṇa; utkramajyā}{Cosine; arrow; Versed Sine}{The arrow stands between the middle of the string and the bow.}
\GRow{त्रिज्या}{trijyā}{Radius}{With a capital: the Sine of three signs, 3438 minutes.}
\GRow{चापीकरण}{cāpīkaraṇa}{turning a Sine into its arc}{}
\GGroup{Series and the grinding}
\GRow{श्रेढी; गच्छ, पद; आदि, मुख; चय, उत्तर; अन्त्यधन; मध्यधन; सर्वधन}{śreḍhī; gaccha, pada; ādi, mukha; caya, uttara; antyadhana; madhyadhana; sarvadhana}{series; number of terms; first term; common difference; last term; middle term; sum of all terms}{}
\GRow{चितिघन; वर्गचितिघन; घनचितिघन; चितिवर्ग}{citighana; varga\-ci\-ti\-gha\-na; gha\-na\-ci\-ti\-gha\-na; citivarga}{the pile; the pile of squares; the pile of cubes; the square of the pile}{\SA{चिति} is a pile of bricks in layers. The word \SA{चितिवर्ग} means the square of 1 + 2 + 3 + ...}
\GRow{कुट्टाकार; अग्र; अधिकाग्र, ऊनाग्र}{kuṭṭākāra; agra; adhikāgra, ūnāgra}{the grinding; remainder; the greater remainder, the smaller remainder}{The grinding is a way to find whole numbers that fit given remainders. H. T. Colebrooke called it the pulverizer in 1817, and that name is still common.}
\GRow{अपवर्तन; दृढ}{apavartana; dṛḍha}{reduction; reduced}{\SA{दृढ} is firm: nothing divides both any more.}
\GRow{मति; वल्ली}{mati; vallī}{the number thought of; creeper}{The number thought of is one that one is free to choose. The creeper is the column of quotients, one hanging below the other.}
\GGroup{Time}
\GRow{सौर; चान्द्र; सावन; आर्क्ष, नाक्षत्र}{saura; cāndra; sāvana; ārkṣa, nākṣatra}{solar; lunar; civil; sidereal}{}
\GRow{तिथि; पर्वन्; अधिमास; अवम, ऊनरात्र, तिथिप्रलय}{tithi; parvan; adhimāsa; avama, ūnarātra, tithipralaya}{lunar day; new or full moon; intercalary month; omitted lunar day}{}
\GRow{नाडिका, घटिका; विनाडिका; प्राण, असु}{nāḍikā, ghaṭikā; vināḍikā; prāṇa, asu}{nāḍikā; vināḍikā; breath}{A 60th of a day, a 60th of that, a sixth of that. In the time of one breath the sky turns by one minute of arc.}
\GRow{अहर्गण, द्युगण; भगण; युग; कल्प; मन्वन्तर}{ahargaṇa, dyugaṇa; bhagaṇa; yuga; kalpa; manvantara}{number of days elapsed; revolution; cycle, age; day of Brahmā; the time of a Manu}{}
\GRow{शाक, शकाब्द; ध्रुवक}{śāka, śakābda; dhruvaka}{Śaka year; epoch constant}{Śaka years are counted from 78 CE. The epoch constant is the position on the day from which one calculates.}
\GRow{अयन; अयनचलन; विषुवत्}{ayana; ayanacalana; viṣuvat}{half of the year, solstice; shift of the solstices; equinox}{}
\GRow{प्रतिपत्ति, छेद}{pratipatti, cheda}{beginning, end}{Of a lunar day and the like.}
\GGroup{The sphere}
\GRow{गोल; भूगोल; भगोल; खगोल; वायुगोल; दृग्गोल}{gola; bhūgola; bhagola; khagola; vāyugola; dṛggola}{sphere; globe of the Earth; sphere of the stars; sphere of the sky; sphere of the wind; sphere of the observer}{The sphere of the wind turns once a day and has the equator and its poles. It carries the sphere of the stars, which has the ecliptic and its poles.}
\GRow{ज्योतिश्चक्र, भचक्र; भपञ्जर}{jyotiścakra, bhacakra; bhapañjara}{circle of the stars; cage of the stars}{}
\GRow{प्रवह}{pravaha}{Pravaha}{The wind that carries the stars around.}
\GRow{घटिकामण्डल, विषुवन्मण्डल; अपक्रममण्डल, अपमण्डल; विक्षेपमण्डल}{gha\-ṭi\-kā\-maṇḍa\-la, vi\-ṣu\-vanmaṇḍa\-la; a\-pakra\-ma\-maṇḍa\-la, apamaṇḍala; vikṣe\-pa\-maṇḍa\-la}{equator; ecliptic; inclined circle}{The inclined circle is the path of the Moon or of a planet.}
\GRow{क्षितिज; उन्मण्डल; सममण्डल; दक्षिणोत्तरमण्डल; दृङ्मण्डल; स्वाहोरात्र}{kṣitija; unmaṇḍala; samamaṇḍala; dakṣi\-ṇotta\-ra\-maṇḍa\-la; dṛṅmaṇḍala; svāhorātra}{horizon; six o'clock circle; prime vertical; meridian; vertical circle; day circle}{The six o'clock circle is the horizon of a place on the equator. The prime vertical runs through the east, the zenith, and the west, the vertical circle through the zenith and the planet. On its day circle a body goes around once a day.}
\GRow{स्वस्तिक}{svastika}{cross}{The point where great circles cross on the sphere.}
\GRow{खमध्य; ध्रुव; राशिकूट}{khamadhya; dhruva; rāśikūṭa}{zenith; pole; pole of the ecliptic}{At the \SA{राशिकूट} the twelve signs come together.}
\GRow{राशि; भाग, अंश; कला, लिप्ता; विकला; तत्परा}{rāśi; bhāga, aṃśa; kalā, liptā; vikalā; tatparā}{sign; degree; minute; second; third}{With numbers \SA{राशि} is a number or a quantity.}
\GRow{अपक्रम, क्रान्ति; विक्षेप; अक्ष; लम्बक}{apakrama, krānti; vikṣepa; akṣa; lambaka}{declination; latitude; geographical latitude; colatitude}{}
\GRow{द्युज्या; क्षितिज्या; चर, चरदल; अर्काग्रा}{dyujyā; kṣitijyā; cara, caradala; arkāgrā}{day radius; Earth Sine; ascensional difference; Sine of the amplitude}{The day radius is the radius of the day circle. The ascensional difference is the time that a body needs from the horizon to the six o'clock circle, and the Earth Sine is its Sine on the day circle. The amplitude is how far from due east a body rises.}
\GRow{शङ्कु; छाया; दृग्ज्या; शङ्क्वग्र}{śaṅku; chāyā; dṛgjyā; śaṅkvagra}{gnomon, Sine of the altitude; shadow; Sine of the zenith distance; base of the gnomon}{The gnomon is a stick, and also the perpendicular from a body in the sky down to the plane of the horizon. Its shadow is then the Sine of the zenith distance.}
\GRow{लग्न; अस्तलग्न; मध्यलग्न; दृक्क्षेपलग्न}{lagna; astalagna; madhyalagna; dṛkkṣe\-pa\-lagna}{ascendant; descendant; the point of the ecliptic on the meridian; the highest point of the ecliptic}{The ascendant is the point of the ecliptic that is rising, the descendant the one that is setting.}
\GRow{दृक्क्षेप; दृक्क्षेपमण्डल; दृग्गति}{dṛkkṣepa; dṛkkṣe\-pa\-maṇḍa\-la; dṛggati}{ecliptic zenith distance; ecliptic zenith circle; zenith distance in longitude}{How far the ecliptic passes from the zenith; the circle on which that is measured; the part of a planet’s zenith distance that lies along the ecliptic.}
\GRow{मध्यज्या; उदयज्या}{madhyajyā; udayajyā}{middle Sine; rising Sine}{The middle Sine is the Sine of the distance from the zenith to the point of the ecliptic on the meridian, the rising Sine that of the arc of the horizon from due east to the ascendant.}
\GRow{लम्बन; नति}{lambana; nati}{parallax in longitude; parallax in latitude}{Parallax is how far a body is shifted because we look at it from the surface of the Earth and not from its center.}
\GRow{वलन; आक्ष; आयन; दृक्कर्म, दर्शनसंस्कार}{valana; ākṣa; āyana; dṛkkarma, darśa\-na\-saṃskā\-ra}{deflection; from the geographical latitude; from the solstices; correction for the observer}{}
\GGroup{The circles of the planets}
\GRow{ग्रह; ताराग्रह; नक्षत्र, भ}{graha; tārāgraha; nakṣatra, bha}{planet; star-planet; star, asterism}{Sun and Moon are planets too; the five others are the star-planets.}
\GRow{मध्यम; स्फुट; स्फुटमध्यम}{madhyama; sphuṭa; sphu\-ṭa\-madhya\-ma}{mean, mean planet; true, true planet; true mean planet}{\SA{मध्य} alone often means the same. The true mean planet is corrected for the slow apogee only.}
\GRow{मन्दोच्च; शीघ्रोच्च; उच्च; नीच; पात}{mandocca; śīghrocca; ucca; nīca; pāta}{slow apogee; fast apogee; apogee; perigee; node}{\SA{उच्च} is high and \SA{नीच} low. At its apogee a planet is farthest from us. Its first correction is reckoned from the slow apogee, the second from the fast one, which for Mars, Jupiter, and Saturn is the mean Sun. The nodes are the places where its path crosses the ecliptic.}
\GRow{कक्ष्या; कक्ष्यामण्डल; प्रतिमण्डल; उच्चनीचवृत्त}{kakṣyā; kakṣyā\-maṇḍa\-la; pratimaṇḍala; ucca\-nī\-ca\-vṛtta}{orbit; orbit circle; eccentric circle; circle of high and low}{The orbit circle has its center in the center of the Earth. The circle of high and low is what is called epicycle today.}
\GRow{मन्दवृत्त; शीघ्रवृत्त; कर्णवृत्त}{mandavṛtta; śīghravṛtta; karṇavṛtta}{slow circle; fast circle; circle of the hypotenuse}{}
\GRow{केन्द्र; भुजाफल, दोःफल; कोटिफल; अन्त्यफल; पद}{kendra; bhujāphala, doḥphala; koṭiphala; antyaphala; pada}{anomaly; base result; upright result; greatest result; quadrant}{The anomaly is how far the mean planet is from its apogee. The base result and the upright result are the two sides of the small triangle in the circle of high and low, and the greatest result is the radius of that circle.}
\GRow{विपरीतकर्ण; अविशेष; सकृत्}{vi\-pa\-rī\-ta\-karṇa; aviśeṣa; sakṛt}{inverse hypotenuse; repeating until nothing changes; in one step}{}
\GRow{गति, भुक्ति, भोग; वक्र; अनुलोम; प्रतिलोम}{gati, bhukti, bhoga; vakra; anuloma; pratiloma}{motion, daily motion; retrograde; forward; backward}{}
\GGroup{Eclipses and the Moon}
\GRow{ग्रहण; ग्राह्य, छाद्य; ग्राहक, छादक; ग्रास}{grahaṇa; grāhya, chādya; grāhaka, chādaka; grāsa}{eclipse; the one that is seized, covered; the one that seizes, covers; the bite}{The bite is how far the one disk goes into the other.}
\GRow{स्पर्श; मोक्ष; स्थित्यर्ध; विमर्दार्ध}{sparśa; mokṣa; sthityardha; vimardārdha}{the touch; the release; half the duration; half the totality}{}
\GRow{बिम्ब; तमः, भूच्छाया; सित; शृङ्गोन्नति}{bimba; tamaḥ, bhūcchāyā; sita; śṛṅgonnati}{disk; the darkness, the shadow of the Earth; the bright part; elevation of the horn}{}
\GRow{ग्रहयोग; भेद}{grahayoga; bheda}{meeting of planets; one covering the other}{}
\GGroup{What the old books say about some of these words}\Full{These sentences are from books that Nīlakaṇṭha and his readers knew and from his own. The English is ours.}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}ज्या; चाप; शर; कोटि}\enspace{\ENset\emph{jyā; cāpa; śara; koṭi}}\par\nobreak\vskip 2pt
\Quo{लस्तकस्तु धनुर्मध्यं मोर्वी ज्या शिञ्जिनी गुणः}{(अमरकोशः २)}{The grip is the middle of the bow. \emph{Maurvī}, \emph{jyā}, \emph{śiñjinī}, \emph{guṇa}: the bowstring.}{(\emph{Amarakośa} 2)}
\Quo{कोटिरस्याटनी}{(अमरकोशः २, धनुषः)}{\emph{Koṭi} and \emph{aṭanī}: its tip.}{(\emph{Amarakośa} 2, of the bow)}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}न्याय; युक्ति; उपपत्ति; वासना}\enspace{\ENset\emph{nyāya; yukti; upapatti; vāsanā}}\par\nobreak\vskip 2pt
\Quo{प्रमाणैरर्थपरीक्षणं न्यायः}{(वात्स्यायनः, न्यायभाष्यम् १.१.१)}{To test a thing by the means of knowledge: that is \emph{nyāya}.}{(Vātsyāyana, \emph{Nyāyabhāṣya} 1.1.1)}
\Quo{अयं न विप्रतिपत्तियोग्यः, स्वसंवेद्यत्वाद् युक्तीनाम्}{(नीलकण्ठः)}{These leave no room for dispute, because everyone can see for himself whether a reason holds.}{(Nīlakaṇṭha, \ToPr{L128}{III\,128})}
\Quo{अतोऽर्थात्मना सदा सत्यमेवेदं न्यायानां कदाचिदप्यबाध्यत्वात्}{(नीलकण्ठः)}{In its meaning, then, it is true at all times, because its principles can never be overturned.}{(Nīlakaṇṭha, \ToPr{L161}{III\,161})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}अनुमान; लिङ्ग; व्याप्ति}\enspace{\ENset\emph{anumāna; liṅga; vyāpti}}\par\nobreak\vskip 2pt
\Quo{यत्र यत्र धूमस्तत्राग्निरिति साहचर्यनियमो व्याप्तिः}{(अन्नम्भट्टः, तर्कसङ्ग्रहः)}{“Wherever there is smoke, there is fire.” Such a rule, that the two go together, is the invariable connection.}{(Annambhaṭṭa, \emph{Tarkasaṅgraha})}
\Quo{यथाद्य गणकैः तिथ्यादयोऽनुमीयन्ते, एवं कालान्तरेऽपि तत्तत्कालभवास्तिथ्यादयो ग्रहभैर्लिङ्गभूतैर्नक्षत्रराश्युपलक्षिते ज्योतिश्चक्रेऽनुमेयाः}{(नीलकण्ठः)}{Those who calculate today infer the lunar days and the rest. In the same way the lunar days of other times can be inferred, with the planets and the stars as signs, in the circle of lights that the asterisms and the signs mark out.}{(Nīlakaṇṭha, \ToPr{K018}{II\,18})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}अर्थवाद; अन्यपर}\enspace{\ENset\emph{arthavāda; anyapara}}\par\nobreak\vskip 2pt
\Quo{स्तुतिशब्दाः स्तुवन्तः क्रियां प्ररोचयमाणा अनुष्ठातॄणामुपकरिष्यन्ति क्रियायाः}{(शबरः, मीमांसाभाष्यम् १.२.७)}{Words of praise make an act attractive to those who are to carry it out, and in this way they help the act.}{(Śabara, \emph{Mīmāṃsābhāṣya} 1.2.7)}
\Quo{भट्टकुमारेण प्रभाकरेण चार्थवादानामन्यपरत्वाद् यथाश्रुतार्थे प्रामाण्याभाव एवाङ्गीक्रियते, नैवमस्माभिः}{(नीलकण्ठः)}{Bhaṭṭa Kumārila and Prabhākara hold that words of praise are meant for something else, and that they therefore have no authority at all for what they say word for word. We do not.}{(Nīlakaṇṭha, \ToPr{L027}{III\,27})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}अतिदेश}\enspace{\ENset\emph{atideśa}}\par\nobreak\vskip 2pt
\Quo{अतिदेशो नाम ये परत्र विहिता धर्मास्तमतीत्यान्यत्र तेषां देशः\Dn{} यथा देवदत्तस्य भोजनविधिं कृत्वा}{(शबरः, मीमांसाभाष्यम् ७.१.१२)}{Carrying over means that rules given for one thing are taken beyond it and applied to another. Somebody has said, for instance, how Devadatta is to be fed}{(Śabara, \emph{Mīmāṃsābhāṣya} 7.1.12)}
\Quo{तमेव विधिं यज्ञदत्तेऽतिदिशति, देवदत्तवद्यज्ञदत्तो भोजयितव्य इति}{(तत्रैव)}{and carries the same rule over to Yajñadatta: feed Yajñadatta like Devadatta.}{(the same)}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}लोक; वृद्धव्यवहार}\enspace{\ENset\emph{loka; vṛddhavyavahāra}}\par\nobreak\vskip 2pt
\Quo{लोक्येते यत्र शब्दार्थौ लोकस्तेन स उच्यते}{(नीलकण्ठः)}{\emph{Loka}, the world, has its name because it is there that word and meaning are seen (\emph{lokyete}).}{(Nīlakaṇṭha, \ToPr{L130}{III\,130}, quoted)}
\Quo{वृद्धव्यवहारे तु गामानयेत्यादिवाक्यप्रयोगानन्तरं शिष्यादिभिः क्रियमाणं गवानयनादिकं दृष्ट्वैव बालैः शब्दार्थसम्बन्धोऽवगन्तुं शक्यः}{(नीलकण्ठः)}{But when elders talk with one another, somebody says “Bring the cow!”, a pupil or someone else brings the cow, and children who only watch this can understand how word and meaning belong together.}{(Nīlakaṇṭha, \ToPr{L130}{III\,130})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}अधः; गुरुद्रव्य}\enspace{\ENset\emph{adhaḥ; gurudravya}}\par\nobreak\vskip 2pt
\Quo{गुरुद्रव्यपतनं ह्यधोदिशो लक्षणम्}{(नीलकण्ठः)}{For down is the direction in which heavy things fall.}{(Nīlakaṇṭha, \ToPr{G094}{I\,90})}
\Quo{यतो जगदण्डमध्य एव सर्वेषां द्रव्याणां पिपतिषा ततो भूम्यवयवाश्च सर्वेऽप्यहमहमिकया तत्र पतन्तः परस्परं प्रतिबद्धत्वात् तामेव गोलाकारां पिण्डीकुर्वन्ति}{(नीलकण्ठः)}{All things want to fall to the middle of the egg of the world. So all the parts of the Earth fall there too, each one wanting to be first, and because they hold each other up they pack themselves together into the Earth, round as a ball.}{(Nīlakaṇṭha, \ToPr{G094}{I\,90})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}मेधी}\enspace{\ENset\emph{medhī}}\par\nobreak\vskip 2pt
\Quo{पुंसि मेधिः खले दारु न्यस्तं यत्पशुबन्धने}{(अमरकोशः २)}{\emph{Medhi}: the post that is set up on the threshing floor to tie the cattle to.}{(\emph{Amarakośa} 2)}
\Quo{मेधी इव स्थिता}{(सोमेश्वरः, आर्यभटीयभाष्यम् ३.१५)}{It stands there like the post on a threshing floor.}{(Someśvara on \emph{Āryabhaṭīya} 3.15)}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}तमः; ग्रहण}\enspace{\ENset\emph{tamaḥ; grahaṇa}}\par\nobreak\vskip 2pt
\Quo{छादयति शशी सूर्यम्, शशिनं महती च भूच्छाया}{(आर्यभटीयम् ४.३७)}{The Moon covers the Sun, and the great shadow of the Earth covers the Moon.}{(\emph{Āryabhaṭīya} 4.37)}
\Quo{छायायास्तमस्त्वं लोके प्रसिद्धमेवेति हिशब्देन द्योतितम्}{(नीलकण्ठः)}{That a shadow is darkness is well known in the world: this is what the word “for” points to.}{(Nīlakaṇṭha, \ToPr{L096}{III\,96})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}मति}\enspace{\ENset\emph{mati}}\par\nobreak\vskip 2pt
\Quo{मतिगुणम्, स्वबुद्धिगुणमिति अर्थः}{(भास्करः, आर्यभटीयभाष्यम् २.३२)}{“Times the number thought of” means: times a number from one’s own mind.}{(Bhāskara on \emph{Āryabhaṭīya} 2.32)}
\Quo{यत् पुनर्मतिगुणमधिकाग्रभागहारशिष्टं तदग्रान्तरे अग्रयोरुभयोरन्तरे क्षिप्त्वाप्यूनाग्रभागहारेण हृते यथा शेषस्य शून्यता स्यात् तथा हरणं यया संख्ययाधिकाग्रभागहारशेषे गुणिते भवति सैव संख्या मतिशब्देनोच्यते}{(नीलकण्ठः)}{What is left of the divisor that belongs to the greater remainder is multiplied by the number thought of. Add this to the difference of the two remainders, divide by the divisor that belongs to the smaller remainder, and let nothing be left over: the number that does this, when one multiplies by it, is what the word \emph{mati} means.}{(Nīlakaṇṭha, \ToPr{G166}{I\,162})}
\par\addvspace{5pt}\needspace{4\baselineskip}\noindent{\SAset\color{Ink}प्रतिकञ्चुक}\enspace{\ENset\emph{pratikañcuka}}\par\nobreak\vskip 2pt
\Quo{अस्य प्रतिकञ्चुकं प्रतिबिम्बं यः करोति}{(सोमेश्वरः, आर्यभटीयभाष्यम् ४.५०)}{whoever makes a \emph{pratikañcuka} of it, a mirror image}{(Someśvara on \emph{Āryabhaṭīya} 4.50)}
\Ptitle{books}{The verses he quotes}{APPENDIX\quad /\quad 2}{The verses he quotes}{परिशिष्टम् २}{उद्धृताः श्लोकाः}\Full{The commentary has 703 verses besides those that it explains. Some are Nīlakaṇṭha’s own, the others are quoted. The list gives the pages of the print, with its three volumes I, II, and III, and in brackets, where it could be found, the number of the verse in the book quoted. He names many of these books himself. The others were found by comparing every verse with sixty-five old texts.}
\GGroup{His own books}
\Bk{\emph{Tantrasaṅgraha}}{Finished in 1500, on all calculations of astronomy.}{65 verses: \ToPr{G055}{I\,55}, \ToPr{G060}{58}, \ToPr{G116}{112}, \ToPr{G117}{113}, \ToPr{K047}{II\,47}, \ToPr{K048}{48}, \ToPr{K049}{49}, \ToPr{K057}{57}, \ToPr{K062}{62}, \ToPr{L018}{III\,18}, \ToPr{L063}{63}, \ToPr{L071}{71}, \ToPr{L072}{72}, \ToPr{L087}{87}, \ToPr{L088}{88}, \ToPr{L092}{92}, \ToPr{L108}{108}, \ToPr{L116}{116}, \ToPr{L118}{118}, \ToPr{L120}{120–121}, \ToPr{L121}{121}, \ToPr{L122}{122}.}
\Bk{\emph{Siddhāntadarpaṇa}}{A short book with his numbers for the planets.}{14 verses: \ToPr{K046}{II\,46}, \ToPr{K047}{47}, \ToPr{K063}{63}, \ToPr{L018}{III\,18–19}, \ToPr{L102}{102}, \ToPr{L149}{149}, \ToPr{L164}{164}.}
\Bk{\emph{Golasāra}}{A short book on the sphere.}{4 verses: \ToPr{G053}{I\,53}, \ToPr{G065}{63}, \ToPr{G114}{110}.}
\Bk{\emph{Candracchāyāgaṇita}}{On the shadow that the Moon casts.}{1 verse: \ToPr{L119}{III\,119}.}
\GGroup{Astronomers of Kerala before him}
\Bk{Mādhava of Saṅgamagrāma}{About 1340 to 1425. His writings on the circle are lost, apart from what others quote.}{11 verses: \ToPr{G042}{I\,42}, \ToPr{G055}{55}, \ToPr{G093}{89}, \ToPr{L075}{III\,75}.}
\Bk{Parameśvara}{About 1360 to 1455, the father of his teacher: \emph{Siddhāntadīpikā}, \emph{Dṛggaṇita} (1431), \emph{Goladīpikā}.}{49 verses: \ToPr{G170}{I\,166–167}, \ToPr{L013}{III\,13}, \ToPr{L027}{27}, \ToPr{L079}{79}, \ToPr{L081}{81}, \ToPr{L151}{151}, \ToPr{L154}{154–155}, \ToPr{L155}{155–158}.}
\Bk{Govindasvāmin}{Ninth century, from his commentary on the \emph{Mahābhāskarīya}.}{2 verses: \ToPr{G014}{I\,14}, \ToPr{G175}{171}.}
\Bk{An unknown astronomer}{Nīlakaṇṭha heard this verse on his travels from a man of the Mūṣika country, who said that it was Mādhava’s.}{1 verse: \ToPr{K047}{II\,47}.}
\GGroup{Older books of astronomy and mathematics}
\Bk{\emph{Āryabhaṭīya}}{Verses of the book itself, quoted away from their place.}{36 verses: \ToPr{G002}{I\,2}~(1.1), \ToPr{G003}{3}~(4.49–50), \ToPr{G003}{3}~(1.13), \ToPr{G006}{6}~(1.2), \ToPr{G009}{9}~(2.28), \ToPr{G011}{11}~(2.17), \ToPr{G022}{22}~(2.23), \ToPr{G030}{30}~(2.8), \ToPr{G032}{32}~(2.26), \ToPr{G038}{38}~(2.10), \ToPr{G043}{43}~(4.23), \ToPr{G064}{62}~(2.17), \ToPr{G094}{90}~(3.15), \ToPr{G094}{90}~(4.7), \ToPr{G100}{96}~(2.23–24), \ToPr{G116}{112}~(2.21), \ToPr{K003}{II\,3}~(3.19), \ToPr{K004}{4}~(1.3), \ToPr{K008}{8}~(1.5), \ToPr{K017}{17}~(1.9), \ToPr{K019}{19}~(1.6), \ToPr{K020}{20}~(3.13–14), \ToPr{K023}{23}~(1.8), \ToPr{K024}{24}~(1.10–11), \ToPr{K025}{25}~(3.15), \ToPr{K033}{33}~(1.9), \ToPr{K046}{46}~(3.25), \ToPr{K046}{46}~(4.49), \ToPr{K051}{51}~(3.21), \ToPr{L018}{III\,18}~(4.38), \ToPr{L040}{40}~(4.34), \ToPr{L058}{58}~(4.29).}
\Bk{\emph{Mahābhāskarīya}}{By the older Bhāskara, seventh century.}{30 verses: \ToPr{G169}{I\,165}~(1.40), \ToPr{G169}{165}~(7.1), \ToPr{G172}{168}~(1.49), \ToPr{G175}{171}~(1.46), \ToPr{G176}{172}~(1.44–45), \ToPr{G177}{173}~(1.42), \ToPr{G177}{173}~(1.50), \ToPr{K003}{II\,3}~(4.35), \ToPr{K021}{21}~(7.20), \ToPr{K021}{21}~(1.19), \ToPr{K022}{22}~(7.23), \ToPr{K023}{23}~(7.35), \ToPr{K059}{59}~(4.2), \ToPr{K059}{59}~(4.3–6), \ToPr{K064}{64}~(5.6), \ToPr{L067}{III\,67}~(3.39), \ToPr{L071}{71}~(3.21), \ToPr{L071}{71}~(3.22), \ToPr{L131}{131–132}~(3.56–62), \ToPr{L153}{153}~(7.22).}
\Bk{\emph{Laghubhāskarīya}}{By the same Bhāskara.}{12 verses: \ToPr{G170}{I\,166}~(1.14), \ToPr{K018}{II\,18}~(1.1), \ToPr{K055}{55}~(2.8), \ToPr{K055}{55}~(2.15), \ToPr{K055}{55}~(2.9–10), \ToPr{K055}{55}~(2.14–15), \ToPr{L059}{III\,59}~(3.21), \ToPr{L064}{64}~(3.22), \ToPr{L066}{66}~(3.24–25).}
\Bk{Bhāskara}{Quoted by his name; not found in the two books.}{1 verse: \ToPr{L025}{III\,25}.}
\Bk{\emph{Sundarī}}{Udayadivākara’s commentary on the \emph{Laghubhāskarīya}, eleventh century.}{2 verses: \ToPr{G106}{I\,102}.}
\Bk{\emph{Sūryasiddhānta}}{By an unknown author.}{49 verses: \ToPr{G047}{I\,47}~(2.15–16), \ToPr{G077}{75}~(2.15–16), \ToPr{G094}{90}~(12.32), \ToPr{K003}{II\,3}~(11.22), \ToPr{K004}{4}~(1.55), \ToPr{K005}{5}~(7.24), \ToPr{K006}{6}~(14.12), \ToPr{K007}{7}, \ToPr{K010}{10}~(3.9), \ToPr{K022}{22}~(1.59), \ToPr{K022}{22}~(4.1), \ToPr{K023}{23}~(1.70), \ToPr{K024}{24}~(2.34–38), \ToPr{K027}{27}~(1.51–52), \ToPr{K030}{30}~(1.45–52), \ToPr{K051}{51}~(2.34), \ToPr{K051}{51}~(3.20), \ToPr{L036}{III\,36}~(13.11), \ToPr{L038}{38}~(13.20), \ToPr{L051}{51}~(1.34), \ToPr{L062}{62}~(3.7), \ToPr{L062}{62}~(3.7), \ToPr{L065}{65}~(3.26–27), \ToPr{L067}{67}~(3.35), \ToPr{L071}{71}~(5.1), \ToPr{L078}{78}~(5.3–7), \ToPr{L092}{92}~(7.10), \ToPr{L097}{97}~(4.9), \ToPr{L127}{127}~(6.13).}
\Bk{\emph{Pañcasiddhāntikā}}{By Varāhamihira, sixth century. The numbers are those of Thibaut and Dvivedī.}{6 verses: \ToPr{G038}{I\,38}~(13.40), \ToPr{K014}{II\,14}, \ToPr{K015}{15}, \ToPr{K030}{30}~(15.20), \ToPr{L021}{III\,21}~(13.1), \ToPr{L029}{29}~(13.10).}
\Bk{\emph{Bṛhatsaṃhitā}}{By Varāhamihira.}{12 verses: \ToPr{G002}{I\,2}~(1.5), \ToPr{K011}{II\,11}~(3.1–2), \ToPr{K011}{11}~(3.3), \ToPr{K013}{13}~(3.2), \ToPr{L017}{III\,17}~(46.21), \ToPr{L143}{143}~(5.19), \ToPr{L160}{160}~(2.9, 17, 16, 11), \ToPr{L160}{160}~(2.16).}
\Bk{\emph{Brāhmasphuṭasiddhānta}}{By Brahmagupta, 628.}{7 verses: \ToPr{G003}{I\,3}~(22.3), \ToPr{K017}{II\,17}~(11.14), \ToPr{K025}{25}~(22.3), \ToPr{K027}{27}~(21.2), \ToPr{L025}{III\,25}~(21.1), \ToPr{L029}{29}~(21.9), \ToPr{L068}{68}~(12.11).}
\Bk{Lalla}{Eighth or ninth century.}{2 verses: \ToPr{L150}{III\,150}.}
\Bk{\emph{Laghumānasa}}{By Muñjāla, whom others call Mañjula, 932. He says \emph{Mānasa}.}{14 verses: \ToPr{G164}{I\,160–161}, \ToPr{K012}{II\,12}, \ToPr{K048}{48}, \ToPr{L088}{III\,88}, \ToPr{L093}{93}, \ToPr{L120}{120}, \ToPr{L131}{131}, \ToPr{L151}{151}.}
\Bk{\emph{Siddhāntaśekhara}}{By Śrīpati, eleventh century.}{21 verses: \ToPr{K011}{II\,11}, \ToPr{K015}{15–16}, \ToPr{K025}{25}, \ToPr{K026}{26}, \ToPr{K031}{31}, \ToPr{L026}{III\,26}, \ToPr{L148}{148–149}, \ToPr{L159}{159–160}.}
\Bk{\emph{Līlāvatī}}{By the younger Bhāskara, 1150.}{29 verses: \ToPr{G005}{I\,5}, \ToPr{G009}{9}, \ToPr{G012}{12}, \ToPr{G014}{14}, \ToPr{G020}{20}, \ToPr{G021}{21}, \ToPr{G023}{23}, \ToPr{G029}{29}, \ToPr{G042}{42}, \ToPr{G066}{64}, \ToPr{G083}{81}, \ToPr{G102}{98}, \ToPr{G104}{100}, \ToPr{G105}{101}, \ToPr{G171}{167}, \ToPr{K047}{II\,47}.}
\Bk{Sūryadeva Yajvan}{His commentary on the \emph{Āryabhaṭīya}, about 1200.}{1 verse: \ToPr{G036}{I\,36}.}
\Bk{Garga}{The seer from whom his family descends, and the elder Garga.}{13 verses: \ToPr{G002}{I\,2}, \ToPr{G011}{11}, \ToPr{K014}{II\,14}, \ToPr{L160}{III\,160}, \ToPr{L162}{162}.}
\Bk{Prabhākara}{The older Bhāskara has this verse as one that the followers of the Romaka recite.}{1 verse: \ToPr{K010}{II\,10}.}
\Bk{Parāśara}{From a book on birth charts.}{2 verses: \ToPr{G163}{I\,159}, \ToPr{K016}{II\,16}.}
\Bk{Books on birth charts}{Without a name.}{2 verses: \ToPr{G163}{I\,159}.}
\Bk{\emph{Brahmasiddhānta}}{}{1 verse: \ToPr{L025}{III\,25}.}
\GGroup{Veda, law, stories, grammar, and logic}
\Bk{\emph{Taittirīya Āraṇyaka}}{}{1 verse: \ToPr{L129}{III\,129}.}
\Bk{\emph{Manusmṛti}}{}{3 verses: \ToPr{L129}{III\,129}~(2.101), \ToPr{L162}{162}~(4.98), \ToPr{L163}{163}.}
\Bk{Vyāsa}{}{1 verse: \ToPr{L164}{III\,164}.}
\Bk{\emph{Viṣṇupurāṇa}}{}{1 verse: \ToPr{K016}{II\,16}~(3.3.5).}
\Bk{\emph{Bhāgavatapurāṇa}}{}{3 verses: \ToPr{K016}{II\,16}~(10.8.5), \ToPr{K031}{31}~(11.22.25), \ToPr{L130}{III\,130}~(10.54.47).}
\Bk{\emph{Brahmāṇḍapurāṇa}}{}{2 verses: \ToPr{G002}{I\,2}~(1.1.41, 171).}
\Bk{\emph{Vākyapadīya}}{By Bhartṛhari, on grammar.}{1 verse: \ToPr{K031}{II\,31}~(2.38).}
\Bk{\emph{Vaijayantī}}{Yādavaprakāśa’s dictionary, eleventh century.}{1 verse: \ToPr{G004}{I\,4}.}
\Bk{Kumārila Bhaṭṭa}{The Mīmāṃsā teacher of the seventh century.}{3 verses: \ToPr{K014}{II\,14}, \ToPr{L161}{III\,161}, \ToPr{L162}{162}.}
\Bk{Pārthasārathi Miśra}{From his \emph{Vyāptinirṇaya}, on the connection from which one infers.}{1 verse: \ToPr{G054}{I\,54}.}
\Bk{Padmapāda}{A pupil of Śaṅkara, the teacher of Advaita.}{1 verse: \ToPr{L161}{III\,161}.}
\Bk{\emph{Brahmabindu Upaniṣad}}{The older Bhāskara quotes this verse too, on Āryabhaṭa’s first verse, and Śaṅkara on the \emph{Brahmasūtra} (3.2.18).}{1 verse: \ToPr{G002}{I\,2}~(12).}
\GGroup{Without a name}
\Bk{His own verses}{Made for this commentary, as far as he does not say otherwise.}{211 verses: \ToPr{G001}{I\,1}, \ToPr{G004}{4}, \ToPr{G183}{179–180}, \ToPr{K001}{II\,1}, \ToPr{K063}{63}, \ToPr{L001}{III\,1}, \ToPr{L070}{70}, \ToPr{L132}{132–141}, \ToPr{L141}{141–143}, \ToPr{L143}{143–148}, \ToPr{L149}{149}, \ToPr{L164}{164}.}
\Bk{Verses whose author he does not name}{Some of them may be his own.}{85 verses: \ToPr{G002}{I\,2}, \ToPr{G017}{17–18}, \ToPr{G025}{25–27}, \ToPr{G034}{34}, \ToPr{G042}{42}, \ToPr{G048}{48}, \ToPr{G053}{53}, \ToPr{G093}{89}, \ToPr{G157}{153}, \ToPr{G159}{155}, \ToPr{G165}{161–162}, \ToPr{G172}{168}, \ToPr{K005}{II\,5}, \ToPr{K010}{10}, \ToPr{K031}{31}, \ToPr{L003}{III\,3}, \ToPr{L022}{22}, \ToPr{L024}{24}, \ToPr{L069}{69}, \ToPr{L094}{94}, \ToPr{L095}{95}, \ToPr{L104}{104}, \ToPr{L129}{129}, \ToPr{L130}{130}, \ToPr{L149}{149–150}, \ToPr{L150}{150}, \ToPr{L151}{151}, \ToPr{L152}{152}, \ToPr{L153}{153}, \ToPr{L163}{163}.}
\Ptitle{sines}{Mādhava’s 24 Sines}{APPENDIX\quad /\quad 3}{Mādhava’s 24 Sines}{परिशिष्टम् ३}{माधवोक्ता ज्याः}\Full{Nīlakaṇṭha gives these 24 numbers in verses that he ascribes to Mādhava (\ToPr{G055}{I\,55}). The consonant before each vowel is a digit, and one reads from the last digit to the first. In \SA{देवो विश्वस्थली भृगुः} these are 8, 4, 4, 4, 7, 3, 4, 3, and from the end one has 3437 44 48: the Radius is 3,437 minutes, 44 seconds, and 48 thirds. The letter \SA{ल} stands for 3 and \SA{ळ} for 9, which matters in the ninth and in the tenth. We calculated all of them again. The last column says by how many thirds Mādhava’s number is greater or smaller than the exact one; a third is a 3,600th part of a minute.}\begin{center}\renewcommand{\arraystretch}{1.12}\setlength{\tabcolsep}{5pt}\ENset\fontsize{9.4}{12.4}\selectfont\scalebox{1}{\begin{tabular}{@{}rrllrrrr@{}}\toprule & arc & & & minutes & seconds & thirds & difference\\\midrule
1 & $3^\circ45'$ & \SA{श्रेष्ठं नाम वरिष्ठानां} & \emph{śreṣṭhaṃ nāma variṣṭhānāṃ} & 224 & 50 & 22 & $+0.17$\\
2 & $7^\circ30'$ & \SA{हिमाद्रिर्वेदभावनः} & \emph{himādrirvedabhāvanaḥ} & 448 & 42 & 58 & $+0.42$\\
3 & $11^\circ15'$ & \SA{तपनो भानुसूक्तज्ञो} & \emph{tapano bhānusūktajño} & 670 & 40 & 16 & $-0.05$\\
4 & $15^\circ$ & \SA{मध्यमं विद्धि दोहनम्} & \emph{madhyamaṃ viddhi dohanam} & 889 & 45 & 15 & $-0.61$\\
5 & $18^\circ45'$ & \SA{धिगाज्योनाशनं कष्टं} & \emph{dhigājyonāśanaṃ kaṣṭaṃ} & 1105 & 1 & 39 & $+0.06$\\
6 & $22^\circ30'$ & \SA{छन्नभोगाशयाम्बिका} & \emph{channabhogāśayāmbikā} & 1315 & 34 & 7 & $-0.44$\\
7 & $26^\circ15'$ & \SA{मृगाहारो नरेशोयं} & \emph{mṛgāhāro nareśoyaṃ} & 1520 & 28 & 35 & $-0.46$\\
8 & $30^\circ$ & \SA{वीरो रणजयोत्सुकः} & \emph{vīro raṇajayotsukaḥ} & 1718 & 52 & 24 & $-0.19$\\
9 & $33^\circ45'$ & \SA{मूलं विशुद्धं नाळस्य} & \emph{mūlaṃ viśuddhaṃ nāḷasya} & 1909 & 54 & 35 & $-0.19$\\
10 & $37^\circ30'$ & \SA{गानेषु विरळा नराः} & \emph{gāneṣu viraḷā narāḥ} & 2092 & 46 & 3 & $-0.49$\\
11 & $41^\circ15'$ & \SA{अशुद्धिगुप्ता चोरश्रीः} & \emph{aśuddhiguptā coraśrīḥ} & 2266 & 39 & 50 & $-0.21$\\
12 & $45^\circ$ & \SA{शङ्कुकर्णो नगेश्वरः} & \emph{śaṅkukarṇo nageśvaraḥ} & 2430 & 51 & 15 & $+0.41$\\
13 & $48^\circ45'$ & \SA{तनूजो गर्भजो मित्रं} & \emph{tanūjo garbhajo mitraṃ} & 2584 & 38 & 6 & $+0.47$\\
14 & $52^\circ30'$ & \SA{श्रीमानत्र सुखी सखे} & \emph{śrīmānatra sukhī sakhe} & 2727 & 20 & 52 & $-0.38$\\
15 & $56^\circ15'$ & \SA{शशी रात्रौ हिमाहारो} & \emph{śaśī rātrau himāhāro} & 2858 & 22 & 55 & $-0.11$\\
16 & $60^\circ$ & \SA{वेगज्ञः पथि सिन्धुरः} & \emph{vegajñaḥ pathi sindhuraḥ} & 2977 & 10 & 34 & $+0.27$\\
17 & $63^\circ45'$ & \SA{छायालयो गजो नीलो} & \emph{chāyālayo gajo nīlo} & 3083 & 13 & 17 & $+0.06$\\
18 & $67^\circ30'$ & \SA{निर्मलो नास्ति सत्कुले} & \emph{nirmalo nāsti satkule} & 3176 & 3 & 50 & $+0.03$\\
19 & $71^\circ15'$ & \SA{रात्रौ दर्पणमभ्राङ्गं} & \emph{rātrau darpaṇamabhrāṅgaṃ} & 3255 & 18 & 22 & $+0.42$\\
20 & $75^\circ$ & \SA{नागस्तुङ्गनखो बली} & \emph{nāgastuṅganakho balī} & 3320 & 36 & 30 & $-0.20$\\
21 & $78^\circ45'$ & \SA{धीरो युवा कथालोलः} & \emph{dhīro yuvā kathālolaḥ} & 3371 & 41 & 29 & $-0.15$\\
22 & $82^\circ30'$ & \SA{पूज्यो नारीजनैर्भगः} & \emph{pūjyo nārījanairbhagaḥ} & 3408 & 20 & 11 & $+0.07$\\
23 & $86^\circ15'$ & \SA{कन्यागारे नागवल्ली} & \emph{kanyāgāre nāgavallī} & 3430 & 23 & 11 & $+0.35$\\
24 & $90^\circ$ & \SA{देवो विश्वस्थली भृगुः} & \emph{devo viśvasthalī bhṛguḥ} & 3437 & 44 & 48 & $-0.37$\\
\bottomrule\end{tabular}}\end{center}
\Ptitle{sky}{What they saw in the sky}{APPENDIX\quad /\quad 4}{What they saw in the sky}{परिशिष्टम् ४}{दृष्टानि ग्रहणानि ग्रहयोगाश्च}\Full{Parameśvara watched the sky for fifty-five years, and Nīlakaṇṭha went on after him. At \ToPr{L155}{III\,155} to \ToPr{L158}{III\,158} stand the days on which they saw something, counted from the beginning of the Kali age. We calculated the sky over the mouth of the Nilā for each of them from the positions that JPL Horizons, the service of NASA’s Jet Propulsion Laboratory, gives for the Sun, the Moon, and the planets.}
\Full{\textbf{The days.} Twenty-two of the 25 numbers stand here as they are printed. Three had to be changed before anything fitted; a star marks them. For 23 January 1422 the print has a number of six digits, and Parameśvara’s own book has the right one. For 16 March 1424 we read another syllable, and the weekday that the verse names supports it. For 20 November 1481 Michio Yano proposed the change, and only the sky speaks for it. With these numbers the calculation shows on 23 of the 25 days what the text names. On 11 November 1437 it was Mars that stood beside the Moon, not Saturn. On 16 April 1384 Mercury is said to have been seen in the east, and it was an evening star, which is seen in the west. We have left both sentences as they are.}
\Full{\textbf{What was seen.} For six of the eclipses the text gives the beginning or the end by the length of a man’s shadow in feet. If a man is 6\,\Fr{1}{2} of his own feet tall, these times lie within ten minutes of the calculation, and if he is 7 feet tall, within seventeen. (Al-Bīrūnī counts 6\,\Fr{1}{2}, 6\,\Fr{2}{3}, or 7 feet.) The touch of 1467 is told by the shadow of a gnomon and is thirteen minutes off. The meetings of planets fit less evenly. The same place means the same longitude: Mars and the Moon in 1431, and Venus and Jupiter in 1464, were more than five degrees apart in latitude. On 5 April 1425 the Moon did cover Saturn, but by the calculation 43 minutes after sunrise, and not 24 minutes before it, as the verse says. On 16 March 1424 the Moon and Jupiter did set together, but 40 minutes after sunrise, when Jupiter could no longer be seen.}
\Full{\textbf{Earlier calculations.} Parameśvara’s own book, the \emph{Siddhāntadīpikā}, has his thirteen days of eclipses with the same numbers. K. V. Sarma translated that passage (1985), and K. Chandra Hari calculated the eclipses (2003): the dates are the same as here, and he compared the times as well. Michio Yano calculated the four meetings of planets that Nīlakaṇṭha saw himself (2019). For the seven of Parameśvara we know of no earlier calculation.}
\Full{Where it says “by the tables,” the text compares the sky with the calculation that was usual in Kerala. A number stands for the whole night before it, so an evening is counted with the next day. The hours are local mean time. The percentage is the part of the diameter that is covered. The degrees in brackets behind a shadow are the heights that belong to it, for a man of 6\,\Fr{1}{2} and of 7 feet.}
{\ENset\fontsize{9}{11.8}\selectfont\setlength{\tabcolsep}{4pt}\renewcommand{\arraystretch}{1.12}\begin{longtable}{@{}>{\raggedright\arraybackslash}p{.105\linewidth}>{\raggedright\arraybackslash}p{.185\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}p{.325\linewidth}@{}}\toprule Kali day & date & what the text says & what the calculation says\\\midrule\endhead\bottomrule\endfoot
\Go{pL47}{1,638,204}\newline \ToPr{L158}{III\,158} & 16 April 1384 & Mercury seen in the east, 7\,\Fr{1}{2} degrees from the Sun by the tables & 21 degrees east of the Sun: an evening star, seen in the west\\
\Go{pL47}{1,643,524}\newline \ToPr{L156}{III\,156} & 9 November 1398 & Sun: the shadow 11 feet at the beginning (31 to 33 degrees), the release in the afternoon, longer than 9 nāḍikās & 89 percent; 8:16 to 11:56, that is 9.2 nāḍikās; the Sun 30 degrees high at the touch; noon at 11:46\\
\Go{pL47}{1,647,156}\newline \ToPr{L156}{III\,156} & 19 October 1408 & Sun: released perhaps a quarter of a nāḍikā, 6 minutes, before sunset & 55 percent; ends at 17:33, 5 minutes before sunset\\
\Go{pL47}{1,648,722}\newline \ToPr{L156}{III\,156} & 1 February 1413 & Sun: the shadow 24 feet at the touch (15 to 16 degrees) & 68 percent; begins at 7:37, the Sun 17 degrees high\\
\Go{pL47}{1,652,000* (print: 165,201)}\newline \ToPr{L155}{III\,155} & 23 January 1422 & Sun: seen quite clearly at Nāvā; the shadow 40 feet at the touch, or 35 (9 to 11 degrees) & 15 percent; begins at 7:07, the Sun 9 degrees high\\
\Go{pL47}{1,652,694}\newline \ToPr{L156}{III\,156} & evening of 17 December 1423 & Moon: slightly eclipsed & 4 percent, at 20:16\\
\Go{pL47}{1,652,783* (print: 1,657,783)}\newline \ToPr{L158}{III\,158} & 16 March 1424, before sunrise & Moon and Jupiter set together, 1\,\Fr{1}{2} degrees apart by the tables & 3.5 degrees apart at the same height; they set at 6:43 and 6:41, after sunrise at 6:02\\
\Go{pL47}{1,653,168}\newline \ToPr{L158}{III\,158} & 5 April 1425, 24 minutes before sunrise & Saturn covered by the Moon, 4 degrees apart by the tables & 0.4 degrees outside the Moon’s edge at that time; behind the Moon from 6:33 to 7:10, after sunrise at 5:50\\
\Go{pL47}{1,653,387}\newline \ToPr{L155}{III\,155} & 10 November 1425 & Sun: seen at Gokarṇa, not on the Nilā & 9 percent at Gokarṇa; on the Nilā the Moon passes half a minute of arc from the Sun’s edge\\
\Go{pL47}{1,653,403}\newline \ToPr{L157}{III\,157} & 26 November 1425 & Moon: total & total; 0:48 to 4:08\\
\Go{pL47}{1,654,143}\newline \ToPr{L158}{III\,158} & 6 December 1427, sunrise & Venus and Mercury together, 5 degrees apart by the tables & 0.45 degrees apart\\
\Go{pL47}{1,654,614}\newline \ToPr{L157}{III\,157} & 21 March 1429 & Moon: total & total; 2:20 to 5:38\\
\Go{pL47}{1,655,130}\newline \ToPr{L155}{III\,155} & 19 August 1430 & Sun: seen at Gokarṇa, not on the Nilā; some boys may have imagined that the color changed at the edge & 8 percent at Gokarṇa; on the Nilā the Moon passes one minute of arc from the Sun’s edge\\
\Go{pL47}{1,655,293}\newline \ToPr{L156}{III\,156} & evening of 28 January 1431 & Moon: no eclipse seen & none; the shadow passes three minutes of arc from the Moon’s edge\\
\Go{pL47}{1,655,380}\newline \ToPr{L157}{III\,157} & 26 April 1431, before sunrise & Moon and Mars in the same place, 6 degrees apart by the tables & the same longitude at 3:34, and 5.6 degrees apart in latitude; they set at 4:21 and 4:32\\
\Go{pL47}{1,655,484}\newline \ToPr{L156}{III\,156} & 8 August 1431 & Sun: the shadow 5\,\Fr{1}{2} feet at the release (50 to 52 degrees) & 67 percent; ends at 9:23, the Sun 51 degrees high\\
\Go{pL47}{1,655,647}\newline \ToPr{L156}{III\,156} & evening of 17 January 1432 & Moon: the shadow 15 feet at the touch (23 to 25 degrees), 2 at the release (73 to 74) & total; 19:42 to 23:16, the Moon 24 and then 73 degrees high\\
\Go{pL47}{1,655,662}\newline \ToPr{L156}{III\,156} & 2 February 1432 & Sun: slightly eclipsed, for keen eyes; the shadow 15 feet at the touch (23 to 25 degrees), 10 or 9\,\Fr{1}{2} at the release (33 to 36) & 7 percent; 7:57 to 8:49, the Sun 21 and then 33 degrees high\\
\Go{pL47}{1,657,023}\newline \ToPr{L158}{III\,158} & evening of 24 October 1435 & the disks of Saturn and Mars touch, more than 10 degrees apart by the tables & 0.12 degrees apart, a quarter of the Moon’s width\\
\Go{pL47}{1,657,771}\newline \ToPr{L158}{III\,158} & 11 November 1437, before sunrise & Moon and Saturn in the same place, 5 degrees apart by the tables & Saturn 33 degrees away; Mars 1.8 degrees from the Moon\\
\Go{pL47}{1,667,324}\newline \ToPr{L158}{III\,158} & evening of 6 January 1464 & Jupiter and Venus meet & the same longitude to 0.4 degrees, and 5.7 degrees apart in latitude\\
\Go{pL47}{1,668,478}\newline \ToPr{L157}{III\,157} & 6 March 1467 & Sun: total here; the shadow as long as the gnomon at the touch (45 degrees), the release right at noon; the northern part seen at Gokarṇa & total; 9:30 to 12:12, the Sun 48 degrees high at the touch; noon at 12:10; at Gokarṇa 94 percent, a rim in the north stays\\
\Go{pL47}{1,673,851* (print: 1,678,851)}\newline \ToPr{L158}{III\,158} & 20 November 1481, before sunrise & Saturn and Venus meet & 0.1 to 0.2 degrees apart\\
\Go{pL47}{1,677,546}\newline \ToPr{L158}{III\,158} & evening of 1 January 1492 & Saturn and Mars meet & 0.3 degrees apart\\
\Go{pL47}{1,680,002}\newline \ToPr{L158}{III\,158} & evening of 22 September 1498 & Jupiter covered by the Moon & behind the Moon from 19:43 to 21:10\\
\end{longtable}}
\ifWithSa\Ptitle{sanskrit}{The Sanskrit text}{THE ORIGINAL}{The Sanskrit text}{मूलम्}{आर्यभटीयभाष्यम्}
\Full{The whole commentary, with Āryabhaṭa’s verses at their places. The small numbers at the left are the pages of the print; a click on one leads to the same place in the English.}\Santrue\global\FirstSantrue\Sanfalse

\Ptitle{readings}{Readings}{APPENDIX\quad /\quad 5}{Readings}{परिशिष्टम् ५}{पाठभेदाः}\Full{The editor of the first two volumes put his own readings in brackets into the text. Here the text has what he proposes, and this list has what the manuscripts have, as he reports it. In the third volume the same was done at nine places; there the text here has the word of the manuscripts, and at two of them a correction of our own. In color stands the page of the print, then the word as it is printed here, and after the bracket the word of the manuscripts. A dash means that there is nothing. A question mark means that the editors doubt a word which stands in the manuscripts as it is. A small circle marks a slip of the print that we have corrected ourselves; there the second word is that of the print.}
\GGroup{Mathematics}\RdList{\RdP{\Go{saG003}{\SN{3}}}\Rd{स्वमतिनावा}{स्वमतिना वा\Ours{}}\RdSep{}
\RdP{\Go{saG004}{\SN{4}}}\Rd{लोकवेदमूलत्वेन}{लोकवेदमूलेत्वन\Ours{}}\RdSep{}
\Rd{तन्मूले}{त मूले\Ours{}}\RdSep{}
\RdP{\Go{saG010}{\SN{10}}}\Rd{पञ्चकयोर्योगे}{पञ्चतोर्योगे}\RdSep{}
\RdP{\Go{saG012}{\SN{12}}}\Rd{हतान्मूलमानीयते}{हतं मूलमानीयते}\RdSep{}
\RdP{\Go{saG015}{\SN{15}}}\Rd{द्विगुणसप्तदशकच्छेदेनैकेनांशेन}{द्विगुणसप्तदशकांशच्छेदेनैकेनांशेन}\RdSep{}
\RdP{\Go{saG016}{\SN{16}}}\Rd{वर्गगतिरित्येतद्रहस्यम्}{र्वगगतिरित्येतद्रहस्यम्\Ours{}}\RdSep{}
\RdP{\Go{saG017}{\SN{17}}}\Rd{वर्गादितरमवर्गयित्वैव}{वर्गादितरमवर्गित्वैव}\RdSep{}
\RdP{\Go{saG018}{\SN{18}}}\Rd{मूलकर्मेह}{मूलकर्मैह\Ours{}}\RdSep{}
\RdP{\Go{saG021}{\SN{21}}}\Rd{ततस्तद्वर्गः}{ततस्तद्वर्गमूलः}\RdSep{}
\RdP{\Go{saG023}{\SN{23}}}\Rd{तत्तद्घनेनैव}{तत्तद्धनेनैव\Ours{}}\RdSep{}
\RdP{\Go{saG024}{\SN{24}}}\Rd{महाखण्डवर्गोऽल्पखण्डहतश्च}{महताखण्डवर्गोऽल्पखण्डहतश्च}\RdSep{}
\RdP{\Go{saG029}{\SN{29}}}\Rd{आबाधायोगश्च}{आबाधयोगश्च}\RdSep{}
\RdP{\Go{saG032}{\SN{32}}}\Rd{अनेनैव}{अेननैव\Ours{}}\RdSep{}
\Rd{आयामेतरभुजयोः}{आयामैकतरभुजयोः\Ours{}}\RdSep{}
\RdP{\Go{saG033}{\SN{33}}}\Rd{तुल्याकारयोर्हीच्छाप्रमाणक्षेत्रयोस्त्रैराशिकं युज्यते}{तुल्याकारयोर्हीच्छाप्रमाणक्षेत्रयोस्त्रैराशिक युज्यते\Ours{}}\RdSep{}
\Rd{सूत्राण्यवलम्ब्यन्ताम्}{सूत्राण्यवलम्ब्यताम्}\RdSep{}
\Rd{ह्रासश्च}{ह्रासाश्च}\RdSep{}
\RdP{\Go{saG034}{\SN{34}}}\Rd{वचनव्यक्तिः}{वचनंव्यक्तिः}\RdSep{}
\Rd{परिमाणतस्सम्बन्धनियमः}{परिमाणतत्सम्बन्धनियमः}\RdSep{}
\Rd{विषयसंकोचेनापि}{विषयसंकोचनापि}\RdSep{}
\RdP{\Go{saG035}{\SN{35}}}\Rd{कृत्स्नत्र्यश्रगतकोट्यर्धस्याधोगतस्य}{कृत्स्नत्र्यश्रगतकोट्यर्धस्यार्धोगतस्य}\RdSep{}
\Rd{तत ऊर्ध्वभुजा}{ततोर्ध्वभुजा}\RdSep{}
\Rd{समदलकोटयश्च}{समतलकोटयश्च\Ours{}}\RdSep{}
\Rd{कृत्स्नवर्गादर्धवर्गस्य}{कृत्स्नवर्गादर्धवगस्य\Ours{}}\RdSep{}
\RdP{\Go{saG036}{\SN{36}}}\Rd{समदलकोट्यास्त्र्यंशतुल्या}{समदलकोट्यास्त्र्यंश्रतुल्या}\RdSep{}
\Rd{यतोऽश्रवर्गद्वादशांशस्य}{यतोऽश्रवर्गाद्वादशांशस्य}\RdSep{}
\Rd{दलकोटिवर्गस्याश्रवर्गद्वादशांशनवकत्वमपि}{दलकोटिवर्गस्याश्रवर्गत्वादशांशनवकत्वमपि}\RdSep{}
\Rd{सा}{स}\RdSep{}
\Rd{परिमाणतः}{परिमाणक}\RdSep{}
\Rd{तेनेहापि}{तेतेहापि}\RdSep{}
\RdP{\Go{saG037}{\SN{37}}}\Rd{यतस्तन्नाभितः}{यतन्नाभितः}\RdSep{}
\Rd{पृथ्वग्राः}{पृखग्राः}\RdSep{}
\RdP{\Go{saG038}{\SN{38}}}\Rd{श्लिष्टानामायामो}{श्लिष्टानांमायामो\Ours{}}\RdSep{}
\Rd{नैतदस्ति}{नैतदस्त्रि}\RdSep{}
\Rd{तस्मान्न}{तस्मान}\RdSep{}
\Rd{नेम्यां}{नेम्या}\RdSep{}
\RdP{\Go{saG040}{\SN{40}}}\Rd{क्रियाभेद}{क्रियां द्वे}\RdSep{}
\Rd{तद्भागस्यापि}{द्भागस्यापि}\RdSep{}
\RdP{\Go{saG041}{\SN{41}}}\Rd{व्यासार्धतुल्ययोर्भुवोरर्धयोरेकीकृतत्वात्}{व्यासार्धतुल्ययोर्भवोरर्धयोरेकीकृतत्वात्}\RdSep{}
\Rd{व्यासस्यायुतद्वयांशैरष्टगुणितचतुरधिकशतोत्तरद्वाषष्टिसहस्रैर्मितः}{व्यासस्यार्यतद्वयांशैरष्टगुणितचतुरधिकशतोत्तरद्वाषष्टिसहस्रैर्मितः}\RdSep{}
\RdP{\Go{saG043}{\SN{43}}}\Rd{समचापज्यार्धं}{समच पज्य र्धं\Ours{}}\RdSep{}
\RdP{\Go{saG045}{\SN{45}}}\Rd{तृतीयादिज्यास्वेकाप्यस्ति}{तृतीयादिज्यावेकाप्यस्ति}\RdSep{}
\Rd{चतुरशीत्युत्तरशतत्रयगुणिते}{चतुरशीत्गुत्तरशतत्रयगुणिते\Ours{}}\RdSep{}
\Rd{काभिश्चिद्}{काश्चिद्}\RdSep{}
\Rd{ज्याछेदविधानन्यायेनोक्तम्\Dn{} अतस्तत्तदर्धचापज्यानयनं}{ज्याछेदविधानन्यायेनोक्तमानतत्तदर्धचापज्यानयनं}\RdSep{}
\Rd{चापसाम्यं न}{चापसाम्यं}\RdSep{}
\RdP{\Go{saG046}{\SN{46}}}\Rd{प्रथमखण्डाद्}{प्रथमखण्डा}\RdSep{}
\Rd{प्रथमज्याहृते}{प्रथमज्याने}\RdSep{}
\RdP{\Go{saG047}{\SN{47}}}\Rd{पुनरभीष्टज्यामभितश्चापखण्डयोः}{पुनरभीष्टज्यायामभितश्चापखण्डयोः}\RdSep{}
\Rd{ज्याचापयोर्वृद्धिह्रासयोर्वैरूप्यात्}{ज्याचापयोर्वृद्धिह्रासयोर्वैश्वरूप्यात्}\RdSep{}
\RdP{\Go{saG048}{\SN{48}}}\Rd{एकचापसमस्तज्या}{एकचापसमस्तज्यां\Ours{}}\RdSep{}
\Rd{प्रतिपाद्या}{प्रतिपाद्य}\RdSep{}
\RdP{\Go{saG049}{\SN{49}}}\Rd{विप्रकर्षस्तदानीं}{विप्रकर्षात्तदानीं}\RdSep{}
\Rd{यत्}{यः}\RdSep{}
\RdP{\Go{saG050}{\SN{50}}}\Rd{चेद् न}{चेद्}\RdSep{}
\RdP{\Go{saG051}{\SN{51}}}\Rd{द्वितीयचापमध्यगतायाश्च}{श्च}\RdSep{}
\RdP{\Go{saG052}{\SN{52}}}\Rd{भुजाखण्डान्तरानयनविषयम्}{भुजाखण्डान्तरानयनेविषयम्}\RdSep{}
\Rd{त्रिज्यावर्गो}{त्रिज्यावर्ग}\RdSep{}
\RdP{\Go{saG053}{\SN{53}}}\Rd{मतिर्भवति}{मंतिर्भवति\Ours{}}\RdSep{}
\Rd{द्विघ्नान्त्यखण्डहतायास्त्रिभज्याप्तमन्त्योपान्त्यखण्डयोरन्तरम्}{द्विघ्नान्त्यखण्डहतायास्त्रिभज्याप्तमतेन्त्यखण्डयोरन्तरम्}\RdSep{}
\RdP{\Go{saG054}{\SN{54}}}\Rd{खण्डान्तरस्थानीयः}{खण्डान्तस्थानीयः}\RdSep{}
\Rd{स्थितिस्तामेवाध्यर्धपञ्चदशघटिकातिभ्रान्तामित्यन्तेन}{स्थितिस्तामेवाध्यर्धपञ्चदशघटिकातिभ्रान्तामित्यनेन्तेन}\RdSep{}
\RdP{\Go{saG055}{\SN{55}}}\Rd{साधारण्यं}{साधारण्यण्यं\Ours{}}\RdSep{}
\RdP{\Go{saG058}{\SN{56}}}\Rd{समीपश्चापसन्धिरधोगतः}{समीपश्चोपसन्धिरधोगतः}\RdSep{}
\Rd{विशेषाभावादविकृतां}{विशेषाभावादविकृताम}\RdSep{}
\Rd{तत्रोनाधिकधनुर्मध्यचापसन्धिज्ययोरन्तरमूनाधिकधनुरर्धतुल्यम्}{तत्रोनाधिकधनुर्मध्यचापसज्ययोरन्तरमूनाधिकधनुरर्धतुल्यम्}\RdSep{}
\Rd{तत्रोनाधिकधनुर्मध्यचापसन्धिज्ययोरन्तरमूनाधिकधनुरर्धतुल्यम्}{तत्रोनाधिकधनुर्मध्यचापसन्धिज्योरन्तरमूनाधिकधनुरर्धतुल्यम्}\RdSep{}
\RdP{\Go{saG059}{\SN{57}}}\Rd{द्विघ्नमूनाधिकधनुः}{विघ्नमूनाधिकधनुः}\RdSep{}
\Rd{तत्समस्तज्या}{तत्समस्तस्या}\RdSep{}
\RdP{\Go{saG062}{\SN{60}}}\Rd{चेन्मिथो}{चेन्मिथौ}\RdSep{}
\Rd{शरोनव्यासभुजायास्त्यक्तायां}{शरोनव्यासभुजायास्त्यक्तायाः}\RdSep{}
\RdP{\Go{saG063}{\SN{61}}}\Rd{तर्ह्यन्यादृशी परिलेखना}{तर्ह्यन्यादृशिपरिलेखना}\RdSep{}
\Rd{चाल्पा}{चाल्पम्}\RdSep{}
\Rd{तत्फलं}{तत्फल\Ours{}}\RdSep{}
\Rd{भुजायाश्छेदेन}{भुजायश्छेदेन}\RdSep{}
\RdP{\Go{saG064}{\SN{62}}}\Rd{बहुत्वात्}{बाहुत्वात्}\RdSep{}
\Rd{निरवयवभुजाकोटिकर्णकानि}{निरयवभुजाकोटिकर्णकानि\Ours{}}\RdSep{}
\Rd{कथं}{--}\RdSep{}
\Rd{तन्न्या}{तस्या}\RdSep{}
\RdP{\Go{saG065}{\SN{63}}}\Rd{सत्र्यंशादिषुवर्गाज्ज्यावर्गाढ्यात्}{सत्र्यंशादिषुवर्गाज्यावर्गाढ्यात्}\RdSep{}
\Rd{धनूंषि}{धनूंप्र}\RdSep{}
\RdP{\Go{saG066}{\SN{64}}}\Rd{पञ्चसङ्ख्यव्यासार्धवृत्ते त्रिसङ्ख्यार्धज्या}{पञ्चसङ्ख्यव्यासार्धवृतेतिसङ्ख्यार्धज्या}\RdSep{}
\RdP{\Go{saG067}{\SN{65}}}\Rd{घात}{च्चात}\RdSep{}
\Rd{कल्पिते}{कल्प्यते}\RdSep{}
\Rd{एकमिष्टं}{एवमिष्टं}\RdSep{}
\Rd{दोःसङ्ख्या}{सङ्ख्या}\RdSep{}
\Rd{कर्णः}{कर्णो}\RdSep{}
\Rd{तेनैवाहरणे}{तेनैव हरणे\Ours{}}\RdSep{}
\RdP{\Go{saG068}{\SN{66}}}\Rd{स्यात्}{(?)}\RdSep{}
\Rd{तथा}{तदा}\RdSep{}
\RdP{\Go{saG069}{\SN{67}}}\Rd{तत्र या}{तत्र}\RdSep{}
\RdP{\Go{saG070}{\SN{68}}}\Rd{द्विसङ्ख्यायाः}{द्विसङ्ख्याया}\RdSep{}
\Rd{कलात्मकयोश्चापयोस्तुल्यत्वं स्यात्}{कलात्मकयोश्चापयोस्तुल्यत्व स्यात्\Ours{}}\RdSep{}
\RdP{\Go{saG072}{\SN{70}}}\Rd{पुनरेका}{पुनरेवा}\RdSep{}
\Rd{प्रवृत्ता}{प्रवृत्तः}\RdSep{}
\RdP{\Go{saG073}{\SN{71}}}\Rd{हता}{हत्वा}\RdSep{}
\Rd{कर्मान्तरं}{कर्मान्त}\RdSep{}
\Rd{योगयोग्ययोर्द्वयोरपीतरजीवया}{योगयोग्ययोरपिर्द्वयोरपीतरजीवया}\RdSep{}
\Rd{परनिजेतरया}{परनिजेतरा}\RdSep{}
\Rd{योगयोग्ययोरितरा}{योगयोग्ययोरितर}\RdSep{}
\Rd{स्वीयत्वम्}{स्वीयत्वा}\RdSep{}
\RdP{\Go{saG074}{\SN{72}}}\Rd{योगयोग्ययोस्सख्यमेवैकक्रियाकारकत्वात्}{योगयोग्ययोस्संख्यमेवैकक्रियाकारकत्वात्}\RdSep{}
\Rd{अन्यस्या}{अन्यतरस्या}\RdSep{}
\RdP{\Go{saG075}{\SN{73}}}\Rd{परस्परनिजेतरमौर्विकाभ्यस्तयोर्भुजाकोटिवर्गान्तरतुल्यत्वात्}{परस्परनिजेतरमौर्विकाभ्यांस्तयोर्भुजाकोटिवर्गान्तरतुल्यत्वात्}\RdSep{}
\Rd{परिणम्यमाने}{परिणंम्यमाने\Ours{}}\RdSep{}
\RdP{\Go{saG076}{\SN{74}}}\Rd{पञ्चविंशतिव्यासार्धतत्कोटिचतुर्विंशतिसङ्ख्ये}{पञ्चविंशतिव्यासार्धंतत्कोटिचतुर्विंशतिसङ्ख्ये}\RdSep{}
\Rd{प्रवर्तमानः}{प्रवृर्तमानः}\RdSep{}
\Rd{द्वादशकवर्गतुल्यत्वात्}{पादशकवर्गतुल्यत्वात्}\RdSep{}
\Rd{द्वादशकवर्गतुल्यत्वात्}{द्वादशतकवर्गतुल्यत्वात्}\RdSep{}
\Rd{खद्वयद्वादशकाब्धिमनुसङ्ख्यो}{खद्वयकाब्धिमनुसङ्ख्यो}\RdSep{}
\RdP{\Go{saG077}{\SN{75}}}\Rd{तत्रेष्टयोराहतिस्तृतीये स्थानाष्टादशके द्वितीये}{तत्रेष्टयोराहतिस्तृतीये}\RdSep{}
\Rd{एकोनविंशे}{एकोनत्रिंशे\Ours{}}\RdSep{}
\Rd{द्विघ्नघातादेकाधिकः}{घातादेकाधिकः}\RdSep{}
\Rd{आद्यस्थान एकसङ्ख्यः}{आद्यस्थानकेसङ्ख्यः}\RdSep{}
\Rd{पिण्डान्}{पिण्डाद्\Ours{}}\RdSep{}
\RdP{\Go{saG078}{\SN{76}}}\Rd{तेन}{ते}\RdSep{}
\Rd{अष्टांशतुल्यमेव}{अष्टांशंतुल्यमेव}\RdSep{}
\Rd{तेन}{ते}\RdSep{}
\RdP{\Go{saG079}{\SN{77}}}\Rd{यो}{ये}\RdSep{}
\RdP{\Go{saG080}{\SN{78}}}\Rd{शोध्यः}{शोध्या}\RdSep{}
\Rd{द्वितीयचापमध्यगताया भुजायाः}{द्वितीयचापमध्यगताया}\RdSep{}
\Rd{अल्पत्वमेव}{अल्पमेव}\RdSep{}
\Rd{जहीतः}{जहतः}\RdSep{}
\RdP{\Go{saG081}{\SN{79}}}\Rd{यथं}{यथा}\RdSep{}
\Rd{पुनरन्यावन्याकारौ}{पुनरन्यावान्याकारौ}\RdSep{}
\Rd{स्यादतस्तयोरवस्था}{स्यादितस्तयोरवस्था}\RdSep{}
\Rd{स्यादतस्तयोरवस्था}{स्यादतस्तयोरेवस्था}\RdSep{}
\Rd{एकप्रमाकार}{एकप्रमकार}\RdSep{}
\RdP{\Go{saG082}{\SN{80}}}\Rd{तास्तास्तत्तत्संयोजनमात्रेणैव}{तरास्तत्तत्संयोजनमात्रेणैव}\RdSep{}
\Rd{तास्तास्तत्तत्संयोजनमात्रेणैव}{तास्तास्तत्संयोजनमात्रेणैव}\RdSep{}
\RdP{\Go{saG083}{\SN{81}}}\Rd{यथा—प्रतिमण्डलगतग्रहोच्चनीचरेखाविप्रकर्षभुजाकोटिभ्यां}{यथा—प्रतिमण्डलगतोग्रहोच्चनीचरेखाविप्रकर्षभुजाकोटिभ्यां}\RdSep{}
\RdP{\Go{saG084}{\SN{82}}}\Rd{यदा}{यथा}\RdSep{}
\Rd{तद्बद्धा}{तद्बन्धा}\RdSep{}
\Rd{यावद्}{याव}\RdSep{}
\RdP{\Go{saG085}{\SN{83}}}\Rd{तस्मिन्नग्निकोणपदस्था}{तस्मिन्नग्निकोणपदास्था}\RdSep{}
\Rd{पुनर्महत्त्वात्तदन्तरमेव}{पुनर्महत्त्वात्तान्तरमेव}\RdSep{}
\Rd{बुद्धिप्रसरणार्थं}{बुद्धिप्रसरणात्वं}\RdSep{}
\RdP{\Go{saG086}{\SN{84}}}\Rd{पूर्वेच्छाया}{पूर्वेच्छा}\RdSep{}
\Rd{उपपत्तिज्ञापनायेति}{उपपत्तिर्ज्ञापनायेति}\RdSep{}
\RdP{\Go{saG087}{\SN{85}}}\Rd{चतुर्विंशतिपक्षपठितद्वाविंशाष्टादशपिण्डगुणयोरन्तरतुल्यो}{चतुर्विंशतिपक्षपठितद्वादशाष्टादशपिण्डगुणयोरन्तरतुल्यो}\RdSep{}
\Rd{चतुर्विंशतिपक्षपठितद्वाविंशाष्टादशपिण्डगुणयोरन्तरतुल्यो}{चतुर्विंशतिपक्षपठितद्वाविंशाष्टमपिण्डगुणयोरन्तरतुल्यो}\RdSep{}
\Rd{चतुर्विंशतिपक्षपठितद्वाविंशाष्टादशपिण्डगुणयोरन्तरतुल्यो}{चतुर्विंशतिपक्षपठितद्वाविंशाष्टादशपिखण्डगुणयोरन्तरतुल्यो}\RdSep{}
\Rd{अतोऽल्पाक्षरमसन्दिग्धमित्युक्तमसन्दिग्धार्थत्वमपि}{अतोऽल्पाक्षरमसंन्दिग्धमित्युक्तमसन्दिग्धार्थत्वमपि\Ours{}}\RdSep{}
\Rd{स्यादनिरूप्यैवार्थज्ञानोत्पत्तेरित्ययमत्र}{स्यादनिरूप्यैवार्थज्ञानोत्पत्तेरित्यमत्र}\RdSep{}
\Rd{कतिपयजीवायाः}{कतिपयस्याःजीवायाः}\RdSep{}
\Rd{यंकञ्चिच्चापं}{यंकिञ्चिच्चापं}\RdSep{}
\RdP{\Go{saG090}{\SN{86}}}\Rd{एकस्याधिकत्वेऽन्यस्याल्पत्वेऽपि}{एकस्याधिक्यत्वेऽन्यस्याल्पत्वेऽपि}\RdSep{}
\Rd{प्रथमं}{प्रथम}\RdSep{}
\RdP{\Go{saG091}{\SN{87}}}\Rd{व्यासार्धवर्गाद्}{व्यसार्धावर्गाद्\Ours{}}\RdSep{}
\Rd{व्यासार्धहृत}{व्यासाहृत}\RdSep{}
\RdP{\Go{saG092}{\SN{88}}}\Rd{उभयोरंशयोः}{उभजयोरंशयोः}\RdSep{}
\Rd{जलेनैव}{जलैनैव\Ours{}}\RdSep{}
\Rd{त्रिकाष्ठोपर्युत्पूतजलपूर्णं}{तिकाष्ठोपर्युत्पूतजलपूर्णं}\RdSep{}
\Rd{त्रिकाष्ठोपर्युत्पूतजलपूर्णं}{त्रिकाष्ठोपर्यत्पूतजलपूर्णं}\RdSep{}
\RdP{\Go{saG093}{\SN{89}}}\Rd{तिरश्चीनात्मकतयैकविधत्वमेव}{तिरश्चीनात्मकयैकविधत्वमेव}\RdSep{}
\Rd{समन्तान्मध्ये}{समस्तान्मध्ये}\RdSep{}
\Rd{आपेक्षिकी}{आपेक्षकी}\RdSep{}
\RdP{\Go{saG094}{\SN{90}}}\Rd{दक्षिणदिशः}{दक्षिणदिशा}\RdSep{}
\Rd{पुनरन्यभागे}{पुनरसुभागे}\RdSep{}
\Rd{विजिगीषतोर्गुरुत्वसाम्यादेव}{(?)}\RdSep{}
\Rd{न}{न भूमौ}\RdSep{}
\RdP{\Go{saG095}{\SN{91}}}\Rd{गुरुद्रव्यबद्धेन}{गुरुद्रव्यबन्धेन}\RdSep{}
\Rd{च तस्य}{चरतस्य\Ours{}}\RdSep{}
\Rd{दर्शयितुमाह}{दर्शयतमाह}\RdSep{}
\Rd{विशेषः}{द्विशेषः\Ours{}}\RdSep{}
\Rd{तस्याः}{तस्य}\RdSep{}
\RdP{\Go{saG096}{\SN{92}}}\Rd{शङ्कुमापकेनैव}{शङ्कुमापकेणेव}\RdSep{}
\RdP{\Go{saG097}{\SN{93}}}\Rd{विदितेनाल्पक्षेत्रे}{विदितेनाल्पाल्पक्षेत्रे}\RdSep{}
\Rd{छायाविवरस्योनशब्दोक्तस्य च}{छायाविवरस्योनशब्दोक्तस्य}\RdSep{}
\Rd{परिमाणतस्सम्बन्धः}{परिमाणस्सम्बन्धः}\RdSep{}
\Rd{एवं}{एकं}\RdSep{}
\RdP{\Go{saG098}{\SN{94}}}\Rd{अतुल्याकारत्वं}{तुल्याकारत्वं}\RdSep{}
\Rd{तयोराकारभेदोऽस्तु}{तयोराकारभेदस्तु}\RdSep{}
\Rd{स}{न}\RdSep{}
\Rd{तत्सर्वमत्रानुसन्धेयम्}{तत्सर्वत्रानुसन्धेयम्}\RdSep{}
\RdP{\Go{saG099}{\SN{95}}}\Rd{छायाग्रभुजाविवरे}{छायाग्रभुजाविवरे शङ्कुभुजाविवरे}\RdSep{}
\RdP{\Go{saG100}{\SN{96}}}\Rd{वर्गसम्पर्कफलात्मकं}{वर्गस पर्कफलात्मकं\Ours{}}\RdSep{}
\Rd{जिज्ञासितकर्णभुजातुल्यान्तरे}{जिज्ञासितकर्णभुजाकोटितुल्यान्तरे\Ours{}}\RdSep{}
\Rd{याम्यबाहौ}{याम्याबाहौ}\RdSep{}
\Rd{एवमुत्तरबिन्दोर्याम्यायता}{एवमुत्तरबिन्दोर्यामायता}\RdSep{}
\RdP{\Go{saG101}{\SN{97}}}\Rd{द्वे अर्धायतचतुरश्रक्षेत्रे}{द्वे आयतचतुरश्रक्षेत्रे\Ours{}}\RdSep{}
\Rd{तावन्त्येव चत्वारि}{तावत्येचत्वारि}\RdSep{}
\Rd{भुजाकोट्यन्तरं}{भुजाकोट्यन्तरः}\RdSep{}
\RdP{\Go{saG102}{\SN{98}}}\Rd{संयोज्य श्लिष्टं}{संयोज्यशिष्टं}\RdSep{}
\RdP{\Go{saG103}{\SN{99}}}\Rd{विशेषप्रदर्शनपरमेतत्}{विशेषमेतत्}\RdSep{}
\RdP{\Go{saG106}{\SN{102}}}\Rd{तत्पदाहतेः}{तत्पदाहते}\RdSep{}
\RdP{\Go{saG107}{\SN{103}}}\Rd{स्पृशति}{स्पृशन्ती}\RdSep{}
\Rd{पुनश्चतुर्भिर्हृत्वा}{पुनश्चतुर्भिर्हत्वा\Ours{}}\RdSep{}
\Rd{तत्तच्छरवर्गस्य गतिर्हि}{तत्तच्छरवर्गस्यगितीर्हि}\RdSep{}
\Rd{व्यासहृतः स्वशरः}{व्यासहृतस्वशरः\Ours{}}\RdSep{}
\RdP{\Go{saG108}{\SN{104}}}\Rd{तन्निरूपणे}{तन्निरूपेण}\RdSep{}
\RdP{\Go{saG112}{\SN{108}}}\Rd{तस्मादेकोनगच्छतुल्यानां}{तस्मादेकोनगच्छतुल्यत्नां\Ours{}}\RdSep{}
\Rd{पदतुल्येन}{पादतुल्येन\Ours{}}\RdSep{}
\RdP{\Go{saG113}{\SN{109}}}\Rd{वापि व्येकस्य}{वाप्येकस्य\Ours{}}\RdSep{}
\RdP{\Go{saG115}{\SN{111}}}\Rd{व्यासार्धवर्गेणैव}{व्यसार्धवर्गेणैव\Ours{}}\RdSep{}
\Rd{सत्र्यंशः शरवर्गः}{त्र्यंशः शरवर्गः\Ours{}}\RdSep{}
\RdP{\Go{saG116}{\SN{112}}}\Rd{षड्भिर्हृतत्वाद्धार्यस्य}{षड्भिर्हतत्वाद्धार्यस्य\Ours{}}\RdSep{}
\Rd{खण्डज्यान्तरदृष्टो}{खण्डज्यादृष्टो}\RdSep{}
\Rd{सैकपदघनोविमूलो}{सैकघनपदोविमूलो}\RdSep{}
\RdP{\Go{saG117}{\SN{113}}}\Rd{तत्तद्धनेच्छायास्त्रैराशिकानीतं}{तत्तद्धनेच्छायास्त्रैराशिनीतं}\RdSep{}
\Rd{कवीशनिचयः}{कपीशनिचयः\Ours{}}\RdSep{}
\Rd{निर्विद्धाङ्गनरेन्द्ररुङ्निगदितेष्वेषु}{निर्विद्धाङ्गनरेन्द्ररुङ्निगतितेष्वेषु}\RdSep{}
\Rd{दि)तेष्वेषु}{दि)तेष्त्रेषु\Ours{}}\RdSep{}
\Rd{घनेनैवं}{घने नैवं\Ours{}}\RdSep{}
\Rd{पठितज्यायाश्च}{पठितज्याश्च}\RdSep{}
\Rd{कोटिहतयोर्योगवियोगतोऽभीष्टज्यानयनमप्यनेनैव}{कोटिहतयोर्योगवियोगतोऽभीज्यानयनमप्यनेनैव}\RdSep{}
\Rd{चेयत्तायामवगतायामज्ञातायाश्छायाया}{चेयत्तामवगतायामज्ञातायाश्छायाया}\RdSep{}
\RdP{\Go{saG118}{\SN{114}}}\Rd{तिर्यक्त्वमुभयत्रापि}{तर्यञ्चमुभयत्रापि}\RdSep{}
\Rd{कर्णतिर्यक्त्वं चोभयत्रापि}{कर्णतिर्यक्त्वोभयत्रापि}\RdSep{}
\RdP{\Go{saG119}{\SN{115}}}\Rd{विंशत्यङ्गुलपरिमितां}{विंशत्यङ्गुलंपरिमितां}\RdSep{}
\Rd{भुजया}{भुजाया}\RdSep{}
\Rd{भुजया}{भुजायाः}\RdSep{}
\RdP{\Go{saG122}{\SN{118}}}\Rd{सन्निकृष्टशङ्कुच्छायातुल्यः}{सन्निकृष्टशङ्कुच्छायातुल्या}\RdSep{}
\RdP{\Go{saG123}{\SN{119}}}\Rd{द्वितीयं}{द्वितीय}\RdSep{}
\RdP{\Go{saG124}{\SN{120}}}\Rd{तत्संवर्गस्य}{तत्सवर्गस्य\Ours{}}\RdSep{}
\RdP{\Go{saG125}{\SN{121}}}\Rd{कर्णक्षेत्रे}{कर्णक्षेत्र}\RdSep{}
\Rd{प्रथमक्षेत्रभुजातुल्यभुजाकोटिकं}{प्रथमक्षेत्रभुजाभुजाकोटिकं}\RdSep{}
\Rd{प्रथमक्षेत्रभुजाकोट्यन्तरतुल्यभुजकं}{प्रथमक्षेत्रभुजाकोट्यन्तरतुल्यं}\RdSep{}
\Rd{प्रथमक्षेत्रकोटितुल्यास्यापि}{प्रथमक्षेत्रकोटितुल्यस्यापि}\RdSep{}
\RdP{\Go{saG126}{\SN{122}}}\Rd{पूर्वलिखितकर्णक्षेत्रभुजाकोटितुल्याश्चैतेषां}{पूर्वलिखितेकर्णक्षेत्रभुजाकोटितुल्याश्चैतेषां}\RdSep{}
\Rd{तेष्वेकमादाय}{तेष्वेकमाद}\RdSep{}
\Rd{खण्डितेन}{खण्डतेन}\RdSep{}
\RdP{\Go{saG127}{\SN{123}}}\Rd{धनुषी}{धनुषि}\RdSep{}
\Rd{तदर्थं}{तदर्थः}\RdSep{}
\Rd{खण्डगुणनन्यायेन खण्डयेत्\Dn{} तद्यथा}{खण्ड}\RdSep{}
\Rd{राश्यन्तरतुल्यः खण्डश्च}{राश्यन्तरतुल्य}\RdSep{}
\RdP{\Go{saG128}{\SN{124}}}\Rd{वृत्तकेन्द्रप्राक्सम्पातान्तरालं}{प्राक्सम्पातान्तरालं}\RdSep{}
\Rd{परस्परत}{परस्पर}\RdSep{}
\RdP{\Go{saG129}{\SN{125}}}\Rd{वृत्तस्याल्पत्वे}{त्वे}\RdSep{}
\Rd{तत्परिधेर्वक्रताधिका}{तंपरिधेर्वक्रताधिका}\RdSep{}
\RdP{\Go{saG130}{\SN{126}}}\Rd{प्रत्ययः}{प्रत्यया}\RdSep{}
\Rd{अधिकशरोनव्यासे}{सुनव्यासे}\RdSep{}
\Rd{अधिकशरोनव्यासे}{अधिकशरोन}\RdSep{}
\Rd{साम्ये}{साम्यं}\RdSep{}
\Rd{अतस्तस्मिंस्त्रिभिर्गुणिते}{अतस्तस्मिंस्त्रिर्गुणिते}\RdSep{}
\RdP{\Go{saG131}{\SN{127}}}\Rd{षट्संख्ये}{संख्ये}\RdSep{}
\Rd{न्यूनशराधिकग्रासोनव्यासयोः संवर्गः अधिकशरन्यूनग्रासोनव्यासयोः}{न्यूनशराधिकग्रासोनव्यासयोः}\RdSep{}
\RdP{\Go{saG132}{\SN{128}}}\Rd{तत्राधिके ग्रासोनव्यासे}{तत्राधिके शरोनव्यासे\Ours{}}\RdSep{}
\Rd{गुणितेऽधिकशरो}{गुणितेऽधिकशरोनव्यासो\Ours{}}\RdSep{}
\Rd{न्यूनाधिकावंशौ}{न्यूनाधिकावशौ\Ours{}}\RdSep{}
\Rd{ग्रासे न}{ग्रासे}\RdSep{}
\RdP{\Go{saG133}{\SN{129}}}\Rd{इत्युक्तन्यायेन सम्पातजीवानेया}{इत्युक्तन्यायेन}\RdSep{}
\Rd{व्यासार्ध}{व्यासार्धतुल्य}\RdSep{}
\Rd{इयत्}{इयती}\RdSep{}
\Rd{त्रिज्यावृत्तजानामेव}{त्रिज्यावृत्तज्यानामेव}\RdSep{}
\RdP{\Go{saG134}{\SN{130}}}\Rd{केन्द्रावधि}{केन्द्रावपि}\RdSep{}
\Rd{तैः}{ते}\RdSep{}
\RdP{\Go{saG135}{\SN{131}}}\Rd{साध्या}{साध्यः}\RdSep{}
\Rd{भूम्यर्धतुल्ये}{भूम्यर्धतुल्यावे}\RdSep{}
\RdP{\Go{saG136}{\SN{132}}}\Rd{चन्द्रस्य}{चन्द्र}\RdSep{}
\Rd{कलाभिरानीतत्वम्}{कलाभिरानीयत्वम्}\RdSep{}
\Rd{इष्टं व्येकं दलितं सपूर्वमुत्तरगुणं समुखमध्यम्\Dn{} इष्टगुणितमिष्टधनं त्वथवाद्यन्तं पदार्धहतम्\DDn{} १९}{--}\RdSep{}
\RdP{\Go{saG137}{\SN{133}}}\Rd{श्रेढीक्षेत्रविशेषे}{श्रेढीक्षेत्रविशेष}\RdSep{}
\Rd{पञ्चदशाङ्गुलभुजकं}{पञ्चांशाङ्गुलभुजकं}\RdSep{}
\Rd{तत्क्षेत्रमेकैकाङ्गुलान्तरिताभिश्चतुर्दशभी}{तत्क्षेत्रमेकैकाङ्गुलान्तरताभिश्चतुर्दशभी}\RdSep{}
\RdP{\Go{saG138}{\SN{134}}}\Rd{द्वितीयाद्}{द्वितीया}\RdSep{}
\Rd{तदिहेष्टधनमित्यानीयते}{यदिहेष्टधनमित्यानीयते}\RdSep{}
\Rd{चयद्वयं}{पदद्वयं\Ours{}}\RdSep{}
\Rd{भवत्वेवं}{भवदेवं\Ours{}}\RdSep{}
\RdP{\Go{saG139}{\SN{135}}}\Rd{ततस्तदप्याद्यान्त्यधनयोगतुल्यधनं}{ततस्तदाप्याद्यान्त्यधनयोगतुल्यधनं}\RdSep{}
\Rd{युक्तमाद्यान्त्यधनयोगतुल्यधनं}{युक्तमाद्याधनयोगतुल्यधनं}\RdSep{}
\Rd{अथ}{अय\Ours{}}\RdSep{}
\Rd{प्रथमन्तेष्वेकं}{प्रथमस्तेष्वेकं}\RdSep{}
\RdP{\Go{saG140}{\SN{136}}}\Rd{पश्चिमभुजासंश्लिष्टभुजातुल्यकोटिभागं}{पश्चिमभुजासंश्लिष्टभुजाकोटितुल्यकोटिभागं\Ours{}}\RdSep{}
\RdP{\Go{saG141}{\SN{137}}}\Rd{क्षेत्रमपरिपूर्णं}{क्षेत्रपरिपूर्णं}\RdSep{}
\Rd{भुजाकोट्यन्तरस्य}{भुजाकोट्यन्तर}\RdSep{}
\Rd{गच्छोत्तरघातेऽन्त्यधनमुखयोगतुल्ये}{गच्छोत्तरघातेऽन्त्यधनमुखयोग}\RdSep{}
\Rd{न्यूनेऽन्त्यधनमुखयोगतुल्यकोटिकानि}{न्यूनेऽन्त्यमुखयोगतुल्यकोटिकानि}\RdSep{}
\Rd{गच्छोत्तरघाताद्}{गच्छोत्तरघाता}\RdSep{}
\RdP{\Go{saG142}{\SN{138}}}\Rd{व्येकगच्छोत्तरघातस्य}{व्येकगच्छोतस्य}\RdSep{}
\Rd{एकसंख्यावुत्तरादी}{एकसंख्यावुत्तरादि}\RdSep{}
\RdP{\Go{saG143}{\SN{139}}}\Rd{एकाङ्गुलोनत्वमायामाङ्गुलस्य}{एकाङ्गुलोनत्वमायाङ्गुलस्य}\RdSep{}
\Rd{एकाङ्गुलोनत्वमायामाङ्गुलस्य}{एकाङ्गुलोनत्वमायामाङ्गुल}\RdSep{}
\Rd{भित्तिरूपेण}{भित्रिरूपेण}\RdSep{}
\RdP{\Go{saG144}{\SN{140}}}\Rd{तदुत्सेध}{तत्सेध}\RdSep{}
\Rd{विन्यस्तत्वेन}{विन्यस्तस्यत्वेन}\RdSep{}
\Rd{एवास्य}{एवान्य}\RdSep{}
\Rd{भवतः}{भवति}\RdSep{}
\Rd{द्वितीयोत्तरपार्श्वावधिकत्वाद्}{द्वितीयोत्तरोत्तरपार्श्वावधिकत्वाद्}\RdSep{}
\RdP{\Go{saG145}{\SN{141}}}\Rd{प्रथमद्वितीयाभ्यां}{द्वितीयाभ्यां}\RdSep{}
\Rd{अतस्तत्त्रितये}{अतस्तत्तृतीये}\RdSep{}
\RdP{\Go{saG146}{\SN{142}}}\Rd{तेन}{न}\RdSep{}
\Rd{सङ्ख्यातयाधिकोऽयं}{सङ्ख्यायाधिकोऽयं}\RdSep{}
\Rd{पुनस्तद्विशोधनं न क्रियते}{पुनस्तद्विशोधनं क्रियते\Ours{}}\RdSep{}
\Rd{सैकसगच्छपदानामित्यनेन}{सैकगच्छपदानामित्यनेन}\RdSep{}
\Rd{स वर्गचितिघनो}{संवर्गचितिघनो\Ours{}}\RdSep{}
\RdP{\Go{saG148}{\SN{144}}}\Rd{पुनर्व्येकगच्छवर्गेण}{पुनर्वेकगच्छवर्गेण}\RdSep{}
\Rd{प्रथमत्रिकञ्च}{प्रथमत्रिकश्च}\RdSep{}
\Rd{तेषु}{तेषु तेषु}\RdSep{}
\Rd{प्रथमं}{प्रथमः}\RdSep{}
\Rd{पश्चिमाद् द्व्यङ्गुलहीनोऽस्यायाम}{पश्चिमाद्यङ्गुलहीनोऽस्यायाम}\RdSep{}
\RdP{\Go{saG149}{\SN{145}}}\Rd{पश्चिमस्य}{पश्चिमसा}\RdSep{}
\Rd{परिपूर्णः}{परिपूर्णं}\RdSep{}
\Rd{शक्यत्वे}{शक्यत्वं}\RdSep{}
\RdP{\Go{saG150}{\SN{146}}}\Rd{गच्छान्त्यधनयोस्तुल्यत्वाच्च}{गच्छान्त्यघनयोस्तुल्यत्वाच्च\Ours{}}\RdSep{}
\Rd{तत्तुल्यविस्तारैरधोर्धगतैः}{तत्तुल्यविस्तारैरधोर्ध्वगतैः}\RdSep{}
\Rd{तदोभयत्रापि}{ततोभयत्रापि}\RdSep{}
\RdP{\Go{saG151}{\SN{147}}}\Rd{तावन्त्येव}{तावत्येव}\RdSep{}
\Rd{एवमोजे}{एवमोज}\RdSep{}
\Rd{गच्छघनात्मकं}{गच्छधनात्मकं}\RdSep{}
\Rd{वर्गात्तयोरेव}{वर्गान्तरयोरेव}\RdSep{}
\RdP{\Go{saG152}{\SN{148}}}\Rd{गुणने}{गुणेन}\RdSep{}
\Rd{गुणके}{गुणो}\RdSep{}
\Rd{शिष्टो}{शिष्टे}\RdSep{}
\Rd{द्विगुणितसंवर्गस्य च}{द्विगुणितसंवर्गस्य}\RdSep{}
\Rd{सम्बद्धवायव्यकोणं}{सम्बद्धवायव्यकोण}\RdSep{}
\Rd{राशिसंवर्गात्मकयोः}{राशिवर्गात्मकयोः\Ours{}}\RdSep{}
\Rd{संश्लिष्टोत्तरपार्श्वं}{संश्लिष्टोत्तरपार्श्व}\RdSep{}
\Rd{तस्य}{तस्य तस्य}\RdSep{}
\RdP{\Go{saG153}{\SN{149}}}\Rd{समं}{सं}\RdSep{}
\Rd{तत्तुल्यविस्तारत्वात्}{तत्तुविस्तारत्वात्}\RdSep{}
\Rd{न्यूनराशिक्षेत्रपूर्वपार्श्वेनाधिकराशिक्षेत्रोत्तरपार्श्वेन च}{न्यूनराशिक्षेत्रपूर्वपार्श्वेनाधिकराशिक्षेत्रोत्तरपार्श्वेन}\RdSep{}
\Rd{तस्य}{तस्यं\Ours{}}\RdSep{}
\Rd{तस्मात्पुनर्वर्गयोगे}{तस्मात्पुनर्वर्गयोगे न}\RdSep{}
\Rd{अतोऽधिकराशिः}{अतोऽधिकराशिना}\RdSep{}
\RdP{\Go{saG154}{\SN{150}}}\Rd{न्यूनराशिं}{न्यूनराशी\Ours{}}\RdSep{}
\Rd{अन्तरेण सहितस्य}{अन्तरेहितस्य}\RdSep{}
\Rd{दलितेऽधिकराशिर्भवति\Dn{} अन्तरेण हीनो द्विगुणितो न्यूनराशिः स्यात्\Dn{} अतस्तस्मिन् दलिते}{दलिते}\RdSep{}
\Rd{न्यूनराशिभुजकानि}{न्यूनराशिभुजकान्}\RdSep{}
\Rd{द्रव्यं}{द्रष्टव्यं}\RdSep{}
\RdP{\Go{saG155}{\SN{151}}}\Rd{अर्धमूलं}{अर्धं}\RdSep{}
\Rd{तेषां योगः}{तेषां}\RdSep{}
\Rd{संवर्गाणां}{वर्गाणां}\RdSep{}
\Rd{गुणिते मूलफले}{गुणिते}\RdSep{}
\Rd{फले}{फलेन}\RdSep{}
\RdP{\Go{saG156}{\SN{152}}}\Rd{कालगुणितं}{गुणितं}\RdSep{}
\Rd{मूलार्धेऽपनीते}{मूलालेऽपनीते}\RdSep{}
\RdP{\Go{saG157}{\SN{153}}}\Rd{फलं}{कालं}\RdSep{}
\Rd{तदापि}{यदापि}\RdSep{}
\Rd{फलेन च}{फलेन}\RdSep{}
\Rd{मूलफलफलस्यार्धस्य}{मूलफलस्यार्धस्य}\RdSep{}
\Rd{मूलफलफलस्यार्धं}{मूलफलस्यार्धं}\RdSep{}
\Rd{मूलमूलफलयोगे}{मूलफलयोगे}\RdSep{}
\RdP{\Go{saG158}{\SN{154}}}\Rd{तुल्य इच्छाराशिः}{तुल्यमिच्छाराशिः}\RdSep{}
\Rd{केवलेनैव}{केवलैनैव\Ours{}}\RdSep{}
\Rd{नियमो}{यमो}\RdSep{}
\RdP{\Go{saG159}{\SN{155}}}\Rd{व्यस्तत्रैराशिकं ह्येतत्}{व्यस्तत्रैराशिकं}\RdSep{}
\Rd{तावतांशेन}{तावतांयेन}\RdSep{}
\RdP{\Go{saG160}{\SN{156}}}\Rd{सामान्यन्यायं}{सामान्यस्यायं}\RdSep{}
\Rd{अत}{अत्र}\RdSep{}
\Rd{हार्यः}{कार्यः}\RdSep{}
\RdP{\Go{saG161}{\SN{157}}}\Rd{शेषित्वं}{शेषितत्वं}\RdSep{}
\Rd{जातिज्ञानार्थं}{जातिज्ञानार्थः}\RdSep{}
\RdP{\Go{saG162}{\SN{158}}}\Rd{संप्रदायाविच्छेदात्}{संपादायाविच्छेदात्}\RdSep{}
\Rd{परावृत्येति}{परावृत्येतीति}\RdSep{}
\RdP{\Go{saG163}{\SN{159}}}\Rd{पृच्छति तदा}{पृच्छति}\RdSep{}
\Rd{व्येकपदहृतस्यात्रोद्दिष्टत्वाद्}{व्येकपदहतस्यात्रोद्दिष्टत्वाद्}\RdSep{}
\Rd{उद्दिष्टः}{उद्दिष्टाः}\RdSep{}
\Rd{उद्दिष्टसमुदाययोगः सकलराशिसमुदाययोगात्}{उद्दिष्टसमुदाययोगात् सकलराशिसमुदाययोगात्\Ours{}}\RdSep{}
\Rd{न्यूनम्}{न्यून}\RdSep{}
\Rd{तदुद्दिष्टसमुदाययोगे व्येकेन पदेन हृते}{तदुद्दिष्टसमुदाययोगे}\RdSep{}
\RdP{\Go{saG164}{\SN{160}}}\Rd{तत्र}{तत्र लब्धम्}\RdSep{}
\RdP{\Go{saG165}{\SN{161}}}\Rd{हृतेऽनेन}{हृतेऽनन}\RdSep{}
\RdP{\Go{saG166}{\SN{162}}}\Rd{गुणकारादन्यस्यान्त्यस्य}{गुणकारादन्यस्यान्तस्य}\RdSep{}
\RdP{\Go{saG167}{\SN{163}}}\Rd{हृतेऽनेन}{हृतेऽन}\RdSep{}
\Rd{विशेषः}{शेषः}\RdSep{}
\RdP{\Go{saG168}{\SN{164}}}\Rd{भाज्ये}{भज्ये}\RdSep{}
\Rd{तमुद्दिश्य}{तामुद्दिश्य}\RdSep{}
\Rd{घातः न}{घातः}\RdSep{}
\Rd{हारकस्य शोध्यशेषे}{हारकस्य}\RdSep{}
\Rd{शोध्यशेषे पुनर्गुणकारभाज्ययोर्घातस्याधिक्यमित्येव}{क्षेप्यशेषे पुनर्गुणकारभाज्ययोर्घातस्याधिक्यमित्येव\Ours{}}\RdSep{}
\RdP{\Go{saG169}{\SN{165}}}\Rd{शेषौ}{शेषां}\RdSep{}
\Rd{स्याताम्}{स्यान्तां}\RdSep{}
\Rd{इति तयोरावृत्तिसङ्ख्ये}{इतरयोरावृत्तिसङ्ख्ये}\RdSep{}
\Rd{तत्रैवेषद्विशेषमाधाय}{तत्रैवेषद्विशेषमाधवाय}\RdSep{}
\RdP{\Go{saG170}{\SN{166}}}\Rd{व्योमशून्यशराद्रीन्दुरन्ध्राद्र्यद्रिशरेन्दवः}{व्योमशून्यशराद्रीन्दुरन्ध्राद्यद्रिशरेन्दवः\Ours{}}\RdSep{}
\Rd{नवाब्धिवेदाग्निभिर्नवाष्टाग्निखरूपयमलैश्चैकषष्ट्या}{नवाब्धिवेदाग्निर्नवाष्टाग्निखरूपयमलैश्चैकषष्ट्या}\RdSep{}
\Rd{ततः}{तदा}\RdSep{}
\Rd{हारकास्ततस्त्यज्यन्ते}{हारकास्ततस्त्यज्यते}\RdSep{}
\Rd{हार्यताधिकहीनयोः}{हार्याधिकहीनयोः}\RdSep{}
\RdP{\Go{saG171}{\SN{167}}}\Rd{यथात्रापि भाज्यभाजकयोर्द्व्यादिभिश्च}{यथात्र विभाज्यभाजकयोर्द्व्यादिभिश्च}\RdSep{}
\RdP{\Go{saG172}{\SN{168}}}\Rd{पुनरतीतयुगसङ्ख्या}{पुनरतीतियुगसङ्ख्या}\RdSep{}
\RdP{\Go{saG173}{\SN{169}}}\Rd{पञ्चषडग्नितुल्येन}{पञ्चषडनितुल्येन}\RdSep{}
\Rd{यत्र}{यतः}\RdSep{}
\Rd{भागहारेण}{भागहारेणा}\RdSep{}
\Rd{स्यादित्येकं}{स्यादित्येकः}\RdSep{}
\Rd{शिष्टमेव}{शिष्टमवे\Ours{}}\RdSep{}
\Rd{नवमनुयुगतुल्यं}{नवगनुयुगतुल्यं\Ours{}}\RdSep{}
\RdP{\Go{saG174}{\SN{170}}}\Rd{तृतीयान्ते}{तृतीयास्ते}\RdSep{}
\Rd{प्रश्नवाक्यानुसारेण}{प्रश्नवाक्यानुसोरण\Ours{}}\RdSep{}
\Rd{कस्यचिदपि न}{कस्यचिदपि}\RdSep{}
\RdP{\Go{saG175}{\SN{171}}}\Rd{यामकालहोरानाड्यादिवशादुद्देशकवाक्यानुसारेण}{यामकालहोरानास्यादिवशादुद्देशकवाक्यानुसारेण}\RdSep{}
\Rd{शक्यमिति}{शक्यमिति तस्य}\RdSep{}
\Rd{दस्रखाङ्गाब्धिरन्ध्राख्यो}{दस्रखाङ्गाहिरन्ध्राख्यो\Ours{}}\RdSep{}
\Rd{द्वित्रिगुणादिशेषाणां}{द्वितिगुणादिशेषाणां}\RdSep{}
\RdP{\Go{saG176}{\SN{172}}}\Rd{यावद्गुणितेन}{यावत गुणितेन\Ours{}}\RdSep{}
\RdP{\Go{saG177}{\SN{173}}}\Rd{मतिहतस्य}{मतिहतस}\RdSep{}
\RdP{\Go{saG178}{\SN{174}}}\Rd{भाजकशेषेण}{भाज्यशेषेण\Ours{}}\RdSep{}
\Rd{भाजकत्वम्}{भाजकत्वात्}\RdSep{}
\RdP{\Go{saG179}{\SN{175}}}\Rd{मतिहननप्रथमशेषहरणाभ्यां}{मतिहननप्रथमशेषहननाभ्यां\Ours{}}\RdSep{}
\RdP{\Go{saG180}{\SN{176}}}\Rd{आर्जस्य}{(?)}\RdSep{}
\RdP{\Go{saG181}{\SN{177}}}\Rd{भाजकशेषेण}{भाज्यशेषेण\Ours{}}\RdSep{}
\Rd{मत्या}{मत्यापि}\RdSep{}
\Rd{कृत्स्ने}{कृत्स्नो}\RdSep{}
\Rd{हार्यत्वान्मतेरेकसंख्यत्वादध उपरिगुणिते}{हार्यत्वान्मतिरेकसंख्यत्वादध उपरिगुणिते}\RdSep{}
\RdP{\Go{saG182}{\SN{178}}}\Rd{तत्रापि}{तत्ररवि}\RdSep{}
\Rd{मतिगुणिताद्}{मतिगुणिद्}\RdSep{}
\RdP{\Go{saG184}{\SN{180}}}\Rd{द्युगुणाद्}{द्युगुणं}\RdSep{}
\Rd{भगणाद्}{भगणान्}\RdSep{}
\Rd{गतात्}{गतान्}\RdSep{}
\Rd{रवित}{रचित}\RdSep{}
\Rd{समुद्घाटितगूढार्थे}{मुद्घाटितगूढार्थे}}
\GGroup{The Reckoning of Time}\RdList{\RdP{\Go{saK001}{\SN{1}}}\Rd{स्वावयवभूतैर्द्वादशभिर्मासैरारब्धं}{स्यावयवभूतैर्द्वादशभिर्मासैरारब्धं}\RdSep{}
\Rd{तुशब्दोऽनुवर्तनीयः}{तुशब्दोऽनुवर्तनीच}\RdSep{}
\Rd{चशब्देनातःपरविभागसाम्यं}{चशब्देनातःपविभागसाम्यं\Ours{}}\RdSep{}
\RdP{\Go{saK002}{\SN{2}}}\Rd{तदवयवा}{तदवयवा एवा}\RdSep{}
\Rd{विशेषशेषा ये}{विशेषशेषा}\RdSep{}
\Rd{विक्षेपपर्ययकालज्ञानार्थं}{विक्षेपपर्यायकालज्ञानार्थं}\RdSep{}
\Rd{मासादिकालात्मकस्य}{मासादिकलात्मकस्य}\RdSep{}
\RdP{\Go{saK003}{\SN{3}}}\Rd{विष्कम्भादियोगपर्ययाः}{विष्कम्भादियोगपर्यायाः}\RdSep{}
\RdP{\Go{saK004}{\SN{4}}}\Rd{स्युः}{स्य}\RdSep{}
\RdP{\Go{saK005}{\SN{5}}}\Rd{एव}{व}\RdSep{}
\Rd{पुनर्द्वयोर्द्वयोर्ग्रहयोर्बिम्बयोगः}{पुनर्द्वयोर्द्वयोर्ग्रहयोर्बिम्बयगोः\Ours{}}\RdSep{}
\Rd{सौरचान्द्रसावनात्मकैर्वर्षमासदिवसैरधिमासावमाभ्यां}{सौरचान्द्रसावनात्मकैर्वर्षमासदिवसैरधिमासावमासाभ्यां}\RdSep{}
\RdP{\Go{saK006}{\SN{6}}}\Rd{त्रयोदशहतरविभगणेभ्यः}{त्रयोदशहतरविभगणैः}\RdSep{}
\Rd{कल्पचन्द्रभगणानां}{कलिचन्द्रभगणानां}\RdSep{}
\RdP{\Go{saK007}{\SN{7}}}\Rd{पित्र्यदिनत्वं}{पित्र्यदिनत्त्वे}\RdSep{}
\Rd{तदानुगुण्याच्चैवेति}{तदानुगुण्योश्चैवेति}\RdSep{}
\RdP{\Go{saK008}{\SN{8}}}\Rd{वृत्तपूरणायात्र}{प्रवृत्तपूरणायात्र}\RdSep{}
\Rd{भेदस्तमेवाह}{भेदस्तमेवा}\RdSep{}
\Rd{प्लक्षादिषु}{प्लवादिषु}\RdSep{}
\RdP{\Go{saK009}{\SN{9}}}\Rd{उत्सर्पिणी}{--}\RdSep{}
\Rd{तदनन्तरमधोगमनमपि}{तदन्तरमधोगमनमपि}\RdSep{}
\Rd{विकारोऽस्ति अथ}{विकारोऽस्ति}\RdSep{}
\Rd{आवहशब्दार्थनिरूपणेऽपि}{आवहशकार्थनिरूपणेऽपि}\RdSep{}
\Rd{अवाङ्मुखमावहति}{मुखमावहति}\RdSep{}
\Rd{कदाचिदपि न}{कदाचिदपि}\RdSep{}
\RdP{\Go{saK010}{\SN{10}}}\Rd{सप्तानतिरेकात्}{सप्तातिरेकात्}\RdSep{}
\Rd{युज्यते}{युज्य}\RdSep{}
\Rd{प्रवहवायुसन्निकृष्टावयववानयं}{प्रवहवायुसन्निकृष्टावयववायं}\RdSep{}
\Rd{दिनरात्र्योर्भेदः}{दिनरादः}\RdSep{}
\Rd{केनचिदुपलभ्यते}{केनचिदुपलभ्य}\RdSep{}
\Rd{धनिष्ठादिरुत्तरेणैति}{धनिष्ठादिरुत्तरेणेति}\RdSep{}
\RdP{\Go{saK011}{\SN{11}}}\Rd{दूरस्थचिह्नवेधादुदयेऽस्तमयेऽपि}{दूरस्थचिह्नवेधादुदयेऽस्तमेऽपि}\RdSep{}
\Rd{तुहिनकिरणकर्णे}{तुहिनकिरणकर्णो}\RdSep{}
\Rd{परफलाख्यं}{चरफलाख्यं}\RdSep{}
\RdP{\Go{saK012}{\SN{12}}}\Rd{फलेशशाङ्कतद्गत्योर्लिप्ताद्योः}{फलेशांशकतद्गत्योर्लिप्ताद्योः}\RdSep{}
\Rd{तदेह}{तदेव}\RdSep{}
\Rd{यद्वा}{यदा}\RdSep{}
\RdP{\Go{saK013}{\SN{13}}}\Rd{त्रिंशतो}{त्रिंशता}\RdSep{}
\Rd{दशाप्ता}{दशाब्दा}\RdSep{}
\Rd{तत्कलाद्यानयनमप्युक्तम्}{तत्कालाद्यानयनमप्युक्तम्}\RdSep{}
\Rd{च}{म}\RdSep{}
\RdP{\Go{saK014}{\SN{14}}}\Rd{परिधिस्फुटीकारेण}{परिधिस्फुटीकरेण}\RdSep{}
\RdP{\Go{saK015}{\SN{15}}}\Rd{परमापक्रमविक्षेपपरिध्यादीनामपि}{परमापक्रमविक्षेपपरिध्यादीनामप}\RdSep{}
\Rd{कर्तृकरणादिदोषादवयवोपेक्षादोषाच्च}{कर्तृकरणादिदोषादवयवापेक्षादोषाच्च}\RdSep{}
\RdP{\Go{saK016}{\SN{16}}}\Rd{ततोऽप्यधिकं}{ततोऽप्यधिक}\RdSep{}
\Rd{शास्त्रस्य}{शास्त्र}\RdSep{}
\RdP{\Go{saK017}{\SN{17}}}\Rd{सन्ति तदा}{सन्ति}\RdSep{}
\Rd{अयने}{अयन}\RdSep{}
\Rd{पश्चात्}{पश्चादि}\RdSep{}
\Rd{मध्यमं न्यूनम्}{मध्यमान्यूनम्}\RdSep{}
\Rd{स्फुटमिति}{स्फुट}\RdSep{}
\RdP{\Go{saK021}{\SN{21}}}\Rd{कक्ष्याद्वादशांशेन}{कक्ष्यात्द्वादशांशेन}\RdSep{}
\RdP{\Go{saK022}{\SN{22}}}\Rd{मध्यतमस्के}{मध्यमस्के}\RdSep{}
\Rd{मध्यतमस्को}{मध्यतमको}\RdSep{}
\RdP{\Go{saK023}{\SN{23}}}\Rd{पातस्यार्णवाग्नि}{पातस्यार्कवाग्नि}\RdSep{}
\Rd{अर्णवाग्नि न}{अर्णवा}\RdSep{}
\RdP{\Go{saK024}{\SN{24}}}\Rd{औदयिकादार्धरात्रिकस्यैव}{औदयिकार्धरात्रिकस्यैव}\RdSep{}
\Rd{खाग्निसुराः}{खाग्निसूराः}\RdSep{}
\Rd{शीघ्रा}{शीघ्रो}\RdSep{}
\RdP{\Go{saK025}{\SN{25}}}\Rd{पृथक्करणमिति}{पृणमिति}\RdSep{}
\Rd{ग्रहगतिं}{गतिं}\RdSep{}
\Rd{कथम्}{क}\RdSep{}
\Rd{क्रमप्रदर्शनेन}{क्रप्रदर्शनेन}\RdSep{}
\RdP{\Go{saK026}{\SN{26}}}\Rd{प्रत्यक्षानुमानार्थापत्त्यादिप्रमाणमूलत्वात्}{प्रत्यक्षानुमानार्थलत्त्यादिप्रमाणमूलत्वात्}\RdSep{}
\RdP{\Go{saK027}{\SN{27}}}\Rd{कालहोराधिपः तस्यैव}{कालहोराधिपः}\RdSep{}
\RdP{\Go{saK028}{\SN{28}}}\Rd{द्वासप्ततियुगानि}{वासप्ततियुगानि}\RdSep{}
\Rd{पुनर्भटाब्दषष्ट्यब्दषष्टिं}{पुनर्भटाब्देषष्ट्यब्दषष्टिं}\RdSep{}
\Rd{वर्षे}{वर्ष}\RdSep{}
\RdP{\Go{saK030}{\SN{30}}}\Rd{कर्माब्दाधिपावगमनान्तं}{कर्माब्धादिपावगमनान्तं}\RdSep{}
\Rd{वारप्रवृत्तेर्निश्चयाभावं}{वारंप्रवृत्तेर्निश्चयाभावं}\RdSep{}
\RdP{\Go{saK032}{\SN{32}}}\Rd{मन्दोच्चग्रहयोर्योगात्}{मन्दोच्चयोर्योगात्}\RdSep{}
\RdP{\Go{saK033}{\SN{33}}}\Rd{प्रतिमण्डलमध्यस्य च}{प्रतिमण्डलमध्यस्य}\RdSep{}
\Rd{प्रतिमण्डलस्योच्चप्रदेशावस्थितेस्तन्मध्यस्यापि}{लतिमण्डलस्योच्चप्रदेशावस्थितेस्तन्मध्यस्यापि}\RdSep{}
\RdP{\Go{saK036}{\SN{36}}}\Rd{कर्णाविशेष}{कर्णविशेष}\RdSep{}
\Rd{पूर्वापररेखां}{वर्पूपररेखां\Ours{}}\RdSep{}
\Rd{तत्प्रतिमण्डलकेन्द्रादेव}{त्प्रतिमण्डलकेन्द्रादेव}\RdSep{}
\RdP{\Go{saK037}{\SN{37}}}\Rd{यत्तत्}{यत्तदा}\RdSep{}
\Rd{स्ववृत्तमध्ये ग्रहो}{ग्रहो}\RdSep{}
\Rd{कक्ष्यामण्डलस्थग्रहमध्यप्रदेशकेन्द्रकस्य}{कक्ष्यामण्डलस्थग्रहमध्यप्रदेशेकेन्द्रकस्य}\RdSep{}
\RdP{\Go{saK039}{\SN{39}}}\Rd{मध्यमग्रहरेखाग्रस्पृष्टोच्चनीचवृत्तपरिधिप्रदेशात्}{मध्येरेखाग्रस्पृष्टोच्चनीचवृत्तपरिधिप्रदेशात्}\RdSep{}
\Rd{तद्वर्गयोगमूलं}{तद्वर्थयोगमूलं\Ours{}}\RdSep{}
\Rd{तदापि मध्यमरेखायामुच्चनीचवृत्तस्थग्रहभुजास्पृष्टग्रहस्य}{तदाप्युच्चनीचरेखायामुच्चनीचवृत्तस्थग्रहभुजास्पृष्टग्रहस्य\Ours{}}\RdSep{}
\Rd{मध्यमरेखायामुच्च)नीचवृत्तस्थग्रहभुजास्पृष्टग्रहस्य}{मध्यमरेखायामुच्च)नीचवृत्तस्थग्रहभुजास्पृष्टग्रस्य}\RdSep{}
\RdP{\Go{saK041}{\SN{41}}}\Rd{सदापीतरेतरमतुल्यपरिमाणत्वमेव}{सदापीतरेतरं तुल्यपरिमाणत्वमेव\Ours{}}\RdSep{}
\Rd{कलाभेदेन}{कालभेदेन}\RdSep{}
\RdP{\Go{saK042}{\SN{42}}}\Rd{तदैव}{तदेव}\RdSep{}
\RdP{\Go{saK043}{\SN{43}}}\Rd{एव}{एक}\RdSep{}
\Rd{उच्चप्रदेशादुभयत}{उच्चप्रदेशानुभयत\Ours{}}\RdSep{}
\RdP{\Go{saK044}{\SN{44}}}\Rd{ते}{तेन}\RdSep{}
\Rd{यदा}{यथा}\RdSep{}
\Rd{मध्यरेखासंयोगस्तत्प्रभृत्युच्चरेखायोगाग्रा}{मध्यरेखासंयोगतत्प्रभृत्युच्चरेखायोगाग्रा}\RdSep{}
\RdP{\Go{saK045}{\SN{45}}}\Rd{स्मिन्}{तस्यां}\RdSep{}
\Rd{तच्छररहितो}{तच्छररहिते}\RdSep{}
\Rd{कोटिः इति}{कोटिः}\RdSep{}
\Rd{स्फुटमध्यमान्तरम्}{स्फुटमध्यमान्तम्}\RdSep{}
\RdP{\Go{saK046}{\SN{46}}}\Rd{बहिर्गतोच्चनीचवृत्तोर्ध्वप्रदेशप्राप्त्यर्थम्}{वहिर्गतावुच्चनीचवृात्तोर्ध्वप्रदेशप्राप्त्यर्थम्\Ours{}}\RdSep{}
\Rd{कर्णवृत्तांशबाह्वाद्यैर्मान्दे}{कर्णवृत्तांशवाह्वाद्यैर्मान्दे\Ours{}}\RdSep{}
\Rd{वाविशेषकर्णस्स}{वाविशेषकर्णस्य}\RdSep{}
\RdP{\Go{saK047}{\SN{47}}}\Rd{विस्तृतिदलदोःफलकृतिवियुतिपदं}{विस्तृतिदलदोःफलकृतियुतिपदं\Ours{}}\RdSep{}
\Rd{कौषीतकिनानुष्टुभा}{कौषीतनानुष्टुभा}\RdSep{}
\Rd{स्वोच्चोनमध्यमार्कस्य}{स्वोच्चोमध्यमार्कस्य}\RdSep{}
\Rd{दोर्ज्यया}{द्यावयोः}\RdSep{}
\Rd{कर्णस्त्रिज्यातुल्यत्वमापेति}{कर्णस्य त्रिज्यातुल्यत्वमापेति}\RdSep{}
\Rd{पुनस्तदा}{पुनस्तथा}\RdSep{}
\Rd{मध्यमगुणाच्छून्यभूतात्}{मध्यमगुणाच्छून्यभूता}\RdSep{}
\RdP{\Go{saK048}{\SN{48}}}\Rd{मध्यमभुजज्यया}{मध्यमभुजज्य}\RdSep{}
\Rd{बहूपयोगि}{बहुपूपयोगि\Ours{}}\RdSep{}
\Rd{कर्णविषयं तत्}{कर्णविषयस्सतु}\RdSep{}
\Rd{अर्कस्फुटेनानयनं}{अर्कस्फुटेनायनं}\RdSep{}
\Rd{कर्णस्त्रिज्याकृतेस्तद्विहृतस्तु}{कर्णस्त्रिज्यातेस्तद्विहृतस्तु}\RdSep{}
\Rd{अन्त्यात्}{अन्यान्त्यात्}\RdSep{}
\Rd{कोटिगुणश्चतुर्थे}{कोटिगुणश्चतुर्थं}\RdSep{}
\Rd{स्फुटेन}{स्फुटे}\RdSep{}
\RdP{\Go{saK049}{\SN{49}}}\Rd{स्फुटतो}{स्फुटते}\RdSep{}
\Rd{कर्णः}{कर्ण}\RdSep{}
\Rd{ग्रहावधिकत्वादेव}{ग्रहादधिकत्वादेव\Ours{}}\RdSep{}
\Rd{कर्णमण्डलप्रमितत्वादेव}{कर्णमण्डलाप्रमितत्वादेव\Ours{}}\RdSep{}
\Rd{प्रतिमण्डलकेन्द्रम्}{प्रतिमण्डलकेन्द्रद्\Ours{}}\RdSep{}
\Rd{कोटिः}{कोटि}\RdSep{}
\RdP{\Go{saK050}{\SN{50}}}\Rd{मध्यमं}{मध्यनं\Ours{}}\RdSep{}
\Rd{परिधिभेदानुक्तेरेव}{परिधिभेदानुक्तेनेव}\RdSep{}
\RdP{\Go{saK051}{\SN{51}}}\Rd{कथमुभयत्र}{भयमुभयत्र}\RdSep{}
\Rd{स्वोच्चनीचवृत्तस्ये”त्यनेनैव}{स्वोच्चनीचवृत्तस्थे”त्यनेनैव\Ours{}}\RdSep{}
\RdP{\Go{saK052}{\SN{52}}}\Rd{श्रोतृजनमनसि}{श्रोतृजनमनासि\Ours{}}\RdSep{}
\RdP{\Go{saK053}{\SN{53}}}\Rd{कः परिधिः कक्ष्यामण्डलकेन्द्रगः}{क. परिधिकक्ष्यामण्डलकेन्द्रगः\Ours{}}\RdSep{}
\Rd{तस्माच्छीघ्रकर्मणिते}{तस्माच्छीघ्रकर्मणीते}\RdSep{}
\Rd{इति}{इात\Ours{}}\RdSep{}
\RdP{\Go{saK054}{\SN{54}}}\Rd{स्वकर्णयोरिच्छाफलभूतयोः}{कर्णयोरिच्छाफलभूतयोः}\RdSep{}
\Rd{भुजाफलधनर्णोपपत्तिमाह}{भुजाफलधनर्णोपपात्तिमाह\Ours{}}\RdSep{}
\Rd{भृगुबुधौ}{भृगुवुधौ\Ours{}}\RdSep{}
\Rd{व्यासार्धहृतः}{व्यसार्धहृतः\Ours{}}\RdSep{}
\Rd{ऋणत्वमुदाहरणद्वारा}{कर्णत्वमुदाहरणद्वारा\Ours{}}\RdSep{}
\RdP{\Go{saK055}{\SN{55}}}\Rd{परिपूर्तिः तथापि}{परिपूर्तिः}\RdSep{}
\RdP{\Go{saK056}{\SN{56}}}\Rd{कर्क्यादिभुजाफलानां}{कक्ष्यादिभुजाफलानां\Ours{}}\RdSep{}
\Rd{ह्रासत्वमारभते}{ह्रासत्वारभते}\RdSep{}
\Rd{शैघ्रकर्मण्यविशिष्टस्य}{शैघ्रकर्मण्याविशिष्टस्य\Ours{}}\RdSep{}
\RdP{\Go{saK057}{\SN{57}}}\Rd{मन्दकर्णानयनेऽ}{मन्दकर्णानयनेऽपि}\RdSep{}
\Rd{स्वोच्चमध्यमान्तरे}{स्वोच्चमध्यमान्तरौ}\RdSep{}
\RdP{\Go{saK058}{\SN{58}}}\Rd{तात्कालिकं}{तात्कालि}\RdSep{}
\Rd{मन्दवृत्तगततिरश्चीनव्याससूत्रमेव}{मन्दवृत्तगततिरश्चीनव्याससूत्रवे}\RdSep{}
\RdP{\Go{saK059}{\SN{59}}}\Rd{जीवा}{जीवात्}\RdSep{}
\Rd{सा}{सु}\RdSep{}
\Rd{इत्यन्त्यफलादुत्क्रमफले}{इत्यन्त्यफलादुत्क्रमफला}\RdSep{}
\Rd{मुत्तरार्धेऽपि}{मेवमुत्तरार्धेऽपि}\RdSep{}
\Rd{मुत्तरार्धेऽपि}{मूर्ध्वार्धेऽपि\Ours{}}\RdSep{}
\Rd{क्षेप्यम्}{क्षेप्य}\RdSep{}
\RdP{\Go{saK060}{\SN{60}}}\Rd{मध्यकक्ष्यागतास्त्रिज्याघ्नाः}{मध्यकक्ष्यागतात्रिज्याघ्नाः}\RdSep{}
\Rd{स्फुटकक्ष्यागतास्तस्य}{स्फुटकक्ष्यास्तस्य}\RdSep{}
\Rd{तद्बद्धस्य}{तद्वद्धस्य\Ours{}}\RdSep{}
\Rd{तस्माज्जीवाभुक्तिरेव}{तस्माज्ज्वीवाभुक्तिरेव\Ours{}}\RdSep{}
\Rd{सुगमम्}{सुगम}\RdSep{}
\Rd{वर्तेते}{वर्तते}\RdSep{}
\Rd{वृद्धेर्ह्रासस्य}{वृत्तेर्ह्रासस्य}\RdSep{}
\Rd{तदर्थकर्मक्रमः}{तदर्धकर्मक्रमः\Ours{}}\RdSep{}
\RdP{\Go{saK061}{\SN{61}}}\Rd{--}{इति}\RdSep{}
\Rd{नन्वृजुनैव}{नन्वृजीनैव}\RdSep{}
\Rd{राश्यष्टमभागस्य तुल्यस्य}{राश्यष्टमभागतुल्यस्य}\RdSep{}
\Rd{कस्याः}{कस्यां}\RdSep{}
\Rd{अल्पत्वादणुपारिमाणया}{ल्पत्वादणुपारिमाणया}\RdSep{}
\Rd{चन्द्रोच्चयोश्च}{चन्द्रोच्चयोच्च}\RdSep{}
\RdP{\Go{saK062}{\SN{62}}}\Rd{गत्यन्तरस्याधिक्याद्}{गन्तरस्याधिक्याद्}\RdSep{}
\Rd{त्रिज्यादोःफलकृतिवियुतिपदेन}{त्रिज्यादोःफलकृतिद्वियुतिपदेन\Ours{}}\RdSep{}
\Rd{त्रिज्यकाकृतिपदेन}{त्रिज्यताकृतिपदेन}\RdSep{}
\Rd{निरूप्य}{निरूपय}\RdSep{}
\Rd{परिधिगुणनादिकमपि}{परिधिगुणनाधिकमपि}\RdSep{}
\Rd{कोटिज्यागुणितस्य}{कोटिज्यांगुणितस्य}\RdSep{}
\RdP{\Go{saK063}{\SN{63}}}\Rd{दोःफलगतिरानीता तां}{दोःफलगतिरानीतं}\RdSep{}
\Rd{केन्द्रगतेर्ज्यागत्यानयने}{केन्द्रगतेर्ज्यागत्यानयन}\RdSep{}
\Rd{कोटिफलगुण्यत्वोक्तेश्च}{कोटिफलगुण्यत्वोक्तेच}\RdSep{}
\Rd{गतिविधौ}{गतिवधौ}\RdSep{}
\Rd{प्राहुर्वाक्यमितीहास्य}{हुर्वाक्यमितीहास्य}\RdSep{}
\RdP{\Go{saK064}{\SN{64}}}\Rd{भाष्ये}{गष्यै}\RdSep{}
\Rd{भूतवर्गांशवेधस्य}{(?)}}
\GGroup{The Sphere}\RdList{\RdP{\Go{saL006}{\SN{6}}}\Rd{विक्षेपस्याविशिष्टमन्दकलाकर्णो}{विक्षेपस्यावशिष्टमन्दकलाकर्णो\Ours{}}\RdSep{}
\RdP{\Go{saL008}{\SN{8}}}\Rd{त्रिज्याहृतस्य}{त्रिज्याहतस्य\Ours{}}\RdSep{}
\RdP{\Go{saL010}{\SN{10}}}\Rd{अर्धोनचत्वारिंशदधिकशतादेकत्रिंशज्झार्धाद्विशोध्य}{अर्धोनचत्वारिंशदधिकशतादेकत्रिंशज्ज्यार्धाद्विशोध्य\Ours{}}\RdSep{}
\Rd{स्वभूविवरं मध्यमयोजनकर्णेन}{स्वभूविवरमध्यमयोजनकर्णेन\Ours{}}\RdSep{}
\RdP{\Go{saL012}{\SN{12}}}\Rd{प्रतिमण्डलस्य विक्षिप्तस्यावधित्वेनाविक्षिप्तमपमण्डलानुसार्येवान्यत्}{प्रतिमण्डलस्याविक्षिप्तस्यावधित्वेनाविक्षिप्तमपमण्डलानुसार्येवान्यत्\Ours{}}\RdSep{}
\RdP{\Go{saL017}{\SN{17}}}\Rd{कलात्र्यंशमित}{कलापादत्रयमित\Ours{}}\RdSep{}
\RdP{\Go{saL021}{\SN{21}}}\Rd{अवकाशप्रदानात्}{अवका शप्रदानात्\Ours{}}\RdSep{}
\RdP{\Go{saL022}{\SN{22}}}\Rd{भूगोलस्य}{भगोलस्य\Ours{}}\RdSep{}
\RdP{\Go{saL023}{\SN{23}}}\Rd{कुङिशिबुण्लृष्खृ}{कुङिशिवुण्लृष्खृ\Ours{}}\RdSep{}
\RdP{\Go{saL030}{\SN{30}}}\Rd{अधोऽर्धं}{अधोर्ध्वं\Ours{}}\RdSep{}
\RdP{\Go{saL031}{\SN{31}}}\Rd{नोदगर्धगतानि}{नोदयार्धगतानि\Ours{}}\RdSep{}
\RdP{\Go{saL033}{\SN{33}}}\Rd{व्यासार्धाग्रं न स्पृशति}{व्यासार्धाग्रं स्पृशति\Ours{}}\RdSep{}
\Rd{भूगतार्धज्यात्मिकया}{भूगर्ताधज्यात्मिकया\Ours{}}\RdSep{}
\Rd{पुनस्तदुदये}{पुनस्तदुदुये\Ours{}}\RdSep{}
\RdP{\Go{saL035}{\SN{35}}}\Rd{पार्श्वभाग}{पश्चाद्भाग\Ours{}}\RdSep{}
\RdP{\Go{saL045}{\SN{45}}}\Rd{षट्षष्टिभागमितम्}{षष्टिभागमितम्\Ours{}}\RdSep{}
\RdP{\Go{saL046}{\SN{46}}}\Rd{स्वाहोरात्रवृत्तस्य}{स्वाहोरत्रवृत्तस्य\Ours{}}\RdSep{}
\RdP{\Go{saL050}{\SN{50}}}\Rd{स्वदेशभ्रमणकालाः}{स्वदेशभ्रमणकलाः\Ours{}}\RdSep{}
\RdP{\Go{saL051}{\SN{51}}}\Rd{सामान्यन्यायेन}{समान्यन्यायेन\Ours{}}\RdSep{}
\RdP{\Go{saL053}{\SN{53}}}\Rd{क्षिप्ते या}{क्षिप्त या\Ours{}}\RdSep{}
\RdP{\Go{saL054}{\SN{54}}}\Rd{यावानुन्मण्डलोदयकालो}{यावानुन्मण्डलोदयकाले\Ours{}}\RdSep{}
\Rd{समाप्तेश्च}{समाप्तैश्च\Ours{}}\RdSep{}
\Rd{परिसमाप्तेश्चाल्पकालत्वम्}{परिसमाप्तिश्चाल्पकालत्वम्\Ours{}}\RdSep{}
\RdP{\Go{saL061}{\SN{61}}}\Rd{भुजाङ्गुलानयनमप्यग्रयोरङ्गुलं}{भुजाङ्गुलान यनमप्यग्रयोरङ्गुलं\Ours{}}\RdSep{}
\Rd{सौम्येतरयोर्गोलयोर्विषुवद्रेखाया}{सौम्येतरयोर्गोलर्योर्विषुवद्रेखाया\Ours{}}\RdSep{}
\RdP{\Go{saL062}{\SN{62}}}\Rd{दिनावयवेऽप्यङ्गुलात्मिकाया}{दिनावयवेऽप्वङ्गुलात्मिकाया\Ours{}}\RdSep{}
\RdP{\Go{saL067}{\SN{67}}}\Rd{याम्यया}{याम्या या\Ours{}}\RdSep{}
\RdP{\Go{saL076}{\SN{76}}}\Rd{मध्यज्यावर्गतस्त्यक्त्वा}{मध्कज्यावर्गतस्त्यक्त्वा\Ours{}}\RdSep{}
\Rd{मध्यलग्नासन्नक्षितिजलग्नयोरन्तरालचापम्}{मध्यलग्नासन्नक्षितिजलग्नयोरन्तलचापम्\Ours{}}\RdSep{}
\RdP{\Go{saL080}{\SN{80}}}\Rd{यन्मण्डलं}{यन्मडलं\Ours{}}\RdSep{}
\RdP{\Go{saL081}{\SN{81}}}\Rd{मूलमित्येतदपि}{मूलमित्येदपि\Ours{}}\RdSep{}
\RdP{\Go{saL090}{\SN{90}}}\Rd{तद्राशिकूटमण्डलं}{तद्राशिकूटेमण्डलं\Ours{}}\RdSep{}
\RdP{\Go{saL091}{\SN{91}}}\Rd{प्राग्गतत्वाद्}{प्रत्यग्गतत्वाद्\Ours{}}\RdSep{}
\RdP{\Go{saL094}{\SN{94}}}\Rd{खखाग्नयः}{खखाग्रयः\Ours{}}\RdSep{}
\Rd{धनर्णसाम्यमपि}{धनर्गसाम्यमपि\Ours{}}\RdSep{}
\RdP{\Go{saL095}{\SN{95}}}\Rd{कोट्यपक्रमसाम्यादाक्षस्य चाक्षसाम्यात्}{कोट्यपक्रमसाम्यादायनस्य चाक्षसाम्यात्\Ours{}}\RdSep{}
\Rd{तद्देशं प्रविष्टस्य}{तद्देंश प्रविष्टस्य\Ours{}}\RdSep{}
\RdP{\Go{saL099}{\SN{99}}}\Rd{विमर्दार्धम्}{विमर्दाधम्\Ours{}}\RdSep{}
\Rd{तत्पार्श्वभेदादल्पग्रास}{तत्पार्श्वभेदाद्यल्पग्रास\Ours{}}\RdSep{}
\RdP{\Go{saL100}{\SN{100}}}\Rd{तच्छशाङ्कस्य}{तच्छशाङ्कस्य भूच्छाया\Ours{}}\RdSep{}
\RdP{\Go{saL103}{\SN{103}}}\Rd{घटिकामण्डलद्वादशांशे}{घटिकामण्ठलद्वादशांशे\Ours{}}\RdSep{}
\Rd{कियान्}{कियना\Ours{}}\RdSep{}
\RdP{\Go{saL106}{\SN{106}}}\Rd{मध्यविक्षेपस्येष्टविक्षेपस्य}{मध्यविक्षेपस्येष्टवर्गविक्षेपस्य\Ours{}}\RdSep{}
\RdP{\Go{saL108}{\SN{108}}}\Rd{चापद्वयसंयोगस्य}{चापद्वथसंयोगस्य\Ours{}}\RdSep{}
\RdP{\Go{saL111}{\SN{111}}}\Rd{तत्कोटिर्ग्रहकोटिद्युज्यातुल्यैव}{तत्कोटिर्ग्रहकोटिज्यातुल्यैव\Ours{}}\RdSep{}
\RdP{\Go{saL118}{\SN{118}}}\Rd{विक्षेपमण्डलायनयोः}{विक्षेपमण्डलानयनयोः\Ours{}}\RdSep{}
\RdP{\Go{saL123}{\SN{123}}}\Rd{परमदृक्क्षेपानयनविपरीतकर्मणैव}{परमविक्षेपानयनविपरीतकर्मणैव\Ours{}}\RdSep{}
\Rd{विक्षेपकोटिमण्डलगता}{दृक्क्षेपकोटिमण्डलगता\Ours{}}\RdSep{}
\RdP{\Go{saL126}{\SN{126}}}\Rd{अत एव}{अत्र एव\Ours{}}\RdSep{}
\RdP{\Go{saL137}{\SN{137}}}\Rd{संहितोक्तगुणैर्युक्तदक्षशिष्यगुणान्वितः}{(?)}\RdSep{}
\RdP{\Go{saL139}{\SN{139}}}\Rd{प्रागार्धरात्रिकमीरितम्}{प्राहार्धरात्रिकमीरितम्\Ours{}}\RdSep{}
\RdP{\Go{saL140}{\SN{140}}}\Rd{लक्षद्वयहृतात्}{लक्षद्वयहृतः\Ours{}}\RdSep{}
\RdP{\Go{saL142}{\SN{142}}}\Rd{गिरीन्द्रैः}{गिरी द्रैः\Ours{}}\RdSep{}
\RdP{\Go{saL145}{\SN{145}}}\Rd{खमध्ये}{स्वमध्ये\Ours{}}\RdSep{}
\RdP{\Go{saL147}{\SN{147}}}\Rd{लिप्तिकास्तयोः}{लिप्तिकान्तयोः\Ours{}}\RdSep{}
\Rd{बिम्बलिप्तिकाः}{लम्बलिप्तिकाः\Ours{}}\RdSep{}
\Rd{ह्युभसंयुतिः}{ह्योभसंयुतिः\Ours{}}\RdSep{}
\RdP{\Go{saL151}{\SN{151}}}\Rd{वस्वेकेषुयुगघ्नं}{वस्वेकेषु युगघ्नं\Ours{}}\RdSep{}
\RdP{\Go{saL154}{\SN{154}}}\Rd{पञ्चपञ्चाशद्वर्षकालषड्तन्तर}{(?)}\RdSep{}
\RdP{\Go{saL155}{\SN{155}}}\Rd{खखशून्याक्षिबाणाङ्गशशिसम्मिते}{शशिशून्याक्षिबाणाङ्गशशिसम्मिते\Ours{}}\RdSep{}
\RdP{\Go{saL156}{\SN{156}}}\Rd{द्युमणेरपि}{द्युगणैरपि\Ours{}}\RdSep{}
\Rd{मोक्षकाले}{मोक्षकालो\Ours{}}\RdSep{}
\RdP{\Go{saL158}{\SN{158}}}\Rd{गजोऽसौ रामतुल्येऽह्नि}{गजोऽसौ सोमतुल्येऽह्नि\Ours{}}\RdSep{}
\Rd{तयोर्भागाः}{तयोर्भागः\Ours{}}\RdSep{}
\RdP{\Go{saL161}{\SN{161}}}\Rd{प्रतिकञ्चुकं चिकीर्षूनदृष्टशङ्काजनकेन}{प्रतिकञ्चुकत्तिकीर्षूनदृष्टशङ्काजनकेन\Ours{}}\RdSep{}
\RdP{\Go{saL162}{\SN{162}}}\Rd{विद्यास्थानाभिधेयता}{विद्यास्थानाभिर्धेयता\Ours{}}\RdSep{}
\RdP{\Go{saL163}{\SN{163}}}\Rd{वाचि}{वांचि\Ours{}}}
\fi
\Ptitle{english}{How the English was made}{APPENDIX\quad /\quad \ifWithSa 6\else 5\fi}{How the English was made}{परिशिष्टम् ६}{आङ्ग्लानुवादः}\Full{\textbf{Earlier translations.} Āryabhaṭa’s verses have long been in English: the mathematics since G. R. Kaye (1908), the whole \emph{Āryabhaṭīya} since P. C. Sengupta (1927) and W. E. Clark (1930), and with the old commentators at hand since K. S. Shukla and K. V. Sarma (1976). An English version with the commentary of Parameśvara, made by AI from the edition of 1874, stands on the website \href{https://sourcelibrary.org/book/aryabhatiya-with-the-bhatadipika-commentary-aryabhata}{Source Library}, and an unrevised machine translation of the verses in the library \href{https://indike.org/pramana/}{Pramāṇa} (Gemini 3.8 Flash, October 2026). Of Nīlakaṇṭha’s commentary we know of no older translation of the whole. Some passages have been translated before: the problem of the two bamboos with its solution, by Michio Yano (1969, in Japanese); the verses of Parameśvara on his eclipses, which Nīlakaṇṭha quotes, and Mādhava’s rule for the Sines, by K. V. Sarma (in \emph{Indian Astronomy: A Source-Book}, 1985); parts of what he says about the square root, about the circumference, and about the endless series, by K. Ramasubramanian and M. D. Srinivas (2010); proofs in which figures are cut apart, by K. Mahesh, D. G. Sooryanarayan, and K. Ramasubramanian (2021); a part of the proof for the sum of cubes, by Kim Plofker (2007). The translator did not have them.}
\Full{When our English was finished, every verse of the three chapters was read beside Clark, beside Shukla and Sarma, and beside the machine translation, the two bamboos beside Yano, the eclipses and Mādhava’s rule beside Sarma, and the passages on the square root, the circumference, and the endless series beside Ramasubramanian and Srinivas. They agree with ours nearly everywhere. Where they differ, the reason is that Nīlakaṇṭha has another reading of a verse or explains it in his own way, and our English says what he understands. The notes at \ToPr{G045}{I\,45}, \ToPr{G111}{I\,107}, \ToPr{K004}{II\,4}, \ToPr{L016}{III\,16}, \ToPr{L024}{III\,24}, \ToPr{L028}{III\,28}, and \ToPr{L102}{III\,102} tell what the others have. Sarma’s English has Capricorn where the Sanskrit has Cancer; that led to the note at \ToPr{L157}{III\,157}. The translations of 1927, 2007, and 2021 could not be compared, because we had no readable copy, and that of Source Library has not been compared yet.}
\Full{\textbf{The same verses eight hundred years earlier.} Bhāskara I explained them in 629; his commentary is in this series too (\href{https://github.com/KokunoYumeto/bhaskara-i}{Sanskrit and English}). The verses of both books were compared letter by letter. In 31 of them the older book has other words (from 4.7 on after Someśvara, because the end of Bhāskara’s text is lost). In 4.14, for example, Ujjayinī lies a sixteenth of the Earth’s circumference north of Laṅkā there, and a fifteenth here. At other places the two men understand the same words differently; then the English differs as well. A table in the repository has all these places.}
\Full{\textbf{The translation.} It was made from the Sanskrit in December 2026 by GPT-6.2 Sol of OpenAI, at its highest effort: Āryabhaṭa’s verses first and then the whole commentary, passage by passage, together with a list of words, quotations, and rules. Claude Opus 5.6 read the English beside the Sanskrit from beginning to end. To find out how well such a reading catches mistakes, 90 of them had been put into its copy; it found 84. It also named 192 other places, and each of them was decided one by one. In 163 places a word of the print itself was wrong; each was looked up in the scan, and all of them stand in the list of readings. Where the text and the calculation did not agree, both were gone through again. The meter of the verses was checked by program.}
\Full{\textbf{The words of his world.} The English for the gods, the ages, the rites, and the ways of knowing follows what Nīlakaṇṭha himself and the old commentators say about these words; the \Go{words}{glossary} has their sentences. Three fresh readers, Claude Opus 5.6 at high effort, went through all the passages in which such a word stands, two of them beside the Sanskrit and the third as somebody who knows none. They found all 13 mistakes that had been put into their copies, and 232 other places were decided after them. The 53 words were then held against each other, as one does with definitions in mathematics. Four more readers got the 227 sentences in which old authors explain a word, with the word itself hidden, and said what it must mean. They recognized two thirds of the words all the same, so the test was not blind in the strict sense. Nearly everywhere they came out where the book was; at two words, \emph{dharma} and the instructions of the Veda, the old sentences led them somewhere else, and the book followed. At the end 212 of these passages were read against the Sanskrit once more, and so were 22 passages drawn at random, about 2,300 Sanskrit words. In these one small inaccuracy was found.}
\Sub{What the translator was asked}\Full{It was first told this:}\Said{Translate these passages from an old Sanskrit book of mathematics and astronomy into English. In every passage somebody is talking, to people who know what the talk is about. Read it until you see what is going on, and then say it in English in one go, the way they would say it today.}\Said{Be aware that a lot of translations of these old works have a strange history behind them. You are trying to get across to the modern reader, in modern terms, what the author actually meant to say, while honoring the symbolism, the terminology, the culture and everything else that was particular to the author and the life they had. None of that is erased. Choose words that mean to the modern reader, or at least clearly show the modern reader, what the author was actually saying, with the connotations the author intended, even where a traditional translation has it differently.}\Full{And about exactness:}\Said{The readers rely on every sentence of yours as if it were the author's. Every sentence is translated in full: nothing left out, nothing shortened, nothing added, no explanation, no bracket of yours; what needs explaining goes into the notes. Quantifiers, conditions, negations and comparisons keep their exact force (\SA{सर्व} every, all; \SA{केवल} only; \SA{प्रायेण} mostly; \SA{कदाचित्} sometimes; \SA{शक्य} can; \SA{अधिक} greater; \SA{न्यून, ऊन} smaller; \SA{तुल्य, सम} equal; \SA{एव} only, exactly, itself, or nothing at all where the English sentence has its stress already). A word that is plainly garbled in the print is translated as it was meant and entered in the notes as slip, with the right word. A wrong statement or a wrong number is translated as it stands and entered in the notes as slip. Where he says how to draw, build or calculate something, it is a plain instruction in English too. A proof keeps its pace: where he goes step by step, so does your English.}\Full{After that came the list of words, two examples, and rules for the form. The whole instruction is in the project’s repository.}
\Ptitle{edition}{Text, sources, and credits}{APPENDIX\quad /\quad \ifWithSa 7\else 6\fi}{Text, sources, and credits}{परिशिष्टम् ७}{मूलग्रन्थः कर्तारश्च}
\Sub{The prints}
\Full{The commentary was printed at Trivandrum in three volumes: the mathematics in 1930 and the reckoning of time in 1931, both edited by K. Sāmbaśiva Śāstrī, and the sphere in 1957, edited by Suranad Kunjan Pillai. For the first volume there were three manuscripts. Two belonged to the library of the Maharaja, the third to the Raja of Kilimānūr. The second and the third were more than two hundred years old. The second ends in the commentary on verse 25 of the sphere, and the third has only the beginning of the mathematics and then the whole sphere.}
\Full{In the first chapter something is lost in two places: the end of what is said on verse 16 (\ToPr{G122}{I\,118}), and the end of the commentary on verse 18 with verse 19 and the beginning of its commentary (\ToPr{G136}{I\,132}). The editor asked for another manuscript, from Baroda, and found the second gap in it too. He put in verse 19 himself, from the \emph{Āryabhaṭīya}.}
\Sub{The Sanskrit text}
\Full{The text was typed from scans in the Internet Archive (\href{https://archive.org/details/aryabhatiya-bhashya-of-gargyakerala-nilakantha-somasutvan-ed.-samabasiva-sastri-}{volume I}, \href{https://archive.org/details/aryabhatiyabhashyaofgargyakeralanilakanthasamabasivasastrik.vol2universityoftravancore110\_464\_G}{volume II}, \href{https://archive.org/details/aryabhatiyabhashyaofgargyakeralanilakanthasuranandkunjanpillaivol3universityoftravancore185\_204\_}{volume III}). Two AI models read every page separately, and the 353 words that they read differently were looked up in the scan. The spelling and the spaces between the words are those of the print. The introductions, the notes, and the variants of the editors are left out.}
\Full{Where the quoted verses come from was found with the digital texts of the Göttingen Register of Electronic Texts in Indian Languages (GRETIL) and of the Sanskrit Wikisource. No sentence of Nīlakaṇṭha’s book is taken from them. In the glossary the sentences of Yāska, Patañjali, Śabara, Śaṅkara, Manu, the Purāṇas, and some others are quoted from these digital texts, and those of the two dictionaries from the Cologne Digital Sanskrit Dictionaries. The others were read in the scans of the prints named below.}
\Sub{Rights in the text}
\Full{Nīlakaṇṭha and Nārāyaṇa died in the sixteenth century, and Āryabhaṭa lived a thousand years before them. Their words are in the public domain. Printing them from manuscripts in 1930, 1931, and 1957 gave nobody a right in them that still lasts.}
\Full{What could belong to an editor is what he added himself. The introductions, the footnotes, and the lists of variants of all three volumes are left out. Of the readings of the editors, those of K. Sāmbaśiva Śāstrī in the first two volumes are used, at 473 places: nearly always a letter or a single word that he changed, supplied, or left out, once a sentence of nine words, once Āryabhaṭa’s own verse 19. The list of readings names every one of them beside the words of the manuscripts. From the volume of 1957 no reading of its editor, Suranad Kunjan Pillai, is taken over.}
\Full{In the European Union a critical edition of a work in the public domain can be protected for at most thirty years after it appears, and the first printing of an unpublished one for twenty-five (Directive 2006/116/EC, articles 5 and 4). For the three volumes these terms ended in 1960, 1961, and 1987 at the latest. The volumes of 1930 and 1931 were “published under the authority of the Government of Her Highness the Maharani Regent of Travancore.” In India the rights in a government publication last sixty years from the year after it appears (Copyright Act 1957, section 28), so those that the title pages reserve ended with 1990 and 1991. Nothing was left that could have been restored in the United States on 1 January 1996 (17 U.S.C. 104A). The ninety-five years that are counted there from publication are over for 1930, and for 1931 with the end of 2026.}
\Full{The prints were read in scans at the Internet Archive, and the text was typed anew. No picture and no machine text of the scans is reproduced. The scan of volume I is offered there under the license CC BY-NC-ND 4.0, those of volumes II and III under CC0. Such a license can only cover what the person who gives it has made; it lays no condition on the old text that is read in the scan.}
\Sub{Older works, and how far we rely on them}
\Full{For some older works on Sanskrit, the authors themselves state an aim that bears on how they translated, and in one case the evidence was misreported. We do not take these works as an authority for what a word means. A rendering of theirs is checked against the Sanskrit texts like any other, and where the texts support it, it stands. Many of their technical terms are correct and are used in this book.}
\Full{Monier Monier-Williams, \emph{A Sanskrit–English Dictionary}, 1899. He writes in the preface (p. ix) that his professorship at Oxford had been founded “to enable his countrymen to proceed in the conversion of the natives of India to the Christian Religion,” and that he had made it “the chief aim of my professorial life to provide facilities for the translation of our sacred Scriptures into Sanskrit.”}
\Full{F. Max Müller, edition and translations of the \emph{Ṛgveda}. In a letter to his wife of 9 December 1866 he writes that showing the people of India the root of their religion “is, I feel sure, the only way of uprooting all that has sprung from it during the last 3,000 years” (\emph{Life and Letters}, 1902, vol. 1, p. 328).}
\Full{William Dwight Whitney, additions to the notes in Ebenezer Burgess’s \emph{Translation of the Sûrya-Siddhânta}, 1860. He argues that Indian astronomy came from the Greeks, and begins with his view of “the character and tendencies of the Hindu mind” (p. 471). He writes that in the Indian texts “not a mention of an actual observation is anywhere to be discovered” (p. 473). Burgess disagrees with him in the same volume (p. 476). Nīlakaṇṭha gives the days of thirteen eclipses that Parameśvara and he saw (\ToPr{L155}{III\,155}).}
\Full{G. R. Kaye, \emph{Notes on Indian Mathematics}, 1907 and 1908. He declared sixteen of eighteen early inscriptions with decimal numerals to be forgeries. Bibhutibhushan Datta and Avadhesh Narayan Singh examined his reasons (\emph{History of Hindu Mathematics}, part 1, 1935, p. 45) and found them “in most cases incorrect and misleading, so that his conclusions cannot be accepted.”}
\Full{On 29 December 2026 a revision by Claude Opus 5.6 put “the only true god” for the words \emph{satyāṃ devatām} in Āryabhaṭa’s verse (\ToPr{G002}{I\,2}); the translation before it had “the truest divinity.” The Sanskrit says that the deity is real; “only” does not stand there. This and the other corrections are listed in the project’s repository.}
\Sub{Books and papers}\Full{Used for this edition:}
\Lit{\emph{The Āryabhaṭīya of Āryabhaṭācārya with the Bhāṣya of Nīlakaṇṭha Somasutvan}, parts 1 and 2 edited by K. Sāmbaśiva Śāstrī, part 3 edited by Suranad Kunjan Pillai, Trivandrum Sanskrit Series 101, 110, and 185, Trivandrum 1930, 1931, 1957.}
\Lit{Nīlakaṇṭha Somayāji, \emph{Siddhāntadarpaṇa}, with his own commentary, edited by K. V. Sarma, Hoshiarpur 1976. The introduction tells of his life, his family, and his books.}
\Lit{\emph{Mahābhāskarīya of Bhāskarācārya with the Bhāṣya of Govindasvāmin and the Super-commentary Siddhāntadīpikā of Parameśvara}, edited by T. S. Kuppanna Sastri, Madras Government Oriental Series 130, Madras 1957, pp. 329–332, for the days of the eclipses.}
\Lit{Nīlakaṇṭha Somayāji, \emph{Jyotirmīmāṃsā}, edited by K. V. Sarma, Hoshiarpur 1977. Here he says what he thinks of testing, of teaching, and of the kindness of the deity.}
\Lit{\emph{Āryabhaṭīya of Āryabhaṭa with the Commentary of Bhāskara I and Someśvara}, edited by Kripa Shankar Shukla, New Delhi 1976.}
\Lit{\emph{Āryabhaṭīya of Āryabhaṭa with the Commentary of Sūryadeva Yajvan}, edited by K. V. Sarma, New Delhi 1976.}
\Lit{\emph{The Āryabhaṭīya, with the Commentary Bhaṭadīpikā of Paramādīśvara}, edited by H. Kern, Leiden 1874.}
\Lit{Kripa Shankar Shukla and K. V. Sarma, \emph{Āryabhaṭīya of Āryabhaṭa}, New Delhi 1976: the whole book with an English translation and notes, read beside ours.}
\Lit{Walter Eugene Clark, \emph{The Āryabhaṭīya of Āryabhaṭa: An Ancient Indian Work on Mathematics and Astronomy}, Chicago 1930: the whole book in English with notes, read beside ours.}
\Lit{\emph{Mānava Dharma Śāstra}, with the commentaries of Medhātithi, Sarvajñanārāyaṇa, Kullūka, Rāghavānanda, Nandana, and Rāmacandra, edited by Vishvanāth Nārāyan Mandlik, Bombay 1886.}
\Lit{\emph{The Sūrya Siddhānta}, with Raṅganātha’s exposition, the \emph{Gūḍhārthaprakāśaka}, edited by Fitzedward Hall, Calcutta 1859.}
\Lit{\emph{The Siddhāntaśekhara of Śrīpati}, part 1, with the commentary of Makkibhaṭṭa, edited by Babuāji Miśra, Calcutta 1932.}
\Lit{\emph{Bṛhatsaṃhitā of Varāhamihira} with the commentary of Bhaṭṭotpala, edited by Sudhākara Dvivedī, Benares 1895.}
\Lit{Rādhākāntadeva, \emph{Śabdakalpadruma}, and Tārānātha Tarkavācaspati, \emph{Vācaspatya}, \href{https://www.sanskrit-lexicon.uni-koeln.de}{Cologne Digital Sanskrit Dictionaries}.}
\Lit{JPL Horizons, the ephemeris service of NASA’s Jet Propulsion Laboratory, \href{https://ssd.jpl.nasa.gov/horizons/}{ssd.jpl.nasa.gov/horizons}, ephemeris DE441, asked on 31 December 2026, for the eclipses and the meetings of planets.}
\Lit{B. V. Subbarayappa and K. V. Sarma, \emph{Indian Astronomy: A Source-Book}, Bombay 1985, pp. 13–15 and 64–65: the verses on the eclipses and Mādhava’s rule in K. V. Sarma’s English, read beside ours.}
\Lit{Al-Bīrūnī, \emph{The Canon of Masʿūd}, treatise 3, chapter 8, for the height of a man in feet, \href{https://github.com/KokunoYumeto/arabic-mathematical-classics/tree/main/biruni-masudi-canon}{in our edition}.}
\Lit{K. Chandra Hari, \emph{Eclipse Observations of Parameśvara, the 14–15 Century Astronomer of Kerala}, Indian Journal of History of Science 38 (2003), 43–57.}
\Lit{Michio Yano, \emph{Nīlakaṇṭha’s records of planetary conjunctions} (in Japanese), in Proceedings of the Seventh Symposium on History of Astronomy, edited by M. Sôma and K. Tanikawa, National Astronomical Observatory of Japan, Tokyo 2019, 93.}
\Lit{K. S. Shukla, \emph{A Critical Study of the Laghumānasa of Mañjula}, New Delhi 1990, pp. 107–114, for its count of the days.}
\Lit{G. Thibaut and Sudhākara Dvivedī, \emph{The Pañcasiddhāntikā: The Astronomical Work of Varāha Mihira}, Benares 1889, for the numbers of its verses.}
\Lit{K. Ramasubramanian and M. D. Srinivas, \emph{Development of Calculus in India}, in Studies in the History of Indian Mathematics, New Delhi 2010, 201–286, \href{https://doi.org/10.1007/978-93-86279-49-1\_8}{doi:10.1007/978-93-86279-49-1\_8}.}
\Full{To read on:}
\Lit{George Thibaut, \emph{On the Śulvasūtras}, Journal of the Asiatic Society of Bengal 44, part 1 (1875), 227–275.}
\Lit{Michio Yano, \emph{Āryabhaṭīya II, 32, 33}, in Japanese, in Indogaku Bukkyōgaku Kenkyū 18 (1969), no. 1, 402–398, \href{https://doi.org/10.4259/ibk.18.402}{doi:10.4259/ibk.18.402}.}
\Lit{Michio Yano, \emph{Someśvara on the Āryabhaṭīya, Golapāda 45, on valana}, Indogaku Bukkyōgaku Kenkyū 26 (1978), no. 2, 1046–1043, \href{https://doi.org/10.4259/ibk.26.1046}{doi:10.4259/ibk.26.1046}.}
\Lit{G. R. Kaye, \emph{Notes on Indian Mathematics, No. 2: Āryabhaṭa}, Journal and Proceedings of the Asiatic Society of Bengal, New Series 4 (1908), 111–141: the chapter on mathematics in English.}
\Lit{Léon Rodet, \emph{Leçons de calcul d’Âryabhata}, Journal asiatique, 7th series, 13 (1879), 393–434: the chapter on mathematics in French.}
\Lit{Agathe Keller, \emph{Expounding the Mathematical Seed: A Translation of Bhāskara I on the Mathematical Chapter of the Āryabhaṭīya}, 2 volumes, Basel 2006, \href{https://doi.org/10.1007/3-7643-7592-2}{doi:10.1007/3-7643-7592-2}: the oldest commentary on the first of these chapters, from the year 629.}
\Lit{K. Ramasubramanian and M. S. Sriram, \emph{Tantrasaṅgraha of Nīlakaṇṭha Somayājī}, London 2011, \href{https://doi.org/10.1007/978-0-85729-036-6}{doi:10.1007/978-0-85729-036-6}: his best-known work in English.}
\Lit{K. Mahesh, D. G. Sooryanarayan, and K. Ramasubramanian, \emph{Elegant dissection proofs for algebraic identities in Nīlakaṇṭha’s Āryabhaṭīyabhāṣya}, Indian Journal of History of Science 56 (2021), 71–84, \href{https://doi.org/10.1007/s43539-021-00017-x}{doi:10.1007/s43539-021-00017-x}.}
\Lit{N. K. Sundareswaran, \emph{The Contribution of Kelallur Nīlakaṇṭha Somayāji to Astronomy}, Calicut University Sanskrit Series 34, Calicut 2009.}
\Lit{P. C. Sengupta, \emph{The Aryabhatiyam}, Journal of the Department of Letters, University of Calcutta 16 (1927), 1–56: the whole \emph{Āryabhaṭīya} in English.}
\Lit{Kim Plofker, \emph{Mathematics in India}, in Victor J. Katz (ed.), The Mathematics of Egypt, Mesopotamia, China, India, and Islam: A Sourcebook, Princeton 2007.}
\Lit{K. Ramasubramanian, M. D. Srinivas, and M. S. Sriram, \emph{Modification of the earlier Indian planetary theory by the Kerala astronomers (c. 1500 AD) and the implied heliocentric picture of planetary motion}, Current Science 66 (1994), 784–790.}
\Lit{Roddam Narasimha, \emph{Epistemology and Language in Indian Astronomy and Mathematics}, Journal of Indian Philosophy 35 (2007), 521–541, \href{https://doi.org/10.1007/s10781-007-9033-5}{doi:10.1007/s10781-007-9033-5}.}
\Lit{Takao Hayashi, \emph{Āryabhaṭa’s Rule and Table for Sine-Differences}, Historia Mathematica 24 (1997), 396–406, \href{https://doi.org/10.1006/hmat.1997.2160}{doi:10.1006/hmat.1997.2160}.}
\Lit{P. P. Divakaran, \emph{The Mathematics of India: Concepts, Methods, Connections}, Singapore 2018, \href{https://doi.org/10.1007/978-981-13-1774-3}{doi:10.1007/978-981-13-1774-3}.}
\Sub{What can still be wrong}\Full{The whole has not yet been fully reviewed by a person who reads Sanskrit. Fourteen words cannot be read for certain in our scan. If you know these texts and see something that is wrong, or a word that should be chosen differently, please tell us in an issue at \href{https://github.com/KokunoYumeto/nilakantha/issues}{github.com/KokunoYumeto/nilakantha}. That goes for the glossary above all. The data files, the whole instruction for the translation, every change, and the records of the reading are there too.}
\Sub{Work on this edition}\Full{Anthropic Claude Opus 5.6 (effort low) and Claude Sonnet 5.6 (effort low) typed the pages of the print. Claude Opus 5.6 (effort medium) looked up the places where they differed. OpenAI GPT-6.2 Sol (reasoning effort max) translated the whole book from the Sanskrit. Claude Opus 5.6 (effort medium) read the English beside the Sanskrit, and Claude Opus 5.6 (effort high) read the passages with the words of his world. Claude Opus 5.6 (effort max) divided the text, settled the English of Āryabhaṭa’s verses, corrected the translation, chose the technical words, made the glossary from the old commentators, wrote the notes and the pages before and after the text, and set this book. All of this was done in December 2026, under the coordination of Floris Alderliefste.}
\Sub{Typeface}\Full{The Devanagari letters are outlines from the typeface Shobhika of the Indian Institute of Technology Bombay, under the SIL Open Font License 1.1.}

\end{document}